\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[paperwidth=183mm,paperheight=253mm,top=24mm,bottom=25mm,left=23mm,right=23mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr,enumitem,multicol}
\usepackage{titlesec}
\definecolor{ink}{HTML}{152D43}
\definecolor{sea}{HTML}{11645F}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdfpagemode=UseOutlines,pdftitle={Strict log resolution over quasi-excellent schemes},
pdfauthor={GPT-6 (OpenAI), ChatGPT and GPT-6.3 Astra (OpenAI), Codex}]{hyperref}
\usepackage{bookmark}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\l@section}{1.5em}{2.35em}{}{\PackageError{book}{Contents number width}{}}
\renewcommand{\@pnumwidth}{2.35em}
\renewcommand{\@tocrmarg}{3.35em}
\makeatother
\titleformat{\section}{\raggedright\hyphenpenalty=10000\relax\sffamily\bfseries\LARGE\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{sea}}{\thesubsection}{.7em}{}
\titleformat{\subsubsection}{\sffamily\bfseries\normalsize\color{ink}}{\thesubsubsection}{.7em}{}
\setlist{itemsep=2pt,topsep=4pt}
\makeatletter
\patchcmd{\l@section}{1.0em}{.68em}{}{}
\patchcmd{\l@section}{1em}{.68em}{}{}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Problem}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\stacks}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\textup{#1}}}
\newcommand{\gBl}{\operatorname{Bl}}
\newcommand{\gSpec}{\operatorname{Spec}}
\newcommand{\gSing}{\operatorname{Sing}}
\newcommand{\gProj}{\operatorname{Proj}}
\newcommand{\gO}{\mathcal O}
\newcommand{\sectionbreakifneeded}{\par\penalty0\ifdim\pagetotal>.52\textheight\clearpage\else\medskip\fi}
\newcommand{\routegroup}[1]{\phantomsection\addcontentsline{toc}{part}{#1}}
\newcommand{\place}[1]{\hyperref[#1]{\ref*{#1} (p.~\pageref*{#1})}}
\makeatletter
\def\CurrentArea{Section \thesection}
\newcommand{\BookCited}[3]{%
  \ifcsname nav@seen@#1@#2\endcsname\else
    \global\expandafter\let\csname nav@seen@#1@#2\endcsname\@empty
    \csgappto{nav@links@#1}{\BookReturn{#2}{#3}}%
  \fi}
\newcommand{\BookHere}[2]{\csgdef{nav@self@#1}{#2}}
\newcommand{\BookProof}[2]{\csgdef{nav@proof@#1}{#2}}
\newcommand{\SeparateProof}[1]{%
  \protected@write\@auxout{}{\string\BookProof{theorem.\getrefnumber{#1}}{\thepage}}}
\let\BookStartLink\Hy@StartlinkName
\def\Hy@StartlinkName#1#2{%
  \BookStartLink{#1}{#2}%
  \ifnum\pdfmatch{^(theorem|cite)[.]}{#2}=1\relax
    \protected@write\@auxout{}{\string\BookCited{#2}{\thepage}{\CurrentArea}}%
  \fi}
\newcommand{\BookReturn}[2]{%
  \ifnum#1=\BookSelf\relax\else
    \ifnum#1=\BookProofPage\relax\else
      \ifnum#1<12\relax
        \bookmark[level=3,dest=page.#1]{p. #1   Opening and reading routes}%
      \else
        \bookmark[level=3,dest=page.#1]{p. #1   #2}%
      \fi
    \fi
  \fi}
\newcommand{\BookNode}[2]{%
  \begingroup
  \edef\BookKey{#1}%
  \protected@write\@auxout{}{\string\BookHere{\BookKey}{\thepage}}%
  \bookmark[level=2,dest=\BookKey]{#2}%
  \edef\BookSelf{\ifcsname nav@self@\BookKey\endcsname\csuse{nav@self@\BookKey}\else0\fi}%
  \edef\BookProofPage{\ifcsname nav@proof@\BookKey\endcsname\csuse{nav@proof@\BookKey}\else0\fi}%
  \ifnum\BookProofPage>0\relax
    \bookmark[level=3,dest=page.\BookProofPage]{Proof, p. \BookProofPage}%
  \fi
  \csuse{nav@links@\BookKey}%
  \endgroup}
\newcommand{\ResultNode}[1]{\BookNode{theorem.\thetheorem}{\thetheorem\space #1}}
\newcommand{\SourceNode}[2]{\BookNode{cite.#1}{[\theenumiv] #2}}
\makeatother

\begin{document}
\bookmark[level=0,dest=reader.routes]{Proof routes}
\bookmark[level=0,dest=contents.top]{Contents}
\thispagestyle{empty}
{\noindent\sffamily\bfseries\color{sea}\small ALGEBRAIC GEOMETRY\enspace / \enspace SPECIALIST EDITION\par}
\vspace{10pt}
{\noindent\sffamily\bfseries\color{ink}\fontsize{24}{27}\selectfont
Strict log resolution over\\quasi-excellent schemes\par}
\vspace{8pt}
{\noindent\sffamily\small Exposition by GPT-6 (OpenAI), ChatGPT\hfill No human review\par}
\begin{abstract}
We give a proof in mathematical prose of strict log resolution
for reduced Noetherian quasi-excellent schemes, following the
anonymous Lean development \cite{A} and its companion paper \cite{Q}. The centre ideal can
be taken to be the unit ideal wherever the boundary already has
strict normal crossings. Only on the complementary closed set
do we require finite Frobenius on residue fields of positive
characteristic. The proof over a field has two outputs. A polynomial
family at its critical radius gives local monomialization, from
which we construct a modification preserving the prescribed open.
Simultaneous charts for the actions of a frame give the further
control of orders needed to join models in mixed characteristic.
Over a complete local base we mark the horizontal divisors
individually. A conductor ideal then combines the modifications
of the normalized components into one blowup.
\end{abstract}
\noindent{\small\sffamily
\hyperref[map:routes]{Proof routes}\quad
\hyperref[map:uses]{Further results}\quad
\hyperlink{contents.top}{Contents}\quad
\hyperref[gl:index]{Index of constructions}\par}
\routegroup{The global centre}
\section{The modification to be constructed}\label{gl:opening}
Let \(X\) be reduced, Noetherian and quasi-excellent. Fix a nowhere dense
closed set \(B\supseteq\gSing X\). Write \(G=G(X,B)\) for the points
\(x\) at which \(R=\gO_{X,x}\) is regular and the radical ideal of \(B\)
in \(R\) has the form
\[
                 I_{B,x}=(t_1\cdots t_r)
\]
for members of a regular system of parameters of \(R\), allowing
\(r=0\). These are \emph{strict} crossings. The parameters are in the
local ring itself. Set \(H=B\setminus G\). In characteristic \(p>0\)
write \(F\)-finite for a field \(k\) with \([k:k^p]<\infty\).

\begin{theorem}[Global strict log resolution, {\hyperref[gl:backreturn]{proof on p.~\pageref*{gl:backreturn}}}]\ResultNode{Global strict log resolution}\label{gl:target}
Suppose that \(\kappa(x)\) is \(F\)-finite at every \(x\in H\) of
positive residue characteristic. Then \(G\) is open and there
is a coherent ideal \(J\), with \(V(J)=H\), for which
\[
          f:W=\gBl_J X\longrightarrow X,\qquad
          E=(f^{-1}B)_{\rm red}
\]
has \(W\) regular, \(I_B\gO_W\) invertible and \(G(W,E)=W\).
The morphism is proper and is an isomorphism over the entire open \(G\).
\end{theorem}

\paragraph{Ordinary resolution.}
Take \(B=\gSing X\). Then \(G=X_{\rm reg}\). One blowup resolves
\(X\) without changing its regular locus, and the reduced inverse
image of the singular locus has strict normal crossings. It suffices
to test \(F\)-finiteness at closed singular points of positive
residue characteristic (Lemma~\ref{gl:closed}). This applies in
particular to reduced schemes of finite type over \(\mathbb Z\),
since their positive-characteristic residue fields are finitely
generated over finite fields (Proposition~\place{gl:cor}).

\paragraph{Which points must be tested?}
The assertion in the anonymous formal statement \cite{A} tests every
point of \(B\) in positive characteristic. The restriction to \(H\)
comes from \cite[Remark 7.1]{Q}. In either test one can restrict to
closed points of \(X\) in the indicated set
(Lemma~\ref{gl:closed}). Neither test imposes perfection.
The ideal \(J\) is a unit on \(G\). Merely requiring it to be
invertible there and \(V(J)\subseteq B\) gives the more usual
formulation. Strictness concerns the \emph{whole reduced inverse image}.

\paragraph{The obstruction.}
Even for varieties, de Jong's Theorem 4.1 \cite{dJ} allows a proper
generically finite alteration. The injection of function fields can
then be strict. Here \(X\setminus B\) is dense in every component and
must survive unchanged. Any auxiliary extension used to find a centre
must disappear before the modification is made. A second issue occurs
even after one has constructed birational models. The branches of an
irreducible divisor may separate on completing a local ring. Descending
their union loses precisely the information needed for strictness
(Example~\ref{gl:node}).

\subsection{The projective problem}\label{gl:localdata}
A finite \emph{family} of closed sets has strict normal crossings
at a point if the ambient local ring is regular and each member through
the point has reduced ideal generated by one parameter, with different
parameters assigned to different indices in a common system. Empty
members are harmless. An index is retained if its member splits under
base change. Over a fixed open on which a modification is an isomorphism,
the strict transform of a mark means the reduced closure of its trace
on that open.

\begin{question}[Projective resolution with marks]\ResultNode{Projective resolution with marks}\label{gl:component}
Let \((A,\mathfrak m,k)\) be complete Noetherian local with \(k\)
\(F\)-finite of characteristic \(p>0\). Let \(Y\) be normal, integral and
projective over \(A\), with nowhere dense closed fibre \(Z\) and regular
complement. Fix finitely many
\[
 D_i=\overline{D_i\setminus Z},\qquad
 I_j\subseteq\gO_Y,\qquad V(I_j)\subseteq Z.
\]
The \(D_i\) form a crossings family off \(Z\) and the ideals are coherent. Find a single blowup with centre ideal a unit off \(Z\), making
every \(I_j\) invertible. The irreducible components of the reduced
inverse image of \(Z\) and the strict transforms of the \(D_i\), with
their indices, must form a crossings family everywhere.
\end{question}

The extra ideals give a way to descend a solution on the normalization.
One of them will be a power of the ideal of the closed fibre, chosen
\emph{before} resolving the components. Its exponent depends on the
failure of normality of the original model. Here is the calculation
that makes this choice work.

\begin{lemma}[One centre through a finite map]\ResultNode{One centre through a finite map}\label{gl:conductor}
Let \(q:N\to S\) be finite with
\(\gO_S\hookrightarrow q_*\gO_N\), and suppose
\(\mathfrak c q_*\gO_N\subseteq\gO_S\) for an ideal \(\mathfrak c\)
on \(S\). Let \(M\) be an ideal on \(N\) such that
\(\mathfrak c\gO_{\gBl_M N}\) is invertible. Then
\[
       \gBl_M N\simeq \gBl_{\mathfrak c q_*M} S
       \quad\text{over }S,\qquad
       V(\mathfrak c q_*M)\subseteq V(\mathfrak c)\cup q(V(M)).
\]
\end{lemma}
\begin{proof}
The conductor construction is that of \cite[Proposition 4.6]{Q}.
It can be read directly on affine charts, even if the rings have zero
divisors. Write \(R\subseteq R'\) for the finite inclusion and
\(L=\mathfrak c M\subset R\). This is also an \(R'\)-ideal.
For \(\ell\in L\) localize the inclusion at \(\ell\). Inside
\(R'[1/\ell]\) one has
\[
                R[L/\ell]=R'[L/\ell],
        \qquad a=(a\ell)/\ell\quad(a\in R').
\]
Indeed \(a\ell\in L\). The equality respects localization at every
overlap ratio. These charts identify \(\gBl_L S\) with
\(\gBl_{L\gO_N}N\). The product \((\mathfrak c\gO_N)M\)
becomes invertible on \(\gBl_M N\) by hypothesis. Conversely, on
its own blowup the product makes each factor invertible
(Lemma~\ref{gl:calculus}). The two factorizations are inverse by
the universal property. Off \(V(\mathfrak c)\) the inclusion is
equality, giving the support claim.
\end{proof}

An alteration would not supply this calculation. If \(R\) is a domain
and \(R'\) enlarges its fraction field, no nonzero element of \(R\)
can take all of \(R'\) into \(R\). With the normalization the quotient
is instead supported on the closed fibre, as we will prove in
Proposition~\ref{gl:descent}.

\hypertarget{reader.routes}{}\subsection{How to follow the proof}\label{map:routes}
\noindent The proof of Theorem~\ref{gl:target} ends on
\hyperref[gl:backreturn]{p.~\pageref*{gl:backreturn}}.
For the reduction alone, read the first paragraph below and the proof
on that page. To prove the projective assertion, follow the next three
paragraphs in order. The applications can be read separately.

\paragraph{From a marked model to a single ideal on \(X\).}
Start with Problem~\place{gl:component}.
In Proposition~\place{gl:descent} choose a power \(\mathfrak m^a\)
annihilating the normalization quotient \emph{before} resolving the
components. Prescribing this ideal makes Lemma~\ref{gl:conductor}
applicable. The resulting ideal contains a power \(\mathfrak m^b\),
so it descends through the finite thickening modulo \(\mathfrak m^b\).
The horizontal marks descend by their dense traces. Theorem~\place{gl:global}
removes a whole fibre from the image of the failure locus and keeps the
centre inside \(H\). For the converse see Proposition~\ref{gl:reverse}.

\paragraph{From one valuation to a regular chart.}
Problem~\place{eq:pff} asks for convergence at the largest radius
on which every positive-degree term is strictly smaller than its
nonzero input. A large coefficient alone gives no function on a larger
disc (\S\ref{gl:flow}). Read Theorems~\ref{eq:terminal} and
\ref{eq:chartstep} and Corollary~\ref{eq:pftolu} first to see how
such a family removes and restores a variable.
For existence, start at Definition~\place{gl:admissible}.
The finite tower of Theorem~\ref{eq:astower} bounds the fibre in
Proposition~\ref{mx:samedeck}, so a single deck transformation
works for every test function. Theorem~\ref{eq:completelevel}
and Corollary~\ref{eq:flatlevel} reduce the construction to releasing one base
coordinate. In Theorem~\place{eq:successor} the choice depends on
whether a maximal translation survives reduction. Lemma~\ref{eq:finitetest}
gives decay at the endpoint, while Theorem~\ref{eq:nearaction} preserves
the obstruction at larger radii. Corollary~\ref{gl:fullLU} gives local
monomialization.

\paragraph{One choice for a family of valuations.}
Lemma~\ref{gl:carry} supplies models carrying the formal actions.
Theorem~\place{fr:algebra} adjoins Taylor coefficients, clearing the
tail with one denominator. Theorem~\ref{fr:close} gives a regular chart.
Apply this construction first without translation axes and then with
all the prescribed intervals together. Corollary~\place{fr:both}
now gives both inputs to Theorem~\place{fr:induct}.
For the resulting field theorem see Theorem~\place{gl:fieldreturn}.

\paragraph{Equal and mixed characteristic.}
Proposition~\place{fr:variety} preserves the specified open.
When \(p=0\) in \(K(Y)\), Theorem~\ref{eq:protected} retains the
horizontal divisors and Corollary~\place{eq:projective} principalizes
the ideals. When \(p\ne0\) in \(K(Y)\) one needs in addition the
simultaneous choice of Proposition~\ref{fr:orders}.
Corollary~\place{fr:mixed} is used twice. Part~(3) gives
principalization at one radius in Theorem~\place{mx:wfour}.
Corollary~\ref{mx:flag} returns to the flag. The required control
concerns the defining ideal itself (\ref{mx:last}, \ref{mx:window}).
Part~(2) gives the two-threshold comparison in \ref{mx:wthree}.
Theorem~\ref{mx:four}(3) carries it to the fixed base level.
Use it in \ref{mx:familystep} to join a family of models, then
interpolate across a strip in \ref{mx:interpolation}. Theorems~\place{mx:return} and
\ref{gl:bridge} finish the marked problem. Return to the
\hyperref[gl:backreturn]{proof of Theorem~\ref*{gl:target}}.

\subsection{Further results}\label{map:uses}
\paragraph{Resolution and transversality.}
For prescribed fractions and ideals see Proposition~\place{gl:cor}.
For the four blowups making the strict transform transverse see
Theorem~\place{fr:embfour}. For the controlled transform in
characteristic zero see Corollary~\ref{gl:controlled}.
For sharpness at the critical radius see Theorem~\place{eq:digits-test}.

\paragraph{Semistable models.}
Theorem~\place{mx:trait} gives a separable extension.
Start with existence (\ref{mx:traitexist}), change the extension
(\ref{mx:approximation}) and control the ordinary centre (\ref{mx:near}).
For the degree assertion for curves see Theorem~\ref{mx:separable}.
The valuation and fan formulations are on
\hyperref[eq:traitends]{p.~\pageref*{eq:traitends}}.

\paragraph{Foliations.}
For reduction by finite abelian quotient charts see Theorem~\place{gl:folgoal}.
The transverse step \ref{gl:folslice} and saturation test \ref{gl:folsat}
give local uniformization in \ref{gl:folLU}. Theorem~\ref{gl:folresolve}
preserves the ideal for gluing, and Theorem~\ref{gl:wholeframe} gives one
model. Take quotients in \S\ref{gl:folquot} and identify the analytic
singularities in Corollary~\ref{gl:orbifold}. For the ordinary saturated
line and the bound beyond divisorial valuations see
Theorems~\ref{gl:linegoal} and~\ref{gl:reallimit}.

\paragraph{Large characteristic and functoriality.}
The specialization bound \ref{fr:wlimit} leads to the equivariant ideal
\ref{fr:wmain} and the varying characteristic assertion \ref{fr:wmainmixed}.
For a resolution rule over the integers start with the labelled rule
over prime fields (\ref{gl:ruletower}). On flat embedded models
\ref{fr:log-descent} compares centres for smooth surjections at common
numerical data. Corollary~\ref{fr:no-index} chooses those data compatibly.
Theorem~\place{fr:int-rule} gives the sequence over \(\mathbb Z\).

\paragraph{Weak factorization.}
Proposition~\ref{gl:cobordism} specifies the protected opens,
Theorem~\ref{gl:wallchain} gives two blowups at each wall and
Theorem~\place{eq:weak} joins their regular models over the target.

\paragraph{Reading in either direction.}
The first bookmark opens the proof routes. Expand a numbered
result or a reference in the PDF bookmarks to find the pages citing it.
These include comparisons and examples. A separate proof, when marked,
comes first. The \hyperref[gl:index]{index of constructions} locates
the definitions. The
\href{https://github.com/KokunoYumeto/resolution-of-singularities-workbench/tree/main/human_proof}{companion volume and source files}
give a more detailed treatment of the arguments.

\paragraph{Attribution.}
The anonymous author supplied the formal argument, made public by
Bhargav Bhatt and J\'anos Koll\'ar \cite{A}. For the relation of
the assertions see \cite[\S2, Theorems A--M]{glOverview}.
The accompanying expositions \cite{LU,V,F,M,Q,SS,glFol,LC} are
machine-generated accounts.
The closed-point test and the stronger support conclusion are
proved in Lemma~\ref{gl:closed} and Theorem~\ref{gl:global}.
The examples and calculations in \S\S5--6
draw on the AI-written companion volume linked above.
GPT-6.3 Astra (OpenAI, Codex) edited the text and links and adapted
\ref{gl:cor}(4)--(5) from that volume. The prose has not been independently
verified against the Lean code.
\par\hypertarget{contents.top}{}\markboth{Strict log resolution}{}
\pdfbookmark[1]{Contents}{contents.bookmark}
\begingroup
\fancyhead[R]{\footnotesize\sffamily\hyperref[gl:index]{Index}\quad
\color{ink}\makebox[2.4em][r]{\thepage}}
\linespread{.945}\selectfont\tableofcontents
\clearpage
\endgroup
\sectionbreakifneeded
\section{Control of a centre and its transforms}\label{gl:methods}
Two requirements on a centre are easy to confuse. Its ideal may
be invertible on an open where we need it to be the unit ideal.
On a regular scheme one can divide out the fixed divisor. On a
singular scheme its closure may fail to be Cartier. We use the image
of the evaluation pairing to handle this case.
All schemes in this section are Noetherian. An ideal on a scheme means
a coherent ideal. Its vanishing set is also called its cosupport.
An invertible ideal has a local generator which is a nonzerodivisor.

\subsection{Three operations on ideals}
\begin{lemma}[Blowup calculus]\ResultNode{Blowup calculus}\label{gl:calculus}
If \(I_1\cdots I_s\) is invertible, every \(I_i\) is invertible.
An invertible ideal remains so under extension to any blowup.
Multiplying a centre ideal by an invertible ideal leaves the blowup
unchanged. A finite composite of blowups whose centres map inside
a closed set \(T\) is a single blowup with centre ideal a unit off \(T\).
Its ideal is invertible on every open where the composite is an
isomorphism.
\end{lemma}
\begin{proof}
An invertible product cuts out an effective Cartier divisor.
Apply \cite[Tag \stacks{07ZV}]{Stacks} successively to one factor
and the product of the others. A regular generator stays regular
in every blowup chart \(R[I/f]\subset R_f\). The product formula
\cite[Tag \stacks{080A}]{Stacks} therefore discards an invertible
factor, since blowing up a Cartier divisor is the identity.
For the composite use \cite[Tag \stacks{080B}]{Stacks} repeatedly.
The schemes are Noetherian, hence quasi-compact and quasi-separated,
and all centres are of finite presentation. The new support is
exactly the union of their images. The ideal becomes invertible
on the blowup, hence already on the isomorphism locus. Coherence
also gives projectivity and thus properness
\cite[\stacks{01OF}, Lemmas 31.33.4, 31.33.7 and 31.33.13]{Stacks}.
\end{proof}

\begin{lemma}[The evaluation ideal]\ResultNode{The evaluation ideal}\label{gl:trace}
On a reduced Noetherian scheme let \(I\) be an ideal whose zero set
has empty interior. Put
\[
     \tau(I)=\operatorname{im}
       (I\otimes_{\gO_X}\mathcal Hom_{\gO_X}(I,\gO_X)\longrightarrow\gO_X).
\]
Then \(V(\tau(I))\) is precisely the noninvertibility locus of \(I\).
The trace commutes with flat pullback. On \(\gBl_{\tau(I)}X\)
the extended ideal \(I\) is invertible.
\end{lemma}
\begin{proof}
This globalizes the colon calculation in \cite[Lemma 2.3]{Q}
without choosing a common denominator on different affines.
On a reduced affine choose \(f\in I\) outside all minimal primes
by prime avoidance. Thus \(I\) has positive grade. By Herzog,
Hibi and Stamate \cite[Lemmas 1.1 and 1.5(iii)]{glHHS} its trace
is \(I I^{-1}\) and commutes with flat pullback. Indeed \(I\)
is finitely presented, so flat pullback preserves the dual and
the image of evaluation. The image of one new form need not
descend. Over \(k[t]\) the image of multiplication by \(t\)
does not extend an ideal of the ground field \(k\).
As \(f I^{-1}=((f):I)\), we have
\[
                      f\tau(I)=I((f):I).
\]
If \(I\) is invertible, evaluation is surjective. If evaluation is
surjective at a point, the product on the right is generated by
\(f\) there, so Lemma~\ref{gl:calculus} gives the converse.
On the blowup both \(f\) and \(\tau(I)\) generate invertible ideals
locally, so the same equality there proves the assertion.
\end{proof}

\begin{lemma}[Extension and removal of fixed divisors]\ResultNode{Extension and removal of fixed divisors}\label{gl:extension}
For an open immersion \(j:U\hookrightarrow S\) and an ideal \(I\) on \(U\),
put
\[
          I^c=\ker(\gO_S\longrightarrow j_*(\gO_U/I)).
\]
It restricts to \(I\) and \(V(I^c)=\overline{V(I)}\).
At \(s\in S\) with regular local ring, \(I^c\) is invertible
if \(I\) is invertible at every generization of \(s\) in \(U\).
Consequently:
\begin{enumerate}
\item On regular \(S\) a blowup whose ideal \(J\) is invertible on \(U\)
has a presentation with ideal equal to one there.
\item On integral \(S\) any nonzero ideal \(J\) invertible on \(U\)
can be made invertible by a blowup with centre ideal a unit on \(U\).
\end{enumerate}
\end{lemma}
\begin{proof}
These are the two different uses of closure in \cite[Lemmas 2.2--2.3]{Q}.
The kernel is quasi-coherent since \(j\) is quasi-compact and
quasi-separated, hence coherent as an ideal. Its zero set is the
asserted closure by restriction and by vanishing of the quotient
on opens disjoint from the closure. On \(\gSpec R\), \(R=\gO_{S,s}\),
membership amounts to membership at all primes in the inverse image
of \(U\). Indeed localization commutes with computing the kernel
on a finite principal cover of that open. In this factorial ring
(\cite{Stacks}, \stacks{0AG0}), take the product of the prime
powers specified by \(I\) at height-one primes there. Only finitely
many have positive exponent, by Noetherianity and local invertibility
on that open. At every prime there this product generates \(I\)
by unique factorization. Divisibility by each of its factors in \(R\)
is necessary for membership and suffices. This proves the assertion
at \(s\), including the empty product.

For (1), \(L=(J|_U)^c\) contains \(J\) and is invertible.
Use \(L^{-1}J\subseteq\gO_S\) and Lemma~\ref{gl:calculus}.
For (2) blow up \(\tau(J)\) of Lemma~\ref{gl:trace}.
Here the new model need only dominate the blowup of \(J\).
\end{proof}

\begin{lemma}[An explicit ordinary centre]\ResultNode{An explicit ordinary centre}\label{gl:normal}
Let \(S\) be integral and Nagata, normal off \(V(J)\), where
\(0\ne J\subseteq\gO_S\). For the normalization \(\nu\)
choose \(a\ge0\) with
\(J^a\nu_*\gO_{S^\nu}\subseteq\gO_S\). Thus \(a=0\)
suffices for normal \(S\).
On a finite affine cover bound the degrees of homogeneous module
generators of the normalization of the Rees algebra over that algebra
by \(b\). For every \(d\ge\max(1,a+b)\), the normalized blowup is
\(\gBl_{\overline{J^d}}S\), and \(V(\overline{J^d})=V(J)\).
\end{lemma}
\begin{proof}
We give the degree argument behind \cite[\S17]{M}. On an affine
write \(A\) for the coordinate ring, \(R=A[Jz]\) and \(N\) for its
normalization. The fraction fields of \(R\) and \(A[z]\) agree as
\(J\ne0\). Write \(A^\nu\) for the normalization of \(A\).
Normality of \(A^\nu[z]\) places \(N\) inside it. Both
normalizations are finite by the Nagata property. The finite
module \(A^\nu/A\) vanishes off \(V(J)\), giving the required
exponent \(a\) on taking a maximum over the cover.
The integral closure is graded (\cite{Stacks}, \stacks{077G}).
In degree \(n\ge a+b\), every module generator of degree \(i\)
is multiplied by a coefficient in \(J^{n-i}\subseteq J^a\).
Consequently \(N_n\subseteq Az^n\) in these degrees.
Taking the part of degree \(mn\) in a monic equation of degree
\(m\) for \(cz^n\) now gives \(c\in\overline{J^n}\), with the
converse by homogenization.

The \(D_+(fz)\), \(0\ne f\in J\), cover \(\gProj N\), since the
equations for positive degree elements put a power of each in
\(R_+N\). On each such chart the degree-zero ring is finite over
\(A[J/f]\) by dividing homogeneous generators by the corresponding
powers of \(fz\). It is birational, and normal since an integral
fraction of degree zero is in the normal localization and has degree
zero there. This identifies \(\gProj N\) with the normalization.
For \(k\ge1\), a generator of degree \(i\le d\) contributes
\(R_{kd-i}\) times that generator to \(N_{kd}\). Split the monomials
in this coefficient into blocks of lengths \(d-i,d,\ldots,d\).
Thus \(N_{kd}=N_d^k\). The \(d\)-th Veronese agrees in positive
degrees with the desired Rees algebra. Its degree zero may be
\(A^\nu\) instead of \(A\). This does not change the charts,
since every degree-zero fraction can be written with numerator
and denominator of the same strictly positive degree divisible
by \(d\), by multiplying by a power of the denominator.
These identifications localize.
The monic equation modulo any prime containing \(J\) gives the
cosupport equality.
\end{proof}

\subsection{Which crossings descend?}
\begin{lemma}[Openness and labels]\ResultNode{Openness and labels}\label{gl:snc}
The components of a closed subset form a crossings family at a point
exactly when their union has strict crossings there. On a scheme
locally of finite type over a quasi-excellent scheme the locus of
strict crossings is open. Under a regular ring map and finite type
base change the crossings condition for a fixed family holds at a
point upstairs if and only if it holds at its image.
\end{lemma}
\begin{proof}
A product of distinct parameters generates the intersection of
their prime ideals in a regular local ring. Conversely these primes
are its minimal primes and correspond to the components through the
point. The same argument gives the union assertion for any crossings
family in the forward direction.

Represent the parameters by functions \(f_i\) near the point and
shrink until their product generates the radical ideal, using
coherence. For each subset of the indices, demand that on the common
zero set its functions form a regular sequence and their quotient
is regular. To obtain the first condition delete the supports of the
successive kernels of multiplication modulo the preceding functions,
restricted to that zero set. For the second delete its nonregular locus.
Also require ambient regularity. All deletions are closed locally by
coherence and the \(J\)-2 property for finite type algebras, and miss
the given point. At any remaining point the vanishing functions now
cut out a regular quotient of the expected codimension. Comparing
embedding dimensions shows that their cotangent classes are independent.
This proves openness, including the affine formulation in \cite{A}.

For the last assertion the induced local map \(R\to S\) is flat
with regular fibres (\cite{Stacks}, \stacks{07C1}). Radical ideals
extend to radical ideals. Indeed a reduced Noetherian quotient of
\(R\) injects into the finite product of its generic fields, and
tensoring with \(S\) embeds the new quotient into a product of reduced
fibre rings. If \(R\) is regular, its parameters give a regular
sequence in \(S\) by flatness. Adjoining lifted parameters of the
closed fibre gives generators of the maximal ideal which form a
regular sequence, hence a regular system. In the reverse direction
regularity descends by \cite{Stacks}, \stacks{00OF}. Each incident
ideal is principal downstairs by the equality of minimal generator
numbers after flat local extension. Any linear dependence among the
classes of its chosen generators in the cotangent space would persist
upstairs, where these classes differ from distinct parameter classes
only by units. Thus they are independent already in \(R\).
\end{proof}

\begin{example}[One label splitting into two branches]\ResultNode{One label splitting into two branches}\label{gl:node}
At the origin of the plane over a field \(k\) of characteristic
different from two, the polynomial \(y^2-x^2(1+x)\) is irreducible,
since the valuation of \(1+x\) at \(x=-1\) is odd. It belongs to
the square of the maximal ideal, so its prime ideal cannot be a
parameter ideal. On adjoining \(u^2=1+x\) at the point \(u=1\)
the factors \(y\pm xu\) have independent linear parts. Since
\(2u\) is a unit there, this is an \'etale neighbourhood. Thus
the divisor has normal crossings in the \'etale sense at the
origin, but strict crossings fail in the original local ring.
The same factors occur in the completion by recursively solving
for \(u\), dividing by \(2\) at each degree. The single indexed
member fails the family test throughout, even where its union
of branches has become strict. This is the descent obstruction
of \cite[Remark 2.14]{Q}.
\end{example}

\begin{lemma}[Closed points]\ResultNode{Closed points}\label{gl:closed}
For \emph{any} closed subset \(C\) of a Noetherian quasi-excellent
scheme, \(F\)-finiteness at its positive-characteristic points is
equivalent to that test at closed points of \(X\) belonging to \(C\).
\end{lemma}
\begin{proof}
A point \(x\in C\) of residue characteristic \(p>0\) specializes to a
closed point \(y\) by Noetherianity. It lies in \(C\cap V(p)\).
The local ring \(R=\gO_{X,y}/p\) is quasi-excellent and hence Nagata
(\cite{Stacks}, \stacks{07QU}, \stacks{07QV}). Its residue field is
\(\kappa(y)\). Seydi's theorem in Hashimoto \cite[Corollary 23,
p.~211]{Hashimoto} gives finite Frobenius on \(R\). Localization
and quotient preserve that finiteness, so the prime corresponding
to \(x\) gives it on \(\kappa(x)\). The converse is immediate.
Apply this with \(C=B\) or \(C=H\), the latter closed by
Lemma~\ref{gl:snc}. The argument would not justify testing closed
points of the ambient scheme in an arbitrary nonclosed locus.
\end{proof}
\sectionbreakifneeded
\section{From the closed fibre to the original scheme}\label{gl:back}
We use normalization, descent on a finite thickening, and Noetherian
induction as in \cite[\S\S3--5]{Q}. We give a refinement of the initial
modification. The evaluation ideal of the reduced boundary will allow
us to keep the \emph{ideal itself} equal to one on \(G\). This also
provides a converse with prescribed marks.

\subsection{The residue characteristic zero step}
\begin{proposition}[Keeping the transverse locus]\ResultNode{Keeping the transverse locus}\label{gl:zero}
Let \(S\) be reduced, Noetherian and quasi-excellent over \(\mathbf Q\).
Let \(T\) be the support of an effective Cartier divisor, with strict
crossings off a closed subset \(F\subseteq T\). One blowup with centre
ideal a unit off \(F\) gives a regular scheme on which the reduced
inverse image of \(T\) has strict crossings.
\end{proposition}
\begin{proof}
Temkin's nonembedded desingularization
\cite[Theorem 1.2.1]{TemkinN} gives a sequence of blowups with regular
centres over \(\gSing S\subseteq F\) and regular output \(S_1\).
This first conclusion holds on every reduced finite type
scheme over a quasi-excellent local \(\mathbf Q\)-algebra,
since finite type preserves quasi-excellence
\cite[Tag \stacks{07QU}]{Stacks} and reducedness implies
generic reducedness. No divisor is needed for it. The pullback of the divisor stays
Cartier by Lemma~\ref{gl:calculus}. Consequently each irreducible
component of its support is of codimension one, hence is Cartier on
the regular scheme \(S_1\) by factoriality.

Give these reduced components an arbitrary order. The divisorial
boundary so obtained has strict crossings wherever the pair does,
by Lemma~\ref{gl:snc}. Grouping two components into the single member
\(V(uv)\) at a transverse double point would lose this property:
\(uv\) has zero cotangent class. Finite type permanence of
quasi-excellence (\cite{Stacks}, \stacks{07QU}) and regularity
now permit Temkin's divisorial theorem
\cite[Theorem 1.1.3(i)--(ii)]{TemkinE}. Its centres lie over the
failure locus of this ordered boundary, hence over \(F\), and the
total transform of its sum is strictly monomial. It is this
total transform that has the entire inverse image as support.
In particular on any regular such scheme we may start here
with an arbitrary reduced closed set of pure codimension one.
Its components are Cartier, and with the failure locus as
\(F\) the sequence of regular centres preserves the whole
strict crossings open.
Radicalizing its local equation discards the exponents and retains
every distinct parameter. Apply Lemma~\ref{gl:calculus} to the two
sequences with the common protected open \(S\setminus F\).
\end{proof}

\subsection{One application of the projective problem}
\begin{proposition}[Descent with horizontal indices]\ResultNode{Descent with horizontal indices}\label{gl:descent}
Let \(A\) be quasi-excellent local with maximal ideal \(\mathfrak m\)
and residue field \(k\) of characteristic \(p>0\), \(F\)-finite.
Suppose Problem~\ref{gl:component} can be solved over \(\widehat A\).
Let \(S\) be reduced and projective over \(A\), with nowhere dense
closed fibre \(F\). Suppose \(S\setminus F\) is regular, and
\(D_i=\overline{D_i\setminus F}\) form a crossings family there.
Given also finitely many ideals \(I_j\) equal to one off \(F\), the
same marked conclusion holds on \(S\), without normality or
irreducibility.
\end{proposition}

The ideal of the solution over the completion is determined by a finite
thickening, whereas the horizontal divisors need not be. We shall
descend the ideal by that thickening and identify the divisors by
density. The two arguments meet only on the resulting blowup.

\begin{proof}
Write \(\widehat S=S\times_A\widehat A\) and use hats for pullbacks.
The completion map is faithfully flat with geometrically regular
fibres by quasi-excellence. Lemma~\ref{gl:snc} and its proof give
reducedness of \(\widehat S\), regularity away from \(\widehat F\)
and preservation of the labelled family there. The inverse image
of a closure of a locally closed set is its pulled-back closure
under this flat map. Indeed, any point over that closure has a
generization over the generic point of a component meeting the
dense trace, by going down. Thus every component meets the complement
of \(\widehat F\), and the horizontal marks are still the closures
of their traces.

Let \(q:N=\coprod N_\alpha\to\widehat S\) be the disjoint union
of the normalizations of its reduced irreducible components. It is
finite because complete Noetherian local rings are excellent,
finite type algebras are quasi-excellent and quasi-excellent rings
are Nagata (\cite{Stacks}, \stacks{07QW}, \stacks{07QU},
\stacks{07QV}, \stacks{035S}). This map is an isomorphism on
the regular complement, where the components are disjoint. Since
\(\widehat S\) is reduced the structure sheaf injects into the
direct image. The quotient is coherent and supported over the
closed point. Hence for one integer \(a\ge1\),
\[
     \mathfrak c=\mathfrak m^a\gO_{\widehat S},
       \qquad \mathfrak c q_*\gO_N\subseteq\gO_{\widehat S}.
\]
Indeed take powers killing generators on finitely many affine opens
and use their maximum, increasing to a power of the whole ideal.

Each \(N_\alpha\) is normal integral projective over \(\widehat A\)
by finiteness and composition of projective morphisms
(\cite{Stacks}, \stacks{0B3I}, \stacks{0C4P}), and its closed
fibre is nowhere dense.
Use the closure of the trace of each \(\widehat D_i\) on its regular
complement, retaining the index \(i\) even for a disconnected trace.
Prescribe the pullbacks of \(\widehat I_j\) and of \(\mathfrak c\).
All are units there. The projective solutions give ideals
\(M_\alpha\) on the components. Assemble these as \(M\) on \(N\).
Lemma~\ref{gl:conductor} identifies the disjoint union of their
blowups with the blowup of
\[
                  L=\mathfrak c q_*M\quad\text{on }\widehat S .
\]
It is a unit off \(\widehat F\), each strict transform on each summand
is the closure from the same open. At any point only one summand
contributes to the family.

Choose \(b\) such that \(\mathfrak m^b\gO_{\widehat S}\subseteq L\),
using the cosupport once more. Since
\(\widehat A/\mathfrak m^b\widehat A=A/\mathfrak m^b\), reduction
of \(L\) gives an ideal on \(S\times_A A/\mathfrak m^b\).
Its inverse image \(J\) in \(\gO_S\) extends to \(L\), by equality
modulo the power and containment of the power on both sides.
No approximation of the generators is involved. By flat base change
(\cite{Stacks}, \stacks{0805}) the blowup \(W=\gBl_J S\) pulls
back to the one just constructed.

Over the closed fibre the projection \(\widehat W\to W\) induces an
isomorphism of fibres, so their reduced irreducible components
correspond exactly. For each horizontal index use flatness and going
down again on \(W\). The pullback of its strict transform is the
strict transform already calculated on \(\widehat W\). Surjectivity
and Lemma~\ref{gl:snc} give the required family downstairs. Invertibility
of the \(I_j\gO_W\) descends as well, by flat local descent of
a single regular generator. This proves the assertion.
\end{proof}

In particular, suppose \(F\subseteq T\), with \(T\) nowhere dense and
strict crossings off \(F\). Take as marks just the irreducible
components of \(T\) not contained in \(F\). The resulting family
has union the reduced inverse image of \(T\). Over \(F\) this follows
from the vertical components. Away from \(F\) it is the points
\emph{in the inverse image of \(T\)} that belong to horizontal
members. This restriction is needed in the union argument of
\cite[Proposition 4.5, p.~15]{Q}.

\begin{example}[Both characteristics in one local problem]\ResultNode{Both characteristics in one local problem}\label{gl:split}
Take \(A=\mathbf Z_{(p)}[t]_{(p,t)}/(pt)\). The element \(p+t\)
is a nonzerodivisor cutting out the closed point set-theoretically.
The completion embeds into
\(\mathbf Z_p\times\mathbf F_p[[t]]\) as pairs with the same residue:
write every series uniquely as its constant term plus a series
in \(t\) without constant term with coefficients modulo \(p\).
The product is finite over this subring, normal, with the same total
ring of fractions. The conductor is \(p\mathbf Z_p\times t\mathbf F_p[[t]]\),
since multiplication by either idempotent tests its two residues.
Both extensions are principal on the respective branches. Taking
\(M=\gO_N\) gives the blowup of \((p,t)\). Downstairs its \(p\)-chart
kills \(t\) and its \(t\)-chart kills \(p\), with no overlap. They are
\(\gSpec\mathbf Z_{(p)}\) and \(\gSpec\mathbf F_p[t]_{(t)}\).
Thus the split is on the components, even over a single local ring
(\cite[Example 4.9]{Q}).
\end{example}

\subsection{Keeping the ideal trivial on the good locus}
\begin{theorem}[Globalization with the smaller centre]\ResultNode{Globalization with the smaller centre}\label{gl:global}
Solvability of Problem~\ref{gl:component} for every indicated complete
local ring implies the conclusion of Theorem~\ref{gl:target}
with its full support and invertibility statements. The result is
unconditional if every point of \(H\) has residue characteristic zero.
\end{theorem}

It suffices to improve one entire fibre at a time. Individual choices
at several points need not agree. The proper image of the remaining
failure locus gives a decreasing closed set on the fixed scheme
\(X\), even when the ambient scheme of the induction changes.
\begin{proof}
Begin with the evaluation ideal of \(I_B\). It is a unit on \(G\),
and the extended boundary ideal is invertible by
Lemma~\ref{gl:trace}. Maintain a single blowup \(\pi:X'\to X\)
with ideal a unit on \(G\), with \(I_B\gO_{X'}\) invertible.
The scheme \(X'\) is reduced since its affine blowup charts are
subrings of localizations of reduced rings. The support \(T\)
of the extended boundary is nowhere dense. The set
\[
                   C=\pi\bigl(X'\setminus G(X',T)\bigr)
\]
is closed by Lemma~\ref{gl:snc} and properness, and is contained
in \(H\). Stop when \(C\) is empty.

Choose a generic point \(x\) of a component of \(C\). Pull back
to \(\gSpec A\) with \(A=\gO_{X,x}\), obtaining a reduced projective
scheme \(S\) by localization and flat base change. Its closed fibre
\(F\) lies in the support of the pulled-back Cartier divisor since
\(x\in B\). Every point off \(F\) lies over a proper generization
of \(x\), hence outside \(C\). Localization preserves the local rings and
boundary ideals, hence strict crossings off \(F\). In residue
characteristic zero \(A\) contains \(\mathbf Q\), so use
Proposition~\ref{gl:zero}. Otherwise \(\kappa(x)\) is \(F\)-finite
since \(x\in H\). Use Proposition~\ref{gl:descent} with the horizontal
components as above. In both cases a blowup centred in \(F\)
resolves the local pair.

Extend this ideal to \(X'\) by contraction. On an affine base
neighbourhood \(\gSpec R\) of \(x\) with prime \(P\), contract from
\((R\setminus P)^{-1}D\) to \(D\) on each affine chart
\(\gSpec D\) of \(X'\) there. Kernels commute with localization,
so these ideals glue and localize back to the given one. They
contain a fixed power of \(P\) after extension to \(D\), since the
local ideal contains a power of \(\mathfrak m_A\) on \(S\).
Extend further by closure as in Lemma~\ref{gl:extension}.
The cosupport is contained in \(\pi^{-1}\overline{\{x\}}\).

The next blowup is unchanged away from this closed preimage, and
over \(x\) all points are good by flat base change and the local
ring calculation. The new image is contained in \(C\) and misses
\(x\). Lemma~\ref{gl:calculus} with protected open \(G\) maintains
both ideal conditions. Noetherianity forces termination.
We have \(V(J)\subseteq H\). Conversely, off \(V(J)\) the pair is
unchanged, so it already has strict crossings there. Thus \(V(J)=H\).
\end{proof}

\begin{proposition}[The converse with marks and ideals]\ResultNode{The converse with marks and ideals}\label{gl:reverse}
Assume the global assertion under the residue hypothesis on
all of \(B\), requiring \(V(J)\subseteq B\) and \(J\) invertible
on \(G\). Retain regularity, preservation of \(G\) and strict
crossings of the reduced inverse image. Even without requiring
\(I_B\gO_W\) to be invertible this implies a solution of
Problem~\ref{gl:component}.
\end{proposition}
\begin{proof}
The point of using the assertion twice is to have a regular scheme
when removing fixed horizontal factors. On \(Y\) first blow up
\((\mathfrak m\gO_Y)\prod_j I_j\). All factors are generically
units, hence become invertible on an integral scheme unchanged
off \(Z\). Apply the global assertion with just the inverse image
of \(Z\) as boundary. It contains every singularity, and is nowhere
dense since its ideal comes from an invertible ideal. The resulting
model \(Y_1\) is regular. Throughout, all models are projective over
the excellent ring \(A\) by \cite[Tags \stacks{02NS},
\stacks{0C4P}]{Stacks}. Every closed point lies over the closed
point of \(A\) by properness and has residue field finite over \(k\)
by finite type of the fibre (\cite{Stacks}, \stacks{0478}).
A finite field extension \(l/k\) is \(F\)-finite
since \([l:k^p]<\infty\). Lemma~\ref{gl:closed} with the entire
scheme supplies all residue hypotheses.

Now take on \(Y_1\) the union of the vertical set with the closures
of the original marks. This union is nowhere dense and already
has strict crossings off the vertical set. The second global
assertion gives a blowup with centre ideal invertible there.
Lemma~\ref{gl:extension}(1) on \(Y_1\) permits the same blowup
with ideal equal to one there. Each factor from the first blowup
stays invertible. In the final parameter description of the union,
the vertical set is the support of an invertible ideal and so is a
union of coordinate divisors. Each remaining divisor belongs to
exactly one mark, as one sees at its generic point. If two parameters
\(s,t\) at a point belonged to the same mark, the prime \((s,t)\)
would avoid all the vertical parameters. The mark there would contain
two distinct branches, contrary to its being a single parameter off
\(Z\). Thus the labels form the required family, as in
Lemma~\ref{eq:labels}. Composition with protected open \(Y\setminus Z\)
gives the required single centre.
\end{proof}

The characteristic split in these implications is exhaustive. On
an integral component on which \(p\) vanishes, a projective embedding
over \(A\) factors through projective space over \(A/pA\), without
changing \(Z\) or \(k\). This is the application of
\ref{eq:projective}. On each other component the function field
has characteristic zero because all primes other than \(p\) are
units and \(p\) survives. Here one needs \ref{mx:induct} with its
relative input established. In particular a ring of characteristic
\(p^n\) cannot give the latter case.
\clearpage
\section{Choosing one model before choosing the point}\label{gl:patchsection}
We use the cube argument of \cite[\S8]{V}, in a form which also gives
the shifted induction of \cite[\S4]{F} and the weaker family version
of \cite[\S10]{M}. A finite subcover of good loci gives finitely many
models. Even two such models can disagree everywhere on the overlap.
The extra cube coordinate allows us to interpolate on a level set
and then restrict to the graph of a function. Choosing the level
independent of the preceding ones makes this a finite induction.

\subsection{The exact local operations}
At degree \(i\ge0\) let \(L_i\) be compact Hausdorff, with continuous
projections from higher degrees, compatible under composition.
Let \(\Phi_i\) be continuous nonpositive real functions containing
\(0,-1\) and closed under sums, maxima, positive rational multiples
and pullback. Call them log functions. The intended example is
\(\lambda_I=\log |I|\) for a rational power of an ideal. A level
function is a presented difference \(\psi=\alpha-\beta\), with
\(\alpha,\beta\in\Phi_i\). Such functions form a rational vector
lattice. In particular use
\[
 \max(\alpha-\beta,\gamma-\delta)
      =\max(\alpha+\delta,\gamma+\beta)-(\beta+\delta).
\]
One obtains minima by negating maxima. Each \(L_i\) has coordinates
\(\ell_1,\ldots,\ell_i\in\Phi_i\) compatible with projection.
A level class \([w]\) comprises the points indistinguishable from
\(w\) by all log functions. A saturated set is a compact union of
level classes.

At every degree there is a nonempty set of models, with pullbacks
and a pullback-compatible log function \(\lambda_s\) for each model
\(s\). Write \(s\vdash_z\lambda\) for control at \(z\).
Controlling a difference means controlling both entries. We use
the following rules.
\begin{enumerate}
\item Control implies goodness, meaning control of \(0\). A good
model controls \(-1\), the coordinates and its own function.
\item Controlling a sum is equivalent to controlling both summands.
Positive rational rescaling leaves control unchanged, and control
of both entries gives control of their maximum.
\item If \(t\) controls \(\lambda_s\), it controls everything \(s\)
controls at the point. Control lifts under projection.
\item If \(s\) controls \(\psi,\lambda\) at \(z\) and \(\mu=\lambda\)
throughout the fibre \(\{\psi=\psi(z)\}\), then \(s\) controls
\(\mu\) at \(z\).
\end{enumerate}
Write \(s\sim_z t\) for mutual control of the two model functions.
This relation is transitive on good models and transports control.
We use \emph{near} a set for inclusion in the interior of the
indicated locus in the whole ambient space. Finite intersections,
pullback and transitivity respect this convention.

Use a closed box \(B\subset(-1,0)^i\) with nondegenerate sides, and
let \(Q_i(K,B)\) consist of points over \(K\subseteq L_0\) with
coordinate tuple in \(B\). Its boundary is defined by membership of
the tuple in the ordinary boundary of \(B\). At degree zero these
sets are \(K\) and the empty set. Say \(K\) has \(k\) independent
levels when \(k\) base level functions are constant there with
values independent together with \(1\) over \(\mathbf Q\).
We require the rational dimension of all level values at each
base point to be bounded by one finite \(D\). Thus nonempty \(K\)
have \(k<D\).

\paragraph{Gluing and slicing.}
For a compact \(C\), a level function \(\psi\), and \(x<y\), write
\(C_{\le y}\), \(C_{\ge x}\), \(C_{[x,y]}\) for its indicated parts.
Assume the following operations, in all cube degrees.
\begin{enumerate}
\item If \(s,t\) control \(\psi\) near the first two parts respectively
and are equivalent near the third, one model agrees up to equivalence
near the entire first part with \(s\) and near the entire second
with \(t\).
\item For \(-1<m<0\) on \(C\) with \(m\) a level function, let
\(\Gamma_z\) consist of \emph{all} lifts of \(z\) with new coordinate
\(m(z)\). If \(\Xi\) controls the pullbacks of \(m,\lambda\)
near these slices over \(C\), a single model downstairs controls
\(\lambda\) near \(C\). For two compact subsets \(C_j\subseteq C\)
one may simultaneously prescribe equivalence near \(C_j\) to
\(s_j\), provided \(s_j\) controls \(m\) near \(C_j\) and \(\Xi\)
is equivalent to its pullback near all the slices there.
\end{enumerate}

For clarity these interior forms follow from the pointwise operations
of \cite[Definition 8.3, (P1)--(P2)]{V}. Pointwise gluing is allowed
on any subset. Choose \(x<x_1<y_1<y\). Apply it on the open set
defined by the three implications with antecedents
\(\psi\le y_1,\ \psi\ge x_1,\ x_1\le\psi\le y_1\) and consequents
the respective interior conditions. This open contains \(C\).
The two strict sides give open agreement, and the original overlap
extends it to the required ends. Pointwise slicing supplies one
model satisfying the indicated implications at every eligible point.
The condition that a whole slice be in an open \(N\) is open below:
its complement is the projection of the closed graph condition
intersected with the complement of \(N\), hence compact. This proves
the interior form. It also proves it for finitely many successive
slices defined on the same base when all their presentations are
controlled by the target after every pullback. Indeed eliminate
one coordinate at a time. At an intermediate point over the prescribed
graph the remaining slices are exactly the lifts already tested,
and control of the target restores the next presentation.

\paragraph{Families.}
At one degree take saturated \(C_0,\ldots,C_n\), models \(s_j\)
controlling \(\theta\) near \(C_j\), and numbers \(a'<a\).
Suppose \(C_j\cap\{\theta\le a\}\subseteq C_0\) and
\(s_j\sim s_0\) near that intersection for \(j>0\).
For any \(\lambda\) require models \(t_j\) controlling \(\lambda\)
near their respective sets with
\[
 \begin{split}
 &t_0\ \text{controlling }\lambda_{s_0}\ \text{near } C_0,\\
 &t_0\sim s_0\ \text{near the points of }C_0
                 \text{ where }s_0\text{ controls }\lambda
                 \text{ in the interior},\\
 &t_j\sim t_0\ \text{near }C_j\cap\{\theta\le a'\}\quad(j>0).
 \end{split}
\]
Only the central member has to refine its own input. With \(n=0\)
we can use a constant \(\theta\) and start with any good model
near \(C_0\). This is the weak family assertion of
\cite[Theorem 12.9]{M}. The stronger (P7) of \cite{V} suffices.

\paragraph{Filling one class.}
For \(m\ge1\) and \(w\in K\) require a base log function
\(\Psi_w\), chosen before \(B,\lambda,\Xi\), with the following
property. If \(\Xi\) controls the base functions \(\lambda,\Psi_w\)
near the boundary of \(Q_m([w],B)\), some model controls \(\lambda\)
near the entire box over \([w]\), agreeing with \(\Xi\) up to
equivalence near its boundary. Only degrees \(m\le k-e\) are needed
for \(K\) with \(k\) independent levels, where \(e=0\) or \(1\).

\begin{theorem}[Patching, with a shift]\ResultNode{Patching, with a shift}\label{gl:patch}
Assume the preceding rules and operations. For every saturated
\(K\subseteq L_0\) with \(k\ge e\) independent levels there is an
unrestricted join in degree zero, in the sense specified below.
If each class in \(K\) has a good model nearby, every base log
function \(\lambda\) has one model controlling it near \(K\).
For \(x<y\) and a prescribed \(s\) controlling \(\lambda,\psi\)
near \(K_{\le y}\), this model can be required to be equivalent
to \(s\) near \(K_{\le x}\). For \(e=1\) it suffices to have the
local models at classes with an irrational level.
\end{theorem}

\subsection{From one class to the entire box}
We will extend an entire boundary in dimension \(m\) whenever
\(m\le k-e\). The proof interleaves this assertion with joining
two models in dimension \(m-1\). We record the estimates on the
overlaps since a common level alone would not suffice for gluing.

\paragraph{Three elementary choices.}
For an open \(N\supseteq[w]\) there is a base level function
\(\beta_w<0\) at \(w\) with \(\{\beta_w\le0\}\subseteq N\).
For each point outside \(N\) separate its value from that of \(w\)
by a rational number in some log coordinate. Orient the difference
to be positive at that point and negative at \(w\), and take the
maximum for a finite subcover of the compact complement. Use the
constant \(-1\) if this complement is empty.

For an open neighbourhood of the faces of \(Q=Q_m(K,B)\), compactness
gives \(d>0\) so that points within coordinate distance \(d\) of any
face lie in the neighbourhood. Decrease \(d\) below a quarter of each
side length. Move each endpoint inward by less than \(d/2\) to
rational endpoints \(a_j,b_j\) and put
\[
      \theta=\min_j\{\ell_j-a_j,b_j-\ell_j\},\qquad f=d/2.
\]
It is controlled at every good point. On the faces \(\theta<0\),
the collar \(\theta\le f\) in \(Q\) lies in the desired neighbourhood,
and \(\theta\ge h\) cuts out an inner box with faces \(\theta=h\)
for \(0<h\le f\).

Finally for a controlled level \(\theta\) one can impose a log
test \(\lambda\) only on the high side of a strip \(u<v\).
Take rational \(u<c<v\), and rational \(n>0\) so large that
\(n(v-c)>\max(-\lambda)\). For an empty space all tests are vacuous.
Present \(n(\theta-c)=A-B'\) by rational lattice operations and put
\[
                 \lambda_c=\max(\lambda+A,B').
\]
Below \(u\), control of \(\theta\) gives control of \(\lambda_c\)
by rule 4, since it equals \(B'\) on each such level. Above \(v\),
control of \(\theta,\lambda_c\) gives control of \(\lambda\)
by the same rule applied to \(\lambda+A\). Strict inequalities
preserve interiors. This is the ideal sum used in \cite[Lemma 8.6]{V}.

\paragraph{Extension implies joining.}\label{gl:join}
Write \(E(m,k)\) for extension of any boundary model controlling
\(\lambda\) near the faces to one controlling it near the full box,
equivalent near the faces, for all \(K\) with \(k\) independent
levels. The target \(\lambda\) comes from the base. In a join in
degree \(i\) let \(s,t\) control \(\lambda,\psi\) near the boxes
over \(K_{\le y},K_{\ge x}\) respectively, \(x<y\), with \(s\sim t\)
near the faces over \(K_{[x,y]}\). We seek one model controlling
both tests near the whole box, equivalent to \(s\) below a level
\(x'\) and to \(t\) above \(y'\), where \(x<x'<y'<y\), preserving
the given equivalences on the corresponding faces throughout.
In degree zero there is no compatibility requirement on the input.

Assume \(E(i+1,k+1)\). Choose \(c\in(x,y)\) outside the countable
rational span of \(1\) and the \(k\) fixed levels. On \(K_c=K\cap
\{\psi=c\}\) adjoin an interval \([l,h]\subset(-1,0)\).
On the boundary of the new box glue the two pullbacks across
the middle third of this interval. In that third a boundary point
must lie on an old face, where equivalence holds. Extend with test
\(J=\lambda+\alpha+\beta\) for \(\psi=\alpha-\beta\).
The result \(\Xi\) agrees near the lower face with \(s\), near
the upper face with \(t\), and near all side faces with both.

These are open conditions on compact sets. Thus there is \(d>0\)
with \([c-d,c+d]\subset(x,y)\) such that over \(|\psi-c|\le d\)
the test holds throughout the box, the two agreements hold within
\(d\) of their respective ends, and the side agreements persist.
For instance on the closed failure set for the lower agreement,
\(\max(|\psi-c|,\ell_{i+1}-l)\) has a positive minimum if the
set is nonempty. Choose rationals \(a,b\) strictly inside the two
end bands. Clip a rational affine function of \(\psi\) to \([a,b]\)
so it equals \(a\) on \(\psi\le c-d/2\) and \(b\) on
\(\psi\ge c+d/2\). A rational slope greater than \((b-a)/d\)
leaves a nonempty open interval for the rational intercept.
Control of \(J\) gives control of this function.

Slice over the closed strip of width \(2d\), prescribing \(s\)
on the lower band and on all side faces, and \(t\) on the upper
band. All lifts on those slices qualify. Glue the slice to \(t\)
across \([c+d/2,c+d]\), then to \(s\) across
\([c-d,c-d/2]\). Transitivity gives the required face agreement,
with \(x'=c-d/2,\ y'=c+d/2\).

\paragraph{Local filling and joining imply extension.}
Assume the join in degree \(m\) for \(k\) levels and the stated
filling for one class. Fix a model \(\Xi\) controlling \(\lambda\)
near the boundary of \(Q=Q_m(K,B)\). First make a good model over
each \([w]\) agreeing near its faces with \(\Xi\). Take a collar
of these faces inside the interior good locus of \(\Xi\), and
cut off \(\Psi_w\) between \(f/4\) and \(f/3\). Apply the family
operation with just the central member on that collar and this
cutoff. Its output agrees with \(\Xi\) near the original faces
and controls \(\Psi_w\) near \(\theta=f/2\). Fill the inner box
using target \(\Psi_w\) itself. Glue the result to the collar
model across their common face. Indeed equivalence near the face
persists up to \(f/2+\epsilon<f\) on the inner side by compactness,
giving the required positive width. Call the result \(s_w\).

The projections of the closed failures of goodness in \(Q\)
and of agreement on its faces miss \([w]\). Choose \(\beta_w\)
as above, excluding these projections from its nonpositive side.
Finitely many \(\{\beta_j<b_j\}\), \(b_j=\beta_j(w_j)/2<0\),
cover \(K\). Choose one collar of the entire boundary where \(\Xi\)
controls \(\lambda\) and, for each \(j\), either \(\beta_j>0\) or
\(s_j\sim\Xi\) in the interior. This is possible since these finitely
many open requirements hold on all faces.

Form \(D'\) by adding to \(\lambda\) both log entries of every
\(\beta_j\). Cut off \(D'\) on this new collar between \(f/4\) and
\(f/3\). Apply the weak family operation with central member
\(\Xi\) on the collar, the \(s_j\) on the full boxes over
\(\{\beta_j\le0\}\cap K\), and thresholds \(f/2<f\) for \(\theta\).
All sets are saturated and every input controls the coordinate test.
Each resulting \(t_j\) controls \(D'\) near its inner box and
agrees with \(t_0\) near its inner faces.

Join these inner models by induction on the size of a subcover of
any saturated \(K'\subseteq K\). The empty cover only occurs on the
empty set. Removing index \(j\), the others cover \(K'\cap
\{\beta_j\ge b_j\}\). Join the inductive result to \(t_j\)
across \([b_j,0]\). Both agree near the overlap faces with \(t_0\),
and \(D'\) contains both entries of the separating function.
The resulting model still agrees near every inner face with \(t_0\).
Apply this to \(K\) and glue back to \(t_0\) at \(\theta=f/2\)
using the same positive-width argument. On the outer part \(t_0\)
controls \(\lambda_\Xi\), hence \(\lambda\), and is equivalent to
\(\Xi\) near the original faces by the cutoff. This proves \(E(m,k)\).

\begin{proof}[Conclusion of Theorem~\ref{gl:patch}]\SeparateProof{gl:patch}
For \(k\ge D\) extension is vacuous. Induct downwards on \(k\)
proving \(E(m,k)\) for \(1\le m\le k-e\). In this range
\(E(m+1,k+1)\) gives the join in degree \(m\), which gives
\(E(m,k)\) by the preceding argument. For \(k\ge e\),
\(E(1,k+1)\) now yields the unrestricted join at degree zero.

Choose a finite cover by negative sublevels as before, with
a good model near each closed nonpositive sublevel in \(K\).
This uses only the classes in \(K\), which have an irrational
level if \(e=1\). Add all the separating entries to the target.
Apply the central family operation on each piece. The same finite
induction without faces joins these models. For the relative
conclusion include the two entries of the prescribed \(\psi\)
in the target and join the given model on \(K_{\le y}\) to this
one on \(K_{\ge x}\). Agreement holds near \(K_{\le x}\).
\end{proof}

\subsection{Two ways to fill a single class}

\begin{proposition}[Auxiliary radii]\ResultNode{Auxiliary radii}\label{gl:fill}
Allow finite auxiliary coordinates with ranges \((-N_v,0)\),
\(N_v\) positive integral, and arbitrary finite sets of coordinates
with compatible projections. Suppose pointwise gluing and slicing
hold for those sets, as stated above. The following three operations
suffice for the local filling in Theorem~\ref{gl:patch}.
\begin{enumerate}
\item For a box of dimension \(m\), a nonempty compact subset \(P\)
of its coordinate box over whose tuples and the entire class \([w]\)
a given model \(\Xi\) is good nearby, and a base test \(J\),
one can add finitely many coordinates \(U\), fix their levels
\(c_u\in(-N_u,0)\), and find a model \(W\) controlling \(J\)
on the box over \([w]\) at those levels. Over the tuples in \(P\)
at the same levels it is related to \(t=\Xi|\) by the relation
in the next clause. The symbol \(t|\) denotes pullback.
\item For any set \(C\) of good points of \(t\) where \(t,W\)
are so related, one more variable \(v\), numbers
\(-N_v<h_0<h_1<-1\) and a model \(X\) exist. Over \(C\)
it controls \(\lambda_t\) for \(\ell_v\ge h_0\) and is equivalent
to \(W|\) for \(h_0\le\ell_v\le h_1\). Over \emph{all}
good points of \(t\) it is equivalent to \(t|\) for \(\ell_v\ge-1\).
\item At a set of points where a model controls \(J\) and at
each point controls \(r+1+e\) log functions with independent values,
\(r\) the total number of coordinates, another model controls \(J\)
near the set and agrees with the first wherever it controlled \(J\).
\end{enumerate}
Here control and agreement in the hypotheses and pointwise outputs
of these three clauses need no interior unless specified.
\end{proposition}

The first construction fixes real levels, whereas the slicing
operation only accepts rational lattice expressions. We eliminate
dependent levels exactly. The independent ones pay for the passage
to interiors which permits a rational perturbation. This is the
reason for the shift in \cite[Theorem 4.2]{F}.

\begin{proof}
As \(m\le k-e\), there are \(m+1+e\) base log functions \(\rho_j\)
with independent values at \(w\). Indeed their span contains the
constant and every independent difference. Take \(\Psi_w=\sum\rho_j\)
and \(J=\lambda+\Psi_w\). Given the boundary model let
\(A=Q_m([w],B)\) and \(N\) be the interior of its \(J\)-control
locus. In the collar construction choose a rational
\(0<\epsilon<d/4\), move the endpoints inwards by less than
\(\epsilon\) to rationals, and divide the resulting minimum by
\(\epsilon\), calling it \(F\). Then \(F<1\) on the faces,
and \(A\cap\{F\le3\}\subset N\). The tuples of the coordinate
box with \(F\le3\) form the required nonempty compact \(P\).

Obtain \(U,c,W\) and write \(C_1\) for the part over \(A\) with
\(\ell_U=c\). Apply the second operation on
\(C=C_1\cap\{F\le3\}\). Choose rational \(a\in(h_0,h_1)\) and
slice at
\[
   \ell_v=\max\{a,\min\{-1/2,-1/2+(a+1/2)(F-1)\}\}.
\]
Use target \(\lambda_t\) with comparisons \(t,W\). Every good
model controls this coordinate expression. On \(C\) the slice
controls \(\lambda_t\), hence \(J\), and is equivalent to \(W\)
there for \(F\ge2\). Over \emph{every} lift of
\(O=N\cap\{F<1\}\) it is equivalent to \(t\), since the extra
coordinate is \(-1/2\). Glue to \(W\) across \(2\le F\le3\)
on \(C_1\cup p^{-1}O\), with \(p\) forgetting \(U\).
The result \(Z\) controls \(J\) on \(C_1\) and is equivalent
to \(t\) throughout \(p^{-1}O\).

Extend the independent list \((\rho_j(w))\) to a basis of its
span together with the \(c_u\) by selecting \(c_u\) for
\(u\in U_1\subseteq U\). For a discarded coordinate use the
corresponding rational linear combination of the \(\rho_j\) and
the retained coordinates. At all lifts over \(A\) with
\(\ell_{U_1}=c_{U_1}\) these expressions have exactly the discarded
values. Slice \(Z\) successively at these expressions with test \(J\).
Each is controlled wherever \(J\) is, including on every further
pullback. The result \(Z_1\) controls \(J\) on the indicated lifts
and agrees with the original model over \(O\) wherever all expressions
are in their open ranges. This last locus is open, contains all
the retained lifts of the faces at the fixed levels, and \(Z_1\)
controls \(J\) throughout it.

The independent list now has exactly
\(m+|U_1|+1+e\) entries. Clause 3 gives interior control near the
fixed lifts and preserves agreement on that open face neighbourhood.
Project the compact failure sets over the full box and its faces
to the retained coordinate tuples. Neither contains \(c_{U_1}\).
One rational tuple sufficiently close to it therefore works for
both tests. Slice at that tuple. The closed projection argument
for slices yields interior control throughout \(A\) and interior
equivalence on its boundary. For no retained variables use clause 3
directly. This proves the assertion.
\end{proof}

\begin{proposition}[Interpolation on the mixed tower]\ResultNode{Interpolation on the mixed tower}\label{gl:mixfill}
Instead of auxiliary coordinates, suppose that for each \(w,m\) there
is a base test \(\Psi\) with a fixed model \(s_*\) controlling it
everywhere at degree \(m\). Suppose further that whenever \(t\)
controls \(\Psi\) near a compact \(C\) over \([w]\), one model at the
next degree controls \(\Psi\) near all lifts of \(C\) and is equivalent
to \(t|\) near the lower end and to \(s_*|\) near the upper end.
Precisely, on those lifts the two agreements hold on open strips
\(\ell_{m+1}<\alpha\) and \(\ell_{m+1}>\beta\) with
\(-1<\alpha<\beta<0\). Then gluing, slicing and the central family
operation suffice for local filling in every degree.
\end{proposition}
\begin{proof}
This is the return from the interpolation in \cite[Theorems
13.10--13.11]{M}. Take \(C\) to be a collar \(\theta\le f\)
of the faces where the boundary model \(t\) controls \(\lambda,\Psi\)
nearby. Use rational \(f>0\) sufficiently small. Interpolate there
and choose rationals \(-1<l<\alpha<\beta<h<0\).
On the collar slice at
\[
      \ell_{m+1}=l+(h-l)\min\{1,\max\{0,3\theta/f-1\}\}.
\]
Apply slicing with target \(\Psi\), requiring equivalence to \(t\)
for \(\theta\le f/3\), and to \(s_*\) for \(\theta\ge 2f/3\)
in \(C\). The function is controlled by goodness alone. Glue to
\(s_*\) across \([2f/3,f]\). This gives a good model near the
whole box agreeing near all faces with \(t\). Improve it for
\(\lambda\) by the central family operation on this saturated box.
The agreement persists near the faces since there the preceding
model already controlled \(\lambda\).
\end{proof}

\begin{proposition}[Removing the one-sided comparison]\ResultNode{Removing the one-sided comparison}\label{gl:basejoin}
In degree zero suppose we have gluing, the central family operation,
and a join only when \(t\) controls \(\lambda_s\) near \emph{all}
of \(K_{\ge x}\). Then there is an unrestricted join. The last
conclusions of Theorem~\ref{gl:patch} hold given the local good
models, without any higher degree assumptions.
\end{proposition}
\begin{proof}
For \(\psi=\alpha-\beta\), choose \(x<u_0<u<v<y\).
Apply the cutoff construction to \(\lambda_s\) with level
\(-\psi\) and thresholds \(-v<-u\). The test \(H\) so obtained
is controlled by control of \(\psi\) on \(\psi>v\), and forces
control of \(\lambda_s\) in the presence of \(\psi\) on \(\psi<u\).
Improve \(t\) for \(H\) on \(K_{\ge x}\). The new model controls
\(\lambda_t\), hence both original tests. It agrees with \(t\) near
\(K_{\ge v'}\) for any \(v<v'<y\), and controls \(\lambda_s\)
near \(K_{[x,u_0]}\). On the saturated truncation \(K_{\le u_0}\)
apply the restricted join with endpoints \(x,u_0\). Its entire
upper region there is the strip just tested. Glue the result to
the improved upper model across a closed interval of positive
width in their upper band of agreement. This proves the unrestricted
join. The finite-cover and relative arguments concluding
Theorem~\ref{gl:patch} now apply verbatim.
\end{proof}

For ideal norms the separating test just used has the form
\(sA+B'\), clearing rational denominators and representing constants
by powers of the boundary ideal. On the upper end the norm of \(A\)
itself is smaller than that of \(B'\), so monomial bounds for both
give a bound for the sum by \(sA\subseteq A\). At the lower end
a bound for the sum bounds \(sA\) with the same norm. Control of
the factor \(s\) then follows from the product rule. Thus the
separation argument for \cite[Proposition 10.5]{M} needs no
assumption of agreement on an unbounded collection of thinner strips.

\clearpage
\routegroup{Valuation charts and a single variable}
\section{When a flow moves the Gauss point}\label{gl:flow}

In rank one the local uniformization argument uses a formal
translation in a function field. At the limiting radius it fixes
every value. Above that radius a coefficient violates the same
estimate. Can one then exhibit a function on the larger closed
disc whose value changes? The answer affects which ring may be
used to construct a divisor. We first give the argument for
algebraic translations, including those of \cite[\S8.8(iv)]{LU}.
We then separate the two possible obstructions by examples.

\subsection{One algebra for successive translations}

For a complete nonarchimedean field \(C\) write \(B_R(C)\) for
the completion of \(C[T_1,\ldots,T_n]\) in the maximum coefficient
norm with real weights \(R_i>0\). Thus membership means
\(|a_I|R^I\to0\) as \(|I|\to\infty\). The last exponent in lexicographic
order realizing the maximum for a nonzero series is additive
under products. At the sum of two such exponents only one pair
can contribute the full product norm, and at larger exponents
none can. In particular the norm is multiplicative and a unit
has strictly dominant constant coefficient. The converse follows
by geometric inversion. Write \(W_R=\bigcup_{\lambda>1}B_{\lambda R}(C)\)
for the overconvergent ring.

\begin{lemma}[Arbitrary weights]\ResultNode{Arbitrary weights}\label{gl:dagger}
An element of \(B_R(C)\) algebraic over \(\operatorname{Frac}W_R\)
belongs to \(W_R\). In particular this holds for a root of an
overconvergent polynomial in one unknown whose derivative at the
root differs from a nonzero scalar by less than its absolute value.
\end{lemma}
\begin{proof}
We reduce to the ordinary disc without rounding the weights.
Complete \(C(U_1,\ldots,U_n)\) in the Gauss norm of weights \(R_i\),
obtaining \(D\). The substitution \(T_i=U_i Z\) is injective, and
the coefficient of \(Z^j\) has absolute value
\(\max_{|I|=j}|a_I|R^I\). Consequently a gain by a factor
\(\lambda\) in the radius of \(Z\) detects exactly the desired gain
in all coordinates. Clearing denominators leaves a nonzero equation
over \(W_1(D)\). If the valuation on \(D\) is trivial, restricted
series at one are polynomials. Otherwise multiply the root by a
small nonzero scalar so that its norm is at most one, and change the
polynomial accordingly. It belongs to the dagger algebra in \(Z\)
and the unknown, as it has finite degree in the latter.
Bosch's approximation theorem in \cite[Proposition 1.13, p.~8]{GK}
applies with one disc variable, one unknown and zero ideal, since
the supremum is bounded by the Gauss norm. It gives roots in
\(W_1(D)\) arbitrarily close in \(B_1(D)\). There are only finitely
many possible roots in this domain, so the given root is among
them. Undo the scaling. In the derivative criterion the inequality
just guarantees a nonzero equation.
\end{proof}

Let \(K/k\) be a finitely generated field extension equipped with
a real nonarchimedean absolute value, \(C=\widehat K\), and let
\(\theta_T\colon K\to K[[T]]\) be a \(k\)-homomorphism with
\(\theta_0=1_K\) as an operator. Denote the coefficient of \(T^j\)
by \(\theta_j\). In a word of such operators the next one acts
on coefficients, using its own variable. Scalar radii refer to
all variables at once.

\begin{proposition}[Common model]\ResultNode{Common model}\label{gl:models}
Fix \(\Lambda>0\) and finitely many such maps. Assume each image of
each field element is restricted at \(\Lambda\), and for each map
some transcendence basis has images algebraic over \(K(T)\).
Given a finite subset of \(K\) there is a finitely generated
\(k\)-subalgebra \(A\) containing it, of fraction field \(K\), stable
under all coefficients. For every \(N\) a radius
\(\Lambda_N>\Lambda\) works for restriction on all of \(A\)
for all words of length at most \(N\). For one exactly iterative
map the radius can be independent of length.
\end{proposition}
\begin{proof}
For \(g\ne0\), restriction on \(g^{-1}\) makes the image of \(g\)
a unit. Thus the norm equals \(|g|\) and
\[
                |\theta_j(g)|\Lambda^j< |g|\qquad(j>0).       \tag{F1}
\]
On appending a letter, the row with old multi-index \(I\)
has weighted norm \(|a_I|\Lambda^{|I|}\). Only finitely many
rows can exceed a prescribed threshold and each of those tends
to zero in its new variable. This proves restriction by induction.
For algebraicity, extend from the basis by applying the injective
map to an algebraic equation. At the next step do this to the
coefficients of a cleared relation in the old variables. The
new coefficients are algebraic in the added variable, so transitivity
and Lemma~\ref{gl:dagger} prove overconvergence for every word on
every element separately.

Here is how to make the model stable even for a singular equation
at zero. Since \(K[T]\) is of finite type over a field, it is
a G-ring. The generic fibre \(K((T))\) of completion at \((T)\)
is therefore geometrically regular over \(K(T)\), hence separable
\cite[Tags \stacks{07PX}, \stacks{07GH}, \stacks{0322}]{Stacks}.
In particular every algebraic \(z\in K[[T]]\) is separable over \(K(T)\).

Start with the prescribed list augmented by field generators.
For the image \(z\) of each generator under each map choose
\(P(T,Z)\in K[T,Z]\) annihilating it with
\(e=\operatorname{ord}_T P_Z(T,z)<\infty\).
Choose \(m>e\), and let \(b\) consist of the terms of \(z\)
of degree less than \(m\). Then
\[
              T^{-m-e}P(T,b+T^m V)\in K[T,V]
\]
reduces to a linear polynomial with nonzero slope modulo \(T\).
Indeed the derivative order persists at \(b\), terms of degree
at least two before division have order at least \(2m\), and
evaluation at \(V=(z-b)/T^m\) bounds the constant term. Localize
the original generated ring at a single product of denominators
for these finitely many new polynomials, their inverse slopes
and the truncations. Recursion on degree now solves for all
coefficients inside that localization. The inverted product has
unit constant image there, so its inverse is stable too.
This proves the assertion for \(A\). Take the minimum of finitely
many improved radii for its generators and the prescribed words.
Polynomial evaluation then works on all of \(A\). For exact iteration,
\(\theta_S\theta_T=\theta_{S+T}\), substitution of the sum of
variables is contractive at equal radii.
\end{proof}

This strengthens the construction in \cite[Proposition 7.3]{LU}.
In particular a map polynomial on a separating basis and restricted
on the field has the required bounded double coefficients at one
larger radius on a stable model. That radius is available after
including any finite list before localization. For subsequent
localization at \(b\ne0\), a word \(\Phi\) restricted on \(A\)
at \(r\) extends there to \(A[1/b]\) exactly if
\(\|\Phi(b)/b-1\|_r<1\). For bounded series the criterion is
\(\le1\), by geometric recursion in one direction and by the strict
test at every smaller radius in the other.
For an arbitrary multiplicative set apply the test to each
denominator separately at the same radius. There need be no
common margin in the strict inequality.

Even a single restricted series may have no larger radius.
For \(|\pi|=1/2\), the terms of
\(\sum_{\ell\ge1}\pi^{\lfloor\sqrt{\ell}\rfloor}T^\ell\)
tend to zero on the unit disc, whereas at radius \(r>1\)
the square indices give norms \(r^{n^2}/2^n\). The algebraicity
in Proposition~\ref{gl:models} is what rules this out.

\subsection{A witness which survives every enlargement}

The sharpness assumption of \cite[Definition 7.1]{LU} is
\[
 \forall L>\Lambda\quad\exists\,g\ne0,\ j>0
                  \quad |\theta_j(g)|L^j\ge |g|.              \tag{F3}
\]
It is unchanged on restricting the search to \(A\).
Indeed, if the opposite strict inequalities hold there for a fixed
\(L\), write \(g=a/b\) and solve in degree \(j\) for
\(b\theta_j(g)\) from \(\theta(b)\theta(g)=\theta(a)\).
By induction every other term after weighting has norm below
\(|a|\). The same proof at \(\Lambda\) propagates any common bound
\(c\le1\) for the normalized positive coefficients, so the supremum
on \(A\) equals that on \(K\). Likewise the best constant in
\[
 \|\theta_S\theta_T(g)-\theta_{S+T}(g)\|_\Lambda\le c|g|          \tag{F2}
\]
is unchanged. The two maps \(U,V\) have norm \(|g|\) there.
Subtract the two fractions and use
\[
 (U(g)-V(g))U(b)V(b)
       =(U(a)-V(a))V(b)-V(a)(U(b)-V(b)).
\]

\begin{theorem}[Polynomial detection of motion]\ResultNode{Polynomial detection of motion}\label{gl:motion}
For a map as in Proposition~\ref{gl:models} suppose either that a
transcendence basis \(\tau\) has polynomial image, or that
iteration is exact. If (F3) holds, then at every \(r>\Lambda\)
there exists \(b\ne0\) with
\[
                 \theta_T(b)\in K[T],\qquad
                 \|\theta_T(b)\|_r>|b|.
\]
In the first case \(b\) can be taken in \(k[\tau]\). In the second,
independently of (F3),
\(K\) is finite separable over a field generated over \(k\)
by finitely many elements with polynomial images.
\end{theorem}
\begin{proof}
For the second assertion put \(P=\theta_T^{-1}(K[T])\).
Compare the descent of invariant ideals with a trivial second
factor in \cite[Proposition 3.3, p.~6]{Maur}. Here the variable
\(T\) itself moves. We use the leading term to control this action.
For \(g\in K\) let
\(Q(T,Y)\) be a primitive irreducible equation of \(\theta_T(g)\),
with leading coefficient one for lexicographic order comparing
\(T\) first. Apply \(\theta_S\) to its coefficients and translate
\(T\) by \(-S\). Exact iteration gives
\[
                  (\theta_S Q)(T-S,\theta_T(g))=0.
\]
Every coefficient of positive \(S\)-degree in
\((\theta_S Q)(T-S,Y)\) is divisible by \(Q\) in \(K[T,Y]\)
by primitivity. Its monomials are strictly below the leading
monomial of \(Q\), so it is zero. Setting \(T=S\) now yields
\(\theta_S(Q(0,Y))=Q(S,Y)\). Thus \(Q(0,Y)\in P[Y]\)
retains its degree in \(Y\), has root \(g\), and its derivative
there is nonzero because its image is \(Q_Y(S,\theta_S(g))\).
Here separability was proved in Proposition~\ref{gl:models}.
Taking the coefficients for finitely many generators gives the
required list \(E\). In fact for \(M=\operatorname{Frac}P\)
we have
\[
             [M(g):M]=[K(T,\theta_T(g)):K(T)].
\]
Specialization gave one inequality and applying \(\theta_T\)
to a minimal equation over \(M\) gives the reverse.

In the first case take \(E=\tau\). In either case select
\(\Lambda<s<\min(\Lambda_1,r)\). By (F3) on \(A\), some
\(g\in A\setminus\{0\}\) has nonunit image at \(s\). Clear an
equation of least degree for \(g\) over \(k(E)\) to get
\(\sum a_i g^i=0\) with \(a_i\in k[E]\), \(a_0\ne0\).
In \(B_s(C)\) the polynomial \(\theta_T(a_0)\) is divisible by
the nonunit \(\theta_T(g)\). Some positive term therefore reaches
\(|a_0|\) at \(s\) and strictly exceeds it at \(r\).
Take \(b=a_0\).
\end{proof}

At \(\Lambda\), (F1) and restriction force every bounded evaluation
on the disc to preserve the values on \(K\). For the polynomial
Taylor increments of \cite[\S8.8(iv)]{LU} Theorem~\ref{gl:motion}
supplies a changed value on the convergence ring for every larger
Gauss point, as soon as the flow axioms have been obtained. In
the intermediate construction of \cite[Proposition 7.4]{LU}, one
can use (F3) on \(A\) directly at a radius strictly between
\(\Lambda\) and the chosen enlarged radius. No argument here
provides a gain in radius on the entire field.

\begin{corollary}[Distance to the constants]\ResultNode{Distance to the constants}\label{gl:constdistance}
In Proposition~\ref{gl:models} suppose the map is nontrivial
and exactly iterative. Let \(C_0\) be its field of constants.
There is a generator \(w\) of the polynomial-image ring
\(P=C_0[w]\) such that \(\theta_T(w)=w+D(T)\) with \(D\)
an additive polynomial over \(C_0\). In a valued algebraic
closure of \(K\) one has
\[
    \mathrm{(F3)}\quad\Longleftrightarrow\quad
    \|D\|_\Lambda=\inf_{a\in\overline{C_0}}|w-a|.
\]
When equality holds the infimum is not attained.
\end{corollary}
\begin{proof}
The descent of the equations in Theorem~\ref{gl:motion}
preceded the use of (F3). Hence \(P\ne C_0\), since
elements algebraic over the constants have constant image
by factorization of their equations. Now \(K\) is finitely
generated over \(C_0\supset k\). Miyanishi's theorem
\cite[\S I, pp.~412--413]{glMiy} gives the polynomial
ring assertion. More precisely take \(w\) of least positive
image degree, by Miyanishi and Nakai
\cite[Appendix, theorem and proof, pp.~15--16]{glMiyN}.
Indeed iteration preserves \(P\) coefficientwise, so the
higher derivation on this domain is locally finite, and
the nonzero constant to be inverted is already a unit.
Every positive coefficient of \(\theta_T(w)\) has smaller
image degree by iteration, hence is constant. Iteration
now gives additivity.

Factoring \(f(w)\ne0\) over \(\overline{C_0}\) shows that
\(\theta_T(f(w))\) is a unit at radius \(r\) exactly when
\(|w-a|>\|D\|_r\) at every root \(a\). At \(\Lambda\)
apply this to the minimal polynomial of each \(a\).
Conversely (F3) supplies a polynomial witness at every
larger radius by Theorem~\ref{gl:motion}. Some root then
has distance at most \(\|D\|_r\). Continuity gives equality.
If equality is given, strict increase of \(\|D\|_r\)
supplies an \(a\) strictly closer than that norm at each
larger radius. Its minimal polynomial gives (F3).
\end{proof}

\begin{example}[Three translations with the same limiting radius]\ResultNode{Three translations with the same limiting radius}\label{gl:limits}
Nested discs give three translations that distinguish the
endpoint conditions. Give \(L=\mathbb F_p(x,z)\)
the Gauss valuation with \(|x|=e^{-1}\), \(|z|=e^{-\sqrt2}\).
Extend it to \(\overline L\) by domination of the valuation ring
(\cite[Tag \stacks{00IA}]{Stacks}). The restriction is unchanged
since the inverse of each excluded element lies in the maximal
ideal. The extension still has real values since a minimal equation
forces two terms to tie and hence a positive power of each value
to lie in the original group.

Enumerate \(\overline L=\{a_1,a_2,\ldots\}\). Choose monomials
\(u_j\in L\) with radii \(r_j=|u_j|>1\) decreasing strictly to one,
using density of \(\mathbb Z+\sqrt2\mathbb Z\). Starting at \(b_1=0\),
choose \(b_{j+1}\) from \(b_j,b_j+u_j\) at distance at least \(r_j\)
from \(a_j\). Every later shift is smaller. The eventual absolute
value of \(f(b_j)\), for \(f\in\overline L(Y)^\times\), exists and
is positive by factoring into linear terms. These eventual values
give an absolute value on \(\overline L(y)\), \(y\) transcendental,
with \(|y-a|>1\) for every \(a\in\overline L\) and
\(1<|y-b_j|\le r_j\). Restrict to \(K=L(y)\).

Fix \(L\) and translate \(y\) by a restricted \(D(h)\) of norm one
on the unit disc with zero constant and linear coefficient one.
Every linear factor changes by strictly less than its absolute value,
so products and inverses give restriction and (F1). On \(d_j=y-b_j\)
the normalized linear coefficients tend to one, giving (F3).

\emph{No uniform gain on the field.} For \(D=h\), inversion of
\(d_j+h\) gives weighted terms \(|d_j|^{-1}(r/|d_j|)^m\).
At \(r=|d_j|\) these are bounded and fail to decay. Every larger
radius precludes boundedness.
More precisely, on a localization of \(L[y]\) at a multiplicative
set of nonzero polynomials, restriction holds at \(r\) exactly
when every root \(a\) of every denominator satisfies
\(|y-a|>r\), by the linear factor test above. Thus a common
\(r>1\) exists precisely when the infimum of these distances
exceeds one, with empty infimum \(+\infty\).

\emph{Algebraicity with approximate iteration.} For
\(D=h/(1-xh)\) the defect in additivity has norm at most \(|x|\)
on the unit bidisc, as all linear terms cancel. On each linear
factor the quotient of the two images differs from one by at most
\(|x|/|y-a|\), also after inversion. Multiplication proves (F2)
with \(c=|x|<1\). At \(r=|x|^{-2}\), however, the convergence
ring is just \(L\). Every nonconstant rational function has a pole.
A pole at infinity pulls back to \(1/x\), and one at \(a\) to
\[
              \frac{a-y}{1+x(a-y)}
               =x^{-1}\left(1-\frac{1}{x(a+x^{-1}-y)}\right).
\]
Both have absolute value less than \(r\). Evaluation of a reduced
polynomial identity at this pole in the completed extension would
give a common zero of numerator and denominator. For \(1<r<|x|^{-2}\)
choose \(d=d_j\) with
\(|d|<\min(r,|x|^{-1},|x|^{-2}/r)\).
The image of \(d/(d+x^{-1})\) is
\[
                 \frac{d+(1-xd)h}{d+x^{-1}-xdh}.
\]
The denominator is a unit on this disc and the numerator norm
has increased to \(r\). This proves the precise cutoff.

\emph{Exact iteration without algebraicity.} Put
\[
 D=h+S(xh),\qquad S(T)=\sum_{n\ge1}T^{p^{n!}}.
\]
The series is additive. If \(1<r<|x|^{-1}\), its sum with \(h\)
is restricted with norm \(r\). Thus any \(d_j\) with \(|d_j|<r\)
has image of strictly larger norm.
At \(r=|x|^{-1}\) convergence of the image
of any nonconstant \(f\in L(y)\) would yield a nonzero equation
for \(S(T)\), with coefficients in \(B_1(\widehat K)\).
Indeed put \(T=xh\), clear the denominator in the equation for
\(f(y+T/x+S(T))\) and leave the final summand indeterminate.
The equation is nonzero by nonconstancy of \(f\). Divide by a scalar
coefficient attaining the largest norm. Coefficientwise reduction
is legitimate in the formal series ring since \(S\) is integral.
The restricted coefficients reduce to polynomials and at least
one is nonzero. But a nonzero residue polynomial \(Q(T,Z)\)
cannot vanish on this series. For its truncation \(S_n\) through
\(n\), \(Q(T,S_n)\) would be divisible by \(T^{p^{(n+1)!}}\)
and of degree at most \(\deg_T Q+(\deg_Z Q)p^{n!}\).
This would give infinitely many distinct roots in a rational
function field. Thus again the convergence ring is \(L\) at the
endpoint and above. This disproves the unrestricted interpretation
of (F3) on p.~32 of \cite{LU}.
\end{example}

\subsection{Gauss points on both sides of an equation}

The other use of Gauss points is to move a choice across a finite
correspondence. Division with real weights gives the Gauss point test
in both directions. Call \(x\) Gauss over \(C\) at \(R\)
if every polynomial takes its weighted norm there. By completion
the equality then holds for all restricted series.

\begin{theorem}[Finite substitution]\ResultNode{Finite substitution}\label{gl:fibre}
Let \(A=B_R(C)\) have variables \(X_i\), and \(B=B_S(C)\)
variables \(Y_i\), where \(S_i=R_i^{d_i}\), \(d_i\ge1\).
For a common multiplicative monomial well-order suppose
\[
 H_i=X_i^{d_i}+L_i+E_i,\qquad
 \|L_i\|_R\le S_i,\qquad \|E_i\|_R<S_i,
\]
where \(L_i\) is a polynomial supported strictly below \(X_i^{d_i}\)
and \(E_i\in A\). Substitution \(Y=H\) makes \(A\) finite free,
with the isometric expansion
\[
 \left\|\sum_{0\le a_i<d_i}X^a b_a(H)\right\|_R
                         =\max_a R^a\|b_a\|_S .
\]
Each closed polydisc fibre over a point of the target in a complete
algebraically closed extension is nonempty of length \(\prod_i d_i\).
For a point \(x\) of the source in any complete extension,
\(x\) is Gauss exactly when \(H(x)\) is Gauss. The degree on completed
fraction fields is \(\prod_i d_i\).
\end{theorem}
\begin{proof}
Omit \(E\) first. The images of \(X^aY^b\) have distinct monic
leading terms \(X^{a+db}\) exhausting the monomials. This proves
linear independence over \(C\) on polynomials. By well-founded
induction one can lift each \(X^\nu\) at cost at most \(R^\nu\):
subtract the image with this leading term and lift the lower terms,
each of weight at most \(R^\nu\). The operator and its inverse are
thus contractions and complete to isometries. Restoring the error
changes the operator by at most
\(\delta=\max_i\|E_i\|_R/S_i<1\), by telescoping the factors in
each monomial and extending continuously. Composition with the old
inverse gives the identity plus a strict contraction. Its geometric
inverse proves surjectivity, and the strict inequality preserves all
norms. The empty list gives the identity.

The proof persists over any complete extension. At a point \(y\)
the evaluation kernel in the target algebra is generated by \(Y_i-y_i\).
Telescoping a monomial difference gives quotients of norm at most
the monomial weight divided by \(S_i\), so the identity passes to
limits. The fibre over an algebraically closed field therefore has
vector space dimension \(\prod_i d_i\) and all residues equal to that
field. The finite basis expression shows continuity of specialization
and of each residue map. Applying a continuity bound to \(X_i^m\)
and taking roots bounds the coordinates by \(R_i\). Density identifies
the maps with point evaluations.

A Gauss source gives a Gauss target by the norm formula. In the
other direction invert all nonzero elements of \(B\). This leaves
a finite dimensional domain over \(\operatorname{Frac}B\), thus a
field, and evaluation is still contractive since all denominator
norms are attained. Applying this also to each inverse gives equality.
Clearing denominators extends the norm formula to the fraction
fields and completing the finite sum proves the degree.
\end{proof}

\begin{corollary}[Joint correspondence]\ResultNode{Joint correspondence}\label{gl:joint}
On two polydiscs of equal dimension take as many equations
\(H(v,z)=0\) as the dimension of one disc. Suppose
\((H,z)\) and \((v,H)\) each meet Theorem~\ref{gl:fibre},
allowing separate invertible linear combinations of the equations
and separate monomial orders. At any solution in a complete extension,
\(v\) is Gauss over the ground field exactly when \(z\) is.
\end{corollary}
\begin{proof}
In the restricted algebra modulo the equations, use the quotient
norm. Both free expansions persist with their exact norms. In fact
setting the target equation coordinates to zero is contractive on
the coefficients, and the resulting coefficients lift isometrically
by ignoring those coordinates. Suppose \(z\) Gauss. Invert nonzero
series in \(z\), dividing norms by the denominator norms as justified
by the expansion over \(z\). Evaluation remains contractive. For a
nonzero series \(f\) in \(v\), the expansion over \(v\) shows that
multiplication by \(f\) scales every norm by \(\|f\|\). This equality
persists after localization. Thus multiplication is injective on a
finite dimensional vector space over the fraction field in \(z\),
hence bijective. Its inverse sends one to an element of norm
\(1/\|f\|\). Evaluation forces equality on \(f\). Interchanging the
two blocks proves the converse without assuming the correspondence
reduced or irreducible.
\end{proof}

The error bound in Theorem~\ref{gl:fibre} is coordinate by coordinate.
At \(R=(1,2)\) and \(d_i=1\), taking \(L_i=0\) and \(E=(-X_1,0)\)
kills the first coordinate despite the error being smaller than
the largest radius. The argument transports Gauss norms on existing
solutions. A prescription of residue action on a lift needs its
own existence proof.
\clearpage
\section{Returning a valuation chart to its original field}\label{eq:uniform}

The methods are Frobenius expansion, approximation in two directions
and Kuhlmann's generalized stability theorem. We isolate the role of
the ground in the induction of \cite[\S\S11--15]{F}.
Already for \(k=\mathbb F_p(s)\) and \(L=k(x,y)\) at the prime
\(\pi=y^p-s\) a coefficient field of the completion cannot contain
\(k\). It would have to contain a \(p\)-th root of \(s\), whereas
\(y-s^{1/p}\) would have value of order \(1/p\) in a discretely
valued field of group \(\mathbb Z\). The field
\(\mathbb F_p(x,y)\) works, moving \(s\) to \(y^p\).
It is the completed local ring of a chart that will carry the data
back across such changes of ground.

\subsection{Two topologies and one finite bound}

All absolute values in this section are real and nonarchimedean.
Write \(\widehat L\) for the completion of a valued field \(L\),
\(k_v\) for its residue field and \(\Gamma\) for \(|L^\times|\).
Here \(L\) has characteristic \(p>0\) and
\(d_p(L)=\log_p[L:L^p]<\infty\). We say \(L\) is \emph{thick}
if its finite linearly independent families over \(L^p\) remain
independent over \(\widehat L^p\).

\begin{proposition}[Thickness]\ResultNode{Thickness}\label{eq:thick}
The following are equivalent.
\begin{enumerate}
\item \(L\) is thick.
\item \(d_p(\widehat L)=d_p(L)\).
\item For a \(p\)-basis \(t\) of \(L\) there is \(c>0\) such that
\[
       \left|\sum_{I<p} t^I a_I^p\right|\ge c\max_I |a_I|^p .
\]
Here \(I<p\) means that each exponent is below \(p\).
\item Every absolute derivation \(L\to L\) is bounded.
\end{enumerate}
In this case the estimate holds for every such basis and, in
place of its monomials, for any given independent family over
\(L^p\). A valuation invariant under an \'etale ball as in
\S\ref{eq:orbit} is thick, and the ball condition passes to
every finite Gauss extension by independent variables of arbitrary
positive radii. Thickness descends along a purely transcendental
extension of finite transcendence degree.
\end{proposition}

\begin{proof}
The closed field \(\widehat L^p\) is the closure of \(L^p\) since
\(|a^p-b^p|=|a-b|^p\). On every finite-dimensional span over
this complete field, Conrad's norm comparison
\cite[Theorem 5.5, p.~9]{glAbs} gives completeness and bounded
coordinates in any basis. Thus the span is closed and the monomials
\(t^I\) span the completion by density. Counting gives the first
equivalence. Bounded coordinates give the third condition, and
the same inequality on the completion by continuity gives the
converse.

Every derivation is a linear combination of the basis derivatives
\(\partial_i\) by the expansion in \(t\). These derivatives are
bounded by the third condition. Conversely \(t_i\partial_i\) acts
on \(t^I L^p\) by \(I_i\). The product over \(i\) of
\(1-(t_i\partial_i-J_i)^{p-1}\) projects onto the component \(J\),
giving the estimate. First coefficients of a ball of radius \(r\)
bound the basis derivatives up to fixed nonzero factors. For a
Gauss extension append the multiplicative substitutions
\(z_i\mapsto z_i(1+Y_i)\). On a polynomial \(\sum a_I z^I\)
each combined coefficient times the corresponding power of
\(\min(1,r)\) is bounded by \(\max_I|a_I z^I|\) by the binomial
formula. For inverses divide by the constant coefficient and
invert the resulting series geometrically. Finally a \(p\)-basis
of a subfield extends to a basis of a purely transcendental
extension by adjoining the variables, so restrict the estimate.
\end{proof}

\begin{lemma}[The estimate on a centred ring]\ResultNode{The estimate on a centred ring}\label{eq:small}
Suppose \(L\) thick, \(R\subset L\) bounded by one,
\(\mathfrak m=R\cap\{|f|<1\}\), \(R=R^p[t]\) for a \(p\)-basis
\(t\subset R\) of \(L\). Then for each \(N\) there exists
\(\varepsilon_N>0\) with
\[
              f\in R,\quad |f|<\varepsilon_N
                        \ \Longrightarrow\ f\in\mathfrak m^N .
\]
If \(\mathfrak m\) is finitely generated, the adic completion is
the closure of \(R\) in \(\widehat L\).
\end{lemma}
\begin{proof}
Take \(\varepsilon_1=1\) and
\(\varepsilon_{N+1}=\min(\varepsilon_N,c\varepsilon_N^p)\).
Under the latter bound each root \(a_I\in R\) in the expansion
has norm below \(\varepsilon_N\), hence belongs to \(\mathfrak m^N\)
by induction. Now \(pN\ge N+1\).
Conversely, for finitely many generators let \(\rho<1\) bound
their norms. The norm on \(\mathfrak m^N\) is at most \(\rho^N\).
The two notions of Cauchy sequence and of null sequence therefore
agree.
\end{proof}

As a test take \(L=\mathbb F_p(x,y)\), \(y=f(x)\) in
\(\mathbb F_p((x))\), for a series in \(x\mathbb F_p[[x]]\)
transcendental over the countable rational function field. The
completion has \(p\)-degree one in logarithmic notation, the
original field two. Subtraction of arbitrarily long truncations
from \(y\) gives arbitrarily small elements outside \((x,y)^2\)
in the local ring at the origin. This is the obstruction excluded
by \cite[Example 6.4 and Lemma 6.6]{F}.

\subsection{The local assertion}\label{eq:lu}

Let \(L/k\) be finitely generated over an \(F\)-finite field,
\(|k^\times|=1\). Write
\[
 n=\operatorname{trdeg}_k L,\quad r=\dim_{\mathbb Q}
        (\Gamma\otimes_{\mathbb Z}\mathbb Q),\quad
 s=\operatorname{trdeg}_k k_v,\quad c=n-r-s .
\]
Choose elements with rationally independent values and units
lifting algebraically independent residues. Since \(k\) is trivially
valued, Kuhlmann's Lemma~2.5 \cite[(2.1), p.~5]{eqK} gives the
Gauss norm on the combined tuple. Thus it is algebraically independent
and \(c\ge0\). We call \(c\) the corank.
An affine model \(A\) is a finitely generated
\(k\)-subalgebra of \(L\) of fraction field \(L\), bounded by one.
Write \(R_A\) for its localization at the prime of elements of
norm below one. A chart is a regular local ring \(R=R_B\) of
this form, with regular parameters \(x_1,\ldots,x_r,y_1,\ldots,y_c\),
independent values of the \(x_i\), and \(k_v\) algebraic over
\(\kappa(R)\). A monomial is a unit times \(x^\alpha\),
\(\alpha\in\mathbb Z^r\).

\paragraph{Monomial chart uniformization.}
For every affine model \(A\) and finite \(\Psi\subset L^\times\)
seek a chart
\[
                R=R_{A[a_1/b,\ldots,a_q/b]},\qquad a_i,b\in A
\]
in which \(b\) and all of \(\Psi\) are monomials, and
\(\psi\in R\) if \(\psi\in\Psi,\ |\psi|\le1\). This is the
conclusion of \cite[Theorem 1.5]{F} for thick fields. It will
be proved below for corank zero. We give the reduction for higher
corank with the additional inputs called out separately.

For a regular \(R_A\) the parameters and lifts of a \(p\)-basis
of \(\kappa(R_A)\) form a \(p\)-basis of the ring and field.
Indeed they generate modulo the maximal ideal over \(p\)-th
powers, and together with these generate modulo every power of
the maximal ideal by successive approximation. Finiteness over
Frobenius gives equality by Nakayama. The number is
\(d_p(k)+n=d_p(L)\) by the dimension formula and by counting
exponents on adjoining a transcendence basis (finite extensions
preserve \(p\)-degree). This proves independence.
Consequently for thick \(L\) the closure is a complete regular
local ring \(S\) by Lemma~\ref{eq:small}, with the same parameters
and residue field. Its parameters together with \emph{any} lifts
of a residue \(p\)-basis form a \(p\)-basis of \(S\). For instance,
use the coefficient field with prescribed lifts from
Lemma~\ref{eq:basis} and group formal monomials modulo \(p\).
The formal power series description follows by generation of the
maximal ideal, completeness and equality of dimensions
\cite[Lemma 10.160.2 and Remark 10.160.9]{Stacks}.

\begin{lemma}[Adaptation]\ResultNode{Adaptation}\label{eq:adapt}
Whenever monomial chart uniformization holds, the chart can also
be required to have monomial denominators over \(A\) for every
element, and each \(\psi\in\Psi\) can be made adapted. That is,
when \(|\psi|<1\), every exponent is positive. One can also require
the inverse to have this property for \(|\psi|>1\).
This conclusion applies to every thick field image for which
uniformization holds over its image ground.
\end{lemma}

\begin{proof}
First every element \(g/h\) of the chart with \(g,h\) in its
affine algebra and \(|h|=1\) has denominator \(b^N h\) in \(A\)
for large \(N\), a monomial. Write \(w_i=-\log|x_i|\).
Take a small full rational simplicial cone containing \(w\) in
its interior, whose nonzero rays satisfy strict positivity of
all coordinates and of the forms \(\alpha\) from the indicated
positive orders. This is possible by taking a small simplex in
a transverse hyperplane and approximating its vertices by
rational points. Refine to a regular cone still containing \(w\).
Indeed for primitive rays of index greater than one choose a
nonzero lattice point of their half-open parallelepiped and
insert its primitive ray. The cones obtained by replacing each
ray of positive coefficient in turn cover the old cone and
have strictly smaller index by the determinant formula.
The vector \(w\) lies on no rational hyperplane, so at each
step lies in the interior of a full cone.

For rays \(v_j\) now forming a lattice basis let \(m_j\) be
the dual basis, \(z_j=x^{m_j}\). Then \(|z_j|<1\) and
\(x^\alpha=\prod z_j^{\langle\alpha,v_j\rangle}\).
The local ring of \(R[z]\) at the centre has the same residue
field, maximal ideal generated by \(z,y\), and the same dimension
by the dimension formula. This gives the desired chart.
The new denominators can be chosen monomial since each
\(x_i\) and its inverse have such denominators (invert the
numerator after writing \(x_i\) over \(A\)), and a denominator
of a unit of norm one has a monomial numerator. These finitely
many fractions can be put over one denominator. For a field
image the ground changes to its image as well. If the absolute
value on this ground is nontrivial there is no bounded model.
If it is trivial on the whole field take the field itself.
\end{proof}

\subsection{Comparison through an adic series ring}

For a domain \(A\) containing a \(p\)-basis \(\tau\) of its
field, a conductor will mean \(j\ne0\) in \(A\) with
\(j^p A\subseteq A^p[\tau]\). A finite type algebra over an
\(F\)-finite field has such a \(j\), by clearing denominators
for a finite generating set as an \(A^p\)-module. It remains
a conductor after localization by writing \(a/b=ab^{p-1}/b^p\).
On adjoining fractions \(a_i/b_i\) use \(j\prod b_i\), by
reducing their exponents modulo \(p\) first.

\begin{lemma}[Correction by Frobenius]\ResultNode{Correction by Frobenius}\label{eq:conduct}
Let \(C\) be complete and separated for a regular element \(\zeta\)
in characteristic \(p\). Let \(g:A\to C/\zeta^M\) with \(M\ge3pm\)
and \(m\ge1\). Fix lifts \(t\) of \(g(\tau)\) and suppose a lift of
\(g(j)\) divides \(\zeta^m\). Then \(g\) lifts modulo
\(\zeta^{M-pm}\) to a map \(A\to C\) sending \(\tau\) to \(t\).
\end{lemma}

\begin{proof}
For a set map \(f:A\to C\) inducing a homomorphism modulo
\(\zeta^a\), \(a\ge M\), with \(f(\tau)=t\), put \(J=f(j)\).
Initially every lift \(J\) divides \(\zeta^m\), since changes
by multiples of \(\zeta^{m+1}\) multiply such a divisor by a unit.
The assignment
\[
       \sum_{I<p}\tau^I b_I^p\ \longmapsto\
                  \sum_{I<p} t^I f(b_I)^p \pmod{\zeta^{pa}}
\]
is a homomorphism on \(A^p[\tau]\). Indeed Frobenius raises
precision by the factor \(p\) and the relations for \(\tau_i^p\)
hold. Denote the image of \(j^p b\) by \(E(b)\). It agrees with
\(J^p f(b)\) modulo \(\zeta^a\). Divide a lift of \(E(b)\) by
\(J^p\) to obtain \(f_1(b)\equiv f(b)\bmod\zeta^{a-pm}\),
using exact lifts at \(\tau,1\). The identities for addition
and \(E(b)E(b')=J^p E(bb')\) show that \(f_1\) is a homomorphism
modulo \(\zeta^{pa-2pm}\). Here we cancel only divisors of powers
of the regular element \(\zeta\). This exponent exceeds \(a\),
and \(f_1(j)\) is still associated to \(J\). Iterate and take limits.
\end{proof}

Work in a common complete valued field with two function fields
\(L_i/k_i\) as above. A direction from \(k_1\) to \(L_2\) consists
of an affine model \(D\) of the latter and a map
\(k_1\to\kappa(R_D)\) such that all lifts \(b\in R_D\) of all
images of \(a\in k_1\) satisfy \(|a-b|\le\rho<1\) uniformly.
It suffices to have one lift per element with this bound,
as the finitely generated maximal ideal has norm bounded away from
one. The property persists in every larger affine model.
For an affine model \(B\) and \(0<|\zeta|<1,\ \zeta\in B\), write
\[
      C(B,\zeta)=
      \left\{\sum_{i\ge0}b_i\zeta^i:\ b_i\in R_B\right\}
                     \subseteq\widehat{\operatorname{Frac}B}.
\]
This local ring is complete for \(\zeta\) by regrouping series.
Norm-one elements are units by geometric inversion.

\begin{proposition}[Approximation in one direction]\ResultNode{Approximation in one direction}\label{eq:direction}
Suppose \(L_1\subseteq\widehat L_2\), with a direction as above,
and let \(\tau\subset L_2\) be a \(p\)-basis of \(L_1\) bounded
by one. Fix models \(A\supset\tau\) of \(L_1\),
\(B\supset D\cup\tau\) of \(L_2\), and \(\zeta\in B\) as above.
After enlarging \(B\) finitely, \(A\subseteq C(B,\zeta)\). Each
of finitely many prescribed nonzero elements of \(A\) can be
required to be associated there to an element of \(B\).
\end{proposition}

\begin{proof}
First approximate the inclusion of \(k_1\) uniformly within any
\(\eta<1\), \(\eta>0\). Adjoin approximants within \(\eta\)
in \(L_2\) to the members of a \(p\)-basis of \(k_1\), obtaining
\(B_0\). For generators \(d_i\) of its centre prime, adjoin
\(d_i^h/\zeta\) for one sufficiently large \(h\) to keep these
bounded, obtaining \(B_1\). The ideal \(N=(\zeta,d_i)\) of
\(C(B_1,\zeta)\) defines the same topology as \(\zeta\).
The direction gives a map \(k_1\to C(B_1,\zeta)/N\), since the
centre prime of \(D\) is killed. The approximants lift the
prescribed basis images, since their differences from lifts in
\(R_D\) have norm below one in \(R_{B_0}\). Lemma~\ref{eq:basis}
lifts the map with these basis values. Its distance \(E\) from
the inclusion, the supremum over the ground, is strictly less than
one by the direction and the norm bound on \(N\). Expanding in
the basis gives \(E\le\max(\eta,E^p)\), hence \(E\le\eta\).

Choose a conductor \(j\) of \(A\), \(m\ge1\) with
\(|\zeta|^m<|j|\), \(M=3pm\) and \(\eta=|\zeta|^{M+1}\).
Present \(A\) by generators including \(\tau\), and finitely
many relations. Substitute the preceding map on coefficients
and approximants within \(\eta\) in \(L_2\) on generators,
fixing \(\tau\). Adjoin these approximants to \(B_1\). On every
polynomial this changes evaluation by at most \(\eta\).
In the series ring, truncate each relation value as
\(b+\zeta^M d\), \(b\) from the centred local ring. Adjoin
\(b/\zeta^M\), of norm at most one, to the affine model.
Similarly truncate the evaluated representative of \(j\) as
\(b'+\zeta^{m+1}d'\), and adjoin \(\zeta^m/b'\) since
\(|b'|=|j|\). Thus we have a homomorphism modulo \(\zeta^M\)
and a lift of the conductor associated to \(b'\).
Lemma~\ref{eq:conduct} gives a homomorphism \(\Phi\) into
the series ring fixing \(\tau\), with uniform error
\(E\le|\zeta|^{2pm}\) on \(A\). Expanding \(j^p a\) in
\(\tau\) shows
\[
                   |j|^p E\le E^p .
\]
Indeed the error on \(j^p a\) and that on \(j^p\) are at most
\(E^p\). Since \(E^{p-1}<|j|^p\), \(\Phi\) is the inclusion.
Lastly for a prescribed \(a\) write \(a=b+\zeta^h d\) with
\(|\zeta|^h<|a|\) and \(b\in R_B\). Adjoin \(\zeta^h/b\) and
\(b\), so the ratio \(a/b\) is a unit. This handles the finite list.
\end{proof}

\subsection{Recovering the local ring}

Here is the algebraic step of \cite[Lemma 11.7]{F}. It recovers
a finite type model even though the completed ring need have no
specified algebraization over the original ground.

\begin{lemma}[Two conductors]\ResultNode{Two conductors}\label{eq:two}
Let \(L/k\) be thick with \(A,\Psi\) as in \S\ref{eq:lu}.
Suppose \(S\subseteq\widehat L\) is complete regular local,
bounded by one, centred for the valuation, with \(F\)-finite
residue field over which \(k_v\) is algebraic. Let \(A_0\supset A\)
be an affine model inside \(S\), such that
\begin{enumerate}
\item \(R_{A_0}\) surjects onto \(\kappa(S)\), and \(A_0\)
contains parameters \(x,y\) of \(S\) with \(r\) independent
values of \(x\), and lifts \(W\) of a residue \(p\)-basis.
\item Each element of \(A_0\) admits a denominator in \(A\)
monomial in \(S\) for \(x\). Each \(\psi\) is monomial in \(S\),
with \(\psi\in A_0\) for \(|\psi|\le1\).
\item \(A_0\) contains a \(p\)-basis \(\tau\) of \(L\).
There are \(J\in A_0\), \(H\in S\), both nonzero and monomial
in \(S\), with \(J^p A_0\subseteq A_0^p[\tau]\) and
\(H^pS\subseteq S^p[\tau]\).
\end{enumerate}
Then \(R=L\cap S\) gives the required chart for \(A,\Psi\)
and \(\widehat R=S\).
\end{lemma}

\begin{proof}
Write \(t=(x,y,W)\). This is a \(p\)-basis of \(S\) by the
power series description. The monomials \(\tau^I\) are independent
over \(\operatorname{Frac}(S)^p\) by thickness, and span the
fraction field over its powers by \(H\). Write
\[
       \tau^I=\sum_K t^K C_{IK}^p,\qquad
       J^p t^K=\sum_I\tau^I E_{KI}^p .
\]
Thus \(C\) over \(S\) and \(E\) over \(A_0\) are square with
\(EC=J\,1\). The analogous expansion with \(H\) shows
\(\det C\) divides a power of \(H\). Factoriality makes
\(\det C,\det E\) monomial. Now \(\beta=J\det E\) is a
monomial conductor of \(A_0\) for \(t\), since
\((\det E)C=J\operatorname{adj}(E)\) has entries in \(A_0\).

Take the finite \(A_0\)-module
\(Q=S\cap\beta^{-3}A_0\) and put \(A'=A_0[Q]\).
For \(f=\sum t^I a_I^p\in Q\), \(a_I\in S\), we have
\(\beta^{2p}f\in A_0\). Hence
\(\beta^{3p}f\in A_0^p[t]\), so \(\beta^3a_I\in A_0\)
by uniqueness. Thus \(Q\subseteq A'^p[t]\) and \(A'=A'^p[t]\).
The centre local ring \(R'\) has the same equality. For an element
in its maximal ideal, expansion in \(t\) followed by reduction in
\(\kappa(S)\) shows the coefficients on the \(W\)-monomials
alone have roots in the maximal ideal. Nakayama gives generation
by \(x,y\). Their number equals \(\dim R'\) by the dimension formula
and the equality of residue fields, since
\(\#t=d_p(L)\). Thus \(R'\) is regular and the completions agree
by comparing associated graded polynomial rings. Faithful flatness
gives \(R'=L\cap S\) by contraction of principal ideals. This
also descends every unit factor of a monomial from \(L\).
Every element of \(Q\) has a denominator of the required form
since \(\beta\) and the numerator admit such denominators in
\(A\). Indeed, if \(d\beta\in A\) with monomial \(d\in A\),
use \((d\beta)^3\) times a monomial denominator of the numerator.
Combining denominators for a finite generating list proves the
claim.
\end{proof}

\begin{theorem}[Moving the ground]\ResultNode{Moving the ground}\label{eq:move}
Suppose \(L_i/k_i\) have the same completion, a common
\(p\)-basis \(\tau\) bounded by one, and directions in both senses.
If one is thick, both are thick and monomial chart uniformization
for either implies it for the other.
\end{theorem}

\begin{proof}
Thickness follows from Proposition~\ref{eq:thick}.
Use uniformization for \(L_2\) to treat \(A,\Psi\) for \(L_1\).
The trivial valuation gives only the field, so suppose \(r>0\).
The common completion has the same value group and residue field
as either field by approximation to relative error below one.

Take initial models on both sides containing \(\tau\) and the
direction models. On the first include \(A\), the bounded members
of \(\Psi\) and \(z_1,\ldots,z_r\) of independent norms below one,
and put \(\zeta_1=\prod z_j\). On the second include a nonzero
\(\zeta_2\) of norm below one. Denote the second model by \(B\).
Apply Proposition~\ref{eq:direction} to enlarge the first to \(A_1\)
with \(B\subseteq C(A_1,\zeta_1)\). Choose a conductor \(j_1\)
of \(A_1\) for \(\tau\), and a common denominator \(d_1\in A\)
for algebra generators of \(A_1\). Form the list
\[
     j_1,\quad d_1,\quad z_j,\quad
       \text{numerators and denominators in \(A\) of the \(\psi\)} .
\]
Apply that proposition in reverse to enlarge \(B\) to \(B_1\)
with \(A_1\subseteq C(B_1,\zeta_2)\) and every entry associated
there to a member of \(B_1\).

Uniformize \(B_1\) for those members, a conductor \(j_2\) of
\(B_1\) and a denominator \(d_2\in B\) for its generators.
Write \(R'\) for the resulting chart, \(x',y'\) its parameters,
\(b\in B_1\) its monomial denominator for \(q\) adjoined fractions.
Its closure \(S\) contains \(C(B_1,\zeta_2)\), so \(A_1\)
lies in \(S\) and the displayed list is monomial there.
The conductor \(H=j_2 b^q\) of \(R'\) works also on \(S\)
since the coefficient roots for Cauchy sequences are Cauchy by
Proposition~\ref{eq:thick}. Each \(x_i'\) divides \(\zeta_1\)
in \(S\). Indeed the monomials \(z_j\) have nonnegative exponents
by primality of the parameters, and their exponent matrix has
full rank by independence.

Each affine generator of the chart over \(k_2\) can be written
\(u/v\) with \(u,v\in B\) and \(v\) monomial in \(S\), by clearing
\(b\) and \(d_2\). Choose \(a\) with all \(v\mid\zeta_1^a\).
Both entries lie in \(C(A_1,\zeta_1)\subseteq S\). Approximate
each modulo \(\zeta_1^{2a+2}S\) by \(u_0,v_0\in R_{A_1}\).
Then \(v_0\) is associated to \(v\) and
\[
                    u/v-u_0/v_0\in\zeta_1^2 S .
\]
Adjoin these quotients \(u_0/v_0\) to \(A_1\).
The centred local ring now approximates all of \(R'\) modulo
\(\zeta_1^2 S\), since the assertion holds for \(k_2\subseteq B\)
and passes to inverses of elements of norm one. Adjoin such
approximants \(x,y,W\) to \(x',y'\) and the residue basis lifts,
obtaining \(A_0\). These are parameters and residue basis lifts
in \(S\), with \(x_i/x_i'\in1+\mathfrak m_S\).
All new fractions have monomial denominators over \(A_1\)
by clearing localized denominators of norm one, hence over \(A\)
by clearing powers of \(d_1\). Multiplying \(j_1\) by their
denominators in \(A_1\) gives the required \(J\).
The residue surjection follows from the same approximation, so
Lemma~\ref{eq:two} applies.
\end{proof}

\subsection{A normalized ground and the case of corank zero}

Call a triple \(k,L,v\) \emph{normalized} if there are a
\(p\)-basis \((u,u')\) of \(k\) and a \(p\)-basis
\((u,W,x',u',t')\) of \(L\) such that \(u,W\) have norm one,
their residues form a \(p\)-basis of \(k_v\), the residues of
\(W\) are algebraically independent over \(k\), and \(|x'_i|\)
form a basis of \(\Gamma/\Gamma^p\) over \(\mathbb F_p\).
Here the norm and residue conditions on \(u\) are actual restrictions,
as the example at the beginning of the section shows.

\begin{lemma}[A dense finitely generated field]\ResultNode{A dense finitely generated field}\label{eq:dense}
Let \(k'\subseteq\widehat L\) be trivially valued, with an
embedding \(\iota:k\to k'\) moving every element by at most
\(\rho<1\). Let \(K_0=k'(t_0)\subseteq\widehat L\) for a finite
list \(t_0\), and suppose a \(p\)-basis \(\tau\) of \(L\) lies
in \(\widehat K_0\). Then some finite separable extension of
\(K_0\) in \(\widehat L\) is dense in \(\widehat L\).
\end{lemma}

\begin{proof}
This is a Frobenius contraction \cite[Prop.~13.3]{F}. Take a
finite type \(k\)-algebra with field \(L\) containing \(\tau\)
and invert a conductor. With algebra generators \(h\) including
a \(p\)-basis \(\sigma\) of \(k\), write
\[
                   h_i=\sum_{I<p}\tau^I P_{iI}(h)^p .
\]
For a coefficient \(a\in k\), write \(a=\sum\sigma^I a_I^p\).
In the variables corresponding to \(\sigma\) use polynomials
\(E_0(a)=\iota(a)\) and
\(E_{b+1}(a)=\sum X_\sigma^I E_b(a_I)^p\).
Their coefficients have norm at most one and
\(|E_b(a)(\sigma)-a|\le\rho^{p^b}\).

In the right hand sides replace coefficients of \(P\) by these
polynomials, and \(\tau^I\) by elements of \(K_0\) within
\(\eta<1\), obtaining a polynomial map \(\Phi\) over \(K_0\).
Let \(B=\max(1,|h_i|)\), \(D=\max\deg P_{iI}\),
\(U=\max(1,|\tau^I|)\), ignoring zero polynomials.
On a closed ball of radius \(a_0<1\) about \(h\) the modified
\(P\)'s are \(B^D\)-Lipschitz for the maximum norm, independently
of \(b\), since \(X_\sigma\) stays in the unit ball. Hence
\[
 \begin{aligned}
 |\Phi(X)-\Phi(Y)|&\le U B^{Dp}|X-Y|^p,\\
 |\Phi(h)-h|&\le B^{Dp}\max(\eta,U\rho^{p^{b+1}}).
 \end{aligned}
\]
Choose \(a_0\) with \(U B^{Dp}a_0^{p-1}<1/2\), then \(b\)
large and \(\eta\) small so the last bound is below \(a_0\).
Iteration is Cauchy and gives a fixed point \(Y\) in this ball.
The Jacobian of \(X-\Phi(X)\) is the identity, so the finitely
generated extension \(K_0(Y)/K_0\) has zero differentials and
is finite separable \cite[Tag \stacks{090W}]{Stacks}.

For all larger truncation orders repeat with \(\tau^I\) themselves
as coefficients and start at \(Y\). The iterates stay in the
closure of \(K_0(Y)\) and the fixed points tend to \(h\) by
the second bound with \(\eta=0\). This closure contains \(\sigma\),
hence all of \(k\) by the polynomials \(E_b\), and finally \(L\).
\end{proof}

\begin{theorem}[Absorbing the residual transcendence]\ResultNode{Absorbing the residual transcendence}\label{eq:normalize}
For nontrivially valued thick \(L/k\) there is a change of ground
as in Theorem~\ref{eq:move} to a normalized \(L'/k'\) with \(W\)
empty, of transcendence degree \(n-s\), the same \(r,c\) and
residue transcendence degree zero.
\end{theorem}

\begin{proof}
Take units \(u\) lifting a \(p\)-basis of \(k_v\) and \(x'\)
of norms below one representing a basis of \(\Gamma/\Gamma^p\).
Apply Kuhlmann's valuation independence lemma
\cite[Lemma 6.12, pp.~143--144]{frK} to \(L/L^p\). The \(u^I\)
have independent residues over \(k_v^p\), and the \((x')^J\)
represent distinct cosets modulo \(\Gamma^p\). Thus for finite
sublists and exponents below \(p\),
\[
       \left|\sum u^I(x')^J b_{IJ}^p\right|
                   =\max_{I,J}|(x')^J|\, |b_{IJ}|^p .
\]
This gives \(p\)-independence, bounding the combined length
by \(d_p(L)\). Also \(\#x'\le r\) since a primitive
integral relation among the values would reduce to a nontrivial
relation modulo \(p\).

In \(k_v\) choose a finitely generated subfield \(k_1\) over \(k\)
containing \(\bar u\) and a transcendence basis over \(k\).
Enlarge it to all of \(k_v\) if the latter is finitely generated.
It is the residue field of \(R_D\) for a bounded finite type
\(k\)-algebra \(D\subset L\), by lifting generators.
Complete \(\bar u\) to a \(p\)-basis \((\bar u,\bar u')\) of \(k_1\).
Take \(0<|\pi|<1\) in \(\Gamma\) bounding the maximal ideal of
\(R_D\), with \(\pi\in L\). We may perturb lifts of the added
entries from \(R_D\) within \(|\pi|\) in \(L\) so
\((u,x',u')\) is \(p\)-independent. Indeed at each choice
the previous list has length less than
\(d_p(k)+s+\#x'\le d_p(L)\). The proper subfield generated over
\(L^p\) cannot contain a whole ball, since its differences and
quotients would give \(L\). Complete the tuple by bounded entries
\(t'\) to a \(p\)-basis \(\tau\).

The map \(R_D\to\widehat L^\circ/\pi\), with \(\widehat L^\circ\)
the closed unit ball, factors through \(k_1\).
Lemma~\ref{eq:basis} lifts the resulting map to \(\widehat L^\circ\)
with basis values \(u,u'\). Its image field \(k'\) has trivial
norm, and the lifted inclusion of \(k\) moves every element by
at most \(|\pi|\). Conversely the inverse map to \(k_1\) gives
a direction back into \(L\) after enlarging \(D\) to an affine
model.

Use Lemma~\ref{eq:dense} for \(K_0=k'(x',t')\) and let \(L'\)
be the resulting finite extension. Thickness makes \(\tau\)
\(p\)-independent in \(L'\). Its length is
\[
      d_p(k')+\#x'+\#t'=d_p(k)+n\ \ge\ d_p(L').
\]
Equality follows. Thus \(\tau\) is a common \(p\)-basis and
\(\operatorname{trdeg}_{k'}L'=n-s\). The new ground has
residue \(k_1\), over which \(k_v\) is algebraic. All requested
properties follow, the two directions being given by the lifted
inclusion and the inverse just constructed.
\end{proof}

\begin{theorem}[Corank zero]\ResultNode{Corank zero}\label{eq:zero}
If \(n=r+s\), then \(L\) is thick and has monomial chart
uniformization over \(k\), without a separability condition on
the residue extension.
\end{theorem}

\begin{proof}
The trivial case was dealt with in Lemma~\ref{eq:adapt}.
Otherwise \(L/k\) is a valued function field without transcendence
defect over a trivially valued ground. Kuhlmann's corollary
\cite[Corollary 2.6, p.~6]{eqK} gives finite generation of
\(k_v/k\) and of \(\Gamma\), hence the latter is free of rank
\(r\) by torsion freeness. Choose \(|x'|\) a basis of the whole group, below one,
and \(u\) as above. The displayed maximum formula in the proof
of Theorem~\ref{eq:normalize} applies to \(d_p(k)+s+r\) entries.
This proves thickness and supplies a \(p\)-basis.

In that theorem we can therefore use \(k_1=k_v\), \(u',t'\)
empty. The field \(K_0=k'(x')\) already has the value group
and residue field of \(\widehat L\). In fact it is dense.
The extension \(K_0/k'\) is without transcendence defect and
the trivially valued ground is defectless. Kuhlmann's generalized
stability theorem \cite[Theorems 1.1 and 2.14]{eqK} gives
defectlessness of \(K_0\) and its henselization \(K_0^h\),
taken in \(\widehat K_0\), which is henselian by completeness.
The finite extension \(L'K_0^h/K_0^h\) inside \(\widehat L\)
has unchanged value group and residue field. The unique
extended valuation therefore has ramification and residue indices
one. Defectlessness forces the degree to be one.
Thus \(\widehat K_0=\widehat L\).

It suffices by Theorem~\ref{eq:move} to uniformize \(K_0/k'\).
For each rational function in the independent variables \(x'\)
factor its largest terms from numerator and denominator. This
leaves quotients of Laurent polynomials of the form one plus
terms of norm below one. Do this for the generators of the given
affine model, the given functions and numerators and denominators
in that model representing each \(x_i'\). Use the cone argument
of Lemma~\ref{eq:adapt} with the exponents of the smaller terms
and of all leading monomial ratios of norm below one. In the
resulting variables \(z\), \(k'[z]_{(z)}\) contains the model
and has the required monomials. Each \(z_j\) is a Laurent monomial
in the \(x'_i\), so is obtained from the original affine model by
fractions with monomial denominators, as required.
\end{proof}

In particular a discrete nontrivial valuation here is thick exactly
in corank zero \cite[Lemma 11.2]{F}. Indeed
\(d_p(k_v)\le d_p(k)+s\) by testing finite independent lists in
finite subextensions over a transcendence basis. In the completion
a uniformizer \(\pi\) together with unit lifts \(u\) of a residue
\(p\)-basis is a \(p\)-basis. For independence, in a sum of
\(\pi^a u^I b_{aI}^p\) with \(0\le a,I_j<p\), all terms of
lowest order \(n_0\) have the same \(a\), and division by
\(\pi^{n_0}\) leaves a nonzero combination of the independent
residue monomials over \(k_v^p\). For spanning, at order
\(a+pm\) expand the first
residue in this basis, lift its coefficient roots \(c_I\), and
subtract \(\sum_I\pi^a u^I(\pi^m c_I)^p\). The order increases
strictly, so if the process continues the successive contributions
to each coefficient root converge in sum. Thus thickness gives
\(d_p(k)+n=1+d_p(k_v)\), whence \(n\le1+s\).

\subsection{Best constants and almost orthogonal bases}

We need a basis whose loss is arbitrarily close to one in
Proposition~\ref{eq:thick}. The successive distances below determine the optimal
constant. Let \(L^p\subseteq E\subseteq L\), and let \(z_1,\ldots,z_h\)
be a finite \(p\)-basis of \(L/E\). Set \(E_i=E(z_1,\ldots,z_i)\)
and \(d_i=\inf_{a\in E_{i-1}}|z_i-a|\). Let \(C_z\) be the
largest operator norm of the term projections over \(E\) in
the \(z\)-monomials of exponents below \(p\). Put
\[
 D_j=z_j\partial_j^z,\qquad
 \Delta_z=\sup_{a\in(L^\times)^h}
             \left|\det(D_j(a_i)/a_i)_{i,j}\right|.
\]
Here all derivatives kill \(E\).

\begin{lemma}[Distance under a small degree extension]\ResultNode{Distance under a small degree extension}\label{eq:trace}
Let \(z\notin E\) with \(z^p\in E\), and let \(\alpha\) have
degree below \(p\) over \(E\) in a valued extension. Then
\(|z-\alpha|\ge d=\operatorname{dist}(z,E)\), strictly if
the distance is unattained.
\end{lemma}
\begin{proof}
If \(d=0\), \(z\ne\alpha\) by degree. Otherwise complete \(E\)
in the common completion. Over \(\widehat E\) the degree of
\(\alpha\) is still below \(p\) and thus separable.
Conjugation preserves distance to the unique root \(z\) by
uniqueness of the absolute value over the complete field.
The average of the conjugates belongs to \(\widehat E\) and
has distance at most \(|z-\alpha|\) from \(z\), since the
degree has norm one. Approximate the average by an element of
\(E\) with error strictly below \(d\). This proves both assertions.
\end{proof}

By the relative change of coordinates
(Theorem~\ref{gl:jac}, p.~\pageref{gl:jac}) one has
\[
              C_z^{1/(p-1)}=\Delta_z=\prod_i |z_i|/d_i
\]
with infinite values allowed and attainment precisely when
all distances are attained. For finite \(C_z\) there exist
\(p\)-bases \(u\) with \(C_u\) arbitrarily close to one.
Indeed replace \(z_i\) by \(z_i-a_i\) with \(a_i\in E_{i-1}\)
approaching the infimum. The successive fields and distances
do not change.

\begin{corollary}[Higher powers]\ResultNode{Higher powers}\label{eq:fpow}
For \(E=L^p,\ q=p^a,\ a\ge1\), the largest norm of term
projections in \(z\) over \(L^q\) is
\[
      |z^{\mathbf m}|\|\partial^{[\mathbf m]}\|
                =\Delta_z^{q-1}=C_z^{1+p+\cdots+p^{a-1}},
                   \qquad \mathbf m=(q-1,\ldots,q-1).
\]
Here \(\partial^{[I]}\) extracts the coefficient of \(T^I\)
under \(z\mapsto z+T\).
\end{corollary}
\begin{proof}
Modulo \((T_1^q,\ldots,T_h^q)\) all \(q\)-th powers are fixed,
so the indicated operator extracts the top coefficient.
All term norms again coincide. Expanding one digit at a time
bounds them by the right hand side, the next bound being raised
to the \(p\)-th power at every step. Conversely let \(P_z\)
extract the \(p\)-th root of the top coefficient for \(q=p\).
Then \(P_z^a\) extracts the \(q\)-th root for \(q=p^a\), by
successively removing the lowest digit. The change formula of Theorem~\ref{gl:jac} gives
\(P_z=J P_u J^{-1}\) for a second basis \(u\) with Jacobian \(J\),
where the outer factors act by multiplication. Apply the iterated
identity to \(J u^{\mathbf m}\). The ratio of the top term norm
to the input norm is \((|J|\prod|z_i/u_i|)^{q-1}\).
Take the supremum.
\end{proof}

\begin{corollary}[Counting the distances]\ResultNode{Counting the distances}\label{eq:defect}
Write \(e,f\) for the value group index and residue degree
of \(L/E\), and \(m=[\widehat L:\widehat E]\).
The numbers of attained, positive unattained and zero distances
in any ordered basis are respectively
\[
               \log_p(ef),\qquad\log_p(m/(ef)),\qquad
               \log_p([L:E]/m).
\]
For \(E=L^p\) and \(L/k\) as in \S\ref{eq:lu}, the suprema in
Theorem~\ref{gl:jac} are attained exactly in corank zero.
\end{corollary}
\begin{proof}
In each degree \(p\) step the two indices are powers of \(p\)
by exponent one, and their product is at most \(p\) by
Kuhlmann's coset and residue test
\cite[Lemmas 6.12--6.13]{frK}. At equality the coset representatives
times lifts of a residue basis give an orthogonal basis, which
we can choose to include one.
Projection onto that entry attains the distance. If both indices
are one, every remainder after a subtraction from the smaller
field admits a further strict improvement by matching its value
and then its residue. The completed step has degree one for zero
distance and \(p\) otherwise, since the span of the powers of
the added element is closed over the complete smaller field.
Multiply the three degree formulas. In the function field case
the criterion \(ef=[L:L^p]\) is precisely Datta and Smith
\cite[Theorem 1.1, p.~1004]{eqDS}, applicable since \(L\)
is finitely generated over the \(F\)-finite \(k\) and the valuation
is trivial on \(k\).
\end{proof}

\subsection{Positive corank and the one-variable input}

The preceding comparison reduces the remaining local question
to a construction in one variable and a construction of a lower
dimensional field. Here are their precise requirements.

\begin{question}[The absolute polynomial family \(\mathrm{PF}_F\)]\ResultNode{The absolute polynomial family PF over F}\label{eq:pff}
For normalized, nontrivially valued, thick \(L/k\) of positive
corank seek \(\Lambda>0\) and a ring homomorphism
\(\theta:L\to L[[T]]\), \(\theta(f)=\sum\theta_i(f)T^i\),
with constant term the identity and polynomial images on some
\(p\)-basis, such that for \(\gamma<1\) independent of \(f,i,j\),
\[
 \begin{aligned}
 |\theta_i(f)|\Lambda^i&<|f| &&(f\ne0,\ i>0),\\
 |\theta_i(f)|\Lambda^i&\longrightarrow0 &&(i\to\infty),\\
 \left|\theta_i\theta_j(f)-\binom{i+j}{i}\theta_{i+j}(f)\right|
               \Lambda^{i+j}&\le\gamma|f| &&(i,j\ge0).
 \end{aligned}
\]
At each \(\Lambda'>\Lambda\) the first strict inequality must
fail for some \(f\ne0,\ i>0\). This is
\cite[\S7.2]{F}. The homomorphism may move the ground.
\end{question}

\paragraph{Slice for a flow.}\label{eq:flowslice}
Given such a flow, obtain a trivially valued \(k''\subseteq\widehat L\),
an isomorphism \(k\to k''\) moving all elements by at most one
fixed \(\rho<1\), a thick valued function field \(l/k''\)
of smaller transcendence degree but the same \(r,s\), and
\(U\in\widehat L\) with \(l(U)\) dense in \(\widehat L\)
and admitting a \(p\)-basis in \(L\) \cite[Theorem 12.3]{F}.
We only need this with \(s=0\).

\paragraph{One-variable chart.}\label{eq:one}
Let \(l/k\) be nontrivially valued and \(L=l(U)\) purely
transcendental, thick, with \(r,s\) unchanged. Assume monomial
chart uniformization for every thick valued function field of
degree \(\operatorname{trdeg}_k l\) over any \(F\)-finite ground of
characteristic \(p\). Scaling \(U\) by an element of \(l^\times\),
assume \(|U|<1\). Given any model \(B=A_l[U]\) with \(A_l\)
an affine model of \(l\), and \(0\ne f\in B\), seek
\begin{itemize}
\item a complete regular local \(S\subseteq\widehat L\) containing
\(B\), centred for the valuation, with regular parameters \(x,y\),
\(r\) independent norms of \(x\), residue field finitely generated
over \(k\) with \(k_v\) algebraic over it, and \(f\) monomial,
\item a \(p\)-basis \(\tau\subseteq B\) of \(L\) with conductor
\(b_0\) of \(B\) monomial in \(S\),
\item an \(\mathfrak m_S\)-adically dense subring of \(S\)
containing \(x,y\), in which each element can be
approximated modulo every power of \(z=x_1\cdots x_r\) in \(S\)
by fractions \(a/m\in S\) with \(a,m\in B\), \(m\) monomial in \(S\).
\end{itemize}
This is the portion of \cite[Theorem 14.2(a)]{F} used below.
For its formulation in terms of a chart over another ground,
the \(p\)-basis of the chart field is independent in \(\widehat L\);
this makes that field thick by the coefficient estimate.
Lemma~\ref{eq:small} therefore identifies the closure with the
required adic completion. Equality of residual grounds then
gives the stated finite generation and residue extension.

\begin{proposition}[Returning one function on an adjoin model]\ResultNode{Returning one function on an adjoin model}\label{eq:adjoin}
The one-variable chart assertion gives monomial chart
uniformization for \(L/k\) in that assertion.
\end{proposition}

\begin{proof}
First take \(B,f,S,\tau,b_0\) as above. The module
\(N=S^p[\tau]\) belongs to the finite \(S^p\)-module \(S\).
Its saturation by \(z^p\) is closed for the maximal ideal
topology by Krull intersection on the finite quotient over
\(S^p\), since the extended maximal ideal has radical
\(\mathfrak m_S\). It contains each approximating fraction by
\[
              (b_0m)^p(a/m)=b_0^p a m^{p-1}\in N
\]
and divisibility of \(b_0m\) by only the coordinate primes.
Thus it is all of \(S\), by the density hypothesis. Finite
generation gives one exponent \(K\) with \(z^{pK}S\subseteq N\).

Approximate \(x,y\), lifts of a residue \(p\)-basis, and lifts
of generators of the residue field over \(k\) by fractions as
in the assertion. Choose the residue lifts in the dense subring
and approximate all the entries modulo \(z^2 S\).
This puts the error for \(x_i\) in \(x_i\mathfrak m_S\),
which ordinary density alone would not ensure.
Adjoin those fractions to \(B\). This gives precisely the
data of Lemma~\ref{eq:two}, with \(A=B,\ \Psi=\{f\}\),
the approximants as parameters and residue entries, \(J\) the
product of \(b_0\) and the denominators, \(H=z^K\).
Indeed elements congruent modulo \(z^2\) to the \(x_i\) are
associates, the parameters are unchanged to first order, and
the residue generators ensure surjectivity after localization.

For arbitrary \(A,\Psi\), choose any such \(B\) in \(L\).
Choose denominators \(d_g\in A\) for the algebra generators
\(g\) of \(B\). Write every \(d_g\), every nonzero generator of
\(A\) and every \(\psi\) as \(a/b\) over \(B\).
Take \(f\) to be the product of the nonzero \(a,b,a+b\) in
all these presentations. In the chart just obtained each factor
is monomial by factoriality. A ratio of norm one is a unit
by independence of the norms of the \(x_i\). For a ratio of
norm below one, \(1+a/b\) has norm one and is monomial, so
\(a/b\) is regular too. Hence the chart contains \(A\).
Its finite list of fractions over \(B\) has monomial denominator
\(b'\in B\). Multiply \(b'\) and the numerators by a sufficiently
large common power of \(\prod_g d_g\) to put them in \(A\).
Together with the \(g\) themselves, these fractions give the
same centred ring over \(A\), with one common monomial denominator.
\end{proof}

\begin{theorem}[Reduction of local uniformization]\ResultNode{Reduction of local uniformization}\label{eq:reduction}
Suppose the polynomial family and flow slice assertions, and the
one-variable chart assertion including the approximation of its
parameters, hold through transcendence degree \(n_0\) over all
\(F\)-finite grounds of characteristic \(p\). Then thick fields
in this range admit monomial chart uniformization.
\end{theorem}
\begin{proof}
Induct on \(n\) for all the grounds simultaneously.
Theorem~\ref{eq:zero} settles corank zero. In positive corank
use Theorem~\ref{eq:normalize} to pass to \(L'/k'\) of degree
\(m=n-s\) and residual transcendence degree zero. Apply
\(\mathrm{PF}_F\) there and then the flow slice assertion, giving
\(k'',l,U\). Write \(d=\operatorname{trdeg}_{k''} l<m\).
Since the completions of \(l(U)\) and \(L'\) coincide, the
dimension calculation of Proposition~\ref{eq:thick} gives
\[
  d_p(k')+m=d_p(\widehat L')\le d_p(l(U))
                 \le d_p(k'')+d+1\le d_p(k')+m .
\]
Thus \(d=m-1\), \(U\) is transcendental over \(l\), \(l(U)\)
is thick and its indicated \(p\)-basis in \(L'\) is also a
\(p\)-basis of \(L'\), by independence in the completion and
the count. Replace entries of norm greater than one by their
inverses. The two ground directions follow from the isomorphism
and its inverse, both uniformly close. Equality of completions
and equality of residual grounds show that \(r,s\) remain
unchanged between \(l\) and \(l(U)\).
The induction hypothesis in degree \(d<n\) supplies the premise
of the one-variable assertion. Proposition~\ref{eq:adjoin} then
gives the chart for \(l(U)\). Apply Theorem~\ref{eq:move} twice,
back to \(L'\) and to \(L\).
\end{proof}
\subsection{A divisor in the ring of a flow}

We now prove the flow slice assertion of \ref{eq:flowslice}.
For the original construction and its absolute variant see
\cite[\S7]{LU} and \cite[\S12]{F}. A vanishing equation on
the larger disc will play the role of the new transcendental
variable. Its degree on that disc may exceed one. Division has
to work inside the original field, where the analytic variable
\(T\) is unavailable.

\begin{lemma}[A common estimate above the limiting radius]\ResultNode{A common estimate above the limiting radius}\label{eq:grp}
Assume \(L/k\) thick and nontrivially valued with a flow as
in \ref{eq:pff}. Let \(S_0\subset L^\times\) be finite. There
are \(\rho>\Lambda\) with \(\rho^i\notin\Gamma\) for \(i>0\),
a localization \(A\) of a finite type \(k\)-algebra of fraction
field \(L\), and \(b<1\) with the following properties.
\begin{enumerate}
\item \(A\) contains \(S_0\), is stable under all \(\theta_i\),
and \(\theta(g)\) is restricted at \(\rho\) for every \(g\in A\).
Write \(\|g\|=\|\theta(g)\|_\rho\), and call the unique maximizing
index of a nonzero \(g\) its degree. Degree zero elements are units.
The elements of \(S_0\cup k^\times\) have degree zero and some
element of \(A\) has positive degree.
\item On \(A\), for every \(i,j\ge0\),
\[
       \left|\theta_i\theta_j(g)-\binom{i+j}{j}\theta_{i+j}(g)\right|
                      \rho^{i+j}\le b\|g\| .
\]
\item For some \(p\)-basis \(t\) of \(L\), \(A=A^p[t]\) and
the dual derivations preserve \(A\) and are bounded in \(\|\cdot\|\).
\end{enumerate}
\end{lemma}

\begin{proof}
Take a polynomial basis for the flow, meaning a \(p\)-basis
\(\tau\) on which \(\theta\) has polynomial values. Let \(A_0\)
be the \(k\)-algebra generated by field generators of \(L/k\),
the basis, all coefficients of its images and the prescribed list.
We impose no norm bound on \(A_0\). Invert a conductor for \(\tau\),
so \(A_0=A_0^p[\tau]\). Then each \(\theta_i\) preserves \(A_0\).
Indeed in \(\theta(\sum\tau^I a_I^p)\) every coefficient of
positive order \(i\) uses only orders \(\le i/p\) on the roots.

Set \(\Theta(g)=\sum_{i,j}\theta_i\theta_j(g)X^iY^j\).
Both \(\theta,\Theta\) are restricted beyond \(\Lambda\) on
\(A_0\), at one radius for all its elements. For \(\theta\)
use the common radius argument of Theorem~\ref{gl:annulus}.
For \(\Theta\) first observe that restriction at \(\Lambda\)
and strict constant dominance there hold on \(L^\times\).
Indeed each row indexed by \(j\) has weighted norm
\(|\theta_j(g)|\Lambda^j\) by the bound on the outer flow.
These norms tend to zero and each row is restricted. On \(\tau\)
restriction holds beyond \(\Lambda\) by the first application
and polynomiality of the inner flow. The same contraction now
works on the bidisc. Its coefficients \(\Theta(\tau)^I\)
are bounded on a slightly larger bidisc and polynomial truncation
of the fixed point at \(\Lambda\) again gives the starting
approximation. In the ground Taylor argument the increments
\(\Theta(s)-s\) for the finite ground basis have norm below one
at \(\Lambda\), so the same Lipschitz bound applies. This proves
the common radius assertion. Shrinking it towards \(\Lambda\)
ensures also that all of \(k^\times\) have degree zero by
that Taylor argument on the finite ground basis.

Let \(d=d_p(L)\). Choose \(\gamma'\in(\gamma,1)\) positive and
\(a>1\) so close to one that \(a^{4d+4}\gamma'<1\).
Choose a \(p\)-basis \(t\) with \(C_t<a\) by Theorem~\ref{gl:jac}
and the successive translations preceding Corollary~\ref{eq:fpow}.
Its Taylor operators \(D_I\) for additive translation satisfy
\[
                         |t^I D_I g|\le a^{2|I|}|g| .
\]
Indeed take the least \(q=p^h>|I|\) for \(|I|>0\).
Modulo \(T_j^q\) the \(q\)-th powers are fixed, so the left side
is bounded by the largest term over \(L^q\). Use
Corollary~\ref{eq:fpow} with \((q-1)/(p-1)\le2|I|\).

Write \(\partial_j=D_{\epsilon_j}\) and set
\[
     J_{ij}(T)=\frac{t_j}{t_i}\partial_j\theta_T(t_i)
\]
with derivatives acting on coefficients. The determinant is
a unit on the disc of radius \(\Lambda\). To see this,
apply \(\theta_T\) to the coefficients of \(\theta_Y(t_i)\)
and specialize \(Y=-T\). The result is \(t_i+e_i\) with
\(\|e_i\|_\Lambda\le\gamma|t_i|\) by cancellation of the
binomial part. Put
\(\mathcal B(F)=\sum_m(-T)^m\theta_T(F_m)\) for series
\(F=\sum_m F_mY^m\). Differentiating gives
\[
       \left(\frac{t_j}{t_i}\mathcal B(\partial_j\theta_Y(t_i))
                  \right)_{ij} J
           =1+\left(\frac{t_j}{t_i}\partial_j e_i\right)_{ij}.
\]
The chain rule holds on \(t\), hence on the field by expansion
over \(p\)-th powers. All displayed series are restricted by the
row estimate and the derivative bound. The error has norm
\(\le a^2\gamma<1\). Multiplicativity of the Gauss norm and
additivity of the last maximizing index now give the unit claim.

Choose \(\rho>\Lambda\) sufficiently close to \(\Lambda\).
We specify the finite conditions. Represent \(t\) in fractions
over \(A_0\) and invert in that presentation a conductor of the
enlarged algebra for \(t\). Require degree zero for all these
numerators and denominators, the conductor and \(S_0\).
Require also strict constant dominance for \(\det J\) and
\[
       \|\Theta(t_i)-\theta_{X+Y}(t_i)\|_\rho
                                              \le\gamma' |t_i|.
\]
All persist on a short interval by restriction at a larger
radius. Indeed the denominators have strictly dominant constants
at \(\Lambda\), also under \(\Theta\), so their inverses are
restricted slightly beyond it, and the coefficient derivatives
are bounded. Exclude the countable set \(\rho^i\in\Gamma\), since
\(\Gamma\) has finite rational rank and embeds in its rational
span. The countability assertion concerns values. In
\cite[Proposition 7.4, Step 2]{LU} the vector space dimension
is used instead. Over uncountable \(k\) even the fractions
\(1/(X-c)\) in \(k(X)\), \(c\in k\), are linearly independent
by clearing denominators and evaluating at each pole.
Take \(A\) to be the
localization of \(A_0\) by all degree zero entries at \(\rho\).
Then \(A=A^p[t]\) by the conductor choice. Coefficient stability
passes to the fractions by formal inversion. The degree rules
give (1), since if every nonzero element of \(A_0\) had degree
zero, the first strict bound in \ref{eq:pff} would still hold
on its whole field at \(\rho\). Finally the chain rule
\[
          t_j\partial_j\theta(g)
                       =\sum_i t_i\theta(\partial_i g)J_{ij}
\]
and the bound \(a^{2d}\) on entries of \(J^{-1}\) by cofactors
give (3). The derivations preserve \(A=A^p[t]\).

To get (2) on the entire ring, seek series \(\epsilon_j\) without
constant term such that
\[
       \Theta(g)=\sum_{m,I}D_I(\theta_m g)(X+Y)^m\epsilon^I.
\]
Both sides are ring maps with identity constant term, so it is
enough to solve on \(t\) by Lemma~\ref{eq:basis}.
For \(g=t_i\) divide by \(t_i\), using unknowns \(\epsilon_j/t_j\).
The linear matrix is \(J(X+Y)\), with the same inverse bound.
Move the nonlinear terms to the right and iterate, starting at
zero. For unknowns bounded in weighted coefficient norm by
\(\xi=a^{2d}\gamma'\), the nonlinear terms have norm at most
\((a^2\xi)^2\) by the Taylor estimate and degree zero of \(t_i\).
Since \(a^2\xi<1\) and
\(a^{2d}\max(\gamma',(a^2\xi)^2)\le\xi\), each iterate satisfies
the same bound. Differences increase in formal order, giving
a limit with the bound. Subtraction of the \(I=0\) part in the
display gives (2) with \(b=a^2\xi\) by the Taylor estimate on
each coefficient of \(g\).
\end{proof}

\begin{lemma}[Division without the disc coordinate]\ResultNode{Division without the disc coordinate}\label{eq:divide}
In Lemma~\ref{eq:grp} let \(q\) be the least positive degree and
choose \(W\) of degree \(q\). Then \(q\) is a power of \(p\).
For \(g\in A\) and \(\delta>0\) one can write \(g=Wx+h\) in \(A\)
with \(\|Wx\|\le\|g\|\) and either \(\|h\|\le\delta\) or \(h\)
of degree zero.
\end{lemma}

\begin{proof}
For \(g\) of degree \(m\) and \(\binom mj\ne0\bmod p\),
the degree of \(\theta_j g\) is \(m-j\) by the group estimate.
In characteristic \(p\), the lowest nonconstant term in
\((1+T)^q\) has degree the largest power of \(p\) dividing \(q\).
Apply the preceding observation to \(W\) and use minimality.
Thus \(q\) is a power of \(p\), and \(\theta_q W\) is a unit of
degree zero. With \(u=W/\theta_q W\) one has
\[
             \|\theta(u)-T^q\|_\rho\le b_1\rho^q,\qquad b_1<1,
\]
by subtracting \(T^q\theta(\theta_q W)\) before dividing.
The coefficient of \(T^q\) in \(\theta(u)\) need only be close
to one. For instance, in odd characteristic on \(\mathbb F_p(y)\)
with \(0<|y|<\rho<1\), use translation by \(T\) on \(y\) and
\(W=y+y^2\). Then \(q=1\) and this coefficient is
\(1-2W/(1+2y)^2\). This corrects the literal equality in the
proof of \cite[Lemma 7.6]{LU}.

Let \(B=\|g\|>0\), \(b_2=\max(b,b_1,1/2)\), and take \(D\)
to be the larger of \(b_2B\) and the maximum weighted coefficient
of \(\theta(g)\) below order \(q\).
Starting at \(h=g\), eliminate blocks in descending order by
\[
                     h\longmapsto h-(\theta_{qM} h)u^M,
                       \qquad M=M_0,\ldots,1,
\]
where all entries in orders at least \(q(M_0+1)\) initially
have weighted norm \(\le D\). As long as \(\|h\|\le B\),
the subtracted series differs from
\(T^{qM}\theta(\theta_{qM} h)\) by at most \(b_1 B\) since the
group estimate gives \(\rho^{qM}\|\theta_{qM}h\|\le B\).
In degree \(qM+i\) the latter series agrees up to \(bB\)
in weighted norm with the old coefficient times
\(\binom{qM+i}{qM}\). This binomial is one modulo \(p\)
for \(0\le i<q\), by expanding \((1+T^q)^M(1+T)^i\).
Thus the current block and all higher blocks have norm
\(\le D\), lower entries change by at most \(b_1B\), and the
bound \(B\) persists. Each subtraction is a multiple of \(W\).
If \(D>b_2B\), the maximizing lower entry survives, and the
irrational radius excludes a tie in any higher index. The new
degree is below \(q\), hence zero. Otherwise the norm has
decreased by the fixed factor \(b_2\). Iterate to the prescribed
precision.
\end{proof}

\begin{theorem}[Slicing the flow]\ResultNode{Slicing the flow}\label{eq:terminal}
The flow slice assertion of \ref{eq:flowslice} holds for every
thick nontrivially valued function field over an \(F\)-finite
ground carrying a flow as in \ref{eq:pff}. The scalar \(U\)
can be taken in \(L\).
\end{theorem}

\begin{proof}
Choose \(S_0\) to include representatives of \(r\) independent
values, a nonzero element of norm below one and \(s\) units whose
residues are algebraically independent over \(k\). Use the ring
and divisor \(W\) of the preceding lemmas.

\paragraph{The quotient.}
Let
\[
     |g|_*=\inf_{x\in A}\|g-Wx\|,\qquad I=\ker|\cdot|_* .
\]
For \(\lambda<1\) close enough to one,
\(\|W\|'=\|\theta(W)\|_{\lambda\rho}>|W|\).
Every degree zero element \(g\) retains its norm at both radii.
Adding any \(Wx\) cannot reduce either norm of \(g\), since
a nonzero \(Wx\) attains its norm at a positive index at both
radii, and all such terms of \(g\) have strictly smaller norm
than its constant term. Hence \(|g|_*=|g|\).
Every element outside \(I\) is a degree zero element plus a
multiple of \(W\), by dividing to precision below its quotient
norm. Products of degree zero elements have degree zero and such
elements are units. Thus \(E=A/I\) is a field with multiplicative
norm \(|\cdot|_*\), and \(|\bar g|_*\le\|g\|'\) for \(g\in A\).
For \(g\in I\) we have
\[
                   \|g\|'\le\beta\|g\|,\qquad
             \beta=\max(\lambda,|W|/\|W\|)<1 ,
\]
first on \(WA\) by multiplicativity and then by passage to limits.

The quotient is finitely generated over the image of \(k\) as
a field, since it is a localization of a finite type domain.
The norm is trivial on \(k^\times\) by the degree condition.
For a derivation \(D\) of \(E\) one has
\(D\bar g=\sum\overline{\partial_i g}\,D\bar t_i\) since
\(A=A^p[t]\). Use a degree zero lift of each nonzero residue,
so Lemma~\ref{eq:grp}(3) bounds \(D\) in the quotient norm.
Thus \(E\) is thick.

\paragraph{A coefficient field from two norms.}
Choose a \(p\)-basis \(u\) of \(E\) whose term projections have
norm at most \(\alpha>1\) with \(\alpha^3\beta<1\), by
Theorem~\ref{gl:jac} and successive translations. Denote the
roots of its coefficients by \(e_J\), so
\(y=\sum u^J(e_J y)^p\). Choose lifts \(a(y)\in A\) of degree
zero for nonzero \(y\), with \(a(1)=1,\ a(0)=0\). Put
\[
       a_0=a,\qquad a_{n+1}(y)=
                     \sum_J a(u)^J a_n(e_J y)^p .
\]
All lift \(y\), and \(a_n(u)=a(u)\).
The first successive difference belongs to \(I\) and has larger
disc norm at most \(\alpha |y|_*\), hence smaller disc norm
at most \(\alpha\beta |y|_*\). If this latter relative bound is
\(B\) at one stage, Frobenius gives \(\alpha B^p\) at the next.
The bounds tend to zero. Thus \(a_n(y)\) converges in
\(\widehat L\) to \(j(y)\) with
\[
       |j(y)-a(y)|\le\alpha\beta |y|_*,
          \qquad \|a_n(y)\|'\le |y|_* .
\]
The same first bound holds for every degree zero lift, by the
contraction on \(I\). In particular \(j\) preserves norms.

We check the ring laws. The initial additivity and multiplicativity
errors of \(j\), relative respectively to
\(\max(|y|_*,|z|_*)\) and \(|y|_*|z|_*\), are at most
\(\alpha\beta\) by comparison with \(a\), whose defects lie in
\(I\) and have larger disc norm at most the respective denominators.
The limiting formula and additivity of the \(e_J\) improve an
additivity bound \(B\) to \(\alpha B^p\), proving additivity.
For multiplication write \(I'+J=K+pC\) with \(K\) the digit
vector and \(C\) the carry. In the product of the two expansions
the corresponding inner argument is
\(u^C e_{I'}(y)e_J(z)\). Here \(j(u^C)=a(u)^C\), since
\(j(u^K x^p)=a(u)^K j(x)^p\) for any digit vector \(K\).
Using a multiplicativity bound \(B\) twice, first on
\(u^C\) and the product, then on that product, gives an error
at most \(B|u^C e_{I'}(y)e_J(z)|_*\) before taking \(p\)-th
powers. After multiplication by \(a(u)^K\) the bound is at most
\(\alpha^2 B^p |y|_* |z|_*\). Thus \(B\) improves to
\(\alpha^2 B^p\), tending to zero by \(\alpha^3\beta<1\).
We have constructed an isometric field embedding.

\paragraph{Density and dimension.}
Set \(l=j(E),\ k''=j(\bar k),\ U=W\). The map on the ground
moves every scalar by at most \(\alpha\beta<1\).
For \(g\in A\) and any \(\epsilon>0\), choose \(a_n(\bar g)\)
within \(\epsilon\) of \(j(\bar g)\), with smaller disc norm at
most \(\|g\|'\). Since \(g-a_n(\bar g)\in I\), we can approximate
this difference by \(Wx\) in the larger disc norm, within
\(\min(\epsilon,\|g\|')\) when \(g\ne0\). Thus
\[
       |g-j(\bar g)-Wx|\le\epsilon,\qquad
                    \|Wx\|'\le\|g\|' .
\]
Iterate on \(x\), scaling each allowed error by the inverse norm
of the accumulated power of \(W\). After \(N\) steps the remaining
term has absolute value at most
\((|W|/\|W\|')^N\|g\|'\).
Thus \(A\), and then \(L\), lie in the closure of \(l(W)\).
The reverse inclusion into \(\widehat L\) was part of the construction.

The approximations to \(S_0\) preserve norms and the chosen
residues. Thus \(l\) has the required invariants, since the
ambient completion has the same values and residues as \(L\).
An algebraically independent list of \(E\) over \(\bar k\) lifts
to a list algebraically independent together with \(W\) over \(k\).
Indeed cancel the largest common power of \(W\) in a purported
relation and reduce modulo \(I\). Hence
\(\operatorname{trdeg}_{k''}l<n\). Finally \(j(u)=a(u)\)
and \(W\) generate \(l(W)\) over its \(p\)-th powers, so contain
a \(p\)-basis in \(L\), as required.
\end{proof}

In Theorem~\ref{eq:reduction} the flow slice hypothesis can
therefore be omitted. The remaining constructions there are the
polynomial family and the one-variable chart.
\sectionbreakifneeded
\section{Uniformization after adjoining one variable}\label{eq:step}

Let \(l(U)/l\) and \(B=A_l[U]\) be as in the one-variable problem of \S\ref{eq:one}. A
modification on the coefficient field can order the coefficients
of a polynomial at any chosen scale. If terms of maximal norm
cancel there may be no scale in the coefficient field on which
this settles the value at \(U\). We count the zeros responsible
for the cancellation. A change of coefficient field can turn
a group of \(q\) such zeros into at most one, with \(q\) a
positive power of \(p\). It may also turn a polynomial into a
power series, and a coefficient of the original ground into
a nonconstant series. At the end we have to get back a chart
over the original model.

The construction is that of \cite[\S\S4--5]{LU} in its absolute
form \cite[\S14]{F}. We include the reconstruction of the chart,
factorization and return arguments left to formalization there.
The return needs the \emph{product} of all boundary parameters.
For a ramified change an extra factor equal to this product will be
essential when a conjugate lies exactly on the limiting circle.

\subsection{The data after a change of field}

Write \(M=\widehat{l(U)}\), \(n=\operatorname{trdeg}_k l\),
\(\delta=d_p(k)\). Keep \(M,r,s,n,\delta\) fixed. Work in the
completed algebraic closure \(\Omega\) of \(M\), algebraically closed
by Morin \cite[Theorem 12.6, pp.~47--48]{eqMorin}. Fix a nonzero
\(\psi\in B\). At each stage use the following data, reusing
\(l,U\) for their current values.
\begin{enumerate}
\item A ground \(k'\subset M\) with an isomorphism from \(k\)
moving all elements by at most a common real bound below one.
\item A thick valued function field \(l/k'\) in \(M\) of
transcendence degree \(n\), rational rank \(r\) and residue
transcendence degree \(s\), with a chart \(S\).
Write \(x,y\) for its parameters, \(x\) the boundary coordinates,
and \(W\) for lifts of a residue \(p\)-basis.
\item An element \(U\in M\) of norm below one with \(l(U)\) dense
in \(M\), and a series \(F(X)\in\widehat S[[X]]\) with \(F(U)=\psi\).
\end{enumerate}
The ground starts at \(k\), the chart is obtained by
uniformization over \(A_l\) and the initial series is the given
polynomial. For thickness of the initial \(l\), a \(p\)-basis
extends by \(U\) to a \(p\)-basis of \(l(U)\), hence remains
independent in \(M\).

\begin{lemma}[Counting the missing generator]\ResultNode{Counting the missing generator}\label{eq:count}
Let \(k'\) be as above, \(l/k'\) a function field in \(M\)
of transcendence degree at most \(n\), and \(U\in M\) any
element with \(l(U)\) dense in \(M\). No bound on \(|U|\)
is needed for this count.
Then the degree is \(n\), both \(l\) and \(l(U)\) are thick and
\(U\) is transcendental even over \(E=\widehat l\).
\end{lemma}
\begin{proof}
One has \(d_p(M)=\delta+n+1\) by initial thickness.
A \(p\)-basis of \(l\) together with \(U\) generates \(M\)
over \(M^p\) by density and closedness of the finite span.
There are at most \(\delta+n+1\) entries, so equality holds and
they are independent. This proves both thickness assertions
using Proposition~\ref{eq:thick}. If \(U\) were algebraic over
\(E\), then \(E(U)\) would be complete and equal to \(M\), with
\(p\)-degree \(\delta+n\).
\end{proof}

At each change we check the upper bound on transcendence degree,
density, and the presence in the new coefficient field of \(r\)
independent values and \(s\) independent residues. These suffice,
since \(M\) gives the opposite bounds and the residual ground
stays fixed. Thus the same induction hypothesis in degree \(n\)
is always available.

\begin{lemma}[Refining with completed data]\ResultNode{Refining with completed data}\label{eq:refine}
Given a chart \(S\) of \(l\) and finite lists in \(l^\times\)
and \(\widehat S\setminus0\), there is a chart \(S'\supset S\)
making the first list and the old parameters monomial in \(S'\)
or its field, and the second list monomial in \(\widehat S'\).
Entries of the first list of norm at most one belong to \(S'\).
Each element of \(S'\) has a monomial denominator over the affine
model of \(S\). These conclusions persist under further such
refinements.
\end{lemma}
\begin{proof}
For \(g\) in the second list, write \(t=(x,y)\), choose \(N\)
with \((\max_i |t_i|)^N<|g|\) and lift \(g\bmod (t)^N\) to
\(g_0\in S\). Add \(g_0\) and all \(t^\alpha/g_0\),
\(|\alpha|=N\), to the first list. Lemma~\ref{eq:adapt}
makes \(g_0\) monomial and all the ratios regular in the maximal
ideal. Thus \(g/g_0\in1+\mathfrak m_{\widehat S'}\) by writing
the error in \((t)^N\widehat S\). The local inclusions extend
to the completions inside \(M\) by Lemma~\ref{eq:small}.
For composition of denominators express numerator and denominator
over the earlier algebra with one common monomial denominator.
The cleared denominator is still monomial. This also handles
localizations at the centre since norm one denominators are units.
\end{proof}

\paragraph{Counting zeros.}
For a nonzero restricted series at a radius \(a>0\), use the first
and last indices maximizing the coefficient norm times \(a^i\).
They add under multiplication by the unique extremal pair of
terms. They count the zeros, with multiplicity, in the open and
closed discs about zero of radius \(a\), respectively. Indeed on a
unit disc over a complete field use Weierstrass preparation and
the root count \cite[Corollaries 15.10, 15.14, pp.~59--60]{eqMorin}.
The unit has both indices zero and the assertion for a polynomial
follows from the linear factors. Scaling gives the result at radii
in \(|\Omega^\times|\). On a smaller disc inside such a closed disc
one can use the same unit and polynomial, including at arbitrary real
radii. Translation by a point of the closed disc preserves its norm
by the binomial formula in both directions. The multiplicity at a
residue class in that disc is the order there of the reduction
after normalization, by those same linear factors.

For the current \(U\) put
\[
 d=\operatorname{dist}(U,l)=\operatorname{dist}(U,E)>0,\qquad
 D=\{z\in\Omega: |z-U|<|U-c|\ \text{for every }c\in l\}.
\]
This disc is open of radius \(d\) if a best approximation exists,
closed of that radius otherwise. Let \(P\) count the zeros of
\(F\) in \(D\), with multiplicity. Let \(H\) sum \([E(z):E]\)
over the distinct zeros there. Both are finite. Indeed \(D\)
lies in \(|X|\le |U|<1\), and one can prepare \(F\) over a
finite extension of \(E\) on a disc of radius between \(|U|\)
and one by using a sufficiently high root of a nonzero
small element to scale the variable. In particular all the zeros
counted here are algebraic over \(E\).

\subsection{Preparing the centre}

Call \(q=p^j>1,\ a\in l\) prepared when
\[
                 |U^q-a|<d^q
\]
and no earlier \(p\)-power admits such an approximation. The
definition is unchanged on testing existence over \(E\) by density.
The same terminology at radius one will be used for an auxiliary
variable of norm one whose distance to its field is one.

\begin{lemma}[A separable change]\ResultNode{A separable change}\label{eq:prepare}
If \(P>0\) and the centre is unprepared, one of the following
changes is possible.
\begin{enumerate}
\item Adjoin a separable \(a\) to \(l\), replace \(U\) by \(U-a\)
and \(F\) by \(F(a+X)\). Then \((P,H)\) decreases
lexicographically.
\item Adjoin a separable \(a\) to \(l\), keeping \(U,F\).
Then \(P\) does not increase and a specified \(q,a\) is prepared
in the new field, with unchanged \(d\).
\end{enumerate}
In the first case set \(q=1\). In both cases \(a\in M\),
\(|U^q-a|<d^q\), and a scalar multiple \(f\) of its separable
minimal polynomial over \(E\) has coefficients in a refinement
\(S_*=R_{A_*}\) of \(S\). Every other root \(a'\) satisfies
\(|a-a'|\ge d^q\). The successor chart contains \(S_*[a]\)
and has monomial denominators over \(A_*[a]\). It makes the
parameters of \(S_*\), \(a\) and all nonzero \(f^{[i]}(a)\)
monomial. Here \(f^{[i]}(a)=[X^i]f(a+X)\).
\end{lemma}

\begin{proof}
Take a zero \(\tau\) in \(D\). We may arrange
\(|U-\tau|<d\) if we require only that \(\tau\) be algebraic
over \(E\). In the equality case \(U-\tau\) is algebraic over
\(M\), so its value is torsion modulo the values of \(E\).
Match it with a root of an element of \(E\), then match the
residue of their ratio with an algebraic unit over \(E\).
Indeed the residue extension is algebraic by equality of \(s\),
and the residue of an algebraic closure is algebraically closed
\cite[Proposition 12.7]{eqMorin}. Adding the product to \(\tau\)
improves the distance.

Here is the barycentre argument of \cite[Lemma 4.5]{LU}.
Suppose over an intermediate complete field \(E_1\) finite
over \(E\) all conjugates of \(\tau\) are within \(<d\) of \(U\).
If no \(E_1\)-point lies that close, take \(m=[E_1(\tau):E_1]\),
\(q_0=p^{v_p(m)}\). The \(q_0\)-th elementary symmetric function of
the conjugates of \(\tau-c\), counted with multiplicity, divided
by \(\binom{m}{q_0}\), approximates \((U-c)^{q_0}\) with error
at most \(d'|U-c|^{q_0-1}\), where \(d'<d\) is their largest
distance before translation. The binomial is a unit by expanding
\((1+X^{q_0})^{m/q_0}\). Take \(c\in l\) with \(|U-c|\) close
enough to \(d\) that this error is below \(d^{q_0}\).
Adding \(c^{q_0}\) gives the desired power approximation. Thus
\(q_0>1\). In particular, stability of all the conjugates in
one sufficiently small disc already implies preparation if
\(E_1=E\).

Choose \(b=\tau^{p^i}\) separable over \(E\) and a finite Galois
extension containing \(b\). In its Galois group the set
\(\{\gamma:|\gamma b-b|<d^{p^i}\}\) is a subgroup by isometry.
Take its fixed field for \(E_1\). By construction the preceding
argument applies. Choose the least \(q\), allowing one, for which
\(|U^q-a_0|<d^q,\ a_0\in E_1\). Approximate the monic minimal
polynomial of \(a_0\) over \(E\) by one over \(l\), obtaining a
root \(a\) with \(|a-a_0|<d^q\) and \(E(a)=E(a_0)\).
Indeed the original polynomial is separable with integral roots
since \(|a_0|<1\). A nearby monic polynomial has a root arbitrarily
close to \(a_0\) by its value there and factorization, and
Krasner's lemma gives inclusion, hence equality by degree
\cite[Propositions 5.5.7--5.5.8]{eqSharifi}.
If \(|\gamma a-a|<d^q\), compare \(\tau^q\) with \(a\) and
their conjugates, taking \(p^i\)-th powers to work inside the
Galois extension. One gets \(|\gamma b-b|<d^{p^i}\), so
\(\gamma\) fixes \(a\). This proves the separation. Over the
complete field \(M\) every conjugate of \(a\) has the same
distance to \(U^q\), hence equals \(a\). Separability gives
\(a\in M\).

Both changes retain density and preserve the two ranks. By
Lemma~\ref{eq:count} we may refine to put the polynomial in
the chart (scaling if necessary) and apply uniformization to
the new affine algebra with \(a\) adjoined and the stated tests.
Translation of the series is legitimate since \(|a|<1\).
The new disc, translated back when necessary, is contained in
the old one. For \(q>1\) minimality gives unchanged distance
and the claimed preparation. For \(q=1\) each surviving old
zero \(z\) satisfies \(|z-U|<|a-U|<d\), so \(a\in E(z)\)
by Krasner's lemma and separation. Since \(a\notin E\), each
such degree drops over \(E(a)\), the new completed field.
This proves the strict decrease.
\end{proof}

\subsection{Absolute translation and a unit of norm one}

The next construction handles both an ordinary exchange
and the last operation after a ramified change. Work with
a coefficient field and chart as in \S\ref{eq:step}, replacing
\(U\) temporarily by \(T\) of norm one. Suppose \(l(T)\) is
dense in \(M\), \(q>1\) a power of \(p\), \(a'\in l\), and
\[
       0<\epsilon=|T^q-a'|<\lambda^2,\qquad
       0<\lambda\le \operatorname{dist}(a',l^p).
\]
Take a restricted series \(C(X)\) on the unit disc over the
completed chart with \(C(T)=\psi\). We seek a new coefficient
field containing \(T\) and a new variable of norm below one.
To measure the resulting change of the zeros of \(C\) we must
prepare the series \emph{before} choosing the translation.

\begin{proposition}[A derivative on a finite list]\ResultNode{A derivative on a finite list}\label{eq:exactdiff}
For a field \(K\) of characteristic \(p\) with a real valuation,
let \(D_0=\operatorname{dist}(a,K^p)>0\).
On each finite list \(J\subset K^\times\) there is an absolute
derivation \(\partial\) with \(\partial a=1\) and
\[
             |\partial g|\le |g|/D_0\qquad(g\in J),
\]
strictly if no nearest \(p\)-th power exists. The supremum over
finite lists of the infimum of the maximal relative derivative
is \(D_0^{-1}\), attained as a supremum exactly if the distance
is attained. In particular for a finite \(p\)-basis \(t\) and
its dual derivatives \(d_i\),
\[
                  \max_i|t_i d_i a|\ge D_0
\]
with strict inequality in the unattained case.
\end{proposition}
\begin{proof}
Use the tower starting with \(K^p\subset K^p(a)\), then adjoining
entries of \(J\), omitting redundant ones. Descend through the
tower, writing the current list as polynomials of degree below
\(p\) in the last generator \(x\) over the preceding field \(E_0\).
Choose \(b\in E_0\) with \(|x-b|\le|x-\xi|\) for every root
of every polynomial on the list, by Lemma~\ref{eq:trace}
and finiteness. Expansion in powers of \(x-b\) now bounds each
term by the norm of the value, by multiplying the bounds on
linear factors. Pass the coefficients to the next lower list.
For \(x=a\) differentiate with \(\partial a=1\), obtaining the
bound \(1/|a-b|\) on relative derivatives. Extend upwards with
\(\partial x=\partial b\), retaining that bound since the powers
of \(x-b\) now have derivative zero. The extensions are possible
because the defining \(p\)-power relations have zero derivative.
Complete to a basis with arbitrary further derivatives.
Singleton lists \(a-b^p\) give the reverse bound and the
attainment claim. For the dual assertion take \(J\) to be the
basis and use \(1=\sum(\partial t_i)d_i a\).
This sharpens the bound in \cite[Proposition 14.6]{F}.
\end{proof}

\begin{lemma}[Factorization on a refinement]\ResultNode{Factorization on a refinement}\label{eq:factor}
We can refine, including \(a'\) in the chart and retaining any
other finite tests, so that with \(H_0\) the new completed ring,
\[
 C(X)=\mu V(X)Q(X),\qquad
 Q(X)=\sum_{j=0}^N Q_j(X)(X^q-a')^j.
\]
Here \(\mu\) is monomial in \(H_0\), \(V\) is restricted over
\(H_0\) with unit constant and strictly smaller higher coefficients,
\(Q\) is monic over \(H_0\), \(\deg Q_j<q\) and \(Q_N\) is monic.
Moreover all nonzero coefficients of
\[
                  Q^{(q)}(a'+Y)=\sum H_i Y^i
\]
are monomial in \(H_0\). The superscript in parentheses takes
\(q\)-th powers of coefficients only.
\end{lemma}
\begin{proof}
In the Noetherian completion finitely many coefficients generate
the coefficient ideal. Make its nonzero generators monomial by
Lemma~\ref{eq:refine}. Their boundary factors are elements of
\(l\), so refine again making the ratios of all smaller to
larger boundary factors regular, including ties. A generator of
maximum norm now divides the series coefficientwise. Take it for
\(\mu\). The quotients still tend to zero.

We need Morin's division argument
\cite[Theorem 15.8, pp.~57--58]{eqMorin} over the smaller
ring \(H_0\), complete by Lemma~\ref{eq:small}. We give it also
for arbitrary weights \(r>0\) as needed in \S\ref{fr:countweight}.
Here \(r=1\). Divide the normalized series by the coefficient at
its last maximizing index \(m\), a unit here and over a field.
Write the result \(P+h\) with monic truncation \(P\) through \(m\)
and \(\|h\|_r<r^m=\|P\|_r\). Each leading subtraction in
polynomial division by \(P\) is nonexpansive. Thus the quotient
and remainder maps extend to restricted series with norms at
most \(r^{-m}\) and one, respectively. For the quotient map \(A\),
the contraction \(v\mapsto A(X^m-vh)\) has a fixed point \(v\)
with \(\|v-1\|_r<1\), since \(A(X^m)=1\). Thus \(v(P+h)\) is
\(X^m\) minus a polynomial of degree below \(m\). Invert \(v\)
geometrically and restore the unit to get \(V,Q\).
Repeated monic division gives
the displayed blocks. Finally apply Lemma~\ref{eq:refine}
to the finitely many nonzero \(H_i\). The blocks of powers
\(qj,\ldots,qj+q-1\) are disjoint, so this includes every
nonzero Taylor coefficient of every \(Q_j^{(q)}\) at \(a'\).
\end{proof}

The scalar belongs to the completed ring even if only a pointwise
factorization on the unit disc is given, with the left side a
pointwise limit of polynomials over the ring. Indeed take
\(m'>\deg Q\) prime to \(p\), and average the values on the
\(m'\)-th roots of unity after multiplying by \(X^{-\deg Q}\).
For polynomials this selects the sum of coefficients in that
congruence class, hence stays in the closed ring on passage
to the limit. The average of \(Q\) is one, so the average of
\(VQ\) is a unit, differing from \(V(0)\) by an element of
norm below one. Division gives the claim.

\begin{theorem}[The exchange]\ResultNode{The exchange}\label{eq:exchange}
There is a refinement \(S_*\) as in Lemma~\ref{eq:factor},
a homomorphism \(\phi:\widehat S_*\to M\) moving all elements
by at most a fixed \(|\eta|<1\), and successor data as in
\S\ref{eq:step} with
\[
       k^+=\phi(k'),\qquad l^+=\phi(l)(T),\qquad
       \phi(a')=T^q,\qquad |U^+|=|\eta|.
\]
Here \(\phi\) is injective on \(S_*\), hence acts on its field.
It is translation by \(\eta\) along one absolute coordinate
\(w\), logarithmic for a boundary coordinate. Write \(D_i\)
for the coefficients of the translation and \(h=D_1 a'\).
Then
\[
       |h|\ge\lambda,\quad |\eta|=\epsilon/|h|<|h|,\quad
 U^+=
 \begin{cases}
 w/\phi(w)-1&\text{on a boundary coordinate},\\
 w-\phi(w)&\text{otherwise}.
 \end{cases}
\]
The successor chart \(S^+\) has monomial denominators over
the affine model of \(S_*\) under \(\phi\) with \(T\) adjoined.
It makes \(T,\phi(h)\) and all transported parameters monomial.
The old completed chart lies in the completion of the local
ring at the centre of \(S^+[U^+]\), with boundary coordinates
monomial relative to the new boundary.
\end{theorem}
\begin{proof}
Take the final chart of Lemma~\ref{eq:factor}, with
\(p\)-basis \(t=(x,y,W)\). Use the substitution \(w\mapsto
w(1+Y)\) for \(w=x_i\) and \(w\mapsto w+Y\) for all other
coordinates, fixing the remaining entries. On the ring and
its completion this defines a Hasse--Schmidt derivation
\(\sum D_iY^i\), by keeping \(p^m\)-th powers fixed modulo
\(Y^{p^m}\) and expanding in \(t\). These compatible maps
preserve the ring coefficientwise. Choose a coordinate maximizing
\(|D_1 a'|\). The bound follows from
Proposition~\ref{eq:exactdiff}, since \(|t_i|\le1\).
Absolute derivatives matter. For \(k'=\mathbb F_p(s)\) at
\(x^p=s\), the parameter \(y=x^p-s\) with residue lift \(x\)
gives \(d_y s=-1\).

Solve
\[
       a'+h\eta+\sum_{i\ge2}(D_i a')\eta^i=T^q
\]
in \(M\) by moving the tail to the right and dividing by \(h\).
On the closed ball of radius \(\epsilon/|h|\) this is a
contraction of ratio \(\epsilon/|h|^2<1\), and the dominant
term gives the stated norm. Evaluate the substitution at \(\eta\)
to obtain \(\phi\). On the completion put
\[
                 \tau(g)=\sum_{i\ge0}\phi(D_i g)Y^i.
\]
This series evaluated at \(U^+\) recovers \(g\). Indeed the
two formal substitutions compose by addition, or by
\(Y_1+Y_2+Y_1Y_2\) on a boundary coordinate. This is checked
on the basis and then modulo any \(p\)-power in both variables.
Substituting the two small arguments converges in either order
and their composite displacement is zero.

For clarity, \(\phi\) is continuous on the completion since
the old parameters map to elements bounded by a fixed number
below one and the map is bounded on the entire ring. The
valuation and maximal ideal topologies agree there by
Lemma~\ref{eq:small}. The same proof gives continuity of \(\tau\)
in every Gauss norm of radius below one, since all parameters
then have image norm below one. It also gives uniqueness of
the bounded extension of \(\phi|_{S_*}\). In particular
\(\mathcal T(C)=\sum_i\tau(C_i)T^i\) for \(C=\sum C_iX^i\)
converges in each such norm and defines the successor series.
This rule is multiplicative by polynomial approximation.

We check injectivity without assuming that evaluation at a
small argument preserves the norm of an arbitrary element.
Let \(l_0\) be the fraction field of the image of \(S_*\).
The ground embeds since its nonzero elements have norm one.
The transcendence degree of \(l_0\) over that ground is at most
\(n\), strictly smaller for a nonzero kernel by the dimension
formula on the affine model. Since \(T^q=\phi(a')\), adjoining
\(T\) does not raise this degree. Recovery puts \(S_*\) and
hence \(l\) in the closure of \(l_0(T,U^+)\). This closure is
therefore \(M\). Lemma~\ref{eq:count} forces equality of the
degrees and injectivity. The new coefficient field retains
the values of \(x\) since the only possible boundary change
is by \(1+\eta\). It retains the independent residues because
\(\phi\) moves each residue lift by less than one. Composition
of the ground isomorphisms preserves the required uniform bound.

Now apply uniformization in degree \(n\) to the specified affine
model and tests. Every element of norm one of \(S_*\) maps to
a unit of \(S^+\), so \(\phi(S_*)\subseteq S^+\). Continuity
puts \(\phi(\widehat S_*)\) in \(\widehat S^+\). The series
\(\mathcal T(C)\) has coefficients there by closedness and
evaluates at \(U^+\) to \(C(T)\). Recovery for \(g\) gives the
claimed backward inclusion, using the adic convergence in
\(U^+\). If a boundary coordinate is moved, then
\(w=\phi(w)(1+U^+)\), which proves the assertion on monomials.
\end{proof}

\subsection{Transport of multiplicities}

We give the calculation at all radii, including the open
classes on the outer sphere of a comparison disc. Write
\(Z_J^{<}(c,a)\), \(Z_J^{\le}(c,a)\) for the counts of zeros
of \(J\) about \(c\) at radius \(a\), with the indicated convention.
Let \(\ell_a,\iota_a\) denote the first and last maximizing indices.

\begin{theorem}[Transport on the exchange chart]\ResultNode{Transport on the exchange chart}\label{eq:transport}
With \(C,T,\tau\) as in Theorem~\ref{eq:exchange}, put
\[
  f=\mathcal T(C),\quad G=T^q-\tau(a'),\quad
  s_t=\|G\|_t,\quad R_t=s_t^{1/q},\quad \beta^q=a'.
\]
For \(0<t<1,\ |v|\le t\), put \(\beta_v^q=a'+G(v)\),
\(G_v(Y)=G(v+Y)-G(v)\). Then
\[
\begin{aligned}
 \|f\|_t &=\|C(\beta+X)\|_{R_t},\\
 qZ_f^{\le}(0,t)&=\iota_t(G)\,Z_C^{\le}(\beta,R_t),\\
 qZ_f^{<}(v,t)&=\ell_t(G_v)\,Z_C^{<}(\beta_v,R_t).
\end{aligned}
\]
For \(t<|h|\), \(s_t=|h|t\) and both index factors are one.
At \(t=|U^+|\), \(s_t=\epsilon\) and
\[
           \iota_t(f)=\max\operatorname*{arg\,max}_{j}
                       |Q_j(\beta)|\,\epsilon^j .
\]
For every \(j\), \(|Q_j(\beta)|=|Q_j(T)|\).
\end{theorem}
\begin{proof}
The constant of \(G\) vanishes, its linear coefficient
\(-\phi(h)\) has norm \(|h|\) since \(|\eta|<|h|\), and the
higher coefficients are bounded by one. Thus \(0<s_t\le t\)
and the linear dominance assertions follow even after translation
and removal of the constant term.

For any monomial \(g\) of the completed chart,
\(\|\tau(g)-g\|_t<|g|\). Indeed this holds for units by
the displacement bound and the coefficient bound, and for
boundary coordinates by their logarithmic formula, hence also
for their products and quotients. Apply this to the scalar and
the \(H_i\) in Lemma~\ref{eq:factor}. The product of
\(\tau(\mu)\) and \(\mathcal T(V)\) differs from
\(\mu V(0)\) by strictly less than \(|\mu|\) in the same norm.
For the latter factor the tail is uniformly small because the
\(V_i\) tend to zero, \(\tau\) is continuous, and each nonconstant
term comes from an element of the maximal ideal.
As \(G\) has positive last index, the terms \(H_iG^i\) have
distinct last indices for nonzero \(H_i\). Hence their sum has norm
\(B_t=\max_i|H_i|s_t^i\), the term of largest last index among
the maximizers contributing uniquely there. The identity
\[
          \mathcal T(Q)^q=\sum_i\tau(H_i)G^i
\]
follows from \(T^q=\tau(a')+G\). We obtain the strict comparison
\[
 \|f^q-C^{(q)}(a'+G)\|_t
    <|\mu|^q B_t=\|C^{(q)}(a'+G)\|_t
               =\|C(\beta+X)\|_{R_t}^q .
\]
Indeed \(V^{(q)}(a'+G)\) differs from \(V(0)^q\) by norm
below one. This also proves the norm assertion.

The comparison persists after translation by \(v\). The unit
contributes neither index. A root \(\alpha\) of \(Q\)
contributes the factor \(G-(\alpha^q-a')\), with last index
\(\iota_t(G)\) if \(|\alpha-\beta|\le R_t\), zero otherwise.
After translation this is \(G_v+\beta_v^q-\alpha^q\).
One has \(\|G_v\|_t=s_t\) by translation and its inverse with
constant removal. Thus the first index is \(\ell_t(G_v)\)
if \(|\alpha-\beta_v|<R_t\), zero also in case of equality.
Multiplicativity and Frobenius give both counts.

For \(t=|U^+|\) apply the argument to a nonzero \(Q_j\) alone.
The last index of \(\mathcal T(Q_j)^q\) is the last maximizing
index of \(Q_j^{(q)}(a'+Y)\) at \(\epsilon\), since \(G\)
has last index one. Being divisible by \(q\) and less than \(q\),
it is zero. Hence \(\mathcal T(Q_j)\) has strictly dominant
constant of norm \(|Q_j(\beta)|\) and evaluation at \(U^+\)
gives \(Q_j(T)\). The distinct last indices of
\(\mathcal T(Q_j)G^j\) now give the displayed maximum.
\end{proof}

\begin{corollary}[An exchange in the original variable]\ResultNode{An exchange in the original variable}\label{eq:exchangeP}
Take a prepared \(q,a\) and assume no best approximation has
distance outside \(|l^\times|\). There is a change as in
Theorem~\ref{eq:exchange} for which \(qP^+\le P\).
\end{corollary}
\begin{proof}
Choose \(c,b\in l\) with
\[
    |U-c|=|b|,\qquad |b|^q|U^q-a|<d^{2q},\qquad
              c=0\ \text{or}\ |U-c|<|c| .
\]
If \(d=|U|\) take \(c=0\). Otherwise take \(|U-c|\)
sufficiently close to \(d\) and below \(|U|\). When the distance
is larger than \(d\), a difference from a better approximant
supplies \(b\). At equality use the assumption. Set
\[
 T=(U-c)/b,\qquad a'=(a-c^q)/b^q,\qquad
 \lambda=(d/|b|)^q,\qquad C(X)=F(c+bX).
\]
The bound on \(\epsilon\) holds.
For every \(g\in l\) one has \(|a-g^p|\ge d^q\) by minimality
at \(q/p\), and equality holds for the infimum, since
\(|a-z^q|=|U-z|^q\) for \(z\in l\). Thus the distance of
\(a'\) to \(l^p\) is exactly \(\lambda\). Refine to include
\(a',b,c\) and make \(b\) and nonzero \(c\) monomial.
The expansion of \(F(c+bX)\) is restricted over this completed
ring since \(\max(|c|,|b|)<1\).

By Theorem~\ref{eq:transport} at \(v=U^+,\ t=|U^+|\),
\[
       qP^+\le qZ_f^{<}(U^+,t)
          =Z_F^{<}\bigl(U,|U^q-a|^{1/q}\bigr)\le P .
\]
Here the first inequality tests zero in the new coefficient
field. Even the closed disc at the last radius is contained in
\(D\), so the closed count also gives
\(q\iota_t(f)\le P\). In the backward direction one recovers
\(U=c+bT\).
\end{proof}

\subsection{A value outside the group}

We treat a best approximation \(c\in l\) with
\(|u|=d\notin |l^\times|,\ u=U-c\). Take \(c=0\) if
\(d=|U|\). First we describe the construction also used
to finish when \(P=0\).

\begin{lemma}[One lattice relation]\ResultNode{One lattice relation}\label{eq:relation}
For any \(c\in l\) with \(0<|u|\le |U|\),
refine the chart to contain \(c\), and write
\[
             F(c+Y)=\sum a_jY^j .
\]
There is a further refinement \(S_*\) on which all nonzero
\(a_i\) of a finite initial segment \(i\le J\) are completed
monomials \(E_i x^{m_i}\), and
\(a_j=\sum_{i\le J}g_{ji}a_i\) for \(j>J\) with
\(g_{ji}\in\widehat S_*\). The segment contains every maximizer
of \(|a_i u^i|\). Write \(j_0\) for one maximizer and
\(\mu=a_{j_0}u^{j_0}\).

There is a lattice basis of Laurent monomials
\(x'_1,\dots,x'_r,\zeta\) in \(u,x\), where the \(x'_i\)
have independent norms below one and
\[
                 \zeta=u^e/x^\nu,\qquad |\zeta|=1,\ e>0 .
\]
Each \(x_i\) and \(u\) is a product of strictly positive powers
of the \(x'_i\) and a nonnegative power of \(\zeta\). Each
nonzero \(x^{m_i}u^i\) for \(i\le J\) has form
\((x')^{N_i}\zeta^{B_i}\) with nonnegative exponents. All
their ratios to the term at \(j_0\) have nonnegative \(x'\)
exponents. Any finite further tests of nonnegative weight can
be included for this last conclusion.
\end{lemma}
\begin{proof}
Translation converges in the completed chart since \(|c|<1\)
and the old coefficients are bounded. Use finite generation of
the coefficient ideal before applying Lemma~\ref{eq:refine}.
The given expressions for the tail show
\(|a_j u^j|\le|\mu|\,|u|^{j-J}\).
The map from the exponent lattice to \(\mathbb R\) given by
minus the logarithm of the norm has rank \(r\), since the
total rational rank stays \(r\). Its kernel has one primitive
generator, which we orient to have positive \(u\)-entry \(e\).
Apply the cone argument of Lemma~\ref{eq:adapt} on the quotient
lattice to the finite list of strictly positive weights. Lift
the resulting basis arbitrarily. Elements of weight zero use
only \(\zeta\). Replacing each lift \(x'_i\) by
\(x'_i\zeta^{-A}\) for one sufficiently large \(A\) raises the
unit exponent by \(A\sum N_i\) on every positive-weight entry.
An absolute term \(x^{m_i}u^i\) of weight zero already has
\(i=0,m_i=0\). This proves the sign assertions.
\end{proof}

\begin{proposition}[Ramification and the possible second exchange]\ResultNode{Ramification and the possible second exchange}\label{eq:ram}
For a prepared \(q,a\) with the indicated best approximation
outside the group, there is a change of data with \(pP^+\le P\).
In fact \(e q_1 P^+\le P\) where \(e>1\) is the coordinate
order of Lemma~\ref{eq:relation}, \(q_1\) a power of \(p\)
possibly equal to one, and \(e q_1\mid q\).
\end{proposition}
\begin{proof}
Take the refinement of Lemma~\ref{eq:relation} also making
\(a-c^q\) and nonzero \(c\) monomial. Since
\(|a-c^q|=|u|^q\), one has \(e\mid q\) and
\(a-c^q=E_*x^{\nu q/e}\) with \(E_*\) a unit. The outside
condition implies \(e>1\). The order \(e\) is computed modulo
the subgroup generated by the boundary norms. It may exceed the
order modulo the full group.

Choose a coefficient field \(K\) of \(\widehat S_*\) lifting
the residue basis by Lemma~\ref{eq:basis}. Let \(k_1\) be the
lift in \(K\) of the residue image of \(k'\). This is a uniform
change of ground since differences lie in the maximal ideal,
whose finite generators all have norm below one. The field
\(K\) is finitely generated over \(k_1\) of transcendence degree
\(s\). Set
\[
        l_1=K(x',y),\qquad S_1^0=K[x',y]_{(x',y)}.
\]
Here \(l_1(\zeta)\) is dense in \(M\). Indeed it contains
\(x,y,u\), so its closure contains the old completed chart
\(K[[x,y]]\) and \(U\). Its coefficient field \(l_1\) has degree
at most \(n\) in transcendence over \(k_1\), and \(x',K\)
supply the required values and residues. Lemma~\ref{eq:count}
gives equality and algebraic independence of \(x',y\) over \(K\).
Thus \(S_1^0\) is a chart. As affine model take a finite set
of field generators for \(K/k_1\) with \(x',y\) adjoined,
localizing at the centre.

We record the series on this very chart. Write
\(x_i=(x')^{A_i}\zeta^{b_i}\), \(u=(x')^A\zeta^{b_0}\).
For \(g\in K[[x,y]]\), let \(\Gamma(g;Z)\) substitute
\((x')^{A_i} Z^{b_i}\) for \(x_i\), leaving \(y\) fixed.
Each old term of order \(m\) has new order at least \(m\)
and \(Z\)-degree at most \(m\max b_i\). Thus the series is
restricted over \(\widehat S_1^0\), even adically, and evaluates
at \(\zeta\) to \(g\). Put \(J_i(Z)=\Gamma(E_i;Z)(x')^{N_i}Z^{B_i}\)
for the nonzero initial coefficients, omitting the others. Define
\[
 C(Z)=\sum_{i\le J}J_i(Z)
   +\sum_{j>J}\sum_{i\le J}
       \Gamma(g_{ji};Z)J_i(Z)\big((x')^A Z^{b_0}\big)^{j-i}.
\]
The extra order \(j-i\) gives convergence in the restricted
ring, with \(C(\zeta)=\psi\). For a unit \(E_i\) only its
residue survives upon reducing \(\Gamma(E_i;Z)\). Hence after
division by \(\mu\) only maximizing initial terms contribute
to the reduction of \(C(\zeta X)\). On these terms all \(N_i\)
are equal and
\(i-j_0=e(B_i-B_{j_0})\). In particular distinct maximizing
indices give distinct powers. We obtain the identity of Laurent
polynomials
\[
 \overline{F(c+uX)/\mu}
   = X^{j_0-eB_{j_0}}\,\overline{C(\zeta X^e)/\mu}.
\]
Here the bars act on the coefficients in \(\Omega\).
Thus \(\|C\|_1=|\mu|\). The old disc corresponds to
\(|X-1|<1\). Taking orders at one, using
\(X^e-1=(X-1)^e\), gives
\[
                    P=e\,Z_C^{<}(\zeta,1).
\]

If \(|\zeta-c_2|<1\) for some \(c_2\in l_1\), take \(q_1=1\).
Refine \(S_1^0\) to contain \(c_2\), making it and the old
parameters monomial. Use \(l_1,\ U^+=\zeta-c_2\) and the
series \(C(c_2+Y)\). The expansion is allowed at a unit
because \(C\) is restricted. Then \(P^+\le Z_C^{<}(\zeta,1)\).

Otherwise \(|\zeta^{q/e}-E_*|<1\). Replacing \(E_*\) by
its residue representative in \(K\), we see that some power
works. Choose the least \(p\)-power \(q_1>1\) with
\(|\zeta^{q_1}-a_1|<1\), \(a_1\in l_1\). Thus
\(q_1\mid q/e\) and \(\operatorname{dist}(a_1,l_1^p)=1\)
by minimality. Apply Theorem~\ref{eq:exchange} on a refinement
\(S_1\) of \(S_1^0\) with \(T=\zeta,\ q=q_1,\ a'=a_1,\ \lambda=1\),
using the series \(C\) just constructed. In this folded case
\(|h|=1\). Letting \(t\) tend up to one in
Theorem~\ref{eq:transport} gives
\(q_1 Z_f^{<}(0,1)=Z_C^{<}(\zeta,1)\), since
\(|\beta-\zeta|<1\). This proves the claimed bound.

In either case \(\zeta\) is a unit of the local ring at the
new centre and \(x',y\) belong to its completion. In the folded
case use recovery on \(S_1\) and transport its boundary first.
The \(x'\) are monomials in that boundary times units in \(S_1\),
so remain monomial in the completion. Thus \(x,u\) are monomial
there, \(K[[x,y]]\) lies there, and \(U=c+u\) does too.
\end{proof}

\subsection{Termination and the return to the original model}

At a prepared centre choose Corollary~\ref{eq:exchangeP} or
Proposition~\ref{eq:ram}. Otherwise use Lemma~\ref{eq:prepare},
following its second change immediately by one of these two
operations on the specified pair, even if the intervening count
has become zero. While \(P>0\) the pair \((P,H)\) decreases
lexicographically after at most two changes. We reach \(P=0\)
in finitely many steps.

\begin{lemma}[The terminal chart]\ResultNode{The terminal chart}\label{eq:endchart}
At \(P=0\) there is a chart \(R_0\) of \(l(U)/k'\) containing
\(S[U]\), making the parameters of \(S\) and \(U\) monomial,
with \(\psi\) monomial in \(\widehat R_0\). Every element of
\(R_0\) has a monomial denominator over \(S[U]\).
\end{lemma}
\begin{proof}
Choose \(c\) with \(|U-c|\le |z-U|\) for all zeros in the
open unit disc. At attainment take a best approximation,
using zero if \(d=|U|\). Otherwise only finitely many zeros
satisfy \(|z-U|<|U|\), and all their distances exceed \(d\).
Choose \(|U-c|\) sufficiently close to \(d\), below \(|U|\).

Apply Lemma~\ref{eq:relation} with this \(c\), making nonzero
\(c\) monomial and including the exponents of \(u/c\) as an
additional test when \(c\ne0\). Take the local ring \(R_0\) at
the centre of \(S_*[x',\zeta]\). This is a chart. Indeed its
fraction field contains \(u\), and \(\bar\zeta\) is algebraic
over \(\kappa(S_*)\) since the residue transcendence degree
has not increased. Lift its monic minimal polynomial to \(H_*\)
over \(S_*\). The maximal ideal is generated by
\(x',y,H_*(\zeta)\), since modulo these generators the quotient
is a quotient of the residue field extension just described.
The number of generators equals the dimension by the dimension
formula. This proves regularity without any separability
requirement on the residue field. For nonzero \(c\), \(u/c\)
lies in the maximal ideal by the extra test, so \(U\) is associated
to \(c\). Otherwise \(U=u\) is monomial directly.

Every \(a_i u^i/\mu\) through \(J\) belongs to the completion.
For \(j>J\) use
\[
              a_j u^j/\mu=\sum_{i\le J}
                     g_{ji}(a_i u^i/\mu)u^{j-i}.
\]
Thus \(\psi/\mu\) belongs to \(\widehat R_0\).
If its norm were below one, the reduction of \(F(c+uX)/\mu\)
would vanish at one, giving a zero within \(<|u|\) of \(U\).
The choice of \(c\) excludes this. Thus \(\psi/\mu\) is a unit.

Finally \(x',\zeta\) are Laurent monomials in \(x,u\), so powers
of \(ux_1\cdots x_r\) clear their denominators over \(S_*[U]\).
These denominators are monomial in \(R_0\). Clear the finitely
many coefficients over \(S\) by the refinement property.
Localizing at the centre introduces only units, hence still
permits monomial denominators.
\end{proof}

Write \(i=0,\ldots,N\) for the successive stages, with \(S_i,U_i\)
their chart and variable. Use a star for a refinement immediately
before a change. The intermediate chart \(S_1^0\) and its
refinement inside a ramified operation will be denoted here
by \(S_{\rm int}^0,S_{\rm int}\).

\begin{lemma}[One refinement for the entire chain]\ResultNode{One refinement for the entire chain}\label{eq:simultaneous}
There is a toric refinement \(R\) of \(R_0\) with completion
\(A\) and full boundary product \(z\) such that
\(\widehat S_i,U_i\) lie in \(A\). All the \(U_i\) and all chart
boundary coordinates are monomial in \(A\). The maximal ideals
of all \(S_i\), of the starred and intermediate charts, and of
the centred rings of \(S_i[U_i]\), map into \(zA\).

For any translation, \(\eta/\phi(h)\in zA\). For an adjoining
of a separable root \(a\) with polynomial \(f\) in
Lemma~\ref{eq:prepare}, define
\[
 t=
 \begin{cases}
 U_{i+1} & q=1,\\
 (U_{i+1}-c)^q & q>1,\ \text{next step ramified},\\
 b^q\phi(h)U_{i+2}&q>1,\ \text{next step an exchange}.
 \end{cases}
\]
Then \(t^{m-1}f^{[m]}(a)/f'(a)\) belongs to \(A\) for \(m\ge2\),
and to \(zA\) in the first and third cases.
\end{lemma}
\begin{proof}
Before refining, start at \(\widehat R_0\) and work backwards.
The preceding backward inclusions give all the required ring
inclusions. A norm one element of any of the centred rings is
a unit. The parameters of a chart before refinement become
monomial in the refinement. At a translation the images of
the parameters become monomial in the next chart, and the
old boundary coordinates differ from their images by units.
At a ramified step \(u\) and the old boundary coordinates
are monomial by the lattice identities. This proves boundary
monomiality inductively.

For each \(U_i\) first prescribe a monomial \(b_i\) of its
norm. Start with \(b_N=U_N\). In a separable adjoining use \(a\)
if \(q=1\) and \(b_{i+1}\) otherwise. In an exchange or ramified
step use \(c\) when nonzero, and otherwise use \(b\) or \(u\),
respectively. All these prescriptions are monomials already.
Include in a finite list
\begin{enumerate}
\item the \(b_i\), all monomial parameters just described,
including the transported parameters, and the boundary of \(R_0\),
\item \(b_{i+1}/a\) at a change with \(q=1\), \(b/c\) and \(u/c\)
where defined at an exchange and ramified change, respectively,
\item \(b_{i+1}/\phi(h)\) at each translation out of stage \(i\),
including a fold,
\item the nonzero Hasse ratios in the assertion, with the \(U_j\)
in the definition of \(t\) replaced by \(b_j\) in the first and
third cases.
\end{enumerate}
Every listed ratio is of monomials, with norm at most one.
For the last claim use
\[
         f(a+X)=f'(a)X\prod_{a'\ne a}(1+X/(a-a')) .
\]
Each conjugate distance is at least \(d^q\) at the adjoining.
The scale in the last list has norm less than \(d^q\) in the
first case, equal to \(d^q\) in the ramified case and
\(|b|^q|h||\eta|=|U_i^q-a|<d^q\) in the exchange case.

Apply the cone construction of Lemma~\ref{eq:adapt} in \(R_0\)
to the exponents, allowing units of its completion. The new
chart has monomial denominators over \(R_0\) and contains every
listed quotient in its completion, divisible there by \(z\)
for strict inequalities. Units in the old completion stay units.
Now \(U_i/b_i\) is a unit by descending induction. For \(q=1\)
it is \(1+U_{i+1}/a\). In the two changes with \(c\ne0\) use
\(1+(b/c)T\) or \(1+u/c\). With \(c=0\) use \(T\) or one.
An unchanged variable needs no new test.
Thus \(\eta\), associated to \(U_{i+1}\), satisfies the stated
ratio condition. The Hasse conditions also follow.

There is one exception to monomiality of the chart parameters
used in this argument. A nonboundary parameter \(w\) selected
for an ordinary translation need not be monomial. But
\(w=\phi(w)+U_{i+1}\) lies in \(zA\) by the tests on the
transported parameters and on \(b_{i+1}\). All other small
parameters lie there by the monomial tests or the refinement
property. The centred ring of \(S_i[U_i]\) adds just \(U_i\)
to the ideal generators. This proves the maximal ideal assertion,
also for their completions by continuity and closedness of
\(zA\).
\end{proof}

\begin{proposition}[A separated root after its next change]\ResultNode{A separated root after its next change}\label{eq:paired}
With the data of Lemma~\ref{eq:simultaneous}, there is
\(\beta\ne0\) for each separable adjoining such that
\[
          (U_i^q-a)/\beta\in A,\qquad
          \beta^{m-1} f^{[m]}(a)/f'(a)\in zA\quad(m\ge2).
\]
\end{proposition}
\begin{proof}
Take \(\beta=t\) for \(q=1\). In the ramified case take
\(\beta=tz\). Indeed
\[
              \frac{U_i^q-a}{t}=1-E_*\,\zeta^{-q/e}
\]
belongs to the completed centred ring immediately after the
ramified step, by the backward inclusion and the fact that
\(\zeta\) is a unit there. It has norm below one by preparation
at the intervening stage. Thus it lies in \(zA\).
The extra \(z\) in \(\beta\) now supplies \(z^{m-1}\) in the
Hasse ratio, even at equality in the conjugate bound.

In the exchange case take \(\beta=t\). We have
\[
            T^q-a'=\eta(h+\eta V),\qquad
            \phi(h)=h+\eta W,\qquad V,W\in A,
\]
by the convergent translation series, since \(\eta\in zA\).
Thus
\[
 \frac{U_i^q-a}{b^q\phi(h)U_{i+2}}
      =\frac{\eta}{U_{i+2}}
             \left(1+\frac{\eta}{\phi(h)}(V-W)\right)\in A .
\]
The required Hasse bounds hold by the preceding lemma.
\end{proof}

\begin{proposition}[Forward approximation]\ResultNode{Forward approximation}\label{eq:forward}
In \(A\) every element of \(R\) can be approximated modulo each
\(z^m A\) by fractions over \(B\) with denominator monomial in \(A\).
\end{proposition}
\begin{proof}
Let \(\mathcal D\) be the elements so approximable. This is a
\(z\)-adically closed subring. Moreover \(g,h\in\mathcal D\),
\(h\) monomial and \(g/h\in A\) imply \(g/h\in\mathcal D\).
Indeed choose \(k\) with \(h\mid z^k\). A fractional
approximation to \(h\) modulo \(z^{m+k+1}\) differs from \(h\)
by a multiple of \(hz^{m+1}\), hence is associated to \(h\).
Taking the quotient of approximations of the two entries to
this accuracy gives the result, since the numerator of the
approximation to \(h\) is also monomial.

The original \(S_0,U_0\) lie in \(\mathcal D\) by the denominator
property. The property passes to all refinements by this division
rule, and to completions whenever the maximal ideal maps to
\(zA\). We show it passes through each change.

For the separable adjoining apply Newton iteration for \(f\)
starting at \(U_i^q=a+\beta \xi_0\) from
Proposition~\ref{eq:paired}. Put
\(e_m=\beta^{m-1}f^{[m]}(a)/f'(a)\) for \(m\ge2\).
At \(a+\beta\xi\) with \(\xi\in A\) the derivative is
\[
                f'(a)(1+\sum_{m\ge2}m e_m\xi^{m-1}),
\]
a monomial. The correction is
\(\beta\xi(1+\sum e_m\xi^{m-1})/(1+\sum m e_m\xi^{m-1})\).
Here \(\beta\in A\) by construction. Thus every iterate belongs
to \(\mathcal D\) by division, since the coefficients of \(f\)
do. The next normalized error lies in \(z\xi^2 A\).
Consequently \(a\in\mathcal D\), and so is the new variable.
No divisibility of \(\beta\) inside \(\mathcal D\) was assumed.

At an exchange \(T=(U-c)/b\) belongs to \(\mathcal D\).
In a ramified change \(u=U-c\) is monomial and belongs to
\(\mathcal D\), so \(x',\zeta\) do by Laurent division.
The coefficient field \(K\subset\widehat S_*\) lies there as
well. Thus \(S_{\rm int}^0\), then the actual intermediate
refinement lie there. In the unfolded case this gives \(c_2\)
and the new variable. In a fold the input to translation is
\(T=\zeta\).

For either translation, all \(D_i a'\) lie in \(\mathcal D\)
using the chart on which the translation was chosen.
The element \(h\) is associated to the monomial \(\phi(h)\)
since \((\phi(h)-h)/\phi(h)\in zA\). Thus \(\eta/h\in zA\).
Iterate from zero using
\[
        v\longmapsto\frac{T^q-a'-\sum_{j\ge2}(D_j a')v^j}{h}.
\]
This fixes \(\eta\). On \(\eta A\) the difference of the images
of \(v,v'\) lies in \((v-v')(\eta/h)A\), by factoring every
difference of powers. It therefore maps \(\eta A\) into itself,
and successive errors gain a factor \(z\). Every iterate lies
in \(\mathcal D\) by closedness and monomial division. Hence
\(\eta\in\mathcal D\). The series defining \(\phi(g)\) now
puts each transported chart element there. The new variable
is \(-\eta\) or \(-\eta/(1+\eta)\), also in \(\mathcal D\).

In every case the successor chart follows by its specified
monomial denominators. This proves the induction. Apply the
division rule once more to Lemma~\ref{eq:endchart} and the
last toric refinement. It gives \(R\subseteq\mathcal D\).
\end{proof}

\begin{theorem}[Uniformization in one more variable]\ResultNode{Uniformization in one more variable}\label{eq:chartstep}
The one-variable assertion of \S\ref{eq:one} holds, including approximation
of all the parameters. One can take the complete ring to be
\(A=\widehat R\) for a chart as in \S\ref{eq:step} of a dense
thick field in \(M\) over a uniformly close copy of \(k\).
The parameters and residue basis lifts of \(R\) form a
\(p\)-basis of \(M\), and for some \(a\ge0\) one has
\(z^{pa}A\subset A^p[\tau]\) with the original basis
\(\tau\subset B\). Under its induction hypothesis \(l(U)/k\)
admits monomial chart uniformization.
\end{theorem}
\begin{proof}
Take a \(p\)-basis of \(k\) together with algebra generators
of \(B/k\). They generate \(L\) over \(L^p\). A maximal
\(p\)-independent sublist is therefore an absolute \(p\)-basis
\(\tau\) in \(B\). Since \(B\) is finite over \(B^p\), clearing
the denominators in the box expansions of module generators
gives a conductor \(b_0\). Run the construction with \(\psi=b_0 f\).
In the resulting complete regular local \(A\) the product is
monomial. Both factors belong to \(A\), so both are monomial
by factoriality. The desired dense ring is \(R\), by
Proposition~\ref{eq:forward}. Its parameters and residue field
are those of the completion, with the asserted ranks by the
chart condition and equality of the residual grounds. This
proves the assertion of \S\ref{eq:one}. The basis assertion follows by thickness of
the final field, and the uniform power by the saturation in the
proof of Proposition~\ref{eq:adjoin}. That proposition concludes.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{eq:pftolu}
The absolute polynomial family assertion \ref{eq:pff} through
degree \(n_0\) over all \(F\)-finite grounds of characteristic
\(p\) implies monomial chart uniformization for all thick
function fields through degree \(n_0\) over these grounds.
\end{corollary}
\begin{proof}
In Theorem~\ref{eq:reduction} apply Theorem~\ref{eq:terminal}
for the slice and Theorem~\ref{eq:chartstep} for the variable.
\end{proof}
\sectionbreakifneeded
\section{A prescribed final chart and the coefficient field}\label{fr:chain}

The proof of \cite[Proposition 14.14]{F} above starts with a
particular terminal chart. Two questions arise when reusing the
construction. Can one impose all the divisions on a prescribed
target, keeping an earlier spanning tuple? In a ramified step,
which divisions actually force the new coefficient field into
the fraction closure? Here are the more general conclusions
obtained in reconstructing that proof.

\subsection{Which completion enters the division?}

In a complete real-valued nonarchimedean field \(\Omega\) put
\(I_B=\{f\in B:|f|<1\}\) for a bounded subring \(B\). Write
\(C_d(B)\) for limits in \(\Omega\) of sequences \(f_i\in I_B^d\)
with \(f_{i+1}-f_i\in I_B^i\), and \(H(B)=C_0(B)\).

\begin{lemma}\ResultNode{Lemma}\label{fr:filtered}
Let \(S\subset H(R)\) be a subring, \(\lambda\in\Omega^\times\),
\(a,b\ge0\). Then
\[
 \lambda^{-1}I_S^a\subset C_b(R)
 \ \Longleftrightarrow\
 \lambda^{-m} C_{ma+n}(S)\subset C_{mb+n}(R)
                       \quad(m,n\ge0).
\]
One has \(C_n(H(R))=C_n(R)\). If \(R/I_R\) is a field, \(H(R)\)
is henselian local with this residue field. For \(R\) Noetherian
local dominated by the valuation, \(H(R)\) is the image of the
adic completion and its adic and valuation topologies agree.
\end{lemma}
\begin{proof}
Termwise operations give a multiplicative filtration with
\(C_1(R)=I_{H(R)}\), since a convergent sequence eventually has
the residue of its limit. Suppose \(s_0\in C_d(R)\),
\(s_{i+1}-s_i\in C_{d+i}(R)\) and \(s_i\to s\).
Take defining sequences for \(s_0\) and each increment.
At stage \(k\) sum the representatives of \(s_0\) and the
first \(k\) increments at a common index \(j_k\ge k\), strictly
increasing and large enough for errors at most \(2^{-k}\).
The resulting sums lie in \(I_R^d\) and tend to \(s\).
The old terms change by elements of \(I_R^k\) and the next
term belongs to \(I_R^{d+k}\). This proves \(s\in C_d(R)\).

Multiplication gives the indicated conclusion first with
\(I_S^{ma+n}\) in place of \(C_{ma+n}(S)\). Shift a defining
sequence by \(ma+n\) places and divide by \(\lambda^m\).
The assertion just proved applies with \(d=mb+n\).
Constant sequences give the converse. Take \(a=b=0\) and
\(\lambda=1\) for iteration. In particular geometric series in
any small element converge in \(H(R)\). This gives localness by
lifting inverses of residues. Newton iteration at a simple
residue root of a monic polynomial has successive increments
in \(C_{2^i}(R)\), of norm at most the initial error to the
power \(2^i\), by the usual quadratic error identity. The
same argument gives the required root in \(H(R)\).

If \(I_R\) is finitely generated, a bound \(c<1\) on the
generator norms bounds \(C_n(R)\) by \(c^n\), giving evaluation
of the adic completion onto \(H(R)\). For \(R\) Noetherian
local as stated the quotient is complete Noetherian local by
\cite[\stacks{05GH}, \stacks{00MA}]{Stacks}. In it the ideals
\(\{|f|\le2^{-j}\}\) decrease to zero. Chevalley's lemma
\cite[p.~159]{frH} applied to the ring as finite module over
itself puts them eventually inside each power of the maximal
ideal. The reverse comparison follows from \(c^n\).
\end{proof}

In particular \(H(R)\) in the last assertion is valuation closed,
even if evaluation has kernel. Without finite generation, let \(R\)
be the union of the valuation rings of
\(\mathbb F_p((t^{1/p^j}))\) in the completion of the union of
these fields. Then \(I_R^2=I_R\) by extraction of roots.
The inverse limit of the adic quotients is \(\mathbb F_p\)
whereas \(H(R)\) is the entire valuation ring of the completion,
by approximation with the same residue.

Assume \(R/I_R\) a field, fix nonzero \(x_i\in I_R\), \(1\le i\le r\),
\(r>0\), and put
\[
 H=H(R),\quad z=\prod_i x_i,\quad \mathcal M=H^\times x^{\mathbb Z^r}.
\]
For \emph{any} subring \(A\subset\Omega\) put
\[
 B_0=H\cap (A\cap\mathcal M)^{-1}A,\qquad
 D=D(A,H)=\bigcap_{m\ge1}(B_0+z^m H).
\]
Thus the fractions themselves must be in \(H\). The monomials
in \(\mathcal M\) allow negative exponents.

\begin{proposition}\ResultNode{Proposition}\label{fr:frac}
\(D\) is local with maximal ideal \(I_D\).
If \(g,h\in D,\ h\in\mathcal M,\ g/h\in H\), then \(g/h\in D\).
For \(J_n=D\cap z^nH,\ n>0\), one has
\(D=\varprojlim D/J_n\), and \((D,J_n)\) is a henselian pair.
Consequently \(D\) is henselian if and only if \(D/J_n\) is.
If \(z\in D\), then \(J_n=z^nD\).
\end{proposition}
\begin{proof}
For division take the approximations in the proof of
Proposition~\ref{eq:forward} to precision \(m+k+1\) with
\(z^k/h\in H\). The approximation to \(h\) is \(h\) times
\(1+z^{m+1}e,\ e\in H\), hence monomial. The quotient of
the two approximations differs from \(g/h\) by an element of
\(z^{m+1}H\), so lies in \(H\) and has monomial denominator
in \(A\). This gives division, including inversion of units
of \(H\) lying in \(D\), and proves the assertion when \(z\in D\).

For compatible lifts \(u_n\in D\), write
\(u_{n+1}-u_n=z^n v_n,\ v_n\in H\). Their limit differs from
\(u_n\) by \(z^n\sum_{j\ge0}z^jv_{n+j}\in z^nH\) by
Lemma~\ref{fr:filtered}. It is therefore in \(D\), uniquely by
boundedness. Transition maps are onto with nilpotent kernel,
since \(J_n^q\subset J_{nq}\). Apply
\cite[\stacks{0CT7}]{Stacks}. Simple roots lift first to
the quotient and then by lifting the coprime linear and
complementary factors. Conversely lift the monic polynomial
from the quotient to test the simple-root property there.
\end{proof}

For example, in characteristic three take \(R\) at the origin of
\(\mathbb F_3[x,y]\), with monomial weights \(1,\sqrt2\), sole
boundary \(x\) and \(A=\mathbb F_3[x,y]\). Distinct term weights
give \(H=\mathbb F_3[[x,y]]\). Then
\(D=\mathbb F_3[y]_{(y)}[[x]]\). In each permitted fraction
cancel the denominator's power of \(x\) from the numerator
using membership in \(H\). The remaining denominator has
nonzero constant term, giving one inclusion by expansion in
\(x\). Clearing denominators on truncations gives the other.
Modulo \(x\), the simple residue root one of \(T^2-1-y\)
cannot lift, by the odd order at \(y=-1\). Thus \(D\)
need not be henselian.

\subsection{The step with given divisibilities}

Use the charts of \S\ref{eq:step} inside \(\Omega\) of
characteristic \(p\), writing \(S,U\) for a state, \(Z\)
for the centred localization of \(S[U]\), and \(+\) for its
successor. All inclusions of completions below mean inclusions
of their images \(H(-)\). A refinement \(P\) contains \(S\),
makes every parameter of \(S\) monomial and has monomial
denominators over its affine model. More generally, whenever
we require denominators over a given ring \(B\), it suffices
that every element of the specified affine chart algebra be
a fraction over \(B\) with denominator a chart monomial.
For example the chart algebra may be a subring of \(B[t/b]\)
for a finite tuple \(t\) and one monomial \(b\in B\). No
boundedness of all of \(B[t/b]\) is necessary.

Retain precisely the following data from the changes in
\S\ref{eq:step}. There is no condition on the zero count.
Every change starts with a refinement \(P\).
\begin{enumerate}
\item A separable adjoining as in Lemma~\ref{eq:prepare}
uses \(a\in S_+\), \(f\in P[X]\), \(f(a)=0\), \(f'(a)\ne0\).
Here \(P\subset S_+\), with its parameters, \(a\ne0\) and
the nonzero \(f^{[i]}(a)\), \(i>0\), monomial there.
The denominator condition on \(S_+\) is over \(P[a]\).
For \(q=1\), \(U_+=U-a\) with norm strictly below both
\(d=\operatorname{dist}(U,l)\) and all other root distances
from \(a\). For a higher power \(q\) of \(p\), \(U_+=U\),
\(|U^q-a|<d^q\), and the other distances are at least \(d^q\).
\item In ramification and exchange, use \(q>1\) a power of
\(p\), \(a\in l\), \(|U^q-a|<d^q\), \(c\in P\),
\(u=U-c\), \(P\subset H(Z_+)\). Nonzero \(c\) is monomial
in \(P\) and \(|u|<|c|\) then.

For ramification assume \(|u|=d\), \(a-c^q\) monomial in \(P\),
and the identities of Proposition~\ref{eq:ram} between
\((x_P,u)\) and \((x',\zeta)\), allowing integral Laurent
exponents in both directions, with \(u=(x')^A\zeta^B,\ A\ge0\). Thus \(|\zeta|=1\)
and \(x'\) have independent values. Use
\(S_{\rm int}^0=K[x',y_P]_{\rm cen}\) with the coefficient
field \(K\subset H(P)\) lifting the residue basis \(W_P\).
Require \(x_P\) monomial in \(H(Z_+)\) relative to the
successor boundary. Without a fold, \(S_{\rm int}^0\subset S_+\)
with all its parameters monomial there, \(S_+\) has denominators
over \(S_{\rm int}^0\), and \(U_+=\zeta-c_2\) with \(c_2\in S_+\).
A fold uses translation on a refinement \(P_1\) of
\(S_{\rm int}^0\), with \(T=\zeta\).

For exchange take \(b\in P\) monomial with \(|b|=|u|\),
\(T=u/b\), \(a'=(a-c^q)/b^q\in P\). Use translation on \(P\).
\end{enumerate}

On the ring \(P^*\) of either translation take the Hasse
substitution of Theorem~\ref{eq:exchange}. Only its identities
on the coordinates and the convergent expansion
\(\phi(g)=\sum D_i(g)\eta^i\) with \(D_i(g)\in H(P^*)\) are used.
Require \(a',h=D_1a'\in P^*\), \(\phi(a')=T^q\),
\(|\eta|<|h|\), with \(a',q\) replaced by the folded data
and \(|h|=1\) in a fold. Require \(P^*\subset H(Z_+)\),
the prescribed ordinary or logarithmic formula for \(U_+\),
and \(\phi(P^*)[T]\subset S_+\) with denominators over this
subring. The images of the parameters and \(\phi(h)\) must
be monomial in \(S_+\). It is essential to transport the
derivative here. For example \(a'=1+w\) in logarithmic mode
has \(h=w\) but \(\phi(h)=w(1+\eta)\).

\paragraph{Tests in a fixed target.}
Require \(H(Z),H(Z_+)\subset H\), with both chart boundaries
in \(\mathcal M\). Choose \(\beta,\beta_+\in\mathcal M\) with
\(U/\beta,\ U_+/\beta_+\in H^\times\). A pair \((g,h)\)
with nonzero denominator must give \(g/h\in H\) if
\(|g|\le|h|\), and \(g/h\in zH\) if strict. Ignore zero
denominators. Test
\begin{itemize}
\item the parameters of \(S,P\) and both scales against one,
\item for recentring (\(q=1\)), \((\beta_+,a)\) and
\((\beta_+^{i-1} f^{[i]}(a),f'(a))\) for \(i\ge2\),
\item for ramification, \((u,c)\) and the parameters of
\(S_{\rm int}^0\) against one,
\item for exchange, \((b,c)\),
\item at either translation, \((\beta_+,\phi(h))\) and the
transported parameters of \(P^*\) against one.
\end{itemize}
For a higher-power adjoining require separately a nonzero
\(t\in\Omega\) with
\[
 (U^q-a)/t\in H,\qquad
 t^{i-1} f^{[i]}(a)/f'(a)\in zH\quad (i\ge2).
 \tag{*}
\]
In this individual step \(t\) need not even belong to \(H\).

\begin{proposition}[Forward implication]\ResultNode{Forward implication}\label{fr:step}
For every target as in Proposition~\ref{fr:frac}, every
subring \(A\subset\Omega\) and every step satisfying these
tests, \(S[U]\subset D\) implies \(S_+[U_+]\subset D\).
In particular a starting state with \(U\in A\cap H\) and
denominators over \(A\) is admissible if \(H(Z)\subset H\)
and its boundary belongs to \(\mathcal M\).
\end{proposition}
\begin{proof}
A chart in \(H\) with boundary in \(\mathcal M\) has all its
monomials in \(\mathcal M\), since inverses of the unit factors
are present too. Denominators over a subring of \(D\) put the
chart in \(D\) by Proposition~\ref{fr:frac}, first on the
affine algebra and then by norm-one localization. Denominators
over \(A\) give the same conclusion directly on the affine
algebra. Also \(H(B)\subset D\) if \(B\subset D\) and
\(I_B^k\subset zH\) for some \(k>0\). Indeed Lemma~\ref{fr:filtered}
gives accuracy \(z^mH\) for approximants past order \(km\).
In particular arbitrary series over \(D\) evaluated on
\(D\cap zH\) stay in \(D\). The same holds for inverse series
to \(X+\sum_{i\ge2}e_i X^i\), \(e_i\in D\), by recursive
coefficient comparison. Thus a value in \(D\) of this series
at \(X\in zH\) recovers \(X\) in \(D\).

At a translation any old boundary coordinate equals its
image or \((1+U_+)\) times its image. For a moved ordinary
parameter \(w=\phi(w)+U_+\), both summands belong to \(zH\).
Thus \(P^*\) has monomial boundary in the target and
\(I_{P^*}\subset zH\), including in a fold. These facts,
and the inclusions in the step data for the other cases,
always give \(P\subset D\).

For recentring the separated-root product in
Lemma~\ref{eq:simultaneous} gives (*) with \(t=\beta_+\).
For either adjoining start Newton iteration at \(U^q\).
Write \(e=X-a\) for the current error. If \(e\in H\)
and \(e/t\in H\), then
\[
 f'(X)/f'(a)\in1+zH,\qquad
 f(X)/f'(a)\in e(1+zH)
\]
by (*). Thus \(f'(X)\) is monomial, the correction lies in
\(H\) and the new error lies in \(ezH\). Consequently each
iterate lies in \(D\) by division and \(a\in D\) by closure.
This argument never uses integrality of \(t\).

In ramification \(I_P\subset zH\) gives \(K\subset D\).
Both \(u,\zeta\) are monomial in the target, since \(\zeta\)
is a unit of \(Z_+\) and \(x'\) is monomial there or after
passage to \(H\) through \(P_1\). Thus the Laurent expressions
for \(x',\zeta\) in \(u,x_P\) give \(x',\zeta\in D\), separating
positive and negative powers before division. This puts the
intermediate chart and its refinement, when present, in \(D\).
It concludes the unfolded case by the denominator condition
and subtraction of \(c_2\).

Now \(T\in D\) for a fold and for exchange, the latter by
division by \(b\). Also \(H(P^*)\subset D\).
The formulas \(U_+=-\eta\) or \(-\eta/(1+\eta)\) and the
bounds on \(h\) give
\[
 |\beta_+|=|\eta|<|h|=|\phi(h)|,\qquad
 \eta/\phi(h)\in zH.
\]
Indeed \(|\phi(h)-h|\le|\eta|\), and \(\eta/\beta_+\)
is a unit by the formula for \(U_+\). The Taylor tail now
gives \(h/\phi(h)\in1+zH\), so \(h\) is monomial and
\(L=\eta/h\in zH\). Apply the inverse-series assertion to
\[
 (T^q-a')/h^2=L+\sum_{i\ge2} (D_i a') h^{i-2} L^i .
\]
The right side lies in \(H\), so division puts the left side
in \(D\). We obtain \(L,\eta\in D\), hence \(\phi(P^*)\subset D\)
and \(U_+\in D\). In all cases the final denominators give
\(S_+\subset D\).
\end{proof}

The translation argument alone requires only
\(H(P^*)\subset D,\ T\in D,\ \phi(h)\in H\cap\mathcal M\),
the coordinate and Taylor identities with \(|\eta|<|h|\),
\(U_+\in H\) small, a scale \(\beta_+\) with unit quotient,
and the strict derivative test when applicable. Indeed
\(\eta/\phi(h)\in zH\) already puts \(\eta\) in \(zH\).
Here the exponent \(q\) in the equation may be any nonnegative
integer.

\begin{example}[Equality at the derivative]\ResultNode{Equality at the derivative}\label{fr:tie}
The strict inequality cannot simply be relaxed in this argument.
Use weights \(1,\sqrt2\) on \(x,y\), both boundary elements of
the target on \(\mathbb F_4[x,y]\) at the origin, with
\(H=\mathbb F_4[[x,y]]\). Take \(A=\mathbb F_2[[x,y]]\), so
\(D=A\) because the fractions and their limits are fixed by
conjugation of the constants. On the chart over \(\mathbb F_2\)
with boundary \(x\), translate the ordinary coordinate \(y\)
by \(\eta=\alpha x,\ \alpha^2+\alpha+1=0\). For
\(a'=xy+y^2,\ h=x,\ q=1\) we get \(T=a'+x^2\) and
\(\phi(h)=x\). The displacement \(U_+=-\eta\) has scale \(x\)
and unit quotient. The strict derivative test is inactive.
Yet \(\eta\notin D\), and \(\eta/(xy)\notin H\).
\end{example}

\subsection{One change of the terminal chart}

\begin{theorem}\ResultNode{Theorem}\label{fr:fullchain}
Give a finite chain of these changes with states indexed by
\(0,\dots,N\), each higher-power adjoining followed immediately
by ramification or exchange for the same \(q,a\). Start with a
regular target chart \(R_0\) as in \S\ref{eq:step} over any
trivially valued ground with the required residue image. Require
\(H(Z_N)\subset H_0=H(R_0)\) and all parameters of \(S_N\)
and \(\psi\) monomial in \(H_0\). Prescribe a final monomial
\(\beta_N\) with \(U_N/\beta_N\in H_0^\times\).

One toric refinement \(R\) of \(R_0\) satisfies all the tests
simultaneously with scales \(\beta_i\) and auxiliary factors
\(t\). Its completed image \(H\) contains every \(H(Z_i)\),
and every state parameter and \(\psi\) is monomial there.
All state parameters satisfy the strict test against one.
One can include any extra finite list of pairs of monomials
of \(H_0\).

For every \(A\subset\Omega\) the implication
\(R_0\subset D(A,H)\Rightarrow R\subset D(A,H)\) holds.
Consequently, if inclusion of \(S_N[U_N]\) in \(D(A,H)\)
implies that of \(R_0\), then either the terminal or the
initial inclusion suffices to put \(R\) in \(D(A,H)\).
Monomial denominators of \(R_0\) over \(S_N[U_N]\) suffice
for this terminal implication.

The refinement keeps the ground, fraction field and residue
field. If the absolute coordinates of \(R_0\) were a \(p\)-basis
of the ambient completed field, the new coordinates are one too.
For a prescribed finite tuple \(\tau\) retain also the condition
\[
 \forall f\in H_0\quad \exists m\ge0\quad
 z_0^{pm} f\in\sum_{I_i<p}\tau^I H_0^p ,
\]
where \(z_0\) is the old boundary product. On \(H\) one
exponent for the new product then works for all elements.
\end{theorem}
\begin{proof}
The backward computation of Lemma~\ref{eq:simultaneous}
needs only the stated data. In detail \(U\) is respectively
\(U_++a,\ U_+,\ c+u,\ c+bT\), with \(u\) a product of
powers of \(x'\) and the unit \(\zeta\) in ramification.
Here \(u\in H_0\) since \(x'\) lies in \(H_0\) and \(A\ge0\). The inclusions of \(P\) put \(S[U]\) inside
\(H_0\), hence \(H(Z)\) too by Lemma~\ref{fr:filtered}.
The boundary of \(P\) is monomial there by the successor
conditions and the formula with \(1+U_+\) at a translation.
All parameters of \(S\) are therefore monomial. In a fold
the same reasoning applies to \(P_1\) and \(S_{\rm int}^0\).

Use the scales \(b_i\) in Lemma~\ref{eq:simultaneous} as
\(\beta_i\), starting instead at \(\beta_N\). On the list
of tests include every state parameter and scale against one.
In each matching pair starting at \(i\) include also the
Hasse pairs
\[
 \big(B^{m-1}f^{[m]}(a),\,f'(a)\big),\quad m\ge2,\qquad
 B=\begin{cases}
   u^q &\text{in ramification},\\
   b^q\phi(h)\beta_{i+2} &\text{in exchange}.
 \end{cases}
\]
Only finitely many are nonzero. Omit temporarily the test
against one of a moved ordinary parameter of \(P\), retaining
its image. All listed entries are now zero or monomial.
Indeed for \(q=1\) the scale is \(a\), an unchanged variable
retains its scale, and in ramification and exchange the scale
is \(c\) when nonzero and otherwise \(u\) and \(b\) respectively.
Each has the correct norm by the strict inequalities.

Order the pairs by the cone construction of Lemma~\ref{eq:adapt}
using the old boundary exponents. Include the standard basis
along with the positive-weight differences. In the new
unimodular basis each of these vectors has all coordinates
positive. Zero-weight differences vanish by independence.
Adjoin the corresponding Laurent monomials \(X_i\) in the
old boundary and localize at the centre. Thus the new
parameters are \(X,y\), with unchanged residue field and
dimension as in that lemma. This gives every listed test,
including the factor \(z=\prod X_i\) for strict inequalities.
The descending computation of \(U_i/b_i\) in
Lemma~\ref{eq:simultaneous} now gives unit quotients, including
for \(N=0\). The omitted tests follow from \(w=\phi(w)+U_+\).

In a matching pair the second distance \(d_1\) is at most the
first \(d\), since the coefficient field enlarged. Thus
\(|B|=d_1^q\le d^q\) in ramification and
\(|B|=|U_i^q-a|<d^q\) in exchange. The root product gives the
weak bound and respectively the strict bound for all Hasse
pairs. In ramification the quotient \((a-c^q)/u^q\) is a
unit of \(P\) times a power of \(\zeta\), since substitution
into the equal-norm monomials cancels all \(x'\) exponents.
Hence \((U_i^q-a)/B\) is small in \(H(Z_{i+2})\).
Its small ideal maps into \(zH\) by Lemma~\ref{fr:filtered},
since the small ideal of \(Z_{i+2}\) is generated by the
parameters of \(S_{i+2}\) and \(U_{i+2}\) by reduction of
polynomials to their constant terms. This proves (*) with
\(t=zB\), supplying the extra \(z^{m-1}\) in the Hasse test.
In exchange write
\(T^q-a'=\eta(h+\eta V),\ \phi(h)=h+\eta W\) with \(V,W\in H\),
as in Proposition~\ref{eq:paired}. Then
\[
 \frac{U_i^q-a}{B}=
 \frac{\eta}{\beta_{i+2}}\left(1+
 \frac{\eta}{\beta_{i+2}}\frac{\beta_{i+2}}{\phi(h)}(V-W)\right)
 \in H .
\]
Only the weak derivative quotient is needed here. Thus (*) holds
with \(t=B\). In fact the ratio has norm one, so the error
\(U_i^q-a\) itself works as auxiliary factor. The norm equality
follows already from \(|\eta|<|h|\) and the bounded Taylor
tail. These two calculations apply in any given target
having the indicated inclusions and quotient tests, independently
of how the pairs were ordered.

Each element of \(R\) has monomial denominator over \(R_0\)
by clearing negative boundary powers before localization.
Apply Proposition~\ref{fr:frac} and then
Proposition~\ref{fr:step} along the chain for the assertions
on \(D\). In particular \(A\subset H(Z_0)\) ensures \(A\subset H\),
and initial denominators over \(A\) with \(U_0\in A\) suffice.
No membership of the tuple \(\tau\) in \(A\) is used.

The Laurent change is invertible modulo \(p\) on exponents,
so preserves the \(p\)-basis assertion. Even independently of
that assertion \(H\) is spanned over \(H^p\) by the restricted
monomials in \(X,y,W\). Indeed lift residues on \(W\) with
\(p\)-th power coefficients, then lift the coefficients of the
error in each degree of \((X,y)\) in the same way. Grouping
exponents modulo \(p\) gives convergent coefficient roots in
the completion, since terms from degree \(j\) have root order
at least \((j-(p-1)\dim R)/p\). Pass to its image.
A common power \(z_0^{pL}\) puts all these monomials in \(R_0\).
Apply the old hypothesis to this finite set, increasing to
a common exponent by multiplying by \(p\)-th powers. This
gives \(z_0^{pB}H\subset\sum\tau^I H^p\) for some \(B\).
Take \(C\) with \(z^C/z_0^B\in R\) and multiply by the
\(p\)-th power of this ratio.
\end{proof}

The distinction between two tuples matters in
Theorem~\ref{eq:chartstep}. The terminal coordinates always
work in the extra hypothesis with exponent zero, by the residue
expansion. The original tuple of the starting model is recovered
by the conductor argument there.

The strictness distinction in (*) has an exact numerical
interpretation. If \(a\) has multiplicity \(d>0\) in a split
polynomial \(f\), put \(b_i=f^{[d+i]}(a)/f^{[d]}(a)\).
For each real \(s>0\)
\[
 \max_i |b_i|s^i=\prod_{\alpha\ne a}\max(1,s/|a-\alpha|).
\]
In fact the polynomial with coefficients \(b_i\) is the product
of \(1+X/(a-\alpha)\) over the other roots with multiplicities.
The first and last maximizing indices add under products as
in \S\ref{eq:step}, hence count roots at distance \(<s\)
and \(\le s\) respectively. The nearest other root distance
is \(\min_{i>0,\ b_i\ne0}|b_i|^{-1/i}\), with empty minimum
infinite. Some positive index gives equality at a finite
first distance.

\subsection{How much of the coefficient field is needed?}

Consider an unfolded ramification with \(S[U]\subset D\).
Retain the inclusions of both completed centres in \(H\)
and monomiality of both boundaries, but drop all the scales
and pair tests. Assume a Noetherian local target dominated by
the valuation, with independent boundary values, and \(K\)
a coefficient field as above containing \(W_P\) and finitely
generated over the new ground. Require that all parameters of
\(S_{\rm int}^0\) be monomial on the output, as before.

\begin{proposition}\ResultNode{Proposition}\label{fr:coef}
The following conditions are equivalent.
\begin{enumerate}
\item \(S_+[U_+]\subset D\).
\item \(K\subset D\).
\item \(K\subset B_0+zH\).
\end{enumerate}
They hold if the parameters of \(P\) lie in \(\sqrt{zH}\),
in particular for one target boundary. In state rational rank
one, it suffices that a positive power of a single tested
quotient with nonzero denominator lie in \(zH\). If the pair
uses a scale, require its monomiality and norm equality.
\end{proposition}
\begin{proof}
The first implies the second by \(K\subset S_+\), and the
second gives the first by the Laurent divisions and localizations
in Proposition~\ref{fr:step}. They used the parameter tests
only to put \(K\) in \(D\). In particular \(P\subset D\)
still holds. The third is necessary. For sufficiency \(W_P\)
is a \(p\)-basis of \(K\) by reduction. Expand any element as
\(\sum_{I_i<q} W_P^I a_I^q\) for \(q=p^j\) and approximate
each \(a_I\in K\) modulo \(zH\) by an element of \(B_0\).
Since \(W_P\subset D\), this gives arbitrary precision.

The radical condition puts \(I_P^k\) in \(zH\) for some \(k\),
so \(H(P)\subset D\). The parameters of \(P\) are small
monomials, including \(y_P\) by the intermediate chart, hence
divisible by \(z\) for one boundary. In rank one the two full
value groups have the same rational span because \(x'_1\) is
common to both fields. Every active quotient is a small nonzero
monomial of norm in that span, including \(u/c\) when \(c\ne0\).
If a power belongs to \(zH\), then so does a power of each
parameter. Indeed commensurability gives equal norms of positive
powers, which forces equal exponent vectors by independence.
\end{proof}

\begin{proposition}[A common ground and separate component tests]\ResultNode{A common ground and separate component tests}\label{fr:component}
Let \(N_i=\sqrt{x_i H}\), \(N=\bigcap N_i=\sqrt{zH}\).
For any \(k\subset K\) with \(K/k\) finitely generated one
can write \(K=k(W_P)(\theta)\) with \(\theta\) separable.
For such a generator the preceding conditions are equivalent
to both of the following.
\begin{enumerate}
\item A field generating set of \(k\) over the prime field
lies in \(B_0+N\).
\item \(\theta\in B_0+N_i\) for every \(i\), with independent
choices of representatives.
\end{enumerate}
If \(D\) is Noetherian, one may instead require only
\(K\subset B_0+N_i\) separately for every \(i\).
\end{proposition}
\begin{proof}
Put \(F=k(W_P)\). Since \(K=FK^p\), one has \(\Omega_{K/F}=0\).
The extension is finitely generated, so it is finite separable
and has a primitive element
\cite[Tags \stacks{090W}, \stacks{030N}]{Stacks}.

Modulo any of the displayed ideals \(B_0\) and \(D\) have
the same image. The part of \(K\) represented there is a field,
since nonzero elements have norm one and representatives in
\(D\) are then units. Thus the first test allows one to lift
the minimal polynomial of \(\theta\) coefficientwise modulo
\(N\) to \(D[X]\). The second supplies roots in
\(D/(D\cap N_i)\) with the same simple residue. Combine two
roots modulo \(I,J\) in \(D\) by simple-root uniqueness in
\(D/(I+J)\) \cite[\stacks{06RR}]{Stacks}. Subtract the
\(I\)-part of their difference from the first, giving a root
modulo \(I\cap J\). Inductively \(K\subset D+N\). Now \(H\)
is Noetherian by Lemma~\ref{fr:filtered}, so \(N^e\subset zH\)
for some \(e\). The same \(q\)-power approximation as before
has error in \(N^q\), hence suffices.

If \(D\) is Noetherian, separate liftings of all of \(K\)
give field maps to \(D/(D\cap N_i)\). To combine two such
maps modulo \(I,J\), they agree modulo \(I+J\) on \(W_P\),
and on residues. Expanding in \(W_P\) with \(q\)-th powers
places every difference in the \(q\)-th power of the maximal
ideal of \(D/(I+J)\). They therefore agree by Krull intersection
\cite[\stacks{00IP}]{Stacks}. Combine representatives as before.
Necessity throughout follows from Proposition~\ref{fr:coef}.
\end{proof}

Taking \(k\) the new ground, it suffices for the common
test that the old and new lifts of a \(p\)-basis of the original
ground agree modulo \(N\), by the same Krull intersection
argument in \(H/N\). If the original ground is finitely generated
over its perfect core, use that core for \(k\). Its two lifts
are identical, since lifting \(q\)-th roots and raising to
the \(q\)-th power bounds their difference by \(\rho^q\)
for a fixed \(\rho<1\). The common test is then automatic.

\subsection{Strict inequalities without divisibility}

We construct two unfolded steps satisfying the state conditions
of \S\ref{eq:step}, with \(\psi=1\), all weak tests and both
state variables in \(D\), but \(K\not\subset D\).
One example misses just one distinct strict test. In the
other all the norm margins can be made arbitrarily large.

\paragraph{Valuations for the two examples.}\label{fr:digits}
The one-list precedent of Cutkosky and Piltant
\cite[(71)--(73), Proposition 7.40]{frCP}, used by Cutkosky,
Mourtada and Teissier \cite[\S9, p.~736]{frCMT}, has radix
\(p^2\). Here we combine coprime radices and check derivative
bounds. In characteristic two put additive weights \(1,\theta=\sqrt2/8\)
on \(x,T\) over a trivially valued \(F\)-finite field \(k\).
Use independent indeterminates \(x,U,T\), optionally also
\(Z\). Start with \(P_{2,1}=U\) and, when present, \(P_{3,1}=Z\).
For each list set
\[
 \begin{aligned}
 P_{d,2}&=P_{d,1}^d+x,&
 P_{d,i+1}&=P_{d,i}^d+x^{d^{i-1}}P_{d,i-1}\quad(i\ge2),\\
 \lambda_{d,1}&=1/d,&
 \lambda_{d,i+1}&=d\lambda_{d,i}+d^{-(i+1)} .
 \end{aligned}
\]
Give \(P_{d,i}\) weight \(\lambda_{d,i}\) and expand over
\(k[x,T]\) in their products with exponents \(<d\).
This is a basis since the factors are monic of successive
degrees \(d^{i-1}\) in the corresponding variable. Distinct
terms, including the powers of \(x,T\), have distinct weights.
Indeed the largest differing digit has exact denominator
\(d^i\) in the difference for its list and the two lists
have coprime denominators. The exponent of \(T\) is detected
by irrationality.

The minimum weight defines a valuation. To multiply, reduce
\(P_{d,i}^d\) by its defining identity. In each reduction
one summand keeps the weight since
\(d\lambda_{d,i}=d^{i-1}+\lambda_{d,i-1}\) for \(i\ge2\),
and the other increases it. Reduction terminates by decreasing
the degree in \(U,Z\) or, at equal degree, the number of
factors. Exactly one descendant of the unique least product
therefore gives the minimum. The residue field is \(k\).
Without \(U\) all weights belong to
\(\mathbb Z[1/3]+\theta\mathbb Z\), and with neither \(Z\)
nor \(T\) they are dyadic.

These valued fields are thick. Each coordinate derivative
has loss on the first two members of either list bounded by
\(1+d^{-2}\). Thereafter the loss on \(P_{d,i+1}\) is at most
\(d^{-(i+1)}\) plus the maximum of one and the preceding two
losses, by differentiating the identity between equal-weight
terms. Thus loss is bounded by \(3/2\) on every basis monomial,
hence on polynomials and fractions. Derivatives of a \(p\)-basis
of \(k\) have no loss on the coefficients. Apply
Proposition~\ref{eq:thick}. In particular
\[
 v=1+U^2/x,\qquad b=1+v^2/U
\]
have weights \(1/4,1/8\) by \(P_{2,2},P_{2,3}\), and
\(U=v^2/(1+b),\ x=U^2/(1+v)\). These identities also give
rational coordinates \(v,b,T\) with \(Z\) when present.
For the examples take the ambient field to be the completed
algebraic closure. Write rings of charts by listing their
affine algebras, always localizing at the centre.

\begin{example}[One missing parameter]\ResultNode{One missing parameter}\label{fr:missing}
Take \(k=\mathbb F_4=\mathbb F_2(\alpha)\), \(\alpha^2+\alpha+1=0\),
using both lists. Put
\[
 Y=T^3,\quad g=\alpha+Y,\quad y=g^2+g+1=Y^2+Y,\quad
 z'=xy(1+Z),\quad w=\frac{z'}{U^2y}-1.
\]
Use ground \(\mathbb F_2\) for both states and the following charts.
\[
\begin{array}{c|c|c|c}
 &\text{algebra}&\text{boundary}&\text{ordinary}\\ \hline
 S&\mathbb F_2[x,z',xg]&x,z'&xg\\
 P&\mathbb F_2[x,z',g]&x,z'&y\\
 S_{\rm int}^0&k[U,z',y]&U,z'&y\\
 S_+&k[U,y,w]&U,y&w
\end{array}
\]
All are polynomial algebras on the entries shown, by the
formulas for \(Z,z',w\) and independence of \(x,U,Z,Y\).
Their centres are origins except at \(P\), where reduction
of \(g\) gives \(\alpha\). The indicated parameters are regular,
with independent boundary values by irrationality.
The variables are \(z'U\) and \(v\), respectively. The full
fields are \(\mathbb F_2(x,Z,g,U)\) and \(k(x,U,Z,y)\), so each
variable is transcendental over its chart field. They are dense
in the completion of \(k(x,U,Z,Y)\) by \(g^{4^i}\to\alpha\)
and \(Y=\sum_{i\ge0}y^{2^i}\). All four fields have rational
rank two and residue transcendence degree zero. For thickness
use \(\partial_Y=T^{-2}\partial_T\), sending \(g,y\) to one,
together with the other bounded partials. They restrict to
the partials for the displayed full fields and the old chart
field. On \(U,z',y\) take
\(\partial_U,(xy)^{-1}\partial_Z,\partial_Y-(1+Z)y^{-1}\partial_Z\).

Refine by \(g=(xg)/x\), so \(xg\) becomes monomial.
Take \(q=e=2,\ c=0,\ a=x(z')^2\). Since \(1/2\) is outside
the old chart value group, \(z'U\) is at its norm distance
from the chart field. Its square differs from \(a\) by \(av\).
Use \(x'=(U,z')\), \(\zeta=1+v,\ x=U^2/\zeta,\ c_2=1\).
The coefficient field \(K=k\) lies in \(H(P)\), since
\(g^4-g=y^2+y\) makes the sequence for \(\alpha\) adic.
The final refinement uses \(z'/(U^2y)=1+w\), so all
intermediate parameters are monomial there. The displayed
formula for \(Y\) puts \(P\) in the completed successor
centre with its boundary monomial.

Take the target on \(k[V,T,b,Z]\), \(V=v/T\), with boundary
\(V,T\), product \(z=v\), and the four coordinates for its
spanning tuple. This is again a rational coordinate system
with all weights positive and boundary weights independent.
By Lemma~\ref{eq:small} its image is \(H=k[[V,T,b,Z]]\).
Both centres map locally to it with monomial boundaries.
Take \(A=S[z'U]\) and scales \(v^2z',v\). Their quotients
are \((1+b)^{-1},1\). The nonvacuous tests are against one,
on \(x,z',xg,y,v^2z',v,U\). Every numerator belongs to \(vH\)
except \(y=T^3(1+T^3)\), which even has weight \(3\theta>1/4\).
Monomial divisions give \(P,U,v\) in \(D\).

Yet no admissible fraction represents \(\alpha\) modulo \(vH\).
Embed \(H\) into \(\operatorname{Frac}(k[[T,b,Z]])[[v]]\)
by \(V=v/T\). Every coefficient of an element of \(A\)
belongs to \(\mathbb F_2(b,Z,g)\) by the rational expressions
and expansion of denominators at \(v=0\). The constant
coefficient of a fraction in \(H\) is the ratio of coefficients
at the denominator's initial order. The same rational field
therefore contains it, whereas conjugation of \(k\) fixing
the independent \(b,Z,g\) moves \(\alpha\).
\end{example}

\begin{example}[State rational rank one]\ResultNode{State rational rank one}\label{fr:margin}
Use just the dyadic list over the same \(k\). Put
\(t=\alpha+\sum_{i\ge0} x^{2^i}\), so \(x=t^2+t+1\).
Take the old charts both on \(\mathbb F_2[t]\) at \((x)\),
and the two new charts on \(k[U]\) at \((U)\), again over
\(\mathbb F_2\). Their full fields with variables \(U,v\)
respectively are dense in the completion of \(k(x,U)\),
by \(t^{4^i}\to\alpha\) and the series for \(t\).
All ranks are one, the residue extensions finite, the variables
transcendental by independence of \(x,U\), and the fields
thick since \(\partial_x t=1,\ \partial_U t=0\).
Here \(1/2\) is outside the integral old value group. Use
\(a=x,\ c=0,\ e=q=2,\ x'=U,\ \zeta=1+v,\ c_2=1\).
Again \(K=k\) by the adic limit and
\(x=U^2/\zeta\) gives the required inclusion in the completed
new centre.

Take \(A=S[U]\), with scales \(v^2,v\). Use target
\(k[v,b,T]\) with boundary \(v,T\), product \(vT\).
As before \(H=k[[v,b,T]]\), both completed centres are
included, the boundaries are monomial and every weak test
holds. Also \(v=1+U^2/x\in D\). Here \(|v^2|<|vT|\).
But \(A\subset k[[v,b]]\), so \(a/m\equiv\alpha\bmod vTH\)
would imply \(a-m\alpha=0\) by setting \(T=0\), impossible
in the rational field \(\mathbb F_2(t,U)\).

For any \(N\) replace \(v,T\) in the target coordinates by
their \(\ell\)-th roots for odd \(\ell>N(1+4\theta)\).
The new variables with \(b\) are independent rational
coordinates of a finite separable extension, hence thick
by the derivation criterion (bounded derivations extend by
the finite-extension norm comparison on completions for a
separable basis of the completed extension). Equivalently,
the old \(p\)-basis remains independent on completion by
separability. Thus the new completed chart is still a series
ring. Setting \(T^{1/\ell}=0\) gives the identical obstruction,
although all active numerators have weight at least \(1/4\),
strictly greater than \(N\) times the new product weight.
\end{example}

\subsection{A common ground really is necessary}

The obstruction to testing separate components in
Proposition~\ref{fr:component} can already be the entire
transcendental part of a field of \(p\)-degree one.
It persists even for a fraction closure with regular
maximal-ideal completion.

\begin{theorem}\leavevmode\ResultNode{Theorem}\label{fr:diagonal}\ignorespaces
There are unfolded data of state rational rank one with
coefficient field and new ground \(K=\mathbb F_2((t))\)
trivially valued, \(W_P=(t)\), target
\(H=K[[v,b,T]]\), and \(z=vT\). Every element of \(K\)
admits representatives in \(A\) modulo \(v^nH\) and separately
modulo \(T^nH\) for every \(n\). Yet
\[
 K\cap D=K\cap(B_0+vTH)
     =\{f\in K:f\text{ is algebraic over }\mathbb F_2(t)\}.
\]
\end{theorem}
\begin{proof}
Use the dyadic construction over \(K\) with \(x,U,T,v,b\)
as before. Write \(K_s\) for the image of \(K\) under Taylor
translation \(t\mapsto s=t+x\). Explicitly
\[
 f(t+X)=\sum_{j\ge0}\left(\sum_{n\ge n_0}
                   \binom nj a_n t^{n-j}\right)X^j,
 \qquad f=\sum_{n\ge n_0} a_nt^n .
\]
The coefficients are Laurent series including for negative
\(n\). Products and addition of increments obey the usual
rules by the binomial identities, coefficientwise finite at
fixed degrees in \(t\) and all increments. We evaluate only
at small increments. Thus inverse translation recovers \(K\)
in the completed old chart, and the forward map changes every
coefficient by at most \(|x|\).

Use \(S=P\) on \(K_s[x]\) and \(S_{\rm int}^0=S_+\) on
\(K[U]\), with variables \(U,v\). The residue lift \(t=s-x\)
is available in \(S\). Both full fields are dense in the
completion of \(K(x,U)\) by the two Taylor expansions.
The old chart field has integral values and residue field
\(K\), since \(K_s\) is trivially valued and \(x\) small.
The variable \(U\) is transcendental even over \(K((x))\).
For a proposed polynomial relation expand it in the monic
dyadic products of consecutive degrees. The nonzero terms have
distinct values modulo \(\mathbb Z\). Thus the ranks, residue
conditions and independence are as in Example~\ref{fr:margin}.
For old thickness use the bounded operators
\(\partial_t,\partial_x+\partial_t,\partial_U\) on \(s,x,U\),
respectively, by the Taylor identity and \(p=2\). The unfolded
ramification is as in that example, with
\(a=x,\ c=0,\ q=e=2,\ \zeta=1+v,\ c_2=1\).
The target on \(K[v,b,T]\) has spanning tuple \(t,v,b,T\)
and the asserted completion by Lemma~\ref{eq:small}.
Both completed centres are included, since \(x=U^2/(1+v)\);
the boundaries are monomial. The scales \(v^2,v\) and all
weak tests still work.

Set \(u=t+T,\ Y=1+b\) and
\[
 A=K_s[K_u,v,Y,Y^{-1},(1+v)^{-1}]\subset H.
\]
It contains \(U=v^2/Y,\ x=v^4/(Y^2(1+v)),\ t,\ T\).
In particular \(S[U]\subset D\). Truncating inverse Taylor
translation at \(x\in vH\) and at \(T\) gives the two separate
approximations.

\paragraph{The two contractions.}
For abstract copies \(K_s,K_u\) put \(C=K_s\otimes_{\mathbb F_2}K_u\).
The map \(C\to K[[X]]\) given by \(s\mapsto t+X,\ u\mapsto t\)
with Taylor substitution is injective. Clear Laurent poles in
a finite tensor. Products in independent variables first embed
in \(\mathbb F_2[[s,u]]\), since linearly independent first
factors have a finite coefficient minor of full rank. Now
apply the invertible linear substitution. Interchanging the
two copies gives the same assertion.

Consider \(P'=C[v,Y,Y^{-1},(1+v)^{-1}]\) mapping onto \(A\).
Modulo \(v\) the map to \(H/vH\) is injective on \(P'/vP'\)
by this argument with \(X=T\) and independence of \(Y\).
Thus every relation is divisible by \(v\), and after cancellation
by all its powers, hence is zero by clearing \(1+v\).
In particular \(A=P'\) and \(A\cap vH=vA\).

Put \(d=s-u\), so \(T=d-x\). Before inverting \(Y,1+v\)
the relation for the quotient by \(T\) gives
\[
             C[v,Y]/(v^4-dY^2(1+v)).
\]
This is free over \(C[Y]\) by monicity and is a domain.
Indeed over \(\operatorname{Frac}(C)\) the equation is
primitive in \(Y\) and irreducible over
\(\operatorname{Frac}(C)(v)\) since \(v^4/(d(1+v))\)
has a simple pole at \(v=1\). In \(H/TH\) the map on \(C[v]\)
is injective by the Taylor argument with \(X=x\).
Precisely, \(K[[X,V]]\to K[[v,b]]\) sending \(X,V\) to \(x,v\)
is injective since among terms of least \(4i+j\) the coefficient
of \(v^{4i+j}\) from \(X^i V^j\) sums to a nonzero polynomial
in \(Y^{-2}\). Inverting nonzero elements of \(C[v]\) gives
a field on the source by irreducibility, proving the required
injection for the whole quotient. Thus \(A\cap TH=TA\).

It follows that \(B_0\) is simply \(A\) localized at its
norm-one elements. Any monomial denominator in \(A\) has
nonnegative \(v,T\) orders and the numerator has at least
the same orders. The contractions allow successive cancellation
in \(A\), leaving a unit denominator.

\paragraph{The diagonal.}
Write \(F=\mathbb F_2(t)\). The two contractions persist in
\(B_0\), and setting \(v=T=0\) identifies \(s=u\), giving
\[
 B_0/(v,T)B_0=
      \big((K\otimes_F K)[Y,Y^{-1}]\big)_{\mathfrak p},
 \quad \mathfrak p=\ker(f\otimes g\mapsto fg,\ Y\mapsto1).
\]
Indeed identifying the parameters identifies all their rational
functions, and the inverted elements are precisely those of
nonzero residue. A representative in \(B_0\) of \(f(t)\)
modulo \(vTH\) must agree with \(f(s)\) modulo \(vB_0\)
and \(f(u)\) modulo \(TB_0\). Conversely equality of the
two images in this display gives such a representative by
subtracting the \(v\)-part of their difference and using
\(vH\cap TH=vTH\).

If \(f\) is transcendental over \(F\), then
\(\delta_f=f\otimes1-1\otimes f\) is a nonzerodivisor in
\(K\otimes_F K\). This ring is free over the domain
\(F(f)\otimes_F F(f)\), a localization of a polynomial ring,
by choosing field bases. Thus \(\delta_f\) cannot vanish
in the displayed localization. If \(f\) is algebraic, it is
separable. Otherwise splitting the coefficients of its
minimal polynomial over \(F^2\) on \(1,t\) gives two squares
whose linear combination on \(1,t\) vanishes in \(K\), hence
a nontrivial lower degree equation. Simple-root uniqueness
now gives equality in the display. Finally the algebraic
subfield has \(p\)-basis \(t\), as each finite subextension
has \(p\)-degree one and \(t\notin K^2\). The \(q\)-power
expansion of Proposition~\ref{fr:coef} applied inside that
subfield places it in \(D\).
\end{proof}

\begin{corollary}\leavevmode\ResultNode{Corollary}\label{fr:diagonallocal}\ignorespaces
With \(\mathfrak n=(v,b,T)H\), \(\mathfrak m=D\cap\mathfrak n\)
in Theorem~\ref{fr:diagonal}, one has
\(D/\mathfrak m^n\simeq H/\mathfrak n^n\) for every \(n\).
In particular \(D\) is separated with polynomial graded ring
on three variables and regular completion \(H\). Yet \(D\)
has infinite Krull dimension and \(H\) has infinite flat
dimension over \(D\). Every ideal of \(D\) with radical
\(\mathfrak m\) needs exactly \(2^{\aleph_0}\) generators.
So does the nonzero idempotent ideal obtained by intersecting
all maximal ideal powers in \(Q=D/(v,T)D\).
\end{corollary}
\begin{proof}
Monomial division and approximation give
\[
 D\cap vH=vD,\quad D\cap TH=TD,\quad
 D=B_0+(vT)^nD.
\]
For \(q=2^j\ge n\), split Laurent exponents to write
\(f(t)=\sum_{i<q}t^i f_i(t)^q\). Then
\(f(u)\equiv\sum u^i f_i(s)^q\bmod\mathfrak m^n\),
since both lifts have the same residue. Substituting
\(u=s-x+T\) and inverting units by truncated geometric series
expresses every class of \(D/\mathfrak m^n\) as a polynomial
of degree below \(n\) in \(v,b,T\) over \(K_s\). Its first
nonzero homogeneous part survives in the truncated target,
since \(K_s\to K\) is a residue isomorphism. This also gives
surjectivity degree by degree. Separation follows in \(H\).

The contractions give \(B_0\cap(vT)^nH=(vT)^nB_0\)
by successive cancellation. Thus \(D\) is the \((vT)\)-adic
completion of \(B_0\) by Proposition~\ref{fr:frac}, and reduction
modulo \(vT\), then \(v,T\), identifies \(Q\) with the local
tensor ring in the preceding proof. For
\(\Delta=(\delta_f:f\in K)\subset Q\) the quotient
is \(K[Y,Y^{-1}]_{(Y-1)}\). Since
\(\delta_f=\delta_{f_0}^2+t\delta_{f_1}^2\) using \(q=2\),
one has \(\Delta=\Delta^2\), and separation of the quotient
identifies \(\Delta\) with the asserted intersection.

Any list of fewer than \(2^{\aleph_0}\) elements of the
maximal ideal of \(Q\) uses coefficients in some subfield
\(E\supset F\) of smaller cardinality, since each expression
is finite. Set \(Y=1\) and map to the localization of
\(K\otimes_E K\) at the kernel of multiplication. The list
dies there, but \(\delta_g\) is a nonzerodivisor for any
\(g\) transcendental over \(E\) by the same freeness argument.
Such \(g\) exist by counting algebraic elements. Thus even
the radical of the list misses \(\Delta\) as a whole.
Projection from \(D\) proves the two lower bounds, and
\(|H|=2^{\aleph_0}\) gives the upper bounds.

For arbitrary \(r\) take \(a_1,\ldots,a_r\in K\) algebraically
independent over \(F\) and set \(L=F(a_1,\ldots,a_r)\).
The ring \(Q\) is flat over \(L\otimes_F L\) by freeness
before localization. Identifying successive pairs of variables
in this localization of a polynomial ring gives a chain of
primes of length \(r\), ending at the contraction of the
maximal ideal of \(Q\). Each list separately stays independent.
Flat going down \cite[\stacks{00HS}]{Stacks} therefore gives
infinite dimension.

Finally \(v,T,b,d_1,\ldots,d_r\), where
\(d_i=a_i(s)-a_i(u)\), is a regular sequence in \(D\).
Indeed \(D/vD\) embeds in \(H/vH\), \(b=Y-1\) is regular
in \(Q\), and \(Q/bQ\) is still flat over \(L\otimes_F L\),
where the successive differences form a regular sequence
by the same polynomial description. The generated ideal
\(J\) is proper. Thus the Koszul complex resolves \(D/J\)
by \cite[\stacks{062F}]{Stacks}. Over \(H\) subtract multiples
of \(v,T\) from each \(d_i\) to make it zero, an invertible
basis change since \(d_i\in(v,T)H\). The resulting tensor
product of the resolution on \(v,T,b\) with an exterior
algebra on \(r\) generators of zero differential gives
\[
 \operatorname{Tor}_j^D(D/J,H)=K^{\binom rj}
                   \qquad(0\le j\le r).
\]
A flat resolution of fixed length would force vanishing above
that length by dimension shifting
\cite[\stacks{00LY}, \stacks{00M3}, \stacks{00M5}]{Stacks}.
\end{proof}
\sectionbreakifneeded
\section{Which multiplicities survive a~change~of~variable?}
\label{fr:counts}

In \S\ref{eq:step} the potential decreases because a cluster
of old roots can give at most one new root. We now determine
the losses and the possible contributions at the limiting
radius. Throughout this section multiplicity is included,
and \(Z^{<}, Z^{\le},\ell,\iota\) are as in
Theorem~\ref{eq:transport}.

\subsection{The coefficient rings in the calculation}

\begin{lemma}[Divisibility in the target]\ResultNode{Divisibility in the target}\label{fr:counttarget}
In the setting of \S\ref{fr:chain} let \(R\) be a Noetherian
local target, \(H=H(R)\), \(z\) its nonempty boundary product.
For a centred state ring \(Z=(S[U])_v\) in \(H\), it suffices
that the parameters of \(S\) and a factor \(\beta\) associated
to \(U\) in \(H\) pass the strict test against one to have
\(I_{H(Z)}\subset zH\). For two successive changes as in
Proposition~\ref{eq:paired} its conclusion still holds with
the pair tests alone in a prescribed target, taking
\[
        t=(U-c)^q z\quad\text{or}\quad
        t=b^q\phi(h)\beta_{++}
\]
respectively as the auxiliary divisor.
\end{lemma}

\begin{proof}
The maximum \(c_0<1\) on generators of \(\mathfrak m_R\)
bounds its \(n\)-th power by \(c_0^n\). In particular series
in \(zv,\ v\in H\), with arbitrary coefficients in \(H\)
converge there by Lemma~\ref{fr:filtered}.
The small ideal of \(Z\) is generated by the old parameters
and \(U\), so the strict tests suffice by that same lemma
with \(a=1,b=0,\lambda=z\). This argument works for any
nonzero divisor in the ambient field once division of all
small elements of the smaller ring has been verified.

For ramification apply this to the second successor. The
bracket \(1-E_*\zeta^{-q/e}\) of
Proposition~\ref{eq:paired} is in its centre completion and
is strictly small. Indeed \(\zeta\) is a unit there even in
the unfolded case since it is \(c_2+U_{++}\). For exchange
use the two Taylor identities there, replacing \(U_{++}\)
in the denominator by its associate \(\beta_{++}\).
The resulting quotient is integral since
\(\eta/\phi(h)\in zH\) by the strict derivative test.
For a simple root separated from the others by \(\rho\),
every coefficient of degree \(j\ge1\) in
\(f(a+X)/f'(a)=X\prod_{\alpha\ne a}(1+X/(a-\alpha))\)
multiplied by \(v^{j-1}\) has norm at most one for
\(|v|\le\rho\), strictly below one for \(j>1,\ |v|<\rho\).
Apply the pair tests to these coefficients before the extra
\(z\) in ramification, and directly in exchange. The first
case gains \(z^{j-1}\), the second already has strict
inequality. This proves both assertions on \(t\).
\end{proof}

\begin{lemma}[Taylor recovery without independence]\ResultNode{Taylor recovery without independence}\label{fr:countrecover}
Let \(S\) be any Noetherian local subring dominated by the
valuation in characteristic \(p>0\), \(H=H(S)\). Suppose
\(x,y\) generate the maximal ideal, \(x_i\ne0\), and \(W\)
lift generators of the residue field over its \(p\)-th powers.
For a Hasse--Schmidt expansion \(D\) on \(H\) translating one
coordinate and fixing the others, logarithmically on a boundary
coordinate, put
\[
 \phi(g)=\sum D_i(g)\eta^i,\qquad
 \tau(g)=\sum\phi(D_i g)Y^i,\qquad |\eta|<1.
\]
Use \(U^+=-\eta\) in ordinary mode and
\(U^+=-\eta/(1+\eta)\) in logarithmic mode. Then
\(\tau(g)(U^+)=g\). The map \(\phi\) is the unique continuous
extension of its restriction to \(S\), and also its unique
bounded extension. If a bounded ring
\(R'\) contains \(\phi(S)\), all coefficients of \(\tau\)
belong to \(H(R')\). In each norm of radius \(0<r<1\),
\(\tau\) is continuous and takes a completed monomial to
a series of last index zero and norm that of the monomial.
\end{lemma}

\begin{proof}
The series converge by bounded coefficients. The Hasse
identities give homomorphisms by convolution, including
evaluation at \(U^+\). This composite \(V\) fixes the
coordinates and has \(\Delta=\sup_H|Vg-g|\le|\eta|\).
Write \(t=(x,y)\). Every element of \(H\) is a finite sum
of \(W^I A_I^p\) plus \(\sum t_i B_i\) with coefficients
in \(H\), by lifting from the residue field. Indeed the
residue algebra generated over the powers is already a
field by inversion using \(p\)-th powers. Thus
\(\Delta\le\max(\Delta^p,\max |t_i|\Delta)\), forcing
\(\Delta=0\). Empty maxima here are zero.
Any bounded extension takes values in the valuation ring
by taking powers. Its values on \(t_i\) are strictly small,
as are their images under \(\tau\) at each \(r<1\). Use
Lemma~\ref{fr:filtered} on \(H\) for continuity and density,
hence uniqueness. Applying \(\phi\) to approximants from
\(S\) preserves the required orders in the small ideal of
\(R'\). Units have unit constant and strictly smaller
positive terms after weighting. Boundary coordinates have
the asserted property by the prescribed formula, so multiplication
and division prove the claim for monomials in \(H\).

In particular if \(T\in R'\), \(\mu\in H\) is monomial and
\(V_0(X)=\sum v_i X^i\) has unit constant and strictly small
other coefficients in \(H\) tending to zero, then
\[
                      \tau(\mu)\sum_i\tau(v_i)T^i
\]
has coefficients in \(H(R')\), norm \(|\mu|\) and last index
zero at every such radius, and recovers \(\mu V_0(T)\).
For coefficient membership, \(D_j(\mathfrak m_H^m)\subset
\mathfrak m_H^{m-j}\) for \(m\ge j\) by the product rule,
and \(\phi\) sends these orders to corresponding orders in
the completed image, by Lemma~\ref{fr:filtered}. Thus each
coefficient sum converges with orders tending to infinity.
Group the partial sums at successive cutoffs beyond which
these orders exceed \(1,2,\ldots\) and use the diagonal
argument of that lemma for \(R'\).
Convergence in each weighted norm follows by continuity.
All interchanges here can also be made on finite rectangles.
For a double array small outside some finite rectangle at
each precision, both iterated sums differ from a sufficiently
large rectangular sum by at most that precision.
\end{proof}

The forward evaluation used here has a converse on the
small disc even for a bounded subring with no chart basis.
If \(A\) is an element, \(h=D_1 A\ne0\) and
\(|B-A|<|h|^2\), solve \(\sum D_i(A)\eta^i=B\) by moving
the tail of degrees at least two to the right and dividing
by \(h\). This contracts the closed ball of radius
\(|B-A|/|h|\) by a factor at most \(|B-A|/|h|^2\).
The linear term forces every solution with \(|\eta|<|h|\)
into this ball, with equality of its norm to the radius.
The same expansion on the whole ring moves each element
by at most \(|\eta|\), by bounded coefficients.

\subsection{A divisibility test on all dominant terms}\label{fr:countweight}

We need the index argument even for a series restricted at
\(r>0\) with no larger radius of convergence and no scalar
of norm \(r\) in the coefficient field. Use Morin's division
argument \cite[Definition 15.7, Theorem 15.8 and Corollaries
15.10, 15.14, pp.~57--60]{eqMorin} with the weight retained.
In the explicit criterion in Definition 15.7 read
\(|a_k|<|a_n|\) for \(k>n\), as follows from the defining
maximum. In the approximation on p.~58 the tail norm
\(\epsilon\) can be zero for a polynomial divisor, when
an error at most \(\epsilon\|f\|\) is impossible for a
nonpolynomial dividend. One can always use any
\(\epsilon'\in(\epsilon,1)\) there.

Translation within the disc preserves its norm
by polynomial approximation and translation back. A strictly
smaller error preserves all maximizing indices after any such
translation. Over the complete algebraically closed field
the last maximizing coefficient of \(F\) is invertible.
The weighted division in Lemma~\ref{eq:factor} therefore gives
a monic polynomial times a scalar and a unit of distance
less than one from \(1\) in the \(r\)-norm. The linear factors
of the monic polynomial give the open and closed counts
\(\ell_r,\iota_r\), since the extremal maximizing indices
add. In particular the order at one on reduction of an
integral polynomial of norm one counts roots in \(|X-1|<1\).
For \(F(c+X)=\sum a_iX^i\), if a nonzero truncation through
\(N\) has maximum coefficient norm at least every subsequent
coefficient norm, then at every \(0<r<1\) the tail is strictly
smaller. Thus this truncation gives the same counts on all
open classes, including the one at \(u,\ |u|=r\).

\begin{proposition}[The full dominant support]\ResultNode{The full dominant support}\label{fr:countsupport}
Let \(P\) be a nonzero polynomial over a subring of \(\Omega\),
\(\tau\) a homomorphism into \(\Omega[[Y]]\) there, and
\(q\) a power of \(p\). Put
\[
 G=T^q-\tau(a'),\quad
 J(X)=P^{(q)}(a'+X)=\sum h_i X^i,\qquad \beta^q=a'.
\]
At \(r>0\) suppose \(G\) has norm \(s>0\) and last maximizing
index \(d>0\), and each \(\tau(h_i)\) for \(h_i\ne0\)
has norm \(|h_i|\) and last index zero.
Write \(M=\max |h_i|s^i\) and \(i_*\) for the last maximizing
index. Then \(\tau(P)(T)\) has norm \(M^{1/q}\) and last
index \(di_*/q\). Every maximizing \(i\) is divisible by
\[
        m=q/\gcd\bigl(q,\{j>0:|[Y^j]G|r^j=s\}\bigr).
\]
There are \(i_*\) roots of \(P\) in the closed disc about
\(\beta\) of radius \(s^{1/q}\). Every open class in it has
count divisible by \(m\), and that of \(\beta\) has count
the first maximizing index.
\end{proposition}
\begin{proof}
In \(\tau(P)(T)^q=\sum\tau(h_i)G^i\) the largest of the
last indices of the maximizing summands is unique. Products
have additive last indices by the same argument even when
coefficients only satisfy the bounds with a last maximizing
index. This gives the norm and index. Linear factors of \(J\)
give the two counts at \(\beta\). If \(r\) is outside the
value group all its positive integral powers are too, by
algebraic closedness. Both maxima are unique, giving the
divisibility and excluding boundary roots.

Otherwise scale \(Y,G\) by elements of norms \(r,s\) and
the identity by a scalar of norm \(M\). After reduction the
right side has the form \(A(B(Y))\), with the support of
\(A\) exactly the maximizing \(i\) and \(B\) the normalized
reduction of \(G\). This polynomial belongs to
\(\widetilde\Omega[Y^q]\). Put \(b=q/m\), \(B=B_0(Y^b)\).
If \(m>1\), \(B_0'\ne0\) by the gcd. Differentiating
\(A(B_0(Y))\in\widetilde\Omega[Y^m]\) gives \(A'=0\).
Extract a power \(p\) and repeat with \(m/p\), since
coefficient Frobenius keeps the exponents of \(B_0\).
Thus \(A\) has support in multiples of \(m\). The normalized
reduction of \(J\) has the same support, and translating a
polynomial in \(X^m\) preserves this property. Counts in
all open classes follow by reduction.

In particular \(\deg P<q/\gcd(q,d)\) forces \(i_*=0\),
so the constant dominates strictly, of norm \(|P(\beta)|\).
Conversely the same conclusion follows at any degree if
\(|\alpha^q-a'|>s\) for every root \(\alpha\).
For sharpness take \(H=\mathbb F_p[t]\), \(t\) transcendental,
\(T^m=t,\ a'=t^b,\ P=X^m-t,\ \tau(t)=t+Y^{d/b}\).
Then \(G=-Y^d,\ J=X^m\) for \(b=\gcd(q,d)\).
For any smaller divisor \(b\) of this gcd add \(Y\) to
the image of \(t\) at radius one, obtaining support
\(\{b,d\}\) for \(G\) with the same conclusion.
\end{proof}

For the factorization of Lemma~\ref{eq:factor} each coefficient
of \(Q_j^{(q)}(a'+Y)\) occurs without overlap in
\(Q^{(q)}(a'+Y)=\sum Q_j^{(q)}(a'+Y)Y^{qj}\).
Thus the preceding test applies separately to each \(Q_j\).
At \(r=|U^+|\) the last index of \(G\) is one, so the
index \(k\) in Theorem~\ref{eq:transport} is exact and
\(|Q_i(T)|=|Q_i(\beta)|<1\) for \(i<k\), by comparison
with \(\epsilon^{k-i}\). In a fold even the individual
coefficients of those \(Q_i\) are strictly small. Indeed the
residue of \(T\) has degree \(q\) by minimality over the
intermediate field, and completion does not change its residue
field. Normalize any \(Q_i\) by a largest coefficient and
use \(\deg Q_i<q\).

\subsection{The two discs at the distance}

\begin{theorem}[Possible pairs of counts]\ResultNode{Possible pairs of counts}\label{fr:countend}
Take a subfield \(L\subset\Omega\),
\(0<d=\operatorname{dist}(U,L)\le |U|<1\), and \(q\) the
least \(p\)-power with \(|U^q-a|<d^q,\ a\in L\).
Let \(m\) be the least degree over \(L\) of a root in the
closed disc of centre \(U\) and radius \(d\). Then \(m\mid q\),
and the least degree in the open disc is \(q\).
Write \(e\) for the order of \(d^m\) modulo \(|L^\times|\),
possibly infinite. For bounded series over the closure of \(L\)
nonzero at \(U\), the pairs of open and closed counts are
exactly
\[
 \begin{cases}
 (qA,qA+mB)&m<q,\\
 (qA,qA+qeB)&m=q,\quad e<\infty,\\
 (qA,qA)&m=q,\quad e=\infty ,
 \end{cases}
 \qquad A,B\in\mathbb N_0 .
\]
The potential is the first entry when \(m=1\), the second
otherwise. Its greatest universal divisor for these \(L,U\)
is therefore \(q\) in the first case and \(m\ge p\) in the
second.
\end{theorem}

\begin{proof}
Start with any open or closed disc of positive radius
about \(U\) meeting the algebraic closure of \(L\).
Take \(P\) monic over \(L\) of least degree \(n\) meeting
the disc, with \(j>0\) roots there. Write
\(F=\sum F_iP^i\) by monic division over \(L\), \(\deg F_i<n\).
Each nonzero \(F_i\) has no roots in the disc, so its norm
is \(|F_i(U)|\) by the linear factors and its relevant
index is zero. The summands have distinct such indices
\(ij\). Thus
\[
       \|F\|=\max M_i,\qquad M_i=|F_i(U)|\|P\|^i .
\]
The count is \(j\) times the first maximizing \(i\) for
the open disc, or the last for the closed disc, by the
unique extremal contribution. This also shows that on any
disc meeting algebraic elements the attainable counts are
precisely the multiples of \(j\). On either of our discs
\(X^q-a\) gives
\(q\le j\lfloor q/n\rfloor\le n\lfloor q/n\rfloor\le q\).
Thus \(j=n\mid q\). For the open disc take \(c\in L\) so
close that
\(\max_\alpha|\alpha-U||U-c|^{n-1}<d^n\), over roots of
\(P\). Then \(\prod(\alpha-c)\in L\) differs from
\((U-c)^n\) by less than \(d^n\). Add \(c^n\) and use
minimality to obtain \(n=q\).

Truncation and coefficient approximation on the disc about
zero of radius \(|U|\) give a polynomial over \(L\) with
error below \(|F(U)|\), so both counts persist. If \(m<q\),
a least closed polynomial \(P\) has all roots on the boundary.
Use \((X^q-a)^A P^B\) for the possible pairs. If \(m=q\),
take \(P=X^q-a\) for both tests. The nonzero \(|F_i(U)|\)
are ground norms since an element of \(L\) can be chosen
closer to \(U\) than every root of \(F_i\). Hence two maximizing
indices differ by a multiple of \(e\), with no tie if \(e\)
is infinite. For finite \(e\) take \(b\in L\) of norm
\(d^{qe}\). All roots of \(P^e-b\) are on the boundary,
so use \(P^A(P^e-b)^B\). If needed add a sufficiently small
constant to avoid a zero at \(U\), then rescale to bounded
coefficients. The norm on \(L\) is nontrivial since
\(|a|=|U|^q\). Finally attainment is equivalent to \(m=1\)
and the potential tests strict inequality against all ground
points.
\end{proof}

\begin{proposition}[Computing the smaller count]\ResultNode{Computing the smaller count}\label{fr:countresidue}
With \(m<q\) in Theorem~\ref{fr:countend} use the least
closed polynomial \(P\) and the expansion there, after
polynomial approximation. Put \(h=q/m\). Then \(e\mid h\).
Choose \(b\in L\) of norm \(d^{me}\), set
\(\xi=\overline{P(U)^e/b}\), and let \(i_0\) first maximize
\(M_i\). The polynomials
\[
 H(Z)=Z^{h/e}-\xi^{h/e},\qquad
 J(Z)=\sum_{j\ge0}
 \overline{F_{i_0+ej}(U)b^j/F_{i_0}(U)}\,Z^j
\]
are over the ground residue field and \(H\) is irreducible.
The closed count is \(m(i_0+e\deg J)\) and the open count
is \(q\operatorname{ord}_H J\).
\end{proposition}

\begin{proof}
Take \(|\pi|=d\), possible by a boundary root, and
\(R(X)=\overline{P(U+\pi X)/P(U)}\), of degree \(m\)
with constant one. Values at \(U\) of nonzero polynomials
of degree below \(m\) have the leading term of a ground value,
by taking a sufficiently close ground argument. Their
normalized translated reductions are constant. Expand
\(X^q-a=P^h+\sum_{i<h}D_iP^i\). Substitute \(U+\pi X\)
and divide by \(P(U)^h\). Each summand is integral by the
norm calculation, giving
\[
 \gamma X^q=V(R(X)),\quad
 V(Y)=Y^h+\sum_{i<h}\overline{D_i(U)P(U)^{i-h}}Y^i,
 \qquad\gamma\ne0.
\]
Every root of \(V\) has a preimage, necessarily zero.
Thus \(V=(Y-1)^h\) and \(R=1+\alpha X^m\) by Frobenius.
The constant of \(V\) shows that \(P(U)^h\) has ground
leading term, giving \(e\mid h\) and \(\xi^{h/e}\) in the
ground residue field. If \(h/e>1\) and \(\xi^{h/(ep)}\)
were there, lift it to a unit \(v\in L\). Then
\(P^{h/p}-b^{h/(ep)}v\) reduces after normalization to
\(R^{h/p}-1\), giving an open root at degree \(q/p\).
This proves irreducibility. The maximizing indices are
congruent modulo \(e\) by the same ground norm comparison.
Divide the translated expansion by \(F_{i_0}(U)P(U)^{i_0}\).
Its reduction is \(R^{i_0}J(\xi R^e)\).
Now \(H(\xi R^e)=\xi^{h/e}(R^h-1)\) has order \(q\)
at zero. This yields both counts.

In particular at an attained distance with \(u=U-c\),
\(P=X-c\), one may use the actual expansion
\(F(c+Y)=\sum a_iY^i\) over the closure. Here \(i_0\)
first maximizes \(|a_i|d^i\), \(\xi=\overline{u^e/b}\),
and the same formula for \(J\) uses \(a_i\) in place of
\(F_i(U)\). The reduction is unchanged by dropping the
strictly smaller tail and the closure has the same residue
field and value group.
\end{proof}

\subsection{Exact loss in the two changes}

\begin{proposition}[Ramification]\ResultNode{Ramification}\label{fr:countfold}
Use Proposition~\ref{eq:ram}, with coordinate order \(e'\)
and folded power \(q_1\), taken to be one for an unfolded
change. Write \(\Pi,\Pi^+\) for the potentials, \(k\) for
the last index of the successor at \(s_*=|U^+|\). In the
unfolded case put
\(w_i=|[X^i]C(c_2+X)|/\|C\|_1\). In a fold use the
factorization of \(C\) there and set \(w_i=|Q_i(\beta)|\),
zero beyond the last block. Then for \(\tau_0=\min\{i:w_i=1\}\)
one has
\[
 e\mid e',\qquad e'q_1\mid q,\qquad
 \Pi=q\operatorname{ord}_H J=e'q_1\tau_0,\qquad
 q/(e'q_1)\mid\tau_0,
\]
\[
 \Pi-e'q_1\Pi^+=e'q_1\bigl((\tau_0-k)+(k-\Pi^+)\bigr).
\]
The first difference counts successor zeros in \(s_*<|X|<1\)
and vanishes precisely when \(w_i\le s_*^{\tau_0-i}\) for
every \(i<\tau_0\). The second counts those in \(|X|\le s_*\)
outside the successor potential.
\end{proposition}
\begin{proof}
The coordinate value group is contained in the field value
group, giving \(e\mid e'\). Preparation gives the second
divisibility as in Proposition~\ref{eq:ram}. There the
old count is \(e'\) times the multiplicity at \(\bar\zeta\)
of the normalized reduction of \(C\). For the unfolded case
this multiplicity is \(\tau_0\) since \(\bar c_2=\bar\zeta\).
In the fold \(\bar\zeta\) has degree \(q_1\), so each block
has nonzero reduction precisely when \(w_i=1\), and then
does not vanish at \(\bar\zeta\). The monic last block
ensures existence. The factor \(X^{q_1}-a_1\) reduces to
\((X-\bar\zeta)^{q_1}\), giving multiplicity \(q_1\tau_0\).
Theorem~\ref{eq:transport} with radii increasing to one
gives exactly \(\tau_0\) successor zeros in the open unit disc
since \(|h|=1\) in the fold. Translation gives this directly
in the other case. In both cases \(k\) last maximizes
\(w_i s_*^i\), proving the claims.

Equivalently, for \(C=\sum C_j X^j,\ \|C\|_1\le M_0\),
the moments \(\sum_j\binom ji C_j\zeta^j\) for \(i<k\)
have norm \(<M_0\), since after normalization the reduction
vanishes to order at least \(k\). This argument alone also
works for any folded factorization with all blocks below
\(k\) strictly small and \(|\zeta^q-a'|<1\), even at a
nonminimal power. The monic leading block gives polynomial
norm one and the earlier surviving factors vanish to order
at least \(k\). In the unfolded calculation without a
factorization, \(c_2=\zeta-v,\ 0<|v|<1\), the translated
coefficients \(A_i=\sum_{j\ge i}\binom ji C_j c_2^{j-i}\)
have norm \(\le M_0\), and those with \(i<k\) have norm
\(\le M_0|v|^{k-i}\). Translation to \(\zeta\) retains the
strict bound there. These sums remain in the completed chart
for adically decaying \(C_j\) and \(c_2\) in the chart.
\end{proof}

\begin{proposition}[Exchange and iteration]\ResultNode{Exchange and iteration}\label{fr:countloss}
For a chain of exchanges write \(u_i=|U_i|\), and let
\(J_i(t)\) count zeros at distance exactly \(t\) from \(U_i\).
Put \(I_i=(0,d_i)\) for attained distance and \(I_i=(0,d_i]\)
otherwise. With powers \(q_i\), let
\(w_i=|U_i-a_i^{1/q_i}|<d_i\), and set
\[
 A_i=\sum_{t\in I_i,\ t\ge w_i}J_i(t),\qquad
 B_i=\sum_{0<t<u_i,\ t\notin I_i}J_i(t).
\]
Then \(\Pi_i=\sum_{t\in I_i}J_i(t)\),
\[
 J_i(w_i)=q_iJ_{i+1}(u_{i+1}),\qquad
 \Pi_i-q_i\Pi_{i+1}=A_i+q_iB_{i+1}.
\]
For \(Q_0=1,\ Q_{i+1}=q_i Q_i\) this gives
\[
 \Pi_0-Q_m\Pi_m
   = A_0+\sum_{0<i<m} Q_i\sum_{w_i\le t<u_i}J_i(t)+Q_m B_m .
\]
\end{proposition}
\begin{proof}
Drop \(i\), use the notation of Theorem~\ref{eq:transport}
and put \(\alpha=U-a^{1/q}\).
Normalize the series \(F(U+\alpha X)\) and \(f(U^+(1+X))\)
by a common element of their equal norms. Their reductions
\(P_-,P_+\) satisfy \(P_-(X)=P_+(X^q)\).
Indeed \(\alpha^q=b^qG(U^+)\), and
\(G(U^+(1+X))\) differs in unit norm from \(G(U^+)(1+X)\)
by strictly less than \(s=|G(U^+)|\) by linear dominance.
Changing the argument by less than \(s\) on the disc of radius
\(s\) changes \(C^{(q)}(a'+Y)\) by less than its norm,
by the difference of powers. Use the strict comparison of
Theorem~\ref{eq:transport}. Its two normalized reductions
are \(P_+(X)^q\) and \(P_-^{(q)}(X)\), proving the identity.
Every open class of residue \(\xi\) thus counts \(q\) times
the class of residue \(\xi^q\). Nonzero classes give the
sphere equality and the zero class the remaining count,
since \(I_i\subset(0,u_i)\). Addition with the indicated
weights joins the disjoint losses at internal indices.

All these spheres can be found by a finite polynomial
calculation. Truncate each bounded series through \(N\) with
\(u^{N+1}<|\psi|\) and write the polynomial at \(U\) as
\(\sum a_j X^j\). On every disc about \(U\) of radius
at most \(u\) the error is smaller than the norm by the
constant term test. Start at \(k=0\). The next crossing is
\[
           t=\min_{j>k,\ a_j\ne0}
                           (|a_k|/|a_j|)^{1/(j-k)} .
\]
Stop at an empty minimum or beyond \(u\). Otherwise replace
\(k\) by the largest minimizing \(j\). The increase is
exactly \(J(t)\) by the two indices. At larger radii every
earlier index is beaten, and every later one was strictly
smaller at this crossing. This proves strict increase of
the recorded radii and completeness, including the class
counts after translation.
\end{proof}

\subsection{Recovering the old potential from the successor}

\begin{theorem}[One threshold and an inverse expansion]\ResultNode{One threshold and an inverse expansion}\label{fr:countinverse}
Use Theorems~\ref{eq:exchange} and~\ref{eq:transport} in
the original variable, with \(h\) of maximal norm and
\(\lambda=(d/|b|)^q\). There is a unique
\(r_*\in(|U^+|,1]\) with \(s_{r_*}=\lambda\), where
\(s_1\) denotes the largest absolute coefficient of \(G\).
If \(r_*<1\), the old potential is
\[
           q\,\ell_{r_*}(f)/\ell_{r_*}(G)
 \quad\text{or}\quad q\,\iota_{r_*}(f)/\iota_{r_*}(G)
\]
according as \(d\) is attained or not. At \(r_*=1\) take the
left limit of the first formula, adding
\(\iota_\lambda(J)-\ell_\lambda(J)\) only in the unattained
case, where \(J=Q^{(q)}(a'+X)\) for the monic factor
of Lemma~\ref{eq:factor}. If \(r_*=1\) and \(d\) is
unattained, then \(1<m\le q/p\), hence \(q>p\).

The successor field \(l^+\), transported absolute coordinates
\(t^+\), selected index and mode, and \(q,T,U^+,f,G\)
determine the entire series \(C(X)=F(c+bX)\).
With \(\lambda\) and the attainment convention given, finite
initial segments of \(f,G\) suffice for the potential in the
exceptional case.
\end{theorem}
\begin{proof}
Each coefficient ideal in the completed successor ring is
finitely generated by coefficients. The first coefficient
of maximal norm therefore exists and dominates uniquely
sufficiently near one from below. Since \(G(0)=0\), its
norm profile is continuous strictly increasing to \(s_1\).
Here \(s_{|U^+|}=\epsilon<\lambda\) and \(s_1\ge|h|\ge\lambda\).
At each radius above \(|U^+|\) the old comparison disc can
be centred at \(U\). Thus Theorem~\ref{eq:transport} gives
the formulas, with the open disc exhausted at the left
limit. The extra term counts the boundary by the linear
factors of \(J\). At equality \(s_1=\lambda\),
Proposition~\ref{eq:exactdiff} forces a best \(p\)-th power
\(y^p\) at distance \(\lambda\) from \(a'\). Indeed all
inequalities from \(\lambda\) to the maximum weighted
coordinate derivative and then to \(|h|\) are equalities.
Then \(X^{q/p}-c^{q/p}-b^{q/p}y\) has a root at distance
\(d\), proving the restriction on \(m\) at nonattainment.

Put \(K=\overline{\phi(l)}\) with the bar denoting metric
closure. Then \(\overline{l^+}=K(T)\) by completeness of
the finite extension. The \(p\)-basis \(t^+\) survives in
\(K\), since it spans over \(K^p\) by density, and the
\(p\)-degrees agree by thickness of \(l^+\) and invariance
in finite extensions. In particular
\(K=(\overline{l^+})^q(t^+)\) is determined. Also
\(T^q=\phi(a')\notin K^p\) by the nonzero derivative and
this basis assertion. Thus \(1,T,\ldots,T^{q-1}\) is a
basis over \(K\). Define \(\Theta\) on \(K\) by the selected
coordinate translation in \(t^+\), using the basis modulo
successive \(p\)-powers as in Lemma~\ref{fr:finite}.
Then \(\Theta(\phi(g))=\tau(g)\) on the old completed
chart. Indeed modulo \(Y^{p^a}\) expand \(g\) in coordinates
of exponents below \(p^a\) over \(p^a\)-th powers. Such
expansions persist on completion by expanding residue
coefficients and grouping parameter powers modulo \(p^a\),
the remaining coefficient roots converging adically.
On the powers only the constant survives, proving the identity.

Group \(C\) by powers modulo \(q\) and translate \(X^q\)
by \(a'=T^q-G(U^+)\) to get
\[
          C=\sum_{k\ge0,\ j<q}b_{kj}X^j(X^q-a')^k .
\]
The blocks tend to zero by restricted convergence. Start
\(f_0=f\) and perform
\[
 \begin{aligned}
 f_k(0)&=\sum_{j<q}c_{kj}T^j,\qquad c_{kj}\in K,\\
 b_{kj}&=\Theta(c_{kj})(U^+),\\
 f_{k+1}&=\left(f_k-\sum_{j<q}\Theta(c_{kj})T^j\right)/G .
 \end{aligned}
\]
Indeed \(f_k\) is the transform of the tail with the first
\(k\) powers removed, since \(X^q-a'\) transforms to \(G\).
Hence \(c_{kj}=\phi(b_{kj})\) and the recovery formula
follows. Division loses only one order since \(G\) has a
simple zero.

At nonattainment \(\lambda<1\). Retain \(N\) blocks with
\(\lambda^N<|\psi|\). On the disc about \(\beta\) of
radius \(\lambda^{1/q}\) the omitted norm is below the
value at \(T\) in absolute value. The retained centred sum is
\(\sum b_{kj}(\beta+X)^jX^{qk}\). In the evaluations for
\(b_{kj}\) and \(a'\) retain \(l\) terms with
\(|U^+|^l<|\psi|^q\). The integral coefficients give errors
below \(|\psi|\) even in \(\beta\) after taking the root.
Thus neither index changes. To obtain \(|\psi|\) itself,
truncate \(f(U^+)\) until the tail bound is less than the
nonzero partial value in norm.
\end{proof}
\sectionbreakifneeded
\section{Endpoint examples and the length of a chain}\label{fr:endexamples}

Use Hahn fields as in \S\ref{fr:hahn}, with algebraically closed
coefficient fields and \(v(t^\alpha)=\alpha\),
\(|t^\alpha|=\exp(-\alpha)\). A choice of series with a
positive limiting distance gives considerable freedom even
among thick rational function fields.

\begin{lemma}[A disc avoiding algebraic points]\ResultNode{A disc avoiding algebraic points}\label{fr:endfree}
Let \(E\) be countable, thick and of finite \(p\)-degree.
Suppose the monomials for a sequence of strictly increasing
exponents with finite limit \(\alpha\) lie in \(E\). One can
choose a binary series \(y\) on these exponents so that the
closed disc of radius \(\rho=\exp(-\alpha)\) about \(y\)
contains no point algebraic over \(E\). Any finite prefix
may be prescribed. Then \(E(y)\) is thick.
\end{lemma}
\begin{proof}
Distinct series first differ before \(\alpha\), so these
uncountably many discs are disjoint. Only countably many
algebraic points are forbidden. Partial sums prove the distance
is \(\rho\). For \(0\ne f\in E[X]\) take \(c\in E\) with
\(r=|y-c|\) below the distance to every root. In
\(f=\sum a_i(X-c)^i\), linear factors give
\(|a_i|r^i\le|f(y)|\) and \(|f'(y)|\le |f(y)|/r\).
Thus \(\partial_y\) is bounded. Extending an absolute derivation
of bound \(C\) by zero on \(y\) gives bound
\(C\max(1,|y|/\rho)\), since differentiating also contributes
\(-(Dc)f'(y)\). Pass to quotients and use the duals of an
enlarged basis in Proposition~\ref{eq:thick}.

Thickness passes both ways across finite extensions of finite
\(p\)-degree. Indeed the extension of closures is finite by
closedness of finite spans over a complete field
\cite[Theorem 5.5]{glAbs}. Compare the unchanged
\(p\)-degrees before and after completion.
\end{proof}

\begin{proposition}[All endpoint orders]\ResultNode{All endpoint orders}\label{fr:endorders}
Every \(q=p^a>1,\ m\mid q\) occurs in
Theorem~\ref{fr:countend}, with any \(e\mid q/m\) for \(m<q\)
and any positive or infinite \(e\) for \(m=q\). One can take
\(L\) rational over \(\mathbb F_p\), \(U\) transcendental,
and both fields thick of rational rank two and residue
transcendence degree one.
\end{proposition}
\begin{proof}
For transcendental \(w\) use
\(G=\mathbb Z+\sqrt2\,\mathbb Z\),
\(K=\mathbb F_p(w^q)(t,t^{\sqrt2})\). It is thick by the
Gauss norm or its bounded coordinate derivatives. Set
\(\alpha=1/(me)\) for finite order and \(\alpha=\sqrt3\)
otherwise. The order of \(m\alpha\) modulo \(G\) is \(e\).
Put \(d=\exp(-\alpha)\). For \(m>1\) take \(y\) from
Lemma~\ref{fr:endfree} over \(K\) with positive exponents
in \(G\) increasing to \(\alpha\), possible by irrationality.
Set \(L=K(y^m)\). The closed disc about \(y\) of radius \(d\)
has least degree \(m\) over \(L\). Indeed clear denominators
of a test of degree below \(m\) to get
\(D(X)=\sum_{i<m}C_i(y^m)X^i\) with \(C_i\in K[X]\).
Then \(A(X)=\sum C_i(X^m)X^i\) is nonzero and
\(D(y+Z)\equiv A(y+Z)\bmod Z^m\). The translated constant
of \(A\) strictly dominates by the disc choice, so the same
holds for \(D\). For \(m=1\) use \(L=K\) and one monomial
\(y\in K\) with \(d<|y|<1\).

Put \(E=K(y,w,t^\alpha)\) for \(m<q\), \(E=K(y)\)
otherwise. This extension of \(L\) is finite. Choose another
series \(z\) by the lemma over \(E\) with exponents in \(G\)
strictly above \(\alpha\). Take
\[
          U=y+wt^\alpha+z\quad(m<q),\qquad U=y+z\quad(m=q).
\]
The closed disc is unchanged. In the first case the approximant
to \(U^q\) is \(y^q+w^qt^{q\alpha}\in L\). At \(q/p\)
subtracting \(y^{q/p}\) would require a Hahn coefficient
\(w^{q/p}\) outside \(\mathbb F_p(w^q)\). This also excludes
a closer ground point for \(m=1\). In the second case use
\(y^q\) and the minimal closed degree. The partial sums give
the required distance for \(m>1\). All assertions on thickness
follow by the lemma and finiteness of \(E(z)/L(U)\).
The ranks follow by the supports and coefficients, since the
extra exponent \(\alpha\) occurs only when rational.
\end{proof}

\subsection{The information lost at radius one}

\begin{example}[Equal successor data]\ResultNode{Equal successor data}\label{fr:endambiguity}
For every \(1<m<q\) with \(m,q\) powers of \(p\), and every
\(N\ge1\), two exchanges can have the same successor including
its chart and series, and the same
\[
 U,\ a,\ c,\ b,\ q,\ T,\ d,\ \lambda,\ G,\ h,\ \phi(h)
\]
and selected coordinate, mode, increment and moved value,
yet have potentials \(Nm\) and zero. The least closed degree
is \(m\) on both sides.
\end{example}

\begin{proof}
Work over the algebraic closure of \(\mathbb F_p(W,Z,\xi)\)
with the three residues independent. Choose irrational
\(\Delta>3p\). Take \(\gamma_i\) increasing to \(\Delta\),
starting \(p,2p,3p\), and \(\nu_i\) increasing to a finite
limit with \(\nu_1>q\Delta\). After the three specified
entries use positive rationals with numerators divisible by
\(p\) and pairwise distinct prime denominators different
from \(p\) for both lists. In each prescribed interval choose
a sufficiently large unused prime and divide a multiple of
\(p\) by it, avoiding integers. Put \(s=q/m\) and
\[
 \begin{gathered}
 X=t^\Delta,\quad C=X^m,\quad
 \alpha=1+\sum t^{\gamma_i},\quad \omega=\sum t^{\nu_i},\\
 \quad z=\alpha^m,\quad T=\alpha+X,\quad U=tT,\\
 b_0=z+CW,\quad h=C^s Z,\quad u=\xi+\omega,\qquad
 v_0=1/Z-\xi,\quad v_1=(1-W)^s/Z-\xi,\\
 A=z^s+h(v_0+u)=b_0^s+h(v_1+u)=T^q+h\omega .
 \end{gathered}
\]
Take \(a=t^q A,\ c=0,\ b=t\). Our fields are
\[
 \begin{aligned}
 L_0&=\mathbb F_p(t,z,h,v_0,u,W),&
 L_1&=\mathbb F_p(t,C,b_0,Z,v_1,u),\\
 M&=\mathbb F_p(t,C,T,W,Z,\xi),&
 K&=M(\omega)=L_0(U)=L_1(U).
 \end{aligned}
\]
Indeed in the first field recover \(C=T^m-z,\ Z=h/C^s\)
on adjoining \(U\). In the second recover
\(W=(b_0+C-T^m)/C\). Then recover \(\xi,\omega\).

\paragraph{The ranks and the two fields.}
In \(E=\mathbb F_p(t,X,\alpha,W,Z,\xi,\omega)=K(X)\)
each displayed generator is outside the closure of the
field generated by the others and its \(p\)-th power.
For \(t,X\) use respectively the support groups
\(p\mathbb Z_{(p)}+\mathbb Z\Delta,\ \mathbb Q+p\mathbb Z\Delta\).
For the three constants use the coefficient field with the
given variable replaced by its \(p\)-th power. For \(\alpha\)
every rational expression in the others and \(\alpha^p\)
misses some term of \(\alpha\) below \(\Delta\).
Indeed up to this cutoff each exponent uses only boundedly
many signed summands \(p\gamma_i,\nu_i\) in addition to
an integer and a multiple of \(\Delta\). This holds for
inverses by removing the first term and using geometric
inversion of the rest of strictly positive valuation.
Matching a late \(\gamma_n\) would require \(pk\equiv1\)
modulo its prime denominator, for a bounded signed integer
\(k\), impossible. Apply the same proof to \(\omega\) at
its limit. The seven generators therefore remain independent
over the \(p\)-th powers of the closure by successive
adjoining, since every such power is a limit of powers in
\(E\). Thus \(E\) and \(K\) are thick of transcendence degree
seven, using finiteness for \(K\). Each six-generator field
above acquires \(K\) on adjoining one element, so is rational
and thick by Proposition~\ref{eq:thick}. Exponents and
the independent displayed residues give rational rank two
and residue transcendence degree three.

\paragraph{The common distance and the smaller powers.}
Put \(\alpha_n=1+\sum_{i\le n}t^{\gamma_i}\). Each closure
contains all \(\alpha_n\). For a new prime denominator
\(l_n\), subtract \(\alpha_{n-1}^m\) from \(z\) or \(b_0\).
The leading exponent is \(m\gamma_n\). By B\'ezout with
\(t\) obtain \(r\) with leading term \(t^{1/l_n}\).
The unique root near one of \(Y^{l_n}=t/r^{l_n}\)
belongs to the closure by simple lifting, so
\(t^{1/l_n}\) does too. The initial three terms need no
extension.

The closed disc about \(T\) of radius \(|X|\) has least
degree \(m\) over either field. For a polynomial of degree
\(r<m\), clear denominators to have coefficients polynomial
in \(t,X,W,Z,\xi,\alpha^m,\omega\). Expand about \(\alpha_n\)
and evaluate at a putative root. Its difference from
\(\alpha_n\) has exponent \(\gamma_{n+1}\). The term of
degree \(k\) if nonzero has exponent
\[
       (k+m a_k)\gamma_{n+1}+b_k+c_k\Delta
\]
with \(a_k\) nonnegative bounded independently of \(n\),
\(c_k\) integral and \(b_k\) rational with denominator
prime to \(l_{n+1}\). Only the bounded number of factors
\(\alpha^m\) in a coefficient can contribute this new
denominator. For \(l_{n+1}\) sufficiently large a tie forces
the same \(k+ma_k\) by irrationality and reduction modulo
\(l_{n+1}\), hence the same \(k\). Thus the least exponent
cannot cancel. The two polynomials \(Y^m-z,\ Y^m-b_0\)
attain the degree. The common distance for \(U\) is therefore
\(d=|tX|\), unattained.

For the powers \(ml<q\) of \(p\), \(T^{ml}=z^l+C^l\)
has an exponent outside \(\mathbb Q+q\mathbb Z\Delta\)
for \(L_0\). For \(L_1\), the residue of
\((T^{ml}-b_0^l)/C^l\) is \((1-W)^l\), outside
\(\widetilde L_1=\mathbb F_p(W^s,Z,\xi)\).
To verify the latter field equality expand any polynomial
in \(b_0\) over \(\mathbb F_p(t,C,Z,v_1,u)\) at
\(\alpha_n^m\). The coefficients have exponents in
\(l^{-1}\mathbb Z+m\mathbb Z\Delta\), \(l=\prod_{4\le i\le n}l_i\),
and leading coefficients in \(\mathbb F_p(W^s,Z,\xi)\)
by the independent values and the trivial valuation on
\(\mathbb F_p(Z,v_1,u)\). The \(j\)-th term adds
\(jm\gamma_{n+1}\), giving distinct leading exponents for
large \(n\). The minimum must come from \(j=0\) eventually,
since its fixed rational part cannot use a new prime for
every \(n\). Pass to quotients. This verifies minimality
of \(q\). Also \(\lambda=|C|^s=|h|\) and
\(|T^q-A|=\lambda|\omega|<\lambda^2\).

\paragraph{The charts.}
Use in the two cases respectively
\[
 (R,B,k_*)=(z,h,\mathbb F_p(W,v_0,u)),\qquad
           (b_0,C,\mathbb F_p(Z,v_1,u)).
\]
Take \(k_*[t,B,y]_{(t,B,y)}\) with boundary \(t,B\) and
the three indicated residue lifts. With \(j=pm\), use
successively \(y=tR,\ y_0=R-1,\ y_1=y_0/t^j-1,\
y_2=y_1/t^j-1\). The first three positive exponents of
\(R\) are \(j,2j,3j\) with coefficient one, so old parameters
become monomials and powers of \(t\) clear denominators.
Use the finite affine presentations over the prime field
adjoining the displayed residue lifts.

Take old polynomials \((Y^m-t^m z)^N\) and \((t^m C)^N\).
Both lie in their initial models and evaluate to \((t^m C)^N\).
The first scaled monic factor \((Y^m-z)^N\) has shifted
coefficient Frobenius polynomial
\((h^m(v_0+u)^m+V^m)^N\), so all nonzero requested
coefficients are monomial, including across separate blocks.
The other monic factor is one. Translate \(u\) by
\(-\omega\). Its derivative on \(A\) is \(h\), maximal in
norm among the indicated coordinate derivatives. Indeed
\(z^s,b_0^s,C^s\) have derivative zero, \(Z\) is a unit,
and the logarithmic derivative of \(h\) in its own boundary
direction is \(h\). This sends \(u\) to \(\xi\), \(A\)
to \(T^q\), gives \(U^+=\omega\), \(G=-hY\), and sends
both scaled series to the same constant. Thus \(r_*=1\).

For the common successor take
\[
 D=C/t^{3j},\qquad Y_+=\frac{T-1-t^p-t^{2p}}{t^{3p}}-1,\qquad
 \mathbb F_p(W,Z,\xi)[t,D,Y_+]_{(t,D,Y_+)}
\]
with boundary \(t,D\), adjoining also \(1/Z\) in the affine
presentation. The two images of \(y_2\) are
\(t^j((1+Y_+)^m-D)\) and \(t^j((1+Y_+)^m-D+DW)\).
These are monomial. All transported generators and \(T\)
belong to the ring. The recovery formulas above, with
\(1/Z=v_0+\xi\) in the first case, show that \(t^{3j}C^s\)
and \(t^{3j}CZ\) respectively clear its affine generators
over the corresponding transported model with \(T\) adjoined.
The original chart returns by adjoining \(\omega\) at the
centre. The first polynomial has the sole root \(t\alpha\)
at distance \(d\), counted \(Nm\) times. The second has none.
\end{proof}

Even keeping the transported field and every transported
parameter need not suffice. Replace \(W\) by \(W-\xi\) in
the first old chart, retaining the same other generators.
The independent residue check persists and \(W\) is recovered
after adjoining \(U\). Both image algebras agree since the
image of \(u\) is \(\xi\). Only one transported residue
lift differs. On the original and modified charts take
\[
             t^q hW,\qquad Y^q+t^q(h(W-\xi-v_0)-z^s).
\]
The second scaled factor divided by \(t^q\) is
\(h((W-\xi)+u)+(Y^q-A)\), with monomial constant block.
In the successor \(h(W+Y)+G(Y)=hW\) gives the same constant.
The old potentials are zero and \(q\), since the second
polynomial has value of norm \(d^q\) at \(U\).

\subsection{A logarithmic stopping rule}

Group each adjoining without recentring with the following
exchange or ramification at its prepared pair. Every other
step counts as a single block. Stop at the first block
boundary of potential zero. Allow two conventions, preserving
the distance at adjoining as in Lemma~\ref{eq:prepare},
or allowing a smaller distance as in the step definition
of \cite[Definition 14.5(2)]{F}. In both cases let
\[
 n_i=Z_{F_i}^{\le}(0,|U_i|),\qquad
 o_i=Z_{F_i}^{<}(U_i,d_i),\qquad d_i=\operatorname{dist}(U_i,l_i).
\]
These are counts for the actual successor series of
\S\ref{eq:step}. For a recentring or adjoining let \(b_i\)
be the degree of the chosen root over \(\widehat l_i\).
For an exchange take \(b_i=q\), for ramification
\(b_i=e'q_1\) in Proposition~\ref{fr:countfold}.

\begin{theorem}[Length and minimum counts]\ResultNode{Length and minimum counts}\label{fr:endlength}
Every \(b_i\ge2\). Between block boundaries \(i\le j\),
\[
                         n_j\prod_{i\le k<j} b_k\le n_i .
\]
For exchange or ramification the right side can be replaced
by \(o_i\) on that step. If the initial potential \(\Pi_0\)
is positive, the number \(N\) of individual steps satisfies
\[
 N\le 1+\lfloor\log_2 n_0\rfloor,\qquad
 N\le 2+\lfloor\log_2\Pi_0\rfloor,\qquad
 2\le n_0\le\left\lfloor\frac{\log|\psi|}{\log |U_0|}\right\rfloor.
\]
The extra one in the first inequality can be omitted for
a final single step, or for the distance-preserving convention
with \(p\ge5\).

For each convention the following are the least possible
initial counts. Each minimum for \(n_0\) and, for positive
length, each minimum for \(\Pi_0\) is attained along with
every larger integer, separately.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{n_0}&\multicolumn{2}{c}{\Pi_0}\\
 N&\text{preserved}&\text{may drop}&\text{preserved}&\text{may drop}\\ \hline
 0&0&0&0&0\\
 1&2&2&1&1\\
 2&\min(p,4)&2&2&1\\
 \ge3&2^{N-2}\min(p,4)&2^{N-1}&2^{N-3}\min(p,4)&2^{N-2}
\end{array}
\]
\end{theorem}

\begin{proof}[Proof of the bounds]
The weighted division argument in \S\ref{fr:counts} prepares
the series over the completed coefficient field on
\(|X|\le |U_i|\), even if \(|U_i|\) is not a ground norm.
A zero counted by the potential cannot belong to the
completion, by approximation from \(l_i\) within its positive
distance to \(U_i\). Positive potential therefore implies
\(n_i\ge2\). The norm bound is \(|\psi|\le |U_i|^{n_i}\).
At unattained distance the potential is divisible by \(p\)
even without preparation. Indeed any counted zero has
the same distances to ground points as \(U_i\). All conjugates
have these distances by uniqueness of the valuation over
a complete field \cite[Lemma 6.1]{glAbs}, so lie
in the same closed disc by taking the infimum. If their
irreducible factor had degree prime to \(p\), averaging its
roots with multiplicities would give a point of the completion
there.

At recentring the chosen centre is outside the completion,
since it is closer than \(d_i\). The conjugate closed discs
of radius \(|U_i-c|\) about the conjugate centres lie in
the initial closed disc and are pairwise disjoint by the
strict bound and separation. They have equal counts by
conjugacy. This gives the inequality. At an adjoining the
degree is also at least two. In degree one the given scalar
multiple of the minimal polynomial over the old field would
put the root in that field. The open discs of radius \(d_i\)
about the \(q\)-th roots of the conjugates of \(a\) are
disjoint by separation and have equal counts. One of them
is the open disc at \(U_i\), so \(b_i o_i\le n_i\).
Also \(o_{i+1}\le o_i\) since the series and coordinate
are unchanged. An exchange satisfies \(q n_{i+1}\le o_i\)
by Theorem~\ref{eq:transport} at \(|U_{i+1}|\).
Ramification gives the corresponding inequality by
Proposition~\ref{fr:countfold}. This proves the assertion
also for the double block. In these two changes the factors
are nontrivial powers of \(p\).

At the start \(i\) of the last block,
\(2^{i+1}\le n_0\), proving termination and the first bound.
If this block is double and distance is preserved, a positive
\(o_i=o_{i+1}\) is divisible by the prepared power by
Theorem~\ref{fr:countend}, hence \(n_i\ge4\). Otherwise
positive potential forces nonattainment and \(n_i\ge p\).
This gives the first two columns as lower bounds.
For the last two, write \(m_j\) for the corresponding lower
bound on the closed count at length \(j\). A first recentring
has \(n_1\le o_0\) by inclusion, and a first exchange or
ramification has \(pn_1\le o_0\). A first double block
has \(pn_2\le o_0\). Thus for \(N\ge3\),
\(\Pi_0\ge\min(m_{N-1},p m_{N-2})=m_{N-1}\).
At \(N=2\) a first single step requires \(\Pi_0\ge2\),
and a distance-preserving double block requires
\(\Pi_0\ge p\) by the open or unattained divisibility.
This proves the lower bounds and the claim in terms of
\(\Pi_0\). We construct all the required examples next.
\end{proof}

\paragraph{Quadratic recentrings.}\label{fr:endquadratic}
Write \(s=w^p\) for transcendental \(w\),
\(x=t^{\sqrt2},\ k_i=\mathbb F_{p^{2^i}}\), and choose
\(\alpha_i\in k_i\setminus k_{i-1}\) for \(1\le i\le r\).
Set \(C_i=\sum_{j=1}^i t^j\alpha_j,\ C=C_r\), with
\(C_0=0\). For \(r\ge1\) take
\[
 \begin{gathered}
 D=t^{r+1},\quad l_i=k_i(s,t,x),\qquad
 U_i=C-C_i+Dw+z,\\
 F_0(V)=\prod_{\sigma}(V-\sigma C),\qquad
 F_i(V)=F_0(V+C_i)
 \end{gathered}
\]
where \(\sigma\) runs over the \(2^r\) powers of Frobenius
on \(k_r\), fixing \(t\). Choose \(z\) by
Lemma~\ref{fr:endfree} over \(l_r(w)\), with exponents in
\(\mathbb Z+\sqrt2\,\mathbb Z\) strictly above \(r+1\).
Thus \(l_i,U_i\) give thick fields by finiteness, \(U_i\)
is transcendental, and all stages have rational rank two
and residue transcendence degree one by the supports.
The coefficient charts use \(k_i[s,t,x]\) at the centre,
with boundary \(t,x\) and residue lift \(s\).

At \(i<r\) the distance is \(|t|^{i+1}\), attained at zero
since \(U_i/t^{i+1}\) has residue \(\alpha_{i+1}\) outside
\(k_i(s)\). The same exclusion for all Frobenius powers
precludes preparation. Recentre at \(t^{i+1}\alpha_{i+1}\),
quadratic even over the completion by residue. Its conjugate
distance and first derivative norm both equal \(|t|^{i+1}\),
the second Hasse coefficient is one, and \(t^{i+1}\)
clears the new generator over the adjoined model. The carrier
completion stays the same since
\((U_i/t^{i+1})^{p^{j2^{i+1}}}\to\alpha_{i+1}\).
A root contributes precisely when \(\sigma\) fixes \(k_{i+1}\),
as seen at the first moved index. Thus the successive
potentials before the last change are \(2^{r-i-1}\). The
final root zero is excluded at the attained distance
\(|D|\) by the residue of \(w\), and the others are farther.
This gives \(N=r,\ n_0=2^r,\ \Pi_0=2^{r-1}\).

\paragraph{A last adjoining with smaller distance.}
Replace the last recentring by adjoining
\(a=c^p+D^ps,\ c=t^r\alpha_r\). The field is \(l_r\)
by recovery of \(\alpha_r^p\), with denominator \(t^{rp}\).
The quadratic has coefficients in \(k_{r-1}[s,t]\).
Residue after subtracting \(D^ps\) and dividing by \(t^{rp}\)
gives degree two over the completion. The separation and
first derivative norm are \(|t|^{rp}\), and \(a\) is
\(t^{rp}\) times a unit. The new distance is \(|D|\)
at \(c\). The potential is zero but the required exchange
remains. Indeed \(|U_{r-1}^p-a|=|z|^p<|D|^p\).
Use \(c,b=D\), so \(T=w+z/D,\ a'=s\), and the scaled
series is
\[
                 DX\prod_{\sigma\ne1}(C-\sigma C+DX).
\]
The coefficient of \(X\) is a monomial, since
\(C-\sigma C\) is \(t^i\) times a unit for the first index
moved. After removing this coefficient one has \(X\) times
a strict unit. The only block \(X\) gives \(s+Y\) after
coefficient Frobenius and shift. Translate \(s\) by
\((z/D)^p\), with derivative one, giving \(U^+=s-T^p\).
The twist fixes the coefficients of the scaled series,
so the successor series is constant. The chart
\(k_r[T,t,x]\) at the centre has boundary \(t,x\),
residue lift \(T\) and denominator one over the image
with \(T\) adjoined. It recovers \(s=T^p+U^+\).
The successor field with \(U^+\) adjoined is
\(l_r(U_{r-1})\), hence the coefficient field is thick by
Proposition~\ref{eq:thick}. This gives length \(r+1\).

\begin{proposition}[A final double block without distance loss]\ResultNode{A final double block without distance loss}\label{fr:endsharp}
For every \(p\) and \(r\ge0\) one can have
\(N=r+2,\ n_0=2^rp\) with the distance preserved.
\end{proposition}
\begin{proof}
Keep the quadratic constants and set
\[
 \begin{gathered}
 B=r+1,\quad A=4(B+2r+8),\quad D=t^A,\\
 K=k_r(s,t,x),\qquad H(X)=X^p-D^{p-1}X .
 \end{gathered}
\]
Use Lemma~\ref{fr:endfree} over \(K\) with exponents from
\(\mathbb Z+\sqrt2\,\mathbb Z\) increasing to \(A\),
starting \(y\) with the terms \(t^l\) for
\(B\le l\le B+2r+7\). Then choose \(z\) by the same
lemma over \(K(y,w)\) with exponents above \(A\). Put
\[
 \begin{gathered}
 Y=H(y),\qquad l_i=k_i(s,t,x,Y),\qquad
 U=y+Dw+z,\qquad U_i=U+C-C_i,\\
 F_0(V)=\prod_\sigma(H(V-\sigma C)-Y),\qquad F_i(V)=F_0(V+C_i).
 \end{gathered}
\]
All fields are thick by the lemma, finite extensions and
rational restriction, since \(K(y,w,z)\) is finite over
\(l_i(U_i)\) and \(K(y)\) over \(l_i\).
The two ranks are again two and one. The \(l_i\) have
residue field \(k_i(s)\) by their coefficients. Each
\(U_i\) is transcendental and the common evaluation is nonzero.

Translation \(y\mapsto y+D\) fixes \(l_r\) and preserves
every leading term in \(K(y)\), by the root separation
in Lemma~\ref{fr:endfree}. Hence \(|y-c|>|D|\) for all
\(c\in l_r\), by applying translation to \(y-c\).
The partial sums show the distance of \(U\) is \(|D|\),
unattained. No positive Frobenius power has a strict
approximation there. After subtracting \((Dw)^{p^i}\)
it would give one for \(y^{p^i}\), impossible since the
translation preserves the norm of the error and changes
\(y^{p^i}\) by \(D^{p^i}\).

Use the \(r\) quadratic recentrings as before. Now the
roots at the start are \(y+\sigma C+jD\), \(j\in\mathbb F_p\),
all in the initial closed disc. The potential before each
quadratic change is \(2^{r-i-1}p\), then \(p\) at \(i=r\)
by nonattainment. At the last recentring, if present, each
surviving root divided before the translation by \(t^r\)
has residue \(\alpha_r\). The same Frobenius limit puts
\(\alpha_r\) in the complete field of this root, so the
degree drops by two as a factor. This verifies the strict
secondary decrease when the potential stays equal.

Adjoin \(a=y^p+D^ps=Y+D^{p-1}y+D^ps\). Its polynomial
\[
        (V-D^ps)^p-D^{p(p-1)}(V-D^ps)-Y^p
\]
has roots \(a+jD^p\) and is irreducible over the completion.
A factor of smaller positive degree would put \(a\) there
by averaging its roots and subtracting a multiple of \(D^p\),
hence also \(y\), contradicting the distance. On the other
hand \(X=(U^p-a)/D^p\) is small and \(X^p-X\) belongs to
\(l_r(U)\) by the displayed equation at \(U^p\). Thus
\(X=-\sum_{j\ge0}(X^p-X)^{p^j}\) is in its completion.
The adjoining gives \(K(y)\), preserving distance, now
attained at \(y\) since the residue \(w\) of \((U-y)/D\)
lies outside \(k_r(s)\). The roots on that sphere are
excluded, so the potential becomes zero.

Make the prescribed exchange with \(c=y,\ b=D,\ a'=s\).
Here \(T=w+z/D\) and \(|U^p-a|=|z|^p<|D|^p\). The series
after scaling is
\[
 D^p(X^p-X)\prod_{\sigma\ne1}
        \bigl(H(C-\sigma C)+D^p(X^p-X)\bigr).
\]
Each \(H(C-\sigma C)\) is \(t^{pi}\) times a unit for
the first index moved, since \(i<A\). The coefficient at
index one is a monomial and division leaves \(X^p-X\)
times a strict unit. The blocks \(s-X,1\) give
\(s^p-s-Y,1\) after the shifted coefficient Frobenius,
with unit constants. Use the preceding derivative-one
translation on \(s\), again giving a constant successor.

For completeness the intermediate charts have coefficient
lifts \(s\), boundary \(t,x\) and one ordinary parameter.
Use \(R_{-1}=Y\), then
\[
 R_j=\frac{Y-\sum_{l=B}^{B+j}t^{pl}}{t^{p(B+j)}}
                        \quad(0\le j\le 2r).
\]
The prescribed initial terms give \(Y=t^{pB}(1+R_0)\)
and \(R_j=t^p(1+R_{j+1})\) for \(j\ge0\) where defined.
During quadratic step \(i\) refine to \(R_{2i}\) and take
\(R_{2i+1}\) in the output, with denominator \(t^{p+i+1}\).
For adjoining refine to \(R_{2r}\). Put \(J=B+2r+1\)
and
\[
             V_j=\frac{y-\sum_{l=B}^{J+j}t^l}{t^{J+j}}
                                      \quad(0\le j\le4).
\]
Take \(V_0\) after adjoining, with denominator \(D^{p-1}t^J\).
Indeed
\(R_{2r}=t^p((1+V_0)^p-D^{p-1}y/t^{pJ})\) is monomial
by the choice of \(A\). Also \(a\) is associated to \(t^{pB}\)
and its polynomial has derivative \(-D^{p(p-1)}\) and
sole nonzero higher Hasse coefficient one. Use \(V_1,V_2,V_3\)
in the three exchange refinements and \(V_4\) with residue
lift \(T\) in the output, since \(V_i=t(1+V_{i+1})\).
All charts are localizations at the centre of the polynomial
algebras on these entries over the current finite constant
field, by independence and the displayed residues. The last
denominator over the transported generators with \(T\)
adjoined is \(t\). The successor coefficient field is
\(k_r(T,t,x,y)\), and adjoining \(s-T^p\) gives \(K(y,U)\),
so thickness again descends and the old chart is recovered
in the new centre. This includes \(r=0\), with empty products
equal to one.
\end{proof}

\paragraph{Attaining the full ranges.}
For preserved distance use \(r=N-2\) in
Proposition~\ref{fr:endsharp} for \(p=2,3,\ N\ge2\), and
\(N\) quadratic recentrings alone for larger primes. For
the smaller-distance convention take the modified quadratic
chain with \(r=N-1\). One recentring gives \(N=1\).
For \(N\ge3\) the first recentring in the minimal examples
gives \(\Pi_0=n_0/2\). For minimum potential at \(N=2\)
use two recentrings for preserved distance, the modified
quadratic chain otherwise.

Multiplying the initial polynomial by \(V^a\), \(a\ge0\),
increases the initial closed count by \(a\). The added
zero stays excluded by nesting of the potential regions.
At a final exchange the new factor is \((B_0+DX)^a\)
with \(B_0=C\) or \(C+y\), a monomial of exponent one
in \(t\). Thus it adds only a fixed monomial and a strict
unit to the factorization, both fixed by the twist. For
length zero use \(V^a\) alone.

To increase positive initial potential by \(a\) use instead
the \(a\)-th power of the first quadratic
\((V-c)(V-c')\), for \(c=t\alpha_1\) and its conjugate \(c'\).
Exactly \(c\) contributes, and both are excluded after the
first constant extension. At a terminal exchange after a
recentring the constants \(B_0-c,B_0-c'\) are respectively
\(t^2,t\) times units, again giving fixed strict unit factors
after normalization. If the chain consists of the modified
quadratic double block alone the two factors are \(DX\)
and \(c-c'+DX\). This replaces the monic factor by
\(X^{1+a}\). Writing \(1+a=ph+r,\ 0\le r<p\), the blocks
in powers of \(X^p-s\) are
\(\binom hi s^{h-i}X^r\), with shifted coefficient
Frobenius polynomials \(\binom hi s^{p(h-i)}(s+Y)^r\).
All required coefficients are monomials or zero. The
terminal series is still constant since the scaled product
is fixed. This finishes the proof of Theorem~\ref{fr:endlength}.
\sectionbreakifneeded
\section{The absolute polynomial family}\label{gl:pff}
The critical step in the positive corank case of the preceding
induction is the existence of the flow in \ref{eq:pff}. There are
two distinct demands on it. Its action has to be almost iterative
on the entire valued field, and its first failure of strictness
has to be detected on the affine ring used in the induction.
The following arguments address the normalization and the second
demand. They also give a necessary condition for any construction
of the flow.

\subsection{The perfect-ground specialization}

\begin{proposition}[The residue field need not be finitely generated]\ResultNode{The residue field need not be finitely generated}
\label{gl:pfnormal}
For a finitely generated extension \(K/k\) of a perfect field of
characteristic \(p>0\), with a real valuation trivial on \(k\),
the normalized data of \cite[Definition 7.2]{F} always exist.
For this ground the family problem there is equivalent to the
one of \cite[Theorem PF]{LU}.
\end{proposition}
\begin{proof}
Write \(A,\Gamma,\ell\) for valuation ring, multiplicative value
group and residue field. For \(A^p\subset A\) the residue and value
subobjects are \(\ell^p,\Gamma^p\), since
\(|b|\le1\) if and only if \(|b^p|\le1\). The fundamental inequality
\cite[Tag \stacks{0ASH}]{Stacks} gives
\[
           [\Gamma:\Gamma^p][\ell:\ell^p]\le [K:K^p]<\infty .
\]
Lift a \(p\)-basis of \(\ell\) to units \(w_i\), and a basis
of \(\Gamma/\Gamma^p\) to \(x_j\in K^\times\). The products
\(w^I x^J\) with individual exponents below \(p\) are orthogonal
over \(K^p\) by the coset and residue argument in
Theorem~\ref{eq:normalize}. That calculation requires only
finite \(p\)-degree. Complete this \(p\)-independent list \(w,x\)
to a basis by \cite[Tag \stacks{07P2}]{Stacks} over \(\mathbb F_p\). The two
tuples from the ground in the normalized data are empty.

Both \(K\) and \(\ell\) are separable over the perfect field \(k\),
and relative \(p\)-bases are absolute since \(k\subseteq k^p\).
In \(\ell\), Mac Lane's independence theorem
\cite[Theorem A1.4(c)]{glEis} gives algebraic independence of
\(\bar w\) over \(k\). In \(K\) we have finite generation as well.
Thus by \cite[Corollary A1.5(a),(b)]{glEis} its \(p\)-bases are
exactly its separating transcendence bases. In particular
\([K:K^p]=p^{\operatorname{trdeg}_kK}\). No such assertion
about generation of \(\ell\) is needed.
All absolute derivations kill \(k\),
so their boundedness is precisely thickness by
Proposition~\ref{eq:thick}. Finally any flow with identity constant
term on \(K\) fixes \(k\), since its value on \(c\in k\) is
a \(p^a\)-th power for every \(a\). Thus the same map and constants
give exactly the two conclusions.
\end{proof}

\subsection{How to test sharpness}

\begin{proposition}[Dichotomy for coefficient bounds]\ResultNode{Dichotomy for coefficient bounds}\label{gl:exit}
Let \(K\) have finite \(p\)-degree. Let a ring map \(\theta\)
with identity constant term be polynomial on an absolute \(p\)-basis
and satisfy (F1) and restriction at \(\Lambda\). Put
\[
             U_m=\sup_{f\ne0}|\theta_m(f)|\Lambda^m/|f|.
\]
Either \(U_m\le b^m\) for all \(m>0\) with some \(b<1\), or
\(\limsup_{m\to\infty} U_m=1\). The latter is equivalent both
to \(\sup_{m>0}U_m=1\) and to (F3). With (F2), it suffices
to take the upper limit along \(p\)-powers. Moreover (F3) forces
\[
       [\widehat K:\widehat K^p]>
                 [\Gamma:\Gamma^p][\ell:\ell^p].
\]
\end{proposition}
\begin{proof}
The point of the proof is to use two different bases of the
completion. Nearly orthogonal bases detect the limiting alternatives.
A polynomial basis then makes slow decay impossible.

The map extends isometrically to \(H=\widehat K\) with values in
\(B_\Lambda(H)\) by (F1). Strictness persists by approximation with
error less than the absolute value of the element, and the suprema
are unchanged. The given basis monomials span \(H/H^p\) as a vector
space by closedness, as in Proposition~\ref{eq:thick}. For any basis
\(e_i\) over \(H^p\) choose \(C\ge1\) bounding the norm of each
term of a basis expansion by \(C\) times the norm of its sum. Set
\(V_j=\max_i|\theta_j(e_i)|\Lambda^j/|e_i|\).
Expanding \(\theta(\sum e_i h_i^p)\) gives
\[
                  U_m\le C\max_{j+pn=m}V_j U_n^p .
\]
Since \(V_j\to0\), discarding its tail and passing to the upper
limit gives \(u\le C u^p\) for \(u=\limsup U_m\).
We may get \(C\) arbitrarily close to one. Indeed \(H\) is
complete of finite \(p\)-degree, so the almost orthogonal
\(p\)-basis construction after Lemma~\ref{eq:trace} applies
with \(E=H^p\). Its proof in Theorem~\ref{gl:jac} is independent
of the flow. It follows that \(u=0\) or \(1\). If the degree were
the product in the assertion, the orthogonal products in the
previous proof would form a basis of \(H\) over \(H^p\), since
completion is immediate. With \(C=1\), induction gives
\(U_m\le\sup_{j>0}V_j<1\) for \(m>0\).

Take now a basis extracted from the given polynomial monomials,
with fixed \(C\), and \(D\) bounding the image degrees.
For \(A=C^{1/(p-1)}\) and \(m>D\),
\[
              AU_m\le\max_{m-D\le pn\le m}(AU_n)^p .
\]
If \(u=0\), choose \(N\) so \(AU_n<1\) for \(n\ge N\).
Choose \(0<b<1\) with \(AU_n\le b^{n+D/(p-1)}\) for
\(N\le n<pN+D\). The estimate propagates upwards since
\(pn+pD/(p-1)\ge m+D/(p-1)\).
Testing on powers gives \(U_{p^a m}\ge U_m^{p^a}\), proving
\(U_m\le b^m\) even for the initial indices. This excludes
(F3) near \(\Lambda\). If \(u=1\), multiplication by
\((r/\Lambda)^m\) for any \(r>\Lambda\) gives a supremum
strictly above one and hence a witness. Under (F2) take
\(p^a\le m<p^{a+1}\). The coefficient of \(X^{p^a}\) in
\((1+X)^m\) is the leading base-\(p\) digit modulo \(p\),
by Frobenius. The group estimate gives
\(U_m\le\max(c_0,U_{p^a}U_{m-p^a})\), proving the last test.
\end{proof}

\subsection{Finding the specialization on the prescribed model}

Theorem~\ref{gl:motion} used algebraicity over a fixed ground.
For the absolute flows of \cite[\S7.2]{F}, even the constants in
the defining equations can move. The following strengthening of
the radius argument in \cite[Proposition 12.6]{F} uses Frobenius
to make their variations contractive.

\begin{theorem}[Height one arbitrarily near the limit]\ResultNode{Height one arbitrarily near the limit}\label{gl:annulus}
Let \(K/k\) be finitely generated with \(k\) \(F\)-finite,
\(K\) thick and nontrivially valued, \(k\) trivially valued.
Suppose \(\theta\) satisfies Proposition~\ref{gl:exit} and (F3).
No group estimate is needed. Write \(H=\widehat K\), and fix
a valued algebraic closure of \(H\). For any affine \(k\)-algebra
\(A\subset K\) of fraction field \(K\) there is \(R>\Lambda\)
on which every image from \(A\) is restricted. For algebraic
\(z\) with \(\Lambda<|z|\le R\) set
\(e_z(f)=\theta(f)(z)\). On each fixed finite-dimensional
\(k\)-subspace of \(A\) all these maps preserve norms for
\(|z|\) sufficiently close to \(\Lambda\) from above.
Whenever the kernel on \(A\) is nonzero
it has height one. In that case the field \(E_z=\operatorname{Frac}e_z(A)\)
over \(e_z(k)\) is thick, of transcendence degree one less than
\(K/k\), with unchanged rational rank and residue transcendence
degree. Any \(p\)-basis of \(E_z\), augmented by \(z\), is a
\(p\)-basis of \(H(z)\).

In every annulus \(\Lambda<|z|\le r\) with \(r\le R\) and
\(r>\Lambda\) such nonzero kernels exist and have zero intersection.
Their least relation degrees in fixed algebra generators tend to
infinity as \(|z|\) decreases to \(\Lambda\).
\end{theorem}

\begin{proof}
\emph{A common radius.}
Choose an absolute \(p\)-basis \(s\) of \(k\), generators \(y\)
of \(A/k\), and an absolute \(p\)-basis \(\tau\) of \(K\)
with polynomial image. As in Lemma~\ref{fr:finite}, expanding over
\(k^{p^h}\) gives Taylor series \(P_a\) for \(a\in k\) such that
\(\theta(a)=P_a(\theta(s)-s)\). All their coefficients have norm
at most one. On tuples of norm at most \(\delta<1\) the series
are bounded by one and are 1-Lipschitz by telescoping.

For \(g\) in the list \(s,y\) choose rational functions in \(y\)
over \(k\) giving \(g=\sum_{I<p}\tau^I h_{gI}(y)^p\).
Use fixed expressions with nonvanishing denominators. In them
replace \(y\) by \(X_y\) and each scalar \(a\) by \(P_a(X_s-s)\),
writing \(h^*_{gI}\) for the result. The tuple
\(X^*=\theta(s,y)\) is a fixed point at \(\Lambda\) of
\[
           F_g(X)=\sum_{I<p}\theta(\tau)^I h^*_{gI}(X)^p .
\]
Each denominator there is the image of a nonzero element, so its
constant term dominates strictly. Fix a strict upper bound
\(\delta<1\) on \(\|X^*_s-s\|_\Lambda\), a strict finite bound on
the remaining entries, and for each denominator a strict bound on
its difference from its constant, smaller than the constant norm.
On these sets the rational expressions have a common Lipschitz
bound by the inverse difference formula. The finite polynomial
factors are bounded up to \(2\Lambda\). Thus
\(\|F(X)-F(Y)\|\le C\|X-Y\|^p\) with a common \(C\).
Choose a ball radius \(\epsilon>0\) small enough to retain the
bounds under perturbation and with \(C\epsilon^{p-1}<1\).
More explicitly, first bound changes in the denominators using
the polynomial numerators of their expressions on the bounded
tuple set. Choose their changes smaller than the allowed bounds,
then use reciprocal bounds for the fractions.

Take a polynomial truncation \(b\) with
\(\|b-X^*\|_\Lambda<\epsilon\). Then \(\|F(b)-b\|_\Lambda<\epsilon\).
The strict bounds for \(b\) persist for some \(R>\Lambda\), first
for its polynomial entries, then for the convergent \(P_a\) and
inverted denominators, and finally for the residual. Indeed a
series restricted at a larger radius has right continuous norm by
uniform approximation with polynomials on any smaller closed disc.
The closed \(\epsilon\)-ball about \(b\) at this \(R\) is mapped
into itself contractively. Its fixed point restricts to \(X^*\)
by uniqueness at \(\Lambda\). The formula for \(P_a\) now works
uniformly on \(k\), hence all images from \(A\) converge at \(R\).

\emph{The invariants and the kernel.}
On a finite-dimensional \(k\)-space of elements of \(A\) only
finitely many nonzero norms occur, since distinct norms give
independence. Lift bases on the successive norm quotients. This
gives an orthogonal basis, and the strict relative inequalities
on its members persist on some larger disc by continuity.
Together with the uniform displacement bound on \(k\), this gives
\(\|\theta(f)-f\|_r<|f|\) simultaneously on all nonzero vectors
for \(r\) close enough to \(\Lambda\).
Apply this once to numerators and denominators for \(\tau\),
a maximal independent set of values, and lifts of a residue
transcendence basis. Both latter lists are finite, since products
of the value representatives and residue powers are algebraically
independent by the distinct-value and residue argument. Shrink
\(R\) accordingly. The leading terms persist and
\(\theta(\tau)(z)\in E_z\). The two valuation invariants cannot
increase, since completion is immediate and the finite extension
\(H(z)/H\) has finite residue and value indices by
\cite[Tag \stacks{0ASH}]{Stacks}. The residue image of \(k\)
is unchanged.

Thickness gives the basis \(\tau^I\), \(I<p\), over \(H^p\).
Express the polynomials \(\theta(\tau)^I\) on this basis.
The coefficient matrix over \(H^p[T]\) is the identity at zero.
Shrink \(R\) past the finitely many determinant roots strictly
above \(\Lambda\). At every remaining \(z\) the matrix is invertible
over \(H(z)^p(z)\), giving \(H(z)=H(z)^p(E_z,z)\). Thus for
\(d=\operatorname{trdeg}_k K\),
\[
 d_p(k)+d=d_p(H(z))\le 1+d_p(E_z)
                   =1+d_p(k)+\operatorname{trdeg}_{e_z(k)} E_z .
\]
Every strict prime inclusion costs at least one transcendence
degree. Lift independent elements of the upper quotient, append
a nonzero element killed there and, in a putative relation, cancel
the largest common power of the latter before reducing. This proves
independence in the lower quotient. Hence a nonzero kernel forces
height one and equality in the display. Any \(p\)-basis downstairs
together with \(z\) therefore generates with exactly the right
cardinality. Its basis products prove independence over \(H(z)^p\)
for every \(E_z^p\)-independent list in \(E_z\), by a nonvanishing
minor. Since the finite extension \(H(z)\) is complete, this implies
thickness by Proposition~\ref{eq:thick}.

\emph{Producing zeros.}
Choose \(\Lambda<r<R\). The fraction calculation preceding
Theorem~\ref{gl:motion} gives a witness \(0\ne f\in A\) at \(r\).
There is a first radius \(u\in(\Lambda,r]\) where a positive
term ties the constant. Decay at \(R\) leaves finitely many
candidates. Choose algebraic \(a\) with \(|a|=u\) using a root
of the quotient of the two coefficients. Divide \(\theta(f)(aT)\)
by the last coefficient attaining its norm. Over \(H(a)\) the
result satisfies Theorem~\ref{gl:fibre} at radius one with leading
degree \(m>0\), integral lower terms, unit constant and strictly
smaller tail. Its quotient algebra at target zero thus has dimension
\(m\). A residue field embeds in the valued algebraic closure,
and the resulting evaluation is bounded by the finite basis
formula. Applying the bound to powers of \(T\) gives a root of
norm at most one. The unit constant excludes norm less than one.
Multiply by \(a\) to obtain \(z\). This proves existence arbitrarily
near the limit. Apply the finite-space argument to the span of
polynomials of each prescribed degree. It excludes kernels of that
degree sufficiently near \(\Lambda\), and hence excludes any
common nonzero element.
\end{proof}

\begin{example}[Specializations of height zero]\ResultNode{Specializations of height zero}\label{gl:heightzero}
Return to \(D=h\) in Example~\ref{gl:limits}, with ground
\(\mathbb F_p\). Here \(x,z,y\) are an absolute \(p\)-basis.
The field is thick. Indeed \(|\partial_y f|\le |f|\) by (F1).
For \(f\in L(y)^\times\), evaluation at \(y=b_j\) preserves
its norm and those of its three partial derivatives for large
\(j\). Each \(b_j\) is a sum of monomials of norms at most
\(r_1\), so \(|x\partial_x b_j|\le r_1\). The Gauss estimate
on \(L\) gives \(|x\partial_x(f(b_j))|\le |f(b_j)|\).
Subtracting the chain rule term for \(b_j\) gives
\(|x\partial_x f|\le r_1|f|\). The same holds with \(z\)
in place of \(x\). Apply Proposition~\ref{eq:thick}.

At any value of \(K^\times\) just above one choose \(v\in H\)
of that norm transcendental over \(K\). Indeed \(K\) is countable
and each such sphere contains a multiple of all the distinct
units \(1+\sum_{i\ge1}\epsilon_i x^i\), \(\epsilon_i\in\{0,1\}\).
The specialization \(y\mapsto y+v\) is injective on
\(\mathbb F_p[x,z,y]\). The image field has a \(p\)-basis of
size three, as does \(H(v)=H\). Appending \(v\) to a basis can
therefore work only at the nonzero kernels of
Theorem~\ref{gl:annulus}.
\end{example}

\subsection{The optimal coefficient loss}\label{gl:loss}

The inequalities used in Proposition~\ref{gl:exit} allow a fixed
constant. For changing bases it is useful to identify the best one.
The constants in this calculation are an intermediate field, which
can be strictly larger than the field of \(p\)-th powers.

\begin{theorem}[A relative change of coordinates]\ResultNode{A relative change of coordinates}\label{gl:jac}
Let \(K^p\subseteq F\subseteq K\) in characteristic \(p>0\) and
let \(z_1,\ldots,z_M\) be a finite \(p\)-basis over \(F\). No
completeness is assumed. For the expansion \(f=\sum_{I<p} c_I z^I\)
over \(F\) write
\[
 C_z=\sup_{f\ne0}\frac{\max_I|c_Iz^I|}{|f|},\qquad
 D_j=z_j\partial_j^z,\qquad
 \Delta_z=\sup_{h_i\ne0}
       \left|\det\left(D_j(h_i)/h_i\right)\right|.
\]
With \(d_i=\operatorname{dist}(z_i,F(z_j:j<i))\) one has
\[
 C_z^{1/(p-1)}=\Delta_z=\prod_i\frac{|z_i|}{d_i}
                     \le\prod_i\|D_i\|.
\]
Zero distance gives infinity. For positive distances either
supremum is attained exactly when all the distances are attained.
In particular in one variable the Euler operator has norm
\(|z_1|/d_1\).
\end{theorem}
\begin{proof}
For the smooth Cartier theorem compare \cite[Theorem 7.2]{eqKatz}.
We first explain the relative top coefficient identity by a
calculation in a polynomial ring over the integers. This avoids
any choice of an absolute Cartier isomorphism for relative forms.
Let \(\lambda_z\) extract the coefficient of
\(\prod z_i^{p-1}\). Multiplication by any basis monomial permutes
the term spaces up to \(F^\times\) and rescales all norms by
the same factor. Hence \(C_z=\|\lambda_z\|\prod |z_i|^{p-1}\).

For a change of one variable \(Z=z_j\) to \(v=P(Z)\), with
coefficients in \(B=F(z_i:i\ne j)\) and \(\deg P<p\), suppose
\(q=P'(Z)\ne0\). Then \(B(v)=K\) by the prime degree. The
\(Z^{p-1}\)-coefficient of \(P^aP'\) after reduction by
\(Z^p\in F\) is zero for \(0\le a<p-1\), by differentiation.
For \(a=p-1\) it is \(q^p\). Indeed before reduction, the
universal integral polynomial identity
\[
 [Z^{ip-1}]P^{p-1}P'=i[Z^{ip}]P^p
\]
follows by differentiating the power and cancelling \(p\) over
the integers. In characteristic \(p\) the right hand side is
\(i([Z^i]P)^p\). Reducing and summing with factors
\((Z^p)^{i-1}\) gives precisely \(q^p\). Expand \(f/q\) in \(v\)
and extract the other top coefficients, using \(q^p\in F\).
Successive exchanges therefore give, for \(J=\det(\partial_j^z h_i)\ne0\),
\[
                  \lambda_z(f)=J^p\lambda_h(f/J).
\]
Indeed in the current coordinates the rows already introduced
are coordinate rows. The next row has a nonzero entry in an
unreplaced column by independence. Exchange there and apply
the chain rule. Permutations cause no factor since
\((\pm1)^{p-1}=1\) in the field. In particular \(h\) is a basis.
With \(a(h)=|J|\prod |z_i|/\prod|h_i|\) this proves
\(C_z=a(h)^{p-1} C_h\), whence \(C_z\ge\Delta_z^{p-1}\).
Using \(h_i=z_i-b_i\) with \(b_i\) in the preceding field gives
ordinary determinant one. Taking infima gives the stated product
as a lower bound for \(\Delta_z\).

To bound \(C_z\) from above, suppose all \(d_i>0\) and treat one
step \(B\subset B(z_i)\) of this ordered tower, using \(B\) now
for the preceding field. Every root \(\alpha\) of a polynomial
over \(B\) of degree below \(p\) satisfies
\(|z_i-\alpha|\ge d_i\). This is Lemma~\ref{eq:trace}, applied to the
preceding field and the pure extension of degree \(p\).
For a polynomial \(P\) of degree \(j<p\), factor
it over a valued algebraic closure. Each factor satisfies
\(\max(|z_i|,|\alpha|)\le (|z_i|/d_i)|z_i-\alpha|\).
Thus the largest term of \(P(z_i)\) has norm at most
\((|z_i|/d_i)^j|P(z_i)|\). Successive expansion down the tower
proves the upper bound. The determinant inequality is immediate.

For attainment, if a distance is missed, the trace argument gives
strict inequality for every root, as approximation to an element of
the completion at error below \(d_i\) would attain \(d_i\) already
in \(B\). Also \(d_i<|z_i|\). Thus the step estimate with exponent
\(p-1\) is strict on every nonzero polynomial, including constants.
Following a nonzero maximal term down the tower excludes attainment
of \(C_z\). If all distances are attained use the above triangular
change and \(f=\prod_i(z_i-b_i)^{p-1}\). Its top coefficient is one
by the change identity. Conversely, attainment of \(\Delta_z\)
would imply \(C_h=1\), so the \(h\)-monomials are orthogonal.
In a finite weighted maximum space every subspace admits closest
points. Eliminate a vector of the subspace at a coordinate attaining
its weighted norm. Subtracting its multiple to kill that coordinate
is a contraction and reduces the problem to the subspace with that
coordinate zero. Induction proves the assertion and gives all
distances. The empty case uses determinant and product one.
\end{proof}

For the normalized \(w,x,z\) of Proposition~\ref{gl:pfnormal} use
\(F=K^p(w,x)\). Orthogonality in the first two blocks shows the
full monomial constant equals \(C_z\). Thus bounds on just the
remaining Euler operators imply thickness. For any independent
family, the norm of its \(i\)-th Euler derivation on the field
generated by the family over \(F\) is obtained by taking the
other elements into the constants. The one-variable formula gives
\[
 \|D_i\|=\frac{|z_i|}
 {\operatorname{dist}(z_i,F(z_j:j\ne i))}.
\]
This holds even for an infinite index set, since only the last
degree-\(p\) step is used.

\begin{example}[Which field of constants?]\ResultNode{Which field of constants?}\label{gl:wrongbase}
For \(K=\mathbb F_p(t)\) trivially valued and \(G=\mathbb F_p(t^p)\)
one has \(G=K^p\). In \(\Omega_{G/\mathbb F_p}\) the differential
of \(t^p\) has norm one for the quotient seminorm generated by
\(\|a\,db\|\le|a||b|\), by the derivation with respect to the
generator of \(G\). It maps to zero in \(\Omega_{K/\mathbb F_p}\).
This tests the use of \(F=kK^p\) as constants on both sides even
when \(G\) contains \(K^p\). To test the missing inclusion as well,
keep \(G\) and use \(K=\mathbb F_p(t,u)\). Now \(u^p\notin G\),
and the same differential is killed.
\end{example}
\subsection{Three tests at the endpoint}

The obstruction in Proposition~\ref{gl:exit} is sharp in two
different directions. At a Gauss valuation the analytic inequalities
alone allow a slow tail. In corank one even a linear translation
can have a genuine endpoint, with exact group law.

\begin{example}[A slow tail on a Gauss field]\ResultNode{A slow tail on a Gauss field}\label{gl:slow}
Let \(k\) be perfect and trivially valued of characteristic \(p>0\).
On \(K=k(t_1,\ldots,t_n)\) take a nontrivial Gauss valuation of
arbitrary positive weights \(r_i\). Every absolute derivation
is bounded, yet there is no family as in Problem~\ref{eq:pff},
even if the group estimate is discarded.
\end{example}
\begin{proof}
The quotient rule gives \(\|\partial_i\|=r_i^{-1}\).
If the weights generate a group of rank \(d\), the Laurent
monomials of a basis of \(\ker(\mathbb Z^n\to\mathbb R_{>0})\),
\(a\mapsto r^a\), have algebraically independent residues.
They generate the residue field. In a fraction of norm one divide
both parts by a maximal term of the denominator and reduce.
Thus the residue field is rational of dimension \(n-d\) over
\(k\) and the corank is zero. By Proposition~\ref{eq:thick}
the left side in the strict degree inequality of
Proposition~\ref{gl:exit} is \(p^n\), while the right side is
\(p^d p^{n-d}\).

Drop polynomiality instead. For \(n=1,\ |t|=\rho<1\) substitute
\[
              t\longmapsto t+
                 \sum_{m\ge1} t^{1+\lceil\sqrt m\rceil}T^m .
\]
At radius one the displacement is restricted and bounded by
\(\rho |g|\) on each \(g\), by the Gauss rule on polynomials
and geometric inversion on fractions. For positive indices the
two terms of the group defect have respective bounds
\(\rho^2|g|\) and \(\rho|g|\), and at index zero they cancel.
For each \(R>1\), \(\rho^{\lceil\sqrt m\rceil}R^m\) is unbounded.
Thus all the analytic requirements hold, including the exit
condition.
\end{proof}

\begin{example}[A sharp radius already in degree one]\ResultNode{A sharp radius already in degree one}\label{gl:critical}
Fix \(0<\rho<1\) and a trivially valued \(F\)-finite field \(k\)
of characteristic \(p>0\). Let positive rationals \(\gamma_i\)
increase strictly to an irrational \(\alpha<\infty\), with distinct
prime denominators \(\ell_i\ne p\). In the Hahn field over \(k\)
with exponents in \(\mathbb Q\) and \(|t|=\rho\), put
\[
    x=\sum_{i\ge1}t^{\gamma_i},\qquad
    K=k(t,x),\qquad \Lambda=\rho^\alpha .
\]
Then \(K/k\) is a normalized thick rational function field of
corank one. The map fixing \(k(t)\) and translating \(x\) by \(T\)
is an exactly iterative polynomial family of radius \(\Lambda\).
\end{example}
\begin{proof}
This is the prime-denominator construction of
\cite[Example 12.7]{V} and \cite[Example 7.9]{F}. The support
is well ordered, as required in Poonen's series field
\cite[\S3]{frP}. Write \(x_i\) for the first \(i\) terms,
\(u_i=x-x_i,\ r_i=|u_i|\) and \(e_i=\ell_1\cdots\ell_i\).
For \(0\ne f\in k(t)[X]\) and \(\ell_{i+1}>\deg f\), write
\[
       f(x_i+U)=\sum_j a_j U^j,\qquad
       |f(x)|=\max_j |a_j|r_i^j .
\]
Indeed \(a_j\in k(t^{1/e_i})\), so the nonzero terms have
distinct exponents modulo \(e_i^{-1}\mathbb Z\).
This proves algebraic independence. The additive value group
lies in \(\mathbb Z_{(p)}\) and contains one, so its quotient by
\(p\) has basis the class of one. The residue field is \(k\).
A \(p\)-basis of \(k\) followed by \(t,x\) thus gives the
normalization, with \(x\) in the last block.

The coefficient derivations dual to the ground basis have norm
at most one on \(k(t^{1/e_i})\) and kill \(u_i\). There
\(\|\partial_t\|\le\rho^{-1}\), by differentiation of the
prime-to-\(p\) root. Keeping \(x\) fixed gives
\(|\partial_t u_i|\le\rho^{-1}|x|\).
On the displayed expansion these estimates bound the three
types of derivatives by \(1,\rho^{-1}|x|/\Lambda,\Lambda^{-1}\),
respectively, the last for \(\partial_x\). They pass to
quotients. Proposition~\ref{eq:thick} gives thickness.

Replacing \(u_i\) by \(u_i+T\) gives for \(m>0\)
\[
        |[T^m]f(x+T)|\Lambda^m
                         \le |f(x)|(\Lambda/r_i)^m<|f(x)|.
\]
Again geometric inversion extends strictness and decay to
fractions, and the translation law is exact on the generators.
Take now the separable minimal polynomial \(P_i\) of \(x_i\)
over \(k(t)\). Its conjugates come from multiplying \(t^{1/e_i}\)
by roots of unity over an algebraic closure of the constants.
Each conjugate \(b\ne x_i\) differs at an exponent at most
\(\gamma_i\). Thus among \(1/(x-b)\) the unique largest term is
\(1/u_i\), giving
\[
       |P_i'(x)/P_i(x)|=r_i^{-1}\longrightarrow\Lambda^{-1}.
\]
This tests every larger radius using just the first coefficient.
\end{proof}

\begin{remark}[The price of counting the value coordinate]\ResultNode{The price of counting the value coordinate}\label{gl:cost}
Take \(k\) perfect and \(\gamma_1=1/\ell_1\).
The exact monomial bound \(C_{t,x}\) of Theorem~\ref{gl:jac} is
\((|x|/\Lambda)^{p-1}\). Indeed powers of \(t\) below \(p\)
are orthogonal over \(K^p\), and the preceding logarithmic
derivatives give \(\|\partial_x\|=\Lambda^{-1}\).
For the other logarithmic derivative one has
\(\|t\partial_t\|=|x|/\Lambda\) as well. For the lower
bound keep \(x\) fixed in \(P_i(x)\). The numerator
\(t\partial_t b\) has norm \(|x|\) for every conjugate
\(b\), by its first term. In the logarithmic derivative
\(-\sum_b(t\partial_t b)/(x-b)\) the same unique maximum
therefore gives \(|x|/r_i\). The upper bound was just proved.
Using both Euler norms in the product estimate thus replaces
the optimal constant by its square.
\end{remark}
\section{Truncation and descent of coefficients}\label{fr:fields}

The restriction on the radius in the polynomial construction
is independent of formal integrability. For example Hoffmann and
Kowalski \cite[Proposition 4.5, Theorem 4.7]{eqHK} extend a
truncated additive iterative system through order \(p^m-1\)
on a separable field extension in characteristic \(p\).
This gives no norm bound. Even exact translation in one coordinate
can encounter a finite limiting radius for which the obstruction
is visible on the support alone.

\subsection{The distance from an algebraic series}

In Example~\ref{gl:critical} even allowing all algebraic approximations
over \(k(t)\) leaves the infimum \(\rho^\alpha\) unchanged and
unattained. Enlarge the coefficients to \(\bar k\). For
\(D=d^{-1}\mathbb Z[1/p]\), the series algebraic over the Hahn
field of group \(D\) in the rational Hahn field have support in
\(n^{-1}D\) for some positive integer \(n\). Indeed, linear
dependence gives a nonzero polynomial \(\sum_i f_i Z^{p^i}\)
annihilating such a series. Project to each orbit under
multiplication by \(p\) on \(\mathbb Q/D\). This commutes with the
equation since the \(f_i\) have support in \(D\). All nonzero
projections are distinct roots, hence finite in number. Each
orbit is finite, as its elements have the same finite order
prime to \(p\). This proves the support assertion. It excludes
agreement below \(\alpha\) with the series in that example, while
its finite partial sums are algebraic.

This also proves the corollary of Rayner \cite[p.~150]{frRayner},
using algebraic closedness of the ambient Hahn field
\cite[\S5, Corollary 4]{frP} and a common \(d\) for the coefficients of one
polynomial. In \cite[\S3, p.~147]{frRayner} the auxiliary family
of well-ordered unions \(\bigcup_{i\ge0}p^{-i}B\) cannot contain
even \(\{1\}\), as a union containing \(1\) contains every \(p^{-i}\).
For \(\Gamma=\mathbb Z\) take all well-ordered subsets of \(D\)
as \(d\) varies. This gives the field of \cite[\S1]{frRayner}.

The support bound also occurs in Kedlaya
\cite[Definition 6.3(a), Theorem 10.4]{frSeries}. Two issues in
the proof of the stronger characterization there are worth separating.
For a separable series \(z\) over \(H=\bar k((t))\) a sufficiently
long algebraic truncation generates an extension \emph{containing}
\(H(z)\). Indeed, once the error is smaller than every distance
to a different conjugate, each automorphism fixing the truncation
fixes \(z\), by invariance of the absolute value. This is Krasner's
argument in \cite[Lemma 10.1]{frSeries}. The equality used in
the proof can fail at arbitrarily high cuts. Take
\[
  b=\sum_{j\ge1}t^{-1/p^j},\qquad z=b/(1-t),\qquad b^p-b=t^{-1}.
\]
For each integer \(N>0\) a cut strictly between \(N-1/p\) and
\(N-1/p^2\) gives \((1+\cdots+t^{N-1})b+t^{N-1/p}\).
Membership in \(H(z)\) would put \(t^{-1/p}\) in a separable
extension. Containment suffices to expand \(z\) in powers of the
truncation. For Theorem~10.4 one can first raise to a Frobenius
power separable over \(\bar k(t)\), then use
\cite[Remark 6.6(d)]{frSeries}. It remains to see why the
coefficients of the expansion descend.

\subsection{How many generators must be tested?}

\begin{proposition}\ResultNode{Proposition}\label{fr:arity}
Let \(F_0\) be the relative algebraic closure of a field \(F\)
in \(H\), and \(r\ge0\). The following are equivalent.
\begin{enumerate}
\item \(E\otimes_{F_0}H\) is a field for all finite \(E/F_0\)
generated by at most \(r+1\) elements.
\item For \(s\le r\), take \(y_1,\ldots,y_s\) algebraic over \(F\)
in any overfield of \(H\). Every \(x\in H(y_1,\ldots,y_s)\)
algebraic over \(F\) has coefficients in \(F_0\) in the monomial
basis whose exponent bounds are the successive degrees over \(H\).
\end{enumerate}
\end{proposition}
\begin{proof}
Put \(E_i=F_0(y_1,\ldots,y_i)\), \(H_i=HE_i\).
The first condition preserves the degrees of all prefixes and
of \(E_s(x)\) after adjoining \(H\). Thus \(x\in E_s\), with
identical monomial bases over the two fields. Conversely the
second condition makes \(E_i\) relatively algebraically closed in
\(H_i\) for \(i\le r\). Kuhlmann \cite[Lemma 2.1(1)]{eqKcorr}
therefore gives disjointness of \(H_i\) and the next simple
algebraic extension over \(E_i\). Multiplying degrees proves
the tensor assertion.
\end{proof}

\begin{example}\ResultNode{Example}\label{fr:arity-ex}
The first failure can require precisely \(d\) generators for any
\(d\ge2\). Take \(p\)-independent \(a_1,\ldots,a_d\) in \(F\)
of characteristic \(p\), write \(A_i^p=a_i\), and put
\[
  H=F(u_1,\ldots,u_{d-1},v),\qquad v=A_d+\sum_{i<d}u_iA_i
\]
with \(u_i\) independent variables. For finite \(E/F\),
\(E\otimes_F H\) is a field exactly when some \(A_i\notin E\).
Indeed the rational extension gives \(E(u)\). The polynomial
\(a_d+\sum u_i^pa_i\) has a \(p\)-th root in that field just when
all the roots are available, by cancellation of denominators
and coefficient comparison. Otherwise adjoining \(v\) has degree
\(p\), as it does over \(F(u)\). Compare Scully
\cite[Lemmas 2.8 and 4.1]{eqScully} on quasilinear hypersurfaces.
If all roots are present, then
\[
 [E^pF:F]\le [E^p:F^p(a_1,\ldots,a_d)]=[E:F]/p^d.
\]
Thus \([E:E^pF]\ge p^d\) and each generator supplies at most
one factor \(p\). The simple tests imply \(F_0=F\), as an
algebraic element of \(H\) already has degree one over \(H\).
Adjoining all \(d\) roots fails. With the first \(d-1\) roots
the expression \(A_d=v-\sum_{i<d}u_iA_i\) is the unique expansion.

For \(d=2\), \(F=\mathbb F_p(a_1,a_2)\), this is the example of
Delon as given by Kuhlmann \cite[p.~2 and Example 2.2]{eqKcorr}
with \((t,x,y,s)=(-a_1,v,u_1,a_2)\). It refutes both unrestricted
conclusions of \cite[Lemma 10.2]{frSeries}. For the two roots
the degree drops from \(p^2\) to \(p\). With the first alone
the tensor field already contains \(A_2\) outside \(F(A_1)\).
The coefficient \(-u_1\) also refutes Corollary~10.3 there.
For \(d=3\) that coefficient assertion holds for the pair of
fields although the unrestricted tensor assertion fails.
\end{example}

\begin{proposition}\ResultNode{Proposition}\label{fr:one-field}
If \([F:F^p]\le p\), all coefficient tests in
Proposition~\ref{fr:arity} hold. When \(F=F_0\), every finite
\(E/F\) gives a tensor field in which \(E\) is relatively
algebraically closed.
\end{proposition}
\begin{proof}
The bound passes to \(F_0\) by finite subsets and the identity
\([L:L^p]=[F:F^p]\) for finite \(L/F\), obtained by computing
\([L:F^p]\) in two ways. Thus assume \(F=F_0\). Its separable
closure \(S\) is disjoint from \(H\) over \(F\), by Kuhlmann
\cite[Lemma 2.1(2)]{eqKcorr}. If \(a\in F\setminus F^p\)
then \(a\notin (HS)^p\) by relative closure and separability.
The bound gives \(S=S^p(a)\), so \(\bar F\) is the union of
\(S(a^{1/p^n})\), still of degree \(p^n\) after adjoining \(H\).
For perfect \(F\), \(S=\bar F\) already. Disjointness now gives
\(EH\cap\bar F=E\) by extending an \(F\)-basis of \(E\) to a
basis of \(\bar F\). Apply Proposition~\ref{fr:arity}.
\end{proof}

In particular this supplies exactly the coefficient step in
\cite[Theorem 10.4]{frSeries}, with \(F=\bar k(t)\).

\subsection{Inseparable exponent and degree loss}

Call the least \(h\) with \(E^{p^h}\) separable over the base
the inseparable exponent of a finite extension \(E\).
For pure extensions \(E/F\) the least number of generators is
\(\log_p[E:FE^p]\). Indeed a relative \(p\)-basis generates
by iterating \(E=F(x_1,\ldots,x_n)E^p\) until all remaining
powers are in \(F\). See Reichstein and Shukla
\cite[Proposition 4.1 and Remark 4.3]{frRS} for the results
of Pickert and Becker--Mac Lane.

\begin{proposition}\ResultNode{Proposition}\label{fr:pure}
Suppose \(F\) relatively algebraically closed in \(H\). For
\(t,h\ge1\) the tensor test on at most \(t\) generators of
exponent at most \(h\) is equivalent to the pure test with those
bounds over \(S=F^{\rm sep}\subset J=HS\). For \(t\le2\),
exponent one suffices for all exponents.
\end{proposition}
\begin{proof}
The separable part \(E\cap S\) preserves its degree over \(H\).
The remaining pure degree and its counterpart over \(H(E\cap S)\)
are unchanged by adjoining \(S\), by separability. Thus \(ES/S\)
retains the loss \([E:F]/[HE:H]\), without increasing either
bound or the degree. Conversely descend a pure failure by taking
a finite separable \(S_0/F\) containing the \(p^h\)-th powers of
the generators. The same reasoning preserves both pure degrees.
Here \(F\) is imperfect and infinite. Apply Reichstein and Shukla
\cite[Lemma 5.2, p.~521]{frRS} to \(S_0/F\), \(q=p^h\) and
\(a=x^q\in S_0^\times\) for a nonzero generator \(x\).
We obtain \(s\in S_0^\times\) with \((sx)^q\) primitive over
\(F\) (take \(s=1\) if \(S_0=F\)). Thus replacing \(x\) by
\(sx\) absorbs \(S_0\) without adding a generator.

By Kuhlmann \cite[Lemma 2.1(1)--(3)]{eqKcorr}, \(S\) is relatively
algebraically closed in \(J\). Suppose all exponent-one pairs
pass. For a pure tower \(S\subset S(x)\subset S(x,y)\) with
nontrivial steps write \(x^{p^e}=a\in S,\ y^{p^f}=b\in S(x)\)
with minimal exponents. The first degree persists. A drop would
give \(b\in J(x)^p\). In the power basis of \(x\) only multiples
of \(p\) then occur and the coefficients belong to
\(S\cap J^p(a)=S^p(a)\), by reducing powers of \(x^p\).
Indeed a coefficient outside \(S^p(a)\) would fail the pair
test upon adjoining its root and that of \(a\). Consequently
\(b\in S(x)^p\), contradicting minimality.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{fr:loss}
For every \(m,r\ge1\) there are rational function fields \(S\subset H\)
over any perfect field \(k\) of characteristic \(p>0\), with \(S\)
relatively algebraically closed in \(H\), having the following
properties simultaneously for every exponent bound \(h\ge1\).
Set \(q=p^r,\ l=\min(h,r+1)\). For \(1\le j\le q\) put
\[
 d_e=p^{r-e},\qquad t_e=1+j+md_e\lceil j/d_e\rceil
                 \qquad(0\le e<l).
\]
Loss \([E:S]/[EH:H]\ge p^j\) with at most \(t\) generators,
\([E:S]\le N\), and exponent at most \(h\), is possible precisely
when \(t_e\le t,\ p^{t_e+e}\le N\) for the \emph{same} \(e\).
Pure extensions realize loss exactly \(p^j\) in each such case.
No loss exceeds \(p^q\). This remains true after adjoining
\(S^{\rm sep}\) to both fields.
\end{theorem}
\begin{proof}
Take \(H\) rational in \(a,b_{in},u_n,v_n,w_{in}\) with
\(1\le i\le m,\ 0\le n<q\). Modulo \(Z^q-a\) define
\[
 B_i=\sum_n b_{in}Z^n,\quad W_i=\sum_n w_{in}^pZ^n,\qquad
 \sum_n f_n Z^n=\sum_n(u_n^p+a v_n^p)Z^n+\sum_i W_i B_i .
\]
Then \(S=k(a,b_{in},f_n)\) is rational, since these coordinates
together with \(v,w\) recover all \(u_n^p\). In particular
\(H/S(v,w)\) is pure of degree \(p^q\).

\emph{Realizing the bounds.} Fix \(e\) and let \(\mu^{p^{e+1}}=a\).
Reduce the identity modulo
\((Z^{d_e}-\mu^p)^{\lceil j/d_e\rceil}\), a divisor of \(Z^q-a\).
Over \(S(\mu)\) take \(p\)-th roots of all reduced coefficients
of all \(B_i\) and the first \(j\) reduced coefficients on the
left. They replace the corresponding initial variables by an
invertible triangular change, so the degree over \(S\) is
\(p^{t_e+e}\) on \(t_e\) generators. Since the rule uses only
\(\mu^p\), the exponent is at most \(e+1\). Over \(H\), \(\mu\)
and all the roots from the \(B_i\) preserve their degrees by the
same rational coordinate change. The remaining \(j\) roots are
redundant by the identity, giving the exact loss.

\emph{Measuring the loss.} First take \(E/S\) pure of exponent
at most \(h\), \(E_0=SE^p\), and let
\[
 U=\ker\big(\Omega_S\otimes_S E_0\longrightarrow
                        \Omega_{E_0/E^p}\big)
\]
with absolute differentials on the left. The map is onto.
The target embeds after scalar extension in \(\Omega_E\), by
extending a relative \(p\)-basis, cf.\ \cite[Tag \stacks{07P2}]{Stacks}.
Since \([E:E^p]=[S:S^p]\), \(\dim U=\log_p[E:E_0]\).

Over \(E(v,w)\), adjoining the \(u_n\) gives degree \(p^\nu\),
where \(\nu\) is the rank of the differentials of their prescribed
\(p\)-th powers. Before passing to actual differentials, these
\(q\) rows in \(da,db,df\) have identity \(df\) block and span
the kernel of substitution of the displayed formulas for \(df\)
in \(da,db\). Passage to actual differentials kills exactly
\(U\) after extension of scalars, since \(v,w\) are independent
variables. Thus \(L=q-\nu\), the logarithm of the loss, is the
nullity of substitution restricted to \(U\).

Write \(Q=E_0(w_{in}^p)\). Identify the dual of
\(D=E_0[Z]/(Z^q-a)\) with \(D\) by taking the coefficient of
\(Z^{q-1}\) in a product. This pairing is antidiagonal, so
transposed multiplication acts as multiplication in these dual
coordinates. On \((c,x_i,y)\) in the \(da,db,df\) blocks the
substitution is
\[
        (c+\textstyle\sum_n X_n y_n,\ (x_i+W_i y)_i).
\]
Here \(y_n\) denote the original coefficients against \(df_n\),
and \(X_n-v_n^p\in Q\) comes from differentiating the reduction
rule. Thus the \(X_n\) are independent over \(Q\).

\emph{Counting parameters.} Assume \(L\ge j\). Write
\(Z^q-a=P^b\) over \(E_0\), \(P\) monic irreducible of degree
\(d_e\). Then \(a^{1/p^e}\in E_0\) and \(e<l\) since
\(E_0^{p^{h-1}}\subset S\). The factor remains irreducible
over \(Q\). Project \(U\) off \(da\) to \(T\), and let \(k_0\)
be the nullity on \(T_Q\) of the last blocks. Their kernel
projects injectively to \(y\). If \(da\in U\) the first row
determines \(c\) freely from the rest. Otherwise it cuts the
projected kernel by one dimension by independence of the \(X_n\).
Hence \(k_0\ge L\) and
\[
                 \dim U-L=\dim T-k_0+1 .
\]

In a basis of the projected kernel over \(Q\) take the vector
with coefficients one and \(k_0-1\) independent indeterminates.
Normalize one nonzero coordinate in an \(E_0\)-basis of \(T\)
to one. Its coordinates now have transcendence degree \(k_0-1\)
over \(Q\), by recovering the original coefficient ratios.
Let \(P^{b-c'}\) be the largest power dividing the block \(y\).
All kernel basis vectors have \(y\) in that ideal, by independence
of the parameters. Thus \(k_0\le c'd_e\). Dividing the equations
by \(P^{b-c'}\) determines each \(W_i\bmod P^{c'}\), since the
divided \(y\) is a unit there. The \(mc'd_e\) resulting coefficients
in \(Q\) are independent over \(E_0\), by translation of the
initial \(c'd_e\) variables of each block by combinations of
the others. They belong to the field generated over \(E_0\)
by the normalized coordinates. Consequently
\[
 \dim T-1\ge mc'd_e+k_0-1,\qquad
 \dim U\ge1+L+mc'd_e\ge t_e .
\]
Together with \([E_0:S]\ge p^e\) this gives both bounds.

The simple tests give \(S\cap H^p=S^p\). An element of \(H\)
algebraic over \(S\) has \(p\)-th power in \(S(v,w)\), thus in
\(S\) by rationality. This proves relative closure. All pure
calculations persist over \(S^{\rm sep}\), since the \(p\)-bases
persist, the parameters remain independent and separable
extension preserves pure degrees. Proposition~\ref{fr:pure}
now gives the lower bounds for arbitrary finite extensions.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{fr:height}
The separate minima are \(t_{l-1}\) generators and
\(p^{\min_{e<l}(t_e+e)}\) for the degree. For first failure they are
\[
      2+m p^{\max(r-h+1,0)},\qquad p^{md_{l-1}+l+1}.
\]
Without an exponent bound the first coefficient failure needs
\(m+1\) generators.
\end{corollary}
\begin{proof}
Divisibility makes the \(t_e\) weakly decreasing, and for \(j=1\)
so are the \(t_e+e\). Apply Proposition~\ref{fr:arity} for the
last assertion. For \(p=2,m=1,r=3,h=4,j=7\), the two lists
are \((16,16,16,15)\) and \((16,17,18,18)\), so the separate
minima cannot always be combined.
\end{proof}
\subsection{Logarithmic differentials and monomial bounds}\label{gl:vdpsub}

For a finite \(p\)-basis one can often ignore the value of the
comparison constant. In infinite rank this can turn an equivalence
into a false statement. We give the exact comparison, since
the reverse directions with unchanged constant in van der Put
\cite[Proposition 7.3(1),(2), p.~107]{glvdP} fail already for
a Gauss field.

Let \(K\subset L\) be complete nonarchimedean fields of
characteristic \(p>0\), \(F=\overline{K L^p}\subseteq L\).
Give \(\widehat\Omega_{L/K}\) its universal Banach norm
\cite[Theorem 2.2, pp.~79--80]{glvdP}. In particular
\(\|df\|\le |f|\), and bounded derivations correspond
isometrically to bounded linear maps from this space. For
\(x_i\in L^\times\), \(i\in I\), let \(\alpha,\beta\) be
the best constants in \([0,1]\) for the respective estimates
\[
 \begin{aligned}
 \Big\|\sum b_i\,d\log x_i\Big\|&\ge\alpha\max_i|b_i|
                                                &&(b_i\in L),\\
 \Big|\sum a_Jx^J\Big|&\ge\beta\max_J|a_Jx^J| &&(a_J\in F).
 \end{aligned}
\]
All sums are finite and \(J\) has finite support with \(J_i<p\).
The upper constants are one. By a basis with either estimate we
mean that the constant is positive and the span dense, equivalently
that completion gives unique convergent expansions.

\begin{theorem}[The two optimal constants]\ResultNode{The two optimal constants}\label{gl:topbasis}
For any total order put
\[
   r_i=\frac{\operatorname{dist}(x_i,F(x_j:j<i))}{|x_i|},
   \qquad
   s_i=\frac{\operatorname{dist}(x_i,F(x_j:j\ne i))}{|x_i|}.
\]
Then
\[
 \alpha=\inf_i s_i,\qquad
 \Big(\prod_i s_i\Big)^{p-1}\le
 \beta=\Big(\prod_i r_i\Big)^{p-1}\le\alpha^{p-1}.
\]
Products are infima of finite products, with empty infimum one.
The two spans are dense simultaneously. For a family of size \(n\)
the bound \(\beta\ge\alpha^{n(p-1)}\) is sharp. If the differential
space is of countable type, then for any \(0<c<1\) there exists
a monomial basis as above with \(\beta\ge c\).
\end{theorem}
\begin{proof}
Take first a finite list and \(E=F(x_i:i\in I)\), complete
since finite over \(F\). Dependence forces one entry to belong
to the field generated by its predecessors. Solving for it
and differentiating give both constants zero. Otherwise
Theorem~\ref{gl:jac} gives the product for \(\beta\) and an
Euler derivation \(D_i\) on \(E\) of norm \(1/s_i\).
To use it with coefficients in \(L\) apply van der Put
\cite[Proposition 7.1, p.~106]{glvdP}. Since
\(L^p\subseteq E\subseteq L\), the inclusion
\[
       \widehat\Omega_{E/L^p}\widehat\otimes_E L
                    \longrightarrow\widehat\Omega_{L/L^p}
\]
is isometric. The induced functional on the left has norm
at most \(1/s_i\), extracts \(b_i\) and kills all \(da\),
\(a\in K\). The quotient on the right by the closed span of
those \(da\) represents bounded \(K\)-derivations with the same
norm, by the universal property. Thus the lower bound \(s_i|b_i|\)
survives in this quotient. Conversely \(d(x_i-a)/x_i\) has
coefficient one at \(d\log x_i\) for every \(a\) in the field
of the other entries. Its norm is at most \(|x_i-a|/|x_i|\).
This proves the formula for \(\alpha\).

Both constants are infima of their finite-list values.
For any given finite set one can approximate all its distances
at once by adjoining finitely many other indices, since each
approximant is a rational expression. In the product formula
the extra factors are at most one. This proves the formulas in
general. Use \(s_i\le r_i\) for the lower bound on \(\beta\)
and order any given entry last for the upper bound.

The monomial span is a field, since \(x_i^p\in F\) and
\(z^{-1}=z^{p-1}/z^p\) for \(z\ne0\). Denote its closure
now by \(E\). If \(E=L\), differentiate a dense span and use
\(dF=0\). Conversely dense differential span forces
\(\widehat\Omega_{L/E}=0\). By van der Put
\cite[Theorem 7.2, p.~107]{glvdP}, \(L=\overline{E L^p}=E\).

In countable type take \(dy_j\) with dense linear span, by
approximating a countable system of generators with finite
linear combinations of exact differentials. Choose \(0<c_j<1\)
with \(\prod c_j^{p-1}>c\). Starting from \(F\), skip \(y_j\)
if it lies in the current field. Otherwise the current field
is complete, hence at positive distance from \(y_j\). Subtract
an element of that field to obtain \(x_j\) of norm at most
the distance divided by \(c_j\), and adjoin \(x_j\).
Then \(r_j\ge c_j\) at every retained step. Density follows
since each \(y_j\) belongs to the union, and the product gives
the desired estimate.
\end{proof}

\begin{example}[Loss in the reverse implication]\ResultNode{Loss in the reverse implication}\label{gl:toploss}
Complete the rational field over \(\mathbf F_p\) on independent
Gauss variables \(u_i\) of the same norm \(0<r<1\), and take
\(K=L^p\). The original box monomials are orthogonal over \(K\).
Clear a common \(p\)-th power denominator, use disjoint exponent
classes and pass to limits. With \(x_i=1+u_i\) the fields of
the other variables are unchanged, so \(s_i=r_i=r\) by this
orthogonality. The span is dense. Thus \(\alpha=r\) while
\(\beta=r^{n(p-1)}\) for \(n\) variables. A single variable
suffices to lose the constant for \(p>2\), two for \(p=2\).
Infinitely many give \(\beta=0\) even with a differential basis.
\end{example}

Even the two products can differ in positivity. In the same
construction take blocks of size \(m_j=2^j\), \(j\ge1\), of
\(m_j-1\) unit variables \(u_{jk}\) and one variable \(v_j\)
of norm \(q_j=\exp(-2^{-j})\). Replace \(v_j\) by
\(v_j+\sum_k u_{jk}\). Put this entry last in the block.
Orthogonality gives successive ratios \(1,\ldots,1,q_j\),
so \(\beta=\exp(-(p-1))\). Each variable in this block can
be recovered from the others up to error \(v_j\), so \(s_i\le q_j\).
For a finite union of blocks put the tested entry last of all.
The other blocks keep their products, and the remaining factors
in its own block are at most one. Order independence therefore
gives the reverse bound. Taking the infimum yields \(s_i=q_j\)
and \(\prod_i s_i=\prod_j q_j^{m_j}=0\).
\clearpage
\routegroup{Descent on the dimension of the base}
\section{Coordinates on the ball of embeddings}\label{gl:virtual}

The construction of \cite[\S8.4]{LU} starts with all the
infinitesimal directions and successively puts some of them in the
fibre. Even at the start there is a problem with the norm. A
Taylor expansion in a chosen basis may lose a factor in every
degree. The construction below uses the same linear coordinates
in every Frobenius quotient. We give a finite matrix argument
for the exact norm. It uses no limiting choice of a basis in the
original field.

Let \(K\) be thick, of characteristic \(p>0\) and finite \(p\)-degree
\(n\). Fix an isometry \(\eta:K\hookrightarrow P\), where \(P\) is
spherically complete with all real radii. For the existence and
homogeneity of large algebraically closed choices of \(P\) see
\S\ref{fr:hahn}. A perfect subfield on which the valuation is
trivial may be kept fixed. Every augmented Taylor expansion fixes
it since its image is contained in all Frobenius powers.
For \(q=p^a\), \(a\ge1\), write
\[
       A_q=P\otimes_{K^q}K,\qquad
       \nu_q(y)=\inf_{y=\sum b_i\otimes g_i}
                          \max_i |b_i|\,|g_i|.
\]
The scalar action on the left uses \(\eta\). The augmentation is
multiplication after applying \(\eta\). Write \(J_q\) for its kernel.

\begin{lemma}[The finite boxes]\ResultNode{The finite boxes}\label{gl:boxes}
The algebra \(A_q\) is a normed truncated polynomial algebra.
For a \(p\)-basis \(z\) put
\[
         Z_i=\eta(z_i)^{-1}\otimes z_i-1 .
\]
The monomials \(Z^I\) with \(I_i<q\) form a basis and \(Z_i^q=0\).
For \(y=\sum y_I Z^I\) one has
\[
      \nu_q(y)\le\max|y_I|\le\Delta_z^{q-1}\nu_q(y).
\]
For given \(q\) the last factor can be made arbitrarily close to one.
\end{lemma}
\begin{proof}
Submultiplicativity and the strong triangle inequality follow by
multiplying and adjoining presentations. The augmentation is
contractive. Each \(Z_i\) has norm at most one and its \(q\)-th
power vanishes by scalar balancing. The \(z\)-monomials are a
basis over \(K^q\) by successive expansions in base \(p\), and
the triangular change to the displayed monomials is invertible.
For \(1\otimes g\) expand \(g=\sum z^I g_I^q\). In \(A_q\)
each term becomes \(\eta(z^I g_I^q)(1+Z)^I\). Use
Corollary~\ref{eq:fpow}, then take the infimum over presentations
of \(y\). The last assertion follows from Theorem~\ref{gl:jac}
and thickness.
\end{proof}

In particular take the Taylor map \(z\mapsto z+T\). It is
well defined by the compatible expansions modulo the ideals
\((T_i^q)_i\), which give the entire formal ring on passing to
the inverse limit. Agreement on \(z\) and on constant terms
forces agreement on each box by these same expansions.
The preceding proof gives a coefficient estimate in the original
field. For \(I\ne0\), use the smallest \(q>\max_i I_i\) among
powers of \(p\). Then
\begin{equation}\label{gl:taylorloss}
    |z^I\partial^{[I]}g|
    \le C_z^{(q-1)/(p-1)} |g|
    \le C_z^{2\max_i I_i}|g|.
\end{equation}
Indeed \(q/p\le\max I_i\). This choice of box uses only the
largest single exponent, irrespective of the dimension.

\begin{theorem}[Simultaneous coordinates]\ResultNode{Simultaneous coordinates}\label{gl:boxexact}
There are \(X_i\in\varprojlim J_q\), \(1\le i\le n\), giving
compatible isometric isomorphisms
\[
 P[X_1,\dots,X_n]/(X_i^q)_i \ \simeq\ (A_q,\nu_q)
\]
for the maximum coefficient norms. Any lifts of an orthonormal
basis of \(J_p/J_p^2\) that have norm at most one in every box
do this.
\end{theorem}
\begin{proof}
The maps from one box onto a smaller one have quotient norms.
Every presentation at the smaller level lifts with exactly the
same list of costs. In the augmentation ideal the lift still
has augmentation zero. Each finite dimensional normed space
over \(P\) admits an orthogonal basis. In fact an orthogonal
span is spherically complete by intersection in each coordinate,
so carries a best approximation to any further vector, by the
nested ball argument of \S\ref{fr:hahn}. Subtract it to make the
new vector orthogonal to the span. This proves the assertion
by induction, proves attainment of the quotient norms, and
allows normalization since every radius occurs. Choose a basis
in the indicated quotient and lift successively with the same
norm. The cotangent spaces at all levels identify, since the
kernel of the transition to level \(p\) is in \(J_q^2\).

Fix \(q\). In the \(Z\)-coordinates of Lemma~\ref{gl:boxes} write
\(X=A Z+\text{higher terms}\). The inverse matrix has entries
of norm at most one. Indeed the classes of the \(Z_i\) have
norm at most one in the cotangent quotient, whose orthonormal
basis is given by the \(X_i\). Now consider the square matrix
of all \(X^I\) in the \(Z\)-basis, ordered by degree. Its diagonal
blocks are the substitutions by \(A\) on homogeneous pieces of
the truncated polynomial ring. They have integral inverses,
by substitution by \(A^{-1}\). Both substitutions preserve the
box ideal by Frobenius. Thus the full determinant has norm at
least one. Each entry has norm at most \(b=\Delta_z^{q-1}\)
since each \(X^I\) has norm at most one. By cofactors the entries
of the inverse have norm at most \(b^{q^n-1}\). Consequently the
coefficients of any \(y\) in the fixed \(X\)-basis have norms
at most \(b^{q^n}\nu_q(y)\). Only now vary \(z\) and let \(b\)
decrease to one. The opposite inequality follows from the norm
bound on the monomials.
\end{proof}

Write \(\Phi(g)\) for the compatible series \(1\otimes g\) in
these coordinates. The theorem says precisely that
\[
 \begin{gathered}
 \Phi(g)(0)=\eta(g),\qquad |[X^I]\Phi(g)|\le |g|,\\
 X_i\equiv\sum b_l\Phi(g_l)\pmod{(X_j^q)_j},
 \quad |b_l|\,|g_l|\le c
 \end{gathered}
\]
for each \(q\) and every \(c>1\), with a finite sum depending
on the box and the cost bound. Call a homomorphism with these
properties a system of \emph{virtual coordinates}. Conversely
these properties identify every box isometrically. The map from
\(A_q\) is contractive by the coefficient bound and well defined
because \(q\)-th powers become constant. It is onto by generation,
hence bijective by dimension. The inverse sends each variable
to an element of norm at most one by the arbitrary cost bound.

\subsection{The restriction to a basis}

Set \(\delta(Q,Q')=\sup_{g\ne0}|Qg-Q'g|/|g|\) for two isometric
embeddings in \(P\). Put
\[
 e_z=\max_i\frac{|Qz_i-Q'z_i|}{|z_i|},\quad
 B_z=\max_i\|z_i\partial_i^z\|,\quad
 H(g)=\sum_i (Qz_i-Q'z_i)Q'(\partial_i^z g).
\]
Here and in the next proposition \(n>0\).

\begin{proposition}[Sharp linear comparison]\ResultNode{Sharp linear comparison}\label{gl:linear}
Let \(L\) be the linear part of the vector
\(D_i(X)=\Phi(z_i)/\eta(z_i)-1\). In the entrywise maximum norm,
\[
 \|L^{-1}\|=B_z,\qquad |\det L^{-1}|=\Delta_z,\qquad
 \|(Q-Q')-H\|\le B_z\delta(Q,Q')^2 .
\]
If \(B_z\delta<1\), then \(e_z\le\delta=\|H\|\le B_z e_z\).
The upper constant is attained at arbitrarily small positive distances.
\end{proposition}
\begin{proof}
For each \(g\), write \(r(g)\) for the row of linear terms of
\(\Phi(g)\), \(u(g)=(\eta(z_i\partial_i^z g))_i\). The derivation
rule gives \(r(g)=u(g)L\). The rows \(r(g)\) span by generation.
With \(M=L^{-1}\) the equality \(u(g)=r(g)M\) and contraction
give the lower bounds for \(\|M\|\) and \(|\det M|\), using
the rows divided by \(\eta(g)\) in the determinant. Each row
of \(M\) is a linear combination of \(u(g)\) with cost at most
\(c>1\) by generation at \(p\). Thus the opposite bounds follow
from the entry estimate \(cB_z\) and the multilinear determinant
estimate \(c^n\Delta_z\) on letting \(c\downarrow1\).

Take a basis \(w\) with \(C_w<c\). In its first Frobenius expansion
replace \(Q(g_I)^p\) by \(Q'(g_I)^p\) at relative cost at most
\(c\delta^p\) on the whole input. Expand
\(\prod_i(1+(Qw_i-Q'w_i)/Q'w_i)^{I_i}\) through degree one.
The higher terms cost at most \(c\delta^2\). The resulting linear
operator \(H_w\) is a derivation over \(Q'\), so it equals
\(\sum_i H_w(z_i)Q'(\partial_i^z\,\cdot\,)\).
The error already bounded on \(z_i\) shows that replacing
\(H_w\) by \(H\) costs at most \(cB_z\delta^2\). Use \(B_z\ge1\)
and let \(c\downarrow1\). Strict domination gives the asserted
linear comparison when \(\delta>0\), and zero is immediate.

For equality take a column \(M e_i\) of largest norm and evaluate
at \(a=tM e_i\), \(0<|t|<B_z^{-2}\). The linear term of \(D(a)\)
is \(t e_i\) and its tail has norm at most \(|a|^2<|t|\).
Evaluation is isometric for the distance on embeddings as shown
in the next proof, giving \(\delta=|a|=B_z|t|\) and \(e_z=|t|\).
\end{proof}

\begin{theorem}[The entire open ball]\ResultNode{The entire open ball}\label{gl:evaluate}
Evaluation of \(\Phi\) gives an isometric bijection
\[
 \{a\in P^n: |a|<1\}\ \longrightarrow\
 \{Q:K\hookrightarrow P:\delta(Q,\eta)<1\},\qquad
 a\longmapsto Q_a .
\]
Here tuples carry the maximum norm. Translating by \(a\) gives
virtual coordinates at \(Q_a\), with evaluation at \(b\) equal
to \(Q_{a+b}\).
\end{theorem}
\begin{proof}
The coefficient bound makes evaluation multiplicative on each
smaller closed ball, by uniform convergence. It also gives
\(\delta(Q_a,Q_b)\le|a-b|\) by taking differences of monomials.
In particular each evaluation is isometric. Using the presentation
of \(X_i\) at cost \(c>1\) and setting \(\rho=\max(|a|,|b|)\)
gives
\[
 |a_i-b_i|\le c\max\{\delta(Q_a,Q_b),\rho^q\}.
\]
Indeed every omitted term has degree at least \(q\) and coefficient
of norm at most \(c\). Take \(q\) to infinity before \(c\downarrow1\).
This proves the distance formula used in Proposition~\ref{gl:linear}.

For surjectivity set \(d=\delta(Q,\eta)<1\). In dimension zero
all elements are \(p\)-th powers, giving \(d\le d^p\), hence
\(d=0\). Otherwise choose \(z\) with \(B_z^2d<1\), possible
since \(B_z\le C_z\) by the action on first-box monomials.
Using the notation of Proposition~\ref{gl:linear}, write
\(D=LX+H_2(X)\). On \(|a|\le r=B_zd\) the map
\[
        a\longmapsto L^{-1}(y-H_2(a)),\qquad
        y_i=Q(z_i)/\eta(z_i)-1
\]
takes the ball into itself and contracts by at most \(B_zr\).
In fact the tail is bounded by \(r^2\) with Lipschitz constant
at most \(r\). Iterating from zero gives a point by completeness.
Now \(Q_a\) agrees with \(Q\) on \(z\) and
\(\delta(Q_a,Q)\le r\), so the sharp linear comparison gives
equality on \(K\).

Finally, translation is defined coefficientwise by convergent
binomial sums. It preserves contraction and composes by addition
by uniform convergence on smaller discs. To obtain generation
at the translated centre, fix \(q\) and choose \(c_0>1\) with
\(c_0^{nq}\le c\). Present each \(X_i\) up to a larger box \(q'\)
at cost \(c_0\). Translate this actual sum and subtract
\(a_i\Phi_a(1)\), writing \(\Phi_a(g)=\Phi(g)(a+X)\). Call
the result \(Y_i\). For \(|a|\le\rho<1\), \(0<\rho\), every
coefficient of \(Y_i-X_i\) in the target box is bounded by
\(c_0\rho^{q'-nq}<1\) for sufficiently large \(q'\). Thus the
columns of \(Y^I\) in the target box form a matrix strictly
within one of the identity. Its inverse is integral by geometric
summation. Each \(Y^I\) has a presentation at cost at most
\(c_0^{|I|}\), giving the desired presentation for \(X_i\).
Here the larger box is used before translation since the old
box ideal need not survive translation.
\end{proof}

\begin{example}[Two independent losses]\ResultNode{Two independent losses}\label{gl:linearsharp}
On \(k(x,y)\) with the Gauss norm of radius \(R>1\) in both
variables, \(k\) perfect, take \(z=(x,x^2+y)\). One has
\(B_z=R\). Indeed \(D_2=(x^2+y)\partial_y\) has norm \(R\)
by evaluation on \(y\), and
\(D_1=x(\partial_x-2x\partial_y)\) has norm at most \(R\).
Translate \(x\) by \(h=y^{-m}\), fixing \(y\), \(m>0\). This gives
\(\delta=|h|/R\) by expanding polynomials and passing to fractions,
with equality on \(x\). On \(y\) the difference is zero whereas
\(H(y)=h^2\). Thus \(B_z\delta^2\) is sharp even in arbitrarily
small neighbourhoods.

An alternative uniqueness test when \(Q,Q'\) agree on \(z\)
is \(\Delta_z\delta<1\). Expand each input in \(z\) over
\(K^p\). Only changes of the \(p\)-th power coefficients
contribute, so \(\delta\le C_z\delta^p\). This test may lose
much more than the linear one. For the Gauss field
\(k(u_1,u_2,u_3)\) of equal radii \(R>1\), put \(z_i=u_i^p-u_i\).
The invertible differential matrix makes this a \(p\)-basis.
One has \(B_z=R^{p-1}\), since the Gauss derivative norm is
\(1/R\), attained on \(u_i\). The determinant bound \(B_z^3\)
is attained by the three \(u_i\). Translating \(u_1\) by
\(u_2^{1-p}\) gives \(\delta=R^{-p}\) by the same monomial
test. Thus \(B_z\delta=R^{-1}\) while
\(\Delta_z\delta=R^{2p-3}>1\).
\end{example}

\subsection{The first model}

\begin{proposition}[The directions available for descent]\ResultNode{The directions available for descent}\label{gl:initial}
Let \(K/k\) satisfy the hypotheses of \ref{eq:pff}, with ordered
absolute basis \(t=(u,W,x',u',t')\) as in \S\ref{eq:uniform}.
Set \(g=\#u+\#W+\#x'\) and \(e=\#u'\). Then \(g+e<n\).
The first \(g\) entries give a graded \(p\)-basis, and
\(W,x'\) are Gauss variables over \(k\) with the actual radii.
There is a model at level \(n\) with this ordering, over an
algebraically closed spherically complete field having all
positive real radii and residue cardinal greater than
\(\max(\# K,\aleph_0)\).
\end{proposition}
\begin{proof}
The \(x'\)-values are rationally independent. Clear a rational
relation and remove common powers of \(p\) from its coefficients,
using torsion freeness. Reduction modulo \(p\) would contradict
independence of their classes. Thus \(\#x'\le r\), the rational
rank. The residues of \(W\) are algebraically independent
over the trivially valued \(k\), so Kuhlmann's Lemma~2.5
\cite[(2.1), p.~5]{eqK} gives the asserted Gauss rule.
With \(s\) the residue transcendence degree,
\[
       g+e\le d_p(k)+s+r
          < d_p(k)+\operatorname{trdeg}_k K=n
\]
by positive corank and the field degree formula. The monomials
of exponents below \(p\) in the first \(g\) entries are orthogonal
over \(K^p\) by the block calculation of \ref{gl:pfnormal},
which used only residue and value independence. They capture
every leading term. For \(h\ne0\) choose \(\beta\) and \(b\)
with \(|h|=|(x')^\beta b^p|\). Expand the residue of the ratio
in the residue basis, lift the coefficients before taking powers
and multiply back. The error has norm strictly below \(|h|\).

Choose the large field by \S\ref{fr:hahn}. Take the whole
intermediate field \(K\), exponent zero, and the map \(\Phi\)
of Theorem~\ref{gl:boxexact}. At level \(n\) all coordinates
belong to the base. Evaluation at each base point therefore
gives the full value of every function on its fibre, with no
nonconstant fibre coefficients to estimate. This gives the
initial model of \cite[\S8.4]{LU} with the absolute ordering
needed in \cite[\S7.7]{F}.
\end{proof}
\sectionbreakifneeded
\section{The ball visible in a given basis}\label{eq:truebasis}

The coordinates of Theorem~\ref{gl:evaluate} solve the problem
of parametrizing a ball of embeddings. A different question
arises when certain field elements must be used as parameters.
How far can one translate a given basis, how close are the
resulting embeddings, and at what distance can two embeddings
already agree on that basis?

Use \(K,\eta,P\) as in \S\ref{gl:virtual}. Fix an absolute
\(p\)-basis \(z\) of length \(n>0\), with Euler operators
\(D_j=z_j\partial_j^z\). Write
\[
 B_j=\|D_j\|,\quad B=\max B_j,\quad
 r=B^{-1/(p-1)},\qquad E_I=z^I\partial^{[I]} .
\]
Here \(\partial^{[I]}\) denotes ordinary Taylor coefficient
extraction, without the factor \(z^I\). Each \(B_j\ge1\).
On \(P^n\) use the two norms
\[
 b(y)=\max_j B_j|y_j|,\qquad
 d(y)=\left\|\sum_j y_j\,\eta D_j\right\|.
\]
Testing on \(z_j\) gives \(|y|\le d(y)\le b(y)\), where
\(|y|\) is the maximum norm. On each coordinate axis
\(d=b\) by definition of the operator norm.

\begin{theorem}[Actual basis values]\ResultNode{Actual basis values}\label{eq:actualball}
For an isometry \(Q:K\to P\) write
\(y_j(Q)=Q(z_j)/\eta(z_j)-1\). Then restriction \(Q\mapsto y(Q)\)
is an isometric bijection
\[
 \{Q:\delta(Q,\eta)<r,\ b(y(Q))<r\}
         \ \longrightarrow\ \{y:b(y)<r\},
\]
with metric \(d\) on the right. Its inverse is the Taylor
expansion in \(z\). Every \(y\) with \(d(y)<\sqrt{r/B}\)
has a unique lift with \(\delta(Q,\eta)<r\), of distance at
most \(\max(d(y),B d(y)^2)\). On the entire distance ball
\(\delta<1/B\) restriction is an isometric bijection onto
\(d<1/B\). For \(B>1\) the respective uniform radii are sharp.
\end{theorem}

\subsection{A bound detecting cancellations between directions}

Define \(w(I)=|I|+v_p(I!)\), where \(I!=\prod I_j!\).
Make a list by writing each \(I_j\) in base \(p\), with
one copy of \(p^h\) for each unit of its \(h\)-th digit.
Weight each such entry by \(1+p+\cdots+p^h\).
The sum of the weights is \(w(I)\), by counting multiples of
successive powers in the factorials. Write \(W_n(I)\) for
the weight of the \(n(p-1)\) largest entries or of all of
them if fewer.

\begin{proposition}\ResultNode{Proposition}\label{eq:weightdigits}
For every \(I\) and every direction \(y\in P^n\),
\begin{align*}
 \|E_I\|&\le\min\left(B^{W_n(I)},
                  B^{v_p(I!)}\prod B_j^{I_j}\right),\\
 \|T_m\|&\le d(y)b(y)^{m-1}B^{v_p(m!)}\qquad(m\ge1),\\
 T_m(g)&=\sum_{|I|=m} y^I\eta(E_Ig).
\end{align*}
The bound \(B^{W_n(I)}\) is attained at every index by
a single field and basis for each \(p,n,B\).
\end{proposition}
\begin{proof}
First prove the estimate involving the individual \(B_j\)
by induction on \(|I|\). Composition of unnormalized
Taylor operators multiplies the operator of index \(I=H+J\)
by \(\binom IH\), by substitution of the sum in the finite
Frobenius boxes. When the list has at least two entries
split it into two nonempty parts. This addition has no
carry, so the binomial factor is a unit and factorial
valuations add. Multiplying the resulting bound by \(|z^I|\)
gives the assertion. Orders zero and one are immediate.

Here is the argument for a remaining order \(m=p^h>1\),
given at once for \(T_m\). In the first induction take \(y\)
equal to a coordinate unit, so that \(T_m=\eta E_{m e_j}\).
For general \(y\) use induction in \(m\) after the first
estimate has been proved. Set \(A_m=d(y)b(y)^{m-1}B^{v_p(m!)}\).
Choose a basis \(\sigma\) with \(C_\sigma<c\) for any \(c>1\)
as before Corollary~\ref{eq:fpow}. In
\(g=\sum a_H^p\sigma^H\) apply the product rule for
the directional Taylor coefficient of order \(m\).
The terms taking all of this order on a single factor
\(\sigma_j\) give the derivation
\[
                 U=\sum_j T_m(\sigma_j)\,\eta\partial_j^\sigma .
\]
Every split into two or more positive orders has a carry.
Hence the sum of their factorial valuations is at most
\(v_p(m!)-1\). By induction and \(d\le b\), such terms
cost at most \(A_m/B\) times the monomial norm.
This includes contributions on the coefficient, using
\(T_{pl}(a^p)=T_l(a)^p\), with other positive orders
on \(a^p\) zero. Taking all the order on that coefficient
also costs at most \(A_m/B\) since
\(p v_p((m/p)!)=v_p(m!)-1\). Thus
\(\|T_m-U\|\le cA_m/B\). Since \(T_m(z_j)=0\), expanding
\(U\) in the original Euler operators gives \(\|U\|\le c A_m\).
Let \(c\) decrease to one.

This finishes the first induction. For the second, order one
is exact. At an order \(m\) with at least two digits counted
with multiplicity, split \(m=l+(m-l)\) without carrying.
With \(v_j=y_j\eta(z_j)\), Taylor composition gives
\[
 \binom ml T_m(g)=
      \sum_{|I|=l} v^I T_{m-l}(\partial^{[I]}g).
\]
The individual bound on \(E_I\) and
\(v_p(I!)\le v_p(l!)\) give the directional bound.

To truncate the list, write \(I=qJ+R\) with \(q=p^a\),
\(R_i<q\), and expand \(g=\sum_{H<q}z^H g_H^q\). Then
\[
 E_I g=\sum_{H<q}\binom HR z^H(E_Jg_H)^q,\qquad
             \|E_I\|\le B^{n(q-1)+q w(J)}
\]
by Corollary~\ref{eq:fpow}, Theorem~\ref{gl:jac} and the
bound just proved. If \(s_l\) counts list entries at least
\(p^l\), the exponent counts \(n(p-1)\) copies of \(p^l\)
for \(l<a\) and \(s_l\) copies for \(l\ge a\). Take \(a\)
least with \(s_a\le n(p-1)\). The exponent is then \(W_n(I)\).

For simultaneous equality, take a perfect coefficient field
with an element \(a\) of norm \(B^{-1}\) and a square matrix
\(M\) of \(n^2\) units of algebraically independent residues
over \(\mathbf F_p\). The perfection of a rational Gauss field
suffices. In its unit Gauss extension by \(t_1,\ldots,t_n\) put
\[
 z=M^{-1}(t^{[p]}-at),\qquad
 S_i=-\sum_{h,j}a^{-w(p^h)} M_{ij}^{p^h} X_j^{p^h}.
\]
Here \(t^{[p]}\) denotes entrywise powering, \(h\ge0\), and
\(w\) on one integer uses the same formula. The \(z_i\)
are units generating over powers. Gauss differentiation
and the inverse differential matrix \(-M/a\) give every
Euler norm \(B\), by testing on the \(t_i\).
Under \(z\mapsto z+X\) the increments of \(t\) are exactly
\(S\), since \(S^{[p]}-aS=MX\) and the constant is zero.

If the list has length \(l\le n(p-1)\), choose \(0\le b_i<p\)
of sum \(l\) and translate \(t^b\). To reach \(X^I\) one
needs at least \(l\) increments, so all factors contribute
and no carry occurs. Assign the list entries to rows with
these capacities. If \(k_{ijh}\) counts the copies from
coordinate \(j\) at height \(h\) assigned to row \(i\),
the monomial in \(M_{ij}\) has exponent
\(\sum_h k_{ijh}p^h\). Each count is below \(p\), so distinct
distributions give distinct monomials, with nonzero multinomial
coefficients. Independence of residues prevents cancellation
after removing the common factor \((-1)^l a^{-w(I)}\).
For longer lists discard the excess smallest entries and
use monotonicity of the norms in each index, which follows
from
\[
  E_I(z_jg)-z_j E_I(g)=z_j E_{I-e_j}(g) \qquad(I_j>0).
\]
\end{proof}

\subsection{Recovering the infinitesimal motion}

A quadratic error in operator norm can be too large at
an element which hardly moves. We need a derivation which
detects even those displacements, down to the scale of the
first \(p\)-th powers.

\begin{theorem}\ResultNode{Theorem}\label{eq:nearlog}
For isometries \(Q,Q':K\to P\) put \(A=Q-Q'\),
\(\delta=\|A\|<1\). There is a derivation \(D:K\to P\)
over \(Q'\) of norm \(\delta\) with
\[
   |Ag-Dg|\le\max\{\delta |Ag|,\delta^p |g|\}\quad(g\in K).
\]
Consequently
\[
     \delta\le\max_j B_j
                    \max\bigl(|Az_j|/|z_j|,\delta^p\bigr).
\]
\end{theorem}
\begin{proof}
Identify \(K\) with \(Q'K\). Take \(0<\delta<\lambda<1\),
since \(\delta=0\) is immediate. Choose \(c>1\) so that
\(c^4\delta<\lambda\), and a basis \(\sigma\) with
\(C_\sigma<c\). Put \(U_i=A\sigma_i/\sigma_i\).

We wish to exponentiate a derivation through degree \(p-1\).
Its coefficients in \(P\) may lie outside the domain of
differentiation. On a finite span over \(E=\widehat K\)
containing all \(U_i\), choose a basis \(w_l\) with
\(\max|b_lw_l|\le c|\sum b_lw_l|\). It can be extended
in successive finite enlargements keeping that bound.
Indeed a finite span is closed over the complete field \(E\).
In adjoining vector number \(l\) subtract a vector of the
previous span to within factor \(c^{2^{-l}}\) of the distance.
The new summand and the previous part of any combination
then cost at most that factor times its norm. The product
of the factors is at most \(c\).

Lift any scalar \(v=\sum b_lw_l\) in this span to
\([v]=\sum b_l Z_l\), with Gauss radii \(|w_l|\).
This \(E\)-linear lift has norm at most \(c\), and
evaluation at \(w\) is contractive. For a tuple \(V\)
in the span with \(|V|\le\delta\), put
\[
       \mathcal D_V=\sum_i [V_i]\sigma_i\partial_i^\sigma ,
       \qquad \mathcal D_V Z_l=0.
\]
The Euler operators on \(K\) have norm at most \(c\)
by the first box. Extend them continuously to \(E\) and
coefficientwise to the polynomial ring. Thus
\(\|\mathcal D_V\|\le c^2\delta=\rho\). Put
\[
 S_Vg=\sum_{j=0}^{p-1}(\mathcal D_V^j g)(w)/j!,\qquad
 H_i(V)=S_V(\sigma_i)/\sigma_i-1-V_i .
\]
The orders \(j\ge2\) give \(|H(V)|\le c\delta\rho\).
Telescoping the powers at two tuples gives Lipschitz
constant \(c^2\rho<\lambda\), since the operator difference
costs at most \(c^2|V-V'|\).
Iterate \(V\mapsto U-H(V)\) from \(U\), adjoining each new
list of coefficients to the span. Earlier lifts are unchanged.
The iterates remain in the ball, so after finitely many
steps \(|V+H(V)-U|\le\lambda^p/c\).

The polynomial exponential of \(T\mathcal D_V\) through
degree \(p-1\) is multiplicative modulo \(T^p\) by Leibniz.
On \(g=\sum b_I^p\sigma^I\) the difference from using
\(b_I^p S_V(\sigma)^I\) termwise thus costs at most
\(\rho^p\) times each monomial norm, by bounding the
discarded degrees. Replacing \(b_I^p\) by \(Q(b_I)^p\)
costs \(\delta^p\), and fitting the tuple costs at most
\(\lambda^p/c\). Thus
\[
        |Qg-S_Vg|\le c\max(\rho^p,\delta^p,\lambda^p/c)|g|
                          \le\lambda^p |g|.
\]
Now \(D_\lambda g=(\mathcal D_V g)(w)\) is a derivation
and \(\mathcal D_Vg=[D_\lambda g]\) by linearity over \(E\)
of the lift. Thus the exponential terms from order two
cost at most \(c\rho|D_\lambda g|\). In particular
\[
 |Ag-D_\lambda g|\le \max\{\lambda |Ag|,\lambda^p|g|\},
\]
since if \(|D_\lambda g|>|Ag|\) it must be at most
\(\lambda^p|g|\).

Impose these inequalities for all \(g,\lambda\) on the
values of a single derivation on \(z\). Each is a closed
coset of a valuation-ring submodule in the discrete product,
and any finite list is solved at its smallest \(\lambda\).
Lemma~\ref{eq:compact} gives a solution. Letting
\(\lambda\downarrow\delta\) proves the estimate. The operator
error is at most \(\delta^2\), giving equality of norms.
Expand \(D\) on the Euler operators and test the error on
\(z_j\) to obtain the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{eq:actualball}]\SeparateProof{eq:actualball}
For \(b(y)<r\) the order \(m>0\) terms of the Taylor
evaluation at \(y\) cost at most
\(b(y)(b(y)/r)^{m-1}\) in operator norm by
Proposition~\ref{eq:weightdigits}, since
\(v_p(m!)\le(m-1)/(p-1)\). The evaluation is therefore
multiplicative, isometric and at distance \(<r\) from
\(\eta\). Two embeddings at distance \(<r\) agreeing
on \(z\) coincide by Theorem~\ref{eq:nearlog}.

Compare the evaluations at \(y+y'\) and \(y\), with
\(b(y),b(y')<r\). Their difference on \(g\) is
\[
    \sum_{I,\ m\ge1}(\eta(z)y)^I\,T_m(\partial^{[I]}g),
\]
where \(T_m\) uses direction \(y'\). Indeed this is Taylor
composition by total degree, summing over all multi-indices
\(I\). The summand has operator norm at most
\[
       d(y')\,\bigl(b(y')/r\bigr)^{m-1}
                      \bigl(b(y)/r\bigr)^{|I|}.
\]
Hence for \(y'\ne0\) the term \(I=0,m=1\) strictly dominates
the remaining sum in operator norm. This proves the metric
formula.

In virtual coordinates write the normalized displacement
of \(z\) as \(Lt+H(t)\) with \(H\) integral of order at least
two, and \(M=L^{-1}\). By Proposition~\ref{gl:linear}
one has \(\|M\|=B\) and \(d(y)=|My|\). Indeed the linear
operator in direction \(y\) pairs the row of linear coefficients
of each translated element with \(My\). The rows
are contractive and express each coordinate with cost
arbitrarily close to one by Theorem~\ref{gl:boxexact}.
Take \(t=My\), \(l=|t|<\sqrt{r/B}\le r\).
The remaining correction to the values of \(z\) has weighted
size at most \(Bl^2<r\), also when normalized at \(Q_t\),
by isometry. Apply the first assertion there. The lifted
distance is at most \(\max(l,Bl^2)\), and uniqueness was
proved above. For \(l<1/B\) this gives surjectivity within
the smaller ball. On it \(t\mapsto t+MH(t)\) preserves
distances since the difference of the nonlinear terms
costs at most \(B\max(|t|,|t'|)|t-t'|\).
\end{proof}

\subsection{The endpoints and the roles of the two norms}

For \(k\) perfect, take the Gauss field \(k(u)\), \(|u|=R>1\),
and \(z=u^p-u\). This is the Artin--Schreier step of
Kuhlmann \cite[Example~3.9, p.~10]{eqDefect} before passing to
the perfect hull of the lower field. Indeed the lower value
group is \(R^{p\mathbf Z}\). The derivative is
\(-\partial_u\), of norm \(1/R\) by Gauss and the quotient
rule, so \(B=R^{p-1}\). The translation \(u\mapsto u+1\)
fixes \(z\) and has distance \(1/R=r\), by expanding
monomials, using the Gauss maximum and testing on \(u\).
At the image endpoint \(y=1/\eta(z)\) a closer embedding
would have to move \(u\) by \(h\) with \(|h|<1,\ h^p-h=1\).
The formal increment \(-\sum_{j\ge0}X^{p^j}\) diverges
at \(X=1\).

The translation also shows the necessity of \(\delta^p\)
in Theorem~\ref{eq:nearlog} by testing \(u^p\). When \(p=2\)
the other error term is redundant. For odd \(p\) adjoin a
Gauss variable \(v\) of norm \(R^{5/2}\) and keep it fixed.
The distance is unchanged. Replacing the first multiplier
\(\delta\) by \(a<1/R\) would give
\[
 |Du-1|<1/R,\qquad |Dv|\le R^{5/2-p}<1.
\]
For \(g=v+u^2\) this gives \(|Ag|=R\) and
\(|Ag-Dg|=|1+2u(1-Du)-Dv|=1\), exceeding both bounds.

The restriction on the image in Theorem~\ref{eq:actualball}
has content. In \(k(x,v)\) of Gauss radii \(1,1/B\), \(B>1\),
take \(z=(x,x+v)\). Both Euler norms are \(B\), by testing
on \(v\). Translating \(x\) by \(h\in P\) with
\(0<|h|<r\), fixing \(v\), has distance \(|h|\) but
\(b(y)=B|h|\), possibly at least \(r\). For sharpness of
both tangent radii use instead \(z=(x,x^2+v)\). The maximum
Euler norm is still \(B\). Prescribe actual increments
\(h,2\eta(x)h\), so that \(d(y)=|h|\) by the Gauss derivative
in \(x\). Every lift must move \(v\) by \(-h^2\) and hence
have distance at least \(B|h|^2\). This excludes a lift at
distance \(<r\) for \(|h|=\sqrt{r/B}\) and an isometric lift
for \(|h|>1/B\), also in characteristic two.

The individual radii \(r/B_j\) are simultaneously optimal
for any prescribed list \(B_j\ge1\). Order it with \(B_1=B\)
and take the unit Gauss field in \(t\) over a perfect field
containing elements \(|a_j|=1/B_j\), using the prime
ground. Put
\[
 z_j=t_j^p-a_jt_j\ (j>1),\qquad
 z_1=t_1^p-a_1t_1+\sum_{B_j<B} t_j^p.
\]
The units \(z\) generate over powers, and the diagonal
differential gives precisely the prescribed Euler norms.
Any two embeddings at distance \(\delta<r\) agree on the
perfect coefficient field by taking arbitrary power roots.
The change on \(z_j\) thus costs at most
\(\max(\delta/B_j,\delta^p)=\delta/B_j\).
The whole distance ball therefore has exactly the open
image \(b<r\), with metric \(b\).

For translation of just \(z_j\) by \(X\), the increment
\(S_j\) of \(t_j\) solves \(S_j^p-a_j S_j=X\), since the other
increments except possibly \(S_1\) vanish by comparing
lowest degrees. At \(q=p^h\) its coefficient has norm
\(B_j^{q+s_q}\), \(s_q=(q-1)/(p-1)\), by recursion. For
\(B_j<B\) one has \(S_1^p-a_1 S_1=-S_j^p\). Its coefficient
at \(q\ge p\) has norm \(B^{s_q}B_j^q\). This holds first
at \(p\) since the linear term vanishes, and thereafter
the previous coefficient of \(S_1\) strictly dominates
that of \(S_j\). Thus at \(|X|=r/B_j\) infinitely many
terms have norm \(r\), in \(S_j\) or \(S_1\). In particular
the universal open radius for the normalized variables is
exactly \(r/B\). In the other direction, given any fixed
distance bound below one we can represent the embeddings
by an actual Taylor expansion by choosing \(C_z\) sufficiently
close to one that \(r/B\) exceeds the bound, since
\(B\le C_z\). The virtual system has the further advantage
of keeping a single choice for all distances below one.

\clearpage
\section{When a block is an orbit}\label{mx:pf}

A base point determines the values of the prescribed base
elements. It also determines a norm on each finite family of
functions along the fibre. This second invariant is essential
to the descent of \cite[\S8.6, construction (h)]{LU}. We
construct the transformation between two points with the same
invariants. The main issue is the norm of its Taylor coefficients
after adjoining the second point. A closed fibre will give
residue coordinates separating the conjugates, even though the
point itself reduces to zero.

\subsection{The base and the vertical coordinates}\label{gl:boundeddisc}

Use a perfect ground field \(k\) of characteristic \(p>0\) with
trivial valuation. Take \(K\) and \(\eta:K\hookrightarrow P\)
as in \S\ref{gl:virtual}, with \(P\) algebraically closed.
Write \(D_d(P)\) for the open unit polydisc with maximum norm
and \(B_d(P)\) for the coefficient-bounded series with supremum
norm. Here the subscript is a dimension. We reserve a radius
subscript on the restricted algebra \(B_R\) of \S\ref{gl:flow}
for estimates on a specified closed disc. Empty maxima are zero. A disc automorphism is given by
an integral tuple with open constant and unit determinant of its
linear matrix. Subtract the constant, invert successively by
homogeneous degrees and undo the translation to obtain its
integral inverse. Substitutions with open constant are effective
on all bounded series. If the constant has norm at most
\(0<r<1\), the contribution to degree \(l\) from source degree
\(d>l\) is bounded by the series norm times \(r^{d-l}\).
Composition is associative by restriction to smaller discs,
where all series converge uniformly. Both a disc automorphism
and its inverse act contractively, hence isometrically.
The coefficient norm is multiplicative and equals the supremum
on the open disc. Scale by any radius below one, normalize a
maximal coefficient and reduce. Products are detected because
the reduced polynomial ring is a domain, and values by evaluation
over the infinite residue field. Let the radius increase to one.
Multiplicativity alone works over any nonarchimedean field.
Weight by any real \(0<r<1\) and in each nonzero series take
the last maximizing exponent in lexicographic order. The sum
of the two exponents has a unique maximizing contribution in
the product. Then let \(r\) increase to one. Thus the Gauss
fraction field and its completion are available also in this
generality, with the original constant field closed if complete.
The assertion on open translation and its inverse holds over
any complete field by the same convergent binomial sums.
In particular the coefficient at \(J\) after translation by
\(a\) is \(\sum_{I\ge J}\binom I J f_Ia^{I-J}\).
The group law follows by rearranging these sums, whose tail for
fixed \(J\) is bounded by a constant times
\(r^{d-|J|}\) in source degree \(d\) for translating points
of norm at most \(r<1\).

Take an absolute \(p\)-basis \(t_1,\ldots,t_n\) of \(K\).
A model at level \(j\le n\) uses an actual field
\[
          K^{p^b}\subset M\subset K,\qquad
          t_1,\ldots,t_j\in M ,
\]
and virtual coordinates \(\Phi:M\to B_n(P)\) at \(\eta|_M\),
with \(\beta=(\Phi(t_i))_{i\le j}\) depending only on the
base variables \(X\). Write \(V\) for the remaining \(m=n-j\)
variables. For each finite column \(h\) in \(M\) set
\[
   B_x(c,h)=\|c\Phi(h)(x,V)\|,\qquad
   N(f,h)=\|f(X)\Phi(h)(X,V)\|
\]
for a scalar row \(c\) and a bounded base-series row \(f\).
Two open base points are in one \emph{block} if their
\(\beta\)-values and all \(B_x\) agree. A \emph{deck
transformation} is a base disc automorphism \(D\) such that
\[
       \beta\circ D=\beta,\qquad
       N(f\circ D,h)=N(f,h)\qquad\text{for all }f,h .
\]
We will deduce strict smallness of \(d(D)=\|D-X\|\).

\subsection{What must survive a change of level}\label{gl:induction}

For the induction let \(\kappa_g\) denote the \(F\)-finite ground of
Proposition~\ref{gl:initial}. We can take the perfect field
\(k\subseteq\kappa_g\) above to be \(\mathbf F_p\). In this
part of the proof \(n\) denotes the absolute \(p\)-degree
\(\log_p[K:K^p]\), and \(s\) the length of the graded basis.
Thus in the ordering
\[
 t=(\underbrace{u,W,x'}_{s},\underbrace{u'}_{e},t'),
 \qquad (u,u')\text{ a }p\text{-basis of }\kappa_g,
 \qquad s+e<n,
\]
the first \(s\) entries capture every leading term. Keep these
entries on the base. At level \(s\le j\le n\) split the ground
basis as \(s^0,R\) according as its entries lie in the first
\(j\) positions or beyond them.

\begin{definition}[Admissible model]\ResultNode{Admissible model}\label{gl:admissible}
Require two properties of the fibre at zero.
\begin{enumerate}
\item The \(P\)-span of \(\Phi(M)(0,V)\) contains \(m=n-j\)
integral series whose coefficient reductions are algebraically
independent over \(\widetilde P\).
\item For some \(0\le r_0<1\),
\begin{equation}\label{eq:tailtest}
        \|\Phi(v^{p^b})(0,V)-\eta(v^{p^b})\|\le r_0
                         \qquad (v\in R).
\end{equation}
\end{enumerate}
\end{definition}

The first test counts directions still present on reduction.
The second excludes the remaining ground entries from supplying
any of them by their unscaled variation. We take powers because
\(v\) itself need not belong to \(M\). Increasing \(b\) raises
both sides of the estimate to the same power of \(p\).

At \(j=n\) the tests are empty. Choose the least possible
\(j\), allowing the field \(M\) and the large coefficient field
to vary. Theorem~\ref{eq:completelevel} will give the desired
family if \(j=s\) or if there are infinitely many decks.
Otherwise there are two successive questions. Can one divide
out all ambiguity in the base values by a finite map? Can one
then put \(t_j\) into the vertical variables, gaining one
independent reduction while retaining \eqref{eq:tailtest}?
Corollary~\ref{eq:flatlevel} answers the first. The second is
the subject of \S\S\ref{eq:axis}--\ref{mx:invisible}.
The role of the blocks in the first question is that the
norms \(B_x\) see relations among the vertical functions which
are invisible in \(\beta(x)\).

\subsection{Comparison at two centres}
\begin{theorem}[Triangular comparison and permutation of fibres]\ResultNode{Triangular comparison and permutation of fibres}
\label{mx:triangle}
Models at the same embedding with the same field \(M\) are
related by a unique origin-fixing integral change of coordinates
with integral inverse. Both base tuples depend on \(X\) alone.
Every open translate is again a model, at the corresponding
embedding. Its full point is realized by a \(k\)-automorphism of
\(P\) acting trivially on leading terms.

For every isometric automorphism \(g\) over \(k\) with
\(g\eta|_M=\Phi(\,\cdot\,)(a,v)\), \((a,v)\in D_n(P)\),
there is a triangular disc automorphism \(\Theta\) with base
part \(U\), \(U(0)=a\), satisfying
\[
 g_*\Phi=\Phi\circ\Theta,\qquad
 \beta\circ U=g_*\beta,\qquad
 B_{U(gx)}(gc,h)=B_x(c,h).
\]
The corresponding permutation of full points is
\(w\mapsto\Theta(gw)\). It preserves and reflects equality
of base coordinates. The base determinant \(\det D\beta\)
has nonzero constant term dominating every coefficient.
All conclusions apply after isometric extension to an
algebraically closed spherically complete field with every
positive real value.
\end{theorem}
\begin{proof}
The identity \([K^p:M^p]=[K:M]<\infty\) and cancellation give
\([M:M^p]=p^n\). The prefix is independent over \(M^p\) in
the sense of \(p\)-monomials and extends to a \(p\)-basis by
adjoining one element at a time outside the field so far
generated over \(M^p\). Each step has degree \(p\).

A contracting expansion at this centre with any number of
variables factors uniquely through \(\Phi\) by a zero-constant
integral tuple. Indeed on this basis the Jacobian of \(\Phi\)
is invertible at zero. Its rows span the linear terms of all
\(\Phi(h)\) by the first Frobenius expansion, and these give
the variables by virtual generation. Formal inversion therefore
gives a unique tuple realizing the given basis values. The
\(q\)-power expansions for arbitrarily large \(q=p^e\) give
agreement in every degree. Present a variable in the \(q\)-box
at cost \(c>1\) as in \S\ref{gl:virtual}. Substitution of the
tuple preserves the identity in degrees below \(q\), so the
coefficients there are bounded by \(c\). This proves integrality.
If the test expansion fixes the prefix, the base tuple vanishes,
by formal inversion of \(\beta-\beta(0)\). Its linear matrix is
invertible from the block triangular full Jacobian. Applying
factorization in both directions to two models gives mutual
inverses, and the same base inversion gives triangularity.
These proofs apply over an extended coefficient field since
every finite virtual generation identity extends with its cost.

By Theorem~\ref{gl:evaluate} the open translate has virtual
coordinates, and the full points give exactly the embeddings of
\(M\) at uniform relative distance below one from \(\eta|_M\),
each once. The proof of that theorem applies on \(M\) itself.
Indeed a given virtual system identifies the boxes isometrically,
so the first Frobenius box gives the finite coefficient bounds
for a \(p\)-basis of \(M\), hence thickness by change of basis.
For a point \((a,v)\) the new embedding moves each nonzero
element by at most \(|(a,v)|\) times its norm. Apply
Proposition~\ref{fr:lead} on \(\eta(M)\) to obtain an ambient
automorphism trivial on leading terms. It fixes \(k\), which
is contained in \(M\) by perfection and is fixed by every
expansion. Its composite with \(\eta\) extends the new embedding
to \(K\), uniquely by \(K^{p^b}\subset M\).

Compare the given translate with \(g_*\Phi\) at this common
embedding and add back \((a,v)\) to obtain \(\Theta\).
On each vertical disc the vertical part has integral inverse
given by restricting the triangular inverse at the image base
point. This proves the row identity by vertical Gauss isometry.
Evaluation and injectivity give exactly the stated permutation
and the assertion on fibres. Differentiating \(\beta\circ U=g_*\beta\)
at zero, and using the existence assertion for each \((a,0)\),
gives \(|\det D\beta(a)|=|\det D\beta(0)|\). Take the supremum
over open \(a\).
\end{proof}

\subsection{One frame for all centres}

Two elementary observations about norms will also be useful in
passing from a model to its Taylor expansion.

\begin{lemma}[Scalar extension for infinite arrays]\ResultNode{Scalar extension for infinite arrays}\label{mx:array}
For an isometric extension \(F\subset L\) compare two uniformly
bounded, possibly infinite arrays over \(F\) with \(r\) columns.
If the two supremum norms of their products by \(v\) agree
for \(v\in F^r\), they agree for \(v\in L^r\).
\end{lemma}
\begin{proof}
Pass to the completions. Each seminorm is continuous in \(v\)
by the uniform bound. For \(0<t<1\) the finite span of the
components of \(v\) over \(\widehat F\) has a basis \(e_l\)
such that
\[
        \left|\sum b_le_l\right|\ge t\max_l|b_le_l|.
\]
Use the distance step of Babahmed \cite[Lemma 2.3, p.~257]{mxBab}
with successive factors \(s_i<1\) of product at least \(t\).
A previously obtained span is complete by its lower bound.
If \(d>0\) is the distance from the next vector to it, subtract
a member so the result \(e\) has \(s_i|e|\le d\).
Then \(|u+be|\ge s_i\max(|u|,|be|)\) for \(u\) in the span,
by distance for the second term and the triangle inequality
for the first. This proves the estimate also for trivial norms.
Write \(v=\sum e_lv_l\). If the first supremum is \(R\), its
value on each \(v_l\) is at most \(R/(t|e_l|)\). Transfer to the
second array and sum back to bound that supremum by \(R/t\).
Let \(t\) increase to one and interchange arrays.
For a common index set this is precisely transfer of
the equivalence of all row bounds at each real threshold.
For the empty index set both universal statements hold,
including at negative thresholds.
\end{proof}

\begin{example}[Loss in successive choices]\ResultNode{Loss in successive choices}\label{mx:almost}
The product of the successive losses matters in the family
criterion in \cite[pp.~256--258, Theorems 2.2 and 2.5]{mxBab}.
Pairwise orthogonality allows \(e_1,e_2,e_1+e_2\), and replacing
the third by \(e_1+e_2+\pi e_3\), \(0<|\pi|<1\), even gives
a basis with independent reductions in every pair and a
nontrivial combination of norm \(|\pi|\) with unit coefficients.
For the successive span criterion with \(t=|\pi|\), take
\[
              u=(1,0,0),\quad v=(1,\pi,0),\quad w=(0,1,\pi).
\]
The second and third vectors have distance \(t\) to their
preceding spans in the maximum norm, whereas
\(|v-u-\pi w|=t^2\). This disproves (iii) implying (ii) at
the same \(t\) in Theorem 2.2. The construction above proves
existence in Theorem 2.5 with the simultaneous estimate.
\end{example}

Assume now a \emph{Taylor model}. There are closed fields
\(J\subset E\subset P\), with \(J\) spherically complete
realizing every positive real norm, \(\eta(M)\subset E\),
and an orthonormal \(p\)-basis of units of \(E\) whose first
\(j\) entries form such a basis of \(J\). We have
\(\Phi=\mathcal T\eta|_M\), for Taylor expansion \(\mathcal T\)
in this basis. Its restriction \(T\) to \(J\) uses only \(X\),
by the \(q\)-power formula. It is contractive by orthonormality
iterated on the digits. One additional hypothesis is needed
for the frame. Every orthonormal list over \(J\) in
\(R_0=J[\eta(M)]\) has orthonormal images over \(P\) under
\[
                    u\longmapsto \mathcal T(u)(0,V).
\]
It suffices that this hold for one orthonormal basis in each
finite span of elements of \(\eta(M)\). Indeed its coordinates
on any orthonormal sublist in that span give an integral
matrix with an integral one-sided inverse, by completing the
sublist to an orthonormal basis as in Theorem~\ref{gl:boxexact}.
This verifies the formulation using only square changes on
independent sublists of the original family.

\begin{proposition}[Analytic frames]\ResultNode{Analytic frames}\label{mx:analytic}
For each finite column \(h\) there are bounded base matrices
\(A=T(A_0), B=T(B_0)\), with \(A_0,B_0\) over \(J\), such that
\[
     \psi=A\Phi(h),\qquad \Phi(h)=B\psi,\qquad AB=1,
\]
and for every isometric extension to a complete field, every
open base point \(x\) and every scalar or bounded base row over
that field,
\[
 \|c\psi(x,V)\|=|c|,\qquad
 B_x(c,h)=|cB(x)|,\qquad N(f,h)=\|fB\|.
\]
Consequently the deck condition is equivalent to preservation
of \(\beta\) and of all the pointwise block norms. Every deck
extends to a deck with all target-field tests.
\end{proposition}
\begin{proof}
Let \(z=A_0\eta(h)\) be an orthonormal basis of the \(J\)-span,
\(\eta(h)=B_0z\). Apply \(\mathcal T\). We have
\(\psi=\mathcal T(z)\) integral and \(\psi(0,V)\)
orthonormal over \(P\). Apply Lemma~\ref{mx:array} to its
coefficient array and the identity. Now
\(\|\psi(x,V)-\psi(0,V)\|\le |x|<1\), so every nonzero scalar
row keeps its norm. Taking suprema over \(x\) gives the last
identity, since the extension contains all radii and has infinite
residue field. This proves all the norm identities, including
the case of an empty basis.

If \(D\) is a deck, applying its norm equality to rows of
\(A\) and of \(1-BA\) gives respectively
\[
     \|C\|\le1,\qquad (B\circ D)C=B,\qquad C=(A\circ D)B.
\]
Indeed \((1-BA)\Phi(h)=0\). Hence \(|cB(x)|\le|cB(D(x))|\)
over every such extension. The inverse is a deck over \(P\)
by applying the equality to \(f\circ D^{-1}\), giving the reverse
bound everywhere. Conversely preservation of the pointwise norms
gives the required norm equality by taking the supremum over all
\(x\) of \(B_x(f(D(x)),h)\) and changing variables. This last
implication works even without a frame.
\end{proof}

\subsection{Adjoining a second point}

\begin{lemma}[Smooth zeros on a closed disc]\ResultNode{Smooth zeros on a closed disc}\label{mx:roots}
Let \(F\subset H\) be complete nonarchimedean fields,
\(f\in F\langle X_1,\ldots,X_j\rangle^j\). In the closed
unit polydisc over \(H\) there are only finitely many zeros at
which \(|\det Df|\ge c\), for any fixed \(c>0\). Every such
zero has separable algebraic coordinates over \(F\).
\end{lemma}
\begin{proof}
For polynomial systems over arbitrary fields, invert the
determinant in the coordinate ring of the zeros. The resulting
finite type algebra has zero differentials by the Jacobian
relations. By the Stacks Project authors
\cite[10.143.3(7), 10.143.4, \stacks{00U2}, \stacks{00U3}]{Stacks}
it is \'etale, hence a finite product of finite separable fields.
This handles all nonsingular polynomial zeros.

Suppose \(j>0\) and choose \(C\ge\max(1,\|f\|)\). At every
zero under consideration \(\|(Df)^{-1}\|\le L=C^{j-1}/c\).
Choose \(0<r<1\) with \(LCr<1\) and a polynomial truncation
\(g\) with \(\|g-f\|<r/L\). In a closed ball of radius \(r\)
about any such zero \(z\), both \(Df\) and \(Dg\) differ from
\(Df(z)\) by less than \(1/L\) in norm. In particular their
inverses have norm at most \(L\) by the geometric series.
At each integral centre the terms of degree at least two
in either translated tuple have Lipschitz constant at most
\(Cr\) on that ball of increments by telescoping monomials.

Starting at \(z\), the iteration with map
\(x\mapsto x-Dg(z)^{-1}g(x)\) preserves this ball and contracts
by at most \(LCr\). Its fixed point \(w\) is a nonsingular
polynomial zero, so \(F(w)/F\) is finite separable and complete.
Completeness follows from the coefficient estimate in the
proof of Lemma~\ref{mx:array}, applied over \(F\).
Now start at \(w\) with \(x\mapsto x-Df(w)^{-1}f(x)\).
The same ball is centred at \(w\), and \(|f(w)|<r/L\).
This contraction is defined over \(F(w)\), so its unique fixed
point \(z\) belongs to \(F(w)^j\). It is also the unique zero
of \(f\) in that ball. Thus each of finitely many \(w\) accounts
for at most one \(z\). In dimension zero there is one point.
\end{proof}

\begin{lemma}[Separated conjugates]\ResultNode{Separated conjugates}\label{mx:separate}
Let \(F\) be complete of characteristic \(p\), with an
orthonormal \(p\)-basis of units \(u\). Suppose \(L/F\) is
finite separable and there is a finite integral tuple \(y\)
in \(L\) whose images by the distinct \(F\)-embeddings of \(L\)
in an algebraically closed valued extension have pairwise
distinct reductions. Then \(u\) is an orthonormal \(p\)-basis
of \(L\).
\end{lemma}
\begin{proof}
All these embeddings are isometric. Two norms on a finite
extension of a complete field are equivalent by the preceding
coefficient estimate, and comparison on powers gives equality.
Let \(d=[L:F]\). On the \(d\) residue points polynomials over
the ambient residue field give all functions. To separate one
point from the others multiply affine functions each equal to
one at that point and vanishing at one of the others. Thus
there are \(d\) monomials \(e_l=y^{I_l}\) for which the
matrix of conjugate values has determinant of norm one.
This argument applies to every finite set of distinct
reductions. For the empty set take the empty determinant.
The matrix and its entrywise \(p\)-th power have integral
inverses. Applying them to coefficient columns proves that
both \((e_l)\) and \((e_l^p)\) are orthonormal \(F\)-bases of
\(L\), since every conjugate of a given sum has the same norm.
Now expand over \((e_l^p)\), then over \(u^I\), \(I_i<p\),
using \(p\)-th powers of \(F\) for coefficients. Regrouping
with \(e_l\) inside the \(p\)-th powers proves both spanning
and the sharp coefficient estimate over \(L^p\).

In particular the hypothesis holds when \(L=F(y)\) and every
automorphism of the algebraically closed ambient field over
\(F\) moving each \(y_i\) by less than one fixes the tuple.
Indeed any two conjugates are obtained by automorphisms of a
finite normal closure, and these are isometric. Their relative
automorphism extends algebraically to the ambient field by
fixing a transcendence basis and extending to the algebraic
closure. Only its action on the finite normal closure needs
to be isometric.
\end{proof}

For the Taylor model assume further a closed fibre. This means
a homomorphism \(h\mapsto e_h\) from \(M\) into
\(P\langle Z_1,\ldots,Z_m\rangle\) identified with
\(\Phi(h)(0,V)\) by a common origin-fixing disc automorphism,
such that the \(P\)-span of the \(e_h\) contains each \(Z_i\).
In particular \(\|e_h\|=|h|\). We will not require the extra
homogeneity assertion at closed points used in
\S\ref{gl:origmodel}.

\begin{proposition}[Residue coordinates for a block]\ResultNode{Residue coordinates for a block}\label{mx:partnercoords}
There are a finite \(h\) and a square \(J\)-matrix \(A_0\)
such that \(A_0\eta(h)\) is orthonormal over \(J\) and
\[
                 y(a)=A_0\Phi(h)(a,0)
\]
is integral with distinct reductions as \(a\) ranges over
the block of zero. For each such \(a\), \(E(a)/E\) is finite
separable with the same orthonormal \(p\)-basis.
\end{proposition}
\begin{proof}
The block equality makes
\[
           \sum_i c_ie_{h_i}\longmapsto
                           \sum_i c_i\Phi(h_i)(a,0)
\]
a contractive character. Its domain is an algebra containing
the polynomial ring. Extend by continuity in the restricted
algebra. The character is evaluation at a closed point \(z_a\),
the image of the coordinates. In particular
\(e_h(z_a)=\Phi(h)(a,0)\) for all \(h\in M\).

Two such points cannot be at distance less than one unless
the base points coincide. Indeed \(e_h(z_a+V)\) is a
contracting expansion by translation on the closed polydisc.
Its base elements are constant. Apply the factorization in
Theorem~\ref{mx:triangle} at the full point \((a,0)\).
We obtain an integral zero-constant tuple \(v(V)\) with
\[
              e_h(z_a+V)=\Phi(h)(a,v(V)).
\]
If \(|z_b-z_a|<1\), substitute \(V=z_b-z_a\).
The resulting evaluation is \(\Phi(h)(b,0)\) on the entire
field. Injectivity on the full open disc forces \(a=b\).

Take all the \(h_i\) from finite expressions for the coordinates
and retain a basis sublist for their \(J\)-span after applying
\(\eta\). Let \(A_0\) take its values to a \(J\)-orthonormal
basis. The vertical Taylor map fixes \(J\), so all the discarded
relations hold for the \(e_{h_i}\) as well. By the frame
hypothesis \(A_0 e_h\) is orthonormal over \(P\). Thus each
\(Z_i\) is a linear combination of this column with coefficients
of norm at most one. Evaluating at \(z_a\) proves integrality
of \(y(a)\) and separation after reduction by the preceding
paragraph.

The coefficients of \(\beta\) belong to \(E\) by Taylor
expansion. Choose \(s\in E\) with \(|a|<|s|<1\) and apply
Lemma~\ref{mx:roots} to \(\beta(sX)-\beta(0)\) at \(a/s\).
The determinant there has norm \(|s|^j|\det D\beta(0)|>0\).
Thus \(L=E(a)\) is finite separable, hence complete, and
\(y(a)\in L\). For every \(E\)-embedding \(\sigma:L\to P\)
the point \(\sigma a\) is in the same block. Indeed all
vertical coefficient arrays at \(a\) have entries in \(L\).
Test the row equalities first over \(L\), transport by \(\sigma\),
then apply Lemma~\ref{mx:array} over \(\sigma L\) for arbitrary
\(P\)-coefficients. Since \(\sigma y(a)=y(\sigma a)\), the
separation just proved applies to all conjugates. Use
Lemma~\ref{mx:separate}.
\end{proof}

\subsection{The transformation and its displacement}

\begin{proposition}[The origin]\ResultNode{The origin}\label{mx:origin}
In this model every \(a\) in the block of zero is the image
of zero under a deck \(D_a\) with \(d(D_a)=|a|\).
\end{proposition}
\begin{proof}
On \(L=E(a)\) use the Taylor expansion \(\mathcal T_L\) for
the preserved basis. Its restriction to \(E\) is \(\mathcal T\).
The expansion is iterative. Applying it to the coefficients
of the first expansion and substituting the sum of the two
variable tuples give ring maps with the same constants and
the same values on the basis. Hence they agree by all the
\(q\)-power formulas. Put
\[
           D_a(X)=X+\mathcal T_L(a)(X,0).
\]
Taylor contraction gives the asserted displacement. Its linear
matrix is congruent to the identity, so \(D_a\) is a disc
automorphism.

For any \(x\in D_j(P)\), evaluation \(b\mapsto\mathcal T_L(b)(x,0)\)
is an isometric embedding of \(L\), moving \(b\) by at most
\(|x||b|\). It extends by Proposition~\ref{fr:lead} to
\(\rho\) on \(P\), fixing \(k\). Iterativity, followed by
convergent evaluation in the second variables, gives
\[
                    \rho_*\Phi(h)=\Phi(h)(x+X,V).
\]
The equality is coefficientwise by the translation bound at
the beginning of the section. Apply \(\rho\) to the equality
of base values and block norms at \(0,a\), using
\(\rho^{-1}c\) for the scalar row. This gives the same
equalities at \(x,x+\rho a=D_a(x)\) with the arbitrary row
\(c\). Equality of the base series follows by taking suprema,
and Proposition~\ref{mx:analytic} gives the deck condition.
\end{proof}

\begin{theorem}[All deck properties]\ResultNode{All deck properties}\label{mx:deck}
For every Taylor model with the frame and closed-fibre
hypotheses the following assertions hold.
\begin{enumerate}
\item Each ordered pair in one block is joined by exactly one deck.
\item Every deck acts within each block.
\item Decks form a group.
\item Every deck satisfies \(d(D)=|D(x)-x|<1\) at every
open base point.
\item The sets \(d(D)\le r\) for \(r<1\) are finite.
\item For each real \(r\) the family \(d(D)\le r\) is homogeneous
at every open base point, also after large isometric extension.
Explicitly, for every such point \(x\) there are an ambient
isometry \(g\) and a base automorphism \(U\), \(U(0)=x\),
such that \(\beta\circ U=g_*\beta\) and
\(D\mapsto U\circ(g_*D)\circ U^{-1}\) permutes that family.
\item After every large isometric extension the decks are
precisely the coefficient images of the original decks.
Their orbits on the extended open disc are precisely its blocks.
\end{enumerate}
Here large means algebraically closed and spherically complete
with all positive real radii. One may transport the ground
embedding along the given isometry, even when the latter was
specified only on rings.
\end{theorem}
\begin{proof}
The group assertion follows directly by substitution, including
the inverse by testing on rows composed with it. The pointwise
assertion and extension of decks follow from
Proposition~\ref{mx:analytic}. Even over the extended field,
two maps preserving \(\beta\) and agreeing at an open point
coincide. Translate their common source and target points to
zero. The translated \(\beta\) at the target has nonsingular
linear matrix and therefore a formal inverse after subtracting
its constant. This proves equality of the translated maps.

Every point \(a'\) in the extended block of zero belongs to
\(P^j\). Apply Lemma~\ref{mx:roots} over \(P\) after scaling
by \(s\in P\), \(|a'|<|s|<1\), and use algebraic closedness.
The original row tests show membership in the original block.
Consequently Proposition~\ref{mx:origin} and uniqueness give
all origin transformations even after extension. In particular
every extended deck descends and \(d(D)=|D(0)|<1\).
Using one \(s\) with \(r<|s|<1\) gives finiteness for the
whole cutoff by the uniform determinant bound and injectivity
of evaluation at zero.

In either field use Theorem~\ref{mx:triangle} at \((x,0)\).
The semilinear permutation \(y\mapsto U(gy)\) takes the block
of zero onto the block of \(x\) and permutes all blocks.
Conjugation therefore preserves the deck conditions by the
pointwise criterion and has an inverse with the same property.
It also preserves \(d\), by taking pointwise suprema, since
\(U\) and \(U^{-1}\) are nonexpanding. This proves homogeneity,
transports existence to every pair in a block and gives
\(d(D)=|D(x)-x|\) by conjugating \(x\) to zero. Negative
cutoffs give the empty family. In base dimension zero the
identity on the singleton is the only deck.
\end{proof}

\begin{corollary}[Descent to an earlier model]\ResultNode{Descent to an earlier model}\label{mx:prior}
Suppose a model over a large \(P_*\) becomes triangularly
equivalent over \(P\) to a Taylor model as above. The original
model has all seven properties, provided that the two
constant embeddings are aligned in this comparison.
\end{corollary}
\begin{proof}
Triangular equivalence identifies the block tests by vertical
isometry and all bounded-series tests by full isometry and the
bijection of base rows. Conjugation by the base change of
coordinates preserves displacement. Over \(P\) every deck of
the extended original model has origin image in \(P_*^j\)
by Lemma~\ref{mx:roots}, applied to the original base tuple.
Its coefficients then belong to \(P_*\) by recursive inversion
at that origin image. Restricting the tests gives a deck
over \(P_*\).

For the converse, extension of an original deck to \(P\)
requires the tests with arbitrary new series. Here one can
dispense with any frame on the earlier model. For a fixed
tuple \(h\), write \(\phi_I(X)\) for the column of vertical
coefficients of \(\Phi_*(h)\). By composing the tested series
with \(D^{-1}\) the deck identity reads
\[
       \sup_I\|f\,(\phi_I\circ D^{-1})\|
                         =\sup_I\|f\,\phi_I\|.
\]
It holds for rows over the Gauss fraction field of \(B_j(P_*)\)
by clearing denominators and multiplicativity. Use
Lemma~\ref{mx:array} in the Gauss fraction field of \(B_j(Q)\)
for any complete extension \(Q/P_*\). In particular it holds
for arbitrary bounded \(Q\)-series rows, which proves extension.

For a further large \(Q/P_*\), each new origin partner over
\(Q\) belongs to \(P_*\) by the same finite-zero argument.
At points defined over \(P_*\), equality of all row norms
over \(P_*\) is equivalent to equality after extension by
Lemma~\ref{mx:array}. Thus the existence at zero over \(P\)
gives existence at zero over \(P_*\) and then over \(Q\).
Every deck over \(Q\) descends by the coefficient recursion,
and acts within the block of zero by comparison over \(P\).
To obtain this last property at every point, use
Theorem~\ref{mx:triangle} over \(Q\). Semilinear conjugation
preserves the full deck condition directly. Indeed
\[
 N(f,h)=N(Rf,h),\qquad Rf=(g^{-1})_*(f\circ U),
\]
by the full triangular isometry and \(g_*\Phi=\Phi\circ\Theta\),
by substituting \(\Theta\) in the series defining \(N(f,h)\)
and applying \(g^{-1}\) to coefficients. The row operator
\(R\) is bijective and \(R(f\circ D')=(Rf)\circ D\) for
\(D'=U\circ(g_*D)\circ U^{-1}\).
Transporting the assertions at zero
now proves the remaining claims as in Theorem~\ref{mx:deck}.
\end{proof}

\clearpage
\section{Closing the vertical disc}\label{mx:closed}

We now construct the restricted expansion used in
Proposition~\ref{mx:partnercoords}. One cannot simply translate
a bounded series to a point on the unit sphere. Even coefficientwise
strict inequalities allow the supremum of the higher coefficients
to equal the norm of the constant. First we force attainment on
the algebra that matters. Its reduction will have a dense
triangular orbit. Polynomial generators for the reduction then
give convergent functions of a new set of coordinates. The
last inference requires a valued-field argument because successive
strict improvements need not tend to zero.

\subsection{The two coefficient tests}

For a multiplicatively normed ultrametric domain \(F\), write
\(B_m(F)\) for bounded series as before. For multi-indices \(J\)
let \(D_J\) be the Hasse derivative given by
\[
                [X^I]D_J f=\binom{I+J}{J}[X^{I+J}]f.
\]

\begin{proposition}[A single finite list of rows]\ResultNode{A single finite list of rows}\label{mx:hasse}
Let \(\xi:B_m(F)\to Q\) be an isometric ring map to a valued
field. Write \(a_I=[X^I]f\) for a row \(f\) of \(l\) bounded
series, \(b_I=D_I f\). For every column \(c\in Q^l\),
\[
        \sup_I|\xi(a_I)c|=\sup_I|\xi(b_I)c|.
\]
For any \(0<\theta<1\), one list of at most \(l\) indices
gives on both sides maxima at least \(\theta\) times this
value simultaneously for all \(c\). In particular, over a
field \(F\), orthonormal families remain orthonormal under
\(f\mapsto\sum_I \xi(D_I f)Z^I\), with arbitrary \(Q\)-scalars.
\end{proposition}
\begin{proof}
Retain a basis of the columns of \((a_I)_I\) over
\(\operatorname{Frac}(F)\). Relations with denominators cleared
persist on the \(b_I\) by linearity. Thus both expressions reduce
with the same change of \(c\) to \(d\) independent columns.
The case \(d=0\) is immediate. Let \(\Delta>0\) be the supremum
of absolute values of their \(d\)-row minors, finite by boundedness.
Choose \(d\) indices with determinant of norm at least
\(\theta\Delta\). At the same indices the Hasse determinant has
this determinant as constant, hence also has norm at least
\(\theta\Delta\). Every determinant mixing the two types of
rows has norm at most \(\Delta\). Each coefficient is a finite
sum of integer multiples of the original minors by the displayed
formula for \(D_J\). Apply \(\xi\) and use Cramer's rule.
Every row of either array is a combination of either selected
list with coefficients bounded by \(1/\theta\). This proves
the simultaneous bounds and equality on letting \(\theta\)
tend to one. For the last assertion use Lemma~\ref{mx:array}
on the first array and the identity.

More generally if rows \(a_I\) over a field detect each
component in the sense \(\sup_I|a_I c|\ge |c|\), an \(l\)-row
minor has norm at least \(\theta^l\), even without an upper
bound. Pivot on a first entry of norm at least \(\theta\)
and eliminate its other entries by column operations. The last
\(l-1\) columns still detect each component, by testing with
the adjusted first coordinate. Induction and expansion in the
pivot row give the assertion.
\end{proof}

\begin{example}[The boundedness hypothesis]\ResultNode{The boundedness hypothesis}\label{mx:unbounded}
Lemma~\ref{mx:array} also holds for arrays over a normed
domain by clearing denominators. Its boundedness assumption
cannot be dropped if equality is expressed through every
finite threshold. Over \(\mathbf F_p(t)\) take the \(t\)-adic
absolute value and \(\alpha\in t\mathbf F_p[[t]]\) transcendental
over that countable field. Take polynomial truncations \(a_i\)
with \(|\alpha-a_i|\le |t|^{2i}\), \(i\ge1\). Both arrays
\[
             t^{-i}(1,a_i),\qquad t^{-i}(1,1+a_i)
\]
give infinite supremum on every nonzero ground column, since
the numerators tend to nonzero elements. On \((-\alpha,1)^t\)
the first gives at most \(|t|\), the second infinity.
For a positive example, over the fraction field of
\(B_2(F)\) with Gauss norm, the Hasse rows for \(1,X_1,X_2\)
at indices \(0,e_1,e_2\) detect every scalar column exactly.
The matrix is upper triangular with integral inverse.
Two identical constant functions instead admit cancellation.
Even one orthonormal function can lose its norm without isometry.
For \(t\) over trivially valued \(\mathbf F_p(t)\) take
constant-term evaluation followed by passage to the \(t\)-adic
norm.
\end{example}

\begin{theorem}[Regrouping in the Taylor model]\ResultNode{Regrouping in the Taylor model}\label{mx:compare}
Let \(P_*\) be perfect and let \(\xi:B_n(P_*)\to E\)
be an isometric map carrying \(X,V\) to the basis of a Taylor
model. Suppose that \(\xi(B_j(P_*))\subset J\) and that
regrouping a series \(f=\sum_I f_I(X)V^I\) as
\(\gamma(f)=\sum_I\xi(f_I)V^I\) gives
\(\zeta\gamma(f)=\xi(f)\) for an isometric
\(J\)-algebra map \(\zeta:B_m(J)\to E\). Put
\(f_h=\Phi_*(h)\) with \(\xi(f_h)=\eta h\).
For every further complete isometric extension \(P\to Q\),
write \(X_a(u)=\mathcal T(u)(a,0)\) at an open base point
\(a\) over \(Q\), suppressing coefficient inclusions. Then
for arbitrary \(Q\)-rows
\[
     B_a(c,h)=\sup_I
       \left|\sum_s c_s X_a\bigl(\xi((f_{h_s})_I)\bigr)\right|.
\]
In particular the finite-span isometry of
Proposition~\ref{mx:analytic} holds.
\end{theorem}
\begin{proof}
For every bounded \(f\),
\[
                  [H^A]\mathcal T(\xi(f))=\xi(D_A f).
\]
Indeed \(f=\sum_{\nu_i<q}(X,V)^\nu f_\nu^q\) with \(f_\nu\)
bounded, by grouping exponents and taking coefficient roots.
In a box of side \(q\) only the constant of the Taylor expansion
of \(f_\nu\) contributes after taking the power. The binomial
formula gives the identity, also proving that the coordinate
images form an orthonormal \(p\)-basis in the completed Gauss
fraction field itself. For this latter assertion expand the
numerator times the denominator to power \(q-1\) and divide
the coefficient roots by the denominator. The coefficient
identity \(\|f\|=\max\|f_\nu\|^q\) persists by multiplicativity,
and the roots of a Cauchy sequence are Cauchy coordinatewise.
This proves both spanning and the exact norm in the completion.
The coefficient identity itself is purely algebraic. It holds
for any ring map \(\xi\) from bounded series over a perfect
field and any power-series ring map on its target with identity
constant and the stipulated coordinate increments. If that
map uses extra variables, those variables disappear in the
composite since each positive exponent in them must be a
multiple of every \(q\).

Vertical derivatives commute with \(\gamma\) by the coefficient
formula. Iterativity of \(\mathcal T\), proved as in
Proposition~\ref{mx:origin}, identifies the \(I\)-th vertical
coefficient of \(\Phi(h)(a,V)\) with
\(X_a\zeta(D_I\gamma(f_h))\). Apply
Proposition~\ref{mx:hasse} with the isometric map
\(X_a\zeta\), since open evaluation on \(E\) differs from
inclusion by at most \(|a|\) in relative norm. This gives the
formula. At zero the series \(\gamma(f_h)\) have the same
\(J\)-linear norms as the elements \(\eta h\) by \(\zeta\).
Apply the same result to orthonormal combinations over \(J\).
For the square lower bound alone, if a list dominates the
maximum scalar norm over \(J\), write an orthonormal basis
of its span in terms of the list. The change matrix is integral
by that lower bound. Its inverse therefore cannot decrease the
maximum norm on rows, also over \(P\). This gives the full lower
bound for the expanded list.
\end{proof}

\subsection{The two unrestricted fibre systems}\label{mx:fibres}

For a valued field \(L\) with absolute \(p\)-basis \((t_b,y)\)
of lengths \(j,m\), let \(B=k(t_b)\) and let \(\Psi\) be a
contracting expansion over \(B\) in \(m\) variables, centred at
\(\eta:L\hookrightarrow P\). This means a ring homomorphism
constant on \(B\), of constant term \(\eta\), with each coefficient
bounded by the norm of the input. A \emph{fibre system} requires
in addition nonsingularity at zero on \(y\) and factorization
of every contracting expansion at this centre through \(\Psi\)
by an integral zero-constant tuple. The test is over all isometric
coefficient extensions and all finite target dimensions.
Formal inversion on \(y\) gives uniqueness. Testing only in large
fields suffices. Embed the proposed target isometrically in a
large field by \S\ref{fr:hahn}, solve there, and solve formally
on \(y\) already over the target. The two solutions coincide,
which descends both integrality and the identities. This test
also works for imperfect \(k\) when a system as above is given.
In fact the nonsingularity forces \(k\subset L^p(t_b)\)
by differentiating the elements of \(k\) in the basis and
using the first coefficients of \(\Psi\). In the first-box
expansion the common kernel of the \(y\)-derivatives consists
precisely of the terms with \(y\)-exponent zero.

Systems at one centre differ by an origin-fixing automorphism
since their factorization maps are inverse by formal uniqueness.
They persist upon isometric extension by composition of the
test embeddings. Changing the relative basis does not affect
nonsingularity. A linear combination of coefficient derivations
vanishing on the new basis already kills \(B\) and \(L^p\),
so vanishes on the old basis. For \(B=k\), if the absolute
basis has the form \((t_0,y)\) with \(t_0\subset k\), the
factorization proof of Theorem~\ref{mx:triangle} applies to
virtual systems in the \(y\)-directions alone. The omitted
entries \(t_0\) are fixed by every competing expansion,
so the proof of spanning of the linear terms uses only \(y\).
If an initial block \(b\) in this relative basis uses only
the corresponding variables, the triangular derivative
and uniqueness of factorization force zero initial increments
in every contraction fixing \(k(b)\). Thus setting precisely
those variables equal to zero gives a system for the remaining
tuple over \(k(b)\), also over imperfect \(k\) and without
completeness. This includes the empty remaining tuple.
Formal uniqueness also holds on rings with ring \(p\)-basis,
since each expansion raises the order of every discrepancy by
a factor of \(p\). When one virtual system exists, all systems
at the centre are virtual. In a fixed box write each variable
using the integral inverse change and its finitely many
surviving monomials. Products of virtual presentations still
have arbitrary cost \(c>1\) by choosing the initial cost
with the largest needed power at most \(c\). Centred
substitutions preserve the box ideal by Frobenius.
The absolute value of the Jacobian on \(y\) is maximal amongst
contracting maps in \(m\) variables. Equality characterizes the
systems since the factorization tuple then has integral inverse.
If \(\Psi\) is a system over algebraically closed spherically
complete \(P\), the determinant of
its Jacobian on \(y\) has constant norm on the open disc equal
to its Gauss norm. To see this, each open evaluation is carried
from \(\eta\) by some leading-term-preserving \(g\), by
Proposition~\ref{fr:lead}. Compare the translated expansion
with \(g_*\Psi\). The determinant at the point is bounded
above by its value at zero, by maximality. This holds for
every point, so the constant coefficient dominates the whole
series. For the supremum argument it suffices that in the
nontrivially valued case roots give radii tending up to one,
and the residue field is infinite. For the trivial norm
domination is immediate. At an open point the nonconstant terms are then
strictly smaller. Thus every open translate is again a
system. Comparing with \(g_*\Psi\) gives an integral
automorphism taking zero to that point and carrying \(\Psi\)
to \(g_*\Psi\).
For an isometric Gauss map \(\xi:B_m(P)\to Q\) between the
indicated series ring and a valued field,
\(h\mapsto\sum_I\xi(D_I\Psi(h))Z^I\)
is a system whenever its centre is conjugate to the original
one over \(Q\) by an isometry over \(k\). Indeed the product
formula for Hasse derivatives gives a contracting expansion,
with Jacobian norm equal to the norm of the whole determinant
series, hence at least the original constant determinant norm.
Maximality against the conjugate system forces equality and
universality. This last argument needs no completeness or size
assumption on either field.

An integral tuple in the scalar span will be called independent
after coefficient reduction if its images in
\(\widetilde P[[V]]\) are algebraically independent. This is
equivalent to detecting every coefficient of a polynomial
in the tuple by some coefficient of the resulting series with
at least that norm. Normalize by a maximal polynomial coefficient
and reduce. Independence persists on scalar extension, since
any finite independent list of monomials has a nonsingular
finite coefficient minor after reduction.

\begin{proposition}[The model and the whole field]\ResultNode{The model and the whole field}\label{mx:radial}
For the model of \S\ref{mx:pf} take
\(t_b=(t_1,\ldots,t_j)\), \(B=k(t_b)\). The vertical
restriction \(\Psi_M=\Phi(\,\cdot\,)(0,V)\) is a fibre system
on \(M\). There is one \(\Psi_K\) on \(K\) and a substitution
\(C\) with
\[
                   \Psi_K|_M=\Psi_M\circ C.
\]
It preserves the coefficient supremum norm, including after
extension. Each scalar span contains an integral \(m\)-tuple
independent after coefficient reduction if either does.
Suppose a prefix of \(t_b\) is a graded \(p\)-basis as in
Proposition~\ref{gl:initial}. Then in either system and for
each nonzero \(h\), every nonconstant coefficient has norm
strictly below \(|h|\).
\end{proposition}
\begin{proof}
For \(M\) the factorization proof in Theorem~\ref{mx:triangle}
uses only the given virtual system. The base tuple for a
contracting expansion over \(B\) must be zero. The vertical
Jacobian is nonsingular by the same block calculation. This
part requires no completeness of the ambient field. Apply
\ref{eq:radextension} to \(M\subset K\), using \(K^{p^b}\subset M\)
and the two bases starting with \(t_b\), to obtain the full system.

Here is a direct comparison independent of the choice of that
system. Put \(q=p^b\). The contraction on \(K\) given by
\(h\mapsto\operatorname{Frob}^{-b}_*\Psi_M(h^q)\) takes
\(q\)-th roots on coefficients. It is constant on \(B\) and
factors as \(\Psi_K\circ D\), while on \(M\) it is
\(\Psi_M(\,\cdot\,)(V^q)\). Both \(C,D\) are integral
zero-constant tuples by universality. Formal inversion on the
relative basis gives \(C(D)=V^q\).
For a bounded series \(f\) each coefficient of \(f\)
is one of \(f(C(D))\), hence bounded by a coefficient of
\(f(C)\) from the finite formula in that degree. This proves
norm preservation and injectivity on coefficient reductions,
also after extension. Transport an independent tuple from
\(M\) by this substitution. Conversely if
\(x_i=\sum_s c_{is}\Psi_K(h_s)\) give an independent tuple,
then \(x_i^q=x'_i(C)\) with
\(x'_i=\sum_s c_{is}^q\Psi_M(h_s^q)\). These \(x'_i\)
are integral by norm preservation and independent after
coefficient reduction by the displayed power identity.
More generally \(x_i^q=x'_i(c)(\tau)\) suffices if the two
integral substitutions each detect coefficient norms.
Indeed each detects the coefficient bound one on its
input from that bound on its output. Any polynomial
relation after reduction of the \(x'_i\) would then
give one among the reduced \(q\)-th powers of the
\(x_i\), impossible by independence.

Finally on \(K\), for every \(Q=p^a\), successive approximations
by the graded basis give
\[
  h=\sum_l b_l g_l^Q+r,\quad b_l\in B,\quad
  |b_l g_l^Q|\le |h|,\quad |r|<|h|.
\]
Start with \(Q=1\) and substitute the leading approximation of
each nonzero \(g_l\) by a sum of graded monomials times powers.
Its terms are bounded by \(|g_l|\) by graded independence,
and its error is strictly smaller. A given positive-degree
coefficient receives only the error term for \(Q\) greater
than its degree. On \(M\) apply the coefficient comparison to
\(f=\Psi_M(h)-\eta h\), subtracting the constant before the
comparison.
\end{proof}

\subsection{Finite degree and attainment of the norm}

The following form of the Frobenius argument also works with
an approximation of constants that does not preserve products.

\begin{lemma}[A single field of approximation]\ResultNode{A single field of approximation}\label{mx:onedense}
Let \(L/\kappa\) be finitely generated in characteristic \(p\)
with \(\kappa\) of finite \(p\)-degree and \((t_b,y)\) an
absolute \(p\)-basis of \(L\). Let \(x:L\hookrightarrow F\)
be a field embedding into a complete real-valued field,
\(P\subset F\) a subfield containing \(x(t_b)\).
Assume there is a map \(a:\kappa\to P\) with
\(|a(c)|\le1\) and \(|x(c)-a(c)|\le\rho<1\) on \(\kappa\).
Then \(T=\overline{P(x(L))}\) has a dense subfield \(D\)
finite separable over \(P(x(y))\). In particular
\(\operatorname{trdeg}_{\widetilde P}\widetilde T\le m\).
For any Gauss tuple \(w\in T^m\) over \(P\), the residue
degree over \(\widetilde P(\bar w)\) is finite.
\end{lemma}
\begin{proof}
We detail the change of constants in Lemma~\ref{eq:dense}.
Take a finite type \(\kappa\)-model of \(L\) containing the
basis and any prescribed finite list, without a norm bound.
Since \(\kappa\) is \(F\)-finite, invert a conductor as in
the paragraph preceding Lemma~\ref{eq:conduct}. The localized
ring \(A\) then equals \(A^p[t_b,y]\), with independence
inherited from \(L\).
Write \(h\) for a finite list of algebra generators including a
\(p\)-basis \(s\) of \(\kappa\).

In the contraction of Lemma~\ref{eq:dense} use the system
\(h_i=\sum_I(t_b,y)^I P_{iI}(h)^p\) given by this ring basis.
Put \(K_0=P(x(y))\), and take the monomial coefficients in
\(K_0\) exactly. In the coefficient recursion for \(c\in\kappa\)
start with \(E_0(c)=a(c)\) and use \(E_{l+1}(c)=
\sum s_{\rm var}^I E_l(c_I)^p\) for \(c=\sum s^I c_I^p\),
where \(s_{\rm var}\) denotes the corresponding variables.
At \(x(s)\) the error is at most \(\rho^{p^l}\) at step
\(l\), while the polynomials are integral and 1-Lipschitz
on the unit ball. The contraction proof thus applies unchanged
with \(\eta=0\) in the error bound of that lemma. The first
fixed point can be taken arbitrarily close to \(x(h)\) and
belongs to \(\overline{P[x(L)]}\) by iteration starting at
\(x(h)\). Its coordinates are separable algebraic over \(K_0\)
by the polynomial case of Lemma~\ref{mx:roots}. The field \(D\)
obtained by adjoining them is fixed from now on. For every larger
index start the corresponding iteration at this same first
point. Its limit lies in \(\overline D\) and the error from
\(x(h)\) tends to zero. Thus \(\overline D\) contains \(x(h)\)
and, by the same coefficient recursion, \(x(\kappa)\).

The argument in fact applies whenever the finitely many unknowns
\(x(h)\), including \(x(s)\), satisfy equations of the displayed
form with arbitrary fixed multipliers in \(K_0\). If some
\(x(s_i)\) belong to \(K_0\), use them directly in the recursion
and omit their variables. All iterates remain in the closure
of any ring containing the initial coordinates, these multipliers
and the values of \(x,a\) on \(\kappa\). Subtracting \(a(s_i)\)
after convergence gives arbitrarily accurate separable
approximations to the corresponding differences in that same
closure.

Now \(\operatorname{trdeg}_P D\le m\). Approximate \(m+1\)
integral elements of \(T\) within one by elements of \(D\)
and normalize a polynomial relation by a maximal coefficient.
Its reduction gives a nontrivial relation. For the last assertion
approximate \(w\) by \(w'\in D^m\) within one. The residues
remain independent, so \(D/P(w')\) is finite. Residue independence
lifts to linear independence by dividing a relation by a largest
coefficient. Hence the residue degree is at most \([D:P(w')]\),
since \(D\) and \(T\) have the same residue field and the Gauss
formula gives \(\widetilde{P(w')}=\widetilde P(\bar w)\).
Lifting a residue basis now provides fixed integral elements
\(b_i\) such that for every integral \(z\in T\) there are
integral polynomials \(G,G_i\) over \(P\) with
\(\|G\|=1\), \(|G(w)z-\sum_iG_i(w)b_i|<1\). Just clear
the residue denominators.
\end{proof}

For the rest of this section take \(P\) large and a fibre system
\(\Psi\) on \(L\) as in \S\ref{mx:fibres}. Use the following
three hypotheses.
\begin{enumerate}
\item The field \(L\) is finitely generated over a trivially
valued \(\kappa\) with a finite \(p\)-basis \(s\), and
\(\|\Psi(s_i)-\eta(s_i)\|\le\rho<1\) for all its entries.
\item The span \(R=P[\Psi(L)]\) contains an integral
\(m\)-tuple independent after coefficient reduction.
\item For every \(h\ne0\), every nonconstant coefficient of
\(\Psi(h)\) has norm strictly below \(|h|\).
\end{enumerate}

\begin{lemma}[Attainment]\ResultNode{Attainment}\label{mx:attain}
Under the first two hypotheses every element of \(R\)
attains its coefficient norm. In particular under all three
\(\|\Psi(h)-\eta h\|<|h|\) for \(h\ne0\).
For this lemma \(P\) need only have all positive real
values and \(\Psi\) need only be a contracting expansion.
\end{lemma}
\begin{proof}
In the completed Gauss fraction field of \(B_m(P)\) use
\(x=\Psi\) and \(a=\eta|_\kappa\) in Lemma~\ref{mx:onedense}.
The bound on \(s\) holds throughout \(\kappa\). Indeed expand
\(c\) over \(s\) in a \(q\)-box. In any fixed coefficient of
degree below \(q\), the \(q\)-powers enter only by their
constant values. Telescoping products bounds the remaining
error by \(\rho\).

Let \(A\) be the reduction of \(R^\circ\) modulo elements of
norm below one. It embeds into \(\widetilde T\) of that lemma.
Coefficient reduction gives a further map
\(A\to\widetilde P[[V]]\) whose kernel is prime. By the
second hypothesis we have \(m\) elements independent in the
target. Hence after inverting their nonzero polynomials,
\(A\) is an algebraic domain over their rational function field,
and so a field. The prime kernel survives this localization as
a proper ideal and must vanish. Thus every element of norm one
has a unit coefficient, proving attainment by scaling.
\end{proof}

\subsection{A Gauss evaluation realizing the row norm}

\begin{lemma}[One automorphism per row]\ResultNode{One automorphism per row}\label{mx:row}
Assume \(\|\Psi(h)-\eta h\|<|h|\) for every \(h\ne0\),
as follows from the three hypotheses by Lemma~\ref{mx:attain}.
Choose a large field \(Q\supset P\)
with \(\#\widetilde Q>(\#P)^{\aleph_0}\). For any finite
row \(c\) over \(Q\) and column \(h\) over \(L\), there is
an automorphism \(g\) of \(Q\) trivial on leading terms, fixing
\(\eta(B)\), such that
\[
     |c\,g(\eta h)|=\|c\Psi(h)\|,\qquad
     \|g(d)\Psi(l)\|=\|d\Psi(l)\|
                      \quad\text{for every }d,l .
\]
In the second equality \(d\) is arbitrary over \(Q\). In
dimension zero no extension is needed.
\end{lemma}
\begin{proof}
Put \(C=P(c)\subset Q\). The Gauss fraction field of
\(B_m(C)\) has cardinality at most \((\#P)^{\aleph_0}\),
since \(c\) is finite and the exponents form a countable set.
By the residue cardinal bound, Proposition~\ref{eq:reserve}
embeds this field isometrically into \(Q\) over \(C\).
Write \(\xi\) for the restriction to \(B_m(C)\). In particular
\[
          \left|\sum c_s\xi(\Psi(h_s))\right|
                            =\left\|\sum c_s\Psi(h_s)\right\|.
\]
This choice of coefficient field realizes the selected row
before extending any automorphism.

By strictness, the embedding
\(\eta h\mapsto\xi(\Psi(h))\) preserves leading terms.
Extend it by Proposition~\ref{fr:lead} to \(g\) on \(Q\).
It fixes \(\eta(B)\). Over \(Q\) the expansion
\(\sum_I\xi(D_I\Psi(h))Z^I\) has the same centre as \(g_*\Psi\)
and is a system by the Jacobian argument in \S\ref{mx:fibres}.
The two systems therefore have identical norms on every row.
Proposition~\ref{mx:hasse} identifies the first norm on any
such row with that on \(\Psi\). Applying this to \(g(d)\)
gives the asserted invariance, including for rows using scalars
outside \(C\).
\end{proof}

\begin{proposition}[Polynomiality of the reduced algebra]\ResultNode{Polynomiality of the reduced algebra}\label{mx:polynomial}
Over \(Q\) as in Lemma~\ref{mx:row}, the reduction \(A\) of
\(R_Q=Q[\Psi(L)]\) is a polynomial algebra in \(m\) variables
over \(F=\widetilde Q\).
\end{proposition}
\begin{proof}
The three hypotheses persist over \(Q\), by the minor test
for the second. Use reduction modulo norm strictly below one,
identified with coefficient reduction by Lemma~\ref{mx:attain}.
The group in Lemma~\ref{mx:row} preserving all span norms
acts by
\[
                  \sum c_s\Psi(h_s)\longmapsto
                              \sum g(c_s)\Psi(h_s).
\]
It acts on \(A\) by \(F\)-automorphisms since the scalar
action preserves leading terms. Denote the image by \(\Gamma\).
The origin \(o\) has dense orbit. Indeed for a nonzero class,
lift it to an expression of norm one, choose \(g\) for that row
and act on the expression by \(g^{-1}\). Its constant
coefficient now has norm one.

Every finite list in \(A\) lies in a finite-dimensional
\(\Gamma\)-stable space with a common unitriangular basis.
Take the finite ordered list of all the \(\Psi(h_s)\) occurring
in lifts. On each increase in dimension subtract a nearest
element of the preceding span, and divide by \(b_s\) of norm
equal to the distance. This gives a flag of orthonormal bases
as in Theorem~\ref{gl:boxexact}. The induced action on the
successive normalized pivot modulo the preceding span multiplies
by \(b_s/g(b_s)\), of residue one. The error is integral in
that span by isometry, so reduction gives the asserted flag.

We claim \(A\) is finitely generated. Its fraction field is
finite over the rational field of the independent \(m\)-tuple
by Lemma~\ref{mx:onedense} over \(Q\). A basis for this extension
can be chosen in \(A\), since its linear span over that field
is a finite-dimensional domain algebra and thus a field.
Put this basis and the tuple in one stable unitriangular space,
generating a \(\Gamma\)-stable algebra \(A_0\) with the same
fraction field. For any finite stable space \(U\subset A\),
the ideal
\[
                  \{d\in A_0:dU\subset A_0\}
\]
is nonzero by clearing denominators and is stable.
Intersect with a finite unitriangular flag in \(A\) containing
a nonzero member, taking the first step with nonzero
intersection. Since every difference under the group lies
in the preceding step and in the ideal, this intersection
contains a nonzero invariant. Invariants are constant by
density of the orbit of \(o\), so \(U\subset A_0\). This
proves \(A=A_0\). The same denominator argument works over
any field for a stable subalgebra having the same fraction
field as a domain in which every finite list lies in a common
unitriangular space and one orbit detects every nonzero element.

We use the classical homogeneous-space result here. In the
unitriangular group of a finite stable generating space take
the reduced Zariski closure \(G\) of \(\Gamma\).
It preserves all the algebra relations since each such
preservation condition is polynomial in the entries. Thus it
acts on \(\operatorname{Spec}A\), using inverses to pass to a
left action. It is a smooth unipotent group over the algebraically
closed field \(F\). By Kostant--Rosenlicht, as in
Milne \cite[Theorem 17.64, p.~374]{mxMil}, the orbits of
\(G^\circ\) on an affine scheme are closed. The dense orbit
under \(G\) is a finite union of such orbits, so irreducibility
gives transitivity of \(G^\circ\). This group is split by
\cite[14.63, p.~299]{mxMil}. Rosenlicht's theorem in
Brion \cite[Theorem 1, p.~1, Remark 5.2(i), p.~13]{mxBr}
gives a product of affine space and a torus, the latter being
the quotient by the unipotent part. That part is transitive,
so the torus has dimension zero. The transcendence degree
computed above is \(m\). This proves the claim.
\end{proof}

\begin{corollary}[Central additive actions]\ResultNode{Central additive actions}\label{mx:central}
Over an algebraically closed field of characteristic \(p>0\),
an infinite group \(\Gamma\) acting faithfully and
unitriangularly on a finite generating space of a domain
admits a nontrivial commuting additive group action.
An infinite additive subgroup of affine space contains in its
Zariski closure a nonconstant additive polynomial curve.
\end{corollary}
\begin{proof}
Form the algebraic group \(G\) of the preceding proof, without
any density assumption on a point of the domain. Its identity
component has positive dimension by infinitude. Start with this
component and repeatedly take the reduced closure of the group
generated by its commutators with all of \(G\), using the
preceding group at each step. These groups stay connected.
For each fixed element of \(G\) the commutator image of the
current group is connected and contains the identity. The same
holds for finite products of those images and their inverses,
their union and its closure. Each step increases the number of
vanishing superdiagonals, by multiplication in the strict
upper triangular matrix ideal. Thus the last nontrivial group
is central, connected and split unipotent. Its first nontrivial
split subgroup is a copy of \(\mathbf G_a\).
Faithfulness on the generating space gives a nonidentity action
commuting with all of \(\Gamma\). Writing the coaction as
\(\sum_i D_i T^i\) gives \(D_0=1\),
\(D_iD_j=\binom{i+j}iD_{i+j}\) by polynomial comparison, and
each \(D_i\) commutes with \(\Gamma\). For the additive subgroup
use its reduced closure in the vector group. The same splitting
gives a copy of \(\mathbf G_a\), with additive coordinate
polynomials.
\end{proof}

\subsection{Lifting polynomial generators}

\begin{lemma}[Replacing rational by polynomial approximations]\ResultNode{Replacing rational by polynomial approximations}\label{mx:ratpoly}
Let \(Q\) be any valued field, \(v\) a Gauss tuple over
\(Q\) in a valued extension, and \(R\) a \(Q\)-algebra there
containing \(v\). Suppose for every nonzero \(x\in R\) there
is \(H\in Q[Z]\) with \(|x-H(v)|<|x|\). Then
\[
              R\cap\overline{Q(v)}
                          \subseteq\overline{Q[v]} .
\]
\end{lemma}
\begin{proof}
Suppose the polynomial errors for some element of the left
side are all at least \(\epsilon>0\). Identify polynomials
with their evaluations by the Gauss identity. Choose \(a,b\)
with \(\|b\|=1\) and \(|xb-a|<\epsilon\). Write \(b=b_1+b_2\)
where \(b_1\) comprises the terms of norm one,
\(\delta=\|b_2\|<1\). Choose any monomial order and let \(Z^\mu\)
be the leading monomial of \(b_1\). Polynomial division by
\(b_1\) gives quotient and remainder of norm at most the input
norm, because each cancellation uses its unit leading
coefficient. When the input \(e\) gives \(e=q b_1+r\),
replace it by \(-qb_2\), retaining the identity
\(e=qb+r-qb_2\). Starting with \(a\), after \(l\) divisions
we have
\[
             a=Ub+R'+e_l,\qquad \|e_l\|\le\delta^l\|a\|,
\]
where no term of \(R'\) is divisible by \(Z^\mu\).

Choose \(l\) with this error below \(\epsilon\). Then
\(|(x-U)b-R'|<\epsilon\), but \(|x-U|\ge\epsilon\). Take
\(H\) with \(|x-U-H|<|x-U|\). This gives
\(\|R'-Hb\|<\|H\|\). If \(Z^\nu\) is the largest monomial
of \(H\) at its maximal norm, the coefficient of \(Hb\) at
\(\nu+\mu\) has that norm. All other contributions to this
coefficient use either a smaller coefficient of \(b\) or a
monomial of \(H\) strictly larger than \(Z^\nu\), hence of
smaller norm. Yet \(R'\) has no such coefficient.
\end{proof}

\begin{theorem}[A closed disc for the entire system]\ResultNode{A closed disc for the entire system}\label{mx:disc}
Under the three hypotheses a single \(Q\) as in
Lemma~\ref{mx:row} suffices. There is an origin-fixing disc
automorphism \(v\) with entries in \(R_Q\) and a homomorphism
\(e:L\to Q\langle Z_1,\ldots,Z_m\rangle\) such that
\[
                e_h(v)=\Psi(h),\qquad
                Z_i\in\operatorname{span}_Q e(L).
\]
This construction also applies if the dense orbit condition
of Lemma~\ref{mx:row} already holds over \(P\), taking \(Q=P\).
One may instead supply any centred integral Gauss tuple
\(v\in R_P^m\) for which every nonzero element of \(R_P\)
admits polynomial approximation in \(v\) with error strictly
below its norm. Then the conclusion holds with this very tuple
and \(Q=P\).
\end{theorem}
\begin{proof}
Choose polynomial generators of \(A\) by
Proposition~\ref{mx:polynomial}, take integral lifts \(v\)
and subtract their constants. This only translates the
generators by scalars. They are independent after coefficient
reduction, so \(v\) is a Gauss tuple. Every nonzero element of
\(R_Q\) admits polynomial approximation with strictly smaller
error than its own norm, by dividing by a scalar of its norm,
expressing the reduction as a polynomial, and lifting.

Use Lemma~\ref{mx:onedense} over \(Q\), so
\(T=\overline{\operatorname{Frac}(R_Q)}=\overline D\).
We claim that \(T=\overline{Q(v)}\). Choose \(v'\in D^m\)
with \(|v'-v|\le r<1\). Then \(D/Q(v')\) is finite.
The completion of \(Q(v')\) is defectless. Indeed \(Q\)
is algebraically closed and the \(m\) independent residues
give no transcendence defect. Kuhlmann's generalized stability
theorem and his henselization criterion
\cite[Theorems 1.1 and 2.14, pp.~2 and 9]{eqK}
give defectlessness of the rational field and its henselization.
The latter lies in the completion by henselianity of complete
real-valued fields. Its completion is defectless by Kuhlmann
\cite[Theorem 5.2, p.~47]{eqKcomp}, in characteristic \(p\).
Consequently an immediate algebraic extension of \(Q(v')\)
lies in its closure. Indeed for a finite subextension, passage
to completions gives a finite extension by completeness of finite
spans, and is immediate since completion changes neither values
nor residues. Its degree is therefore one.

Apply this to \(D\). Every fraction of elements of \(R_Q\)
has the same leading term as a rational function of \(v\) by
the polynomial approximation just proved. This passes to \(T\)
by density. Also
\[
                   |f(v)-f(v')|\le r|f(v)|
                        \qquad(f\in Q(Z))
\]
by telescoping for polynomials and clearing denominators for
fractions. Thus \(D/Q(v')\) is immediate and \(T=\overline{Q(v')}\).
This last equality gives the claim. Approximate each nonzero
element to relative error at most some fixed \(r'<1\),
\(r'>r\), by a rational function of \(v'\), then change \(v'\)
to \(v\). Iterating on the errors gives convergence.

Lemma~\ref{mx:ratpoly} now places \(R_Q\) in the closure
of \(Q[v]\). Under the Gauss isometry the completion of
\(Q[Z]\) is the Tate algebra, and the image of its isometric
substitution by \(v\) is exactly this closure. The substitution
is also formal because \(v(0)=0\). Taking the unique preimages
of \(\Psi(h)\) gives the homomorphism \(e\), centred at
\(\eta\), constant on \(B\), contracting, with strict higher
coefficient bounds by Lemma~\ref{mx:attain}. Apply universality
to get \(e=\Psi\circ u\) with \(u\) integral and zero-constant.
Then \(u(v)=V\) by formal inversion on the relative basis.
Thus \(v\) is an automorphism with inverse \(u\). Applying
this inverse to the expressions of \(v_i\) in \(R_Q\) gives
the claimed coordinate presentations.
\end{proof}

\subsection{Translation on the closed fibre}

\begin{proposition}[The closed points and their isometries]\ResultNode{The closed points and their isometries}\label{mx:discaction}
Let \(e\) be as in Theorem~\ref{mx:disc}. After every
isometric extension to a large field, for each closed unit
point \(z\) there is an automorphism \(g\) trivial on leading
terms satisfying \(g\eta h=e_h(z)\) for every \(h\in L\).
Every isometric automorphism with this evaluation identity
satisfies
\[
                \left\|\sum_i g(c_i)e_{h_i}\right\|
                       =\left\|\sum_i c_i e_{h_i}\right\|
\]
for every finite row over that field. Conversely the norm
identity forces the evaluation identity at a unique closed
point. In particular any ambient isometry fixing \(\eta(L)\)
has the norm property.
\end{proposition}
\begin{proof}
The defining relations for a closed fibre, including a
finite expression for each variable and the formal
inverse identities, persist under isometric coefficient
extension even to an incomplete field. Indeed coefficients
of restricted series remain null families, and the
origin-fixing substitutions are finite in each degree.
For the statements using arbitrary closed evaluations
and the leading-term extension it suffices that the field
be algebraically closed and spherically complete.
In the extended field, again called \(Q\), \(e\) remains a
system by integral inversion of \(v\), and the coordinates
remain in the finite span. The strict inequality on the
higher coefficients gives the evaluation embedding on
\(\eta(L)\) preserving leading terms, hence the automorphism
by Proposition~\ref{fr:lead}. Such an automorphism fixes
\(\eta(B)\). For any automorphism with the evaluation identity
compare \(g_*e\) with \(h\mapsto e_h(z+Z)\). Closed translation
is a Tate algebra isometry by contractivity on polynomials and
its inverse. The translated expansion is contracting. Its
Jacobian on the relative basis has the correct norm even for
\(|z|=1\). In fact
\[
             de_h=\sum_i e_{\partial_i^y h}\,de_{y_i}
\]
by the \(p\)-basis formula, with \(t_b\) fixed. As every
coordinate belongs to the span, the matrix of the \(de_{y_i}\)
has a left inverse over the Tate algebra. Its determinant is a
unit and has constant norm on the closed disc by Bosch
\cite[\S2.2, Proposition 3 and Corollary 4, pp.~13--14]{eqBosch}.
Equivalently, normalize the series and its inverse by maximal
coefficients. The product of their reductions is a nonzero
constant, so each has constant reduction. Thus maximality in
\S\ref{mx:fibres} gives a system at \(g\eta\). Its span norms
therefore equal those of \(g_*e\), proving the identity.

Conversely the rule \(\sum c_i e_{h_i}\mapsto\sum c_i g\eta h_i\)
is contractive by applying the norm identity to \(g^{-1}c\)
and using constant coefficients. It is a character and its
domain contains the polynomials. Extend to the Tate algebra
and evaluate the coordinates as in
Proposition~\ref{mx:partnercoords}. These values force uniqueness.
The norm assertion for isometries fixing the centre also holds
over arbitrary valued extensions without completeness, by
comparison of the two systems at zero.
\end{proof}

\begin{theorem}[One extension for both vertical discs]\ResultNode{One extension for both vertical discs}\label{mx:fullclosed}
In the situation of Proposition~\ref{mx:radial} assume the graded
prefix hypothesis. Suppose the vertical span for \(M\) contains
an integral \(m\)-tuple independent after coefficient reduction.
Let \(K/\kappa\) be finitely generated, \(\kappa\) trivially
valued with finite \(p\)-basis \((u,v)\), where \(u\) occurs
among \(t_b\). For \(q=p^b\) assume
\[
         \|\Psi_M(v_i^q)-\eta(v_i^q)\|\le \rho<1
                              \quad\text{for each }i.
\]
There is one large extension of \(P\) on which both the
\(M\)- and \(K\)-systems have closed fibres with all conclusions
of Theorem~\ref{mx:disc} and Proposition~\ref{mx:discaction}.
The same holds over every further large field, simultaneously
for every conjugate centre by an ambient isometry and every
fibre system there over \(B\).
\end{theorem}
\begin{proof}
Use \(\kappa_*=\kappa^q(u)\subset M\) for both fields.
Its \(p\)-basis is \((u,v^q)\), as is seen by separating the
exponents in the \(pq\)-box over \(\kappa^{pq}\). Indeed
\(\kappa_*=\kappa^{pq}(u,v^q)\) and
\(\kappa_*^p=\kappa^{pq}(u^p)\).
Both fields are finitely generated over \(\kappa_*\).
For \(K\) adjoin the finitely many entries of the old
\(p\)-basis of constants and the given field generators.
For \(M\) start with the finitely generated \(K^q\kappa_*\)
and use \([K:K^q]<\infty\). On \(u\) both systems are constant.
On \(v^q\) the given bound persists by the substitution
of Proposition~\ref{mx:radial}. That proposition supplies
the second and third hypotheses of Lemma~\ref{mx:attain}
and its sequel for both fields.

Choose \(Q\) as in Lemma~\ref{mx:row} using \S\ref{fr:hahn}.
It was chosen by cardinality before any row, so it works for
both applications. Theorem~\ref{mx:disc} gives the two closed
fibres there. Coefficient extension preserves the equations,
the restrictions on norms, the finite coordinate presentations
and the two automorphisms witnessing the comparisons with the
original systems. Proposition~\ref{mx:discaction} applies anew
to every extended system. Applying an isometry to the
coefficients gives the same conclusions at an arbitrary conjugate
centre. At that centre any two systems agree up to an integral
change of variables with integral inverse by
\S\ref{mx:fibres}. Thus the closed fibre already obtained
applies to every such system. In particular the hypotheses on
the vertical span and closeness of the fixed tail persist on
replacing a model by an aligned triangularly equivalent one.
On the origin vertical disc the change and its inverse are
zero-constant integral substitutions, so they preserve every
norm and induce inverse substitutions after coefficient
reduction.
\end{proof}

\subsection{Independent coordinates over the smaller field}

In the next statement distinguish the two base fields by
\(J\subset J'\). For the unquotiented model these coincide.
In applying Theorem~\ref{mx:compare} it is \(J'\) that plays
the role there called \(J\).

\begin{theorem}[Independence before extending the base]\ResultNode{Independence before extending the base}\label{mx:independent}
Suppose \(J'/J\) is algebraic, \(J'\) spherically complete
and \(J\) has all positive real radii. Work in a large \(P\)
over the common field of Theorem~\ref{mx:fullclosed}.
Assume the Taylor comparison of Theorem~\ref{mx:compare}
over \(J'\) on the model field \(M\). Let \(H\) be the
closed fibre over \(K\) and suppose \(H=\mathcal E\eta\),
where \(\mathcal E\) is a contracting expansion on a subfield
of \(P\) containing \(J'\) and \(\eta(K)\), centred at
inclusion and fixing \(J\). Then the \(J\)-span of \(H(M)\)
contains \(m\) integral series \(Y_i\) satisfying
\[
              \|G(Y)\|=\max_I|G_I| \qquad(G\in P[Z]).
\]
The finite-span isometry over \(J'\) for \(H|_M\) is the same
as that for the closed fibre on \(M\).
\end{theorem}
\begin{proof}
The expansion \(\mathcal E\) fixes \(J'\) because every
polynomial over \(J\) splits over \(P\) and the formal series
ring over \(P\) is a domain. The comparison of
Proposition~\ref{mx:radial} applies to the two closed
systems. For each finite column \(h\) in \(M\), the norm of
\(cH(h)\) thus equals the one on the closed fibre on \(M\),
for all ambient rows \(c\). By Theorem~\ref{mx:compare}
every \(J'\)-orthonormal list in \(J'[\eta(M)]\) maps under
\(\mathcal E\) to a \(P\)-orthonormal list.

Take a maximal list \(u_1,\ldots,u_s\) of length at most
\(m\) in \(J[\eta(M)]\) integral with residues algebraically
independent over \(\widetilde J\). Independence persists over
\(\widetilde{J'}\) by algebraicity. Every finite list of distinct
monomials \(u^I\) is orthonormal over \(J'\) by reduction, so
the same monomials in \(\mathcal E(u)\) are orthonormal over
\(P\). In particular their generators are independent in the
reduction modulo norm below one over \(\widetilde P\).
This reduction of bounded series is a domain by multiplicativity
of the supremum norm.

Suppose \(s<m\). Then every integral element of
\(J'(\eta(M))\) has residue algebraic over
\(\widetilde J(\bar u)\). For the original ring this is
maximality. For fractions scale numerator and denominator
by one scalar of \(J\) making the denominator a unit in the
valuation ring. For the algebraic extension by \(J'\), divide
a relation by a maximal coefficient and reduce. A residue
relation for an integral element \(w\), with denominators
cleared, lifts to
\[
             |F(u,w)|<1,\qquad F\in J^\circ[U,T],
                        \qquad\overline F\ne0.
\]
It follows by contraction that the reduction of \(\mathcal E(w)\)
is algebraic over
\(\widetilde P(\overline{\mathcal E(u)})\) in the fraction
field of the reduced bounded series. The relation stays
nonzero by the independence just proved.

But \(Z_i\) are in the \(P\)-span of \(H(K)\), so
\(Z_i^q\) are in the span of finitely many \(H(h_l)\),
\(h_l\in M\), \(q=p^b\). Take a \(J'\)-orthonormal basis
\(w_a\) of the finite \(J'\)-span of \(\eta(h_l)\).
Then \(Z_i^q=\sum_a c_{ia}\mathcal E(w_a)\) with
\(|c_{ia}|\le1\) by the finite-span isometry. Reducing shows
that all the \(Z_i^q\) are algebraic over a field of
transcendence degree \(s\) over \(\widetilde P\), impossible
since their distinct monomials are orthonormal. Therefore
\(s=m\) and \(Y=\mathcal E(u)\) has the required properties.
\end{proof}

For the application to \S\ref{eq:building}, the substitution
of Lemma~\ref{gl:liftorigin} defines \(\mathcal E\) on the
actual Taylor field \(N\). It fixes \(J\) since the increments
of its \(p\)-basis vanish. Thus the independent series and
the homogeneity at every closed point are obtained for the
same expansion. For \S\ref{gl:origmodel}, the identity quotient
uses \(J'=J\), and Theorem~\ref{mx:compare} on that field
supplies the finite-span hypothesis of Theorem~\ref{mx:deck}.

\subsection{Recovering an original transformation}

The invariant map has a useful advantage after a change of
centre. Even if the new coefficient field is very large, the
ambiguity in lifting a quotient point is described entirely
over the original one.

\begin{proposition}[A single deck for all tests]\leavevmode\ResultNode{A single deck for all tests}\label{mx:samedeck}\ignorespaces
Suppose the original model over \(P_*\) admits a finite
invariant tower \(w_*\), of length \(r\) as in
Theorem~\ref{eq:astower}, whose open fibres are its blocks.
Use the original deck properties of Theorem~\ref{mx:deck}.
Write
\[
 \Theta(g)=\sum_I \xi(D_I g)H^I,\quad
 z=\xi(X),\quad w=\Theta(w_*)-\xi(w_*) ,
 \qquad g\in B_j(P_*),
\]
with the isometric embedding of bounded series from
Theorem~\ref{mx:compare}, restricted to base series.
After any complete extension of the new coefficient field,
if two open points \(a,a'\) satisfy \(w(a')=w(a)\), there
is a unique original deck \(D\) such that
\[
                  \Theta(g)(a')=\Theta(g\circ D)(a)
                            \qquad(g\in B_j(P_*)).
\]
These evaluations are also the evaluations of the full
Taylor expansions at \((a',0)\) and \((a,0)\), respectively.
\end{proposition}
\begin{proof}
The last assertion follows from the coefficient calculation
of Theorem~\ref{mx:compare}. For each deck put
\(\Gamma_D=\Theta(D)-z=H+\Theta(D-X)\). This tuple carries
open points to open points since \(\|D-X\|<1\). We have
\[
                 \Theta(g\circ D)=\Theta(g)\circ\Gamma_D .
\]
In fact expand \(g(X+d)\), \(d=D-X\), as the sum of
\((D_Ig)d^I\). This sum converges in supremum norm. To
identify the coefficients by polynomial truncation note that
terms from input degree \(q\) have at least \(q-l\) constant
factors in output degree \(l<q\). They are bounded by
\(\|g\|\|d\|^{q-l}\). Apply the isometric ring homomorphism
\(\Theta\) to the sum and use
\(\Theta(D_Ig)=D_I\Theta(g)\), the iterated binomial formula.
The same expansion for \(\Theta(g)\) gives the identity.

Every deck preserves \(w_*\) by the open point test.
Consequently each \(\Gamma_D\) preserves \(w\).
There are \(p^r\) original decks, by counting the block of
zero and using the free and transitive action on it. Their
images at \(a\) are distinct. Indeed for a nonzero difference
\(h\) of coordinate series of two decks, the constant of
\(\Theta(h)\) has norm \(\|h\|\), whereas the remaining terms
at \(a\) sum to an element of norm at most \(|a|\|h\|\).
By Theorem~\ref{eq:astower} the new fibre has at most
\(p^r\) points, as one sees over a completed algebraic
closure. Thus \(a'=\Gamma_D(a)\) for exactly one \(D\).
This gives the asserted equalities. Conversely their
coordinate instances give the displayed point identity.
\end{proof}
\sectionbreakifneeded
\section{From countable fibres to an action on relations}\label{gl:hulls}

At a lower level the embedding ball has a base and a fibre.
There are two different statements about its fibre that we will
use. An open point gives a strict bound on the displacement of
an integral series. A closed point gives the same bound only
after passing to a norm preserving comparison. This section
establishes the countability step in \cite[\S\S8.5--8.8]{LU}.
We give the hypotheses locally so one can apply the argument
to a subalgebra of invariants as well as to the original ring.

\subsection{The two series algebras}

Write \(B_d(P)\) for the bounded formal series in \(d\)
variables with coefficient supremum norm. They form a complete
normed algebra, since a uniformly Cauchy sequence has uniformly
bounded coefficients and converges uniformly to their respective
limits. The restricted series \(P\langle Z\rangle\) form the
closed subalgebra whose coefficients tend to zero. Only the
restricted algebra admits evaluation on the whole closed polydisc.

Work over a perfect subfield \(P_0\) of a spherically complete
algebraically closed field \(P\) of characteristic \(p\), with
\(|P_0^\times|=\mathbb R_{>0}\).
Fix fields and a closed algebra
\[
 P_0\subset J\subset A=\overline{J[L]}\subset N\subset P,
                    \qquad L=\eta(K),
\]
where \(J\) is spherically complete, \(N\) closed and
\(\#\widetilde P>\max(\#N,\aleph_0)\).
For each small coefficient set in \(P\) of cardinal at most
\(\max(\#N,\aleph_0)\), there are uncountably many simultaneous
Gauss units over the field it generates with \(P_0\).
Indeed the latter field and its residue field have at most that
cardinality. Adjoining a countable transcendence basis and taking
an algebraic extension would still leave that bound. Lift
independent residues and apply the polynomial reduction test.

Suppose \(J,N\) have orthonormal \(p\)-bases of units of lengths
\(j,d\), respectively. Write \(u\) for the former. Orthogonality
here refers to all the monomials of individual degrees below
\(p\) over the field of powers. Let
\(\theta:J\to O=B_j(P)\) and \(\tau:N\to B_d(P)\)
be their Taylor maps, using additive increments. They are
isometric by \eqref{gl:taylorloss}. Suppose the tuple
\(s=\tau(u)-u\) induces an isometric substitution
\(\sigma:O\to B_d(P)\) and maps the open unit polydisc onto
the open base polydisc. By basis uniqueness
\(\tau|_J=\sigma\theta\).

\begin{proposition}[The closed algebra with its actions]\ResultNode{The closed algebra with its actions}\label{gl:hullring}
Put \(\mathcal R=\overline{\sigma(O)\tau(L)}\), where the
expression inside the closure denotes the span of products.
Then \(\tau(A)\subseteq\mathcal R\). Suppose integral
\(J\)-orthonormal rows \(m_i\in A\) satisfy the unit ball test
\[
  \left\|\sum_i\sigma(c_i)\tau(m_i)\right\|\le1
        \quad\Longrightarrow\quad \max_i\|c_i\|\le1
                           \qquad(c_i\in O).
\]
The norm on such sums is exactly \(\max_i\|c_i\|\).

Let \(g\) be an isometric automorphism of \(P\) and
\(\alpha,\beta\) integral formal substitutions in the total
and base variables with zero constants and unit linear determinants.
If \(f\mapsto(g_*f)(\alpha)\) fixes \(\tau(L)\) pointwise and
acts on \(\sigma(O)\) by \(c\mapsto(g_*c)(\beta)\) through
\(\sigma\), it induces an isometric automorphism of \(\mathcal R\).
Here \(g_*\) acts on coefficients.
\end{proposition}
\begin{proof}
Products of finite sums are again of the indicated form and the
Taylor comparison on \(J\) includes the image of \(J[L]\).
Take closures. For the norm identity the upper bound follows
from isometry and integrality. If it were strict, scale the sum
by a constant of \(P\) putting its norm at most one but one of
the coefficient norms above one. This works also when the sum
vanishes. Each indicated substitution has integral inverse by
solving successively in each degree with its integral inverse
linear matrix. Substitution and its inverse are contractive,
hence isometries. On the dense ring the image contains both
sets of generators by surjectivity on the base. Passing to
closures gives the assertion without requiring \(g(N)=N\).
\end{proof}

By a flag frame we use here a finite column \(x=A_F\eta(h)\)
of integral elements orthonormal over \(J\), with \(h_0=1\),
\(x_0=1\), \(A_F\) lower triangular over \(J\) and invertible
with diagonal in \(P_0\). Its affinoid generation property says
each \(f\in A\) is a restricted series in \(x\) over \(J\)
with all coefficient norms at most \(|f|\).
For such a frame and every induced action above, the image of
\(\tau(A^\circ)\) can be approximated to arbitrary positive error
by finite sums \(\sum\sigma(c_i)\tau(m_i)\) with integral
\(c_i\) and \(m_i\in A^\circ\). Indeed approximate first to
error below one by the defining dense algebra. Choose an
orthonormal basis of the finite \(J\)-span of the participating
elements of \(L\) as in Theorem~\ref{gl:boxexact}. Rewrite the
coefficients by \(\theta\). The norm identity bounds all the
new coefficients by one.

\subsection{Two factorizations of a point}

Call \(y:A\to P\) good if it is a contractive unital ring map
uniformly near the inclusion on each of \(J,L\), in the sense of
\(\delta<1\) of Theorem~\ref{gl:evaluate}. The restrictions are
isometries. The following argument works over any subfield of
\(P_0\) that must remain fixed.

\begin{lemma}[Fixing the coefficient field]\ResultNode{Fixing the coefficient field}\label{gl:good}
Each good point has the same reduction on \(A^\circ\) as a
good point fixing \(J\).
\end{lemma}
\begin{proof}
Lift the vector \(y(u)-u\) by \(s\) to an open tuple \(a\).
The embedding \(\phi=\operatorname{ev}_a\tau\) has relative
displacement at most \(|a|<1\) on \(N\). It agrees with \(y\)
on \(J\) since they agree on \(u\) and the distance on \(J\)
is at most its own \(p\)-th power by the orthonormal expansion.
It fixes \(P_0\) by applying the same uniform bound to successive
roots. Apply Proposition~\ref{fr:lead} to extend \(\phi\) to an
automorphism \(\rho\) of \(P\) preserving every leading term.
Then \(\psi=\rho^{-1}y\) fixes \(J\) and agrees in reduction with
\(y\). Its displacement on \(L\) is bounded by the larger of
the original bound there and \(|a|\), by comparing \(y\) with
\(\phi\) before applying \(\rho^{-1}\).
\end{proof}

We spell out the conditions on a fibre presentation
\(H:K\to P\langle Z\rangle\) with \(H(h)(0)=\eta(h)\).
They separate the role of homogeneity from the number of components.
For a finite list \(h_l\in K\) set
\(N_h(c)=\|\sum_l c_l H(h_l)\|\), \(c_l\in P\).
Assume the following.
\begin{enumerate}
\item Each closed tuple \(z\) gives an isometric automorphism
\(\alpha_z\) of \(P\) with \(\alpha_z\eta(h)=H(h)(z)\).
It preserves every \(N_h\) on coefficient rows. So does every
isometric automorphism fixing \(L\). All these automorphisms are
taken over the fixed ground.
\item Every good \(\psi\) fixing \(J\) has
\(\psi\eta(h)=\vartheta(H(h)(w))\) for a closed tuple \(w\)
and an isometric automorphism \(\vartheta\) fixing \(J\).
\item For the same points there is a second factorization
\(\psi\eta(h)=\gamma(H(h)(z))\) with \(z\) open and
\(\gamma\) a leading-term preserving automorphism. The maps
\(\gamma\eta\) can be chosen from a single countable list.
\item The restriction of \(\tau\) to the fibre is given by an
integral formal substitution with zero constant term annihilating
\(s\) and sending \(\tau\eta(h)\) to \(H(h)\).
\end{enumerate}

\begin{theorem}[Countably many frame residues]\ResultNode{Countably many frame residues}\label{gl:count}
Under these hypotheses the reductions of \(y(x)\), for all good
points \(y\), form a countable set.
\end{theorem}
\begin{proof}
Use Lemma~\ref{gl:good}. For the two factorizations, the composite
\[
                 b=(\vartheta\alpha_w)^{-1}\gamma\alpha_z
\]
fixes \(L\). The first property holds for inverses as well.
Consequently for \(c\) over \(J\),
\[
 N_h(\gamma^{-1}c)
     =N_h(\alpha_z b^{-1}\alpha_w^{-1}\vartheta^{-1}c)
     =N_h(c).
\]
The last property of the fibre presentation implies \(N_h(c)\le1\)
for any row \(c\) of \(A_F\). Indeed the substituted Taylor map
fixes \(J\) by the comparison with \(\theta\) and is contractive
on that integral frame entry. Hence
\(\sum_l\gamma^{-1}(c_l)H(h_l)\) has norm at most one.
Its value at the open point \(z\) differs from its value at zero
by less than one. Applying \(\gamma\) gives
\[
       \left|\psi(x_i)-\sum_l (A_F)_{il}\gamma\eta(h_l)\right|<1
\]
for every row at once. This is a fixed countable list of possible
centres. In particular no bound on the number of choices of
\(\vartheta\) is needed.
\end{proof}

\subsection{The consequence for a closed arc}

\begin{lemma}[A small residue image]\ResultNode{A small residue image}\label{gl:polyarcs}
Let \(P\) be complete with uncountable residue field. Suppose a
finite tuple of integral restricted series \(f\) on a closed unit
polydisc takes values in a countable union of open balls of
radius one. Then \(\|f-f(0)\|<1\).
\end{lemma}
\begin{proof}
Discard empty intersections with the image. The remaining centres
are integral, so the reductions of the values form a countable set.
Reduction gives a polynomial map, since only finitely many terms
have norm one. Its domain is the entire residue affine space by
lifting coordinates separately. A nonconstant coordinate would
give a nonconstant polynomial on a line parallel to some axis.
Indeed specialize the other variables so the leading coefficient
does not vanish, possible by infinitude of the field. Finite
fibres on that line contradict countability, even in the purely
inseparable case. The reduced polynomials are therefore constant.
Restrictedness gives one strict coefficient bound for the finite
tuple by discarding all terms smaller than \(1/2\) first.
\end{proof}

In particular, let \(A\to P\langle T\rangle\) be a contraction
uniformly near the inclusion on \(J,L\) for the Gauss norm.
Every evaluation is good. Under the conclusion of
Theorem~\ref{gl:count}, Lemma~\ref{gl:polyarcs} applies to the
images of the frame entries. If the arc starts at the inclusion
these entries retain their original reductions. The same argument
works in any finite number of variables.

\begin{theorem}[Arcs on an integral subring]\ResultNode{Arcs on an integral subring}\label{gl:nullarc}
Assume that the reductions of the frame at good points are
countable. Let \(C\) be a closed subring of \(A\) containing \(L\)
and admitting a map \(\iota:J\to C\) with
\(|\iota(a)-a|\le b|a|\) for a fixed \(b<1\).
Suppose each \(x_i\) satisfies a monic equation over \(C^\circ\).
For any contractive arc \(\phi:C\to P\langle T\rangle\) starting
at the inclusion, uniformly near the inclusion on \(\iota(J),L\),
one has
\[
             \|\phi(f)-f\|<1 \quad(f\in C^\circ).
\]
\end{theorem}
\begin{proof}
Let the monic degrees be \(d_i\). Every \(g\in A\) has the form
\[
         g=\sum_{I_i<d_i} b_I x^I,\qquad
           b_I\in C,\quad |b_I|\le |g| .
\]
Indeed fix \(b<r<1\). Truncate its frame expansion with error
at most \(r|g|\), and transport the retained coefficients by
\(\iota\). The total error is still at most \(r|g|\), and division
by the monic equations preserves the bound on the coefficients.
Repeat on the error. The resulting vectors in the fixed finite
box sum in \(C\), proving the assertion.

Fix an integral parameter. Evaluation gives a contraction
\(z:C\to P\). The finite representation gives \(A=C[x]\)
integral over \(C\), so there is a prime over \(\ker z\)
by lying over \cite[Tag \stacks{00GQ}]{Stacks}. The fraction
field of the quotient is algebraic over that of \(C/\ker z\).
Extend its embedding to \(P\) by algebraic closedness.
This gives \(y:A\to P\). The monic equations force
\(|y(x_i)|\le1\) by dominance of a putative larger leading
power. The representation with bounds now makes \(y\) contractive.
It is good since \(L\subset C\) and comparison via \(\iota(a)\)
on \(J\) costs at most the maximum of \(b\) and the bound on
\(\iota(J)\).

For integral \(f\in C\) choose its integral restricted expansion
over \(J\) in the frame. The residue of \(z(f)\) is the value
of the reduced polynomial on \(\overline{y(x)}\), since \(y\)
preserves residues on \(J\). The possible values are countable,
independently of the choices of extension. Lemma~\ref{gl:polyarcs}
applied to \(\phi(f)\) finishes the proof.
\end{proof}

\subsection{Which relations carry the action?}

Put \(\kappa=\widetilde J\), \(S=\kappa[X_0,\ldots,X_{m-1}]\)
and \(I=\ker(S\to\widetilde P,\ X\mapsto\bar x)\).
The norm bound in the affinoid expansion gives
\(\widetilde A=\kappa[\bar x]\).
Moreover \(I\) is precisely the reduction of the integral part
of the kernel of \(J\langle X\rangle\to A\).
Indeed any such kernel element reduces to a polynomial vanishing
on \(\bar x\). Conversely lift a member of \(I\) to an integral
polynomial \(G\). Its value at \(x\) has norm below one. Subtract
a restricted expansion of that value with the same strict bound.
This gives a relation with the prescribed reduction.

This identification also applies to a presentation made with a
second, nearby copy of the coefficients as in \cite[\S7.7]{F}.
Precisely, suppose its auxiliary variables are specialized to zero,
the resulting restricted relations include \(X_0-1\), and the
variable lists are reconstructed from \(A_F^{-1}X\) and the
specified linear combinations of this list. Let the coefficients
come from a trivially valued field \(D\) with finite \(p\)-basis.
Assume their specialized series, evaluated at \(x\), are uniformly
within one of the original embedding and match it on that basis.
Then all those coefficients agree with the original ones. In the
\(q\)-box the raised coefficients differ by at most \(d^q\) for
one \(d<1\), and all basis monomials have norm one. Let \(q\)
increase. The reconstructed lists at \(x\) are the original ones,
so all defining relations vanish. If the presentation contains
every restricted series vanishing there, its ideal is exactly the
kernel just computed. Thus its reduced relations cut off in degree
\(M\) are \(I_{\le M}\). They generate \(I\) whenever the frame
expresses every integral polynomial of value below one, modulo
terms with small coefficients, by integral multiples of such
polynomials of degree at most \(M\). This follows simply by
reducing those expressions.

A space of relations is called \emph{wound} here if every lower
unitriangular polynomial matrix over \(\kappa^{\rm sep}[t]\),
equal to the identity at zero and preserving the extended span
of the relations by substitution, is constant. The definition
in \cite[Def.~8.3]{LU} only asks for a polynomial curve. A
group law on that curve would be an additional assertion.

\begin{lemma}[Weights and pivots]\ResultNode{Weights and pivots}\label{gl:pivots}
For positive weights with a multiplicative tie order,
\(X_i\mapsto X_i+G_i\) with every term of \(G_i\) of smaller
weight than \(X_i\) is an automorphism. It preserves leading
forms, initial ideals and the pivots of finite subspaces.
It carries a Gr\"obner basis to a Gr\"obner basis of the
transformed ideal. With additive corrections it transports
Frobenius elimination with its entire sequence of pivots.
\end{lemma}
\begin{proof}
Each correction uses only variables of smaller weight. Inverting
in order of increasing weights therefore gives substitutions of
the same kind. Each term taking a correction at least once has
strictly smaller weight. Thus leading forms and coefficients are
unchanged. Apply this to every element of an ideal and to a
generating set of its initial ideal. On a finite subspace order
columns by decreasing monomial, cutting off at the maximum weight
of a basis. Only finitely many columns occur by positivity.
Transformed monic echelon rows still have the same pivots.
Eliminating entries at later pivots is a unit upper triangular
row operation. For corrections that are sums of scalar multiples
of \(p\)-powers of variables, substitution and its inverse preserve
additive polynomials. Substitution carries the cancellation
\(f-cg^{p^a}\) to that same cancellation on the images, preserving
termination and all leading monomials. Additivity is a polynomial
identity here. Testing only on \(\mathbb F_p\) would admit
\(X^{p+1}-X^2\) because it vanishes on that field.
\end{proof}

\begin{proposition}[Two coefficient maps]\ResultNode{Two coefficient maps}\label{gl:twoflags}
Let \(I\subset B\subset S\) with \(B\) a \(\kappa\)-subalgebra
and all variables integral over \(B\). For arbitrarily large
\(N\ge1\) one can choose representatives \(y_i\in B_{\le N}\)
giving a basis of its image modulo \(I\), ordered by increasing
monic pivots \(X^{a_i}\) of weights
\(w(a)=\sum_l a_l(N+1)^l\). They generate \(B/I\) as an algebra
and their relation ideal is generated in some bounded degree.

Use subscripts \(1,2\) for two scalar maps \(\kappa\to D\) into
any commutative ring. Let \(g\) be lower triangular over \(D\).
If substitution by \(gX\) takes \(I_2\) into \(I_1\) and
\(f_i=(y_i)_2(gX)\in B_1\), then
\[
        f_i\equiv\sum_j M_{ij}(y_j)_1\pmod{I_1},\qquad
        M_{ij}=0\ (j>i),\quad M_{ii}=\prod_l g_{ll}^{a_{il}} .
\]
The entries are fixed finite linear functionals of the coefficients
of \(f_i\), extended by the first map. At any prescribed cutoff
on total degree the substitution \(Y\mapsto MY\) takes the second
space of relations into the first.
\end{proposition}
\begin{proof}
Monic equations make \(S\) finite over \(B\), so Artin--Tate
\cite[Tag \stacks{00IS}]{Stacks} applies over the Noetherian
field \(\kappa\). Choose \(N\) large enough to include generators.
First take the monomials of degree at most \(N\) in increasing
weight in \(S/I\), retaining each new independent class. The
weights are distinct by base expansion. Intersect the resulting
flag with the image of \(B_{\le N}\). At each jump normalize
the last occupied coordinate to one and lift in the retained
monomials. This lift lies in \(B\) since \(I\subset B\).
In particular a pivot is independent modulo \(I\) of all lower
weight monomials in range, and every strict cutoff on the
subspace is spanned by strictly earlier rows. The relation
ideal is finitely generated by
\cite[Lemma 10.31.1, \stacks{00FM}]{Stacks}.

Extend the coordinate functionals of this basis to all of
\(S_{\le N}\) and set them zero on the remaining monomials.
Both scalar extensions preserve intersections and kernels
by exactness over a field. In particular the same strict
cutoff statement holds over \(D\). On substituting \(gX\),
only the diagonal choices on the pivot can contribute to
its weight. Subtract the claimed diagonal times \((y_i)_1\).
The result belongs to \(B_1\) with strictly smaller weight,
proving the matrix formula. The relations of bounded degree
are the kernel of evaluation on the finite space of polynomials
of that degree or less. Apply the ideal condition, the matrix
formula and the fact that a linear substitution does not raise
degree. This proves the last assertion even for singular \(g\)
and nonreduced \(D\).
\end{proof}

For instance take \(I=(X_0^2), B=S=\mathbb F_p(v)[X_0,X_1]\).
With \(N=1\) use \(1,X_0,X_1+vX_0\). Take coefficient maps
\(v\mapsto v,v+\epsilon\) in
\(\mathbb F_p(v)[\epsilon]/(\epsilon^2)\). The second is defined
since every nonzero denominator remains a unit. For
\(g=\operatorname{diag}(1,\epsilon)\) the final row is
\(\epsilon(X_1+vX_0)+(v+\epsilon-\epsilon v)X_0\), retaining
the infinitesimal change.

\begin{corollary}[Persistence of a nonconstant curve]\ResultNode{Persistence of a nonconstant curve}\label{gl:unwound}
If a generating set of the frame ideal \(I\) is unwound, then
for \(B=S\) every such echelon basis with \(N\ge1\) has unwound
bounded relations at every relation cutoff. Under the assumptions
of Theorem~\ref{gl:count} one may use the whole algebra \(A\)
as the subring of Theorem~\ref{gl:nullarc}, simultaneously with
the integral approximation of all induced actions in
Proposition~\ref{gl:hullring}.
\end{corollary}
\begin{proof}
A witnessing matrix preserves the generated ideal after extending
scalars. Apply Proposition~\ref{gl:twoflags} with both maps the
same. The resulting matrix is unitriangular and starts at the
identity by independence. If constant it fixes every variable
class since \(N\ge1\). No nonzero homogeneous linear form lies
in \(I\), by lifting its coefficients and using orthonormality
of \(x\). This independence persists over the polynomial ring
of the separable closure. Thus the original matrix would be
the identity. For the final assertion take \(\iota\) to be the
inclusion, the monic equations \(T-x_i\), and use the actual
whole-ring approximations following Proposition~\ref{gl:hullring}.
Every residual polynomial has an integral lift evaluating in
\(A\), so the corresponding polynomial subalgebra is all of \(S\).
\end{proof}
\clearpage
\section{Polynomial families from an additive action}\label{eq:arcs}

The action used to construct the flow may initially exist
only over a residue field. Even after lifting it to restricted
series, its coefficients can belong to a much larger field
than the one to be uniformized. We first give the test that
allows us to discard that field. The two points at which
uniformity enters are distinct. On a chosen basis only finitely
many coefficients require approximation. To find a suitable
basis we first need one strict relative error on the entire
field. These are the analytic steps of \cite[\S8.8]{LU} and
their reconstruction.

Let \(K\) be nontrivially valued, thick of finite absolute
\(p\)-degree, \(p>0\). Use an isometry \(\eta:K\to P\) as in
\S\ref{gl:virtual}, with \(P\) algebraically closed, spherically
complete, with all real radii and uncountable residue field.
Write \(L=\eta(K)\). One may take the perfect field of constants
to be the prime field throughout. The role of an imperfect
ground of \(K\) is in the construction of the initial model.
Here the positive coefficients need not kill it.

An arc of radius \(\Lambda>0\) is a ring map
\(\varphi:K\to P[[T]]\) with constant term \(\eta\), restricted
at \(\Lambda\) on every element and satisfying
\[
               |\varphi_m g|\Lambda^m<|g|
                \qquad (g\ne0,\ m>0).
\]
Write \(Q_b\) for evaluation at \(b\), \(|b|\le\Lambda\).
Every \(Q_b\) is isometric, since the strict inequalities and
decay give strict dominance on each nonzero input. Call two
such isometries close when their distance \(\delta\) of
\S\ref{gl:virtual} is below one. We require the following.
\begin{enumerate}
\item Some \(Q_b\) is not close to \(\eta\).
\item For a Gauss pair \(b,b'\) over \(L\), of radii
\(\Lambda,\Lambda\), there is an isometric automorphism \(h\)
of \(P\) with \(h\eta=Q_b\) and
\[
                \delta(Q_{b+b'},h Q_{h^{-1}b'})<1.
\]
\end{enumerate}
Here the Gauss property means that the norm of every polynomial
over \(L\) evaluated at the pair equals the weighted coefficient
maximum. This also holds for restricted series over \(L\), by
truncating to a tail of norm strictly below that maximum.

\subsection{Approximation and iteration}

\begin{lemma}[A finite test]\ResultNode{A finite test}\label{eq:finitetest}
Let \(\varphi,\psi:K\to P[[T]]\) be ring maps with constant
term \(\eta\) and \(\|\varphi(g)\|_\Lambda\le |g|\).
On a nonempty \(p\)-basis \(t\) suppose
\(\|\psi(t_i)-\varphi(t_i)\|_\Lambda\le b_i|t_i|\).
Write
\[
 R_i=|t_i|\,\|\partial_i^t\|,\qquad
 R=\max_i R_i,\qquad B=\max_i R_i b_i .
\]
If \(RB^{p-1}\le1\), then
\(\|\psi(g)-\varphi(g)\|_\Lambda\le B|g|\) for all \(g\).
This is the least uniform bound when radii may vary.
Under strict inequality, restriction on all \(\varphi(g)\)
and on the \(\psi(t_i)\) implies restriction on all
\(\psi(g)\). In particular one may use \(R_i=R=C_t^{1/(p-1)}\)
as upper estimates, where \(C_t\) is the box constant.
\end{lemma}
\begin{proof}
In the notation of Theorem~\ref{gl:jac}, taking \(t_i\) last
and also using the one variable case gives
\[
 R_i=\frac{|t_i|}{\operatorname{dist}(t_i,K^p(t_j:j\ne i))},
 \qquad 1\le R\le C_t^{1/(p-1)}\le\prod_i R_i .
\]
Use absolute Taylor operators \(D^t_\alpha\) as in
\cite[Proposition 6.3 and Corollary 6.5(i)]{eqAbad}.
In particular for any map \(\chi\) with the given constant,
putting \(U=\psi(t)-\chi(t)\) gives
\[
            \psi(g)=\sum_\beta\chi(D^t_\beta g) U^\beta .
\]
Indeed modulo \(T^q\), \(q=p^e\), agreement on \(t\) suffices
by the individual exponent box of side \(q\) over \(K^q\).
This also disposes of the empty basis and \(B=0\). Translation
from the constant map in just \(t_i\) by \(t_iT\) at radius
\(b_i>0\) proves optimality in degree one.

Assume \(RB^{p-1}<1\). Take \(c>1\) arbitrarily close to one
with \(Rc^pB^{p-1}<1\). By successive translations in
Theorem~\ref{gl:jac} choose \(z\) with
\(C_z^{p/(p-1)}\le c\). Then
\[
              |D^z_\alpha g|\,|z^\alpha|\le c^{|\alpha|}|g|.
\]
Indeed extract the coefficient in the least \(q=p^a\) box
containing \(\alpha\). Apply Corollary~\ref{eq:fpow} to
its terms, using integral binomial coefficients and
\(q\le p|\alpha|\) for positive order.

Start at \(\chi=\varphi\). Given a contractive \(\chi\) with
\(\max_i\|\partial_i^t\|\|U_i\|_\Lambda\le B'\le B\), set
\[
 X_j=\sum_{0<|\beta|<p}\chi(D^t_\beta z_j)U^\beta,\qquad
 \chi'(g)=\sum_\alpha\chi(D^z_\alpha g)X^\alpha .
\]
The terms of degree \(l\) in \(X_j\) cost at most
\((B')^l|z_j|\), since \(D^t_\beta=\partial^\beta/\beta!\)
in these orders. Thus \(\chi'\) is contractive with change
at most \(cB'|g|\). In independent variables \(U\), the
full inner translation gives exactly translation in \(t\)
by uniqueness on \(z\). Thus on \(t_i\) the residual error
starts in total degree \(p\). At degree \(l\ge p\) each
contribution costs at most \(c^{|\alpha|}(B')^l|t_i|\),
with \(|\alpha|\le l\). Consequently the next bound is
\(R(cB')^p\), and the order in \(T\) of the errors increases
at least by a factor of \(p\).

These bounds tend to zero under iteration. The maps converge
coefficientwise by eventual equality with \(\psi\) on every
box. Their distance to the initial map is at most \(cB\),
so let \(c\downarrow1\). For fixed \(c\) the iterates preserve
restriction under the stated hypotheses by the geometric bound
\((cB')^{|\alpha|}|g|\) on the outer terms. Uniform convergence
gives restriction for \(\psi\). At equality shrink \(\Lambda\)
by a factor \(a<1\), gaining that factor on every increment,
then let \(a\uparrow1\) coefficientwise.
\end{proof}

The role of strictness and the precise dependence on the basis
are examined further in \S\ref{eq:digits}.

\begin{theorem}[Approximation by the original field]\ResultNode{Approximation by the original field}\label{eq:nearaction}
Suppose an arc satisfies the two requirements above and there
is \(b<1\) such that for all \(g\in K,\ m>0\) one can choose
\(y\in L\) with
\[
                   |\varphi_m g-y|\Lambda^m\le b|g|.
\]
Then \(K\) has the polynomial family of \ref{eq:pff} at
\(\Lambda\).
\end{theorem}
\begin{proof}
Increase \(b\) into \((0,1)\) if needed. Choose \(b<s<1\),
then a basis \(z\) with \(C_z b\le s,\ C_zs^p<s\) by
Theorem~\ref{gl:jac} and successive translations. Applied to
each \(z_i\), only finitely many coefficients require a nonzero
choice. Prescribe for \(\theta(z_i)\) the resulting polynomial
over \(K\) using \(\eta^{-1}\) and keeping the identity constant
term. These prescriptions give a unique homomorphism
\(K\to K[[T]]\) by the same Taylor formula, with constant
map the identity and increments the prescribed positive parts.
Lemma~\ref{eq:finitetest} for \(\psi=\eta_*\theta\) gives
restriction and uniform error \(s\), so the strict coefficient
bounds persist. If the bounds persisted at any larger radius
\(\Lambda_1\), every \(Q_b\) would have distance at most
\(\max(s,\Lambda/\Lambda_1)<1\) from \(\eta\), contradicting
the first requirement.

Use the Gauss pair, denoting it now by \(u,v\), and let \(c<1\)
bound the group error there. Write \(D_m=\theta_m\).
Replacing the arc by \(\psi\) in both evaluations costs at
most \(s|g|\). On the second side
\[
       h(\psi(g)(h^{-1}v))=\sum_j Q_u(D_j g)v^j
\]
since \(h\eta=Q_u\). Replacing \(Q_u\) there by evaluation of
\(\psi\) at \(u\) costs at most \(s|g|\) again, using
\(|D_jg|\Lambda^j\le |g|\). Thus the series over \(L\) with
coefficients
\[
      \eta\left(D_iD_jg-\binom{i+j}{i}D_{i+j}g\right)
\]
has norm on evaluation at most \(\max(s,c)|g|\). It is restricted.
The iterated terms have weighted norms at most
\(|D_jg|\Lambda^j\), tending to zero in \(j\), and for bounded \(j\)
use decay in \(i\). The other terms decay in total degree.
The Gauss test now gives the required bound on every coefficient.
\end{proof}

\subsection{Uniformity over the automorphisms}

Call a set small when its cardinality is strictly less than that
of the residue field of \(P\).

\begin{lemma}[One strict constant]\ResultNode{One strict constant}\label{eq:uniformarc}
Let \(L\subseteq F\subset P\) and suppose the union of \(F\)
and all coefficients of the arc is small. If for every isometric
automorphism \(h\) over \(F\) there is \(c_h<1\) such that
\[
                \|h_*\varphi(g)-\varphi(g)\|_\Lambda\le c_h|g|
                       \qquad(g\in K),
\]
one \(c<1\) works simultaneously for all these \(h\).
\end{lemma}
\begin{proof}
For each \(0<b<1\), choose \(s,z\) as in the preceding proof.
If the displacements on the finitely many coefficients of the
\(\varphi(z_i)\) with weighted norm above \(b|z_i|\) are at most
this bound, the same holds on all their coefficients. The finite
test gives the uniform bound \(s\) on the field.

Suppose no common constant works and take a sequence \(h_n\)
violating bounds tending to one. Let \(D\) be the field generated
by the small union. For each polynomial in two copies of the
elements of \(D\) take the ultralimit of its norms on the
diagonal copy and the copy under \(h_n\), along a free ultrafilter
on \(\mathbb N\). All these norms are bounded by the coefficient
and argument bounds. This gives a multiplicative seminorm since
the product and strong triangle identities pass to limits.
Divide by its kernel and take fractions. The result is a small
valued field with two isometric copies of \(D\) agreeing on \(F\).
By Proposition~\ref{eq:reserve} embed it in \(P\) over the first
copy and extend the second embedding of \(D\) to an automorphism
\(h\) of \(P\).
For fixed \(b\), all sufficiently late \(h_n\) violate the finite
test at one of the chosen coefficients. One such coefficient
witnesses violation on an ultrafilter member, so its weighted
displacement under \(h\) is at least \(b|z_i|\). Taking
\(b>c_h\) is impossible.
\end{proof}

\begin{lemma}[Approximation by perfect elements]\ResultNode{Approximation by perfect elements}\label{eq:perfectarc}
If \(|h u-u|\le r\) for all isometric automorphisms of \(P\)
over a subfield \(F\), then \(\operatorname{dist}(u,F^{\rm perf})\le r\).
\end{lemma}
\begin{proof}
Let \(H\) be the closure of \(F^{\rm perf}\), complete and
perfect, and \(B\) its algebraic closure in \(P\).
If \(d=\operatorname{dist}(u,B)>r\), translation by an element
of \(H\) of norm strictly between \(r\) and \(d\) preserves
all distances to \(B\), hence defines an isometric automorphism
of \(B(u)\). Such an element exists when \(H\) is nontrivially
valued, by perfectness. If \(H\) is trivially valued then so
is \(B\). Choose \(b\in B\) nearest to \(u\), possible since
at most one point gives distance below one, and use
\(u\mapsto b+v(u-b)\) for \(v\in B\setminus\{0,1\}\).
This preserves distances by minimality at \(b\) and moves \(u\)
by \(d\). In either case the self-isometry extends to \(P\)
by the proof of Lemma~\ref{fr:large}, matching the two identical
ambient residue transcendence bases even for a large domain.
This contradicts the hypothesis.

If now \(D=\operatorname{dist}(u,H)>r\), take \(b\in B\)
with \(|u-b|<D\). All its conjugates over \(H\) lie within
\(<D\) of \(u\), since their permutations in a normal closure
are isometric and extend by that same argument. Apply the
elementary symmetric function calculation in
Lemma~\ref{eq:prepare} with \(H,u,D\) in place of \(E,U,d\).
It gives \(|u^q-a|<D^q\) for some \(p\)-power \(q\) and
\(a\in H\), contrary to perfectness and the definition of \(D\).
\end{proof}

The distinction between infimum and minimum in this form of the
Ax approximation argument is essential. See Khanduja's example
as given by Kuhlmann \cite[Example 3.12 and pp.~11--12]{eqDefect}.
Over the perfect closure of \(\mathbb F_p((t))\) the Hahn
element \(\sum_{i>0}t^{-1/p^i}\) satisfies \(x^p-x=t^{-1}\).
Its conjugates differ by elements of the prime field. Each
approximant in the ground misses some negative exponent, so
the distance exceeds one, though the infimum is one by truncation.

\begin{theorem}[Frobenius tensor estimate]\leavevmode\ResultNode{Frobenius tensor estimate}\label{eq:tensor}\ignorespaces
Let \(F\subset N\subset P\), \([F:F^p]=p^n\).
Suppose a contractive homomorphism
\[
 T:N\longrightarrow P[X_1,\ldots,X_n]/(X_i^p)_i
\]
has constant term the inclusion. For each \(\delta>1\)
require each \(X_i\) to be a finite sum of \(aT(h)\),
\(h\in F,\ |a||h|\le\delta\). In particular this holds
on truncating any contractive series homomorphism restricting
to the virtual coordinates on \(F\), by Theorem~\ref{gl:boxexact}.
Additional variables may first be set to zero.
For \(q=p^a\), finite lists \(x_i\in F,\ y_i\in N^q\), and
\(c>1\), put \(z=\sum x_i y_i\).
There exist \(e_j\in N^q,\ a_{ij}\in F^q\) with
\[
   |x_i|\left|y_i-\sum_j a_{ij}e_j\right|\le c|z|,\qquad
             |e_j|\left|\sum_i x_i a_{ij}\right|\le c|z|.
\]
In particular the multiplication map
\(F\otimes_{F^q}N^q\to N\) is an isometry for the projective
tensor norm.
\end{theorem}
\begin{proof}
The projective seminorm is the infimum of maximum term
costs. For real-valued seminorms Ben Yaacov
\cite[Definition 6 and Lemma 7(ii), p.~2]{eqBen} allows
restriction to presentations of minimal length. The two
lists in such a presentation are independent, so extracting
coordinates on one side places the other list in any subspace
supporting the tensor there. Thus embedding either factor
preserves the seminorm. A bound on coordinate functionals
of a finite list persists for tensor coefficients by restricting
to its span and applying the functionals to each presentation.

The map \(F\otimes_{F^p}P\to P[X]/(X_i^p)_i\) induced
by \(T\) is contractive since \(T\) fixes \(N^p\).
It is onto by hypothesis and bijective by dimension.
The inverse costs at most \(\delta^{n(p-1)}\) by multiplying
the expressions for the \(X_i\). Thus it is an isometry.
Restricting to \(N^p\) gives multiplication followed by
\(T\), an isometry by its constant term. Consequently
multiplication embeds \(F\otimes_{F^p}N^p\) isometrically.

Induct on the power \(q\). Frobenius transports the assertion
at \(q\) to \(F^p\otimes_{F^{pq}}N^{pq}\to N^p\), since
it raises every cost to \(p\). Tensor with \(F\) over
\(F^p\), then use the assertion at \(p\). The identification
with \(F\otimes_{F^{pq}}N^{pq}\) is isometric by inserting
one and, inversely, multiplying the first two factors
on presentations of arbitrarily near minimum cost.
Thus orthogonal lists over \(F^q\) in either factor remain
orthogonal over the other. More generally an \(F^q\)-independent
family \(e_j\in N^q\) stays \(F\)-independent and any bound
\(\max_j|u_j e_j|\le C|\sum u_j e_j|\) over \(F^q\)
persists over \(F\). In particular, under thickness
Corollary~\ref{eq:fpow} gives the usual arbitrarily small
loss on suitably chosen \(q\)-boxes also over \(N^q\).

For \(z=0\) take a basis of the span of the \(y_i\) over \(F^q\)
and use the independence just proved. Otherwise approximate each
\(y_i\) by an \(F^q\)-combination of \(e_j\) with error below
\(|z|/(1+\max|x_i|)\), choosing the family with loss at most
\(c\) as follows. At each adjunction of a vector \(y_i\) to
a span, omit it if its distance to the span is zero and keep
an approximation there. Otherwise subtract a point of the span
to get a residual \(e\) of norm at most \(a\) times this distance,
with \(a>1\). Then \(\max(|v|,|te|)\le a|v+te|\) for all \(v\)
in the span and all scalars \(t\). Append \(e\), choosing the
successive \(a\)'s with product at most \(c\). The previous
paragraph transfers the resulting estimate. Replacing the
\(y_i\) by these approximations retains the norm of \(z\).
This proves the two inequalities. Writing the original tensor
as the sum of the error terms and the regrouped terms proves
the final assertion since \(c>1\) was arbitrary.
\end{proof}

The losses in successive choices really can multiply. In the
maximum norm take \(u=(1,0,0),\ v=(1,t,0),\ w=(0,1,t)\) with
\(0<|t|<1\). Both successive distances are \(|t|\), but
\(\|v-u-tw\|=|t|^2\). Even pairwise orthogonality gives no
estimate for an entire family, as \(e_1,e_2,e_1+e_2+t e_3\)
in the same space show.

\begin{theorem}[Polynomial family from individual bounds]\ResultNode{Polynomial family from individual bounds}\label{eq:arc}
Use the arc with the two requirements above. Suppose
\(L\subset F\subset N\subset P,\ F^Q\subseteq L\) for a
\(p\)-power \(Q\). Assume the two row inequalities of
Theorem~\ref{eq:tensor} for \(F,N\) at every power, and the
smallness and individual stabilizer bounds of
Lemma~\ref{eq:uniformarc} over \(F\). Suppose the coefficient
approximation in Theorem~\ref{eq:nearaction} holds with \(L(N^Q)\)
in place of \(L\). Then \(K\) has the polynomial family. In
particular, for \(F=L,\ Q=1\) the approximation hypothesis holds
if all arc coefficients belong to \(N\).
\end{theorem}
\begin{proof}
We claim that
\[
             \operatorname{dist}(u,L)=\operatorname{dist}(u,L(N^Q))
                        \qquad (u^q\in F,\ q=p^e).
\]
Write \(y=\sum_{i>0}l_i v_i^Q\) with \(l_i\in L,\ v_i\in N\).
Such sums form a field since each \(Q\)-th power lies in \(N^Q\).
Assume \(|u-y|<r'<|u|\) and choose \(c>1\) with
\(c|u-y|^q<(r')^q\). Use the row bounds for \(Qq\) on
\[
       (u^q, l_i^q),\qquad (1,-v_i^{Qq}).
\]
The first bound on entry zero gives some \(|a_{0j}e_j|\ge1\).
The second yields
\(\left|u^q+\sum_{i>0} l_i^q a_{ij}/a_{0j}\right|<(r')^q\).
The ratios belong to \(F^{Qq}\subset L^q\), proving the claim
by varying \(r'\). If no such \(r'\) exists, zero is as good as
the given approximant.

Use the uniform stabilizer constant of Lemma~\ref{eq:uniformarc}.
Choose \(\alpha<\beta<1\) strictly above that constant and the
given approximation constant. For each coefficient on \(g\ne0\)
with \(m>0\), Lemma~\ref{eq:perfectarc} gives \(u\) as in the
claim with error at most \(\alpha|g|\Lambda^{-m}\).
The same error bounds the distance from \(u\) to the approximant
in \(L(N^Q)\). By the claim approximate \(u\) by an element
of \(L\) with error at most \(\beta|g|\Lambda^{-m}\).
Apply Theorem~\ref{eq:nearaction}.
\end{proof}

\subsection{Lifting an action on the reduction}

Let \(P_0\subset J\subset C\subset N\subset P\), with \(P_0\)
a perfect field having all positive real values, \(J,N\)
complete fields and \(C\) a closed subring of \(N\).
For a ring \(A\) here write \(A^\circ\) for the closed unit
ball and \(\widetilde A\) for its image in the residue field.
Assume \(J\) has a finite orthonormal \(p\)-basis \(u\), meaning
\[
             \left|\sum_{I<p}u^I a_I^p\right|
                        =\max_I|a_I|^p\qquad(a_I\in J).
\]
Suppose \(a_1,\dots,a_m\in C^\circ\) present \(C\) over \(J\)
in the following precise sense. Every \(y\in C\) is \(H_y(a)\)
for a restricted series \(H_y\in J\langle X\rangle\) of norm
at most \(|y|\). We call this a normed presentation.

\begin{theorem}[Lifting the residue action]\ResultNode{Lifting the residue action}\label{eq:lift}
An additive action on the reduction, that is, a
\(\widetilde J\)-algebra homomorphism
\(\gamma:\widetilde C\to\widetilde C[T]\) with
\(\gamma_0=1\) as an operator and
\(\gamma_i\gamma_j=\binom{i+j}i\gamma_{i+j}\), lifts to a
contractive ring homomorphism \(\Phi:C\to N\langle T\rangle\).
It has constant term the inclusion, fixes \(P_0\), and satisfies
\(\|\Phi(y)-y\|\le c|y|\) on \(J\) with one \(c<1\).
The iteration identities asserted here concern the reduction.
\end{theorem}
\begin{proof}
\textit{A common approximation.}
Choose integral polynomial lifts \(A_i(T)\) of
\(\gamma(\bar a_i)\) with constant terms \(a_i\).
By normed division (Bosch \cite[\S2.3, Corollary 10, p.~29]{eqBosch})
a submodule of a finite free module over \(J\langle X\rangle\)
has finitely many generators of norm one with every member a
combination having coefficients of norm at most its own norm.
This applies for our complete nontrivially valued \(J\),
using the maximum of the Gauss norms. Apply it to the kernel
of evaluation at \(a\). Substitution at \(A\) sends each such
generator to norm below one, since reduction is polynomial
and substitution induces \(\gamma\) on values. Thus it sends
the entire unit ball of the kernel to norm at most
\(\epsilon<1\) for one positive \(\epsilon\).
Set \(B(y)=H_y(A)\) on the unit ball, using constant presentations
on \(J^\circ\). The errors on sums and products have norm at most
\(\epsilon\), by applying the kernel bound to the differences
of presentations. Also \(\|B(y)\|\le |y|\) and \(B(y)(0)=y\).

\paragraph{A basis at an invariant denominator.}
The domain \(R=\widetilde C\) is of finite type over
\(\kappa=\widetilde J\), generated by \(\bar a\).
The field \(\kappa\) has \(p\)-basis \(\bar u\) by orthonormality.
Use the local slice argument of Crachiola and Makar-Limanov
\cite[Lemmas 2.1--2.2]{eqCM}. For a nontrivial action choose
\(x\) of least positive degree \(n\) in the action parameter.
All its positive coefficients are invariant by the iteration
identity, since \(\gamma_i\) lowers degree by at least \(i\).
Thus the positive part is additive and \(n\) is a power of \(p\).
For any positive degree \(m\) occurring, \(\gamma_{m-b}\) on
such an element has degree \(b=p^{v_p(m)}\), since
\(\binom mb\ne0\) modulo \(p\). Thus \(n\mid m\).
Putting \(d=\gamma_n x\), cancellation of leading terms by
invariant multiples of \((x/d)^{m/n}\) gives
\[
                    R[1/d]=R^\gamma[1/d][x]
\]
as a polynomial ring, since the powers have distinct degrees.
Consequently \(R^\gamma[1/d]\) has finite type by setting \(x=0\).
In the trivial case take \(d=1\) and omit \(x\). Choose a
\(p\)-basis of the fraction field of the invariant ring from
its finite generating list over powers. Clear the basis entries
by powers of \(d^p\), then invert a further invariant clearing
the finitely many coefficient denominators of the spanning
list. After multiplying \(d\) by this further invariant,
\(R[1/d]\) has a \(p\)-basis in \(R\), including \(x\) in the
nontrivial case.

Lift \(d\) and this basis to \(f,z\) in \(C^\circ\).
Then \(A=\overline{C[1/f]}\subset N\) has orthonormal \(p\)-basis
\(z\). The norm equality follows by dividing the roots of the
coefficients by a scalar in \(P_0\) of their largest norm and
reducing, since \(\widetilde A=R[1/d]\). For spanning, the
finitely many elements \(u^I a^J\), with individual exponents
below \(p\), span \(C\) over powers with root coefficients
bounded by \(|y|^{1/p}\) for input \(y\). Indeed expand the
coefficients of \(H_y\) and group variable exponents modulo
\(p\), using orthonormality for convergence of the roots.
The same holds after inverting \(f\), by using a denominator
exponent divisible by \(p\). Approximate each of this finite
list by a sum of \(z\)-monomials with integral \(p\)-power
coefficients in the localization, by lifting the residue
expression. The errors have one bound \(\rho<1\). Substitution
then gives relative error at most \(\rho\) on the localization.
Repeat on each error. The corrections of the roots converge
in \(A\), and the norm identity gives closedness of the span
over \(A^p\), proving the assertion on the completion.

\paragraph{Correction.}
Work in \(V=N\langle T\rangle^\circ\) modulo the ideal of norm
at most \(\epsilon\). Our approximate lift is now a homomorphism.
Since \(\bar f\) is invariant, \(\|B(f)-f\|<1\) by restriction,
so \(B(f)\) is invertible in \(V\). Extend to the integral part
of \(C[1/f]\), precisely \(C^\circ[1/f]\), then to \(A^\circ\)
by density since elements of norm at most \(\epsilon\) map to
zero in the quotient. Choose representatives still denoted \(B\)
and keep the previous ones on \(C^\circ\). Constant terms agree
with inclusion modulo the same ideal.

Put \(Z_i=B(z_i)\). For \(y=\sum z^I e_I(y)^p\) integral,
iterate on functions \(H:A^\circ\to V\) from \(B\) by
\[
               H\longmapsto
               \left(y\longmapsto\sum_I Z^I H(e_I y)^p\right).
\]
All arguments are integral. The first difference is at most
\(\epsilon\), by the quotient homomorphism, and each bound is
raised to the \(p\)-th power at the next step. The uniform limit
has exact constant term by the same improvement. It preserves
addition, since the \(e_I\) are additive and the bound on the
additive defect improves by the same rule. It takes one to one
by the fixed point equation and proximity to one. For products
use the carry calculation in Theorem~\ref{eq:terminal}.
Specifically for \(I+J=K+pD\), one compares
\(H(z^Dab)\) with \(Z^D H(a)H(b)\) before taking \(p\)-th
powers, using \(H(z^D)=Z^D\). The multiplicative defect bound
applies twice without increasing it. Thus the initial bound
\(\epsilon\) improves to zero. The map fixes \(P_0^\circ\)
by applying the error estimate to arbitrarily high roots.
Inverting scalars extends it to \(A\) and proves contractivity
by scaling to norm one. The bound on \(J^\circ\) likewise
becomes relative on \(J\). Restricting to \(C\) gives the lift.
Two such maps on \(A\) with fixed basis images and constant term
are equal, since agreement modulo \(T^m\) improves to agreement
modulo \(T^{pm}\) by the expansion.
\end{proof}

\subsection{A common parameter for all automorphisms}

Keep the previous assumptions on \(J,C,N,P_0\). Suppose \(L\subset C\)
and \(N\) is small. A point in the following argument means a
contractive ring map \(a:C\to P\) uniformly near the inclusion
on \(J\). We impose no uniform bound on \(L\) in this definition.
For a residue action \(\gamma\), say that the point has parameter
\(t\in P^\circ\) if its residue map on \(\widetilde C\) is
\(\gamma\) evaluated at \(\bar t\).

\begin{theorem}[Transport of the parameter]\ResultNode{Transport of the parameter}\label{eq:special}
Suppose the row estimates of Theorem~\ref{eq:tensor} hold for
\(L,N\) at all powers, and for every \(y\in L^\times\) some
\(p\)-power \(q\) and \(e\in J\) satisfy
\(|y^q-e|<|y|^q\). Let a nontrivial additive action on
\(\widetilde C\) over \(\widetilde J\) be given. Suppose
\begin{enumerate}
\item There exists \(\lambda\in P_0^\times\) such that for
every isometric automorphism \(h\) of \(P\) fixing \(L\) and
every point \(a\) of parameter \(t\) there is a point \(a'\)
of parameter \(h(\lambda t)/\lambda\), agreeing on \(L\)
with \(ha\).
\item Every contractive ring map \(C\to P\langle T\rangle\)
with constant term the inclusion and uniformly near the inclusion
on \(J,L\) for the Gauss norm has constant reduction.
\end{enumerate}
Then \(K\) admits the polynomial family at \(|\lambda|\).
\end{theorem}
\begin{proof}
If two points have the same reduction, they differ by at most
\(c|y|\) on every \(y\in C\), for a common \(c<1\).
Take the maximum of their two bounds on \(J\) and their
distances on the finite list of integral generators. Telescope
on each term of a normed presentation of \(y\) and take limits.

Take the lift \(\Phi\) of Theorem~\ref{eq:lift} and put
\(a_t=\operatorname{ev}_t\Phi\). These are points of parameter
\(t\). Define \(\varphi(g)=\Phi(\eta(g))(T/\lambda)\).
For \(y\in L^\times\) we have
\[
   \|\Phi(y)^q-e\|\le\max(|y^q-e|,\|\Phi(e)-e\|)<|y|^q .
\]
This gives the strict positive coefficient inequalities at
\(\Lambda=|\lambda|\). Choose a Gauss unit \(u\) over \(N\)
by the size bound. If \(a_u\) were uniformly near on \(L\),
Gauss evaluation of \(\Phi(y)-y\) for \(y\in L\) would give
the same bound on the arc, contradicting condition 2 and
nontriviality of the action.

By the same Gauss test and the constant term, \(a_u\) is
isometric on all of \(C\). Extend this embedding on the small
field of fractions by Lemma~\ref{fr:large} to an isometric
automorphism \(g_0\) of \(P\). It fixes \(P_0\). Choose a
Gauss unit \(w\) over \(N(u)\). The two points
\[
                  a_{u+w},\qquad g_0 a_{g_0^{-1}w}
\]
agree on reduction. Indeed on a residue element \(z\) the
second gives \(\sum_{i,j}\gamma_i\gamma_j(z)\bar u^i\bar w^j\),
since \(g_0\) acts on \(\widetilde C\) by evaluation at
\(\bar u\). This is \(\gamma(z)(\bar u+\bar w)\).
On \(J\) the second point is near by comparison through \(g_0|_J\).
The common bound for the two points is exactly what is needed
for the group law at the Gauss pair \(\lambda u,\lambda w\).

Finally fix \(h\) as in condition 1 and choose \(t\) a Gauss
unit over the field generated by \(N,h(N)\). Transport
\(a_{h^{-1}(\lambda t)/\lambda}\). The resulting point and
\(a_t\) have the same reduction, so for \(y=\eta(g)\) we get
\[
 \left|\sum_m(h(\varphi_m g)-\varphi_m g)\lambda^m t^m\right|
                         \le c_h|g|,\qquad c_h<1 .
\]
Gauss evaluation gives all individual stabilizer estimates.
The coefficients belong to \(N\), so Theorem~\ref{eq:arc}
applies with \(F=L,\ Q=1\).
\end{proof}

\subsection{A choice of additive subgroup}

Write \(W\subset\kappa[Y]\) for a subspace of bounded degree in
a finite column of variables over a field of characteristic \(p\).
For a field embedding \(\phi:\kappa\to E\) write \(W_\phi\)
for its scalar extension. We call \(W\) unwound when there is
a nonconstant lower unitriangular polynomial matrix \(U(Z)\)
over \(\kappa^{\rm sep}\) with \(U(0)=1\), preserving that
extended subspace under substitution \(Y\mapsto U(Z)Y\).
Preservation means membership coefficient by coefficient.
For the geometric antecedent in the smooth connected case see
Conrad's exposition of Tits' argument
\cite[Proposition 3.2, pp.~15--16]{eqConrad}. We need simultaneous
control under changes of coefficients and allow arbitrary
polynomial stabilizers.

\begin{theorem}[Covariance of a polynomial subgroup]\ResultNode{Covariance of a polynomial subgroup}\label{eq:covariant}
If \(W\) is unwound, there is such a matrix \(U\) over \(\kappa\)
with \(U(Z+Z')=U(Z)U(Z')\), and a pair of positions \(a>l\)
with the following property. For embeddings
\(\phi_1,\phi_2:\kappa\to E\), at least one separable,
and any invertible lower triangular
matrix \(B\) over \(E\) taking \(W_{\phi_2}\) into \(W_{\phi_1}\)
by substitution,
\[
      \phi_2(U)(Z)B=B\phi_1(U)\big((B_{ll}/B_{aa})Z\big).
\]
\end{theorem}
\begin{proof}
Work first over \(D=\kappa^{\rm sep}\). Products and inverses
still preserve the subspace. For inverses use equality of
dimensions over the rational function field and then polynomiality
of the inverse together with the finite linear tests for membership.
For a nonidentity curve let \(r\) be the first occupied subdiagonal,
numbered by row minus column. Maximize \(r\), then minimize the
maximum degree \(d\) on subdiagonal \(r\). These choices remain
extremal over separable extensions of \(D\). Indeed a competing
polynomial matrix involves only finitely many coefficients.
The algebra they generate, with a prescribed nonzero coefficient
inverted, has separably generated fraction field, so a nonempty
open subset is smooth. It has a separable closed point, rational
over \(D\) by separable closedness
\cite[Tags \stacks{07ND} and \stacks{056U}]{Stacks}.
Specialization keeps all membership equations, required zeros
and the chosen nonvanishing.

Include the identity with the curves vanishing above this
subdiagonal in their strictly lower part and having degree
at most \(d\) there. They form a group since multiplication
adds that subdiagonal. Over \(D(Z')\) consider
\[
            U(Z+Z')U(Z')^{-1}U(Z)^{-1}.
\]
It starts at the identity and has degree below \(d\) on
subdiagonal \(r\), hence is the identity. Thus all curves in
this group are additive. If a nonidentity one has zero linear
coefficient, differentiating the addition formula gives zero
derivative identically. Replacing \(Z^p\) by \(Z\) in its entries
therefore gives a curve of smaller degree, since the membership
tests are linear on the substituted polynomials. This argument
uses no roots of coefficients.

Read the strictly lower entries of the linear coefficient by
increasing subdiagonal and then increasing row. Make the first
nonzero entry as late as possible, say at \((a,l)\), and
normalize it to one by parameter scaling. The new extremum
persists by the same specialization. Two normalized choices
coincide, since the product with the inverse of the other would
have its linear coefficient start later or vanish. All arguments
apply after separable extension. Uniqueness gives descent to
\(\kappa\) by the absolute Galois action.

Suppose first \(\phi_1\) is separable. Extend both embeddings
to \(D\to E^{\rm sep}\). The first remains separable since
separability persists on composition with a separable algebraic
extension and on enlarging the base within the extension. For instance one can use linear disjointness
from the field of \(p\)-th roots, which for \(D\) is obtained
from \(\kappa^{1/p}\) by compositum with \(D\)
\cite[Tag \stacks{031U}]{Stacks}.
The span inclusion for \(B\) is equality by dimension. Hence
\(B^{-1}\phi_2(U)B\) preserves the first span. On the first
occupied subdiagonal conjugation scales entry \((i,j)\)
by \(B_{jj}/B_{ii}\), by triangular multiplication. Apply this
both to the polynomial minus the identity and to its linear
coefficient. These positions and degrees persist under
\(\phi_2\) merely by injectivity. After normalizing,
uniqueness over the first ground gives the asserted
formula over \(E^{\rm sep}\), hence over \(E\).
If only \(\phi_2\) is separable interchange the embeddings
and use \(B^{-1}\), which inverts the diagonal ratio.
\end{proof}

\subsection{From relations to the family}

Return to \S\ref{gl:hulls} with the fields of this section.
Use the flag frame \(x=A_F\eta(h_\bullet)\) there, with diagonal
\(d_a\in P_0^\times\), the normed presentation over \(J\) by
\(x\), and the orthonormality identity of
Proposition~\ref{gl:hullring} for every finite orthonormal list
in \(A\). In this last argument a point near \(J\) on \(A\)
is required to be contractive, with no bound on \(L\) other
than contractivity.

\begin{theorem}[An unwound space of relations suffices]\ResultNode{An unwound space of relations suffices}\label{eq:curve}
Assume the estimates on \(L,N\) and approximation of powers of
\(L^\times\) by \(J\) of Theorem~\ref{eq:special}. Suppose
\(C\subset A\) and \(\iota:J\to C\) satisfy the assumptions
on the subring in Theorem~\ref{gl:nullarc}, and assume its
conclusion on arcs. For every isometric automorphism \(h\)
of \(P\) fixing \(L\), suppose there is an isometric automorphism
\(H\) of \(\mathcal R\) fixing \(\tau(L)\) and acting on
\(\sigma(O)\) through \(S_h f=(h_* f)(\beta)\) as in
Proposition~\ref{gl:hullring}. Require that for each \(m\in C^\circ\)
there are finite lists \(c_i\in O^\circ,\ m_i\in C^\circ\) with
\[
            \left\|H\tau(m)-\sum_i\sigma(c_i)\tau(m_i)\right\|<1 .
\]
Let \(B\) be the inverse image of \(\widetilde C\) under
\(\kappa[X]\to\widetilde A\), where \(\kappa=\widetilde J\).
Assume that for one generating echelon basis of \(B/I\) at
a finite cutoff as in Proposition~\ref{gl:twoflags}, the space
of relations of degree at most some bound generating the relation
ideal is unwound. Then \(K\) admits the polynomial family.
\end{theorem}
\begin{proof}
\textit{The subring.}
The map \(\iota\) is isometric and fixes \(P_0\), by applying
the strict relative bound \(b\) to arbitrarily high roots.
Thus \(J'=\iota(J)\) has the same residue field, is closed,
and has the transported orthonormal basis. Approximation of
powers remains valid by applying \(\iota\) to the approximant.
Reducing each monic relation for \(x_i\) and lifting its lower
coefficients to \(B\) gives a monic polynomial in \(X_i\)
whose value lies in \(I\subset B\). Subtract that value from
the constant coefficient. Thus each variable is integral over
\(B\).

A normed presentation of \(C\) over \(J'\) follows from the
finite box in Theorem~\ref{gl:nullarc}. More precisely let \(w\)
be the list of lower coefficients of the monic equations,
\(S'=J'\langle Z\rangle\) with one variable per entry of \(w\).
The map
\[
          (f_\alpha)\longmapsto
          \sum_{\alpha_i<d'_i}f_\alpha(w)x^\alpha
\]
from a finite free \(S'\)-module to \(A\), with \(d'_i\)
the monic degrees, admits preimages bounded by the input norm.
In the successive monic divisions there, retain the lower
coefficients as variables until evaluation. All operations
have integral coefficients and the successive remainders in
\(A\) decay geometrically, giving the claimed restricted vectors.
The inverse image of \(C\) is an \(S'\)-submodule. Use the
normed generators of \cite[\S2.3, Corollary 10]{eqBosch}.
Their images together with \(w\) give the desired presentation.
The extension argument of Theorem~\ref{gl:nullarc} shows that
every point near \(J'\) extends to one on \(A\) near \(J\).
The converse by restriction follows by comparison through
\(\iota\). Neither assertion requires uniform proximity on \(L\).

\paragraph{Points and substitutions.}
For a point \(a\) on \(A\) near \(J\), set \(v=a(u)-u\),
using the \(p\)-basis of \(J\). Then
\(a|_J=\operatorname{ev}_v\theta\). Indeed the images of \(u\)
agree and the relative bound \(r<1\) on the difference improves
to \(r^q\) by expansion in each orthonormal \(q\)-box.
The formula
\[
    e_a\left(\sum_i\sigma(c_i)\tau(m_i)\right)
                     =\sum_i c_i(v)a(m_i)
                   \quad(c_i\in O,\ m_i\in A)
\]
defines a contraction. Choose an orthonormal basis of the
finite \(J\)-span of the \(m_i\) as in
Theorem~\ref{gl:boxexact}, and transfer coefficients by
\(\theta\). The right side is unchanged and bounded by the
maximum of the new coefficient norms, equal to the left input
norm. This also proves well-definedness. Multiplication on
finite sums and continuity give a ring map on \(\mathcal R\).

Put \(a'=h e_a H^{-1}\tau\). It agrees with \(ha\) on \(L\).
The map \(h e_a H^{-1}\sigma\) is evaluation at
\(v'=\beta^{-1}(hv)\), an open point. Thus \(a'\) is near \(J\)
and in every integral approximation of the displayed kind
\[
           \left|h(a(m))-\sum_i c_i(0)a'(m_i)\right|<1 .
\]
We used \(|c_i(v')-c_i(0)|<1\). For \(a\) the inclusion,
\(v'=0\) and \(a'\) fixes \(J,L\), hence all of \(A\).

\paragraph{Two coefficient fields in the reduction.}
The supremum norm on \(O\) is multiplicative. Pass to radii
below one, use the restricted series Gauss norm there and
increase the radii to one. Each coefficient gives the required
lower bound in the limit. Put
\[
    D=O^\circ/\{f:\|f\|<1\},\quad E=\operatorname{Frac}D,\qquad
                T_1=\theta,\quad T_2=S_h\theta .
\]
Both \(T_i\) induce separable embeddings \(\phi_i:\kappa\to E\).
Indeed the variables reduce to a \(p\)-basis of \(D\), by
separating exponents modulo \(p\) and taking roots in \(P\).
The disjoint blocks have maximum norm equal to the original norm,
so passage to this quotient gives uniqueness. Clearing denominators
by \(p\)-th powers gives the same basis of \(E\). The first
embedding sends the residue basis to these variables translated
by \(p\)-th powers, and the second follows by the automorphism
of \(D\) induced by \(S_h\). Apply the linear disjointness
criterion \cite[Tag \stacks{031U}]{Stacks}.

Put \(\Theta=T_2(A_F)T_1(A_F)^{-1}\). Then
\[
       H\tau(x)=\sigma(\Theta)\tau(x),\qquad
                 \Theta_{aa}=h(d_a)/d_a .
\]
This follows since \(H\) fixes the column from \(L\).
Series orthonormality makes each entry integral.
For any \(G\in O^\circ[X]\) we have
\[
       \|\sigma(G)(\tau(x))\|<1
            \quad\Longleftrightarrow\quad
                \overline G\in I_{\phi_1}.
\]
To check this, expand the occurring monomials in \(x\)
in an orthonormal basis of their \(J\)-span. The expansion
matrix is integral and its reduction computes all linear
relations by independence of the reduced basis. Base change
by \(\phi_1\) preserves that kernel. In the series ring
the coefficients are the same matrix transformed by \(T_1\).
Series orthonormality detects exactly the vanishing of every
transformed coordinate in \(D\).

\paragraph{The diagonal ratio.}
Write \(g=\overline\Theta\), \(y_i\) for the echelon rows,
\(\alpha_i\) for their pivot exponents, and \(z_i=y_i(\bar x)\).
Apply \(H\tau\) to evaluations at \(x\) of integral lifts of
members of \(I\). The criterion just proved gives
\((\phi_2 I)(gX)\subset I_{\phi_1}\).
Choose lifts \(m_i\in C^\circ\) of \(z_i\). They differ by
less than one from evaluations of integral polynomial lifts
of \(y_i\). Use the assumed approximations for \(H\tau(m_i)\),
replacing each participating entry from \(C^\circ\) by such
a polynomial from \(B\) to error less than one. The same
criterion puts \((\phi_2 y_i)(gX)\) in \(B_{\phi_1}\), since
this space already contains \(I_{\phi_1}\).

Proposition~\ref{gl:twoflags} gives a lower triangular matrix
\(M\) with
\[
   (\phi_2 y)(gX)=M(\phi_1 y)(X)\bmod I_{\phi_1},\qquad
   M_{ii}=\overline{h(e_i)/e_i},\quad
                    e_i=\prod_b d_b^{\alpha_{ib}} .
\]
It preserves the specified space of bounded relations with
the two coefficient maps. Its entries lie in \(D\) by the
finite linear functional formula. Let \(U\) and \(a,l\) be
as in Theorem~\ref{eq:covariant} and put \(\lambda=e_l/e_a\).
Then
\[
      \phi_2(U)(Z)M=M\phi_1(U)\big(\overline{h(\lambda)/\lambda}\,Z\big).
\]
The rule \(\gamma(z)=U(T)z\) gives an additive action on
\(\widetilde C\). Indeed the chosen relations generate the
ideal, and matrix multiplication gives the iteration identities
by comparing coefficients. The action is nontrivial since
the \(z_i\) are linearly independent.

Specialize \(D\) to \(\widetilde P\) by taking constant
coefficients and reducing. This rule is used only on \(D\),
where it is well defined even when the coefficient supremum is
unattained. It takes \(\phi_1,\phi_2\) to inclusion and the
action of \(\bar h\), respectively. The matrix \(M_0\) obtained
from \(M\) remains invertible by its displayed diagonal.
Lift \(M\) entrywise to \(b_{ij}\in O^\circ\). The reverse
implication in the criterion gives
\[
                \left\|H\tau(m_i)-\sum_j
                          \sigma(b_{ij})\tau(m_j)\right\|<1 .
\]
Apply point transport first to the inclusion, then to an
extension of a point of \(C\) near \(J'\) with parameter \(t\).
Restrict back to \(C\). The resulting identities are
\[
         \bar h(z)=M_0 z,\qquad
         \bar h(\bar a(z))=M_0\bar a'(z).
\]
As \(\bar a(z)=U(\bar t)z\), specialized covariance at
\(Z=\overline{h(t)}\) now gives
\[
          M_0\bar a'(z)=M_0 U\big(\overline{h(\lambda t)/\lambda}\big)z .
\]
Cancel \(M_0\). Agreement on these generators gives agreement
on the whole reduction. The single \(\lambda\) works for every
\(h\). Thus Theorem~\ref{eq:special} applies over \(J'\).
\end{proof}
\clearpage
\section{Bounding a triangular change of frame}\label{gl:wound}

In the absence of a polynomial family, the preceding construction
forces the bounded relation space to be wound whenever the fibre
and approximation hypotheses hold. We need the quantitative
consequence of woundness. If the transformed equations still have
integral monic pivots, the matrix itself must be integral. The
coefficient extension matters in this assertion.

\subsection{An additive equation}

Let \(F\) be any field of prime characteristic \(p\).
For an additive polynomial \(A(y)=\sum_{l,i}a_{li}y_l^{p^i}\)
write \(q_l=p^{d_l}\) for the highest power in its \(l\)-th active
variable, and \(a_l=a_{l,d_l}\). Its principal part is
\(H=\sum_l a_l y_l^{q_l}\), with inactive variables omitted.
We call it anisotropic if \(H(v)=0\) in \(F\) forces \(v=0\).

\begin{lemma}[Isolating the active characters]\ResultNode{Isolating the active characters}\label{gl:additive}
A polynomial additive change with polynomial inverse makes the
principal part anisotropic on the active variables.
If it is already anisotropic and
\[
      A(f(X,Y))=\delta h(X,Y),\qquad
      \delta h=h(X+Y)-h(X)-h(Y),\qquad f(0,0)=0 ,
\]
then \(f_l=\delta e_l\) for polynomials \(e_l\) with \(e_l(0)=0\).
\end{lemma}
\begin{proof}
Given an isotropic vector \(v\ne0\), take \(j\) maximizing
\(q_j\) among its nonzero entries. For \(l\ne j\) with
\(v_l\ne0\), replace \(y_l\) by
\(z_l+v_l(z_j/v_j)^{q_j/q_l}\), keeping \(y_j=z_j\).
The shear is invertible by subtraction. The coefficient of
\(z_j^{q_j}\) becomes \(H(v)/v_j^{q_j}=0\), and the other
degrees do not increase. Thus \(\sum_l(1+d_l)\) over active
variables decreases. Reorder after termination.

For an anisotropic principal part and a polynomial vector \(f\)
of positive weighted degree \(M=\max_l q_l\deg f_l\), the
degree of \(A(f)\) is exactly \(M\). Indeed each coefficient
of degree \(M\) is \(H\) applied to the coefficients of the
respective root monomials, taking zero for missing roots.
Vanishing of them all would remove every leading coefficient.
In particular a polynomial vector vanishing at the origin
and killed by \(A\) is zero.

Assume now \(f\ne0\) in the defect equation. The constant term
of \(h\) is zero. Remove terms of \(p\)-power degree, which
have zero defect. For any other positive exponent
\(m=p^v n\) with \(p\nmid n\), \(n>1\), the coefficient of
\(X^{p^v}Y^{m-p^v}\) in \(\delta(T^m)\) is \(n\)
in \(F\), by Frobenius. Hence the highest remaining exponent
is \(M=p^v n\) of this kind. For \(q_l\mid p^v\) put
\[
        b_l=n^{-1}[X^{p^v/q_l}Y^{(M-p^v)/q_l}]f_l,
             \qquad E_l(T)=b_lT^{M/q_l}.
\]
For the other \(l\) set \(b_l=0,\ E_l=0\). Comparing precisely
this mixed term before taking roots gives \(H(b)=[T^M]h\).
Consequently \(h-A(E)\) has lower degree. Additivity gives
\(A(f-\delta E)=\delta(h-A(E))\), whose degree has dropped.
The leading degree argument forces the weighted degree on the
left to drop as well, unless the new vector is zero. Induction
gives the result.
\end{proof}

\subsection{Polynomial coordinates on a unipotent group}

Use a subgroup \(T\) of the lower unitriangular group presented
by a polynomial matrix \(S(t)\) in \(m\) coordinates with
\(S(0)=1\) and polynomial inverse coordinates on its image.
Assume these formulas give a subgroup over every commutative
\(F\)-algebra. On the subgroup with any initial segment of
coordinates zero, the next coordinate is required to be
additive, and the vanishing of each initial segment must define
a subgroup. We call such a parametrization a coordinate tower.
For the full group take entries by increasing distance from the
main diagonal. Products of earlier entries are the only corrections
to the sum on the next diagonal.

\begin{theorem}[Splitting a character]\ResultNode{Splitting a character}\label{gl:chartower}
For every nonzero polynomial character \(c:T\to\mathbb G_a\)
there is another coordinate tower for \(T\) whose first \(r>0\)
coordinates \(y_l\) are all characters and
\(c=A(y_1,\ldots,y_r)\) with anisotropic principal part.
Their simultaneous zero subgroup has a tower in the remaining
coordinates.
\end{theorem}
\begin{proof}
Allow also \(r=0\) for the zero character. Induct on \(m\),
starting with the trivial group. Let \(z\) be the first
coordinate and use the polynomial section \(s(z)=S(z,0,\ldots,0)\).
Write \(g=s(z)h\) with \(h\in\ker z\). The decomposition is
polynomial in both directions since inversion of a unitriangular
matrix is polynomial. On the kernel use induction on \(c|_{\ker z}\).
Write \(v_l(g)=y_l(h)\) in the resulting coordinates and
\(b(z)=c(s(z))\), so \(c(g)=b(z)+A(v(g))\).
Then
\[
        A(v(gg')-v(g)-v(g'))=-\delta b(z,z').
\]
The vector inside \(A\) depends only on \(z,z'\). In fact
subtract its specialization at \(g=s(z),g'=s(z')\).
The difference is a polynomial vector vanishing at zero and
killed by \(A\), hence vanishes by Lemma~\ref{gl:additive}.
The same lemma now expresses the defect as \(\delta e(z,z')\).
Thus \(\chi=v-e(z)\) consists of characters.

The change from \(z,v\) to \(z,\chi\) has polynomial inverse,
and \(c=A(\chi)+b(z)+A(e(z))\). The last two terms together
are additive in \(z\), by the character law and surjectivity
of the section onto the first coordinate. The binomial test in
Lemma~\ref{gl:additive} shows only \(p\)-powers occur.
Apply the first part of that lemma within the character block,
putting active coordinates first. The whole block still consists
of characters. When it vanishes the remaining multiplication
rules are those of the kernel tower, so every prefix condition
persists. All assertions are identities in polynomial rings,
including when \(F\) is finite.
\end{proof}

\subsection{The norm and the exterior power}

\begin{proposition}[An orthonormal extension]\ResultNode{An orthonormal extension}\label{gl:aniso}
Let \(F\hookrightarrow E\) be trivially valued on \(F^\times\).
Suppose the residue extension \(\widetilde E/F\) is separable.
It suffices that a \(p\)-basis of \(F\) extend to an orthonormal
\(p\)-basis of \(E\) consisting of units. Then for an anisotropic
principal part \(H\) over \(F\) and all \(y\in E^r\),
\[
              |H(y)|=\max_l |y_l|^{q_l}.
\]
Thus \(|A(y)|\le1\) implies \(|y_l|\le1\) on each active
coordinate.
\end{proposition}
\begin{proof}
We first check the sufficient condition for separability.
Indeed the original basis stays \(p\)-independent in the residue
field. A relation lifts to a sum of basis monomials with
\(p\)-power coefficients of norm at most one, with one unit
coefficient. Orthonormality rules out reduction to zero.
Equivalently \(F\) and \(\widetilde E^p\) are linearly disjoint
over \(F^p\), since the basis monomials constitute a vector
space basis of \(F/F^p\). This is the separability test in
positive characteristic. Rosengarten
\cite[Lemma 2.8, pp.~14--15]{glRosen} therefore gives anisotropy
of \(H\) over the residue field, without finite generation.

If the maximum is positive, take among its attaining indices
an \(h\) of largest \(q_h\). Divide by \(y_h^{q_h}\).
In the terms attaining the maximum the normalized arguments
are \(y_l/y_h^{q_h/q_l}\). The remaining terms have zero
residue. Thus the residue is \(H\) of a tuple with \(h\)-th
entry one, and is nonzero. This proves the equality, including
unequal exponents. For a maximum above one, every lower power
has strictly smaller norm, proving the final assertion.
\end{proof}

\begin{theorem}[Integral transport of a wound space]\ResultNode{Integral transport of a wound space}\label{gl:integral}
Let \(V\) be a wound subspace of polynomials of bounded degree
over \(F\), and \(T\) a coordinate tower as above.
If \(E\) satisfies Proposition~\ref{gl:aniso} and \(g\in T(E)\)
takes \(V_E\) by substitution to a space with an integral monic
triangular basis, then \(g\) is integral. Use the same ordered
monomials throughout, with variables ordered by increasing index.
\end{theorem}
\begin{proof}
Let \(w\) be the exterior product of a monic triangular basis
of \(V\), in pivot order. Substitution acts triangularly with
diagonal one on monomials, hence on the ordered exterior
monomials. The leading entry of \(w\) is one. The same is true
of \(w(gX)\), so the hypothesis implies it is integral by
taking the wedge of the given integral basis with the same
pivots. Indeed the two wedges span the same line and have
the same leading coefficient.

If the dimension of \(T\) is positive, the orbit polynomial
\(w(S(t)X)\) is nonconstant. Otherwise restricting to a coordinate
line would give a nonconstant polynomial curve stabilizing \(V\)
through the identity. Equality of wedges gives equality of
spaces, also over \(F[t]\), by the unit pivot minor. The first
varying coordinate of \(w(gX)-w(X)\), read from the leading
end, is a nonzero additive character \(c(g)\). In a product,
triangularity leaves the first possible difference unchanged
and adds the difference due to the other factor. This character
vanishes on the stabilizer and is integral at the given \(g\).

Split \(c=A(y)\) by Theorem~\ref{gl:chartower}. The bound just
proved makes every \(y_i(g)\) integral. In the new tower let
\(a\) have these first coordinates and zeros elsewhere. Both
\(a,a^{-1}\) are integral by their polynomial expressions.
Then \(g a^{-1}\) lies in the smaller tower. The transformed
space for this element is obtained from \(V(gX)\) by substituting
\(a^{-1}X\), so still has an integral monic triangular basis
by Lemma~\ref{gl:pivots}. Induct on the dimension, the identity
starting the induction. Multiplication by \(a\) finishes the proof.
\end{proof}

The hypothesis on the transformed space cannot be replaced by
an unrestricted choice of a second embedding. Over the perfect
closure of \(\mathbb F_p(t)\) with \(|t|>1\), compare the identity
with Frobenius. Both bases are empty. The line generated by
\(X_2-tX_1\) is wound since the translation
\(X_2\mapsto X_2+aX_1\) stabilizes it only for \(a=0\).
Nevertheless the shear \(a=t-t^p\) carries it to the second line
and has norm \(|t|^p\).
\clearpage
\section{Finite quotients that reveal polynomial actions}\label{gl:deck}

A countable fibre controls arcs once their constant terms are fixed.
The difficulty is to find a nonconstant polynomial action to lift.
One source of such actions is an infinite group over the original
field \(L\). It is important here to pass to a suitable finite
quotient \emph{before} choosing generators for the ring on which
the action will be detected. The size of a faithful representation
of the quotient need not be bounded in advance.

Use the setting of \S\ref{gl:hulls} and the hypotheses on fields,
frame, orthonormality, powers and induced actions of
Theorem~\ref{eq:curve}. Throughout this section we require
countably many frame reductions at good points. In particular the
two factorization hypotheses of Theorem~\ref{gl:count} suffice
when the given fibre has countably many components, under the
remaining assumptions there.

\begin{corollary}[The case of the original frame]\ResultNode{The case of the original frame}\label{gl:countjoin}
If a bounded set generating the relation ideal of the reduced frame
is unwound, the polynomial family exists.
\end{corollary}
\begin{proof}
With \(C=A\), Corollary~\ref{gl:unwound} supplies the near map,
integral equations, approximations and unwound relations.
Theorem~\ref{gl:nullarc} applies to this very subring.
Choose the relation cutoff large enough to generate the entire
ideal for the chosen echelon basis, as allowed by
Proposition~\ref{gl:twoflags}. Theorem~\ref{eq:curve} gives the
family.
\end{proof}

We next replace the assumption on the relations by a condition on
automorphisms. First we isolate the question over the residue field.

\subsection{Polynomial functions on a subgroup}

Let \(E\) be any field of characteristic \(p>0\).
For an additive subgroup \(U\subset E^a\), let \(F_b(U)\) be
the restrictions of polynomials of total degree \(\le b\), zero
for \(b<0\). The indeterminates are ordinary affine coordinates.
An additive polynomial here is an \(E\)-linear combination of
\(p\)-power monomials in individual coordinates.

\begin{theorem}[Finite translation quotients]\ResultNode{Finite translation quotients}\label{gl:grid}
An infinite additive subgroup \(G\subset E^n\) contains a finite
subgroup \(G_0\) with the following property. For each finite
\(G_0\subseteq G_1\subset G\) there is a tuple of additive
polynomials \(\chi:E^n\to E^m\), \(m>0\), with
\(\ker(\chi|_G)=G_1\) and dense image of \(G\) in the Zariski
topology. The ring of polynomial functions on \(G\) invariant
under translation by \(G_1\) is freely generated by the entries
of \(\chi|_G\).
\end{theorem}
\begin{proof}
Pass to the linear span, extending coordinates back by linear maps
when necessary. Choose a basis in the group. In these coordinates
\(U\subset E^a\) contains the grid \(\mathbf F_p^a\).
Write \(Q_i=X_i^p-X_i\). By monic division there is a unique
expansion of every polynomial as
\[
             \sum_{0\le I_i<p}X^I f_I(Q).
\]
Indeed the top monomials \(X^{I+pJ}\) in \(X^I Q^J\) are
distinct. Consequently the degree of a nonzero sum is the
maximum of \(|I|+p\deg f_I\) over the nonzero terms.

For each \(x\in U\) restrict to the grid through \(x\).
All coefficients \(f_I(Q)\) are constant there. Evaluation of
polynomials of individual degrees below \(p\) is injective on
that grid, by successive univariate interpolation. Thus a zero
function on \(U\) has every coefficient zero on \(QU\), and a
grid-invariant function has that property for \(I\ne0\).
In particular
\[
 F_b(U)=\bigoplus_{0\le I_i<p}X^I Q^*
             F_{\lfloor(b-|I|)/p\rfloor}(QU).
\]
If \(U\) is not dense in its span and a nonzero equation of
least degree has degree \(b\), we get a nonzero equation on
\(QU\) of degree at most \(b/p\). A dimension drop permits a
fresh choice of coordinates in a smaller space. Without a drop,
the least degree strictly decreases. Thus iteration terminates
in a dense group, of positive span dimension since all kernels
are finite. At each step the kernel on the current group is
exactly the grid. The composite kernel \(G_0\) and the successive
constant-coefficient descriptions give the result for \(G_0\).

To enlarge the kernel choose a nonzero image of an element
to be killed, put it first in a basis and apply \(Q_1\) to
that coordinate alone. Interpolation in this one coordinate
proves the corresponding factorization. The new image is dense
since substitution on the polynomial ring is injective by the
same leading-monomial argument. Each step removes a factor
\(p\) from the remaining index. Density proves uniqueness.
\end{proof}

For \(G=t\mathbf F_p[t]\subset\mathbf F_p(t)\), the polynomial
\(X^p-X\) has trivial kernel on \(G\). Yet \(X\) cannot be
recovered polynomially from it on \(G\). Otherwise the same
identity would hold on the line, contradicting degrees. The
grid used in the proof has to lie in the group.

\begin{proposition}[Equations and the cost of the grids]\ResultNode{Equations and the cost of the grids}\label{gl:gridcost}
In the full-grid construction write \(n_0,\ldots,n_t=m\)
for the span dimensions ending with the first dense image.
These numbers are intrinsic. Inside the initial span the group
has defining ideal generated by a regular sequence of additive
polynomials, with \(n_{j-1}-n_j\) of degree \(p^j\). Moreover
\[
 \sum_{b\ge0}\dim_E(F_b(G)/F_{b-1}(G))\,T^b
     =\frac{\prod_{j=1}^t(1-T^{p^j})^{n_{j-1}-n_j}}
                  {(1-T)^{n_0}}.
\]
With \(D=p^{\sum_{i<t}(n_i-m)}\), one has
\[
 \dim F_b(G)\sim D b^m/m!,\qquad |G_0|=Dp^{mt}\le D^{m+1},
\]
\[
 \deg\chi_i\le p^t[G_1:G_0]\le D[G_1:G_0].
\]
\end{proposition}
\begin{proof}
The ideal at a step is extended from the ideal of the image by
interpolation. In the target first impose independent linear
coordinates cutting out its span, then lift an inductively
obtained regular sequence in coordinates on that span. This is
a regular sequence by taking the quotient in this order. The
substitution of \(Q\) is free by division, so preserves the
required injections and properness. Degrees multiply by \(p\)
and additivity persists. No equations remain at the dense end.

The filtered direct sum multiplies the series at the next
stage, evaluated at \(T^p\), by
\((1+T+\cdots+T^{p-1})^{n_i}\). This proves the formula.
The coefficient of \(T\) determines \(n_0\). After clearing
the denominator, the least positive exponent and its coefficient
recover the first nonzero drop and its multiplicity. Remove
that factor and repeat. In a nonempty iteration the last drop
is positive, for a relation at unchanged span dimension persists
to the next stage. This also recovers \(t\).
Cancel \(1-T\) once in each numerator factor. The remaining
polynomial has value \(D\) at one, by telescoping the exponents.
For the cumulative dimensions the denominator is
\((1-T)^{m+1}\), giving the claimed leading term by binomial
expansion. The orders of the grids multiply. Each step costs
degree at most \(p\), and \(n_i\ge m+1\) for \(i<t\).
\end{proof}

\begin{corollary}[Omitting directions at the last step]\ResultNode{Omitting directions at the last step}\label{gl:shortgrid}
For \(t>0\) a subgroup of \(G_0\) of order \(Dp^{m(t-1)}\)
already works for all larger finite subgroups. For this subgroup
itself one can use degree at most \(p^{t-1}\).
\end{corollary}
\begin{proof}
At the last step permute the coordinates \((Y,Z)\) so the
image span is a graph over the first \(m\). Kill just the grid
in \(Z\). The polynomial invariants are functions of \(Y,Q(Z)\)
and on the group \(Q(Z)\) is linear in \(Q(Y)\).
The kernel of projection to \(Y\) is precisely the grid killed.
A nonzero relation on \(Y\) would give a nonzero invariant
polynomial by taking the product of its \(\mathbf F_p^m\)
translates. Division in the polynomial ring writes that product
as a nonzero polynomial in \(Q(Y)\), contradicting density on
the graph. Take the preimage of this smaller grid at the initial
stage, and use the cyclic steps of Theorem~\ref{gl:grid} for
further enlargements.
\end{proof}

The graph \((z,z^{p^t})\) over an infinite field has just the
graph equation as ideal generator, by division. Its initial
highest term gives the Hilbert series with a single drop at
\(t\), so the full construction uses \(D^2\) elements.
Projection onto \(z\) already works with trivial kernel.

\subsection{One finite test for all representations}

\begin{theorem}[Polynomial representations]\ResultNode{Polynomial representations}\label{gl:testgroup}
Let \(\Gamma\) be an infinite subgroup of the lower unitriangular
matrices over \(E\). There is a finite subgroup \(S\) such that
the following holds for every lower unitriangular representation
\(s\) given by polynomials in the entries, with finite kernel
containing \(S\). Every invariant subspace of polynomials of
bounded degree in the representation coordinates is unwound.
In fact there is a single nonconstant polynomial homomorphism
from the additive group over \(E\) preserving all these subspaces.
\end{theorem}
\begin{proof}
Filter by the first possibly nonzero subdiagonal of \(g-1\).
Commutators add depths, by expanding \(gh-hg\), and taking
\(p\)-th powers multiplies the lower bound on depth by \(p\).
At the last infinite term \(H\) of the filtration of \(\Gamma\)
all commutators and \(p\)-th powers therefore belong to a
finite subgroup. Each element of \(H\) has finite conjugacy
class, so finitely many have a common centralizer of finite
index. Choose commuting elements successively outside the group
already generated. This is possible because finitely generated
abelian groups of unipotent matrices in this size are finite,
being killed by a fixed \(p\)-power. On their infinite union the
\(p\)-power homomorphism has finite image. Its kernel \(H_1\)
is an infinite elementary abelian group.

The span \(V\) of \(g-1\) for \(g\in H_1\) is a commutative
nilpotent algebra, by expanding \((g-1)(h-1)\). Each element
has \(p\)-th power zero. In a basis \(e_i\) adapted to the
powers of \(V\), use
\[
 \Xi(t)=\prod_i\left(\sum_{0\le j<p}\frac{t_i^j e_i^j}{j!}\right).
\]
This defines a polynomial group isomorphism onto \(1+V\).
Indeed the one-coordinate binomial formula holds since
\(e_i^p=0\). Modulo \(V^2\) the depth-one parameters can be
read off linearly. Divide out their factors using the negatives,
then recover those of depth two modulo \(V^3\). Continuing gives
a polynomial inverse. In particular we have used no division by
\(p!\) even when \(V^p\ne0\).

Take \(G=\Xi^{-1}(H_1)\) and \(S=\Xi(G_0)\) from
Theorem~\ref{gl:grid}. Each entry of \(s\Xi\) on \(G\) factors
polynomially through \(\chi\) for \(G_1=G_0\). Write \(B\) for
the resulting matrix over \(E[Y]\). It is unitriangular,
\(B(0)=1\), and \(B(Y+Z)=B(Y)B(Z)\), by testing successively on
two dense sets. For each invariant subspace, all coordinates
of the substituted elements in a complementary space vanish
on the same dense set, hence identically. The inverse at
\(-Y\) gives equality. Take \(g\in G\) outside the inverse image
of the finite kernel. The matrix \(B(T\chi(g))\) works.
\end{proof}

\subsection{Lifting the invariant ring}

Return to \(A,J,x,L\), and write
\(R=\widetilde A=\kappa[\bar x]=\kappa[X]/I\),
\(\kappa=\widetilde J\). A group of deck transformations acts
isometrically on \(A\), fixes \(L\), preserves \(J\), and for
each \(\delta\) satisfies
\[
     |\delta a-a|\le r_\delta |a|\quad(a\in J),\qquad
                        r_\delta<1.
\]
We require freeness on the reduction, in the precise form
\[
          (\delta b-b\mid b\in R)R=R\qquad(\delta\ne1).
\]
Faithfulness alone would only detect nonzero difference ideals.

\begin{lemma}[A coefficient field in the fixed ring]\ResultNode{A coefficient field in the fixed ring}\label{gl:decktrace}
For any finite subgroup \(D\), the closed subring \(C=A^D\)
contains \(L\), has reduction \(R^D\) and satisfies the
near-embedding and monic hypotheses of Theorem~\ref{gl:nullarc}.
There is \(b\in A^\circ\) with \(\operatorname{Tr}_D b=1\).
\end{lemma}
\begin{proof}
By the criterion of Chase, Harrison and Rosenberg in
\cite[Theorem 4.3(iii), (i) and the paragraph following, p.~10]{glFW},
the trace of \(R\) onto \(R^D\) is surjective. Here \(D\)
is finite, acts faithfully when nontrivial, and for each
nonidentity automorphism no maximal ideal contains all the
differences. To see the trace assertion directly, the \(R\)-span
of \(d\mapsto d(y)\) in \(R^D_{\rm fun}=\operatorname{Map}(D,R)\)
is an algebra. At each \(d\ne1\) it contains a function taking
values \(0,1\) at \(1,d\), respectively, by the difference
ideal condition. The product of the complements is the indicator
of \(1\). Sum its expansion over the group. The traces generate
the unit ideal over \(R\), hence also over the invariant ring,
since \(R\) is integral over that ring by orbit polynomials
and every maximal ideal has a prime above it. The trace is
linear over the invariants.

Lift an element of residue trace one to \(b_0\in A^\circ\).
Its trace is within one strictly of one and is invertible by a
geometric series. Divide \(b_0\) by that invariant unit. Then
\(y\mapsto\operatorname{Tr}_D(by)\) preserves the unit ball
and lifts every invariant reduction. The remaining issue is
multiplicativity on \(J\).

For the orthonormal basis parameters \(u_i\) put
\(u'_i=\operatorname{Tr}_D(bu_i)\). Their errors are bounded
by \(r=\max_{\delta\in D}r_\delta<1\). Evaluate the Taylor map
of \(J\) at \(u'-u\). Its coefficients lie in \(J\), by expanding
over a power box larger than each requested degree. Its relative
nonconstant contribution is bounded by \(r\). Thus we obtain an
embedding \(\iota:J\to A\) by convergence and closedness.
Each \(\delta\iota\) has the same basis images and the same
relative error bound. Their differences on \(a\) are at most
\(r^q|a|\) for every \(p\)-power \(q\), by the orthonormal
\(q\)-box expansion and agreement on the monomials. Hence
\(\iota(J)\subset C\). Orbit polynomials of the integral
\(x_i\) give the monic equations, and closedness and the
inclusion of \(L\) follow directly.
\end{proof}

\begin{theorem}[Infinite deck transformations]\ResultNode{Infinite deck transformations}\label{gl:decks}
Suppose the group \(\Gamma\) is an infinite increasing union of
finite normal subgroups \(D_n\). For each induced \(H\) of
Theorem~\ref{eq:curve}, each \(n\), and \(\delta\in D_n\),
suppose there are isometric automorphisms \(\Delta,\Delta'\)
of \(\mathcal R\) restricting along \(\tau\) on \(A\) to
\(\delta,\delta'\), respectively, for some \(\delta'\in D_n\),
such that
\[
 \Delta H=H\Delta',\qquad
 \|\Delta\sigma(c)-\sigma(c)\|<1\quad(c\in O^\circ).
\]
Then for all sufficiently large \(n\), \(A^{D_n}\) satisfies
all subring, stability and relation requirements of
Theorem~\ref{eq:curve}. In particular the polynomial family exists.
\end{theorem}
\begin{proof}
Each \(\delta\) fixes \(P_0\) by taking arbitrary Frobenius
roots in the strict estimate. Since \(x=A_F\eta(h_\bullet)\),
\(\delta(x)=\delta(A_F)A_F^{-1}x\). The matrix is lower
unitriangular by the condition on the diagonal and integral
by orthonormality. Its reduction \(g_\delta\) determines the
action on \(R\), which fixes \(\kappa\). Independence of the
reduced frame gives \(g_{\delta\epsilon}=g_\epsilon g_\delta\).
By freeness these matrices form an infinite group. Choose \(n\)
so their subgroup from \(D_n\) contains the finite test subgroup
of Theorem~\ref{gl:testgroup}.

Use Lemma~\ref{gl:decktrace} and take the inverse image \(B\)
of \(R^{D_n}\) in \(\kappa[X]\). Normality preserves \(B\).
For an echelon generating basis \(y\) of Proposition~\ref{gl:twoflags},
substitution therefore gives
\[
                     y(gX)=s(g)y(X)\pmod I.
\]
The matrix \(s\) is lower unitriangular with entries polynomial
in those of \(g\), by the fixed coefficient functionals there.
Independence gives the representation law by successive
substitutions. Its kernel consists of elements fixing
\(R^{D_n}\). Indeed the \(y_i\) generate this ring.
For \(F_R=\operatorname{Frac}(R)\) one has
\(F_R^{D_n}=\operatorname{Frac}(R^{D_n})\), by multiplying the
denominator of an invariant fraction by all its other translates.
The fixed-field theorem for a finite faithful group
\cite[Lemma 9.21.6, \stacks{09I3}]{Stacks}
now identifies the kernel with the image of \(D_n\).
Here \(R\) is a domain since it lies in a residue field.
Every bounded space of relations is preserved by substitution.
The finite test therefore unwinds all these spaces.

For stability, let \(z=H\tau(y)\), \(y\in C^\circ\).
Then \(\Delta z=z\) for the chosen extensions. Approximate \(z\)
within one strictly by a sum of \(\sigma(c_i)\tau(m_i)\)
with \(c_i\in O^\circ\), \(m_i\in A^\circ\), using the
orthonormal rewriting of Proposition~\ref{gl:hullring}.
Apply \(\Delta\) to this approximation. We can drop its effect
on the \(c_i\) within the same strict cutoff. Multiply by
\(\tau(\delta b)\) and sum over the finite group. The left side
is \(z\) and the new right side uses
\(\operatorname{Tr}_{D_n}(bm_i)\in C^\circ\) with the same
\(c_i\). This proves stability for the very ring whose relations
were just unwound. Theorem~\ref{gl:nullarc} applies by
countability, completing the return to Theorem~\ref{eq:curve}.
\end{proof}
\clearpage
\section{From the open base disc to fixed rings}\label{gl:origmodel}

The automorphisms used in \S\ref{gl:deck} act on a complete
algebra, whereas a transformation supplied by an analytic model
moves an open disc. The passage between them must respect two
norms. Preserving the norm of each field element alone would give
neither an action on the completed algebra nor a free action after
reduction. We spell out the comparison underlying
\cite[Input 8.4, p.~41]{LU}.

\subsection{The data for the comparison}

Use the fields of \S\ref{gl:hulls}. Let \(M\subseteq K\) contain
\(K^{p^b}\) and the indicated base entries \(t_i\), \(1\le i\le j\).
Use a closed intermediate field \(J\subset E\subset N\) containing
\(\eta(M)\). We distinguish two models. The first is over a
perfect complete field \(P_*\), the second over \(P\).
Their bounded expansions of \(M\) are \(\Phi_*,\Phi\)
in variables \((X,V)\), with \(j\) base variables \(X\).
Write \(\beta_*,\beta\) for their tuples on the \(t_i\).
They depend on \(X\) alone. The constant embeddings of the models
are \(\eta_*,\eta\) on \(M\).
We specify the comparison data to avoid assuming any
identification of the two sets of transformations.

\begin{enumerate}
\item An isometric map \(\xi\) from bounded series over \(P_*\)
to \(E\) sends \(\Phi_*(h)\) to \(\eta(h)\). The coordinate
images are an orthonormal \(p\)-basis of units of \(E\) with
base part \(\varepsilon\) such a basis of \(J\).
Base series map into \(J\). Write \(\mathcal T\) for Taylor
expansion on \(E\) in these variables, \(T\) for its restriction
to \(J\). We have \(\mathcal T\eta(h)=\Phi(h)\). The regrouping
of \(\Phi_*(h_i)=\sum_I b^*_{iI}(X)V^I\) satisfies
\[
     \left|\sum_i c_i\eta(h_i)\right|
         =\sup_I\left|\sum_i c_i\xi(b^*_{iI})\right|
                 \quad(c_i\in J).
\]
This last condition follows, in particular, from an isometric
evaluation over \(J\) of the regrouped vertical series.
\item In either model the block of an open base point \(x\)
is determined by its base values and all the row norms
\[
 B_x(c,h)=\left\|\sum_i c_i\Phi(h_i)(x,V)\right\|
\]
for scalar rows in the ambient field and \(h_i\in M\),
using stars for the first model. A deck is an integral
automorphism \(D\) of the base disc with
\(d(D)=\|D-X\|<1\), preserving the base map and satisfying
\[
 \left\|\sum_i(f_i\circ D)\Phi(h_i)\right\|
                  =\left\|\sum_i f_i\Phi(h_i)\right\|
\]
for all bounded base rows. They act within blocks and take
each point to each other point of its block uniquely.
The balls \(d\le\rho<1\) are finite. The base Jacobians
at open points are nonsingular. In particular an integral
tuple preserving \(\beta\) is determined by its open value
at zero. Translate this value to the origin, then solve for
each succeeding homogeneous degree with the invertible linear
matrix there.
\item We use the following two comparisons between models and
points. First, after an isometric coefficient embedding into
\(P\) aligning the constant embeddings, all decks of the
extended first model are coefficient images of its decks.
There is a triangular integral change of the full coordinates
with integral inverse, fixing zero, identifying the extended
expansion with the second. Its base map and inverse use only
the base variables. Second, if an ambient isometry \(g\)
over the ground takes \(\eta|_M\) to evaluation at an open
point \((a,v)\) of the second model, then
\[
                      B_a(gc,h)=B_0(c,h).
\]
At an isometry \(h\) fixing \(L\) we also use the full block
comparison. There is an origin-fixing integral automorphism
\(U\) with
\[
        \beta\circ U=h_*\beta,\qquad
        B_{U(hx)}(hc,l)=B_x(c,l)
\]
for every open \(x\) and every row on \(l_i\in M\).
\end{enumerate}

The first comparison uses only one embedding aligning the points.
For example, given an embedding of \(P_*\) into \(P\) over the
ground, the two copies of \(K\) can be aligned by
Lemma~\ref{fr:large} when they have the prescribed smallness.
A triangular change transports the deck conditions since
substitution of full coordinates is an isometry and all bounded
base rows correspond bijectively. Conjugation preserves \(d\).
Indeed substitution on the right is an isometry and composition
on the left is nonexpanding by telescoping monomials. Apply
the inverse for the opposite bound. For open constants the
calculation is legitimate coefficient by coefficient. In degree
\(r\), terms of source degree \(n>r\) cost at most a constant
times \(\rho^{n-r}\) for constant terms bounded by \(\rho<1\).
Thus the two finite balls of each radius have the same cardinality.

\paragraph{The closed fibre.}
Let \(e_h\in P\langle Z\rangle\) be the restricted expansion
at the second point with \(e_h(0)=\eta(h)\). It is a ring map
in \(h\). Its finite \(P\)-span contains the coordinates.
Assume an origin-fixing invertible change between this expansion
and \(\Phi(h)(0,V)\) on open points, and that the scalar norm
on the span is \(B_0(c,h)\). For a \(J\)-row we have
\[
              B_0(c,h)=\left|\sum_i c_i\eta(h_i)\right|
\]
by vertical Taylor expansion and the value at zero.
Put \(R_0=J[\eta(M)]\). Thus there is an isometric
\(J\)-algebra expansion \(e:R_0\to P\langle Z\rangle\).
We require the finite-span isometry that orthonormal lists in
\(R_0\) expand to orthonormal lists over \(P\).
It suffices to check the lower matrix inequality on an
independent sublist of the \(\eta(h_i)\) in each span, for
the square matrix taking it to an orthonormal basis. The upper
bound is automatic and all other lists have coordinates in
that basis. Put \(Q_z(h)=e_h(z)\). At each closed point of
this polydisc assume that an isometric automorphism preserving
all the \(B_0\) on scalar rows sends \(\eta|_M\) to \(Q_z\)
and acts trivially on leading terms. We use the bijection
of Theorem~\ref{gl:evaluate} for \(\Phi\) on \(M\).

\subsection{The isometry of the whole coefficient field}

\begin{lemma}[Moving the coefficients]\ResultNode{Moving the coefficients}\label{gl:dcoeff}
For a first-model deck \(D_*\), let \(a=\xi(D_*-X)\).
The rule \(\xi(f)\mapsto\xi(f\circ D_*)\) on base series
extends uniquely to a uniformly strictly near automorphism
\(d\) of \(J\). Its relative operator displacement is
\(|a|=d(D_*)\), and
\[
             \left|\sum_i d(c_i)\eta(h_i)\right|
                =\left|\sum_i c_i\eta(h_i)\right|
                      \quad(c_i\in J,\ h_i\in M).
\]
\end{lemma}
\begin{proof}
Take \(d(c)=T(c)(a)\). The operator \(1-d\) on the additive
group has norm at most \(|a|<1\). Its geometric series
inverts \(d\). Equality of the displacement follows on
\(\varepsilon\). To see the rule on all bounded base series,
split each exponent modulo \(q=p^l\) and take \(q\)-th roots
of its coefficient, possible over \(P_*\). This gives the
Taylor coefficient in degree \(I\), \(|I|<q\), as
\(\xi(\partial^{[I]}f)\), where the bracket denotes the
binomial Hasse coefficient. Summing in the increment \(D_*-X\)
converges in supremum norm because its norm is less than one.
The preceding tail estimate for each degree identifies the sum
with substitution. Two uniformly near maps agreeing on the
basis have relative difference bounded by the \(q\)-th power
of a common strict bound by the orthonormal box formula.
This proves uniqueness.

Let \(J_1\) be the closure in \(J\) of the fraction field of
the base series image. The claimed equality on this image is
the row condition for \(D_*\), via \(\xi\). Clearing denominators
and continuity give it on \(J_1\), stable under \(d,d^{-1}\).
The closure might be proper. In the \(J_1\)-span of the \(c_i\)
choose coordinates \(c_i=\sum_l v_l c_{li}\) with orthogonality
loss at most \(C>1\). To do this extend a basis successively,
subtracting an old vector to within a prescribed factor of
the distance to the old span. That span is complete by the
previous bounds. The distance bounds the new component of
any sum, and subtraction bounds the old component. Take the
product of these finitely many factors below \(C\).

By regrouping the norm on the right is between \(C^{-1}M_1\)
and \(M_1\), where
\[
       M_1=\max_l |v_l|\sup_I
                    \left|\sum_i c_{li}\xi(b^*_{iI})\right|.
\]
Each inner supremum is unchanged on applying \(d\) just to
the \(c_{li}\), by the identity over \(J_1\). The basis
\(d(v_l)\) has the same loss. Let \(C\) decrease to one.
\end{proof}

\begin{theorem}[Matching the two deck sets]\leavevmode\ResultNode{Matching the two deck sets}\label{gl:dcorr}\ignorespaces
The coefficient actions extend to isometries \(\delta\)
of \(A\) fixing \(L\), forming a group \(\Gamma\). There
is a bijection with second-model decks \(D\), given by
\[
          T(\delta c)=T(c)\circ D,\quad
          D(0)=a,\qquad d(D)=d(D_*) .
\]
The same number is the maximum displacement of the elements of
any orthonormal unit \(p\)-basis of \(J\).
\end{theorem}
\begin{proof}
The row equality extends the action to \(R_0\). On \(J[L]\)
raise a row to \(p^b\) and use \(K^{p^b}\subset M\) to
get the same equality. This defines an isometric homomorphism
and the inverse deck gives its inverse. Extend by density.
Composition reverses the order of substitutions, first on
base series, then by the uniqueness of Lemma~\ref{gl:dcoeff},
then by density. The operator displacement of a composite
is bounded by the larger one. Distinct decks can already be
distinguished on \(\varepsilon\).

Extend the embedding \(x\mapsto\mathcal T(x)(a,0)\) of \(E\)
to an ambient isometry \(g\) by Lemma~\ref{fr:large}. It fixes
the perfect ground by the strict displacement estimate.
It agrees with \(d\) on \(J\), in particular fixes
\(\eta(t_i)\) by the deck identity. Thus
\(\beta(a)=\beta(0)\). Also
\(B_0(gc,h)=B_0(c,h)\). Indeed write each \(\eta(h_i)\)
in an orthonormal basis of its \(J\)-span. Applying \(\delta\)
to the basis gives another such basis, and the entries of the
coordinate matrix change by \(d\). Use the finite-span isometry
of the expansions in both bases. By the open-point comparison
\(B_a(gc,h)=B_0(c,h)\), so \(a\) lies in the block of zero.

There is a unique deck taking zero to \(a\). In fact its
tuple equals \(D'=T(d\varepsilon)-\varepsilon\).
We have \(\|D'-X\|\le|a|\), and
\(T(dc)\) and \(T(c)\circ D'\) agree on the basis. Each lies
within \(|a||c|\) of \(T(c)\), by the Taylor and substitution
bounds respectively. Power boxes improve the difference to
\(|a|^q|c|\) for every \(q\). Equality on the \(\eta(t_i)\)
gives \(\beta\circ D'=\beta\), so uniqueness by the nonsingular
Jacobian at \(a\) identifies the deck. Taking constant terms
shows \(d(D')=|a|\). Injectivity follows from \(\xi\), and
the equal finite cardinalities of every displacement ball
give surjectivity. Finally if \(c_0<1\) is the operator
displacement and \(c_1\) the maximum on a unit basis, the
first box gives \(c_0\le\max(c_1,c_0^p)\), hence equality
with \(c_1\), including the empty basis.
\end{proof}

\subsection{The stabilizer at zero and the generic point}

Call two embeddings of \(M\) close if their relative distance
is bounded by one constant strictly below one. Say that
\(\delta\) moves \(z\) to \(z'\) in reduction if
\[
           |e(x)(z')-e(\delta x)(z)|<1
                          \quad(x\in R_0^\circ).
\]
The test is on integral sums. Individual terms in a presentation
of \(x\) can have arbitrarily large norm.

\begin{theorem}[The orbit of the origin]\ResultNode{The orbit of the origin}\label{gl:dpoints}
The residue classes of closed points \(z\) for which \(Q_z\)
is close to \(\eta|_M\) are exactly those obtained from zero
by the deck actions in reduction. Every deck occurs and only
the identity moves zero to zero.
\end{theorem}
\begin{proof}
For a close \(Q_z\) take its unique open parameter \(b=(a,v)\)
by Theorem~\ref{gl:evaluate}. The base values at \(z\) equal
the values at zero since \(\eta(t_i)\in J\). Hence
\(\beta(a)=\beta(0)\). Use the given ambient isometry \(g\)
sending the original point to \(Q_z\) and preserving all the
\(B_0\). Then \(B_a(gc,h)=B_0(c,h)=B_0(gc,h)\).
Choose the deck taking zero to \(a\), with corresponding
\(\gamma\) from Theorem~\ref{gl:dcorr}. The embedding
\(q_b\) obtained by evaluating \(\mathcal T\) at \(b\) is
\(\gamma\) on \(J\) and \(Q_z\) on \(\eta(M)\). Thus
\[
         e(x)(z)=q_b(\gamma^{-1}x),\qquad
         |e(x)(z)-\gamma^{-1}x|\le |b|\,|x|.
\]
This gives the movement by \(\gamma^{-1}\).

Conversely start with \(\delta=\gamma^{-1}\) and put
\(b=(D(0),0)\) for the deck corresponding to \(\gamma\).
The assignment \(e_h\mapsto\Phi(h)(b)\) on finite scalar
rows is contractive by equality of the two block norms and
evaluation in the vertical variables at zero. It therefore
defines a \(P\)-algebra map on their span, which is dense
in the Tate algebra since it contains the coordinates.
The continuous extension is evaluation at the tuple \(z\)
of images of the coordinates, a closed point. The bound on
\(q_b\) now gives both closeness and the movement assertion.

If the same deck moves zero to zero then \(e(x)(z)\) and
\(e(x)(0)\) have the same residue for every \(x\in R_0^\circ\).
Express each coordinate as a \(P\)-linear combination of
expansions from an orthonormal basis of the relevant finite
\(J\)-span. Its coefficients are integral by the finite-span
isometry. Hence \(\bar z=0\). The open coordinate comparison
also realizes \(Q_z\) at \((0,v')\). Uniqueness gives
\(D(0)=0\). The deck is the identity and so is \(\delta\).
\end{proof}

\begin{theorem}[No geometric fixed points]\ResultNode{No geometric fixed points}\label{gl:dfree}
For every nonidentity \(\delta\in\Gamma\) there are finitely
many \(a_i,b_i\in R_0^\circ\) with
\[
                  \left|1-\sum_i a_i(\delta b_i-b_i)\right|<1 .
\]
Thus the action satisfies the freeness hypothesis of
Lemma~\ref{gl:decktrace}.
\end{theorem}
\begin{proof}
Put \(\Omega=\widetilde P\). Reduction of \(e\) induces
\[
      \Omega\otimes_{\kappa}\widetilde R_0
                     \simeq\Omega[Z].
\]
Indeed any finite independent residue list lifts to an
orthonormal list over \(J\), by dividing by a largest scalar
coefficient and reducing. It remains independent on extension
by the finite-span isometry. The argument for the coordinates
in Theorem~\ref{gl:dpoints} gives surjectivity. The field
\(\Omega\) is algebraically closed by lifting monic polynomials
and reducing their roots. Each \(\delta\) fixes \(\kappa\)
in reduction and thus gives a polynomial point automorphism
\(D_\delta\) on this affine space, characterized by the movement
test. We know its stabilizer condition at zero. A fixed point
elsewhere still has to be excluded.

Any ambient isometry \(g\) preserving the scalar row norms
\(B_0\) gives a bijection \(G\) on the closed polydisc with
\(Q_{Gz}=gQ_z\). On the finite spans apply \(g^{-1}\) to
the scalars and leave the \(e_h\) in place. This is a semilinear
isometry and extends by density. Evaluate it at \(z\), then
apply \(g\). This is a contractive character giving \(Gz\).
The inverse construction uses \(g^{-1}\). In reduction the
point map is polynomial followed by \(\bar g\) on coordinates,
since reductions of integral restricted series are polynomials.
Both directions preserve closeness of any pair of embeddings.

Choose a field \(C_0\subset\Omega\) containing the coefficients
of all the reductions of \(e(x)\), \(x\in R_0^\circ\), of
cardinality less than \(\#\Omega\). This is possible since
\(R_0\subset N\). For \(\bar z\) algebraically independent
over \(C_0\), \(x\mapsto e(x)(z)\) is an isometry on \(R_0\).
Indeed normalize by an element of \(J\) and reduce.
Extend from the fraction field to an ambient isometry \(f\)
by Lemma~\ref{fr:large}. It fixes \(J\) and so preserves
\(B_0\) by orthonormal coordinates over \(J\). The associated
bijection \(F\) sends zero to \(z\) and satisfies
\[
             e(x)(Fw)=f(e(x)(w))\qquad(x\in R_0).
\]
In particular it takes pairs satisfying the movement condition
for any given \(\delta\) to pairs satisfying that very condition.
Applying Theorem~\ref{gl:dpoints} and its converse gives
\[
       \{\,\bar w:Q_w\text{ close to }Q_z\,\}
                  =\{D_\gamma(\bar z):\gamma\in\Gamma\}.
\]

Now suppose \(D_\delta\) fixes \(u_0\). Choose a lift and use
the given leading-term preserving isometry at that lift to
obtain \(G\) as above. Its reduction is a polynomial
automorphism taking zero to \(u_0\). Adjoin to \(C_0\) the
coefficients of this automorphism and its inverse and of all
\(D_\gamma\). The field still has smaller cardinality, since
\(\Gamma\) is a countable union of finite balls. Choose a
tuple \(t\) algebraically independent over this field.
Both \(t\) and \(\bar Gt\) are generic over \(C_0\).
Apply the orbit equality at \(Gz\), for a lift \(z\) of \(t\),
to \(D_\delta(\bar Gt)\). Transport a resulting close point
back by \(G^{-1}\). The equality at \(z\) gives
\[
                 D_\delta\bar G(t)=\bar G D_\gamma(t)
\]
for some \(\gamma\). By the choice of \(t\) this is a
polynomial identity. Evaluation at zero gives \(D_\gamma(0)=0\).
Thus \(\gamma=1\), and \(D_\delta\) is the identity, whence
\(\delta=1\). This includes the case of no coordinates.

The difference ideal for a nonidentity element has no zero
over \(\Omega\). The Nullstellensatz
\cite[Theorem 10.34.1, \stacks{00FV}]{Stacks} makes it the
unit ideal after this scalar extension of \(\widetilde R_0\).
A nonzero vector space cannot vanish on field extension, so
the ideal was already the unit ideal. Lifting a finite
expression for one gives the required inequality.
\end{proof}

\subsection{Which extensions of the actions are compatible?}

\begin{theorem}[An equivariant exhaustion]\ResultNode{An equivariant exhaustion}\label{gl:deckballs}
Assume the orthonormality and existence of the induced \(H\)
in the setup of Theorem~\ref{eq:curve}. If the original deck
set is infinite, the displacement balls
\[
           D_n=\{\delta:d(\delta)\le 1-1/(n+2)\}
\]
and their extensions satisfy the compatibility hypotheses of
Theorem~\ref{gl:decks}. The extensions of the decks, uniformly
strictly near the identity on \(\sigma(O)\), are unique.
The induced action for each ambient isometry over the ground
fixing \(L\) is unique as well.
\end{theorem}
\begin{proof}
The operator displacement is unchanged by inversion and
conjugation among the isometries of \(J\). Hence the balls
are finite normal subgroups and exhaust the group. Write
\(W=T(u)-u\). It is an integral coordinate change fixing
zero with inverse \(\theta(\varepsilon)-\varepsilon\).
Indeed \(T(c)=\theta(c)\circ W\) on \(J\), by comparing
basis images and constant terms, hence all degrees below
\(q\) in the \(q\)-box for arbitrary \(q\). Interchange
the bases and evaluate on each basis. For the second-model
deck \(D\) of \(\delta\), put \(v=WDW^{-1}\) in point order.
Then \(\theta(\delta c)=\theta(c)\circ v\) and \(d(v)=d(D)\).

On the dense span prescribe
\[
       \sigma(f)\tau(y)\longmapsto
                  \sigma(f\circ v)\tau(\delta y),
                   \qquad f\in O,\quad y\in A .
\]
To see that sums have unchanged norm, take an orthonormal basis
\(m_l\) of the finite \(J\)-span of the \(y_i\). If
\(y_i=\sum_l c_{il}m_l\), the norm before substitution is
\(\max_l\|\sum_i f_i\theta(c_{il})\|\).
The image basis \(\delta m_l\) is orthonormal and the coefficient
series have simply been composed with \(v\). This proves
well-definedness, isometry and, by the inverse, bijectivity
on completion. Call the resulting automorphism \(\Delta\).
The relative displacement on \(\sigma(O)\) is bounded by
\(d(D)\).

Let the induced \(H\) act on \(\sigma(O)\) by
\(f\mapsto(h_*f)\circ b\) in the base coordinates, with \(b\)
an integral origin-fixing automorphism. The elements
\(\eta(t_i)\in L\cap J\) are fixed along \(\tau\), and
\(\theta(\eta(t_\bullet))=\beta\circ W^{-1}\).
Consequently
\[
         (h_*\beta)\circ\chi=\beta,\qquad
         \chi=(h_*W)^{-1}bW .
\]
The base comparison gives \(\chi=U^{-1}\) by formal uniqueness
at zero. Define \(D'\) by \(h_*D'=\chi D\chi^{-1}\).
On open points it is the conjugate of \(D\) by the change
\(x\mapsto U(hx)\), applying this change first. This change
preserves the equivalence of being in the same block in both
directions, by the base and row identities. Thus \(D'\) takes
zero to its block. It preserves \(\beta\), so it agrees with
the deck at the same value at zero. Displacement is unchanged.
Choose its corresponding \(\delta'\) and let \(v'=WD'W^{-1}\).
Then \(h_*v'=bvb^{-1}\), precisely
\(\Delta H=H\Delta'\) on \(\sigma(O)\). Both sides fix
\(\tau(L)\), which proves equality by density.

For uniqueness let \(F_1,F_2:O\to\mathcal R\) be the restrictions
of two extensions, with relative errors at most \(r<1\)
from \(\sigma\). Each agrees with \(\sigma\) on \(P\)
by taking arbitrarily high roots. They agree on every \(X_i\)
since \(\sigma(u_i+X_i)=\tau(u_i)\). Split a bounded series
as \(\sum_{I_i<q}X^I f_I^q\), where
\(\|f_I\|^q\le\|f\|\) by perfectness. The relative difference
is at most \(r^q\). This proves agreement on \(O\), hence
everywhere. Products of extensions satisfy the larger of the
two error bounds, so give the extension of the product.
For \(H\) the equation on \(\chi\) determines \(b\), and
again density gives uniqueness and the group law.
\end{proof}

\begin{proposition}[The role of constants]\ResultNode{The role of constants}\label{gl:constants}
Even a continuous ring endomorphism extending \(\delta\) and
fixing \(\sigma(P)\) must be \(\Delta\). Its operator displacement
on \(\sigma(O)\) is \(d(\delta)\). The two actions form an
internal semidirect product. If one drops the requirement on
constants there are distinct isometric extensions of the identity
of \(A\) preserving \(\sigma(O)\).
\end{proposition}
\begin{proof}
In the concrete series ring of \S\ref{gl:hulls},
\(\sigma(X_i)=\tau(u_i)-u_i\) has zero constant term.
Therefore \(\bigcap_n(\sigma(X_1),\ldots,\sigma(X_j))^n=0\)
in \(\mathcal R\), by inspection of each coefficient in the
total variables. Compose the proposed endomorphism on the left
with \(\Delta^{-1}\). The composite fixes \(\tau(A)\), the
constants and therefore the \(\sigma(X_i)\). Each series differs
from its polynomial truncation by an element of the corresponding
ideal power. Group its tail by a chosen degree \(n\) monomial
divisor for each exponent to see this for bounded series.
Separation proves equality on \(\sigma(O)\) and continuity gives
the result. The displacement bound is attained on some
\(u_i+X_i\) when positive. Restriction to \(\tau(A)\) detects
the deck group and restriction to constants detects the ambient
isometry group. The latter normalizes the former, in both
directions by the preceding proof. Their intersection is trivial.

Choose two lifts of distinct residues transcendental over
\(\widetilde N\). Matching the two Gauss units gives an isometry
over \(N\), extending by Lemma~\ref{fr:large} to a nonidentity
ambient automorphism. Its coefficient action on the total series
fixes \(\tau(A)\) and \(\sigma(X_i)\), whose coefficients lie
in \(N\) by the power expansions. It preserves \(\sigma(O)\)
and moves a constant.
\end{proof}

\begin{corollary}[Return from the original model]\ResultNode{Return from the original model}\label{gl:infinite}
In the comparison setting, suppose the original deck set is
infinite. Under the frame and field assumptions of
\S\ref{gl:deck}, including countability of the frame reductions
and existence of the induced actions, \(K\) has a polynomial family.
\end{corollary}
\begin{proof}
Theorems~\ref{gl:dcorr}, \ref{gl:dfree} and~\ref{gl:deckballs}
supply the infinite group, its freeness and the compatible finite
exhaustion on the same algebra. Apply Theorem~\ref{gl:decks}.
\end{proof}
\clearpage
\section{Why a last frame must admit a curve}\label{eq:endsection}

The last coordinate of \cite[Input 8.7 and \S8.7]{LU}
raises a descent problem at a closed radius. Suppose the
relations are wound, in the sense of \S\ref{gl:hulls}. A
comparison of two embeddings will put changes of basis over a
smaller field within every factor greater than one. Taking the
factor one can fail even for a single matrix entry. Yet the
vertical coordinate makes that very factor impossible for the
frame. We give the argument for attaining it and then establish
the comparison of embeddings. If some ground variables have
already been removed, a varying anchor gives a shorter
contradiction.

A generic point in an algebraically closed valued field with
prescribed imperfect residue field, as suggested in
\cite[\S8.7, p.~43]{LU}, would not serve. Such a field cannot
exist, since monic lifts of residue polynomials split there
into integral linear factors. The two changes of field below
keep track instead of the common absolute basis and of the
leading monomials.

\subsection{What all pairs of embeddings detect}

Let \(D\subset E\) be complete valued fields of characteristic
\(p>0\). By pairs over \(D\) we mean isometric embeddings of
\(E\) into a common valued field agreeing on \(D\), allowing
all targets. They give points of the space \(\Sigma_D(E)\)
of multiplicative ultrametric seminorms on \(E\otimes_D E\)
restricting to the original norms. Conversely pass to the
fraction field modulo the kernel of a point. Use the pointwise
topology. This is a compact Hausdorff space since each value
is bounded by the projective norm and the defining conditions
are closed in the product of these intervals. The same argument
works without completeness.

Here the projective norm is the infimum of \(\max|a_i||b_i|\)
on representations \(\sum a_i\otimes b_i\)
\cite[Definition 6 and Lemma 7]{eqBen}. The space is the
Berkovich spectrum of the separated completion. Indeed the
points extend by the bound, and contractivity on both an
element of a factor and its inverse gives equality on that
factor. Bounded multiplicative seminorms are contractive by
taking powers, and ultrametric by applying the binomial formula
to the \(n\)-th power and taking \(n\)-th roots, with integer
norms bounded by one. Evaluations on the completion are
uniform limits of evaluations on the algebraic tensor product.

\begin{lemma}[The component of the diagonal]\ResultNode{The component of the diagonal}\label{eq:clopen}
Every clopen subset of \(\Sigma_D(E)\) containing the point
of multiplication contains all pairs agreeing on one finite
separable extension of \(D\) in \(E\). This includes trivial
valuation on \(D\).
\end{lemma}
\begin{proof}
Choose an algebraic closure \(E'\) with the extended norm and
let \(D'\) be the algebraic closure of \(D\) in \(E'\).
The projective seminorm over \(D'\) is multiplicative by Ben
Yaacov \cite[Theorem 9, p.~3]{eqBen}, including the trivially
valued case. Its separated completion is a nonzero domain,
as its norm remains multiplicative. By the idempotent theorem
\cite[Theorem 2.18]{eqSch}, \(\Sigma_{D'}(E')\) is connected.

Its image consists precisely of the pairs agreeing on
\(F=E\cap D^{\rm sep}\). For the converse inclusion extend the
first embedding to \(E'\) in an algebraically closed target.
The second can be extended to agree on \(D^{\rm sep}\), since
this Galois extension of \(F\) is linearly disjoint from \(E\)
over \(F\). Indeed the minimal polynomial over \(E\) of a
primitive generator of a finite normal separable subextension
has all its roots in the subextension, hence coefficients in
\(F\). Extend over \(E'\). Agreement on \(D'\) follows by
taking powers, and isometry by uniqueness of the norm over
the complete field \(E\). The image includes multiplication
and therefore lies in the given clopen. Its complement in the
whole spectrum is the union over \(a\in F\) of the open tests
of positive norm on \(a\otimes1-1\otimes a\). Compactness of
the complement of the given clopen now supplies the finite
list. Take the field it generates.
\end{proof}

\begin{lemma}[The power test for pairs]\ResultNode{The power test for pairs}\label{eq:pairs}
Suppose \(D,E\) have a common finite \(p\)-basis \(t\)
whose box monomials are orthogonal over \(E^p\). Then
\[
          \|z\|_\pi=\sup_{\sigma,\tau}|(\sigma,\tau)(z)|,
                        \qquad z\in E\otimes_D E.
\]
In particular an element of \(E\) on which all pairs agree
lies in \(D\).
\end{lemma}
\begin{proof}
A finite span in the first factor gives the same tensor
norm as the ambient space by the restriction assertion of
Theorem~\ref{eq:tensor}. Coordinate functionals
on this span are bounded by completeness and separate tensors, proving
nondegeneracy.

Write \(a=\sum t^I a_I^p\), and similarly for \(b\). The map
\[
       a\otimes b\longmapsto
       \sum_{I+J\equiv0\bmod p} a_I\otimes t^{(I+J)/p} b_J
\]
is additive and balanced over \(D\). Indeed \(p\)-powers move
across by their roots. Multiplying by \(t_i\) on either side
selects the same pairs, and a carry in the first factor moves
across, leaving exponent \((I+J+e_i)/p\) in the second.
This map sends \(z^p\) to \(z\). Orthogonality bounds each
summand by \((|a||b|)^{1/p}\). Taking infima and using
submultiplicativity gives \(\|z^p\|_\pi=\|z\|_\pi^p\).
Factoring \(z^{p^h}\) at any exponent up to \(p^h\) gives
multiplicativity on all powers. This persists on completion.
The uniform case of Scholze \cite[Proposition 2.21]{eqSch}
now gives the displayed equality. Only this case is used,
since the spectral seminorm in general kills nilpotents.
Apply nondegeneracy to \(a\otimes1-1\otimes a\) for the last
assertion.
\end{proof}

\begin{theorem}[Simultaneous transition bounds]\ResultNode{Simultaneous transition bounds}\label{eq:simtrans}
Under the same hypotheses take positive weights \(c_i\) and
put on the lower unitriangular group of size \(m\)
\[
 d(U,V)=\max_{i>l}
    \left(|(UV^{-1})_{il}|c_l/c_i\right)^{1/(i-l)}
\]
with empty maximum zero. For a nonempty family \(M_a\) over
\(E\) the infimum over \(U\) over \(D\) of \(\sup_a d(U,M_a)\)
equals
\[
              \sup_{a,b,\sigma,\tau}d(\sigma M_a,\tau M_b).
\]
For any spherically complete extension \(M/D\) and finite radii
\(r_a\ge0\), a single \(U\) over \(M\) satisfies
\(d(U,M_a)\le r_a\) under every common embedding over \(D\)
if and only if all corresponding pair distances on the right
are at most \(\max(r_a,r_b)\).
\end{theorem}
\begin{proof}
The ratio and exponent telescope in products and in the finite
geometric inverse. Thus \(d\) is a right invariant ultrametric.
This gives necessity and the infimum lower bound. Common
embeddings exist by Lemma~\ref{gl:amalgam}.

Take a \(D\)-linear contraction \(f:E\to M\) fixing one.
For nontrivially valued \(D\) extend the inclusion of \(D\)
by Ingleton's theorem \cite[Theorem 1.1.11, pp.~14--15]{eqIngleton},
since \(M\) is spherically complete. For trivially valued \(D\)
project \(E/\{x:|x|<1\}\) linearly onto the copy of \(D\)
spanned by one and include \(D\) in \(M\).
Put \(U_a=f(M_a)\) entrywise. The tensor
\[
                 \sum_j (M_a)_{ij}\otimes(M_b^{-1})_{jl}
\]
has projective norm at most \(\max(r_a,r_b)^{i-l}c_i/c_l\)
for \(i>l\), by Lemma~\ref{eq:pairs}. Applying \(f\) in the
first factor then multiplying in any common field gives this
bound for \(U_a M_b^{-1}\). Thus \(d(U_a,U_b)\le\max(r_a,r_b)\)
by comparison through \(M_b\). For equal radii any \(U_a\)
works. Over \(D\) in the infimum assertion one needs only
a projection of loss \(1+\epsilon\) on the span of one fixed
matrix and one. Apply the finite span observation in the lemma
to all tensors with this fixed first matrix and let
\(\epsilon\) decrease to zero, including when the supremum
is zero. An infinite supremum already gives equality.

For varying radii find a common point of the balls about \(U_a\).
In each row \(i\) prescribe entries \(U_{il}\) from right to
left, \(l<i\). The constraint on \((UU_a^{-1})_{il}\) is a
ball condition on this entry with coefficient one. They are
nested, since the constraints for smaller radius imply those
for larger radius by factoring through the former centre
and using the already fixed entries. Spherical completeness
applies at each step. Comparison through \(U_a\) proves the
required universal bounds.
\end{proof}

The last distinction is real. In the Hahn field of rational
exponents over \(\mathbb F_p\) take the completed perfect
closure of \(\mathbb F_p((t))\) as \(D\). Both bases are
empty. For the two by two matrix with lower entry
\(\sum_{j\ge1} t^{-1/p^j}\) and unit weights the infimum is
one, unattained over \(D\). Approximation from the dense
union within strict error below one would still require
unbounded denominators among negative exponents, as after
Lemma~\ref{eq:perfectarc}.

\subsection{The strict additive approximation needed for descent}

Let \(H=\overline{F(y_1,\ldots,y_r)}\), with \(F\) trivially
valued and \(\lambda(v)=\log|y^v|\) injective on \(\mathbb Z^r\).
Let \(M/H\) be immediate. Adjoin a formal multiplicative
section \(\pi:\mathbb R\to (M')^\times\) with Gauss norm
\[
          \left|\sum_\gamma a_\gamma\pi(\gamma)\right|
                       =\max_\gamma |a_\gamma|e^\gamma
                          \quad(a_\gamma\in M),
\]
and write \(M',H_1\) for the completions after adjoining the
section to \(M,H\), respectively. On the group algebra the
norm multiplies by taking the largest maximizing index in
each factor. Pass to fractions before completing. The extension
\(M'/H_1\) is immediate. Indeed approximate each nonzero
coefficient by one from \(H\) to strictly smaller error than
its norm, then take fractions and limits. Moreover for
\(z\in M\), its distance to \(H_1\) equals its distance to
\(H\). For a fraction \(a/b\) in section sums over \(H\)
choose a maximizing index \(i\) of \(b\). The Gauss estimate
on \(zb-a\) gives \(|z-a_i/b_i|\le|z-a/b|\).

\begin{theorem}[Strict approximation from an additive system]\ResultNode{Strict approximation from an additive system}\label{eq:strictsystem}
Let \(q_l=p^{d_l}\) and
\(P_b(Y)=\sum_l\sum_{i=0}^{d_l}\alpha_{bli}Y_l^{p^i}\)
be a finite system over \(H_1^\circ\). Suppose
\[
         \max_b\left|\sum_l\alpha_{bl d_l}Y_l^{q_l}\right|
                  =\max_l|Y_l|^{q_l}\qquad (Y\text{ over }M').
\]
If the distances of all \(Y_l\) from \(H_1\) are at most one
and those of the \(P_b(Y)\) strictly less than one, the former
are all strictly less than one.
\end{theorem}
\begin{proof}
Write \(R=F[y^{\pm1},\pi(\mathbb R)]\),
\(S=M[\pi(\mathbb R)]\) and let \(R_0\) consist of the finite
sums of monomials of norm one. After collecting terms indexed
by \(v,\gamma\) in \(R\) there is no norm cancellation, by
the section bound and injectivity of \(\lambda\). Every nonzero
member of \(M\) admits a leading Laurent monomial, by immediacy
and density of Laurent sums in \(H\). For density factor the
unique largest term from a denominator and expand geometrically.
Thus after scaling to norm one by the section, any nonzero
member of \(S\) is within strict error below one of a member of
\(R_0\), by retaining its maximal terms and taking their leading
monomials. Geometric inversion proves density of fractions
with denominators in \(R_0\setminus\{0\}\) and numerators in
\(S,R\) respectively in \(M',H_1\).

Multiply the coefficients by a common such denominator \(h\)
and approximate within one strictly by elements of \(R_0\)
by dropping terms of norm below one. Let \(c<1\) bound all
errors. For \(Q=\max q_l\) choose \(e>1\) with \(ce^Q<1\).
Subtract entries in \(H_1\) so that \(|Y_l|<e\), permitted by
additivity. Replacing \(hP\) by the approximating system
preserves the strict error and the top identity, the latter
because the change is at most \(c\) times the maximum.
Approximate the inputs and right sides within one strictly by
the fractions just described. For a common denominator \(f\)
replace the inputs \(z_l\) by \(Z_l=f^{Q/q_l}z_l\) and multiply
the equations by \(f^Q\), changing each coefficient by the
factor \(f^{Q-p^i Q/q_l}\). These exponents are nonnegative,
zero for the top terms. We have reduced to
\[
       Z_l\in S,\quad n_b\in R,\quad |A_b(Z)-n_b|<1
\]
with coefficients in \(R_0\). The next procedure also allows
lower coefficients in \(R^\circ\).

Start with \(V=0\) over \(R\). While \(d=\max_l|Z_l-V_l|^{q_l}>1\),
take in each maximizing component the leading Laurent monomials
of the coefficients of all its maximal section terms. Add
the resulting terms to \(V_l\). This strictly decreases \(d\)
and introduces no new section exponent in that component.
The maximum of \(|n_b-A_b(V)|\) before the step is exactly \(d\)
by the top identity and strict smallness of lower powers.
Thus there is a collected monomial of weight \(d\) in one
of these differences. It comes from the right side or from
a lower power of an earlier correction, since all top monomials
then had the earlier, larger weight. In particular each
positive logarithmic level is reached in a tree with roots
the positive logarithmic weights on the right and edges
\[
              u\longmapsto u/p^j+a,\qquad j>0,\quad a\le0 ,
\]
using only positive children and the finite list of shifts
from lower coefficient monomials.

Put \(\Gamma=\lambda(\mathbb Z^r)\). Keep only levels in the
finite set of classes
\(\mathcal C=\{q_l\gamma+\Gamma:\gamma\in\operatorname{supp}_\pi Z_l\}\),
as required by the unchanged section supports. There are finitely
many roots and nodes reached by a negative shift, since after
depth \(h\) every parent is bounded by the largest root times
\(p^{-h}\). Call this finite set \(S_0\). All levels are
\(\delta/p^i\) for \(\delta\in S_0\). Two identical classes at
indices \(i<j\) force \(\delta=\lambda(v)\) for \(v\in\mathbb Q^r\)
and \((1-p^{j-i})v/p^j\in\mathbb Z^r\). Thus
\(j\le b_\delta=\max(0,\min_{v_k\ne0}v_p(v_k))\), putting
\(b_\delta=0\) outside the rational span. As the levels decrease
strictly, at most \(\sum_{\delta\in S_0}(\#\mathcal C+b_\delta)\)
steps occur. Empty lists require no corrections.

Divide back by the powers of \(f\). An actual approximation
within one can now be improved strictly by immediacy, which
proves the assertion.
\end{proof}

\begin{example}[Length of the correction procedure]\ResultNode{Length of the correction procedure}\label{eq:strictsharp}
One root suffices to realize every bound \(b+m\), with
\(b\ge0,m\ge1\). Take \(M=H,\ n=b+m\), and if \(b>0\)
one variable with \(\log|y|=1\). Set \(w_i=y^{p^{b-i}}\)
for \(0\le i\le b\) in this case. Elsewhere set
\(w_i=\pi(p^{b-i})\), using no value variable when \(b=0\).
Use indices \(0\le i<n\). Put
\[
  Z=(w_1,\ldots,w_{n-1},w_{n-1}),\qquad
  A_i=X_i^{q_i}-a_i X_{i-1},\quad X_0=0,\quad 1\le i\le n,
\]
where \(q_i=p\) except \(q_n=1\). Use \(a_i=1\) except
\(a_{b+1}=\pi(1)/y\) when \(b>0,\ b+1<n\). Then the output is
\((w_0,0,\ldots,0)\) and the top map is isometric. The input
levels are \(p^b,p^{b-1},\ldots,p^{1-m}\) with exactly \(m\)
classes, and each step removes the next component. This
includes \(n=1\), when \(Z=(w_0)\).
\end{example}

\subsection{An exact matrix in the smaller field}

For a lower triangular invertible matrix \(A\) over an extension
\(E/D\) and a bounded degree family \(I\) over \(D\) put
\[
 R(A,I)=\{\bar f:\|f\|\le1,\ f\in E[X],\
                           f(AX)\in\operatorname{span}_E I\}.
\]
The norm is the coefficient maximum. This space commutes with
residue field extension. Indeed normalize a basis of the space
before reduction at a maximal absolute value minor of full rank,
so the new rows are integral by the minor formula and have
an identity pivot minor. Even after extension an integral row
in their span has integral coordinates. In particular woundness
is preserved and reflected on extending the valued field with
separable residue extension, by the specialization argument in
Theorem~\ref{eq:covariant}. It is also preserved and reflected
on multiplying \(A\) on the left by an integral lower triangular
matrix with integral inverse. This just changes residue variables
by its inverse, and conjugation preserves the unitriangular group.

Conversely, uniform preservation of woundness under any
specified valued extension forces its residue extension
\(L/k\) to be separable. Indeed otherwise take \(a_i\in k\)
independent over \(k^p\) and dependent over \(L^p\).
With identity matrix and a single lift by units the reduction
is the line of \(\sum_{i=1}^m a_i X_i^p\), with an unused
variable \(X_0\) first. A stabilizing lower unitriangular
curve over \(k^{\rm sep}\) must fix the form by the last
coefficient. Comparing the other coefficients forces every
lower entry zero by independence. Over \(L\), a relation
\(\sum a_i c_i^p=0\) gives the nontrivial substitutions
\(X_i\mapsto X_i+c_i T X_0\). Thus ascent even for these
lines is equivalent to separability.

\begin{theorem}[Exact descent]\ResultNode{Exact descent}\label{eq:exact}
Let \(D\subset E\) have residue extension \(L/k\) and satisfy
the conclusion of Theorem~\ref{eq:strictsystem} for one equation
with principal part isometric on \(E\), using \(D,E\) in place
of \(H_1,M'\). Suppose \(R(A,I)\) is wound. If for every
\(r>1\) there is a lower triangular \(A_r\) over \(D\) with
the diagonal of \(A\) and \(\|AA_r^{-1}\|\le r\), such a
matrix exists with both transitions integral if and only if
some lower unitriangular substitution over \(L\) carries
\(R(A,I)\) to a space defined over \(k\). In particular
existence is automatic for \(L=k\).
\end{theorem}
\begin{proof}
An exact matrix \(B\) gives the substitution
\(\overline{AB^{-1}}\), taking \(R(A,I)\) to \(R(B,I)\)
by integrality in both directions. This space descends
by the pivot argument above. Conversely lift a witnessing
substitution to a unitriangular \(H\) over \(E^\circ\).
Replace \(A\) by \(H^{-1}A\), preserving all the transition
bounds. Now \(R(A,I)\) is defined over \(k\) and still wound.
Its \(k\)-form is wound since a curve over a separable closure
persists after extending scalars.

For \(B=D,E\) use the \(k\)-algebra
\[
       S_B=\{(x_n):\limsup |x_n|\le1\}/
                         \{(x_n):\limsup |x_n|<1\}.
\]
Classes in \(S_E\) come from \(S_D\) precisely if the upper
limit of their distances from \(D\) is strictly less than one,
by approximating with a slightly larger strict bound.
Take \(A_n\) for losses decreasing to one and \(g_n=AA_n^{-1}\).
Their class \(g\) is lower unitriangular over \(S_E\), with
\(g_n^{-1}g_m\) defined over \(D\) for each pair.

Use the wedge \(w\) of a basis over \(k\) of this form, normalized at its
leading coordinate as in \ref{gl:integral}. Write
\(L(g)f=f(gX)\), also using \(L\) on the exterior power.
Then \(L(g)w\) has coordinates in \(S_D\).
Indeed lift the wedge by the integral basis above, with the
same leading normalization modulo the maximal ideal. Applying
\(L(g_n)\) gives a vector on the determinant line of the
space for \(A_n\), defined over \(D\). Its coordinate at
the leading index of \(w\) has class one by triangularity.
Dividing by this coordinate eventually gives a \(D\)-vector,
without changing its class.

Use the polynomial coordinate towers of \ref{gl:chartower},
starting with the full unitriangular group. On any remaining
positive dimensional tower containing \(g\) the largest
nonconstant coordinate of \(L(t)w-w\), with \(t\) variable
in that tower, is a nonzero character by triangularity.
Constancy of the orbit would give a nonconstant polynomial
curve in the stabilizer through the identity, by varying one
coordinate. Write this character as an additive polynomial
\(C\) on the first \(r>0\) characters \(y_l\) of a new
coordinate system, with anisotropic principal part. In
particular \(C(y(g))\in S_D\). We prove \(y_l(g)\in S_D\)
for every \(l\).

Use integral polynomial lifts of \(y_l\) and \(C\) over \(D\),
the latter additive with the same powers. Set
\(u_{ln}=\widehat y_l(g_n)\). The principal part of
\(\widehat C\) satisfies the norm identity. Its reduction
remains anisotropic over \(L\) by the shortest relation
argument in Theorem~\ref{eq:strictmodule} below, using just
our one-equation hypothesis. As in \ref{gl:aniso}, among maximizing terms divide by the largest tied
power \(x_h^{q_h}\), leaving inputs \(x_l/x_h^{q_h/q_l}\)
for the other ties and zero residues for smaller terms.
Now form the analogous sequence algebra with upper limit
\(\inf_N\sup_{m,n\ge N}|\cdot|\). The two classes from
\(g_n,g_m\) lie in the tower there. By the character law
the differences \(u_{lm}-u_{ln}\) agree in this algebra
with \(\widehat y_l(g_n^{-1}g_m)\), which are in \(D\).
Thus their distances from \(D\) have one bound \(c<1\) for
all \(l,\ m,n\ge N\). Fixing any such \(n\) and letting
\(m\) increase gives \(\operatorname{dist}(u_{ln},D)\le1\).
For sufficiently large \(n\), \(\widehat C(u_{\bullet n})\)
is at strict distance below one from \(D\). The assumed
one-equation property gives the same strict conclusion for
each input at this one index. With the difference bound
this yields a common strict bound on the whole tail.

In the new parametrization set the first \(r\) coordinates
equal to \(y_l(g)\), the others zero. The resulting matrix
\(h\) is over \(S_D\). Lift it to a sequence of unitriangular
\(h_n\) over \(D\), replacing \(A_n\) by \(h_n A_n\).
The new class \(gh^{-1}\) belongs to the smaller tower with
those characters zero. The quotient condition persists and
\(L(gh^{-1})w=L(h^{-1})L(g)w\) has coordinates in \(S_D\).
These identities use polynomial formulas over rings, including
rings with zero divisors. Induction on the tower dimension
ends with the identity class. All strictly lower entries are
eventually below one, and the geometric inverse is integral.
\end{proof}

\subsection{The presentation and local agreement}

Use \(K,\eta,L,J,N,P,P_0,\tau,\sigma,A\) as in
\S\ref{gl:hulls}, with \(K\) thick of absolute \(p\)-degree
\(n\). Assume the restriction of \(\tau\) gives virtual
coordinates on \(L\) after setting any extra variables to zero.
Write \(t\) for a \(p\)-basis of \(K\). The last level has
\(j=s<n\), with the first \(s\) entries orthogonal in the
sense that their box monomials are orthogonal over \(K^p\).
The layout is
\[
     t=(u_0,W,b,V,\ldots),\qquad
     s=\#u_0+\#W+\#b,\quad e'=\#V,\quad s+e'<n.
\]
Here \((u_0,V)\) is a basis over powers of the trivially
valued ground \(\kappa_g\) in the same box sense. The tuple
\((W,b)\) is Gauss over it, \(W\) of unit radii,
\(\log |b_i|\) rationally independent. Put \(t'=\eta(t_{<s})\)
and require \(t'\subset J\), with \(P_0\) algebraically closed.
Use a flag frame \(x=A_F v,\ v=\eta(h),\ h_0=x_0=1\)
as there, and dependent generators \(\eta(h^1)=a v\)
with \(a\) over \(J\).

\begin{lemma}[The common box]\ResultNode{The common box}\label{eq:commonbox}
The tuple \(t'\) is an orthogonal \(p\)-basis of \(J\).
For any \(\lambda_i\in P_0\) of norm \(|t'_i|\),
\(u_i=t'_i/\lambda_i\) give an orthonormal one.
\end{lemma}
\begin{proof}
Use the isometry \(L\otimes_{L^p}N^p\to N\) of
Theorem~\ref{eq:tensor}. The orthogonal monomials over \(L^p\)
retain their norm after extension to \(N^p\). The resulting independence over \(J^p\) and
\([J:J^p]=p^j\) give the claim. The scaling factors are
\(p\)-th powers in \(J\).

We recall two consequences for any finite orthogonal
\(p\)-basis. At every \(p\)-power \(q\) the same assertion
for the \(q\)-box follows by iterating the expansion.
It persists upon completion since the coefficient roots
of a Cauchy sequence are Cauchy by orthogonality, and
the finite maximum formula passes to limits. Under finite
separable extension \(E/D\) the basis assertion alone
persists. Indeed \(E=DE^q\) by separability and
\([E^q:D^q]=[E:D]\) gives independence by dimension.
\end{proof}

Specify the algebraic data of the frame. The anchor is
\(\kappa_g^{p^a}\subseteq C\subseteq\kappa_g\) with \(p\)-basis
\((s^0,s^*)\), where the fixed entries are among \(t_{<s}\)
and \(s^*=V^{p^a}\). Its map \(\alpha:C\to J\) agrees with
\(\eta\) on \(s^0\), is uniformly within \(\rho_0<1\) of it
on \(C\), and within \(\rho<1\) on \(s^*\).
Use \(\rho\ge0\), increasing it if necessary. Assume
\(K=\operatorname{Frac} C[h,h^1]\), with defining polynomials
\(f_i\) over \(C\). Each moving anchor occurs among the
generators. There are distinguished rows of \(a\) equal to
\(t'_i e_0\), where \(e_0\) is the first coordinate row. The
corresponding dependent generators are \(t_i\), \(i<s\).
Suppose \(C[h,h^1]\) is spanned over its \(p\)-th powers by
the box of those distinguished generators and \(n-s\) further
elements \(y\) represented by polynomials in the generators.

Write \(U=(1,X_1,\ldots,X_{m-1})^{\rm t}\), \(m=\#h\).
The moving generator lists are
\[
        h(X)=A_F^{-1}U,\qquad h^1(X,Y)=Y+a A_F^{-1}U .
\]
Use a coefficient homomorphism \(\alpha_T:C\to J[[X,Y]]\)
constant at \(\alpha(s^0)\) on the fixed basis entries and
equal to the corresponding displayed generators on the moving
entries. Require that at radii \(R\ge1,\ 0\le\epsilon<1,\ \rho R<1\)
all its values are restricted and within a common strict bound
below one of \(\alpha\) for the weighted norm, with \(\epsilon=0\)
meaning \(Y=0\). Denote the substituted relations by \(r_i\)
and the substituted additional polynomials by \(w\), writing
a superscript zero for setting \(Y=0\). Require
\[
      \ker(J\langle X\rangle\to P,\ X\mapsto x)
                         =(r_i^0,X_0-1).
\]
The space \(W_d\) under test consists of the reductions of
integral elements of this ideal whose \emph{reductions} have
degree at most \(d\). The proof works for any such cutoff.

For isometries \(T_1,T_2\) from \(J\) to a common field, write
\(A_i=T_i(A_F),\ a_i=T_i(a)\), \(B=A_1 A_2^{-1}\).
Call them linked when they agree on \(\alpha(s^0)\) and have
a common strict difference bound below one throughout
\(\alpha(C)\). Use the entrywise maximum for matrices.

\begin{theorem}[Local agreement]\ResultNode{Local agreement}\label{eq:rigid}
There are \(R_1>1,\epsilon_1>0\) such that for any linked pair
agreeing on the distinguished entries,
\[
          \|B\|\le R_1,\quad\|a_1-a_2\|\le\epsilon_1
                   \quad\Longrightarrow\quad a_1=a_2 .
\]
In this and the next proof the quotient norm of an orthonormal
family modulo the specialized relations remains orthonormal
after complete isometric extension of coefficients.
\end{theorem}
\begin{proof}
Since \(J\) is spherically complete, Lemma~\ref{eq:normalized}
preserves the lower bound modulo the fixed specialized relations,
even when the quotient infimum is unattained. The upper bound
follows by scalar extension on each member and the triangle
inequality.

At \((x,0)\) the coefficient map equals \(\eta\) on \(C\).
Indeed both agree on the \(p\)-basis and their uniform strict
bound improves to its \(q\)-th power in each \(q\)-box.
Thus \(r_i(x,0)=0,\ w(x,0)=\eta(y)\).
The tuple \((t_{<s},y)\) is a \(p\)-basis of \(K\), since
spanning passes to fractions by multiplying the denominator
up to a \(p\)-th power, and the number of monomials is \(p^n\).
By Theorem~\ref{eq:tensor}, \((u,\eta(y))\) has independent
box over \(N^p\). This is the only independence needed below.

Take fixed \(R>1,\epsilon\in(0,1)\) with \(\rho R<1\).
In the Tate algebra for these radii let
\(\mathfrak a=(r_i,Y_{\rm dist},X_0-1)\), using just the
distinguished \(Y\)-entries. Modulo this ideal every member
has an expansion
\[
                    \sum_{I,J'<p} u^I w^{J'} g_{I,J'}^p .
\]
Indeed group series exponents modulo \(p\) and expand
coefficients in the \(u\)-box. For an exponent remainder \(S\)
the weighted norms of the remaining root coefficients raised
to \(p\) are bounded by the original weighted terms divided
by the weight of \(S\), hence decay. The finitely many
remaining monomials in \(X,Y\) are polynomials over \(J\)
in the two displayed lists modulo \(X_0-1\). Apply the assumed
polynomial spanning to each monomial in those lists, transferring
the resulting identity modulo the \(f_i\) by \(\alpha_T\).
Distinguished entries are constants modulo \(\mathfrak a\).
Expand remaining scalar factors on \(u\). The finitely many
fixed expansions give \(\|g_{I,J'}\|^p\le c\|G\|\) with \(c\)
independent of the original series \(G\).

Let \(I'\) be the kernel of evaluation at \((x,0)\) in this
quotient. For a member of the kernel the independence just
proved forces each root to vanish on evaluation, so
\(I'=(I')^2\). The ring is Noetherian by scaling to unit
radii and \cite[\S2.3]{eqBosch}. The determinant argument
\cite[Tag \stacks{00EH}]{Stacks} gives \(e\) with value one
annihilating \(I'\). Lift to a series. By the asserted kernel
at \(Y=0\), \(1-e(X,0)\) is a combination of the specialized
relations and \(X_0-1\). Truncate its multipliers to polynomials
with total error at most \(1/2\) and restore \(Y\) in the
relations. The resulting difference from \(1-e\) has norm
at most \(3/4\) for \(1<R_1\le R,\ 0<\epsilon_0\le\epsilon\)
sufficiently close to \(1,0\). Indeed the tail at the initial
radii is small and only finitely many terms remain.
Thus in every complete contractive evaluation at these new
bounds killing the relations and distinguished variables,
\(e\) is a unit by geometric inversion. Such an evaluation
kills the whole original kernel.

In the completed target Tate algebra put
\[
       X\mapsto BU,\qquad Y\mapsto G U,\qquad
                     G=(a_2-a_1)A_2^{-1}
\]
after applying \(T_1\). Choose \(\epsilon_1\) with
\(\epsilon_1\max(1,\|A_F^{-1}\|)\le\epsilon_0\). The two
generator lists now coincide with those for \(T_2\) at
\(Y=0\), by matrix cancellation. The two coefficient maps
agree on the anchor basis. The given weighted inequalities
and linkage give a uniform strict difference, improving
to zero as before. Thus the relations map to \(T_2(r_i^0)\).
The distinguished \(Y\)-entries and \(X_0-1\) go to zero.
Pass to the quotient by the closure of the specialized ideal,
a complete ring with its quotient norm. The preceding kernel
assertion shows \(GU=0\) there since each \(Y\)-entry originally
vanished. The components of \(U\) are orthonormal in this
quotient by evaluation at \(x\) over \(J\) and the retraction
argument. Hence \(G=0\).
\end{proof}

\subsection{The moving window}

\begin{theorem}[A single coefficient inequality]\ResultNode{A single coefficient inequality}\label{eq:window}
Suppose \(W_d\) is wound. There exist \(C_0,t_0>0\) such that
for every linked pair agreeing on \(a\), into any common valued
field \(E\), the hypotheses
\[
 \|B\|\le e^{t_0},\qquad
 \max_I|b_I|^p\le e^\mu\left|\sum_{I<p}T_1(u)^I b_I^p\right|
                           \quad (b_I\in E),\qquad\mu\ge0
\]
imply \(\max(\|B\|,\|B^{-1}\|)\le e^{C_0\mu}\). The constants
are independent of the choice of orthonormal \(p\)-basis \(u\)
of \(J\). The embeddings may differ on \(P_0\).
\end{theorem}
\begin{proof}
An orthonormal basis change between boxes and its inverse are
integral over \(J^p\). Taking roots gives an integral change
with integral inverse on the coefficient arrays, so fix \(u\).

Lift a basis of \(W_d\) and a complementary basis in all
polynomials through degree \(d\) to integral polynomials
\(G_i,C_l\) of those degrees. Their coefficient matrix and
inverse are integral. The \(C_l\) are orthonormal modulo the
specialized ideal. Indeed a normalized combination has nonzero
reduction outside \(W_d\), so cannot be within norm below one
of the ideal. This persists in every complete target by
Theorem~\ref{eq:rigid}. For \(G_i\) choose integral restricted
relations with the same reductions. Truncate the multipliers
to polynomials with error still below one. The resulting
relations \(G_i'\) are restricted at some radius above one.
Consequently there are common \(R>1,\ 0<\delta<1,\ \rho R<1\)
with
\[
                        \|G_i-G_i'\|_R\le\delta ,
\]
by controlling the tails first as in Theorem~\ref{eq:rigid}.

For \(1\le\|B\|=r\le R\) the substitution of that proof has
\(Y=0\), since the pair agrees on \(a\). Thus
\(T_1(G_i)(BX)\) has quotient norm at most \(\delta\) modulo
the second specialized ideal. Indeed one can first set
\(X_0=1\), since the difference for a polynomial is a multiple
of \(X_0-1\). Expand in \(T_2(G_j),T_2(C_l)\). All coordinates
have norm at most \(r^d\) by the integral inverse, and the
complementary coordinates have norm at most \(\delta r^d\),
using orthonormality and the quotient bound on \(T_2(G_j)\).
All quotient arguments may be made in the completion.

If the forward estimate failed, choose counterexamples with
\[
    0<s_n=\log\|B_n\|\le(\log R)/n,\qquad
                  0\le\mu_n/s_n<1/n .
\]
In a free ultralimit use the ring of sequences of target
elements with bounded \(|b_n|^{1/s_n}\), and divide by sequences
on which this expression has ultralimit zero. This gives a
valued field. Indeed the ultralimit is multiplicative and
ultrametric, and a nonzero class can be inverted on a member
of the ultrafilter with a positive lower bound, using zero
elsewhere. Both embeddings induce trivially valued embeddings
\(\phi_i\) of \(\widetilde J\) there by taking integral lifts.
The first coefficient inequality passes to the limit with
constant one, so the image of \(\bar u\) stays \(p\)-independent
even in the residue field. A dependence there would lift to a
sum of norm below one with a unit root coefficient. This is
the separability hypothesis used in the proof of
Proposition~\ref{gl:aniso}. Its conclusion for principal forms
and Theorem~\ref{gl:integral} thus apply even without spanning
or supplementary entries.

The limiting triangular matrix \(B_*\) has diagonal of unit
norm. Its substitution takes \(\phi_1(W_d)\) into the span
of \(\phi_2(W_d)\), as the complementary bound becomes
\(\delta^{1/s_n}e^d\) tending to zero. Inclusion of the
extended spaces is equality by dimension. Remove the diagonal
\(D\) on the right. The unitriangular \(B_*D^{-1}\) takes
the first span to the second followed by substitution
\(D^{-1}X\). This last space has an integral monic triangular
basis, obtained by rescaling each leading term of an echelon
basis over the second trivially valued field. Hence \(B_*\)
is integral by Theorem~\ref{gl:integral}. Its norm is \(e\),
a contradiction. Finally the triangular inverse has norm
at most \(\|B\|^{\max(1,m-1)}\) by removing diagonal units
and taking the finite geometric inverse. Increase \(C_0\)
accordingly.
\end{proof}

For comparison with \cite[Input 8.9]{LU}, the coefficient
test on the second embedding is dispensable. Triviality of its
residue embedding in the preceding proof matters. Embed
\(\mathbb F_p(t)\) into
\(\mathbb F_p(s^{1/p^\infty})(T)\) with the \(s\)-adic norm
and \(T\) a Gauss unit, first by \(t\mapsto T\), then by
\(t\mapsto s^{-1}\). The first is trivially valued and \(T\)
is an orthonormal \(p\)-basis by grouping exponents. The line
of \(X_1+tX_0\) is wound, but its two images are related by
the shear of entry \(s^{-1}-T\), of norm above one.

\begin{theorem}[A finite separable test]\ResultNode{A finite separable test}\label{eq:pairfield}
Call a pair on \(J\) compatible when it agrees on \(t',a\)
and both transitions are integral. Let \(J\subset E\) be any
complete extension and \(D\subset E\) a closed field containing
\(t'\) and the image of a map \(\alpha':C\to D\) uniformly
within \(\rho'<1\) of \(\alpha\). If \(W_d\) is wound, there
is a finite separable simple extension \(D_1/D\) in \(E\)
such that all pairs on \(E\) over \(D_1\) restrict to compatible
pairs on \(J\).
\end{theorem}
\begin{proof}
Represent a point of \(\Sigma_D(E)\) by a pair \(f,g\)
with target enlarged to a complete algebraically closed field
\(\Omega\). We perturb both embeddings to obtain the
basis inequality. Use \(u_i=t'_i/\lambda_i\) from
Lemma~\ref{eq:commonbox} and its Taylor map \(\theta\).
Into the completed Gauss field of variables \(Z\) of common
radius \(0<r<1\) over \(\Omega\) take
\[
     T_1=f_*\theta(Z),\qquad
     T_2=g_*\theta\big((f(\lambda_i)Z_i/g(\lambda_i))_i\big).
\]
Taylor contraction and the constant terms give isometries.
Both agree on \(t'\) as the \(\lambda_i\) are perfect powers
of every order, and \(t'_i\) now has linear term
\(f(\lambda_i)Z_i\). The pair is linked with constant
\(\max(\rho',r)\), inserting the common value on
\(\alpha'(C)\) for constant terms. The \(Z\)-box over powers
is orthogonal with weights \(r^{|I|}\) by grouping exponents,
clearing denominators by \(p\)-th powers and passing to the
completion on root coordinates. Translation by the integral
constants \(f(u_i)\) and its inverse have integral box matrices
over \(\Omega^p=\Omega\). Thus the first coefficient test has
loss \(r^{-j(p-1)}\), sharp by the product of the
\((T_1(u_i)-f(u_i))^{p-1}\).

Let \(L_x(r)=\|B\|\) and \(d_x(r)=\|a_1-a_2\|\) for this
perturbation of a point \(x\). These functions are continuous
jointly in the point and radius. Every series coefficient is
a finite combination of products \(f(b)g(b')\) for fixed
\(b,b'\in E\), including the scale ratios and using
\(T_2(A_F)^{-1}=T_2(A_F^{-1})\). Its norm is evaluation on
a fixed tensor. The coefficients are uniformly bounded by
the original matrix norms and their products, so truncations
give uniform approximation on \(r\le r_1<1\).

Choose \(1<b<\min(R_1,e^{t_0})\) from the previous theorems.
Take \(r_0<1\) close enough to one that
\(r_0^{-C_0 j(p-1)}<b\). The open conditions
\[
                    L_x(r_0)<b,\qquad d_x(r_0)<\epsilon_1
\]
give \(d_x(r_0)=0\) by local agreement. Thus the series
coincide and \(d_x(r)=0\) for all radii. Whenever \(r\ge r_0\)
and \(L_x(r)\le b\), Theorem~\ref{eq:window} now gives
\(L_x(r)\le r^{-C_0j(p-1)}<b\). Continuity prevents crossing
\(b\). Letting \(r\) increase to one bounds every coefficient
of the transition by one. Thus the open conditions are
equivalent to \(L_x(r_0)\le1,\ d_x(r_0)=0\), a closed test
containing the diagonal. Apply Lemma~\ref{eq:clopen} and
the primitive element theorem \cite[Tag \stacks{030N}]{Stacks}.
The constant terms give the required assertions since an
integral triangular matrix with unit diagonal entries in the
valuation ring has integral inverse.
\end{proof}

\subsection{When an anchor has been removed}

\begin{theorem}[Positive removed count]\ResultNode{Positive removed count}\label{eq:endpos}
For \(e'>0\) every \(W_d\) as above is unwound.
\end{theorem}
\begin{proof}
Let \(r=(1+\rho)/2\) and take a Gauss element \(Y\) of radius
\(r\) over \(J\) in \(P\), using the cardinal bound in
\S\ref{gl:hulls}. Change \(\alpha\) on each \(s^*_i\) by
adding this same \(Y\), fixing all \(s^0\). There is a
homomorphism \(\alpha'\) on \(C\) with these values within
\(r\) of \(\alpha\). Indeed in the \(q\)-box keep the old
map on the powers and substitute the prescribed values. The
product error is at most \(r^q\) from the carries, and expanding
the roots at the next stage changes the result by at most
\(r^q\). Take limits.

The fixed tuple exhausts \(u_0\) up to order. Its length
follows by computing \([\kappa_g:C^p]\) in two ways, since
\(\kappa_g/C\) is finite by the power inclusion. Each fixed
entry is in the ground, ruling out the Gauss entries.
Take \(D=\overline{\alpha'(C)(\eta(W),\eta(b))}\subset P\).
This contains \(t'\). Every nonzero member is approximable
by \(J\) with error strictly smaller than its norm. For
polynomials compare first with coefficients via \(\eta\),
at cost at most \(\max(r,\rho_0)<1\) times the Gauss maximum.
This proves the norm formula. Replacing coefficients by
\(\alpha\) then gives the approximation. Pass to quotients
and limits. No auxiliary value is needed to ensure nontrivial
valuation since Lemma~\ref{eq:clopen} allows trivial valuation.

Suppose \(W_d\) wound and take \(D_1\) by
Theorem~\ref{eq:pairfield} for \(E=P\). The Gauss law for
\(Y\) over \(J\) implies it over \(D\) by the approximation.
It persists over \(D_1\). If no positive power of \(r\)
is a value over \(D\), this remains true over a finite
extension by finite index and the maximum is unique.
Otherwise \(r^h=|z|\) for \(z\in D\) and \(h>0\), and
\(\overline{Y^h/z}\) stays transcendental under the finite
residue extension. For the least \(d'>0\) with \(r^{d'}=|z'|\)
over \(D_1\), the analogous residue is transcendental too,
since \(d'\mid h\). Dividing by a maximal term and reducing
proves the Gauss law. Thus two isometric embeddings of \(P\)
over \(D_1\) can move \(Y\) a distance \(r\). Take a new
independent Gauss variable of that radius over \(P\), send
\(Y\) to it over \(D_1\), then extend in a large common field
as in Theorem~\ref{eq:simtrans}.

For a moving entry let \(\eta(s^*_i)=\beta v\), where
\(\beta\) is a coordinate row or a row of \(a\). With
\(z=\alpha(s^*_i)\), the row
\(w=(\beta-z e_0)A_F^{-1}\) has norm at most \(\rho\)
by orthonormality of \(x\). Applying the embeddings \(T_i\)
and using agreement on \(\beta\) gives
\[
             (T_2(z)-T_1(z))e_0=T_1(w)B-T_2(w),
\]
since \(e_0A_2^{-1}=e_0\). Thus the difference has norm at
most \(\rho\), whereas agreement on \(z+Y\) makes it \(r\).
This contradiction settles the positive case.
\end{proof}

\subsection{The pair field with no removed entries}

Assume now \(e'=0\). We need two further properties of the
fibre in \S\ref{gl:hulls}. First assume that every isometric
automorphism of \(P\) fixing \(L\) has an action as in
Proposition~\ref{gl:hullring}, with its series orthonormality
on the frame. Second assume there is an integral centred
substitution in \(\tau\) killing \(s=\tau(u)-u\), into
\(d'=n-j>0\) variables \(Z\), giving a homomorphism
\(\mathcal E\) on \(N\). Require the series on each \(l\in L\)
to be restricted with
\(\|\mathcal E(l)-l\|<|l|\) for \(l\ne0\). Suppose their
\(J\)-linear span contains \(d'\) integral series giving an
isometric substitution on the polynomial ring over \(P\)
with the unit Gauss norm.

\begin{proposition}[The smallest field of compatibility]\ResultNode{The smallest field of compatibility}\label{eq:intersection}
Suppose \(W_d\) wound. Put
\(D=\overline{\eta(\kappa_g)(\eta(W),\eta(b))}\).
There exists a unique closed intermediate field \(H\) between
\(D,J\) such that a pair on \(J\) over \(D\) is compatible
exactly when it agrees on \(H\). Moreover
\[
           H\subset \overline L,\qquad
           [H:D]<\infty,\quad H/D\ \text{separable}.
\]
It contains all entries of \(a\).
\end{proposition}
\begin{proof}
Here \(C=\kappa_g\), since its full \(p\)-basis occurs in that
of \(K\). Indeed if \(x^p\in C\) for \(x\in K\), its expansion
in that subbox over \(C^p\) has only a constant term by
independence over \(K^p\). Thus \(x\in C\), and iterate from
\(\kappa_g^{p^a}\). The maps \(\eta,\alpha\) agree throughout
by their uniform bound and box expansion. Thus \(D\subset J\)
and Theorem~\ref{eq:pairfield} gives \(D_1/D\) in \(J\).

Every pair on \(N\) agreeing on \(L\) restricts to a compatible
pair. In fact the field generated by the two images is small.
By Proposition~\ref{eq:reserve} embed it into \(P\) over the
first copy and extend the second map to an automorphism \(g\)
over \(L\).
In the associated action on \(\mathcal R\) use the formula
of Theorem~\ref{eq:curve} for the integral transition
\((S_g\theta)(A_F)\theta(A_F)^{-1}\). Its constant term is
\(g(A_F)A_F^{-1}\), with diagonal units. Since \(av\) has
entries in \(L\), the rows
\[
              \big((S_g\theta)(a)-\theta(a)\big)\theta(A_F)^{-1}
\]
give zero on \(\tau(x)\) through \(\sigma\).
Series orthonormality makes each row zero. Taking constant
terms proves agreement on \(a\) and hence compatibility.

Let \(D_2/D\) be a finite Galois closure of \(D_1\) in \(P\).
For pairs on \(P\) over \(D\), compatibility on \(J\) depends
only on the relative automorphism of \(D_2\), obtained by
restricting both maps and writing the second as the first
composed with that automorphism. Indeed identify the first
copies of \(D_2\) of any two realizations in a larger joint
field by isometric extension. Their second copies now also
agree. Both first maps are compatible as they agree on \(D_1\),
and so are the second maps. Use symmetry and transitivity
of compatibility by cancellation of the intermediate matrix.
All automorphisms occur by uniqueness of norms over complete
\(D\) and extension. The compatible ones form a subgroup by
the same identification, matching a second copy to a first
copy for products. It contains \(\operatorname{Gal}(D_2/D_1)\).

It also contains \(\operatorname{Gal}(D_2/(D_2\cap\overline L))\).
Combine such an automorphism with the identity on \(\overline L\)
by linear disjointness as in Lemma~\ref{eq:clopen}. The combined
map is isometric by completeness of \(\overline L\), and
extending gives compatibility by the preceding calculation on
\(N\). The fixed field \(H\) of the subgroup therefore lies
in \(D_1\cap\overline L\). By Galois correspondence it gives
the asserted equivalence, extending any given pair on \(J\)
to the larger domains in a common valued field.

The tuple \(t'\) is a basis over powers in \(D\) by grouping
exponents in the Gauss layout, clearing denominators and
completing on the root coordinates using Lemma~\ref{eq:commonbox}.
It remains so in \(H\) by separability. Indeed \(H=DH^p\)
as the remaining extension would be both purely inseparable
and separable, and independence holds even in \(J\).
Apply Lemma~\ref{eq:pairs} to \(H,J\) to put all entries of
\(a\) in \(H\). Any other such closed field \(H'\) is contained
in \(H\) by the same argument. Conversely each automorphism
over \(D_2\cap H'\) combines with the identity on \(H'\) as
above, forcing \(H\subset H'\). The same proof shows for
arbitrary intermediates that compatibility of all pairs over
them is equivalent to containing \(H\) in their closure.
\end{proof}

\begin{lemma}[A dense field of Laurent monomials]\ResultNode{A dense field of Laurent monomials}\label{eq:monomialfield}
This \(H\) has the form \(\overline{F(y)}\) of
Theorem~\ref{eq:strictsystem}.
\end{lemma}
\begin{proof}
Put \(F_0=\eta(\kappa_g)(\eta(W))\). The Gauss layout gives
trivial valuation there and
\(\widetilde D=F_0,\ \Gamma_D=\log|D^\times|
=\sum\mathbb Z\log|b_i|\). The residue extension in \(H\)
and the value index are finite since independent residues lift
to independent units and distinct value classes give independent
elements. The residue box of \(u_0,W\) remains independent over
powers by orthogonality in \(H\). Computing the degree over
\(F_0^p\) in two ways gives equality of the \(p\)-degrees
of \(\widetilde H,F_0\), so these entries remain a basis and
the residue extension is separable. Lift a primitive generator
by its separable equation over \(F_0\) in the complete field
\(H\). This gives a trivially valued field \(F\) of all residue
representatives.

The value index is prime to \(p\). Otherwise a nonzero
\(b\)-exponent in the \(p\)-box would give a monomial with
the norm of some \(p\)-th power \(z^p\) in \(H\), after
absorbing multiples of \(p\) into \(z\). Express the residue
of the ratio on the preceding residue box, then multiply a
lift by \(z^p\). This approximates the original monomial with
strictly smaller error than its norm by terms with zero
\(b\)-exponent, contradicting orthogonality.

Choose \(y_i\) of logarithmic norms a basis of the free
abelian group \(\Gamma_H\). Write
\(\eta(b_i)=c_i y^{v_i}\epsilon_i\), \(c_i\in F^\times\),
\(|1-\epsilon_i|<1\). The determinant of \((v_i)\) has
absolute value the index just considered. Its power map on
principal units is bijective by simple-root lifting. The
adjugate formula therefore lets us absorb \(\epsilon_i\)
simultaneously into the \(y\)'s. Now \(\overline{F(y)}\)
contains \(D\) and has the residue field and value group of
\(H\). This field is defectless. The rational field over
trivially valued \(F\) has no transcendence defect by
independence of the values. Apply Kuhlmann
\cite[Theorems 1.1 and 2.14]{eqK} to the field and its
henselization, then \cite[Theorem 5.2]{eqKcomp} to their common
completion. With no value variables the norm is trivial and
the conclusion immediate. Thus the finite immediate extension
to \(H\) is trivial.
\end{proof}

\begin{proposition}[Norm of every finite Taylor functional]\ResultNode{Norm of every finite Taylor functional}\label{eq:taylornorm}
Suppose the contractive Taylor map \(\mathcal E\) fixes a
coefficient field \(J\) of full value group, preserves constant
terms and takes the integral generators \(x_i\) to restricted
series. In the closed algebra \(A\) over \(J\) generated by
this finite tuple suppose every integral element has an
integral restricted presentation. Put
\(W=\widehat{\operatorname{Frac}(A)}\),
\(\Delta_i=\mathcal E(x_i)-x_i\).
For any \(P\)-linear combination \(\Lambda\) of coefficient
functionals through order \(N\),
\[
 \sup_{y\in W^\circ}|\Lambda(\mathcal E(y))|
   =\max_{|\beta|\le N}|\Lambda(\mathcal E(x^\beta))|
   =\max_{|\beta|\le N}|\Lambda(\Delta^\beta)|.
\]
On a downward closed set of nonzero indices the largest
coefficient norm on \(W^\circ\) is the largest among the
\(\Delta_i\) there, with empty maximum zero. The following
are equivalent.
\begin{enumerate}
\item Every \(\mathcal E(x_i)\) has constant reduction.
\item The Taylor series are uniformly restricted on \(W^\circ\).
\item They are uniformly restricted on \(A^\circ\).
\item Each element of \(W\) has restricted Taylor series.
\end{enumerate}
Here uniformity means that for each positive threshold only
finitely many indices ever reach it on the indicated set.
\end{proposition}
\begin{proof}
All series on \(A\) are restricted by scaling and truncating
a presentation, using completeness of the Tate algebra
\cite[\S2.2]{eqBosch}. Scale an integral fraction by a common
scalar to give its denominator norm one. Translate numerator
and denominator presentations by \(x\), obtaining integral
series in \(T\) with denominator constant term a unit.
Invert formally and substitute \(T=\Delta\). Only
\(|\beta|\le N\) contribute through order \(N\) since
\(\Delta\) is centred. This bounds the supremum by the last
maximum, also on passing to limits. The binomial change to
the middle family is integral in both directions, and the
monomials are allowed inputs. At a nonzero index every product
uses a nonconstant coefficient at a smaller or equal index,
giving the downward closed assertion by restrictedness.

Constant reduction gives
\(\rho=\max_i\|\Delta_i\|<1\). The products of length \(d\)
have norm at most \(\rho^d\), leaving only finitely many
restricted series to test at any positive threshold.
Conversely a unit nonconstant coefficient on \(x_i\) gives
unit coefficients at unbounded orders on \(x_i^{p^h}\).
Also \(|x_i|=1\), so reduction of the inverse series is
the formal inverse of a nonconstant polynomial, excluding
restrictedness on \(x_i^{-1}\).
\end{proof}

\begin{proposition}[The obstruction from the vertical tuple]\ResultNode{The obstruction from the vertical tuple}\label{eq:obstruction}
Choose a multiplicative section \(\pi\) of logarithmic norms in
\(P_0\) and put \(H_1=\overline{H(\pi)}\subset J\).
For any matrix \(D'\) over \(H_1\) with \(m\) columns such that
\(B=D'A_F^{-1}\) is integral, one has
\[
                  \operatorname{rank}\bar B\le m-(n-j).
\]
In particular no invertible matrix over \(H_1\) has both
transitions with \(A_F\) integral.
\end{proposition}
\begin{proof}
A section exists by choosing representatives of a rational
basis of \(\mathbb R\) and successive compatible factorial roots
in \(P_0\). For distinct \(\gamma_i\) the scalar Gauss formula
holds for the section over \(H\). Indeed among ties in
\(\max_i e^{\gamma_i}|a_i|\), \(a_i\in H\), the values of
nonzero coefficients are distinct. Separate their logarithms
modulo \(q\Gamma_H\) by a sufficiently high \(p\)-power \(q\),
possible by freeness. In the orthogonal \(t'\)-box over
\(H^q\) distinct tied inputs can share no maximizing monomial.
After multiplying by \(\pi(\gamma_i)\in J^q\), orthogonality
of this same box in \(J\) proves the formula.

Write \(d_i=(A_F)_{ii},\ c_i=|d_i|^{-1}\),
\(M_0=\operatorname{diag}(d_i^{-1})A_F\).
Compatibility over \(H\) means the weighted pair distances of
\(M_0\) are at most one. By Theorem~\ref{eq:simtrans}
take unitriangular \(U\) over \(H\) with both transitions
bounded entrywise by \(r c_i/c_l\), for arbitrary \(r>1\)
by taking a sufficiently small loss in that metric.
Since \(|w M_0 v|=\max|w_i|c_i=|w|_c\), the norm
\(|wUv|\) lies between \(r^{-1}|w|_c\) and \(r|w|_c\).
For rows \(w_i\) over \(H\), apply the scalar formula in
each coordinate of \(w_i U^{-1}\). This gives
\[
       \max_i e^{\gamma_i}|w_i v|
         \le r^2\left|\sum_i\pi(\gamma_i)w_i v\right|.
\]
Let \(r\) decrease to one, giving equality without the loss.

The map \(\mathcal E\) fixes \(J\) by substitution on its
basis and box uniqueness. Its strict coefficient bound on
\(L\) extends to nonzero elements of \(\overline L\) by
contractivity and approximation at strictly smaller error
than the input norm. Hence it holds on \(w_i v\). By the
row Gauss equality and finiteness it also holds on every
nonzero sum just displayed. Clear a common section denominator,
fixed by \(\mathcal E\), and approximate the coefficients
in \(H_1\) to recover strictness on the whole \(H_1\)-span
of \(v\). In particular the series on \(D'v=Bx\) have
constant reductions.

Put \(X_i'=\overline{\mathcal E(x_i)}\in\widetilde P[Z]\),
polynomials since the series are restricted. Every integral
member of \(A\) reduces under \(\mathcal E\) to a polynomial
in these \(X'_i\) by a normed presentation. In particular
this holds for the given \(n-j\) integral fibre series, whose
constant terms lie in \(J[L]\). Their reductions are algebraically
independent over \(\widetilde P\), since a relation would lift
to a polynomial of norm one giving a restricted series of norm
below one, against isometry. Hence the \(X'_i\) generate
a field of transcendence degree exactly \(n-j\) over
\(\widetilde P\), the number of variables. Thus their classes
modulo constants span a space of dimension at least \(n-j\).
Every row of \(\bar B\) kills them, as claimed.
\end{proof}

\begin{corollary}[A single leading column]\ResultNode{A single leading column}\label{eq:firstcolumn}
Under the additional residue and power hypotheses of
Proposition~\ref{gl:leadscalar} with its last condition,
each nonzero row \(u\) of \(B\) has \(|u_i|<|u_0|\)
for \(i>0\), even without integrality. The maximum residue
rank for integral \(B\) is one.
\end{corollary}
\begin{proof}
The required finite generation bound follows by reducing
normed presentations in \(A\), which puts all normalized
residues of members of \(L\) in
\(\widetilde J(\bar x_0,\ldots,\bar x_{m-1})\).
Thus every nonzero element of \(L\), hence of \(\overline L\),
is strictly closer to some element of \(J\) than to zero.
By the row Gauss equality above this passes to the \(H_1\)-span
of \(v\), exactly as for the strict Taylor bound. Indeed
choose an approximant separately for each coefficient
\(w_i v\in\overline L\), multiply by the section terms and sum.
Division by the common denominator in \(J\) and approximation
of finitely many coefficients preserve the assertion.
Apply this to \(ux\), of norm \(\|u\|>0\) by orthonormality.
Subtract the approximating scalar in position zero, where
\(x_0=1\). By the same orthonormality all other entries are
strictly smaller than \(\|u\|\). The first coordinate row
itself occurs since \(A_F\) has first row \(e_0\).
\end{proof}

\begin{theorem}[No removed entries]\ResultNode{No removed entries}\label{eq:endzero}
Under the two fibre conditions above, with \(e'=0\),
every \(W_d\) is unwound.
\end{theorem}
\begin{proof}
Suppose otherwise. First obtain a bounded degree family \(I\)
over \(H\) with \(R(A_F,I)\) wound. The coefficient map at
\(Y=0\) equals \(\eta\) on \(C\) by the uniform bound and
agreement on its whole basis. Hence the specialized relations
on putting \(X=A_F V'\), modulo \(V'_0-1\), become
\(f_i^\eta(V',aV')\) over \(H\) by Proposition~\ref{eq:intersection}.
Lift a basis of \(W_d\) and truncate all restricted multipliers
to polynomials with errors below one as before. Use for \(I\)
the finitely many monomial multiples of these transformed
relations and \(V'_0-1\) occurring in the expanded lifts.
Then \(R(A_F,I)\) contains \(W_d\), and its part in degrees
at most \(d\) equals \(W_d\), since inverse substitution carries
the whole span into the specialized ideal. This intersection
commutes with scalar extension. A stabilizing curve of the
larger space preserves this part by degree, proving woundness.

Use Lemma~\ref{eq:monomialfield} to embed \(H\) in the Hahn
field \(M\) over \(F\) with value group that of \(H\), sending
\(y_i\) to monomials. This is isometric by distinct values.
The extension is immediate by leading monomials and \(M\) is
spherically complete by the nested initial segments argument
of \S\ref{fr:hahn}. The final argument of
Lemma~\ref{eq:boxchanges} also preserves the orthogonal
\(p\)-basis \(t'\) here. Give root coordinate \(I\) weight
\(|(t')^I|^{1/p}\). Balls in the span are still products
of balls, and immediacy improves every nonzero remainder.

Adjoin the formal Gauss section to \(M\) as in
Theorem~\ref{eq:strictsystem}, giving \(M'\).
Its subfield over \(H\) with section and completion is
identified with \(H_1\) by the scalar formula. The normalized
tuple \(t'_i/\pi(\log|t'_i|)\) is an orthonormal \(p\)-basis
of \(H_1,M',J\). In the first two fields this follows by
grouping finite section sums at each section exponent and
using divisibility of the section by \(p\)-th powers, then
clearing denominators by \(p\)-th powers and completing on
root coordinates. For \(J\) use Lemma~\ref{eq:commonbox}.

We can compare \(J,M'\) in one extension over \(H_1\) with
this same orthonormal basis. First embed them over \(H_1\)
into an algebraically closed valued field \(\Omega\).
Take their Taylor maps for this normalized basis into the
bounded series over \(\Omega\) in \(j\) variables. They
are isometric, agree on \(H_1\) by the box expansion, and
give the same basis in the completion of the fraction field
of that ring. Indeed separate series exponents modulo \(p\)
and take roots of coefficients in \(\Omega\). This gives
orthonormality and spanning for the variables. Clear
denominators and complete as above. Translating by the given
constant units preserves the box since the constants are
\(p\)-th powers. Both residue extensions are therefore
separable.

In this common field apply Theorem~\ref{eq:simtrans}
with \(D=H,E=J\) to \(M_0\) of the preceding proof. It gives
a unitriangular matrix \(V\) over \(M\) at distance at most
one from \(M_0\), in particular for the embeddings just made.
With \(D_0=\operatorname{diag}(\pi(\log |d_i|))\) put
\(A'=D_0V\). Both transitions between \(A'\) and \(A_F\)
are integral by cancellation of weights. Consequently
\(R(A',I)\) is wound over the residue field of \(M'\), by
the changes of field and matrix before Theorem~\ref{eq:exact}.
Moreover \(D_0 U\) for the approximants in
Proposition~\ref{eq:obstruction} have the diagonal of \(A'\)
and transitions with it bounded by \(r\), factoring through
\(A_F\). Apply Theorems~\ref{eq:strictsystem} and
\ref{eq:exact} to \(M'/H_1\). We get a matrix over \(H_1\)
with both transitions with \(A'\) integral. Composing gives
both integral transitions with \(A_F\). These last inequalities
are over \(J\) and contradict Proposition~\ref{eq:obstruction}.
\end{proof}

\begin{corollary}[Return from the last level]\ResultNode{Return from the last level}\label{eq:end}
For the last level with the displayed presentation and two
fibre properties, assume also the countability hypothesis
of Theorem~\ref{gl:nullarc}, the series orthonormality on
all finite orthonormal lists and the power approximation of
Theorem~\ref{eq:special}. Then \(K\) has a polynomial family.
\end{corollary}
\begin{proof}
Use Theorem~\ref{eq:endpos} or Theorem~\ref{eq:endzero}.
Choose \(d\) large enough for \(W_d\) to generate the frame
ideal by the kernel identification in \S\ref{gl:hulls} and
Noetherianity. The case \(C=A\) of Theorem~\ref{eq:curve}
applies by Corollary~\ref{gl:unwound} and
Theorem~\ref{eq:tensor}. Here \(C=A\) refers to the subring
in that theorem, independently of the anchor field.
\end{proof}
\clearpage
\section{Producing the frame and its~specialized~relations}\label{eq:building}

The fibre in \S\ref{gl:hulls} contains two useful sets of
coordinates. In one set the automorphisms are easy to compare.
The other can be chosen in the algebra on which we want a finite
presentation. We prove the required finiteness by first comparing
the two reductions, then descending minimal polynomials. The last
step may have to separate several components of a Tate algebra
with the same polynomial equations.

\subsection{The coefficient and fibre conditions}

Retain the fields, cardinalities, absolute bases, Taylor maps
and open surjectivity of \S\ref{gl:hulls}. Write \(s_\tau\)
for \(\tau(u)-u\), to distinguish this tuple from an integer
level \(s\). Use the following hypotheses.

\begin{enumerate}
\item The field \(K\) has \(p\)-basis \((t_b,y)\) of lengths
\(\ell,m\), with \(\eta(t_b)\subset J\).
It is finitely generated over a trivially valued field \(C\)
with finite \(p\)-basis \((s^0,s^*)\), where \(s^0\) occurs
in \(t_b\). A homomorphism \(\alpha:C\to J\) agrees with
\(\eta\) on \(s^0\) and differs by at most \(\rho_0<1\)
throughout \(C\). Write \(\rho\in[0,1)\) for a bound on the
differences on \(s^*\).
\item Every separable algebraic element of
\(\widetilde{J(L)}\) over \(k=\widetilde J\) is in \(k\).
Equivalently, if a polynomial with integral coefficients in
\(J\) has a simple residue root at an integral \(z\in J(L)\),
some \(c\in J\) has \(|z-c|<1\). This follows both ways by
taking residues and lifting polynomials, respectively.
\item The action of Proposition~\ref{gl:hullring} exists
for each isometric automorphism of \(P\) fixing \(L\).
An integral centred substitution in \(\tau\), with \(m\)
variables \(Z\), annihilates \(s_\tau\). Write \(\mathcal E\)
for the resulting map on \(N\), and \(H=\mathcal E\eta\).
Its values on \(L\) are restricted. Each \(Z_i\) is in the
\(P\)-span of \(H(K)\). The \(J\)-span contains \(m\)
integral series \(Y\) giving a Gauss isometry on polynomials
over \(P\).
\item For each closed tuple \(z\) there is an isometric
automorphism \(g\) of \(P\), preserving all leading terms,
such that for all finite lists
\[
       g\eta(h)=H(h)(z),\qquad
       \left\|\sum_i g(c_i)H(h_i)\right\|
                    =\left\|\sum_i c_i H(h_i)\right\|
                    \qquad(c_i\in P).
\]
\end{enumerate}
If a perfect ground inside \(L\cap J\) is specified, all
automorphisms in use can be taken over that ground when
condition 4 includes it. No invariance of \(N\) under these
automorphisms is required.

\begin{lemma}[Restriction to a fibre]\ResultNode{Restriction to a fibre}\label{eq:fibrerestrict}
The map \(\mathcal E\) is an isometric ring map fixing \(J\).
Its restriction to \(A\) has values in restricted series.
\end{lemma}
\begin{proof}
Integral centred substitution is contractive and preserves
the constant terms, giving the isometry. Killing the
displacements of the basis suffices to fix \(J\). Expand
any element of \(J\) over \(J^q\) in the box of \(u\).
After substitution only exponents divisible by \(q\) survive,
for every \(q=p^a\). Since \(J[L]\) maps to restricted series
and these are closed in the supremum norm, the same holds
on \(A\subset N\).
\end{proof}

In particular \(Y=\mathcal E(v)\) for
a tuple \(v\in J[L]^m\) of Gauss units over \(J\).

For \(h\ne0\), condition 4 implies
\(\|H(h)-\eta h\|<|\eta h|\). Indeed, after division by
\(\eta h\) the difference is restricted and integral.
Its reduction vanishes at every closed residue point by
preservation of leading terms. The infinite residue field
detects the entire reduced polynomial.

\begin{lemma}[Dimension and finite degree]\ResultNode{Dimension and finite degree}\label{eq:hullfield}
Put \(M=\overline{J(L)}\) and \(E=\widetilde M\). For every
\(m\)-tuple \(w\in M\) of simultaneous Gauss units over \(J\),
the field \(M\) is finite over \(J_w=\overline{J(w)}\) and
has an orthonormal basis over it. The degree is
\([E:k(\bar w)]\). Moreover \(u,\eta(y)\) is a \(p\)-basis
of \(M\).
\end{lemma}
\begin{proof}
Apply Lemma~\ref{mx:onedense} to \(K/C\) inside \(P\), using
\(\eta\) for the embedding, \(J\) for the coefficient field
and \(\alpha\) for the approximations. Condition 1 supplies
the bases, \(\eta(t_b)\subset J\) and the uniform error
\(\rho_0<1\), so \(|\alpha(c)|\le1\) on \(C\). Thus \(M\)
has a dense subfield \(D\) finite separable over
\(K_0=J(\eta y)\), with \(\operatorname{trdeg}_J D\le m\).

Approximate \(w\) by \(w'\in D^m\) with error \(r<1\).
This preserves the Gauss condition, so \(D/J(w')\) is finite
and the transcendence degree is \(m\). Thus \(M/J_{w'}\)
is finite, since the span of a basis over the completed base
is closed. The field \(J\) is defectless. In fact each finite
extension has an orthogonal basis by successive nearest-point
projection over a spherically complete field, normalized using
all real radii. Reduction computes its full degree. The extension
\(J(w')/J\) has no transcendence defect because the residues
are algebraically independent. Kuhlmann's stability theorem,
passage to the henselization and completion
\cite[Theorems 1.1 and 2.14]{eqK},
\cite[Theorem 5.2]{eqKcomp} give defectlessness of \(J_{w'}\).
Its value group is already full. Consequently lifts of a
residue basis of \(E/k(\bar w)\) form an orthonormal basis of
\(M/J_{w'}\).

The same lifts work over \(J_w\). For rational functions
\[
           |f(w)-f(w')|\le r|f(w')|
\]
by the Gauss norm, first on polynomials by telescoping and then
by clearing denominators. This is still true on the completions.
Transfer the coordinates in the basis just constructed by this
isometry. The resulting error is at most \(r\) times the input
norm. Iteration gives spanning. Independence with the exact
bound follows by reduction.

Since \(D/K_0\) is finite and \(\operatorname{trdeg}_J D=m\),
\(\eta(y)\) is algebraically independent over \(J\).
Apply Lemma~\ref{eq:densecount} to the complete fields
\(J\subset M\), the Gauss tuple \(w\) and the dense separable
field \(D/K_0\) for the last assertion.
\end{proof}

\begin{theorem}[Orthogonality over bounded series]\ResultNode{Orthogonality over bounded series}\label{eq:series}
Every integral \(J\)-orthonormal family \(x_1,\ldots,x_a\)
in \(A\) satisfies
\[
     \left\|\sum_i \sigma(c_i)\tau(x_i)\right\|
                     =\max_i\|c_i\|,\qquad c_i\in B_j(P).
\]
This also holds with coefficients in any larger spherically
complete algebraically closed field for which open surjectivity
persists and the size hypothesis holds.
\end{theorem}
\begin{proof}
Work over either coefficient field, denoted \(Q\).
The Gauss property of \(Y\) persists since the reductions
are polynomials independent in the algebraic sense, and scalar
extension preserves injectivity of the substitution between
polynomial rings.

First prove the equality with the monomials \(v^I\) in place
of \(x_i\), for any finite set of indices. Fix a positive
number \(b<\max_I\|c_I\|\). Some open tuple \(z\) satisfies
\(\max_I|c_I(z)|>b\). Indeed take an inner radius close to one
and evaluate a normalized maximal series there using a residue
tuple avoiding its nonzero reduced polynomial. Lift \(z\)
to \(s_\tau(a)\) with \(|a|<1\). The isometry
\(\operatorname{ev}_a\tau\) on \(N\) extends to an
automorphism \(\gamma\) of \(Q\) by Lemma~\ref{fr:large}.
Use the Gauss property and the same inner-radius argument
to obtain an open tuple \(t\) with
\[
             \left|\sum_I\gamma^{-1}(c_I(z))Y(t)^I\right|>b .
\]
The embedding \(\gamma\operatorname{ev}_t\mathcal E\) on
\(N\) has relative displacement bounded by
\(\max(|t|,|a|)<1\) and agrees with
\(\operatorname{ev}_a\tau\) on \(J\). It equals
\(\operatorname{ev}_{a'}\tau\) for the open tuple of its
displacements on the basis of \(N\), by uniqueness from
the orthonormal box as in Lemma~\ref{gl:good}. Thus
\(s_\tau(a')=z\). Applying \(\gamma\) to the inequality gives
the desired lower bound at \(a'\). The upper bound is immediate.

Take the fraction field of the integral bounded series in
the total variables modulo those of norm strictly below one.
This is a domain before taking fractions by multiplicativity
at inner radii and passage to the limit. It contains \(E\)
via \(\tau\) and the analogous fraction field \(B\) in the
base variables via \(\sigma\). Their embeddings agree on
\(k\) via \(\theta\). The preceding calculation makes
\(\bar v\) algebraically independent over \(B\). Also \(B/k\)
is separable. As in the proof of Theorem~\ref{eq:curve},
grouping exponents modulo \(p\) shows the variables form
a \(p\)-basis of \(B\). The embedding takes \(\bar u\)
to these variables translated by \(p\)-th powers.
Now \(E\otimes_k B\) is reduced and has irreducible spectrum
by condition 2 and \cite[Tags \stacks{030W},
\stacks{0G33}]{Stacks}. Localizing this domain at all
nonzero elements of \(k(\bar v)\otimes_k B\) gives a field
by Lemma~\ref{eq:hullfield}. Multiplication into the total
fraction field extends to this localization by independence
of \(\bar v\), hence is injective.

The residues of the \(x_i\) are linearly independent over
\(k\) by orthonormality and remain so over \(B\). Scale a
nonzero coefficient row to maximum norm one by a constant.
At least one class in \(B\) is nonzero, whether or not a
coefficient of its series has norm one. The sum therefore
has norm one, as required.
\end{proof}

\subsection{Integral dependence on reduced frame coordinates}\label{eq:nextflag}

Take finitely many entries of \(K\) including \(1\) and
supporting expressions for \(Z\) and \(Y\) in condition 3.
Choose a maximal sublist \(h\), starting with \(1\), whose
images under \(\eta\) are independent over \(J\).
Orthogonalize successively over \(J\) and normalize with
scalars of \(P_0\) to get
\[
             x=A_F\eta(h),\qquad x_0=1,\qquad A_{F,00}=1 ,
\]
with the triangular conditions of \S\ref{gl:hulls}. For the
projection, a finite orthogonal span is a product of finitely
many spherically complete spaces with weighted maximum norm.
The balls given by approximations to the distance from a new
vector form a nested family there. At a nearest point the
difference is orthogonal to the span, by the ultrametric
inequality and minimality. This procedure also applies to
restricted series over \(P\), omitting zero differences.
For the linear basis alone any ordered independent prefix
can be used, even empty. Append a maximal independent
sublist from any prescribed finite set before orthogonalizing.
The column \(H(h)\) still spans the coordinates \(Z\) over
\(P\) and \(Y\) over \(J\), since \(\mathcal E\) fixes \(J\).

\begin{proposition}[Finiteness on the fibre]\ResultNode{Finiteness on the fibre}\label{eq:finitehull}
Put \(D=\widetilde P[Z]\) and
\(D_0=\widetilde P[\overline{\mathcal E(x)}]\subseteq D\).
Then \(D\) is finite over \(D_0\).
\end{proposition}
\begin{proof}
Write \(F=A_F\). For every isometric automorphism \(\beta\)
of \(P\) fixing \(L\), both \(\beta(F)F^{-1}\) and its
inverse are integral. Indeed in the action on \(\tau(x)\)
the coefficient matrix is obtained by transforming
\(\theta(F)\) by the action on the base series, then
multiplying by \(\theta(F^{-1})\), and applying \(\sigma\).
This follows by fixing \(\tau(\eta h)\). The image has norm
at most one, so Theorem~\ref{eq:series} bounds the base
matrix integrally. Its constant matrix is \(\beta(F)F^{-1}\).
Its diagonal consists of units.

Choose a subfield of \(P\) containing \(N\) and all
coefficients of every \(H(h')\), \(h'\in K\), of cardinality
at most \(\max(\#N,\aleph_0)\). For any integral \(z\) with
algebraically independent residues over its residue field,
evaluation at \(z\) of \(\mathcal E\) is isometric on \(J[L]\).
It thus extends over \(J\) to an isometry of \(J(L)\) into
\(P\), then to an automorphism \(\xi\) by Lemma~\ref{fr:large}.
For \(g\) given by condition 4 at \(z\), \(g^{-1}\xi\) fixes
\(L\). The matrix assertion applied to it gives integrality of
\[
                 g^{-1}(F)F^{-1},\qquad g(F)F^{-1},
\]
using that \(\xi\) fixes \(J\) and applying \(g\) to the inverse.

The \(P\)-span of \(H(K)\) is an algebra containing \(P[Z]\).
The rule
\[
            \Phi_g\left(\sum_i c_i H(h_i)\right)
                            =\sum_i g(c_i)H(h_i)
\]
is a well-defined semilinear isometric automorphism by condition 4
and multiplicativity of \(H\). It induces a
\(\widetilde P\)-automorphism of \(D\), since the reduction
of this algebra is the full polynomial ring and \(g\)
preserves leading terms. It preserves \(D_0\) in both
directions by the two matrix bounds. Let \(\Gamma\) be the
group generated by these automorphisms for all such \(z\).
For each lift \(G\) of an invariant polynomial \(q\) we have
\[
              \Phi_g(G)(z)=g(G(0)),\qquad q(\bar z)=q(0).
\]
Independent residue tuples are Zariski dense. One may translate
any one of them by the entire grid over the infinite small
residue field. Hence \(D^\Gamma=\widetilde P\).

Orthogonalize \(H(h)\) over \(P\) in order, retaining the
nonzero differences with norm normalized to one. Their
reductions generate \(D\) since the integral \(Z_i\) belong
to their span with integral coefficients. Under every generator
of \(\Gamma\) each reduction changes by a linear combination
of preceding reductions. Indeed a difference before normalization
is unchanged modulo the earlier span. If multiplied by \(\lambda\)
to normalize, its new diagonal factor \(g(\lambda)/\lambda\)
reduces to one. Orthonormality controls all earlier coefficients.
Thus the whole group acts by unitriangular substitutions.

The tuple \(Y\) is in the integral \(J\)-span of
\(\mathcal E(x)\), by isometry and orthonormality of \(x\).
Consequently \(D_0\) contains \(m\) algebraically independent
elements over \(\widetilde P\). The extension of fraction
fields is algebraic. Clearing denominators in monic equations
for the \(Z_i\) gives a nonzero \(c\in D_0\) such that
\(D[1/c]\) is finite over \(D_0[1/c]\). The ideal of \(D_0\)
generated by all such \(c\) is \(\Gamma\)-stable. Every nonzero
stable subspace of \(D\) contains a nonzero invariant. Indeed
order monomials in the ordered generators above lexicographically,
last variable most significant, and choose an expression for
a nonzero member with least possible largest monomial. Each
difference with a translate has strictly smaller monomials,
so vanishes. This argument needs no independence of these
algebra generators. The ideal therefore contains a nonzero
constant. Finiteness on a finite principal cover gives the claim.
Explicitly, clear denominators of each finite list of module
generators, take their union and localize the cokernel at each
member of the cover. Thus this finiteness argument works in
any finitely generated domain with a unitriangular generating
list and only scalar invariants, over any stable subalgebra
with algebraic fraction field extension.
\end{proof}

The proof works over any larger coefficient field satisfying
the same action and comparison assumptions for that field.
Finiteness after residue scalar extension also descends
directly. Write a finite generating list after extension as
finite scalar sums of old polynomials. These old polynomials
already generate since the module cokernel vanishes after
a field extension. Lifting generators, then lifting the
coefficients of any polynomial identity over the residue
field, represents every integral polynomial by the fixed list
with integral polynomial multipliers in \(\mathcal E(x)\)
and error of norm below one.

\begin{theorem}[A normed Tate presentation]\ResultNode{A normed Tate presentation}\label{eq:affinoid}
Some \(m\) integral polynomials \(w_i\) in \(x\) over \(J\)
give simultaneous Gauss units. There is a fixed finite list of
integral \(b_l\in A\) such that every \(a\in A\) admits
\[
           a=\sum_l f_l(w)b_l,\qquad
           f_l\in J\langle W\rangle,\qquad
           \max_l\|f_l\|\le |a|.
\]
\end{theorem}
\begin{proof}
The algebra \(k[\bar x]\) has dimension \(m\). It embeds
in \(E\) of transcendence degree \(m\), and contains the
independent residues of \(v\). Apply Noether normalization
over \(k\), lift the parameters to integral polynomials
\(w_i\) in \(x\), and write \(v'=\mathcal E(w)\).
By Proposition~\ref{eq:finitehull}, \(D\) is finite over
\(\widetilde P[\bar v']\), since \(D_0\) is a quotient of
\(\widetilde P\otimes_k k[\bar x]\). This forces \(\bar v'\)
to remain algebraically independent over \(\widetilde P\).

\paragraph{Division over the larger field.}
The algebra \(R=P\langle Z\rangle\) is a finite module
over \(S=P\langle v'\rangle\) with a normed list of generators.
For each \(Z_i\) lift a monic equation over the reduced parameter
ring to a monic polynomial in \(Z_i\) with integral coefficients
in \(P[W]\). At \(W=v'\) all errors are bounded by a common
\(r<1\). Divide a monomial in \(Z\) by these equations treating
\(W\) as independent. All multipliers and the remainder are
integral. Each exponent in the remainder is below its
corresponding monic degree. With restricted input coefficients
the sums of multipliers and remainders still converge with
norm bounded by the input norm. At \(W=v'\) the remainder
represents the input to relative error at most \(r\).
Iterate on that error to obtain the exact bound, with the
fixed list of remainder monomials.

Let \(P_{v'}=\overline{P(v')}\) in the completed fraction
field of \(R\). A basis \(d_i\) of \(\operatorname{Frac}R\)
over \(\operatorname{Frac}S\) can be extracted from the finite
list. Every member \(f\in R\) has coordinates bounded by
\(c|f|\), with \(c\) the maximum of the coordinate norms
for that list. Thus the \(d_i\) remain independent over
\(P_{v'}\). In a putative dependence approximate all coefficients
by rational functions, clearing denominators by one polynomial
of norm one at each precision. The resulting element of \(R\)
tends to zero, hence so do its coordinates by the fixed bound.
Clearing did not change their norms. Thus the minimal polynomial
of any \(f\in R\) over \(P_{v'}\) is the one over
\(\operatorname{Frac}S\). It has coefficients in \(S\)
by integrality and normality of the Tate algebra
\cite[\S2.2, Proposition 15]{eqBosch}. For integral \(f\)
all coefficients of the monic minimal polynomial have norm
at most one, since the element's conjugates have the same
norm over the complete base. This argument applies to any
normed finite generating list of an algebra in a common
valued overfield with a Gauss tuple in its base.

\paragraph{Descent of minimal polynomials.}
Embed \(M\) in that same completed fraction field by
\(\mathcal E\), first on \(J[L]\), then by fractions and
completion. Identify \(J_w\) with the completion of \(J(v')\).
For \(a\in A\), let \(f,g\) be the minimal polynomials of
its image over \(J_w,P_{v'}\), respectively. They exist
by Lemma~\ref{eq:hullfield} and the preceding argument.
Every isometric automorphism of \(P\) over \(J\) acts on
\(P_{v'}\) through coefficients, keeping the Gauss variables
\(v'\) fixed. Take the product \(G\) of the distinct orbit
members of \(g\). There are only finitely many since each
is an irreducible factor of \(f\). Each has coefficients
in \(S\). The restricted expansions of the coefficients of
\(G\) have fixed scalar coefficients by uniqueness. By
Lemma~\ref{eq:perfectarc} these scalars can be approximated
arbitrarily closely from \(J^{\rm perf}\). Truncating first
therefore approximates each coefficient of \(G\) from
\(J_w^{\rm perf}\).

These coefficients are algebraic over \(J_w\), since \(G\)
divides \(f\). Each is purely inseparable over \(J_w\).
Indeed take a separable power and approximate it from the
perfect closure closer than its distance to all distinct
conjugates. All conjugates must then agree by uniqueness of
the absolute value on algebraic extensions of the complete
field and uniqueness of purely inseparable roots. Thus
\(G^q\in J_w[T]\) for a common \(p\)-power \(q\). As \(a\)
is a root, \(f\mid G^q\), and factoring with the actual
multiplicities shows \(f\in S[T]\).

Finally \(S\cap J_w=J\langle v'\rangle\). Take a norm-one
\(J\)-linear retraction \(P\to J\) by Lemma~\ref{eq:normalized}
at \(x=1\) and apply it coefficientwise.
For an approximant \(U/V\) over \(J\) with error at most
\(\epsilon\), the bound \(\|Vh-U\|\le\epsilon\|V\|\)
on a series \(h\) persists under retraction. Letting
\(\epsilon\) decrease to zero proves the identity. In the
original field we have proved that the minimal polynomial
over \(J_w\) of every \(a\in A\) lies in \(B[T]\), where
\(B=J\langle w\rangle\).

\paragraph{Recovering the exact bound.}
Set \(F_0=\operatorname{Frac}B\), \(F_1=\operatorname{Frac}A\).
By integrality \(F_1=F_0 A\) is algebraic over \(F_0\).
It is linearly disjoint from \(J_w\) over \(F_0\). For a
finite separable subextension, multiply a primitive element
by a nonzero member of \(B\) to put it in \(A\). Its minimal
polynomial over \(J_w\) is already over \(F_0\), proving
degree preservation. For a finite purely inseparable extension
over that separable part, the tuple \(u,w\) is an absolute
\(p\)-basis both of \(F_0\) and \(J_w\), by the box
expansions for restricted series and for the Gauss field.
It persists after the finite separable extensions, since
a purely inseparable extension and a separable extension
are linearly disjoint. Thus a full \(q\)-root box of the
separable part stays independent over its compositum with
\(J_w\), for every \(p\)-power \(q\). Every finite
subextension is covered by these two steps.

In particular \([F_1:F_0]\le[M:J_w]<\infty\).
The integral closure of \(B\) in \(F_1\) is finite. In
the maximal separable part choose a field basis of integral
elements by clearing denominators. Integral elements belong
to the \(B\)-span of the trace-dual basis by normality
of \(B\). This gives finiteness by Noetherianity. For the
purely inseparable part take a common \(q\)-th root of that
module, finite over \(B\) since \(B\) is finite over \(B^q\)
by its box expansion. Indeed grouping the coefficients of
a Tate series by exponents modulo \(q\) and expanding each
in the orthonormal \(u\)-box yields restricted root series,
with maximum of their \(q\)-th powers of norms equal to the
original norm. The proof applies to every finite field
extension of \(F_0\), with no nontrivial valuation needed
since the trivially valued Tate algebra is polynomial.
Hence \(A\) too is a finite \(B\)-module.

Choose an orthonormal \(J_w\)-basis of \(M\) in \(A\).
Indeed approximate a basis of Lemma~\ref{eq:hullfield}
by members of \(F_1\) to error less than one, clear one
common denominator in \(A\) and rescale the whole list
by a scalar of \(J\) to norm one. All coordinates of
\(A\) in this basis lie in \(F_0\) by linear disjointness.
Clear them on a finite generating set by a single element
of \(B\) of norm one. This identifies \(A\) isometrically
with a \(B\)-submodule of a finite free \(B\)-module with
the maximum norm. Normed division
\cite[\S2.3, Corollary 10]{eqBosch} supplies precisely the
claimed generators and bounds.
\end{proof}

\begin{remark}[The polynomial denominator bound]\leavevmode\ResultNode{The polynomial denominator bound}\label{eq:polynorm}\ignorespaces
For the polynomial analogue over any field \(k\) the common
denominator can even be chosen with an additive degree bound.
Fix a basis \(e_i\) of a finite extension \(H/k(Z)\). If
\(a\in H\) satisfies \(a^s+\sum_{l<s} f_l a^l=0\) with
\(f_l\in k[Z]\), \(\deg f_l\le(s-l)N\), then
\[
       \Delta a=\sum_i g_i e_i,\qquad
       g_i\in k[Z],\quad \deg g_i\le N+C
\]
for a fixed nonzero \(\Delta\in k[Z]\) and fixed \(C\).
Indeed \(aT^N\) is integral over \(S=k[T,TZ]\) by the
displayed degree condition. Its normalization in \(H(T)\)
is finite by \cite[Tag \stacks{032E}, Proposition 10.162.16]{Stacks}.
Clear one denominator in \(S\) for the coordinates of a
finite generating set in the basis \(e_i\). Take any nonzero
coefficient \(\Delta=[T^C]\) of that denominator expanded
in \(k[Z,T]\). The coefficient of \(T^{N+C}\) in each
cleared coordinate of \(aT^N\) has degree at most \(N+C\)
since it comes from \(S\). This gives precisely the formula.
\end{remark}

\subsection{Prescribing generators}

An arbitrary independent list cannot be required alongside
the distinguished first entry. For example in odd
characteristic the singleton \((-1)\) would then make the
column dependent. Thus the extension in \cite[\S8.6(d)]{LU}
is stated here for a list already starting with \(1\).

The letter \(Y\) now denotes the independent perturbations of
the dependent generators as in Theorem~\ref{eq:rigid}. In
that notation replace \(t_{<s}\) by \(t_b\), and let the
complementary tuple be \(y\). Use \(X\) indexed by the
independent list, \(U=(1,X_1,\ldots)^{\rm t}\), so that the
variable \(X_0\) is kept for the relation \(X_0-1\).

\begin{theorem}[Extension of a flag]\ResultNode{Extension of a flag}\label{eq:flag}
Any finite ordered list starting with \(1\) in \(K\) whose
images are independent over \(J\) extends, in the same order,
to an orthonormal flag frame with normed presentation of \(A\)
as in \S\ref{gl:hulls}. The independent and dependent
generators can include any prescribed finite set between them.
They can be chosen with the polynomial presentation, Frobenius
spanning, distinguished rows, coefficient homomorphism and
weighted bounds preceding Theorem~\ref{eq:rigid}.
The exact kernel equality will be obtained by one more extension.
\end{theorem}
\begin{proof}
Approximate each \(b_l\) in Theorem~\ref{eq:affinoid}
within \(1/2\) by a finite \(J\)-linear combination of members
of \(L\). Retain \(w\) and use the approximants in place
of \(b_l\). The same normed spanning follows by iterating on
errors of norm at most half the preceding input norm.

Take the union of all supports of these approximants, the
earlier list supporting \(w\), the prescribed entries, \(t_b,y\),
the moving anchors \(s^*\), and field generators of \(K/C\),
using their preimages in \(K\). Enlarge by the denominator
inverse in the proof of Lemma~\ref{eq:hullfield} to get the
box spanning property for the ring they generate. Extract
a maximal independent list \(h\) over \(J\) starting with
the prescribed independent entries, and orthogonalize with
\(P_0\)-diagonal as above. Write \(x=A_F\eta(h)\) for this
new frame. All approximants and each entry of the earlier
frame are integral linear combinations of the new frame since
they are integral and in its span. Hence the exact bounds
above give the asserted normed generation in \(x\).

Put the other generators in \(h^1\) with their expressions
\(\eta(h^1)=a\eta(h)\). Use a dependent entry for every
member of \(t_b\), with row \(\eta(t_{b,i})e_0\), repeating
if necessary. Choose a finite set of polynomial generators
\(f_i\) of the defining ideal over \(C\) and polynomial
representatives for \(y\). The box spanning identities in
the ring are exactly polynomial identities modulo \((f_i)\).
The reduced relation ideal in \(k[X]\) is also finitely
generated. In particular all integral polynomials taking
values of norm below one are, up to an error of norm below
one, integral polynomial combinations of finitely many such
polynomials of bounded degree. Lift generators and multipliers
from the reduction.

For each \(s^*_i\) subtract \(\alpha(s^*_i)\) from its
generator \(h(X)=A_F^{-1}U\) or
\(h^1(X,Y)=Y+aA_F^{-1}U\), using the corresponding entry.
At \(Y=0\) the resulting coefficients have norm at most
\(\rho\) by orthonormality at \(x\). Thus the new increments,
including zero on the fixed entries, have weighted norm at most
\(\max(\rho R,\epsilon)<1\). Use the absolute Taylor map of
\(C\) in \((s^0,s^*)\), applying \(\alpha\) on coefficients
and inserting these increments. The coefficients before
substitution are bounded by one since \(C\) is trivially
valued. For each allowed weight the sum converges to a
restricted series, with difference from the constant map
bounded uniformly by \(\max(\rho R,\epsilon)\).
For positive \(\epsilon\) the coefficients obtained are
independent of the weight by termwise convergence, and
letting \(R=1,\epsilon\uparrow1\) shows they are integral.
Specializing \(Y=0\) gives the claimed result also for
zero weight. This is a homomorphism \(\alpha_T\), since
substitution of a strictly small tuple into bounded series
respects products even with nonzero constant increments.

The evaluation at \((x,0)\) agrees with \(\eta\) on all of
\(C\) by the box argument of Theorem~\ref{eq:rigid}, so
the relations vanish and the complementary polynomials give
\(\eta(y)\). In particular their box with \(u\) is independent
over the powers of the whole closed ring by
Lemma~\ref{eq:hullfield}. The same conclusion holds for any
such choice of ring and complementary representatives of
length \(m\). Indeed spanning over the field makes that
choice a complementary \(p\)-basis, and the proof of the
lemma works with it unchanged.
\end{proof}

We isolate the last extension because it works independently of
the construction of the fibre. A presentation is called normal
here if its specialized Tate relations generate the exact
kernel. This use of normal refers only to the presentation.

\begin{theorem}[Normal extension]\ResultNode{Normal extension}\label{eq:normal}
Use the displayed matrix and polynomial data preceding
Theorem~\ref{eq:rigid}, over a spherically complete field \(J\)
with perfect subfield \(P_0\) of full value group. It suffices
that the polynomial box spans modulo the listed relations,
with the distinguished rows supported at zero. Suppose
the integral tuple \(x\), \(x_0=1\), is orthonormal,
presents \(\overline{J[x]}\) with the coefficient bound,
kills the specialized relations and has the indicated
independence of the \(u,w^0(x)\) box over the \(p\)-th powers
of this closed ring. Here \(w\) denotes the substituted
complementary polynomials.
Then a finite extension of the two generator lists gives
\[
  \ker\big(J\langle X'\rangle\longrightarrow
       \overline{J[x]},\ X'\longmapsto x'\big)
               =\big((r_i')^0,X_0'-1\big).
\]
All old rows are retained, with zero entries in new columns.
The closed ring, coefficient maps, bounds, distinguished
indices and complementary polynomials are unchanged up to
inclusion of variables. The new polynomial presentation
retracts to the old one by polynomial substitution, inducing
an isomorphism of the quotients. In particular the frame
of Theorem~\ref{eq:flag} admits such an extension, with all
its additional properties. One may likewise start with any
such orthonormal flag satisfying the polynomial and normed
presentation properties there. With an absolute box basis
on the algebraic model, its length is \(n\) by passage to
fractions. The specialized evaluation and independence checks
at the end of Theorem~\ref{eq:flag} apply to it. After enlargement
take a new finite degree bound for the reduced relation ideal,
using the same polynomial argument as in that theorem.
\end{theorem}
\begin{proof}
There is an \(e\in J\langle X\rangle\) of value one at \(x\)
such that
\[
          eG\in (r_i^0,X_0-1)\qquad(G(x)=0).
\]
Indeed use the expansion in the proof of
Theorem~\ref{eq:rigid} at \(R=1,\epsilon=1/2\) with the
distinguished \(Y\)'s killed. All roots there have evaluations
in the closed ring, so their vanishing follows from exactly
the assumed independence. The evaluation kernel in the
quotient is idempotent, giving a single annihilator of
value one. Set all \(Y\)'s to zero. This argument precedes
any use of the specialized kernel equality in that proof.

Approximate \(e\) by a polynomial \(P_1\) with error at most
\(1/2\). Modulo \(X_0-1\), each \(X_i\) is a linear combination
of the independent generators \(A_F^{-1}U\). Thus \(P_1\)
is a linear combination over \(J\) of monomials in those
generators. Append the finitely many monomials one by one,
each with its defining equation over the original polynomial
variables. For such a monomial let \(z\) be its specialized
value at the original \(x\).

If \(z\) belongs to the current linear span, add a dependent
row by writing \(z\) in the current independent generators.
Otherwise project to a nearest vector \(z_0\) in the current
span and choose \(c\in P_0\) with \(|c|=|z-z_0|\).
Add an independent generator with new frame coordinate
\((z-z_0)/c\). The new matrix row subtracts the expression
for \(z_0\) before division by \(c\). It has diagonal
\(1/c\) and the enlarged tuple is orthonormal by minimality
of the distance. Both choices preserve the closed ring and
normed surjectivity. In Theorem~\ref{eq:flag} the monomial
itself is in \(K\), so the required form of the lists remains
valid. The coefficient map is simply included in the new
variables. Eliminating the appended variables by their
defining equations is a retraction fixing every old variable.
A polynomial is in the enlarged ideal exactly when its
substitution is in the original ideal, by division by these
monic linear relations. Thus the polynomial box spanning
persists. At the specialized frame each new generator has
exactly its substituted value, and the old polynomials keep
their evaluations.

Write \(I'\) for the claimed right hand ideal. In this
quotient \(P_1\) equals a linear form \(l\) in the new \(U'\),
because all the appended generators at \(Y=0\) are linear
forms there. At the new frame \(|1-l(x')|\le1/2\),
so \(\|1-l\|\le1/2\) by orthonormality. Therefore
\(l+e-P_1\) is a unit by geometric inversion. It represents
\(e\) modulo \(I'\). It follows that every old restricted
series vanishing at \(x\) belongs to \(I'\).

Each polynomial in \(X'\) agrees modulo \(I'\) with an
old restricted series. Express the coordinates through the
new generators and use the appended equations. For an
arbitrary restricted kernel element, approximate by such
a polynomial with error at most \(\delta\). The old series
obtained has value of norm at most \(\delta\), so subtract
an old lift of this value of norm at most \(\delta\).
The difference is in \(I'\), proving approximation by \(I'\)
to every precision. Ideals in a Tate algebra are closed
\cite[\S2.3, Corollary 7]{eqBosch}. This proves exact
membership with restricted multipliers. The opposite
inclusion holds by the evaluations already checked.
\end{proof}

\begin{example}[Four coordinates force a fifth]\ResultNode{Four coordinates force a fifth}\label{eq:four}
For every \(p\) the extension in Theorem~\ref{eq:normal} can
be necessary even with one distinguished row. Take the real
Hahn fields
\[
    P_0=\mathbf F_p((t^{\mathbb R})),\qquad
    J=\mathbf F_p(s)((t^{\mathbb R})),\qquad |t|=e^{-1},
\]
with \(s\) transcendental. They are spherically complete by
the nested ball construction in \S\ref{fr:hahn}.
Dividing exponents by \(p\) gives perfection of \(P_0\)
and, after splitting the coefficients in the \(s\)-box,
the orthonormal basis \(u=s\) of \(J\). Take a Gauss
unit \(D\) over \(J\) and put
\[
          y=tD,\qquad w(H)=1-\sum_{i\ge0}H^{p^i},
                  \qquad z=y^2 w(y).
\]
Then \(w^p-w=H\). Over \(C=\mathbf F_p\) use no anchors,
the independent generators \(1,y,y^{-1},z\), the dependent
entry \(s\) in the distinguished row and the relations
\[
       Z_0-1,\quad Z_1Z_2-1,\quad
       Z_3^p-Z_1^{2p-2}Z_3-Z_1^{2p+1}.
\]
Use \(Z_1\) as complementary polynomial. In the quotient
\(b=Z_3/Z_1^2\) satisfies \(b=b^p-Z_1\), so the box of
the distinguished variable and \(Z_1\) spans over powers.
The diagonal matrix with entries \(1,t^{-1},t,t^{-2}\)
gives
\[
                   x=(1,D,D^{-1},D^2w(tD)).
\]
The residues are independent by their distinct exponents.
The closed ring is \(B=J\langle D,D^{-1}\rangle\) by
Laurent expansion, with normed lifts using the positive
and negative powers separately. In a relation among
\(s^i(tD)^j\) over \(B^p\), \(i,j<p\), compare exponents
modulo \(p\), then use independence of the \(s\)-digits
on every coefficient. This proves the required independence.

No presentation preserving these four frame values can
satisfy the kernel identity with four independent rows.
Indeed \(H^p-H-y\) has no root in \(J(y)\) by pole order
at infinity. Adjoining one root splits it, with nontrivial
Galois group in \(\mathbf F_p^+\), hence with the translation
\(w(y)\mapsto w(y)+1\). The conjugate tuple is still integral.
All specialized relations are polynomials over \(J\)
because the coefficient map on \(\mathbf F_p\) is forced.
They must vanish at the conjugate tuple in the same order
as the four retained entries. But
\(X_3-X_1^2w(tX_1)\) vanishes at the given tuple and takes
the nonzero value \(D^2\) on the conjugate. Both evaluations
are defined on the whole Tate algebra.

Append \(y^2\) and the coordinate
\[
                X_4(x')=t^{-3}(z-y^2)=D^2(w(tD)-1)/t .
\]
Its residue is \(-\bar D^3\). The new last row has final
entries \(t^{-3},-t^{-3}\), with zeros elsewhere.
After setting \(X_0=1,\ X_1X_2=1\), the appended equation
gives \(X_3=D^2+tX_4\) where \(D=X_1\).
The remaining polynomial divided by \(t^{2p+1}\) is
\[
     t^{p-1}X_4^p-D^{2p-2}X_4-D^{2p+1}
       =(X_4-c)\big(t^{p-1}(X_4-c)^{p-1}-D^{2p-2}\big)
\]
with \(c=D^2(w(tD)-1)/t\). The second factor is a unit
by geometric inversion. Each elimination used here holds
for restricted series by telescoping powers with multipliers
of norm at most one, including the Laurent reduction
\(X_1X_2=1\). The quotient is exactly \(B\).
Without retaining the fourth entry one could instead replace
\(z\) by \(z-y^2\) and normalize by \(t^{-3}\) directly,
as the same factorization shows.
\end{example}

\subsection{Using the construction at the last level}

\begin{corollary}[Terminal criterion without a frame]\ResultNode{Terminal criterion without a frame}\label{eq:ready}
Assume the four coefficient and fibre conditions of
\S\ref{eq:building}. Suppose the field and basis layout
preceding Lemma~\ref{eq:commonbox} holds, with
\(t_b=t_{<s}\), \(m=n-s\), \(j=s\), the indicated anchor,
virtual coordinates and algebraically closed \(P_0\).
Assume further that
\begin{enumerate}
\item for \(l\in L^\times\), some \(p\)-power \(q\)
admits \(c\in J\) with \(|l^q-c|<|l|^q\),
\item the two factorizations and norm preservation for
automorphisms fixing \(L\) of Theorem~\ref{gl:count} hold.
\end{enumerate}
Then \(K\) admits a polynomial family.
\end{corollary}
\begin{proof}
Apply Theorems~\ref{eq:flag} and \ref{eq:normal} starting at
the list \((1)\). For its specialization the reduced kernel
is precisely the relation ideal of the reductions. Indeed a
polynomial with value of norm below one differs from a kernel
element by a restricted series of norm below one, by the
normed lifting property. Conversely a restricted kernel element
reduces to a relation by truncation. The orthonormality
condition is Theorem~\ref{eq:series} and the two required
fibre properties hold by construction. Theorem~\ref{gl:count}
gives countability on this enlarged list. All hypotheses of
Corollary~\ref{eq:end} are now satisfied.
\end{proof}
\sectionbreakifneeded
\section{Changing the fields of a frame}\label{eq:fieldchanges}

A frame uses several valued fields. The field carrying its
relations may be much smaller than the field of evaluation.
We separate three operations that affect their roles in the
proof. One enlarges the ambient field, one transports coefficient
inequalities, and one replaces the anchor while keeping a finite
description of the fibre. In the last operation two different
uniformity statements are needed. The matrix estimate uses only
a space of reduced relations. Agreement of the dependent rows
uses the whole specialized ideal.

\subsection{The size of the ambient field}

\begin{proposition}\ResultNode{Proposition}\label{eq:reserve}
Every real-valued nonarchimedean field \(E\) embeds isometrically
in an algebraically closed spherically complete field \(P\) with
all positive real values. One may require \(\#\widetilde P\)
to exceed any given cardinal and include any prescribed number
of simultaneous unit Gauss variables over \(E\).

Conversely let \(P\) be such a field and let \(M\) embed
isometrically in both \(E\) and \(P\). If
\(\max(\aleph_0,\#E)<\#\widetilde P\), an isometric embedding
\(E\to P\) can be chosen over \(M\). Every isometric embedding
of a subfield of \(P\) of cardinality below the uncountable
\(\#\widetilde P\) into \(P\) extends to an isometric
automorphism of \(P\).
\end{proposition}
\begin{proof}
Use the series fields of Poonen
\cite[Lemma 4, Theorem 1, Corollary 4 and Proposition 9]{frP}
with algebraically closed residue field and real value group,
fixing the scale in mixed characteristic by the value on the
prime field. This gives the requisite ambient fields. Before
embedding, adjoin an arbitrarily large set of variables to
\(E\) with the coefficient maximum norm. Multiplicativity follows
by dividing by largest coefficients and multiplying the nonzero
reductions, and the norm extends to fractions. The independent
residues survive the embedding. In particular one can require
uncountably many such variables over any trivially valued
subfield.

Here is the extension argument, including the precaution needed
in using the embedding theorem in the construction above.
Enlarge \(E\) to the completion of an algebraic closure of
its completion as in Lemma~\ref{gl:amalgam}. This adds only
algebraic residues. Completion is immediate, and for an
integral algebraic element divide a polynomial relation by
a largest coefficient and reduce. Take lifts in \(E\) of
a transcendence basis of \(\widetilde E/\widetilde M\).
Pair them first with lifts of independent residues over the
given image of \(\widetilde M\) in \(\widetilde P\). They
exist by the cardinal inequalities, and matching these lifts
is isometric by the same Gauss argument. The residue field of
the enlarged source is now algebraic over that of the domain
of this partial isometry.

Use the maximal graph proof of Lemma~\ref{fr:large} in the
forward direction. Its missing-value step needs only that
every missing source radius occur in \(P\). Its final
intersection of balls needs spherical completeness only in
\(P\). There are no new residues after closing the domain
algebraically. Hence the first projection is onto. For the
first assertion one can likewise start over the prime field,
choosing the residue cardinal large enough for this argument.
For the automorphism assertion Lemma~\ref{fr:large} itself
applies, even when the two images are different.
\end{proof}

\begin{example}[Why pair the residues first]\ResultNode{Why pair the residues first}\label{eq:prepair}
In \cite[proof of Theorem 2, Case 1b]{frP} unrestricted
maximal extension of a partial embedding can exhaust the
target residues prematurely. Let \(k\) be algebraically
closed, let \(R=\overline{k(t_1,t_2,\ldots)}\) for independent
\(t_i\), and let \(S\) be the relative algebraic closure of
\(k(t_2,t_3,\ldots)\) in \(R\). The trivially valued field
\(R\) embeds over \(k\) as the constants in \(R((x^{\mathbb R}))\).
But the shift \(t_i\mapsto t_{i-1}\) for \(i\ge2\) extends to
an isomorphism of \(S\) onto all the constants. This partial
embedding is maximal. A new element would have to map to a
unit with residue already lifted from \(S\), contradicting its
distance one from every member of \(S\). The initial choice
in Proposition~\ref{eq:reserve} also works without the cardinal
inequality whenever the necessary independent residues are
specified in advance.
\end{example}

\subsection{Keeping coefficient inequalities}

\begin{lemma}[Normalized functional]\ResultNode{Normalized functional}\label{eq:normalized}
For an isometric embedding \(T:E\to H\) of valued fields with
\(E\) spherically complete and \(0\ne x\in H\), there is an
additive map \(\lambda:H\to E\) with
\[
 \lambda(T(a)y)=a\lambda(y),\qquad
 \lambda(x)=1,\qquad |\lambda(y)|\le |y|/|x|.
\]
For restricted series over \(E\), any lower bound of the form
\(\|\sum b_i f_i\|_{\rm quot}\ge\max |b_i|\), modulo a fixed
list of restricted relations, persists after extending to \(H\).
\end{lemma}
\begin{proof}
For nontrivially valued \(E\), use Ingleton's theorem
\cite[Theorem 1.1.12, p.~17]{eqIngleton} to extend
\(T(a)x\mapsto a\) with norm \(1/|x|\), working in the
completion of \(H\) if necessary. For trivially valued \(E\)
extend the same functional linearly on the \(E\)-vector space
\(H/\{y:|y|<|x|\}\). All nonzero outputs then have norm one.

For the second assertion take \(x\) to be a nonzero coefficient
of largest norm in the new combination. Apply \(\lambda\)
coefficientwise to that combination plus any sum of relation
multiples. The multipliers remain restricted and the identity
commutes with each product by finite convolution. The chosen
coefficient becomes one, so the new norm is at least one,
proving the desired bound before taking the infimum. The zero
combination of coefficients is immediate.
\end{proof}

\begin{proposition}[A valued compositum]\ResultNode{A valued compositum}\label{eq:fulltensor}
Suppose \(P\) is algebraically closed, spherically complete
with all positive real values, and \(E,N\) are isometric
extensions. They admit isometric embeddings over \(P\) into a
valued field of cardinality at most \(\max(\aleph_0,\#E,\#N)\).
For every finite tuple \(x\) in \(E\) the bounds
\[
          |c_i|\le\left|\sum_j c_jx_j\right|
                   \qquad(c\in P^{\#x})
\]
persist there with coefficients in \(N\).
\end{proposition}
\begin{proof}
The projective seminorm on \(E\otimes_P N\) is multiplicative
by Ben Yaacov \cite[Theorem 9, p.~3]{eqBen}, since \(P\) is
algebraically closed. Express a tensor with independent left
factors. Their coordinate functionals on the finite span are
bounded by completeness of \(P\). These bounds persist for
tensor coefficients by the restriction argument at the start
of the proof of Theorem~\ref{eq:tensor}, so the seminorm
separates points. The singleton \(1\) in either factor gives
the original norm on the other. For the given list the
coordinate bounds are one, giving the stated inequalities.
Pass to fractions and count finite expressions.
\end{proof}

\subsection{Finite boxes and polydiscs}

In characteristic \(p>0\) an orthonormal \(p\)-basis will mean
a finite list \(u\) whose box is a basis over powers, with
\(\left|\sum_{I<p}u^Ic_I^p\right|=\max_I|c_I|^p\).
Iteration gives the same rule at every \(q=p^a\).

\begin{lemma}\ResultNode{Lemma}\label{eq:boxchanges}
Such a basis descends to the residue field. If it is a common
orthonormal \(p\)-basis of \(K\subseteq N\), it remains one
on every intermediate field algebraic over \(K\).
If \(u\) is an orthonormal \(p\)-basis of \(K\) and \((u,s)\)
one of \(N\), then \(s\) is a unit Gauss tuple over \(K\)
and \((u,s)\) is an orthonormal \(p\)-basis of the relative
closure \(\overline{K(s)}\) in \(N\). Finally such a basis
persists in every spherically complete immediate extension.
\end{lemma}
\begin{proof}
Expansion of integral elements gives integral coefficient roots,
and a relation on reduction forces all lifted roots into the
maximal ideal. For any finite extension \(L/K\) one has
\([L:L^p]=[K:K^p]\) by the two towers over \(K^p\) and
\([L^p:K^p]=[L:K]\). Thus independence in \(N\) suffices
for each finite intermediate extension, and unions give the
algebraic assertion.

For a polynomial in \(s\) take \(q\) above every exponent.
Expand the coefficients in the \(q\)-box on \(u\) and apply
the joint box isometry. This proves the Gauss formula.
Generation over powers in \(K(s)\) follows by clearing
denominators up to \(p\)-th powers. Comparing the expansions
of an element of the relative closure and its approximants
in \(N\) puts all its coefficient roots in the same closure.
No completeness of \(N\) is needed.

For an immediate extension approximate each nonzero coefficient
root with error strictly smaller than its norm. This preserves
the largest norm and proves isometry. The span in the spherical
case is a finite maximum product of spherically complete spaces
and admits best approximation. A nonzero error could be
improved using the original field contained in the span,
proving generation.
\end{proof}

\begin{proposition}[Finite substitution]\ResultNode{Finite substitution}\label{eq:modulefield}
Write \(B_j(P)\) for bounded series over any valued field,
\(G_j(P)\) for the completion of its fraction field in the
coefficient supremum norm. For a centred integral tuple \(w\)
in \(B_j(P)\), suppose an integral family \(b_1,\ldots,b_d\)
in this ring gives expansions of all elements with
\[
       \left\|\sum_i c_i(w)b_i\right\|=\max_i\|c_i\|
                    \qquad (c_i\in B_j(P)).
\]
Then substitution extends uniquely to an isometric field
embedding \(G_j(P)\to G_j(P)\). The \(b_i\) form an orthonormal
basis over its image, of degree \(d\).
\end{proposition}
\begin{proof}
The supremum is multiplicative by taking limits of inner
Gauss norms as in \S\ref{mx:pf}. Since \(d>0\), testing just
one nonzero coefficient gives \(\|c\|\le\|c(w)\|\).
Contractivity supplies equality. Localizing over the smaller
ring gives a finite domain over a field, hence the whole
fraction field. Clearing denominators gives the same maximum
formula there. Completing this finite maximum product proves
both assertions.
\end{proof}

For example \(w=(U_1^p,U_2,\ldots,U_j)\) has basis
\(1,U_1,\ldots,U_1^{p-1}\) by grouping exponents. This gives
degree \(p\) even though the Jacobian vanishes. In one variable
\(w=\pi U\), \(0<|\pi|<1\), has a formal inverse but contracts
the norm of \(U\). The duplicate list \(1,1\) for the identity
substitution also shows the need for independence, tested on
\((1,-1)\) even in characteristic two. In contrast, a field
homomorphism into bounded series with isometric constant terms
automatically preserves norms. The constant term supplies a
lower bound for each element and its inverse. The ring map
\(t\mapsto t+U\) over \(\mathbb F_p\) with \(0<|t|<1\)
violates that conclusion, and indeed the inverse series has
unbounded coefficients.

For the one-variable power example take \(P\) perfect and
\(z=U\in G_1(P)=N\). The basis of \(N\) over powers is given
by the box on \(z\), by grouping exponents, clearing
denominators and completing. In \(N(z^{1/p})\) the corresponding
list of powers of \(z^{1/p}\) through degree \(p-1\) is
orthonormal over \(N\), as is seen by taking \(p\)-th powers.
For \(K=\mathbb F_p(t)\), \(M=K^p\), choose a unit \(a\in P\)
of transcendental residue. Take \(t^p\mapsto a^p+U\) on \(M\)
and \(t\mapsto a+U\) on \(K\). Rational denominators have unit
constant terms, and the second expansion on \(M\) is the first
one at \(U^p\). The new field is generated over \(N\) by the
value \(a+z^{1/p}\), whose residue is transcendental over
\(\widetilde P\) by the Gauss formula. This illustrates the
change of expansion before and after adjoining a root.

Even the rank-one identity module cannot ensure closedness over
an incomplete field. In the perfect closure of \(\mathbb F_p(t)\)
with the \(t\)-adic norm the partial sums of
\(\sum_{l\ge2}t^{l!}\) have no limit. No \(p\)-power of this
series can be rational, since arbitrarily long gaps followed
by nonzero coefficients contradict the eventual linear recurrence
obtained by clearing a denominator with nonzero constant term.

\begin{lemma}[Two uses of Frobenius]\ResultNode{Two uses of Frobenius}\label{eq:rootchangefinite}
Over a perfect valued field in characteristic \(p>0\) let
\(f\) be a bounded series with \(\lambda=[X_i]f\ne0\).
Suppose \(\|\partial_j f\|\le|\lambda|\) for every \(j\).
There exists a centred integral coordinate change \(c\)
with integral inverse and a bounded \(g\) such that
\[
            g^p=(f\circ c)(S_i),\qquad [X_i]g\ne0 ,
\]
where \(S_i\) replaces only \(X_i\) by its \(p\)-th power.

Also, let \(K/k\) have finite absolute \(p\)-degree with \(k\)
perfect. If every \(k\)-derivation of \(K\) is bounded, so is
every \(k\)-derivation of each intermediate \(M\) containing
\(K^{p^a}\) for some \(a\ge0\).
\end{lemma}
\begin{proof}
Write \(f=\lambda d_i+h^p\) by retaining in \(\lambda d_i\)
the terms with at least one exponent prime to \(p\).
The derivative estimate gives integral \(d_i\) with linear
coefficient one at \(X_i\). Perfectness gives bounded \(h\).
Use \(d_i\) in the \(i\)-th place of the identity tuple.
The linear determinant is one, so the inverse \(c\) is integral
by solving in each degree with that same linear matrix.
Take \(g=\lambda^{1/p}X_i+(h\circ c)(S_i)\). This proves the
assertion without completion.

For the descent let \(q=p^{a+1}\). The derivation on \(M\)
kills \(K^q\) and extends as a \(K^q\)-linear map to \(K\).
All term projections of the \(q\)-box in any fixed absolute
basis are bounded by Theorem~\ref{gl:jac} and
Corollary~\ref{eq:fpow}, since every absolute derivation
kills \(k\). Taking the maximum of the finitely many ratios
of the norms of image and input basis monomials, times this
projection bound, bounds the extended map.
\end{proof}

\subsection{Rescaling and incomplete coefficient fields}

\begin{lemma}\ResultNode{Lemma}\label{eq:rescale}
Let \(H_n\) be nonarchimedean valued fields and \(t_n>0\)
arbitrary. For any ultrafilter \(\mathcal U\) on the natural
numbers the ring
\[
 R=\{x\in\prod H_n:\ \exists C\in\mathbb R\
                   \forall n,\ |x_n|\le e^{Ct_n}\}
\]
surjects onto a valued field with
\(\displaystyle |\pi(x)|=\lim_{\mathcal U}|x_n|^{1/t_n}\).
\end{lemma}
\begin{proof}
The rescaled absolute values are ultrametric and multiplicative.
Boundedness of their sequence defines the displayed ring, and
the ultralimit exists by compactness and preserves these rules.
Quotient by the ideal of elements of seminorm zero. A positive ultralimit gives a positive lower bound on
a member of the ultrafilter. Invert there and put zero
elsewhere. This is in the ring and gives an inverse in the
quotient. These products and quotients stay in the same
set-theoretic universe as the given sequence.
\end{proof}

Compare Hils and Ludwig \cite[Theorem 3.6, p.~12]{eqHils}
on the metric ultraproduct. In testing equality of residues
of finite representatives one must use \(x-y\) in the
infinitesimal ideal. The printed test with \(xy^{-1}\)
already fails at \(x=y=1\). The final valuation formula there
is read on finite representatives. For example with a free
ultrafilter and \(H_n=\mathbb Q((t))\), \(0<|t|<1\),
\(t_n=1\), the sequence \(t^{-n}\) has infinite image under
the place. Every finite class has a globally bounded
representative by changing entries outside a member of the
ultrafilter.

Write \(M=A_F\) and \(E=J\) in the notation before
Theorem~\ref{eq:rigid}. For the next proposition retain only
a field \(E\) of characteristic \(p>0\) with finite orthonormal
\(p\)-basis \(u\), a lower triangular invertible \(M\) fixing
the first row \(e_0\), a matrix \(a\), and the ground maps
\(\alpha,\alpha_T\) on \(C\) with its basis \((s^0,s^*)\).
Here \(\alpha\) has integral image, \(\alpha_T\) takes the
prescribed values on the two parts of the basis and satisfies
the uniform weighted bound there specified. For finitely
many polynomials \(f_i\) form \(r_i^0\) by those prescriptions,
using \(Y=0\). Define \(W_d\) by reductions of integral
members of \((r_i^0,X_0-1)\) with reduced degree through \(d\).
The ideal here uses restricted multipliers over \(E\), even
if \(E\) is incomplete.

\begin{proposition}[Matrix estimate before completion]\ResultNode{Matrix estimate before completion}\label{eq:fullwindow}
Suppose \(W_d\) is wound and every integral restricted family
orthonormal modulo this ideal remains so after each isometric
embedding of \(E\) into a complete field. Then there are
\(C_0,t_0>0\) with the following property. For every pair of
linked isometric embeddings \(T_i:E\to H\) agreeing on \(a\)
put \(B=T_1(M)T_2(M)^{-1}\). For \(\mu\ge0\) the conditions
\[
 \|B\|\le e^{t_0},\qquad
  \max_I |c_I|^p\le e^\mu
       \left|\sum_{I<p}T_1(u)^I c_I^p\right|\quad(c_I\in H)
\]
imply \(\max(\|B\|,\|B^{-1}\|)\le e^{C_0\mu}\).
\end{proposition}
\begin{proof}
We check the changes in the proof of Theorem~\ref{eq:window}.
The integral lifts \(G_i,C_l\) of a basis of \(W_d\) and a
complement are polynomials over \(E\). A combination of the
\(C_l\) with coefficient maximum one cannot have quotient
seminorm below one. Otherwise some actual restricted multipliers
give an error below one, putting its reduction in \(W_d\).
Use the hypothesis to transport this lower bound to the
completion of \(H\). For each \(G_i\) an integral relation
with the same reduction has error strictly below one by
restrictedness. Its multipliers can be truncated over \(E\).
Thus the proof gives \(R>1,\delta<1\) with \(\rho R<1\)
and the same radius-\(R\) error bound by \(\delta\).
A negative \(\rho\) may first be increased to zero here.

When \(\|B\|\le R\), all substitutions take place in the
completed target. After setting \(X_0=1\) the two generator
lists agree because \(T_1(a)=T_2(a)\) and \(T_1(M)^{-1}B
=T_2(M)^{-1}\). The two substituted ground maps therefore
agree on \(s^*\), and on \(s^0\) by linkage. They are integral
and differ uniformly by some \(\theta<1\), by the weighted
bounds and linkage. Expanding any ground element in the
\(q\)-box improves the bound to \(\theta^q\) for every
\(q=p^h\). Hence the substituted relations agree. This is
the entire use here of the substitution in the proof of
Theorem~\ref{eq:rigid}. In particular no evaluation kernel
has been assumed.

It follows exactly as in Theorem~\ref{eq:window} that the
complementary coordinates of \(T_1(G_i)(BX)\) in the second
basis have norms at most \(\delta\|B\|^d\). For a sequence
contradicting the forward bound use Lemma~\ref{eq:rescale} on
the original targets with \(t_n=\log\|B_n\|\to0\),
\(t_n>0\), \(\mu_n/t_n\to0\). The complementary coordinates
vanish in the limit. Lemma~\ref{eq:boxchanges} supplies the
basis of the residue field, and the first coefficient inequality
preserves its independence in the limiting residue field.
The monic triangular basis and diagonal argument of
Theorem~\ref{eq:window} gives an integral limiting matrix of
norm \(e\), a contradiction. The inverse bound follows from
the same triangular inverse estimate.
\end{proof}

The constants work for every length of supplementary tuples
in the two target bases. The first basis estimate on adjoining
any such tuple implies the displayed one by setting all
coefficients involving supplementary entries to zero.
A symmetric initial matrix bound implies the forward bound.
Neither a common perfect subfield nor agreement there is needed.
For a formulation allowing characteristic zero but requiring
surjectivity of the characteristic power on an included
subfield, the zero case is empty since \(y^0\ne0\).

\subsection{Moving anchors at all levels}

\begin{lemma}[The first row]\ResultNode{The first row}\label{eq:rowbound}
Let \(h\) be a column with first entry one in an extension
of \(E\), let \(M\in{\rm GL}_m(E)\), and suppose that
\(x=Mh\) satisfies \(|d x|\ge\|d\|\) for every row \(d\)
over \(E\). For any system of rows and scalars over \(E\),
\[
 |\beta_b h-\alpha_b|\le\rho
 \quad\Longrightarrow\quad
 \beta_b-\alpha_b e_0=z_bM,\qquad \|z_b\|\le\rho .
\]
Independently, let rows satisfying the conclusion be given
and suppose \(e_0M=e_0\). If isometries \(T_1,T_2\) agree
on all \(\beta_b\) and \(\|B\|\le c\), \(c\ge1\), then
\[
               |T_2(\alpha_b)-T_1(\alpha_b)|\le c\rho .
\]
\end{lemma}
\begin{proof}
Take \(z_b=(\beta_b-\alpha_b e_0)M^{-1}\) and test against
\(x\). For the second assertion subtract the two transformed
equalities and multiply on the right by \(T_2(M)^{-1}\).
This gives
\[
  (T_2(\alpha_b)-T_1(\alpha_b))e_0=T_1(z_b)B-T_2(z_b).
\]
Nonempty data force \(\rho\ge0\), and empty data are allowed.
\end{proof}

At each level use the evaluated column \(\eta(h)\) of the
orthonormal flag. Each moving anchor is either one of these
entries or a dependent entry in \(a\eta(h)\). Thus its row
\(\beta_b\) is a coordinate row or a row of \(a\), and its
scalar is \(\alpha_b=\alpha(s_b^*)\). The ground approximation
on \(s^*\) is exactly the first hypothesis. Agreement on \(a\)
suffices for the second conclusion. This applies at the top,
on an invariant quotient and on a flattened quotient, over
any ground, without linkage or a characteristic restriction.

\begin{lemma}[A dense separable field]\ResultNode{A dense separable field}\label{eq:densecount}
Let \(E\) be complete with orthonormal \(p\)-basis \(u\) of
length \(j\) and \(D\) a complete extension finite over a
completed Gauss field in \(d\) variables over \(E\). If a
dense subfield \(N\subset D\) is finite separable over
\(E(y)\) for an algebraically independent \(d\)-tuple \(y\)
over \(E\), then \((u,y)\) is a \(p\)-basis of \(D\).
\end{lemma}
\begin{proof}
In the Gauss field the box on \(u\) and the variables is
orthonormal by grouping exponents, clearing denominators and
completing. For arbitrary Gauss radii use the corresponding
monomial lengths in this calculation. Thus
\([D:D^p]=p^{j+d}\) by the finite degree comparison in
Lemma~\ref{eq:boxchanges}. The box on \(u,y\) spans over
powers in \(E(y)\), hence also in \(N\) because
\(N=E(y)N^p\) by separability. Its \(D^p\)-span is closed,
being finite dimensional over a complete field. Density and
the count prove the claim.
\end{proof}

\begin{theorem}[Uniform row agreement at every level]\ResultNode{Uniform row agreement at every level}\label{eq:allrigid}
For an orthonormal flag with the normal specialized presentation
at any of the top, invariant and flattened levels, the conclusion
of Theorem~\ref{eq:rigid} holds. Thus there exist \(R_1>1\)
and \(\epsilon_1>0\) such that in every complete target linked
isometries agreeing on the distinguished entries satisfy
\[
     \|B\|\le R_1,\quad\|T_1(a)-T_2(a)\|\le\epsilon_1
              \quad\Longrightarrow\quad T_1(a)=T_2(a).
\]
This uses the ordinary level conditions below, in prime
characteristic, with arbitrary ground field. It requires
neither woundness nor agreement on a perfect subfield.
\end{theorem}
\begin{proof}
We give the precise inputs and verify the independence needed
for this assertion. Let \(E=J\) be the spherically complete
coefficient field with all positive real values and finite
orthonormal \(p\)-basis \(u\), in the complete ambient field
of \(\eta\). The anchored part \(t_b\) of the valued basis
of \(K\) has \(\ell\) entries and \(\eta(t_b)\subset E\).
The field \(K\) is finitely generated over the trivially
valued \(C\) with finite \(p\)-basis \((s^0,s^*)\). Use
the ground maps and approximations, the generator lists,
the defining polynomials and the polynomial spanning property
preceding Theorem~\ref{eq:rigid}, with \(t_b\) in place of
the distinguished list there. The additional polynomials give
\(d\) elements \(y\), where \(\ell+d\) is the absolute basis
length of \(K\). Thus \((t_b,y)\) is an absolute \(p\)-basis
by the count after passage to fractions in that theorem.

The level supplies a Taylor map and an integral centred
substitution killing the displacements of \(u\), as in
Lemma~\ref{eq:fibrerestrict}. It also supplies \(d\) integral
series in the \(E\)-span of the substituted images of \(K\)
satisfying the Gauss lower bound on polynomial combinations.
This is the fibre dimension, independent of the flag size.
The substituted Taylor map is isometric by its constant term
and contractivity. Since it fixes \(u\), every nonconstant
term of the image of \(c\in E\) has degree at least \(p^h\)
by expansion in the \(p^h\)-box, for each \(h\). Hence it
fixes \(E\). Taking the same linear combinations of \(\eta(K)\)
gives a unit Gauss tuple \(z\in E[\eta(K)]^d\).

Put \(D=\overline{E(\eta(K))}\). Lemma~\ref{mx:onedense}
applied to \(C,K,\eta,\alpha\) gives a dense \(N\subset D\)
finite separable over \(E(\eta(y))\). Choose \(z'\in N^d\)
within one of \(z\). Telescoping monomials preserves the Gauss
identity. Thus \(N\) has transcendence degree at least \(d\),
hence exactly \(d\), and \(\eta(y)\) is algebraically
independent. Also \(N/E(z')\) is finite, so \(D\) is finite
over the completion of \(E(z')\) by closedness of a finite
span over that completion. Lemma~\ref{eq:densecount} proves
the independence of \(u,\eta(y)\) over powers in \(D\).

Finally \(x=M\eta(h)\) is integral and orthonormal, and
\(\eta(h^1)=a\eta(h)\) by the flag conditions. Each restricted
series over \(E\) evaluated at \(x\) lies in \(D\) by truncation.
The evaluated ground map \(\alpha_T(x,0)\) equals \(\eta\)
on \(C\), by the prescribed basis values and uniform strict
approximation as in Theorem~\ref{eq:rigid}. Consequently
\(w(x,0)=\eta(y)\) and the specialized ideal vanishes at
\(x\). Normality gives the reverse inclusion of the evaluation
kernel in the ideal. The independence just obtained applies
to all the restricted values occurring in the proof of
Theorem~\ref{eq:rigid}. This replaces its sole use of
Theorem~\ref{eq:tensor}. The kernel annihilator, the choice
of smaller radii and the final substitution of that proof
now apply verbatim, with Lemma~\ref{eq:normalized} giving
the quotient bound. In particular both radii have been
chosen before the target and the two embeddings.
\end{proof}
\clearpage
\section{The closed fibre and the scalar approximation}\label{gl:characters}

We now verify two requirements used in the countability argument.
A point of a closed algebra need not extend to the chosen closed
polydisc with the given coefficients. It can be necessary to
change the embedding of the coefficient extension on an entire
component. In a different direction, approximating a member of
\(L\) by a sum involving powers of other members will suffice
to approximate it by a single scalar.

\subsection{A character on the entire closed algebra}

Here is a form of the character argument which separates its
two finiteness requirements. We use a complete nontrivially
valued field \(J\) and an affinoid domain \(A\) over \(J\),
with integral generators \(x\), in the sense of a presentation
by the Tate algebra with quotient norm. Suppose
\[
 J\langle W_1,\ldots,W_m\rangle\longrightarrow A
                  \xrightarrow{\,e\,} P\langle Z_1,\ldots,Z_m\rangle
\]
are respectively finite injective and isometric, the latter
over \(J\). Require that \(\widetilde P[Z]\) be finite over
\(\widetilde P[\overline{e(x)}]\). The numbers of variables on
the two ends are equal.

\begin{theorem}[One conjugate for all values]\ResultNode{One conjugate for all values}\label{gl:bounded}
Let \(i:P\hookrightarrow Q\) be isometric with \(Q\)
algebraically closed, spherically complete and having every
positive real norm. For any contractive unital character
\(\chi:A\to Q\) extending \(i|_J\) there exist a closed
tuple \(z\in(Q^\circ)^m\) and an isometric automorphism
\(\sigma\) of \(Q\) fixing \(i(J)\) such that
\[
                  \chi(a)=\sigma\big((i_* e(a))(z)\big)
                             \qquad(a\in A).
\]
\end{theorem}
\begin{proof}
Identify \(J\) with its given copy. Put \(r=i_*e(x)\),
\(B=Q\langle Z\rangle\), \(A_Q=Q\widehat\otimes_J A\).
The assignment \(x\mapsto r\) defines a map \(q:A_Q\to B\).
Indeed the relations vanish by passage to polynomial truncations.
The extended presentation is a quotient by the extended ideal,
closed by \cite[Theorem 1.1.5(3), p.~4]{glAWS}.

The composite \(Q\langle U\rangle\to A_Q\xrightarrow{q}B\),
\(U\mapsto r\), is a bounded map of strict affinoid algebras
over the complete nontrivially valued field \(Q\), since
\(\|r_i\|\le1\). Its reduction
\(\widetilde Q[U]\to\widetilde Q[Z]\) is finite by the
hypothesis over \(\widetilde P\) and scalar extension.
Thus the composite is finite by the reduction criterion of
Bosch, G\"untzer and Remmert \cite[Fact 3.4.1.1, p.~19]{frTemRed}.
The same generators suffice over \(A_Q\).

We recall exactly which component results are needed. For an
affinoid over a complete nontrivially valued field, extension
to a complete field is faithfully flat and respects finite
modules. For a domain of dimension \(m\) this extension is
equidimensional of dimension \(m\). See Conrad
\cite[Lemmas 1.1.5(1) and 2.1.5, pp.~6, 12]{glComp}.
The dimension of the original domain is \(m\), by the finite
injection, dimension for integral extensions
\cite[Lemma 10.112.4, \stacks{00OK}]{Stacks} and dimension of
the Tate algebra \cite[Theorem 1.1.5(1)]{glAWS}.
The same argument with \(q\) shows
\(\dim(A_Q/\ker q)=\dim B=m\).
The kernel is prime, and minimal since a smaller prime would
lengthen a chain of length \(m\).

An affinoid is quasi-separated with finitely many components,
given by its minimal primes. By Conrad
\cite[Theorem 3.4.2(1),(2), pp.~26--27]{glComp} they become
geometrically irreducible after splitting into components over
a finite separable extension, and the components after any
further extension are precisely the ones obtained from these.
Take a Galois closure \(J_1\) inside \(Q\). Thus the minimal
primes after extension to \(Q\) correspond to those over \(J_1\).
The latter are permuted transitively by \(\operatorname{Gal}(J_1/J)\).
Indeed the finite scalar extension is flat so that the minimal
primes lie over zero by going down. After localizing they are
the factors of the finite separable algebra
\(\operatorname{Frac}(A)\otimes_J J_1\). The invariants of
this algebra are \(\operatorname{Frac}(A)\) since field extension
preserves the simultaneous kernel of the finite list of
differences on \(J_1\). An orbit other than the whole set would
give a nontrivial invariant idempotent.

Each Galois element is isometric by completeness. It extends
to an isometric automorphism of \(Q\) by the maximal graph
argument in Lemma~\ref{fr:large}, pairing lifts of the same
residue transcendence basis over the common residue image.
There is no smallness requirement for a self-map of \(J_1\)
in this argument. Extend \(\chi\) to a \(Q\)-character
\(\chi_Q\) by its integral generator values. Take a minimal
prime inside its kernel and choose \(\sigma\) taking \(\ker q\)
to that prime by coefficient action. Now
\[
                   \sigma^{-1}\chi_Q\sigma_*
\]
is \(Q\)-linear and kills \(\ker q\). The finite injection
\(A_Q/\ker q\subset B\) gives a prime above its maximal kernel
by lying over. The quotient is a finite domain over \(Q\),
hence \(Q\) since \(Q\) is algebraically closed. This yields
a character on \(B\). Its values \(z_l\) on the variables
are integral, since otherwise \(1-Z_l/z_l\) is a unit killed
by the character. Telescoping monomials expresses
\(f-f(z)\) in the ideal of \(Z_l-z_l\), as the divided
differences of monomials have norm at most one. No continuity
of this last algebraic character was assumed. Thus it is
evaluation at \(z\). Restrict to \(A\), which \(\sigma_*\)
fixes, and undo \(\sigma^{-1}\).
\end{proof}

\begin{remark}[Two issues with scalar descent]\ResultNode{Two issues with scalar descent}\label{gl:conradcare}
A splitting of the injection of finite modules as Banach spaces in the
proof of \cite[Lemma 1.1.5]{glComp} is used as a left inverse
to that injection. In the purely inseparable argument of
\cite[Lemma 3.4.1]{glComp}, over a finite extension \(D'/D\)
with \((D')^q\subset D\), use the ideal generated by the
\(q\)-th powers of elements of the ideal. On a finite scalar
extension of a \(D\)-affinoid these generators are already
defined over \(D\). This operation preserves the radical,
commutes with localization, and the contractions agree on
overlaps by faithful flatness.

An ordinary ideal power indexed just by the extension need not
work. Let \(D=\mathbf F_p((t))\), \(\alpha^p=t\),
\(D'=D(\alpha)\). For any \(q=p^a\) take the truncated
algebra \(D[x,y,z]/(x,y,z)^{q+1}\) and after extension the
ideal \((x+\alpha y,z)\). Projection of its ordinary \(q\)-th
power onto the two coefficients of \(xz^{q-1},yz^{q-1}\)
has image \(D'(1,\alpha)\). Only one product of generators
contributes. This line does not descend to \(D\).
\end{remark}

\begin{example}[Where the character argument fails]\ResultNode{Where the character argument fails}\label{gl:boundedtests}
Coordinate spanning does not imply finiteness. For
\(0<|a|<1\), the injection \(U\mapsto aZ\) of one-variable
Tate algebras has \(Z\) in the scalar span but no point over
\(U=1\), since \(aZ-1\) is invertible. With \(U\mapsto Z\)
that point exists and requires the closed boundary even up
to isometric conjugation. In the normed division of
Theorem~\ref{eq:affinoid}, a uniform bound below one matters.
For example, the norms \(|a|^{1/2^n}\) of successive roots in an algebraically
closed field are each strictly below one and have supremum
one. This explains why a finite list of witnesses is useful.

For a product of two copies of \(J\), coefficient automorphisms
preserve the two idempotents separately. The two projections
cannot be exchanged by such conjugation. Even for a field,
the isometric automorphism of \(\mathbf F_9((s))\) fixing
\(\mathbf F_9\) and taking \(s\) to \(2s\) cannot be
represented by a conjugation fixing \(\mathbf F_3((s))\).
Finally on \(\mathbf F_8\) let \(\sigma\) be squaring.
Conjugating the identity by using \(\sigma\) on both sides
would give fourth power, which fails linearity over this field.
\end{example}

\begin{corollary}[Characters of a fibre]\ResultNode{Characters of a fibre}\label{gl:allcharacters}
Under the four hypotheses of \S\ref{eq:building}, every
contractive character of \(A\) over \(J\) into a field \(Q\)
as above is of the form in Theorem~\ref{gl:bounded}, with
\(e=\mathcal E|_A\). In particular the closed-point
factorization in Theorem~\ref{gl:count} is automatic.
\end{corollary}
\begin{proof}
Use the finite list supporting the two coordinate presentations
in \S\ref{eq:building}. Proposition~\ref{eq:finitehull}
gives finiteness of the reduction on that list. By
Theorem~\ref{eq:affinoid} adjoin \(w,b\) to the generators.
Evaluation on \(w\) is injective from the Tate algebra by
the simultaneous Gauss property, first on polynomials and then
by truncation. The fixed \(b_l\) give finiteness. Their normed
representations give a presentation with quotient norm the
original one. Enlarging the list preserves finiteness on
reduction. The restriction of the Taylor substitution is
isometric, fixes \(J\) and has restricted image, as proved in
\S\ref{eq:building}. Hence the theorem applies without a
previous choice of an affinoid generating flag. For the final
assertion take \(Q=P\) and restrict to \(L\).
\end{proof}

\subsection{Recovering the leading scalar}

\begin{proposition}[One power step suffices]\ResultNode{One power step suffices}\label{gl:leadscalar}
Suppose that \(|L^\times|\subseteq|J^\times|\). In
\(\widetilde P\) let \(G\) be the field over \(\kappa=\widetilde J\)
generated by the classes of \(cu\), \(c\in J,\ u\in L,\ |cu|=1\).
Assume \(G\subseteq F\) with \(F/\kappa\) finitely generated.
Suppose every \(u\in L^\times\) admits a finite expression with
\(b_i\in J,\ a_i\in L\) satisfying
\[
       |u-\textstyle\sum_i b_i a_i^p|<|u|,\qquad
                           |b_i a_i^p|\le|u|.
\]
Then \(G/\kappa\) is finite separable. If every separably
algebraic residue in \(\widetilde{J(L)}\) over \(\kappa\)
lies in \(\kappa\), then for each such \(u\) there exists
\(a\in J\) with \(|u-a|<|u|\).
\end{proposition}
\begin{proof}
Drop zero terms, choose \(|\lambda_i|=|a_i|\) in \(J\), and
reduce the scaled approximation. We obtain
\[
     \overline{cu}=\sum_i\overline{cb_i\lambda_i^p}\,
                            \overline{(a_i/\lambda_i)}^{\,p}.
\]
Hence \(G=\kappa G^p=\kappa G^q\) for every \(p\)-power \(q\).
If \(z\in G\) were transcendental over \(\kappa\), include it
in a transcendence basis \(T\) of \(F/\kappa\). Then
\[
   q=[\kappa(T^q,z):\kappa(T^q)]
       \le [\kappa F^q:\kappa(T^q)]\le [F:\kappa(T)].
\]
The equality follows by collecting exponents of \(z\) modulo
\(q\) after clearing denominators. The last inequality follows
by taking \(q\)-th powers of a basis and extending scalars.
This is impossible for arbitrarily large \(q\).
Algebraic constants in a finitely generated extension form a
finite extension \cite[Lemma 9.26.11, \stacks{037J}]{Stacks}.
Indeed any finite subextension has the same degree upon adjoining
a transcendence basis, hence these degrees are bounded.
Take one of maximal degree. For large \(q\) the \(q\)-th powers
of generators of \(G\) are separable, by removing the common
\(p\)-powers of exponents in their minimal polynomials. They
still generate \(G\) over \(\kappa\).
Under the last assumption \(G=\kappa\). Lift the residue of
\(cu\) to \(J\) and divide by \(c\).
\end{proof}

All three restrictions matter even for trivial norms.
Over \(J=\mathbf F_p\) take the perfect closure of
\(\mathbf F_p(s)\) as \(L\). The power approximation is exact
and the algebraic constants are \(\mathbf F_p\), but the
transcendental element with all its roots fails the degree
test in the proof. With \(L=\mathbf F_p(s)\) the power
approximation itself fails at \(s\). With \(L=\mathbf F_{p^2}\)
the obstruction is a separable constant.

\subsection{The family at a specified level}

\begin{theorem}[Two ways to stop the descent]\ResultNode{Two ways to stop the descent}\label{gl:level}
Take the data of \S\ref{eq:building}. Let \(K\) be nontrivially
valued and thick of finite absolute \(p\)-degree, and suppose
the Taylor expansion on \(N\) restricts to virtual coordinates
on \(L\) as in Theorem~\ref{eq:tensor}. Assume the one-step
approximation of Proposition~\ref{gl:leadscalar}. On the fibre
assume that ambient isometries fixing \(L\) preserve the scalar
row norms, and that there are countably many components in the
following sense. Every embedding of \(K\) uniformly near \(\eta\)
and agreeing with it on the specified base subfield mapped
into \(J\) has a presentation
\[
          a\longmapsto\gamma(H(a)(z)),
          \qquad |z|<1 ,
\]
where \(\gamma\) preserves leading terms and \(\gamma\eta\)
ranges in a fixed countable list. The ground is the prime field,
or a specified perfect ground respected by the comparisons.
Then either of the following suffices for a polynomial family.
\begin{enumerate}
\item For a flag frame an unwound bounded space generates the
ideal of its reduced frame.
\item The comparisons of \S\ref{gl:origmodel} hold with infinitely
many original decks.
\end{enumerate}
\end{theorem}
\begin{proof}
The finite list in Theorem~\ref{eq:affinoid} makes
\(\widetilde A\) a finitely generated \(\kappa\)-algebra.
In particular its fraction field contains the normalized
residues needed in Proposition~\ref{gl:leadscalar}. Its last
condition is hypothesis two of \S\ref{eq:building}.
Thus we have scalar approximation with exponent zero, and
Theorem~\ref{eq:tensor} gives the row estimates at all powers.
For the first alternative retain its frame. For the second use
Theorem~\ref{eq:flag} starting with the list \((1)\).

Theorem~\ref{eq:series} gives orthonormality over bounded
series and Proposition~\ref{gl:hullring} supplies the induced
actions by the hypotheses of \S\ref{eq:building}. For the
normalized good point of Lemma~\ref{gl:good} the open
factorization holds by the stated component assumption,
since that point fixes \(J\). The closed factorization holds
by Corollary~\ref{gl:allcharacters}. The two remaining
conditions of Theorem~\ref{gl:count} are the row invariance
and the given Taylor substitution, with closed-point
homogeneity from \S\ref{eq:building}. We have proved its
countability conclusion for this frame. Now apply
Corollary~\ref{gl:countjoin} or~\ref{gl:infinite}, respectively.
\end{proof}

For the terminal layout of Corollary~\ref{eq:ready}, the
first alternative holds for the frame enlarged there.
Indeed \(\|H(h)-\eta h\|<|\eta h|\) for \(h\ne0\) by
closed-point homogeneity with preservation of leading terms.
A nonzero reduction of the normalized difference would survive
at a closed residue point since the series is restricted and
the residue field infinite. The required factorizations and
approximation have just been verified.
For a descent by contradiction one needs a level on which
neither alternative has already occurred, and a construction
lowering the index of such a level.

\begin{corollary}[The comparison hypotheses at the top]\ResultNode{The comparison hypotheses at the top}\label{gl:topcompare}
Under the standing hypotheses of Theorem~\ref{gl:level} take
two models in the sense of \S\ref{mx:pf} with the same actual
field \(M\), the first over a large \(P_*\) embedded in \(P\)
over the ground. Retain the first condition of
\S\ref{gl:origmodel} and its closed fibre, including
the finite-span isometry and homogeneity. Then no additional
deck conditions or comparisons have to be assumed. The two
deck sets are finite simultaneously, and in the absence of a
polynomial family they are finite.
\end{corollary}
\begin{proof}
The small field \(K\) lets us align the constant points as
explained in \S\ref{gl:origmodel}. Theorem~\ref{mx:triangle}
applies to the two expansions over \(P\). It gives the
triangular comparison, the base Jacobian condition and the
norm permutation for both kinds of ambient isometry. The
first condition gives the Taylor basis extension on \(E\).
Its vertical orthonormality test follows from the finite-span
isometry of \(e\), since the vertical coordinate change
preserves the Gauss norm. Thus Theorem~\ref{mx:deck} applies
to the returned model, and Corollary~\ref{mx:prior} to the
original one. This proves all the comparison assertions,
including extension of the bounded-row tests for the original
decks. Theorem~\ref{gl:dcorr} now gives the bijection.
The infinite case would give the second alternative of
Theorem~\ref{gl:level}.
\end{proof}

\subsection{Counting the components before passing to the frame}

One can now remove the countability assumption from
Theorem~\ref{gl:level} once a universal vertical disc has been
constructed on \(K\). The argument below uses the open ball
of the intermediate field directly. This avoids any assertion
that extraction of roots commutes with fixing a formal variable.

Let \(k\) be the perfect ground. For a model \((M,\Phi)\)
of \S\ref{mx:pf} write \(B_0=k(t_1,\ldots,t_j)\). The
model prefix belongs to \(M\), and \(K^q\subset M\) for
\(q=p^b\). A \emph{universal vertical disc} at \(\eta\)
is a contractive bounded expansion on \(K\) fixing \(B_0\),
with constant term \(\eta\), through which any other such
expansion in finitely many variables factors by an integral
tuple of zero constant term. Here and below require this also
after extension of coefficients to the large fields being tested.
Changing coordinates by an integral origin-fixing disc
automorphism preserves the property.

\begin{theorem}[Countably many classes over the base]\ResultNode{Countably many classes over the base}\label{gl:countcomponents}
Let \(H\) be a universal vertical disc on \(K\) at the centre
of the model. For every large isometric extension \(i:P\to Q\)
there is one countable set \(\mathcal S\) of embeddings of \(K\)
into \(Q\) such that every embedding \(\lambda\) uniformly near
\(i\eta\) and agreeing with it on \(B_0\) is of the form
\[
     \lambda(h)=g\big((i_*H(h))(z)\big),\qquad
     g i\eta\in\mathcal S,\qquad |z|<1 ,
\]
where \(g\) preserves leading terms and fixes the given image
of \(k\).
\end{theorem}
\begin{proof}
Identify coefficients with their images under \(i\).
Apply Theorem~\ref{gl:evaluate} to \(\lambda|_M\), using
the model coordinates. Their virtual generation estimates
survive isometric scalar extension by the same finite
presentations. We obtain a point \((a,v)\) with
\(\beta(a)=\beta(0)\). There are countably many possibilities
for \(a\). Indeed \(\det D\beta\) has absolute value
\(d=|\det D\beta(0)|>0\) at every open point by
Theorem~\ref{mx:triangle}. On scaling the base variables by
a scalar of norm \(\rho<1\), \(\beta-\beta(0)\) becomes
restricted and its new determinant has norm \(\rho^j d\)
everywhere on the closed unit polydisc. Apply
Lemma~\ref{mx:roots} for a sequence of such radii tending to
one. For \(j=0\) the base tuple is empty.

For each occurring \(a\) select one such embedding
\(\lambda_a\) with parameter \((a,v_a)\), and use these
embeddings for \(\mathcal S\). By Proposition~\ref{fr:lead}
choose \(g\) preserving leading terms with \(g\eta=\lambda_a\).
Let \(F^{-1}\) denote the inverse of the \(q\)-power
automorphism of \(Q\). Define a bounded expansion on \(K\)
by
\[
             R(h)=F^{-1}_*
                  \big(\Phi(h^q)(a,v_a+Z)\big).
\]
Here only the \emph{coefficients} undergo inverse Frobenius.
This is a ring map. Its coefficient bound is \(|\eta(h)|\)
since the original bound was \(|\eta(h)|^q\). Its centre is
\(\lambda_a\) and it is constant on \(B_0\), because the base
entries use only \(X\). Thus \(g^{-1}_*R=H(\gamma)\) for
an integral tuple \(\gamma\) without constant term. Evaluate
at \(u=g^{-1}(F^{-1}(v-v_a))\). This is open, so
\(z=\gamma(u)\) is open. Since
\[
 R(h)(F^{-1}(v-v_a))
     =F^{-1}\big(\Phi(h^q)(a,v)\big)=\lambda(h),
\]
the desired identity follows. Both the coefficients and the
argument in this last evaluation have undergone inverse
Frobenius. All evaluations converge by boundedness and strict
smallness of the argument.
\end{proof}

\begin{lemma}[Lifting the vertical disc]\ResultNode{Lifting the vertical disc}\label{gl:liftorigin}
Suppose the full Taylor expansion on \(N\) restricts to
virtual coordinates \(\Phi_K\) on \(L\), with the indicated
identification of variables. Suppose its restriction to \(M\)
is the model expansion after an integral centred substitution
with base tuple \(c\). Assume the increments defining
\(\sigma\) are \(W(c)\) with \(W(0)=0\).
Every contractive expansion \(H\) on \(K\) at \(\eta\) fixing
\(B_0\) is an integral centred substitution into the Taylor
variables that annihilates those increments.
\end{lemma}
\begin{proof}
The full-coordinate factorization in the proof of
Theorem~\ref{mx:triangle}, with actual field \(K\) and
empty prefix, gives the substitution \(\ell\).
On the \(j\) base entries we have
\(\beta(c(\ell))=\beta(0)\). The formal inverse of
\(\beta-\beta(0)\) exists since the base Jacobian is
nonsingular at zero. Hence \(c(\ell)=0\) and \(W(c(\ell))=0\).
If there are supplementary Taylor variables set them to zero
before the factorization, using the stated compatibility on
that specialization.
\end{proof}

Thus for a universal restricted fibre meeting these conditions
the substitution and countability requirements of
Theorem~\ref{gl:level} hold simultaneously, with the base
\(B_0\) when \(\eta(B_0)\subset J\). This deduction does
not require the intermediate field to be \(K\) or the power
exponent to be minimal.
\clearpage
\section{Two finite maps at a change of centre}\label{eq:layers}

In a model with a base of dimension \(j\), two different finite
maps enter the comparison. The quotient on the base is separable
and may have many points over the origin. Restoring missing
\(p\)-th roots in the field gives a second map, radicial on the
whole disc. Their effects on the norm can both be computed on
bounded series. We give the constructions for the absolute
basis of Proposition~\ref{gl:initial}, allowing a perfect
subfield \(k\) of the ground to remain fixed, for example
\(\mathbf F_p\).

\subsection{The separable map on the base}

An integral automorphism in \(j\) variables in this section
has zero constant term and integral coefficients together
with its inverse. Equivalently its coefficients are integral,
its constant term zero, and its linear determinant a unit.
Indeed solve degree by degree with the integral inverse of
the linear matrix. For \(0<|\pi|<1\) let \(A_{i,\pi}\)
replace \(X_i\) by \(X_i^p-\pi^{p-1}X_i\), fixing all
other coordinates. A tower \(w\) of length \(r\) is a
composition of \(r\) such elementary maps interspersed
with integral automorphisms, including possible initial
and final automorphisms. In particular the identity
separates equality of base points, gives an exact
factorization \(\beta=\beta\circ{\rm id}\) of every
base map and gives the length zero choice at any level.

\begin{theorem}[Artin--Schreier towers]\ResultNode{Artin--Schreier towers}\label{eq:astower}
Let \(P_0\) be complete of characteristic \(p\), and put
\(O=B_j(P_0)\). For a tower \(w\) of length \(r\),
substitution is isometric. Over \(O(w)\), \(O\) has an
integral orthonormal module basis of length \(p^r\) starting
with \(1\). Thus the norm of a sum is the largest norm of
its coordinates. There is a \(c<1\) such that for every
integral \(f\in O\), some integral \(g\in O\) satisfies
\[
                   \|f^{p^r}-g(w)\|\le c .
\]
The Jacobian determinant has nonzero constant of norm
equal to its series norm. After any complete algebraically
closed extension with nontrivial norm each open fibre
has \(p^r\) distinct points, and a bounded series there
constant on all open fibres belongs to the substitution
image. If \(\xi:O\to E\) is an isometric homomorphism
into a valued field, then
\[
               w^\xi(H)=\sum_{I\ne0}\xi(D_I w)H^I
\]
is a tower of the same length, where \(D_I\) denotes
coefficient extraction at \(H^I\) in \(f(X+H)\).
\end{theorem}
\begin{proof}
All assertions about bases and norms for an automorphism
follow by applying its inverse. For one elementary map,
first substitute \(X_i^p\) in place of \(X_i\).
The map
\[
            (f_a)_{0\le a<p}\longmapsto
                    \sum_a f_a(X_1,\ldots,X_i^p,\ldots)X_i^a
\]
is an isometric isomorphism of normed vector spaces by
partition of exponents. Replacing \(X_i^p\) by
\(X_i^p-\pi^{p-1}X_i\) changes this operator by norm at
most \(|\pi|^{p-1}\), by telescoping or reduction
coefficient by coefficient. The perturbed operator is
still isometric and onto by geometric inversion. Every
\(f^p\) belongs to the unperturbed image on the summand
\(a=0\). This proves the approximation for one step.

For \(w=w_1\circ w_2\) use the basis \(b_i(w_2)d_h\),
where \(b_i,d_h\) are the respective bases for \(w_1,w_2\).
The successive expansions give the norm formula. Apply
the approximation for \(w_2\) first, raise to \(p^{r_1}\)
and then approximate through \(w_1\). The new error is
bounded by \(\max(c_2^{p^{r_1}},c_1)\). The Jacobian
claim follows from the chain rule, since the elementary
determinants are scalars and all automorphism determinants
have unit constant and integral coefficients.

For a prescribed open value each elementary polynomial
has \(p\) distinct roots, all open since a root of norm
at least one would have image of norm at least one.
Automorphisms give bijections on the open disc. For a
bounded series constant on fibres of an elementary map,
evaluate its basis expansion at the \(p\) distinct roots
over any open tuple. Interpolation forces the coordinates
in degrees \(1,\ldots,p-1\) to vanish there. This holds
for all open tuples, so the series vanish by testing
on inner radii as in Theorem~\ref{eq:series}.
Surjectivity permits iteration, first descending through
the innermost map and retaining constancy on the remaining
fibres. The argument also shows that the original series
descends over \(P_0\) when constancy is checked after extension,
by uniqueness of the basis expansions.

Finally, if \(B\) is integral and centred, the formal identity
\[
  f(B(X+H))=\sum_I (D_I f)(B(X))
                                (B(X+H)-B(X))^I
\]
holds in the joint power series ring. For a bounded \(f\)
the coefficient series on the right are bounded. Each
\(H\)-coefficient is a finite sum, so one may apply \(\xi\)
afterwards. In particular
\[
   (f\circ B)^\xi=f^{\xi\circ\sigma_B}\circ B^\xi ,
                \qquad \sigma_B(g)=g(B).
\]
The transformed tuple for an automorphism \(f\) is an
automorphism. Its linear determinant is
\(\xi((\det Df)(B))\), of norm one by its unit constant
and integrality. For the elementary map additivity gives
the same map with \(\pi\) replaced by \(\xi(\pi)\).
This proves the last assertion by composition.
\end{proof}

\subsection{Restoring a missing root}

Call a centred integral substitution \(c\) in \(m\) variables
radicial if it has the following properties. For every bounded
\(F\) and every coefficient of \(F\), some coefficient of
\(F(c)\) has at least that norm. A fixed \(p\)-power \(q\)
takes the integral series into the image of the integral
series. Finally the bounded series form a finite free module
with integral orthonormal basis over the substitution image.
The first condition is stated coefficient by coefficient to
include suprema that are not attained. It implies isometry.
The power condition extends to bounded series by scaling.
For any complete algebraically closed coefficient extension
the open point map is bijective. Indeed obtain \(g\) integral
with \(g(c)=X^q\), necessarily centred. Raising coefficients
alone to the \(q\)-th power, denoted by brackets, gives
\[
                 c^{[q]}(g(X))=X^q
\]
by substituting \(c\) and using injectivity. Thus the inverse
on points is \(z\mapsto g(z)^{1/q}\).

An expansion of a field at a given isometric embedding will
mean a homomorphism with this embedding for constant term
and coefficients bounded by the norm of the argument. For
\(B=k(t_b)\) and an absolute \(p\)-basis \((t_b,y)\) of
the field, a universal expansion over \(B\) is constant on
\(B\), has \(m=\#y\) variables, has nonsingular linear
matrix on \(y\) and admits the following property. Every
expansion over \(B\) at the same centre, in any finite
number of variables and after any isometric extension of
the coefficients, factors through it by an integral centred
substitution. Uniqueness of the tuple follows by formal
inversion on \(y\).

\begin{theorem}[The relative radicial map]\ResultNode{The relative radicial map}\label{eq:radextension}
Let \(k\) be perfect and \(B=k(t_b)\subset M\subset K\)
with \(K^{p^a}\subset M\), where \(t_b\) is part of a finite
absolute \(p\)-basis of \(K\). Use an embedding of \(K\)
in an algebraically closed, spherically complete \(P_0\).
For a universal expansion \(\Psi\) of \(M\) over \(B\)
there is a universal expansion \(\Psi'\) of \(K\) over
\(B\) with
\[
           \Psi'(h)=\Psi(h)(c)\quad (h\in M).
\]
For \([K:M]=p^r\) the map \(c\) may be chosen radicial,
of module rank \(p^r\) and exponent \(r\), meaning \(q=p^r\).
Every bounded series is a finite sum of
\(F(c)\Psi'(h)\) with \(F\) bounded and \(h\in K\).
With any prescribed universal expansion of \(K\) the
unique comparing tuple has these properties too.
\end{theorem}
\begin{proof}
The finite box for \(K/K^{p^a}\) proves finiteness. The
absolute \(p\)-degree is the same in each intermediate
field by degree comparison through Frobenius. The prefix
\(t_b\) remains independent and can be completed to a
basis in each. If \(z\notin M,\ z^p=f\in M\), then
\(f\notin M^p(t_b)\). Otherwise comparing the \(t_b\)-box
with \(z^p\) over \(K^p\) puts \(z\) in \(M\).
Hence some complementary partial derivative of \(f\) is
nonzero by differentiating its unique box expansion.
Replacing the corresponding entry \(y_h\) by \(f\)
gives a basis of \(M\), since \(f\) lies outside the field
generated over \(M^p\) by the remaining entries, of index
\(p\). Replacing \(f\) by \(z\) then gives a basis of
\(M(z)\) by generation and the unchanged degree.

Write \(F=\Psi(f)\). The first coefficients of \(\Psi\)
are derivations at the centre. Their invertible matrix on
the complementary basis gives
\[
            0<|\lambda|=|[X_i]F|=\max_l |[X_l]F|
\]
for an \(i\). Each coefficient of every \(\partial_l F\)
has norm at most \(|\lambda|\). To see this, at an open
point \(a\), evaluation of \(\Psi\) moves every leading
term strictly less than its norm, with relative bound
\(|a|\). Extend this isometry to an automorphism \(g\) by
Proposition~\ref{fr:lead}. The translated expansion
\(\Psi(a+X)\) factors through \(g_*\Psi\) by an integral
centred substitution. Translation is legitimate by the
tail estimate of \S\ref{gl:origmodel}. Taking linear
coefficients bounds the gradient at \(a\) by
\(|\lambda|\). Pass to all inner radii as in
Theorem~\ref{eq:series}. In the trivially valued case
\(|\lambda|=1\) already suffices. With zero linear term
that last argument would fail, as \(X^2\) in odd
characteristic over a trivially valued field illustrates.

Keep in \(F\) just the terms with exponent tuple not
divisible by \(p\), and divide that part by \(\lambda\).
The result is integral by the derivative estimate and
has \(i\)-th linear coefficient one. Use it in place of
\(X_i\), fixing the other coordinates. This is an integral
automorphism \(d\), with inverse \(u\), and
\[
             F(u(X))=\lambda X_i+H(X)^p
\]
for a bounded \(H\), since \(P_0\) is perfect. Write
\(S_i\) for replacement of \(X_i\) by \(X_i^p\).
Take \(c=u\circ S_i\), and extend \(\Psi(c)\) by
\[
                    \Psi'(z)=\lambda^{1/p}X_i+H(S_i).
\]
The equation holds after raising to \(p\). Constants and
bounds on every field element follow on taking its \(p\)-th
power in \(M\). For nonsingularity, a direction killing the
new relative basis kills the whole field by the derivation
rule. Its image under \(Dc(0)\) must be zero by the old
basis. This leaves only direction \(i\), detected by
\(\Psi'(z)\) with coefficient \(\lambda^{1/p}\).

For universality restrict any competing expansion to \(M\)
and obtain a substitution \(b\). Put \(v=d(b)\) and denote
the competing value of \(z\) by \(Z\), transporting
coefficients implicitly. Use \(v_l\) for \(l\ne i\) and
\((Z-H(v))/\lambda^{1/p}\) at \(i\). The \(p\)-th power
of this last entry is \(v_i\), so it too is integral and
centred. The resulting substitution gives the competing
values on \(M\) and on \(z\).

Grouping the \(i\)-exponent modulo \(p\) gives the module
basis \(1,X_i,\ldots,X_i^{p-1}\) over the image of \(S_i\),
which is also the image of \(c\). The same grouping gives
the power condition. The coefficient test for \(u\) follows
by using its integral inverse, because each output coefficient
in that inverse uses finitely many inputs. For \(S_i\) it
follows by reindexing. Finally
\[
             X_i=\lambda^{-1/p}\big(\Psi'(z)-(H\circ d)(c)\big)
\]
gives generation by field images.

If the extension remains nontrivial, some element outside
the current field has its \(p\)-th power there, by choosing
the least power in that field. Repeat for the \(r\) steps.
The coefficient tests compose, exponents add, and the
orthonormal module bases compose as in
Theorem~\ref{eq:astower}. In an expansion by the second
field images substitute the first expansion into each
coefficient series. Compatibility on the first field
combines two field factors into one. The last assertion
follows since two universal expansions are related by
integral substitutions in both directions. Formal inversion
on a basis makes the substitutions inverse. Changing the
relative basis itself preserves nonsingularity by the
derivation rule, so any complementary list can be used.
\end{proof}

\subsection{The two coefficient fields and a generic centre}

For a valued field \(D\) set
\[
             G_i(D)=\widehat{\operatorname{Frac}B_i(D)} .
\]
The multiplicative norm is the Gauss norm, by the inner
radius calculation of \S\ref{mx:pf} after extending the
coefficient field. In the rest of this section the coefficient
fields contain elements of all positive real norms.

\begin{lemma}[Immediate extensions and finite boxes]\ResultNode{Immediate extensions and finite boxes}\label{eq:immediate}
Inside any algebraically closed spherically complete extension
of \(D\) there is a spherically complete immediate extension
of \(D\). If \(a\) is a finite orthonormal \(p\)-basis
of units of \(D\), it remains such a basis in that immediate
extension. In \(G_i(D)\) the tuple \(a\) followed by the
variables is an orthonormal \(p\)-basis.
\end{lemma}
\begin{proof}
Recall that immediacy is equivalent to finding, for every
nonzero element of the larger field, an element of the smaller
one at strictly less distance than its norm. Indeed scale by
the common value group and lift the residue, and conversely
test on elements of each value and on units.
Take a maximal immediate subextension \(D'\) by unions of chains.
Suppose nested balls in \(D'\) have no common point. Any two
remain nested in the ambient field. Take a common point \(x\)
there and let \(r\) be the infimum of the radii. Every element
of \(D'\) is at distance strictly greater than \(r\) from
\(x\), with infimum \(r\) by the original centres.
If the closed ball of radius \(r\) about \(x\) contains any
algebraic element over \(D'\), take one \(z\) of smallest
degree. Otherwise take \(z=x\). The distances are unchanged
and \(z\notin D'\). A nonzero element of \(D'(z)\) can be
written as a quotient of polynomial values of degrees less
than that smallest degree, with no degree restriction in the
transcendental case. Every root \(b\) of numerator or
denominator has \(|z-b|>r\). Choose \(c\in D'\) with
\(|z-c|\) smaller than all those distances. Replacing \(z\)
by \(c\) changes each linear factor by relative norm below one.
This passes to the quotient, proving immediacy of \(D'(z)\),
a contradiction.

The basis persists in \(D'\) by the immediate extension
assertion of Lemma~\ref{eq:boxchanges}.

For bounded series, group exponents modulo \(p\) and expand
each coefficient in the box of \(a\). The coefficient roots
are bounded with the exact maximum formula, giving the
assertion in the ring. For fractions multiply the numerator
by the denominator to power \(p-1\) and divide each coordinate
root by the denominator. Complete using the identity of
norms, which makes each coordinate root of a Cauchy sequence
Cauchy. Iteration gives all higher power boxes in these fields.
\end{proof}

Start with a model \((M,\Phi_*)\) of \S\ref{mx:pf}
at \(\iota:K\to P_0\), with prefix \(t_b=(t_1,\ldots,t_j)\)
and \(K^{p^b}\subset M\). Here the subscript on \(t_b\)
denotes the base, independently of the integer \(b\).
Use a large \(P_0\), and \(X,V\) of lengths \(j,m=n-j\).
Take an Artin--Schreier tower \(w_*\) of length \(r\) and
assume
\[
                \beta_*=\Phi_*(t_b)=\beta_*'(w_*)
\]
with bounded \(\beta_*'\). This factorization is automatic
if the tower fibres have constant \(\beta_*\), by
Theorem~\ref{eq:astower}.

\begin{theorem}[The intermediate fields]\ResultNode{The intermediate fields}\label{eq:layer}
There are fields
\[
 P_0\subset J\subset J'\subset E\subset N\subset P
\]
with \(P\) large, \(\#\widetilde P>\max(\#N,\aleph_0)\)
and \(J,J'\) spherically complete. One may require \(P\)
to contain any specified extension of \(P_0\).
There is an isometric \(P_0\)-algebra homomorphism
\(\xi:B_n(P_0)\to E\). In detail,
\begin{enumerate}
\item \(J'/J\) has an orthonormal basis of size \(p^r\),
and \((\widetilde{J'})^{p^r}\subset\widetilde J\).
The tuples \(u=\xi(w_*)\) and \(\xi(X)\) are orthonormal
\(p\)-bases of \(J\) and \(J'\), respectively. If a group
of \(p^r\) disc automorphisms fixes \(w_*\), then \(J'/J\)
is Galois with these automorphisms acting by substitution.
\item \(E=G_m(J')\), and \(\xi\) is obtained by regrouping
in the vertical variables as in Theorem~\ref{mx:compare}.
Its coordinate tuple \(z=\xi(X,V)\) is an orthonormal
\(p\)-basis of \(E\).
\item There is an isometric \(\eta:K\to P\) with
\(\eta|_M=\xi\Phi_*\), \(\eta(t_b)\subset J\).
For \(L=\eta(K)\) one has \(N=EL\) finite over \(E\).
Every residue of \(N\) algebraic over \(\widetilde J\)
is purely inseparable over it. In particular the second
condition of \S\ref{eq:building} holds.
\end{enumerate}
\end{theorem}
\begin{proof}
In \(G=G_j(P_0)\) let \(G_0\) be the isometric image
of the same field by substitution of \(w_*\).
Apply Proposition~\ref{eq:modulefield} to the centred integral
tuple \(w_*\) and the orthonormal module basis of
Theorem~\ref{eq:astower}. Thus \(G/G_0\) retains that basis
and has degree \(p^r\).

Embed \(G\) in a large field by \S\ref{fr:hahn}, take a
spherically complete immediate extension \(J/G_0\) there
by Lemma~\ref{eq:immediate}, and put \(J'=JG\).
The same basis remains orthonormal over \(J\). Approximate
each nonzero coefficient with strict relative error by a
member of \(G_0\). This proves the norm identity and also
immediacy of \(J'/G\), since the span again is a field.
In particular \(J'\) is spherically complete by the finite
maximum product. Lemma~\ref{eq:immediate} applies to both
immediate extensions. For the residue claim take the
\(p^r\)-th powers of the integral basis elements. By
Theorem~\ref{eq:astower} they agree in residue with integral
members of \(G_0\). Every integral element of \(J'\) uses
integral coordinates over \(J\), proving the claim.

For the Galois assertion each pullback acts isometrically
on \(G\) over \(G_0\), and remains an automorphism on \(J'\)
by \(J\)-linearity since the same basis works over \(J\).
It remains isometric, by approximation of each coordinate
with strict relative error over \(G_0\). The actions are
distinct on the variables and their number is the degree.
Thus they give the full Galois group, with inverse pullbacks
if one uses a left action.

Use the embedding of \(B_j(P_0)\) into \(J'\) on each
coefficient of \(V^I\). This gives the desired map \(\xi\)
into \(B_m(J')\), preserving norms by the iterated supremum.
The assertion about \(E\) follows from the lemma.
Embed it in a sufficiently large field, also embedding any
specified valued extension of \(P_0\) there. The two copies of
\(P_0\) can be aligned by Lemma~\ref{fr:large} after choosing
residue cardinal strictly larger than all these fields.
The map \(\xi\Phi_*\) is isometric by the coefficient bounds
and constant terms. Extend uniquely to \(K\) by taking
\(p^b\)-th roots. This gives \(\eta\), with the prefix in
\(J\) by factorization. Finiteness of \(K/M\) gives that of
\(N/E\), so \(N\) is complete, with the stated cardinal bound.

We check that \(\widetilde{J'}\) is algebraically closed
in \(\widetilde E\). Otherwise lift a monic irreducible
residue polynomial of degree \(d>1\) with a root there to
a monic integral polynomial \(F\) over \(J'\). By approximation
obtain integral \(A,B\in B_m(J')\) with
\(\|B\|=1\) and \(\|B^d F(A/B)\|<1\), scaling by the
full value group. Every root \(\alpha\) of \(F\) in \(P\)
is integral, and its residue is outside \(\widetilde{J'}\).
Thus \(|a-\alpha b|\ge |b|\) for all \(a,b\in J'\), by
division when \(b\ne0\). Each factor \(A-\alpha B\) has
norm at least one even if the supremum for \(B\) is not
attained. Multiplicativity over \(P\) contradicts the strict
inequality. Now \(N^{p^b}\subset E\), so a residue algebraic
over \(\widetilde J\) lands in \(\widetilde{J'}\) after
that power, and in \(\widetilde J\) after another \(p^r\).
\end{proof}

\subsection{The Taylor maps at the two levels}

\begin{theorem}[Lifting the whole field]\ResultNode{Lifting the whole field}\label{eq:layerTaylor}
Suppose \(K\) is thick. There is an orthonormal \(p\)-basis
\(\varepsilon\) of \(N\) of length \(n\). Use the canonical
Taylor maps
\[
      \theta:J\to B_j(P),\qquad
      \mathcal T:E\to B_n(P),\qquad
      \tau:N\to B_n(P)
\]
for \(u,z,\varepsilon\), respectively. Then
\(\Phi=\mathcal T\eta|_M\) is a model at the original level
and \(\Phi_K=\tau\eta\) gives virtual coordinates on \(K\).
With \(w=w_*^\xi\) taken on the base, put
\[
       c=\tau(z)-z,\qquad
       \beta'=\theta\eta(t_b),\qquad
       s_\tau=\tau(u)-u.
\]
Then \(c\) is radicial, \(w\) a tower of length \(r\), and
\[
 \begin{gathered}
      \tau|_E=\mathcal T(c),\qquad
      \Phi_K|_M=\Phi(c),\qquad
      \beta=\Phi(t_b)=\beta'(w),\\
      s_\tau=w(c_1,\ldots,c_j).
 \end{gathered}
\]
In particular the isometry and open surjectivity of
\S\ref{gl:hulls} hold, also after large field extension.
\end{theorem}
\begin{proof}
Write \(O=B_n(P_0)\). By Theorem~\ref{mx:triangle}
the virtual system \(\Phi_*\) is universal over the perfect
ground with empty prefix. Apply Theorem~\ref{eq:radextension}
with that prefix to obtain a full expansion \(\Psi_*\) of
\(K\) and \(c_0\) with \(\Psi_*|_M=\Phi_*(c_0)\).
This is again a virtual system. Indeed the system of
Theorem~\ref{gl:boxexact} is universal, so their comparison
is an integral automorphism. Such substitutions and their
inverses preserve each power box ideal and are contractive
on its quotient. Thus each box is still identified
isometrically, including the generation bound. Write
\(q=[K:M]\) and choose an orthonormal module basis
\(b_1,\ldots,b_q\) of \(O\) over \(O(c_0)\).

For \(f\in O\) let \(R_f(c_0)=f^q\). The unique map
\[
                        \lambda(f)=\xi(R_f)^{1/q}
\]
is an isometric \(P_0\)-algebra homomorphism by injectivity
and isometry of substitution. Thus
\(\lambda(f(c_0))=\xi(f)\) and \(\lambda\Psi_*=\eta\),
the latter by restriction to \(M\) and uniqueness of roots.
Set
\[
 D_0=\operatorname{Frac}\xi(O),\quad
 D=\operatorname{Frac}\lambda(O),\quad
 b_i'=\lambda(b_i),\quad \varepsilon=\lambda(X,V).
\]
Then \(D^q\subset D_0\) and \(D/D_0\) has orthonormal
basis \(b_i'\) by the localization step in the proof of
Proposition~\ref{eq:modulefield} for \(c_0\).
The generation statement in Theorem~\ref{eq:radextension}
gives \(D=D_0L\), hence \(ED=N\). Grouping exponents as
in Lemma~\ref{eq:immediate}, before completion, shows that
\(z,\varepsilon\) are orthonormal \(p\)-bases of \(D_0,D\)
respectively.

Here is a finite matrix test that will be used twice.
A finite orthonormal list in a space with an orthonormal
basis gives an integral coordinate matrix having full column
rank on reduction. Otherwise lift a nontrivial relation of
the columns to an integral row with a unit entry, contrary
to orthonormality. Conversely a unit maximal minor gives
the norm equality, by applying its integral inverse to the
corresponding coordinates. This works over any larger
coefficient field in which the containing basis remains
orthonormal. It also suffices to test lists of coefficients
in a domain before passing to fractions, by clearing a common
denominator and cancelling its norm.

Apply the test to \(b_i'\) in \(D_0^{1/q}\) over \(D_0\).
The coordinates are in the basis \(z^{I/q}\) with each
\(I_l<q\), which is orthonormal over \(E\) by taking
\(q\)-th powers. Thus the same \(b_i'\) form an orthonormal
basis of \(N/E\), since their span is a finite dimensional
domain containing both fields. Now apply the test to the
list
\[
           (b_i')^p\varepsilon^\nu,\qquad
                      1\le i\le q,\quad \nu_l<p .
\]
It is orthonormal over \(D_0^p\) by two successive orthonormal
expansions. All entries belong to \(D_0^{1/q}\). This time
the ambient basis is \(z^{I/q}\) with \(I_l<pq\), and
remains orthonormal over \(E^p\). The list has size
\(qp^n=[N:E^p]\). Since \((b_i')^p\) form an orthonormal
basis of \(N^p/E^p\), grouping by \(\nu\) proves the assertion
about \(\varepsilon\).

The Taylor maps are isometric by \eqref{gl:taylorloss}.
For every \(f\in O\) they have the exact coefficients
\[
    [H^I]\mathcal T(\xi f)=\xi(D_I f),\qquad
    [H^I]\tau(\lambda f)=\lambda(D_I f).
\]
This follows by expanding \(f\) in arbitrarily large power
boxes as in Theorem~\ref{mx:compare}. The same formula
applies to \(\theta\) using the embedding through \(w_*\)
of the base series ring. Thus all derivatives here are
transported without any appeal to convergence at the
generic centre. In particular \(\mathcal T(u)-u=w\)
uses only base variables and is a tower by
Theorem~\ref{eq:astower}. Agreement on a basis and constant
terms implies
\(\mathcal T|_J=\theta(w)\) and \(\tau|_E=\mathcal T(c)\).
These prove the displayed identities.

To check the two virtual systems, align the old and new
centres by an isometric automorphism of \(P\) on the small
copy of \(K\) by Lemma~\ref{fr:large}. They agree on \(k\).
The two transported systems from \(\Phi_*,\Psi_*\) are
universal. Each of the new Taylor systems is their respective
generic expansion at \(\xi,\lambda\), by the coefficient
identities. The maximal Jacobian test of \S\ref{mx:fibres}
applies with empty prefix. Indeed the Jacobian norm at the
new centre is the entire old determinant norm, hence at
least its old constant norm, and factorization at the aligned
centre gives the opposite bound. Thus the comparing tuples
are integral automorphisms, preserving virtual generation
as above. The formula for \(\beta\) now proves the model
assertion. Finally Theorem~\ref{eq:radextension} applied to
these systems forces the actual tuple \(c\) to be radicial,
by formal uniqueness. Projection to the first \(j\) variables
preserves the norm on series pulled back from the base and
is onto on open points. Composing with the two finite maps
gives the last assertions.
\end{proof}

\subsection{Which quotient has been transported?}

We distinguish three relations on the open base. At the
\emph{top} it is equality of points. For the \emph{invariant}
quotient it is equality of blocks. For the \emph{flat} quotient
it is equality of the values of \(\beta\). To say that a tuple
separates one of the relations means that its fibres are
precisely the classes, also over every large isometric extension.

\begin{lemma}[Uniqueness of evaluation]\ResultNode{Uniqueness of evaluation}\label{eq:frobrig}
For a perfect coefficient field \(E\), two
ring maps on \(B_j(E)\) to a valued field agreeing on the
variables, one contractive and the other at uniform relative
distance \(c<1\) from it, coincide.
\end{lemma}
\begin{proof}
For \(q=p^a\),
write \(f=\sum_{I<q}X^I g_I^q\) by grouping exponents with
\(\|g_I\|^q\le\|f\|\). The error is at most \(c^q\|f\|\).
No agreement on constants, convergence of truncations in
supremum norm or completeness is needed.
\end{proof}

In particular in
Proposition~\ref{mx:samedeck}, a contractive Taylor expansion
translating the Gauss variables and having the prescribed
constant gives exactly the same evaluations as \(\Theta\).
Both are within relative error \(|a|\) of the original
embedding at an open tuple \(a\). Also the formula
\(w=\Theta(w_*)-\xi(w_*)\) can be verified after any injective
radicial substitution as in Theorem~\ref{eq:radextension}.

\begin{theorem}[Separation and action]\ResultNode{Separation and action}\label{eq:transported}
Suppose \(w_*\) separates the chosen relation for the first
model. In the invariant case suppose also the original decks
have the properties of Theorem~\ref{mx:deck}. Then \(w\) of
Theorem~\ref{eq:layerTaylor} separates that relation for the
new model. An independent integral tuple in the vertical
span after coefficient reduction passes from the first model
to the second. For every isometric automorphism \(g\) of \(P\)
fixing \(L\), the action of Proposition~\ref{gl:hullring}
exists for \(\tau,s_\tau\), also after large scalar extension.
\end{theorem}
\begin{proof}
Work after an arbitrary large extension to \(Q\), identifying
all coefficients with their images. Use Lemma~\ref{fr:large}
to align \(\iota,\eta\) by an automorphism \(h\) of \(Q\).
Theorem~\ref{mx:triangle} gives
\(\Phi=(h_*\Phi_*)(\Theta)\) with triangular integral
automorphism \(\Theta\) fixing zero and base part \(U\).
It follows that \(a\mapsto h^{-1}U(a)\) identifies precisely
the classes in question in both directions. For the block
test, restriction to a vertical disc is an isometry on
bounded series, and the arbitrary scalar row is transformed
coefficient by coefficient by \(h^{-1}\). This also proves
the statement on independence at zero by the integral inverse,
as in Theorem~\ref{mx:fullclosed}.

Consequently each class has size \(p^r\), the size of the
fibres of \(w_*\). Each fibre of \(w\) has that same size by
Theorem~\ref{eq:astower}. At the top \(r=0\) and the assertion
follows. For the flat relation one inclusion follows from
\(\beta=\beta'(w)\), so equality follows by counting.
For the invariant quotient we still have to prove the norm
condition on a \(w\)-fibre.

For \(a,a'\) in that fibre write
\[
       \theta_a(f)=\mathcal T(\xi(f))(a,0),
                               \qquad f\in B_j(P_0).
\]
This is an isometric embedding, since each nonconstant term
of the Taylor expansion after evaluation is bounded by
\(|a|\,\|f\|\). By the deck comparison
of \ref{mx:samedeck} there is a single original deck \(D\)
with
\[
                   \theta_{a'}(f)=\theta_a(f\circ D)
                       \qquad(f\in B_j(P_0)).
\]
Write \(\Phi_*(h_l)=\sum_I f_{lI}(X)V^I\) on a finite
list in \(M\). The two arrays \((f_{lI})\) and
\((f_{lI}\circ D)\) give equal supremum norms on every
row over \(B_j(P_0)\). Indeed apply the deck condition
with the row precomposed by \(D^{-1}\) and then apply the
base change of variables \(D\) to the full sum. The equality
persists over the fraction field by clearing denominators.
After \(\theta_a\), Lemma~\ref{mx:array} extends it to
every row over \(Q\), since the two arrays are uniformly
bounded. Thus
\[
  \sup_I\left|\sum_l c_l\theta_a(f_{lI})\right|
       =\sup_I\left|\sum_l c_l\theta_{a'}(f_{lI})\right|.
\]
These are exactly the two block norms by
Theorem~\ref{mx:compare} with \(J'\) as its coefficient
field. This supplies the missing inclusion and completes
the separation assertion. In particular no deck property
of the new model was used to assert that inclusion.

Now let \(g\) be an ambient isometry fixing \(L\). Use
Theorem~\ref{mx:triangle} on the two systems separately to write
\[
 \Phi_K=(g_*\Phi_K)(T),\qquad
 \Phi=(g_*\Phi)(T_0)
\]
with centred integral automorphisms, \(T_0\) triangular
with base part \(U_0\). The same class comparison shows
that \((g_*w)(U_0)\) is constant on each fibre of \(w\).
By Theorem~\ref{eq:astower} write it as \(S(w)\). The tuple
\(S\) is integral by isometry and centred by evaluation at
zero. Taking absolute values of linear determinants gives
\[
           |\det DS(0)|\,|\det Dw(0)|=|\det Dw(0)| .
\]
The right side is nonzero, so \(S\) is an automorphism.
Finally \((g_*c)(T)=T_0(c)\), since substituting either
tuple in \(g_*\Phi\) gives \(\Phi_K|_M\) and formal inversion
on a basis of \(M\) gives uniqueness. Taking base parts and
applying \(g_*w\) gives
\((g_*s_\tau)(T)=S(s_\tau)\). This is precisely the required
simultaneous action.
\end{proof}

\subsection{Keeping the constants of the original valued field}

Use the split \(s^0,R\) of the ground basis of \(\kappa_g\)
from \S\ref{gl:induction}. In the present notation the estimate
\eqref{eq:tailtest} reads
\(\|\Phi_*(v^{p^b})(0,V)-\iota(v^{p^b})\|\le r_0<1\)
for \(v\in R\). The tower may have positive length \(r\).
One more power accounts for it.

\begin{proposition}[One anchor for all constants]\ResultNode{One anchor for all constants}\label{eq:anchored}
Suppose \eqref{eq:tailtest} holds. Set
\[
          q'=p^{b+r},\qquad C=\kappa_g^{q'}(s^0),\qquad
          s^*=R^{q'} .
\]
Then \(C\subset M\), \(K/C\) is finitely generated and
\((s^0,s^*)\) is a \(p\)-basis of \(C\).
There is a ring map \(\alpha_*:C\to B_j(P_0)\) with integral
values, and a number \(\rho<1\), such that
\[
 \|\Phi_*(f)-\alpha_*(f)(w_*)\|\le\rho\quad(f\in C),
             \qquad \Phi_*(s^0)=\alpha_*(s^0)(w_*).
\]
Consequently \(\alpha(f)=\xi(\alpha_*(f)(w_*))\) satisfies
condition 1 of \S\ref{eq:building}. The one-step approximation
of Proposition~\ref{gl:leadscalar} holds, and in fact one
may replace \(p\) there by any \(p\)-power.
\end{proposition}
\begin{proof}
The ground basis calculation in Theorem~\ref{mx:fullclosed}
applies with \(q'\) and the indicated front and remaining
entries. In particular \(\kappa_g\) is finite over \(C\),
which contains the \(q'\)-th powers, and all generators of
\(C\) are in \(M\).

Take \(h=v^{p^b}\) for \(v\in R\). For any open \(x\)
choose an ambient automorphism \(g\) with
\(g\iota|_M=\Phi_*(\,\cdot\,)(x,0)\) by
Theorem~\ref{mx:triangle}. The row \((1,-\iota h)\)
on \((h,1)\) and its transform give
\[
       \|\Phi_*(h)(x,V)-\Phi_*(h)(x,0)\|\le r_0 .
\]
Taking the supremum over \(x\) bounds every coefficient of
positive vertical degree on the whole polydisc. Apply
Theorem~\ref{eq:astower} to the integral base series
\(\Phi_*(h)(X,0)\), using its common error \(c_*<1\).
We obtain integral \(z_v\in B_j(P_0)\) with
\[
      \|\Phi_*(v^{q'})-z_v(w_*)\|
                \le\rho=\max(c_*,r_0^{p^r})<1 .
\]
For the front take the corresponding entries of \(\beta_*'\),
integral by substitution isometry. Denote the resulting tuple
of approximants by \(z\) and the basis \((s^0,s^*)\) by \(a\).
Then \(|z(0)-\iota a|\le\rho\).

Let \(D\) be the Taylor expansion of \(C\) on \(a\) at
\(\iota\). All coefficients are integral since the valuation
on \(C\) is trivial, by the box calculation of
\S\ref{gl:virtual}. Define
\[
                  \alpha_*(f)=D(f)(z-\iota a).
\]
This is a ring map by the coefficientwise convergence estimate
of \S\ref{mx:pf}. In degree \(l\), terms of source degree
\(d>l\) have norm at most \(\rho^{d-l}\). Thus evaluation
commutes with addition, multiplication and subsequent centred
substitution. Truncations of a bounded series need not converge for the
supremum norm.
By uniqueness on the basis,
\(\Phi_*(f)=D(f)(\Phi_*(a)-\iota a)\).
The two argument tuples after pulling back by \(w_*\) are
integral and differ by at most \(\rho\). Telescoping products
in finite truncations gives that same bound. Passing to the
limit for each coefficient separately proves the estimate,
uniformly in \(f\), and the basis values are exact where
specified. This proof works with an empty basis as well.

Finally the leading approximation in
Proposition~\ref{gl:initial} consists of terms
\(t_{\le s}^I h_I^p\) of norm at most that of the argument.
Under \(\eta\) the first factors belong to \(J\).
Repeat the expansion on each nonzero \(h_I\), raising the
errors to powers and retaining only a finite sum at each
step. Every new error is strictly smaller than the original
norm, and each new term satisfies the same weak bound.
This gives the assertion for every power.
\end{proof}

\subsection{The test at one level}

Return to the minimum in \S\ref{gl:induction}, with \(K/\kappa_g\)
as in Problem~\ref{eq:pff}. The same argument will have to work
both before and after quotienting by a finite group of decks.

\begin{theorem}[The test at one level]\ResultNode{The test at one level}\label{eq:completelevel}
For every admissible model at \(s\le j\le n\), the original
decks have all properties of Theorem~\ref{mx:deck}, including
after large extension. If they are infinite, or if \(j=s\),
the polynomial family exists.

More generally, for any tower separating one of the three
relations the construction above gives all the data of
Theorem~\ref{gl:level}. In particular, if there is no such
family, every flag frame presenting the resulting algebra
with the norm bound has wound relation space at every finite
degree sufficient to generate its reduced ideal.
\end{theorem}
\begin{proof}
First use \(w_*=X\), so that \(J=J'\). By
Theorem~\ref{mx:fullclosed}, choose one extension of \(P_0\)
where both vertical systems, on \(M\) and on \(K\), admit
closed fibres. Its ground basis is \((s^0,R)\) and its
closeness test is exactly \eqref{eq:tailtest}. Include this
extension when choosing \(P\) in Theorem~\ref{eq:layer}.
The Taylor system on \(M\) has the required closed fibre by
alignment of centres. Its frame hypothesis holds by
Theorem~\ref{mx:compare}, since regrouping the vertical
coefficients is isometric over \(J'\). Thus the Taylor
model has the deck properties by Theorem~\ref{mx:deck},
and the original model inherits them by
Corollary~\ref{mx:prior}. This argument for the original
decks precedes any use of the invariant quotient.

Now allow any of the three separating towers, retaining the
same preliminary extension in the construction of \(P\).
The base values are constant on each tower fibre, so the
required factorization holds. Theorems~\ref{eq:layer}
and \ref{eq:layerTaylor} give the fields with the prescribed
bases, the isometric substitution by \(s_\tau\) and its
surjectivity on open discs. The Taylor map of \(N\) gives
virtual coordinates on \(L\). Proposition~\ref{eq:anchored}
provides the anchor and the single power approximation, and
the algebraic residues in \(\widetilde{J(L)}\) are purely
inseparable over \(\widetilde J\). Theorem~\ref{eq:transported}
gives the induced actions fixing \(\tau(L)\).

Use now the closed system \(H\) on the whole field \(K\),
over \(B_0=k(t_b)\), with centre \(\eta\). Indeed the
alignment sends \(\iota|_{B_0}\) to \(\eta|_{B_0}\) and
Theorem~\ref{mx:fullclosed} applies to this conjugate centre.
The coordinates belong to the scalar span of \(H(K)\).
By Lemma~\ref{gl:liftorigin}, \(H=\mathcal E\eta\) for a
substitution into \(\tau\) annihilating \(s_\tau\), since
\(s_\tau=w(c_1,\ldots,c_j)\). It fixes \(J\). The finite
extension \(J'/J\) and the same regrouping over \(J'\)
allow Theorem~\ref{mx:independent} to be applied. We get
\(m\) simultaneous Gauss units in the \(J\)-span of \(H(M)\).
Finally Proposition~\ref{mx:discaction} gives closed-point
homogeneity and the preservation of every scalar row norm
by isometries fixing \(L\). This verifies all four conditions
of \S\ref{eq:building}.

The open component assertion of Theorem~\ref{gl:countcomponents}
applies to \(H\), since identifying the open fibre with it
by an integral automorphism preserves universality.
A character fixing \(J\) fixes \(\eta(B_0)\), so the indicated
base suffices. Thus Theorem~\ref{gl:level} applies. With the
identity tower, \(J=J'\) also gives precisely the comparison
of Corollary~\ref{gl:topcompare}, by the isometry of vertical
regrouping over \(J\) and the closed fibre on \(M\).
Consequently infinitely many original decks give the family.

If \(j=s\), the front is \(u\), the moving ground entries
are all of \(u'\), and \(s+\#u'<n\). The box orthogonality
and the Gauss condition on \(W,x'\) follow from
Proposition~\ref{gl:initial}. The algebraically closed \(P_0\)
and the anchor just constructed therefore have the terminal
layout of Corollary~\ref{eq:ready}. Its scalar approximation
follows as in Theorem~\ref{gl:level} from
Proposition~\ref{gl:leadscalar}, using the finite reduction
of the algebra and the residue assertion above. Its two
factorizations follow from Theorem~\ref{gl:countcomponents}
and Corollary~\ref{gl:allcharacters}. Corollary~\ref{eq:ready}
gives the family. At any other level the last assertion is
the first alternative of Theorem~\ref{gl:level} by
contraposition.
\end{proof}

If the family fails, the least admissible level \(j>s\) has
finite deck group. We must move another base coordinate into
the fibre, preserving residue independence and the strict bound
on the other ground entries.
\sectionbreakifneeded
\section{Ranks in the comparison of levels}\label{eq:hullranks}

The number of points in an open fibre detects the length of
an Artin--Schreier tower. A linear rank test would be less
useful for the substitution on the total space. Even when
the substitution is isometric on series and surjective on open
points, its reduced differential can lose arbitrarily many
rows. We give the exact restriction from the fibre.

\subsection{The two base maps}

\begin{corollary}\ResultNode{Corollary}\label{eq:towercounts}
A composite \(w'\circ w\) of towers of lengths \(r',r\)
is a tower of length \(r+r'\). Coefficient extension by any
isometric embedding preserves towers of a given length.
Over every complete target, the inverse image under \(w\)
of any point has at most \(p^r\) points in the open polydisc,
with equality for open targets over an algebraically closed
field.
\end{corollary}
\begin{proof}
Concatenate the factors in the definition before
Theorem~\ref{eq:astower}, composing adjacent automorphisms.
The same description persists after coefficient extension,
since linear determinant norms and the sizes of the elementary
parameters persist. On the open disc formal composition is
ordinary composition. Indeed on a closed subdisc of radius
\(l<1\) each centred integral tuple has norm at most \(l\),
and degree tails from order \(a\) cost at most \(l^a\).
There are no open preimages of points outside the open disc.
Each elementary map has at most \(p\) preimages, and over an
algebraically closed field exactly \(p\) distinct ones for
every open value, by the root calculation of
Theorem~\ref{eq:astower}. Automorphisms have one. Multiply
these counts, allowing length and dimension zero.
\end{proof}

\begin{corollary}[The original and returned levels]\ResultNode{The original and returned levels}\label{eq:toplevel}
Use the notation of Theorems~\ref{eq:layer} and \ref{eq:layerTaylor}. At
every top, invariant or flattened level
\[
      \eta(M)\subseteq E,\qquad
      \mathcal T(\eta h)=\Phi(h)\quad(h\in M).
\]
On \(E\cap J'\) the Taylor series \(\mathcal T\) involves
only the first \(j\) variables. At the top both base quotient
maps \(w_*,w\) are integral automorphisms and \(J'=J\).
\end{corollary}
\begin{proof}
These assertions need only the defining identities of a level.
For the first, \(\eta h=\xi(\Phi_*(h))\) already belongs
to \(E\). To compare even when the returned \(\Phi\) is
specified by its coefficients, use
\[
      [H^I]\mathcal T(\xi f)=\xi(D_I f)\qquad(f\in B_n(P_0)).
\]
Indeed take a power \(q\) larger than every component of \(I\)
and group \(f=\sum_{A<q}X^A f_A^q\), using all \(n\) variables
and perfectness of \(P_0\). Only constant terms of the
coefficient roots can contribute at index \(I\), since
\(\mathcal T\) adds \(H\) to the coordinate tuple. For
\(f=\Phi_*(h)\) these are precisely the returned coefficients.
On \(J'\) use the same power box on the first \(j\) entries,
so no other variables occur. The arguments include \(j=0\).

At the top both quotient maps separate equality, so are
injective on open points. Their zero fibres have size one,
forcing length zero by Corollary~\ref{eq:towercounts}. For
the field assertion recall that \(J'\) is generated over \(J\)
by \(\xi\) of the bounded base series and \(J\) contains
the images of those substituted by \(w_*\). Every bounded
base series \(f\) equals \((f\circ w_*^{-1})\circ w_*\)
with bounded outer series. Thus all generators already lie
in \(J\).
\end{proof}

\subsection{Linear parts and restriction to the fibre}

Return to the general situation of \S\ref{gl:hulls}. Write
\(d=n+n'\), and assume \(\tau(\eta K)\) uses only the
first \(n\) variables and gives virtual coordinates there.
Take an absolute \(p\)-basis \((t_b,y)\) of \(K\) of block
lengths \(\ell,m\), \(n=\ell+m\), with \(\eta(t_b)\subset J\).
Suppose the integral centred substitution \(\lambda\) from
the fibre in \S\ref{eq:building} kills the displacements
\(s_\tau=\tau(u)-u\) and every fibre coordinate belongs to
the \(P\)-span of the substituted images of \(K\).
Let \(D(h)\) be the linear part of \(\tau(\eta h)\) and
\(A=(A_0,A_1)\) the linear matrix of \(s_\tau\), split
after column \(n\).

\begin{proposition}\ResultNode{Proposition}\label{eq:hullrank}
The row space of \(A\) meets the span of the first \(n\)
coordinate forms precisely in the span of \(D(t_{b,i})\).
Consequently
\[
 \ell\le \operatorname{rank} A=\ell+\operatorname{rank}A_1
                \le\min(j,d-m),\qquad
       \operatorname{rank}\bar A\le\operatorname{rank}A.
\]
If \(\eta K\subseteq J\), the reduced row space contains
the first \(n\) coordinate forms and
\(\operatorname{rank}\bar A=n+\operatorname{rank}\bar A_1\).
\end{proposition}
\begin{proof}
Taking first jets of the virtual coordinate identities shows
that \(D(K)\) spans the first block. By expansion over powers
it is spanned already by the \(n\) rows of the chosen basis,
which are therefore independent. For \(z=\eta h\in J\) expand
\(z=\sum_{I<p}u^I c_I^p\). We have
\[
       D(h)=a(h)A,\qquad \|a(h)\|\le |z|
\]
since \(|c_I|^p\le |z|\) and each monomial derivative is
integral. Thus \(D(t_{b,i})\) belongs to the intersection.
Writing \(L\) for the linear matrix of \(\lambda\), we have
\(AL=0\), and \(D(K)L\) spans all \(m\) fibre forms. The
annihilator of \(L\) in the first block therefore has dimension
\(n-m=\ell\), proving equality. Project onto the last \(n'\)
coordinates for the rank formula. Reduction cannot increase
rank by the minor test.

Suppose \(\eta K\subseteq J\). If a first coordinate form
were missing from the reduced span, there would be an integral
column \(v\) with the corresponding entry a unit and
\(\|Av\|=b<1\), by lifting a vector in the reduced kernel.
Pick \(c>1\) with \(cb<1\). The virtual coordinate identity
writes this form as a sum of \(a_i D(h_i)\) with
\(|a_i||\eta h_i|\le c\). Evaluation at \(v\) bounds its
value by \(cb\), a contradiction. Projecting again proves
the final assertion.
\end{proof}

\begin{example}[Arbitrary corank at a small point]\ResultNode{Arbitrary corank at a small point}\label{eq:arbitrarycorank}
For every \(r\ge0\) and every prime \(p\) take \(n=1\),
\(n'=r\), \(j=r+1\), \(m=0\). The bound \(j-n\) on the
corank in the last assertion is attained with all the fibre
and action conditions in force.

Put \(k=\mathbb F_p\), \(K=k(t)\). Use Hahn fields with
real exponents in \(s\), \(|s|=e^{-1}\), to define
\(P_0,J,N,P\) respectively from the coefficient fields
\[
 k,\qquad k(a,b_1^p,\ldots,b_r^p),\qquad
 k(a,b_1,\ldots,b_r),\qquad \Omega,
\]
where \(a,b_1,\ldots,b_r\) are independent and \(\Omega\)
is algebraically closed containing them with transcendence
degree over \(k\) above \(\max(\aleph_0,\#N)\).
By \S\ref{fr:hahn} the fields are spherically complete with
all positive real values, \(P\) algebraically closed, and
\(N\) closed and small in \(P\). The field \(P_0\) is perfect.
The displayed variable tuples for \(J,N\) give orthonormal
\(p\)-bases. Expand coefficients and divide exponents by
\(p\). At the least exponent the residue digits prevent
cancellation.

Use \(\eta(t)=sa\). In \(K\) the \(t\)-digits have distinct
values modulo those of \(K^p\). Their term projections are
bounded, so the valuation is thick. Take \(k\) for the
ground fields, the identity approximation with both errors
zero, and \(k(t)=K\) as the field to be fixed on the fibre.
Thus approximation by a sum of powers with coefficients in
that field is exact, and the simple residue root condition
is immediate since \(J(\eta K)=J\).

On the Hahn coefficients of \(N\) apply rational Taylor
substitution
\[
          a\mapsto a+X_1,\qquad b_i\mapsto b_i+X_{i+1},
\]
fixing \(s^\gamma\). Each new coefficient has support
contained in the old support, so satisfies the norm bound.
This is a homomorphism by finite convolution at each Hahn
exponent and each Taylor index. One has
\(\Phi(t)=sa+sX_1\) and \(s^{-1}\Phi(t)-a\Phi(1)=X_1\),
which realizes every required jet with cost one. Now
\[
                  s_\tau=(X_1,X_2^p,\ldots,X_{r+1}^p).
\]
Distinct monomials have distinct images, giving isometry.
Open surjectivity holds by taking roots in every algebraically
closed isometric extension. For an embedding \(i\) into such
a field and an isometric automorphism \(g\) fixing \(i\eta K\),
scale the first coordinate on both total and base discs by
\(i(s)/g(i(s))\), fixing the others. The determinants are
units, the Taylor action fixes the image of \(t\), and the
two substitutions intertwine \(s_\tau\). On the zero-dimensional
fibre take the zero lift, constant expansion \(\eta\) and
identity translation. The norm identity for every \(g\)
fixing \(i\eta K\) follows by applying \(g\) to the scalar
sum. Coordinate generation and the Gauss test reduce to
constants. The reduced linear matrix has rank one.
\end{example}

\subsection{The order of the terminal coordinates}

\begin{lemma}\ResultNode{Lemma}\label{eq:layoutexact}
At the terminal level with no removed entries, \(j=s<n\),
let \(e\) be the length of the ground basis for \(\kappa_g\).
The prescribed flag has \(s=e+d_0+r\), with consecutive
blocks \(\alpha,\beta\) of lengths \(d_0,r\) after the
ground basis. For every finite list of distinct exponent
pairs \((A_i,B_i)\) of nonnegative integers,
\[
 \left|\sum_i \eta(c_i)\eta(\alpha)^{A_i}\eta(\beta)^{B_i}\right|
       =\max_i |\eta(c_i)|\,|\eta(\beta)^{B_i}|
                           \qquad(c_i\in\kappa_g).
\]
For \(z\in\mathbb Z^r\), \(|\eta(\beta)^z|=1\) implies \(z=0\).
\end{lemma}
\begin{proof}
The flag has an initial fixed ground block of length \(e_0\)
with \(e_0+e'=e\). Here \(e'=0\), so the residue and value
blocks start exactly after the \(e\) ground entries. Their
finite-support Gauss identity and value independence are
those of the original valued basis. Equivalently use
independent residues and rationally independent logarithmic
values as in Kuhlmann \cite[Lemma 2.5, (2.1), p.~5]{eqK}.
Indeed for fixed \(B\) a nonzero coefficient polynomial in
\(\alpha\) has norm one by reduction, and distinct \(B\)
give distinct norms. The list defines a finitely supported
function by placing \(c_i\) at \((A_i,B_i)\), omitting zeros.
Applying the isometry gives the displayed formula, also
for empty support with maximum zero. Integer powers are
preserved by the embedding, giving the last assertion,
including the empty value block.
\end{proof}
\clearpage
\section{Invariant coordinates on the base}\label{gl:invtower}

Assume a finite group \(\Delta\) of automorphisms of the open
\(j\)-disc over a large field \(P\) of characteristic \(p\)
satisfies
\[
          \|\delta-X\|\le\rho<1,\qquad
          \delta(0)=0\Longrightarrow\delta=1.
\]
Use the conventions of \S\ref{mx:pf} for bounded series, and
put \(B=B_j(P)\). We want a quotient on all bounded series
which remains a quotient after coefficient extension. We will
only ask that for each open \(x\) there is a change
\(z\mapsto U(gz)\) taking zero to \(x\) and normalizing
\(\Delta\). Here \(g\) is an isometric field automorphism,
\(U\) a disc automorphism. This homogeneity holds in particular
for the whole finite deck group by Theorem~\ref{mx:deck},
choosing the maximum displacement as cutoff.

\subsection{Making a cyclic subgroup visible}

\begin{lemma}[The prime order step]\ResultNode{The prime order step}\label{gl:cyclic}
Let \(\tau^p=1\) with \(\|\tau-X\|=|\pi|<1\), where
\(\pi=\tau_a(0)\ne0\). There is an integral origin-fixing
coordinate change \(v\) in which \(\tau\) translates just
coordinate \(a\) by \(\pi\). Its invariant algebra is
\(B(A_{a,\pi}(v))\) in the notation of Theorem~\ref{eq:astower}.
\end{lemma}
\begin{proof}
Put \(S(f)=f\circ\tau\), \(D=(S-1)/\pi\). Then \(D^p=0\)
and \(D\) is contractive by the monomial difference bound.
Coefficientwise modulo the maximal ideal its action on integral
series is
\[
            \overline D=\sum_m
             \overline{(\tau_m-X_m)/\pi}\,\partial_m .
\]
Indeed all terms involving at least two increments have a
remaining factor \(\pi\), with coefficientwise convergence
for open constants. This reduction uses the actual individual
coefficients, without any assertion about their supremum.

Let \(h=X_a^{p-1}\) and \(u=D^{p-1}h\). This is invariant.
Its constant term reduces to \((p-1)!=-1\). Only the constant
part of the derivation at every step can lower the total
degree sufficiently. Thus \(u^{-1}\) is integral by formal
recursion. Set
\[
       z=D^{p-2}h/u,\qquad E(f)=D^{p-1}(hf)/u.
\]
Then \(Sz=z+\pi\) and \(SE(f)=E(f)\).
Subtract the respective constants from \(z\) and the \(E(X_m)\),
\(m\ne a\), placing the former in position \(a\).
The reduced linear parts of this tuple are
\[
             X_a,\qquad X_m-c_mX_a,\quad
                        c_m=\overline{\tau_m(0)/\pi}.
\]
In the numerator of \(E(X_m)\) the only contributions to
degree one have zero or one derivative on the last factor.
Those contributions are \(-X_m\) and \(c_mX_a\).
The numerator for \(z\) starts with \(-X_a\). This includes
\(p=2\). The new tuple \(v\) thus has invertible integral
linear matrix, giving the asserted change. Each orbit in
these coordinates is a fibre of \(A_{a,\pi}\), so the
invariant assertion follows by the bounded-series descent
of Theorem~\ref{eq:astower}.
\end{proof}

\begin{lemma}[Recognizing a quotient after extension]\ResultNode{Recognizing a quotient after extension}\label{gl:orbitchange}
If \(B^\Gamma=B(w)\) for a finite group \(\Gamma\) of disc
automorphisms and an Artin--Schreier tower \(w\), the open
fibres after any large isometric extension are the orbits of
the coefficient images of \(\Gamma\). The bounded invariants
over that extension are precisely the series in the extended
tuple \(w\).
\end{lemma}
\begin{proof}
For a linear form \(\ell\) over \(P\), the coefficients of
\[
                  \prod_{\gamma\in\Gamma}(T-\ell(\gamma(X)))
\]
are invariant, hence bounded series in \(w\). Two points with
the same image, even over the larger field, give the same
polynomial. If the second is outside the orbit of the first,
choose \(\ell\) separating it from all members of this finite
orbit. Each excluded equality cuts out a proper \(P\)-subspace
of the coefficient space, and \(P\) is infinite. Evaluation
would then give a root at the second point absent from the first
polynomial. This proves the orbit description since the coordinates
of \(w\) are invariant. The last assertion is again descent
on the fibres in Theorem~\ref{eq:astower}.
\end{proof}

\subsection{Displacement after taking a quotient}

\begin{lemma}[The largest displacement is attained at zero]\ResultNode{The largest displacement is attained at zero}\label{gl:quodispl}
Under homogeneity as above, let \(\Gamma\subseteq\Delta\)
have an invariant tower \(w\), and let \(\sigma\in\Delta\)
normalize \(\Gamma\) without belonging to it. The induced
automorphism \(\tau\) satisfies
\[
       w\circ\sigma=\tau\circ w,\qquad
       0<|\tau(0)|=\|\tau-X\|\le\rho .
\]
\end{lemma}
\begin{proof}
The coordinates of \(w\circ\sigma\) are \(\Gamma\)-invariant,
and the isometric tower substitution gives a unique integral
tuple \(\tau\) with constant \(w(\sigma(0))\), of norm
at most \(\rho\). The construction with \(\sigma^{-1}\)
gives the inverse by substitution injectivity. The determinant
at zero has norm one by the chain rule and the constant absolute
value of the tower determinant. The constant tuple is nonzero
by Lemma~\ref{gl:orbitchange} and triviality of the stabilizer
of zero.

For \(H\subseteq\Delta\) a subgroup define
\[
 d_H(x,y)=\sup_{f\in(B^H)^\circ}|f(x)-f(y)|.
\]
We have \(d_\Gamma(x,y)=|w(x)-w(y)|\) since the \(w_i\)
are eligible and every integral invariant is an integral series
in \(w\), hence Lipschitz with constant one. The conjugacy
taking zero to \(x\) transports integral invariant functions
bijectively, by composition with \(U\) followed by \(g^{-1}\)
on coefficients. It takes the comparison at \(x,\sigma(x)\)
back to one at \(0,\delta(0)\), with a possibly different
subgroup \(H\subseteq\Delta\). Thus the values of
\(d_\Gamma(x,\sigma(x))\) lie in a finite set as \(x\)
varies. Surjectivity of \(w\) gives the same assertion for
\(|\tau(z)-z|\).

For a bounded tuple \(f\), the maximum of
\(|f_{l,I}|r^{|I|}\) is continuous for \(0\le r<1\)
by uniform decay on smaller intervals. It is attained by
evaluation at a point of radius at most \(r\), using a
nonvanishing reduction after scaling at \(r>0\). A continuous
function into a finite set is constant. Use \(f=\tau-X\)
and let \(r\) increase to one.
\end{proof}

\begin{theorem}[The entire finite quotient]\ResultNode{The entire finite quotient}\label{gl:quotient}
For a finite group with the stated freeness, displacement
and homogeneity there is an Artin--Schreier tower \(w\) of
length \(r\) with
\[
       |\Delta|=p^r,\qquad B^\Delta=B(w),\qquad
       |\det Dw(0)|\le\rho^{p-1}\quad(r>0).
\]
The fibre and invariant descriptions of Lemma~\ref{gl:orbitchange}
hold over every large extension.
\end{theorem}
\begin{proof}
For each \(\delta\) the substitution operator \(S\) satisfies
\(\|S-1\|\le\rho\). Therefore \(\|S^{p^l}-1\|\le\rho^{p^l}\).
Among a finite set of operators convergence to the identity
means eventual equality. Each element has \(p\)-power order,
so the group is a \(p\)-group by Cauchy's theorem. Take a
chain from \(1\) to \(\Delta\) with successive normal inclusions
of index \(p\), obtained by taking a central subgroup of order
\(p\) and continuing on the quotient. Start with the identity
tuple. For the next generator \(\sigma\), Lemma~\ref{gl:quodispl}
induces \(\tau\) with \(\tau^p=1\) by cancellation, since
\(\sigma^p\) is in the previous subgroup. Lemma~\ref{gl:cyclic}
makes the new tower \(A_{a,\pi}\circ v\circ w\).
A series invariant under the previous subgroup is a series
in \(w\), and invariance under the extra generator is precisely
invariance of that series under \(\tau\). This proves the
claim inductively. The determinant norm is the product of the
\(|\pi|^{p-1}\), proving the bound. For an empty tuple the
group is trivial.
\end{proof}

\begin{corollary}[Invariant coordinates of a model]\ResultNode{Invariant coordinates of a model}\label{gl:invbase}
For any model having the seven deck properties, with a finite
deck group, one can choose a centred tower \(w\) with
\(\beta=\beta'\circ w\) for a bounded tuple \(\beta'\).
After any large coefficient extension, equality of \(w\)-values
on open points is exactly equality of blocks.
\end{corollary}
\begin{proof}
This applies on both models in the finite case of
Corollary~\ref{gl:topcompare}. The deck group has trivial stabilizer at zero and is homogeneous
at the maximum of its displacements, by the seven properties in
Theorem~\ref{mx:deck}. Apply Theorem~\ref{gl:quotient} to it.
Every base entry is invariant. Lemma~\ref{gl:orbitchange}
identifies the fibres with the original extended orbits,
which are precisely the blocks by the last deck property.
The description only uses the coefficient identities of the
extended model, so is independent of the chosen realization.
\end{proof}
\clearpage
\section{The two quotients of the base}\label{eq:twoquotients}

There are two different sources of multiplicity in the base
map \(\beta\). A block can contain several points, and
distinct blocks can have the same \(\beta\)-value. A finite
deck group controls the first multiplicity. For the second
we shall need a finiteness result for the invariant quotient.
Once the origin fibre of the base values is finite, we can
remove the entire multiplicity by the same type of tower,
although there need not be one group of automorphisms acting
transitively on that fibre.

\subsection{Moving the origin to the generic point}

Call a bounded tuple \(\beta\in B_j(P)^j\) over a large field
\emph{homogeneous} if \(\det D\beta(0)\ne0\) and, after
every large isometric extension, for each open \(a\) there
are an isometric field automorphism \(g_a\) and a disc
automorphism \(U_a\) such that
\[
            U_a(0)=a,\qquad \beta(U_a)=g_{a*}\beta .
\]
Here scalar extension of \(\beta\) is understood.
The determinant has constant absolute value on open points
by differentiation, equal to its full series norm by the
inner radius test. Model base maps are homogeneous by
Theorem~\ref{mx:triangle}. A finite group \(\Delta\)
of automorphisms preserving \(\beta\) is included in this
homogeneity if the choices can be made with
\(U_a\circ g_{a*}\Delta\circ U_a^{-1}=\Delta\).
For the trivial group this adds no condition.
For the full set of automorphisms preserving \(\beta\)
with displacement at most \(\rho<1\), it follows from
homogeneity as soon as extension introduces no new such
automorphisms. Indeed \(D\mapsto U_a\circ g_{a*}D\circ U_a^{-1}\)
preserves the defining equation in both directions. It
preserves displacement by the Lipschitz bound on \(U_a\)
and its inverse, taking suprema on the open disc. This
argument does not assert stability of an arbitrary subgroup.

Let \(B=B_j(P)\), \(G=G_j(P)\), and write \(v\in G^j\)
for the coordinate images. With \(T\) the Taylor map on
\(G\) for that orthonormal basis, we have
\[
               T(f)=\sum_I (D_I f)Z^I\qquad(f\in B),
\]
regarding \(B\) as a subring of \(G\). This follows from the
finite boxes as in Theorem~\ref{mx:compare}. In what follows
\(T(\beta)\) includes its constant \(\beta\in G^j\).

\begin{proposition}[Generic conjugacy from open points]\ResultNode{Generic conjugacy from open points}\label{eq:homog}
Suppose \(\beta\) is homogeneous, including a finite
\(\Delta\) with \(\|\delta-X\|\le\rho<1\) for \(\delta\in\Delta\).
In a sufficiently large extension of \(G\) there is an
isometric automorphism \(g\) and an integral automorphism
\(U\) fixing zero such that
\[
       T(\beta)(U)=g_*\beta,\qquad
       U\circ(g_*\Delta)\circ U^{-1}
              =\{T(\delta)-v:\delta\in\Delta\}.
\]
For this assertion it suffices to have the conjugacies at
open points over \(P\) itself.
\end{proposition}
\begin{proof}
Take an ultrafilter on the set of open \(a\) such that
\[
                 \lim |f(a)|=\|f\|\qquad(f\in B).
\]
For a finite list of nonzero series and any factor \(t<1\),
one inner radius sufficiently close to one gives all weighted
norms greater than \(t\) times the corresponding norms.
At that radius the finitely many normalized reductions are
nonzero polynomials over an infinite field. Avoiding the
zero set of their product gives a simultaneous point. This
is the finite intersection property for the stated limits.

In the ring of bounded \(P\)-valued families indexed by \(a\),
the ultralimit of absolute values is a multiplicative
seminorm. Quotient by its kernel, take fractions and complete.
Write brackets for the images of families. The map
\(f\mapsto[f(a)]\) extends isometrically to \(G\) and is
diagonal on \(P\). A second isometric copy of \(P\) is
\(d\mapsto[g_a(d)]\). Embed the resulting field in a large
one with strictly larger residue cardinal by \S\ref{fr:hahn}.
Use Lemma~\ref{fr:large} to realize the second embedding by
an automorphism \(g\) on the first copy. If all \(g_a\)
fix the ground, so does \(g\).

Take \(U\) coefficientwise from \([U_a-a]\). Its constant is
zero, its coefficients integral and its linear determinant
a unit. The equation
\[
     \sum_I (D_I\beta)(a)(U_a-a)^I=g_{a*}\beta
\]
passes to brackets in each degree by a finite calculation,
giving the first identity. On an ultrafilter member the
permutation of \(\Delta\) defined by
\(U_a\circ(g_{a*}\delta)=\delta'\circ U_a\) is fixed.
On the right subtract \(a\) and use the same finite Taylor
calculation. On the left composition need not be centred,
but the constant terms of \(g_{a*}\delta\) have norm at most
\(\rho\). In degree \(l\) the source tail of degrees
\(d>l\) is bounded by \(\rho^{d-l}\) termwise, uniformly
in \(a\). Passing first in a finite truncation and then to
the limit gives
\[
             U\circ(g_*\delta)=(T(\delta')-v)\circ U .
\]
This proves the group identity. The uniform bound on these
constants is why one translates \(U_a\) before taking the
limit. The constants \(a\) themselves can have norms tending
to one.
\end{proof}

\begin{proposition}[Homogeneity of the quotient]\ResultNode{Homogeneity of the quotient}\label{eq:homdesc}
Suppose \(\beta,\Delta\) are as above with \(\Delta\)
free at the origin. Let \(w\) be the invariant tower of
Theorem~\ref{gl:quotient} and \(\beta=\beta'(w)\). Then
\(\beta'\) is homogeneous, including the generic conjugacy
over the same Gauss field for the trivial group.
\end{proposition}
\begin{proof}
The constant Jacobian is nonsingular by the chain rule.
Over any large extension lift an arbitrary open \(b\) to
\(a\) by \(w\), using Theorem~\ref{eq:astower}. Choose
\(g_a,U_a\) including the group. The tuple \(w\circ U_a\)
is invariant under \(g_{a*}\Delta\), hence by
Lemma~\ref{gl:orbitchange} there is a bounded tuple \(V\)
with
\[
                    w\circ U_a=V\circ(g_{a*}w).
\]
Substitution isometry makes \(V\) integral and \(V(0)=b\).
The absolute Jacobian determinants of \(w\) at \(a\) and
\(g_{a*}w\) at zero agree and are nonzero by
Theorem~\ref{eq:astower}. Thus \(|\det DV(0)|=1\).
In the identity \(\beta(U_a)=g_{a*}\beta\), cancel
substitution by \(g_{a*}w\) to get
\(\beta'(V)=g_{a*}\beta'\). Proposition~\ref{eq:homog}
now applies directly to \(\beta'\).
\end{proof}

\subsection{The first nontrivial fibre}

A second point above \(\beta(0)\) gives a local branch of
\(\beta^{-1}\beta\). We need an automorphism of the entire open
disc. The reason to take the \emph{nearest} point is that its
conjugates, after rescaling, then have distinct residues. The
Taylor expansion over their field will have exactly the original
coefficient bound.

\begin{lemma}[All bounded symmetries]\ResultNode{All bounded symmetries}\label{gl:allbounded}
Let \(\beta\) be homogeneous and put
\[
 D_\rho=\{\delta:\delta\text{ a disc automorphism},\
     \beta(\delta)=\beta,\quad \|\delta_i-X_i\|\le\rho\text{ for all }i\}.
\]
For \(0\le\rho<1\), evaluation at zero embeds \(D_\rho\) into
the finite set \(F(\beta)\cap\{|x|\le\rho\}\), where
\(F(\beta)=\beta^{-1}(\beta(0))\) in the open disc. Both this
set and \(D_\rho\) are unchanged by complete isometric extension.
All the pointwise and generic conjugacies can be taken to respect
the full group \(D_\rho\).
\end{lemma}

\begin{proof}
More generally consider a bounded square system \(f\) over a
complete field with determinant of constant norm
\(\lambda=|\det Df(0)|=\|\det Df\|>0\).
On a closed ball of radius \(0<|\pi|<1\) about zero use
\(f(\pi X)-f(0)\). This is restricted, with determinant everywhere
of norm \(|\pi|^j\lambda\), even after extension. Thus its zeros
are finite and have separable algebraic coordinates by
Lemma~\ref{mx:roots}. For \(\beta\) take \(|\pi|\ge\rho\).
As \(P\) is algebraically closed this descends every possible
constant term of \(\delta\).

By \S\ref{gl:boundeddisc} a disc automorphism acts
isometrically on points and on bounded series. In
\(f(\delta)=f\), each positive degree is determined by the preceding
degrees and inversion of \(Df(\delta(0))\). Uniqueness in this calculation only needs
\(\det Df(\delta(0))\ne0\), and conjugation preserves each
displacement bound over any complete field by contractivity
of substitution and its inverse. Consequently all
coefficients descend and the only symmetry fixing zero is the
identity. Displacement is preserved under conjugation by the
pointwise isometries, since the series norm is the supremum on
open points. This proves the group and pointwise assertions.
Proposition~\ref{eq:homog} gives the simultaneous generic one.
In fact any generic conjugacy in that proposition for the trivial
group transports \(D_\rho\) onto the entire bounded group of the
Taylor tuple by descent. The shifted tuples
\(T(\delta)-v\) already exhaust it by the simultaneous conjugacy.
For negative \(\rho\) a nonempty list of coordinates excludes
every symmetry. In dimension zero the unique map satisfies every
coordinate bound.
\end{proof}

\begin{lemma}[One common valued field]\ResultNode{One common valued field}\label{gl:amalgam}
Any set of real-valued ultrametric field extensions of \(D\)
embeds isometrically over \(D\) in a common complete algebraically
closed field \(C\). In a further such extension one can realize a
Gauss tuple of any finite list of positive radii over the closed
subfield \(C\).
\end{lemma}
\begin{proof}
Complete each field, take its algebraic closure, then complete
again. For a nontrivial norm these operations give a complete
algebraically closed extension by Conrad
\cite[Theorem 6.4]{glAbs}, \cite[Theorem 1.1]{glCompletion}.
The extended norm stays ultrametric since the integers remain
bounded by one. For a trivial norm use the trivial norm throughout.
It is forced on algebraic elements since a root of norm different
from one of a polynomial with nonzero constant term would give
a unique largest summand.

For two extensions the resulting fields contain a common copy
of an algebraic closure \(D'\) of \(\widehat D\). Indeed every
embedding over the completion is isometric by the same uniqueness.
Now Ben Yaacov's Theorem~9 \cite[p.~3]{eqBen} applies over \(D'\),
including when only the base has trivial norm. Take the fraction
field of the tensor product modulo the kernel of its multiplicative
seminorm. The norm restricts to the given ones on both factors.
Well-order the extensions, perform this operation at successors,
take isometric unions at limits and repeat the completion procedure
at the end.

On adjoining the tuple use the weighted maximum on polynomials,
then pass to fractions and repeat the procedure. Multiplicativity
follows by taking the last maximizing exponent in each factor as
in \S\ref{gl:boundeddisc}, now with weights \(r^I\). This also gives
functoriality for isometric embeddings and includes the empty
tuple. Completeness makes \(C\) closed. More generally, inside
any algebraically closed valued field the closure of an algebraically
closed subfield is algebraically closed. For any monic polynomial of
degree \(n>0\) over the closure and any root \(a\), approximate
its coefficients in the subfield so that the new polynomial \(g\)
has \(|g(a)|<\epsilon^n\). One of its \(n\) linear factors
has value below \(\epsilon\) at \(a\). Thus every such root lies
in the closure, without a completeness hypothesis on the ambient
field.
\end{proof}

\subsubsection{A test on field maps}\label{gl:fieldtest}
For an orthonormal \(p\)-basis \(v\) in any valued field of
characteristic \(p\) (the box monomials are orthogonal of norm one), the Taylor map sending \(v\) to \(v+Z\)
is unique with identity constant and is coefficientwise
contractive. Indeed in the box \(Z_i^q=0\) for \(q=p^a\) it is
forced to take \(\sum_{I<q}v^I b_I^q\) to
\(\sum_{I<q}(v+Z)^I b_I^q\). This respects multiplication since
\((v_i+Z_i)^q=v_i^q\), and the coefficient bound follows from
orthonormality iterated \(a\) times. Compatibility and
\(T_W T_Z=T_{W+Z}\) follow by the same uniqueness in finite boxes.
No completeness is needed for this assertion.

Apply this to \(G\) above. Suppose distinct isometries
\(S,R:G\to H\) into a complete field agree on \(P\) and on
\(\beta\), and \(|R(f)-S(f)|\le d|f|\) for all \(f\), with \(d<1\).
Then \(F(\beta)\) has a nonzero point of norm at most \(d\).
Indeed \(R(f)=S_*(Tf)(z)\) for \(z=R(v)-S(v)\). To check equality,
in the box expansion replace \(R(b_I)^q\) by \(S(b_I)^q\)
at cost at most \(d^q|f|\). Evaluation of the discarded Taylor
terms costs at most the same. Let \(q\) increase. Thus \(z\ne0\)
and is in the origin fibre of \(S_*T(\beta)\). Apply Lemma~\ref{gl:amalgam}
over \(G\), using \(S\) for the embedding into \(H\) and the generic
embedding of Proposition~\ref{eq:homog} on the other side. The centred conjugacy
preserves norms, and Lemma~\ref{gl:allbounded} descends the point
along the resulting coefficient embedding of \(P\).

\begin{theorem}[The first break]\ResultNode{The first break}\label{gl:breaks}
If \(F(\beta)\ne\{0\}\), let \(\rho\) be the least norm of a
nonzero member. Then \(D_\rho\) is nontrivial, finite and free
at zero, and is included in the homogeneity of \(\beta\).
For infinite \(F(\beta)\) there are homogeneous tuples \(\beta_i\)
and centred towers \(w_i,V_i\), with \(w_0=X\), satisfying
\[
    \beta=\beta_i(w_i),\qquad w_{i+1}=V_i(w_i),\qquad
    \beta_i=\beta_{i+1}(V_i).
\]
Each \(V_i\) has positive length, and
\(|\det DV_i(0)|\le\rho_i^{p-1}\) at the corresponding least
radius \(\rho_i\) of \(F(\beta_i)\).
\end{theorem}

\begin{proof}
By Lemma~\ref{gl:allbounded} one may minimize inside the closed
ball through any given nonzero point. Distinct points in an
origin fibre are separated by at least \(\rho\). Indeed, in
the isometry \(x\mapsto U_a(g_a x)\) taking zero to the first
point, the second pulls back to a nonzero point in that fibre.
This applies after complete extension by descent, and also to
\(B=T(\beta)\) by generic conjugacy.

Choose \(|\pi|=\rho\) in \(P\) and transport a nearest nonzero
point to \(z\) in the generic fibre. The Jacobian determinant of
\(B\) is \(T(\det D\beta)\) by iterativity. Its constant has
norm \(\|\det D\beta\|\), so the rescaling argument in
Lemma~\ref{gl:allbounded} gives a finite separable extension
\(M=G(z)\). Its distinct embeddings over \(G\) carry \(z\) to
distinct fibre points since they are isometric. Thus the images
of \(z/\pi\) have distinct reductions. Lemma~\ref{mx:separate}
makes \(v\) an orthonormal \(p\)-basis of \(M\) itself.

The Taylor map on \(M\) restricts to \(T\). Apply it to
\(B(z)=\beta\). By iterativity the resulting identity is
\[
                   B(Z+T_M z)=B(Z).
\]
Indeed terms from \(z^I\) after applying the map have coefficient
norm at most \(\rho^{|I|}\) times \(\|\beta\|\). In each degree
only finitely many coefficients of \(T\) act on a given coefficient
of \(B\), so binomial regrouping is legitimate.
Now \(Z+T_M z\) differs from the identity by at most \(\rho\)
in coefficient norm and moves zero to \(z\). Its linear part
is invertible over the valuation ring. This is the desired
automorphism of the generic disc. Conjugate back and use
Lemma~\ref{gl:allbounded} to descend it to \(P\).

Apply Theorem~\ref{gl:quotient} to the full \(D_\rho\).
Proposition~\ref{eq:homdesc} preserves homogeneity on the
quotient, and the fibres of this first tower are finite by
Theorem~\ref{eq:astower}. An infinite origin fibre therefore
remains infinite, giving the asserted iteration with the stated
Jacobian bound.
\end{proof}

\subsection{Removing the multiplicity of the base values}

\begin{theorem}[A flat quotient]\ResultNode{A flat quotient}\label{eq:flattower}
For a homogeneous \(\beta\), suppose the open origin fibre
\(F(\beta)=\{x:\beta(x)=\beta(0)\}\) is finite. There is an
Artin--Schreier tower \(w\) of length \(r\) and a homogeneous
bounded tuple \(\beta'\) with
\[
        \beta=\beta'(w),\qquad |F(\beta)|=p^r .
\]
The tuple \(\beta'\) is injective on open points after every
complete isometric extension. In particular \(w\) separates
the flat relation for any model with these base values.
\end{theorem}
\begin{proof}
Induct on \(|F(\beta)|\). If the only point is zero, this
remains true after complete extension by
Lemma~\ref{gl:allbounded}.
Embed a proposed target in a large one by \S\ref{fr:hahn}.
For \(\beta(a)=\beta(b)\), homogeneity at \(a\) shows that
\(g_a^{-1}(U_a^{-1}(b))\) belongs to the origin fibre.
Thus \(b=a\), and the identity tower suffices.

Otherwise take the least positive radius of a point in
\(F(\beta)\). The first break, Theorem~\ref{gl:breaks},
gives at this radius a nontrivial finite group preserving
\(\beta\), free at the origin and included in its homogeneity.
Use Theorem~\ref{gl:quotient} to obtain a tower \(w_1\) of
length \(r_1>0\) and write \(\beta=\beta_1(w_1)\).
By Proposition~\ref{eq:homdesc} the new tuple is homogeneous.
Since \(w_1\) is centred and has exactly \(p^{r_1}\)
open preimages of every open point,
\[
                     |F(\beta)|=p^{r_1}|F(\beta_1)|.
\]
Apply the induction hypothesis to \(\beta_1\) and compose
its tower on the left of \(w_1\). The lengths add.
Injection of the final tuple now gives the separation
assertion, since taking the vertical constant coefficient
commutes with scalar extension.
\end{proof}

\clearpage
\section{What a wound frame detects on the base}\label{mx:pairsec}

Passing to the invariant quotient removes the ambiguity in the
block, but leaves a new problem. There could be infinitely many
blocks in a single fibre of the base values. Local inversion
bounds the number on smaller discs. As the radius tends to one,
the different blocks could escape every such bound. We will
prove finiteness by showing that the same argument which bounds
a change of frame also bounds the length of an increasing
sequence of finite quotients.

\subsection{When a point of the quotient is the origin}

Use a level of Theorems~\ref{eq:layerTaylor} and
\ref{eq:transported} in the invariant case, so
\[
  \beta=\beta'(w),\qquad \beta'=\theta(\eta t_b),\qquad
  \tau(u)-u=w(c_1,\ldots,c_j),\qquad
  (\tau\eta)|_M=\Phi(c).
\]
In particular the fibres of \(w\) are the blocks of the
model on \(M\). Use the closed discs on \(M,K\) of
Theorem~\ref{mx:fullclosed}, with the fibre conditions of
\S\ref{eq:building}. Use a normal flag as in
Theorem~\ref{eq:normal}. Write
\[
     A=\overline{J[\eta(K)]},\qquad
     x=A_F\eta(h),\qquad \eta(h^1)=a\eta(h).
\]
Recall that the specialized relations over \(J\), including
\(X_0-1\), generate the kernel of the contractive presentation
by \(x\), and every element has a representative of its own
norm. Normality will be used for a specific purpose. It turns
an assertion about finitely many rows into assertions about
all scalar combinations on the original fibre.

\begin{lemma}[Extending a field point]\ResultNode{Extending a field point}\label{mx:extendpoint}
Let \(Q\) be a complete extension of the ambient field. Suppose a
field map \(q:K\to Q\) fixes the indicated values \(\eta(t_b)\),
meaning \(q(t_b)=\eta(t_b)\), and is uniformly within distance
strictly below one of \(\alpha\) on the ground \(C\) of the flag.
Here the fixed ground entries among the base values have
\(q(s_0)=\alpha(s_0)\).
If
\[
            q(h^1)=a q(h),\qquad |A_F q(h)|\le1 ,
\]
then there is a unique contractive \(J\)-algebra character
\(A\to Q\) extending \(\eta f\mapsto q(f)\).
\end{lemma}
\begin{proof}
Two elementary principles explain the hypotheses. For maps
from any ring with a finite ring \(p\)-basis to a valued field
of characteristic \(p\), agreement on the basis with integral
images and a uniform difference \(\le r<1\) on the ring
imply equality. Indeed expansion over the basis improves the
bound to \(r^p\), and iteration proves equality.

Also suppose a closed subring of a complete field containing
a subfield \(N\) is presented by restricted series over \(N\)
in an integral tuple \(x\), each element having a representative
of norm at most its own. A second integral tuple over a complete
extension which kills all relations gives a unique contractive
character, by evaluating any such representatives. The sums
converge since the coefficients are null families, independently
of completeness of \(N\). Differences of representatives vanish
by hypothesis, the chosen representatives give the bound,
and polynomial density gives uniqueness. Coefficients may be
transported by any prescribed isometric embedding.

Evaluate the presentation at \(A_Fq(h)\). Its first entry
is one. The two substituted lists evaluate to \(q(h),q(h^1)\).
The coefficient map at that point agrees with \(q\) on
the fixed and moving \(p\)-basis entries of \(C\), by the
description in Theorem~\ref{eq:flag}. Both are uniformly
within distance strictly below one of \(\alpha\), so the first
principle gives agreement throughout \(C\). Each specialized
relation evaluates to the image under \(q\) of a defining
relation over \(C\), hence to zero. The second principle applies by normality. The
resulting character agrees with \(q\) on the generated ring,
hence on its fraction field \(\eta(K)\subset A\).
\end{proof}

\begin{proposition}[Fixing the frame]\ResultNode{Fixing the frame}\label{mx:fixed}
Over every large extension \(Q\) let \(e\) be an open base
point and \(\phi=\operatorname{ev}_e\theta\) on \(J\).
If
\[
 \phi(\eta t_b)=\eta t_b,\qquad \phi(a)=a,\qquad
                         \|A_F\phi(A_F)^{-1}\|\le1,
\]
then \(e=0\).
\end{proposition}
\begin{proof}
Lift \(e\) by \(\tau(u)-u\) to an open point \(d\).
Then \(\operatorname{ev}_d\tau\) on \(N\) is isometric and
restricts to \(\phi\) on \(J\). Put \(q=\operatorname{ev}_d\tau\eta\).
For every \(z\in C\) the difference \(q(z)-\alpha(z)\)
has norm at most \(\max(\rho_0,|e|)<1\), by inserting
\(\phi\alpha(z)\). We have \(q(h^1)=a q(h)\) and
\[
 A_F q(h)=A_F\phi(A_F)^{-1}\operatorname{ev}_d\tau(x),
\]
so Lemma~\ref{mx:extendpoint} applies. By
Corollary~\ref{gl:allcharacters}, for a single isometric
automorphism \(\sigma\) fixing \(J\) and a single closed point
\(z\) on the vertical \(K\)-disc,
\[
                   q(f)=\sigma(H(f)(z))\qquad(f\in K).
\]
Take \(g_z\) of Proposition~\ref{mx:discaction} on that
disc and put \(g=\sigma g_z\). Thus \(g\eta=q\) and \(g_z\)
preserves every vertical span norm on \(K\), acting on the
scalar rows. Those norms restricted to \(M\) are exactly
\(B_0\) by Proposition~\ref{mx:radial}, since the radicial
substitution there is isometric and the further changes of
coordinates are isometric. Also \(\sigma\) preserves every
\(B_0\). Indeed the coefficients in the base of the original
model, evaluated by the Gauss embedding, give the array of
Theorem~\ref{mx:compare} over \(J'\). For the present
assertion we must account for the possibility that \(\sigma\)
moves \(J'\).

In fact \(\sigma|_{J'}\) acts on the original base series
through one of the original decks. Each such deck acts on
\(G_j(P_0)\) by substitution fixing the tower image. It
extends over \(J\) by the common orthonormal basis in
Theorem~\ref{eq:layer}. These give \(p^r=[J':J]\) different
embeddings, exhausting all of them. Substitution by a deck
on the array preserves every scalar row norm, by the argument
of Theorem~\ref{eq:transported} with scalar embedding \(\xi\).
Thus indeed \(B_0(\sigma b,f)=B_0(b,f)\) for every finite
column \(f\) in \(M\) and every row \(b\) over \(Q\).

Now \(g\eta=q=\Phi(\,\cdot\,)(c(d))\) on \(M\). Write \(d'\)
for the base part of \(c(d)\). By Theorem~\ref{mx:triangle},
\[
             B_{d'}(g b,f)=B_0(b,f)=B_0(g b,f).
\]
The base values agree by the hypothesis on \(\eta t_b\).
So \(d'\) and zero belong to the same block, giving
\(e=w(d')=w(0)=0\).
\end{proof}

\subsection{A finite test for extensions of the Gauss field}

\begin{remark}\ResultNode{Remark}\label{mx:pointlift}
There is a useful point realization of an isometry
\(\sigma\) over \(J\), even before assuming that the tower
is the invariant quotient. By Theorem~\ref{eq:layer} the
residue extension of \(J'/J\) is purely inseparable. For
each member of the finite orthonormal basis, the difference
from its image has norm below one. Taking the maximum gives
one strict relative bound on \(J'\). Hence with
\(a=\sigma(\xi X)-\xi X\) we have \(|a|<1\) and
\(\mathcal T\) evaluated at \((a,0)\) on \(E\) agrees
with \(\sigma\) on \(J'\) by Taylor uniqueness on the
orthonormal \(p\)-basis \(\xi X\). Evaluating on \(u\)
gives \(w(a)=0\). This single evaluation is isometric on
\(E\) by the strict bound on displacement. It extends to an
ambient isometry by Lemma~\ref{fr:large} with the cardinal
bound there. For an isometry onto its domain, that lemma
needs no cardinal hypothesis. The two residue images then
coincide and one may match each lift of a residue
transcendence basis with itself in its proof.
\end{remark}

We isolate the problem on the base. In this section write
\(G\) for the completion of the fraction field of \(B_j(P)\),
where \(P\) is large of characteristic \(p\). Regard a series
as an element of \(G\), with \(v\) the image of \(X\).
Let \(D\) be Taylor expansion in this orthonormal \(p\)-basis,
so
\[
                   Df=\sum_I (D_I f)H^I
                           \qquad(f\in B_j(P)),
\]
using the coefficient identity in Theorem~\ref{mx:compare}.
A pair of isometric embeddings of \(G\) into a common complete
field is called close when
\[
                     |S f-T f|\le d|f|\quad(f\in G)
                   \qquad\text{for some }0\le d<1.
\]
The optimal bound is \(|Sv-Tv|\), since
\(Tf=(S_*Df)(Tv-Sv)\) by Taylor uniqueness
(Theorem~\ref{gl:evaluate}). Indeed both maps on the right and
left agree on \(v\), and the common error bound improves to
\(d^q\) on expanding in every \(q\)-box, \(q=p^l\).
They agree on the perfect field \(P\).

Let \(b_0\in B_j(P)^j\) be a tuple of base values with
\(\det Db_0(0)\ne0\), here and below using the ordinary
linear matrix when taking a determinant. Let \(M_F\) be
a lower triangular matrix over \(G\) with nonzero diagonal
in \(P\), \(b\) a finite list in \(G\). We allow either
list of indices to be empty. Write
\[
 d_F(S,T)=\max\{1,\|S(M_F)T(M_F)^{-1}\|,
                         \|T(M_F)S(M_F)^{-1}\|\}.
\]
We say separation holds at \(c\ge1\) if close pairs agreeing
on \(b_0,b\) with \(d_F\le c\) are equal, in every complete
target.

An anchor is a homomorphism \(\alpha_G:C\to G\) from a field
with finite \(p\)-basis \((s^0,s^*)\), integral on all elements,
with \(\alpha_G(s^0)\) among the entries of \(b_0\). The pair is
linked if it agrees on \(\alpha_G(s^0)\) and has one strict
difference bound below one on \(\alpha_G(C)\).

\begin{definition}\ResultNode{Definition}\label{mx:controls}
Use the following three estimates for all isometric pairs in
complete targets agreeing on \(P,b_0\).
\begin{enumerate}
\item There exist \(C_0,t_0>0\), \(q=p^a\), such that for
linked pairs agreeing on \(b\), if \(d_F<e^{t_0}\) and
\(Sv,Tv\) each give a \(q\)-box basis of the target over its
\(q\)-th powers with
\[
  \max_I |z_I|^q\le e^\mu
             \left|\sum_{I<q}(Sv)^I z_I^q\right|
\]
and likewise for \(T\), where \(\mu\ge0\), then
\(d_F\le e^{C_0\mu}\).
\item For linked pairs \(d_F\le c_R,\ |Sb-Tb|\le\epsilon_R\)
imply \(Sb=Tb\), with \(c_R>1,\ \epsilon_R>0\).
\item For pairs agreeing on \(b\),
\(
 |S\alpha_G(s^*)-T\alpha_G(s^*)|\le\rho d_F
\)
for some \(0\le\rho<1\).
\end{enumerate}
The constants are fixed before the target or the pair. In the
first test uniqueness just among representations satisfying
the stated bound suffices, provided such a representation
always exists. Otherwise a nonzero kernel vector multiplied
by a sufficiently small scalar could be added to the bounded
representation of one.
\end{definition}

\begin{lemma}[Separation has a margin]\ResultNode{Separation has a margin}\label{mx:sep}
Assume the first estimate and separation at one. Then
separation holds for some \(c>1\).
\end{lemma}
\begin{proof}
Choose \(s>1\) with \(s^{\max(1,m-1)}<e^{t_0}\),
\(m\) the size of the matrix. In particular one can take
\(s=\exp(t_0/(m+1))\) when \(m>0\). For the empty
matrix separation at one already gives separation at
every larger bound. In a complete algebraically
closed target consider close pairs agreeing on \(b_0,b\)
for which the entries in position \(i,l\) of both transitions
are bounded by \(s^{i-l}\). This defines an equivalence on
embeddings, by multiplication of triangular matrices with
those weights. It includes all pairs under test at \(c=s\).
We can enlarge any complete target first. Suppose there is
a distinct such pair. Fix one member \(S\) and a radius
\(d<1\) containing a different partner, using the distance
on \(v\). In this ball there are finitely many partners. In
fact their displacements \(z\) satisfy
\[
                       (S_*D b_0)(z)=S b_0 .
\]
The constant of the Jacobian determinant of this tuple has
norm equal to its coefficient supremum, since the determinant
is \(S_*D(\det(\partial b_0/\partial X))\). It has that
same nonzero norm throughout the open disc. Scale a closed
ball of radius strictly between \(d\) and one by a constant
in \(S(P)\) and apply Lemma~\ref{mx:roots}. This also proves
separable algebraicity of all displacements over \(S(G)\).

Among the finitely many embeddings in this ball in the
equivalence class, choose a pair at minimum positive
distance. Call them \(S,T\) from now on, since this change
of centre preserves both ball and equivalence class. Take
\(\lambda\in P\) of that norm. Put
\(z=(Tv-Sv)/S\lambda\). A conjugate of \(z\) over \(S(G)\)
is again a scaled displacement, since finite extensions of
this complete field carry a unique extending norm and the
whole image of \(T\) belongs to \(S(G)(z)\) by Taylor
evaluation. The conjugated pair retains the equalities and
weighted bounds. If this conjugate has distance below one
from \(z\), its partner is closer to \(T\) than \(S\) is.
Consequently distinct conjugates are separated modulo the
maximal ideal. By Lemma~\ref{mx:separate}, \(Sv\) remains
an orthonormal \(p\)-basis in \(S(G)(z)\). The reverse pair
gives the same assertion for \(Tv\) in \(T(G)(z)\). Both
fields are the compositum of the two images, since \(z\)
uses just their elements. Up to this point the minimal-pair
argument works for any \(s>0\) with the displayed weights
on a triangular transition, with no improvement hypothesis.
It reduces equality to testing the pairs possessing both
orthonormal bases on one closed field.
Iteration gives the two \(q\)-box
estimates with \(\mu=0\). The pair is linked by closeness,
so the first estimate gives \(d_F\le1\), contradicting
separation.
\end{proof}

\subsection{An infinite tower has a limiting coordinate system}

Suppose there is a sequence of factorizations
\[
 b_0=b_n(W_n),\qquad W_0=X,\qquad
 W_{n+1}=V_n(W_n),\qquad b_n=b_{n+1}(V_n)
\]
by centred Artin--Schreier towers, each \(V_n\) of positive
length. All \(b_n\) are bounded. Let \(L_n\) be the length
of \(W_n\). This is the case produced by successive first
breaks in \ref{gl:breaks}. The argument from this point needs
only the displayed factorizations.

\begin{lemma}[Simultaneous linear conditions]\ResultNode{Simultaneous linear conditions}\label{eq:compact}
Over any spherically complete field \(E\), in any product
\(E^I\) every family of closed cosets of \(E^\circ\)-submodules
with the finite intersection property has nonempty intersection.
Here closed means closed for the product of the discrete
topologies. In particular one can impose nested affine
conditions on formal series whenever membership can be tested
by matching every finite list of coefficients exactly.
\end{lemma}
\begin{proof}
For one coordinate all submodules are comparable by valuation.
Intersecting cosets are thus nested. Unless there is a least
member, for each \(C\) choose a strictly smaller member
\(C'\), \(x\in C'\), \(y\in C\setminus C'\). The closed ball
of centre \(x\) and radius \(|y-x|\) lies between \(C'\)
and \(C\). These balls have the finite intersection property,
so spherical completeness suffices. This is linear compactness
of the discrete valuation-ring module \(E\).
Bergman's product theorem
\cite[Definition 1 and Lemma 3(iv), pp.~750--752]{eqBerg}
now gives the result. The series assertion follows by
taking coefficients.
\end{proof}

Both conditions matter even with integral coordinates.
Over a complete nonspherical real-valued field take a chain
of closed balls with empty intersection. Choose a cofinal
sequence by decreasing radii to their infimum, which cannot
be attained. Translate and scale into the unit ball. For
the closedness condition, the finitely supported integral
sequences beginning with \(n\) ones, for \(n=1,2,\ldots\),
form nested nonempty affine sets with empty intersection.

\begin{proposition}[The limiting lattice]\ResultNode{The limiting lattice}\label{mx:lattice}
For any sequence of centred integral substitutions as above
with \(d_n=|\det DW_n(0)|\) bounded below by a positive
constant, there are centred integral tuples
\[
   U_\infty=U_n(W_n),\qquad U_n=U_{n+1}(V_n),\qquad
   |\det DU_\infty(0)|=\inf_n d_n .
\]
The rows of \(DU_\infty(0)\) generate the intersection of
the integral row lattices of \(DW_n(0)\). In particular
\(|\det DU_n(0)|\to1\).
\end{proposition}
\begin{proof}
We may impose simultaneous integral linear equations and
bounds on coefficients whenever every finite subsystem is
solvable, by Lemma~\ref{eq:compact}. Each equation uses only
finitely many variables.

Write \(A_n=DW_n(0)\), \(\mathcal L_n=P^{\circ j}A_n\).
These lattices decrease. The norm \(\sup_n |y A_n^{-1}|\)
on rows is equivalent to the maximum norm by integrality
and the adjugate formula. Take an orthonormal basis for it
as rows of \(\Omega\), using spherical completeness and
the full value group as in Theorem~\ref{gl:boxexact}.
The unit ball is \(P^{\circ j}\Omega=\bigcap_n\mathcal L_n\).
For any \(|\lambda|>1\) eventually
\(\mathcal L_n\subseteq\lambda P^{\circ j}\Omega\).
Otherwise, writing rows in the chosen basis and dividing by a
maximal coefficient, for some fixed \(i\) we could solve
\[
          |a|\le1,\qquad a_i=1,\qquad
                           \lambda a\Omega\in\mathcal L_n
\]
for arbitrarily large \(n\). The simultaneous assertion gives
one such \(a\) for all \(n\), a contradiction. Taking
determinants of the two lattice inclusions now gives
\(\inf d_n=|\det\Omega|\), on letting \(|\lambda|\downarrow1\).

Prescribe the linear part \(\Omega\) for \(U_\infty\), and
impose all the displayed substitution equations on integral
coefficients. These are linear with finite rows since the
inner maps are fixed and centred. Up to index \(N\) take the
linear tuple \(\Omega A_N^{-1} X\) for \(U_N\) and compose
backwards. The simultaneous assertion again applies.
\end{proof}

For an integral tuple \(y\) of elements of \(G\) put
\(h_y=Dy-y\). We will use the following fact also for a
single finite quotient.

\begin{lemma}[Rank and Hasse substitution]\ResultNode{Rank and Hasse substitution}\label{mx:towermap}
Let \(w\) be a centred integral substitution isometric
on \(O=B_j(P)\), with an orthonormal finite module basis
over its image, and nonsingular at every open point above
zero. It induces an isometry \(\sigma:G\to G\) satisfying
\[
   D(\sigma f)=(\sigma_* Df)(h_w),\qquad
   [G:\sigma G]=\#\{x\in D_j(P):w(x)=0\}.
\]
The degree equals the size of the module basis and
\(O\cap\sigma G=O(w)\), the substitution image. For a
tower of length \(d\) this degree is \(p^d\) and \(h_w\)
is a tower of length \(d\).
\end{lemma}
\begin{proof}
By Proposition~\ref{eq:modulefield} the module basis persists
over \(\sigma G\). To arrange a basis
starting with one, write one in the given basis. Some
coefficient has constant of norm one by evaluation at zero.
It has integral multiplicative inverse, so one can exchange
its basis vector for one with both change matrices integral.
The remaining basis coefficients must vanish on \(\sigma G\),
proving the intersection assertion. The Hasse composition
formula of Theorem~\ref{eq:astower} gives the identity on
bounded series. It passes to fractions by the ring identities
and to limits coefficientwise by contractivity. For a tower
that theorem gives the degree and translated tower directly.

In general \(O/(w_1,\ldots,w_j)\) has dimension equal to the
rank by specializing at zero. Its residue fields are \(P\)
by algebraic closedness. Every maximal ideal comes from an
open point as in Lemma~\ref{mx:isolated}, since the same
geometric inverse and translation argument works on all
bounded series. In the local factor at each such point the
linear relations kill the maximal ideal modulo its square.
Thus that factor is \(P\) by Nakayama, proving the count.
\end{proof}

Write \(\sigma_n\) for substitution by \(W_n\) on \(G\),
\(G_n=\sigma_n G\). These fields decrease and have indices
\(p^{L_n}\). The chain rule and isometry of substitution
give
\[
  d_n\ \ge\ \frac{|\det Db_0(0)|}{\prod_i\|(b_0)_i\|}>0.
\]
Use Proposition~\ref{mx:lattice}, with \(z=U_\infty\) viewed
in \(G\), and put \(G_\infty=\bigcap G_n\).

\begin{proposition}[Coordinates on the intersection]\ResultNode{Coordinates on the intersection}\label{mx:towerfield}
The tuple \(z\) is an orthonormal \(p\)-basis of \(G_\infty\).
In particular \(P,b_0\subset G_\infty\), where a tuple in a
field denotes its entries. The Taylor map there is
\[
          \mathcal D f=(Df)(h_z^{-1}).
\]
Substitution by \(U_\infty\) is isometric with image
\(B_j(P)\cap G_\infty\) on bounded series. Any two such
limiting tuples differ by an integral centred change with
integral inverse. Each \(G/G_n\) is separable, and any two
embeddings over \(G_n\) are close, with a bound depending
only on \(n\).
\end{proposition}
\begin{proof}
The formal inverse exists since the linear determinant of
\(h_z\) has norm at least \(|\det DU_\infty(0)|\) by the
Gauss embedding. Likewise \(h_n=h_{U_n}\) has linear
determinant norm \(\delta_n\ge|\det DU_n(0)|\).
For any integral centred map over a complete valued field,
including the empty tuple, of linear determinant norm
\(\delta>0\), its inverse has coefficients in degree \(i>0\)
bounded by \(\delta^{1-2i}\). The inverse linear matrix
costs at most \(\delta^{-1}\), and each higher term of the
recursion is a product of at least two lower terms before
this loss, proving the bound inductively. Formal uniqueness gives both
inverse identities, since the least changed degree survives
under the invertible linear part. Moreover on points
of norm below \(\delta\) the map is injective since the
nonlinear difference is strictly smaller than
\(\delta\) times the distance.

Cancelling \(h_{W_n}\) gives
\[
              \mathcal D(\sigma_n f)
                    =\sigma_{n*}\big((Df)(h_n^{-1})\big).
\]
Thus all coefficients for \(f\in G_\infty\) lie in
\(G_\infty\), and its series has norm at most \(|f|\)
at every radius below \(\delta_n^2\) for every \(n\).
Let \(n\) tend to infinity. Since \(\mathcal D z=z+H\),
the \(q\)-box in \(z\) is independent over \(G^q\)
for all \(q=p^l\). Indeed apply the formal map \(\mathcal D\)
on \(G\) to a relation, reduce modulo the \(H_i^q\), then
translate the resulting polynomial back by \(-z\). This box
is therefore a basis both on \(G\) and on every \(G_n\) by
degree. Unique root coordinates of members of the intersection
belong to every \(G_n\), and translating back preserves the
upper bound on coefficients. This proves orthonormality and
the Taylor description. Also \(G=G_nG^q\) for every \(q\),
so \(G/G_n\) is separable, since a sufficiently high power
of each member of a finite generating list is separable.

For a bounded series \(f\) and \(\nu<|\det DU_n(0)|^2\),
formal inversion of \(U_n\) gives
\[
           \|f\|_\nu\le \|f(U_n)\|
                     =\|f(U_\infty)\|\le\|f\|.
\]
Let \(\nu\) increase to one. Conversely a bounded \(g\) in
all the \(G_n\) has \(g=g_n(W_n)\) for bounded \(g_n\)
of the same norm. The formal tuple substitution
\(g(U_\infty^{-1})=g_n(U_n^{-1})\) has norm at most
\(\|g\|\) at each such \(\nu\), hence is bounded. This proves
the image assertion and, by applying it in both directions,
uniqueness up to integral change.

Finally the power approximation of
Theorem~\ref{eq:astower} gives for some \(Q=p^{L_n}\) and
\(c_n<1\)
\[
      \forall f\in G\quad \exists y\in G_n\quad
                          |f^Q-y|\le c_n |f|^Q .
\]
Enlarge \(c_n\) to a positive number below one. Scale each
bounded series first by a constant. For a fraction take the
quotient of the approximations, whose norms are unchanged,
and for the completion first approximate to relative error
below \(c_n^{1/Q}\). Embeddings over \(G_n\) have relative
distance at most \(c_n^{1/Q}\).
\end{proof}

In particular there are infinitely many distinct mutually
close embeddings of \(G\) in a common complete algebraically
closed target, all agreeing on \(G_\infty\). Take all
embeddings over the successive \(G_n\) into a completed
algebraic closure of \(G\). Their numbers are \(p^{L_n}\).
This explains why we retain the intersection before making
any further choices.

When the sequence is obtained by the least fibre radii in
\ref{gl:breaks}, the field \(G_\infty\) is intrinsic. Indeed
let \(\rho_n\) be the least nonzero radius in the origin
fibre of \(b_n\). The estimate
\(
       d_{n+1}/d_n\le\rho_n^{p-1}
\)
forces \(\rho_n\to1\). Any close pair agreeing on \(b_0\),
restricted along \(\sigma_n\), agrees on \(b_n\) and has
relative distance bounded by the same \(d<1\). If distinct
there, its displacement on \(v\) gives a nonzero open point of
the origin fibre of the generic Taylor tuple of \(b_n\).
Generic homogeneity and descent of the zeros on inner discs
give such a point for \(b_n\) of norm at most \(d\), impossible
for large \(n\). Thus the pair agrees on \(G_\infty\). Every
element outside it is moved by a pair over some \(G_n\) by
separability. This identifies \(G_\infty\) as the equalizer
of all close pairs agreeing on \(b_0\).

\subsection{Lifting one generic displacement}

The \(p\)-basis of the intersection makes it possible to
perturb both embeddings in exactly the same direction.
The perturbations need only start on one finite stage, where
they have finitely many extensions. Their cost in the basis
inequality will be independent of this degree.

Fix \(0<l<\gamma^2<1\) and \(n\) with \(\delta_n\ge\gamma\).
Write \(F=G_n,\ h=p^{L_n}\). For an isometry \(i:G\to\Omega\)
into a complete algebraically closed field let \(X'\) be a
Gauss tuple of radius \(l\) over \(\Omega\) in a complete
algebraically closed extension \(H\). Over
\(H_0=\overline{\Omega(X')}\) form
\[
       \lambda_i:F\longrightarrow H_0,\qquad
       f\longmapsto (i_*\mathcal D f)(X').
\]
Indeed the proof of Proposition~\ref{mx:towerfield} gives a
coefficient bound by \(|f|\) at radius \(\gamma^2\) on \(F\).
We call an extension of \(\lambda_i\) to \(G\) in \(H\)
a branch above \(i\).

\begin{lemma}[The branches and their box norms]\ResultNode{The branches and their box norms}\label{mx:graph}
There are exactly \(h\) branches. All are isometric and
relatively close to \(i\) with one bound \(r_G<1\) depending
only on the chosen stage and radii. Their coordinates
\(e=T v-i v\) are distinct, and for each branch
\[
 \begin{gathered}
  Tf=(i_* D f)(e)\quad(f\in G),\qquad (i_*h_z)(e)=X',\\
  |Tf-if|\le(l/\gamma)|f|\quad(f\in F).
 \end{gathered}
\]
The field \(H_0(e)\) is finite separable over \(H_0\) and
contains \(T(G)\). In it \(Tv\) gives a \(q\)-box basis with
coefficient loss at most \(l^{-j(q-1)}\) for every \(q=p^a\).
\end{lemma}
\begin{proof}
On \(F\) the formula using \(h_n^{-1}\) gives the estimate
since that inverse has norm at most \(l/\gamma\) at radius
\(l\). In particular \(\lambda_i\) is an isometry.
Separability gives the \(h\) extensions, all isometric.
With \(Q,c_n\) in the power approximation the relative
difference on \(G\) is bounded by
\(\max(c_n,l/\gamma)^{1/Q}\) by inserting the approximation
on each side. Taylor uniqueness now gives both formulas
and distinctness. In fact the same construction works for
any tuple of norm at most \(l\) in place of \(X'\). The
coordinates solve
\[
       (i_*h_{W_n})(e)=(i_*\sigma_{n*}h_n^{-1})(X').
\]
This follows by evaluating on \(\sigma_n v\). Conversely
there are just \(h\) open roots by Theorem~\ref{eq:astower},
hence these exhaust the roots. Distinct ones are separated
by at least the norm of the constant determinant of that
translated tower, by the linear estimate of
Proposition~\ref{mx:towerfield} after translation at either
point. Their coordinates are separable algebraic over
\(H_0\), also clear from \(Tv\). Completeness and Taylor
evaluation give \(T(G)\subset H_0(e)\).

For any fixed tower these estimates have a direct form
over all complete extensions. All steps are nonexpanding
on the open disc and the automorphisms are isometries.
Pulling a radius bound \(a<1\) back through an elementary
step replaces it by \(\max(a^{1/p},|\pi|)\), since above
\(|\pi|\) the norm of the changed entry is raised to \(p\).
The determinant bound separates distinct preimages as
above. If the output and presentation coefficients lie in
a complete subfield, reverse the tower there. Each inverse
automorphism is evaluated in the current complete field,
and each elementary step adds a root of a separable
polynomial of degree \(p\). Thus all coordinates belong
to one finite separable complete extension.

For the basis estimate let \(A_1=H_0(e)\),
\(U=i_*h_z\), so \(U(e)=X'\). The linear determinant of \(U\)
does not vanish at \(e\), since it is the Taylor expansion
of a nonzero Jacobian determinant with constant attaining its
norm. Over the perfect \(\Omega\), the scaled Gauss tuple
\(X'/\pi\), \(|\pi|=l\), is an orthonormal \(p\)-basis
of \(H_0\), by grouping exponents as for \(G\).
Use its Taylor map to translate \(X'\) by
\(U(e+Y)-U(e)\). On \(H_0\) the resulting series have
weighted bound \(|f|\) at radius \(l\), by integrality of
the translated tuple. This map extends uniquely with identity
constant to \(A_1\). Indeed lift a primitive element through
its separable polynomial successively by total degree, using
the nonzero derivative. Every coefficient map is continuous
by continuity on \(H_0\) and continuity of coordinates in the
finite extension.

Call the extension \(\varphi\). Applying it to \(U(e)=X'\)
gives \(U(\varphi(e))=U(e+Y)\) coefficientwise. The coefficients
of \(U\) are fixed, and in degree \(d\) terms from monomials
of degree \(k>d\) have at least \(k-d\) factors from \(e\),
so passage to limits is valid. Invert the translated tuple
formally to get \(\varphi(e)=e+Y\). Hence \(\varphi(Tv)=Tv+Y\).
Since \(A_1=H_0[e]\), the weighted norm at \(l\) is finite
for every \(\varphi(f)\). It is bounded by a constant times
\(|f|\) using a finite monomial basis and the continuity of
its coordinates. Apply this to all powers of \(f\) and use
multiplicativity of the weighted supremum to remove the
constant.

Here is the precise box calculation. In any field \(B\)
of characteristic \(p\) generated by at most \(j\) elements
over \(B^p\), suppose a formal map with identity constant
translates an integral \(j\)-tuple \(t\) by \(Y\) and is
contractive at \(0<l\le1\). For each \(q=p^a\), in an
expansion \(x=\sum_{I<q}t^I z_I^q\), its image modulo the
\(Y_i^q\) is \(\sum_{I<q}(t+Y)^I z_I^q\). Take the polynomial
representative of individual degrees below \(q\), then translate
back by \(-t\) in the polynomial ring. Its coefficients
are \(z_I^q\), with norms at most \(l^{-j(q-1)}|x|\), since
no coefficient grew on translation. Hence the box is independent
and gives a basis since \([B:B^q]\le q^j\) by iterating the
generating list. Apply this with \(t=Tv\) since
\([A_1:A_1^p]=[H_0:H_0^p]=p^j\), by computing the degree
over \(H_0^p\) twice.
This last argument works for any integral \(U\) over a
perfect coefficient field and an open tuple \(e\) separable
algebraic over the completed Gauss field satisfying
\(U(e)=X'\) with invertible derivative there. One may
translate \(e\) by any integral coefficient tuple in place of
\(iv\). Completeness of the perfect coefficient field may be
dispensed with by passing to its perfect completion, since this
leaves the completed Gauss field unchanged.
\end{proof}

Consider \(i_1,i_2:G\to\Omega\) agreeing on \(G_\infty\).
Their branches at the same \(X'\) agree on \(P,b_0\), since
\(\mathcal D\) has coefficients in \(G_\infty\) there. Say
that a branch pair witnesses the bound \(t\) if it agrees
on \(b\) and \(d_F(T_1,T_2)\le t\), using the matrix
distance of Definition~\ref{mx:controls}. Here the subscript
on the distance refers to the frame, regardless of the
field \(F\).

\begin{lemma}[A uniform gap]\leavevmode\ResultNode{A uniform gap}\label{mx:gap}\ignorespaces
Assume separation at \(c>1\) and the first estimate of
Definition~\ref{mx:controls}. Choose
\(1<c_2<e^{t_0}\), \(c_2^2\le c\). There are
\(l_0<1,\ 1\le c_1<c_2\) independent of the stage, such
that for \(l>l_0\) every linked witness at \(c_2\) witnesses
\(c_1\), with the same branches.
\end{lemma}
\begin{proof}
The two fields \(H_0(e_i)\) coincide. A conjugation of
\(e_1\) over \(H_0(e_2)\) gives another branch \(T'_1\)
above \(i_1\), since the whole extension is isometric over
the complete field. The new branch agrees with \(T_1\)
on \(b\), as both agree there with \(T_2\). Its two transitions
with \(T_1\) factor through \(T_2\), so have norm at most
\(c_2^2\). The pair is close by comparison through \(i_1\).
Separation gives \(T'_1=T_1\), hence \(e_1\) is fixed.
Separability gives inclusion, and interchanging the indices
gives equality.

Both box estimates of Lemma~\ref{mx:graph} therefore apply
in one complete field. Take
\[
         l_0=c_2^{-1/(2C_0(jq+1))},\qquad
                       c_1=l_0^{-C_0 j q}.
\]
The improvement estimate with \(\mu=-jq\log l_0\) gives
the result.
\end{proof}

\subsection{A polynomial counting the pairs}

We have to detect a pair of branches without choosing it
continuously. We give the finite test, including the
multiplicities, since it permits a uniform choice of radius.

Let \(N_1\) be a complete extension of \(G\), and \(D_1\)
a closed subfield containing \(G_\infty\) and a map
\(\alpha_1:C\to D_1\) uniformly within distance \(r<1\)
of \(\alpha_G\). A point \(\nu\) of
\(\Sigma_{D_1}(N_1)\) is given by two isometries of
\(N_1\) into a common complete algebraically closed
\(\Omega\) over \(D_1\), as in Lemma~\ref{eq:clopen}.
Write \(i_1,i_2\) for their restrictions. Choose the same
Gauss tuple for both. Every branch pair is linked, since
on \(\alpha_G(C)\) its displacement is at most
\(\max(r,r_G)<1\), and fixed entries are base entries.

\begin{proposition}[Finite tensor comparisons]\ResultNode{Finite tensor comparisons}\label{mx:poly}
For \(A_0>0\) the multiset of \(h^2\) numbers
\[
          w=\max\{d_F(T_1,T_2),A_0|T_1b-T_2b|\}
\]
depends only on \(\nu\). Its ordered values vary continuously.
At every bound the number of witnesses is intrinsic and the
locus of existence is closed. If the second estimate of
Definition~\ref{mx:controls} holds and the gap of
Lemma~\ref{mx:gap} holds with \(c_2\le c_R\), existence
at \(c_1\) is clopen. It is tested by a strict comparison
of two finite maxima of weighted tensor norms, with the
reverse strict comparison on the complement.
\end{proposition}
\begin{proof}
Use the algebra
\[
 (H_0\otimes_{F,\lambda_{i_1}}G)\otimes_{H_0}
                (H_0\otimes_{F,\lambda_{i_2}}G).
\]
Over \(H\) it is a product of \(h^2\) copies of \(H\),
one for each ordered branch pair, by separability. Form
in it the list \(d_a\) consisting of one, entries of both
transitions calculated from the two images of the matrix
and its inverse, and the differences of entries of \(b\).
Give indeterminates \(R_a\) weight one except those indexing
the differences, of weight \(A_0\). The determinant of
multiplication by
\[
              Y+\sum_a R_a d_a
\]
is a polynomial \(\sum_k p_k(R)Y^k\). For \(Y\) of weight
\(t>0\), its Gauss norm is
\[
                  \max_k \|p_k\|\,t^k
                      =\prod_{\text{pairs}}\max(t,w).
\]
This follows by splitting and Gauss multiplicativity.

Each \(\|p_k\|\) is continuous and intrinsic. Indeed compute
the determinant in the tensor product of the orthonormal
bases over \(F\). A multiplication matrix for \(f\in G\)
has entries in \(F\) bounded by \(|f|\). Each such entry
on either side is inserted through \(\mathcal D\) followed
by the corresponding tensor inclusion. Before evaluation
at \(X'\) the coefficients are therefore tensors over
\(D_1\), evaluated by \(\nu\), with weighted bounds at
\(\gamma^2\) uniform in \(\nu\). More explicitly put
\[
 R=\max(1,t,\|M_F\|\|M_F^{-1}\|, A_0|b|).
\]
The whole weighted determinant has coefficient bound
\(R^{h^2}\) at \(\gamma^2\). Thus truncation through degree
\(k_0\) in the displacement variables costs at most
\(R^{h^2}(l/\gamma^2)^{k_0+1}\). At each truncation the
Gauss test is a finite maximum of weighted tensor norms.
Uniform convergence proves the claim.

As a function of \(\log t\), the logarithm of this norm has
left and right slopes counting the scores strictly below
and at most \(t\), respectively. Away from the scores one
power of \(t\) strictly dominates and continues to do so in
a neighbourhood of \(\nu\). Taking tests on either side of
each ordered value proves continuity with multiplicities.
Let \(A_0\) increase through the positive integers. At a
fixed bound the decreasing counts tend to the exact witness
count, proving independence and closedness of existence.

Now set \(A_0=c_2/\epsilon_R\). Any score at most \(c_2\)
gives equality on \(b\) by the second estimate, hence score
at most \(c_1\) by the gap. At \(c_1<t<c_2\) existence
is therefore equivalent to
\[
                    \|p_0\|<\max_{k>0}\|p_k\|t^k .
\]
Indeed the constant coefficient has norm \(\prod w\), and
when every \(w>t\) it strictly dominates the other terms.
The constant has norm at least one, so truncating with the
displayed error strictly below one preserves the strict
comparison in both directions.
\end{proof}

\begin{remark}\ResultNode{Remark}\label{mx:limitbranches}
Realizations themselves pass to ultralimits. On bounded
families of elements of the targets use the ultrafilter
limit of norms and divide by the zero seminorm ideal.
This gives a field since each surviving class admits an
inverse by taking reciprocals where its norms exceed half
their positive limit, and zero elsewhere. The families
from the coefficient fields give an algebraically closed
subfield by choosing roots componentwise, using the monic
root bound to preserve boundedness. Embed the field in a
complete algebraically closed extension and close that
subfield there. The closure is still algebraically closed,
since a root of a monic polynomial of degree \(d\) over
it lies within \(|P(x)|^{1/d}\) of a root of each nearby
monic polynomial \(P\) evaluated at that root \(x\).
Finite sums give the limiting tensor values. Gauss norms
of polynomials pass to the limit, first for coefficient
families and then by density for the closure. Finally
the displacement, Taylor and inverse series identities pass
by truncation with uniform geometric tails of ratios
\(r_G\) and \(l/\gamma^2\). Thus the limiting branches
are actual branches. Their fixed separation keeps all
members of a full list distinct.
\end{remark}

\subsection{A margin on the ground}

\begin{proposition}[The finite bound after perturbation]\ResultNode{The finite bound after perturbation}\label{mx:test}
Assume the three estimates and separation at \(c>1\). Choose
\(c_2\le c_R\) satisfying Lemma~\ref{mx:gap} with
\(\rho c_2<1\). Choose \(l_0<l<\gamma^2<1\), stage \(n\)
as above and let
\[
         r''=\max(r_G,\rho c_1)<r<1 .
\]
For every \(N_1,D_1,\alpha_1\) as in
Proposition~\ref{mx:poly} with this \(r\) there is a finite
separable \(D_2/D_1\) inside \(N_1\) with the following
properties.
\begin{enumerate}
\item Any pair of embeddings agreeing on \(D_2\) has
displacement at most \(r''\) on \(\alpha_G(s^*)\).
\item Among any family of embeddings agreeing on \(D_1\)
with pairwise close restrictions to \(G\), there are at most
\([D_2:D_1]\) distinct restrictions to \(F\), and at most
\(h[D_2:D_1]\) to \(G\).
\end{enumerate}
\end{proposition}
\begin{proof}
The clopen locus in Proposition~\ref{mx:poly} contains the
diagonal by taking one branch twice. Lemma~\ref{eq:clopen}
gives \(D_2\) with the property that agreement there puts
a pair inside the locus. Use a realization after embedding
its target into a complete algebraically closed field. The
third estimate bounds displacement on the moving entries
between the witnessing branches by \(\rho c_1\). Return
from the branches to the original pair by the uniform bound
\(r_G\), proving the first assertion.

For any pair over \(D_1\) with close restrictions to \(G\),
a witness at any bound \(t\in[1,c]\) must have identical
branches. Indeed they are close by comparison through the
original embeddings, and both agree on \(P,b_0\). Use
separation. Equality implies the original embeddings differ
on \(F\) by at most \(l/\gamma\) relatively. Along
\(\sigma_n\) their displacement on \(v\) is therefore below
\(\gamma\). Its image by the first embedding's tuple \(h_n\)
is zero, since \(\sigma_n U_n=z\in G_\infty\). The inverse
estimate proves agreement on \(F\). Conversely, agreement on
\(F\) gives identical branch lists, since \(\mathcal D\)
on \(F\) has coefficients there. Thus there are exactly
\(h\) witnessed pairs in that case and none otherwise.

Partition the family by the at most \([D_2:D_1]\) embeddings
of \(D_2\) over the common embedding of \(D_1\). Each part
therefore determines a single embedding of \(F\), and there
are at most \(h\) extensions to \(G\).

The count needs only a clopen neighbourhood of the diagonal
on which some witness exists at a bound \(\le c\), using
that bound also in the displacement estimate. In particular
for any collection of close partners with a fixed reference
and witnesses against it at one common perturbation, the
same argument forces agreement on \(F\), giving at most
\(h\) partners. More generally a common branch suffices
by itself without separation since the inverse estimate
starts with identical branches. Even without a generic
tuple these last two observations apply to any tuple of
norm at most \(l\) by the proof of Lemma~\ref{mx:graph}.
\end{proof}

It remains to see why perturbing \(C\) cannot remove infinitely
many partners. The key is that the equations for the
perturbations have coefficients in the span of a trivially
valued field and finitely many scalars. An arbitrary bounded
analytic equation on the open disc would be inadequate here.

\begin{lemma}[Isolated zeros on the open disc]\ResultNode{Isolated zeros on the open disc}\label{mx:isolated}
Let \(\Omega\) be algebraically closed, complete and
nontrivially valued. Take a subfield \(k_0\) mapping
isomorphically onto its residue field. In \(a\) variables
let \(S_a\) consist of the scalar multiples over \(\Omega\)
of series
\[
            G(y,X),\quad G\in k_0[[Y,X]],\quad |y|<1
\]
using finitely many parameters in each series. This ring
is Noetherian and the simultaneous open zeros of any ideal
have only finitely many isolated points. More precisely these
points correspond to the maximal ideals minimal over the
given ideal.
\end{lemma}
\begin{proof}
Parameter substitution converges coefficientwise, uniformly
for the tail in parameter degree, by the bound \(|y|^d\)
in degree \(d\). Taking unions of finite parameter lists
proves the ring identities for the integral presentations.
These include all integral constants by writing each as a
representative plus a small parameter. Factoring out a
scalar of larger norm in a sum proves the ring property
for \(S_a\). The zero scalar case is immediate. Every
series converges on the open disc by boundedness of
its coefficients, with evaluation respecting sums and
products by convergence. For the integral presentations
the values have norm at most one and the map is
\(1\)-Lipschitz, by telescoping the differences of
monomials. Its reduction is \(G(0,X)\) with error in
every coefficient at most \(|y|\).

Write \(G=\sum_I g_I(Y)X^I\). By Noetherianity of
\(k_0[[Y]]\) \cite[Tag \stacks{0306}]{Stacks}, finitely many
\(g_{I_l}\) generate their common ideal. The coefficients in
these relations specialize to integral scalars. Thus a nonzero
\(G(y,X)\) has norm \(|\mu|\) for a largest
\(\mu=g_{I_l}(y)\). After division by \(\mu\) the relations
still give an integral presentation, by adjoining the finitely
many small parameters representing the ratios \(g_{I_l}(y)/\mu\)
after subtraction of residues. The resulting reduction is
nonzero, with uniform error below one. Since \(k_0\) is
infinite, a linear coordinate change over it makes that
reduction regular on the last axis, of some order \(d\).
Take the last column outside the zero set of its initial
homogeneous form. Both the change and its inverse preserve
integral presentations by formal substitution and preserve
the open disc.
Apply formal Weierstrass division
\cite[Theorem A.6(i), p.~58]{mxHR} before evaluating the
combined parameters of divisor and dividend. The formal
divisor is regular of order \(d\) in the last variable,
all other variables including the parameters set to zero.
After evaluation the remainder still has degree below \(d\)
with coefficients in \(S_{a-1}\). For integral input
the quotient and these coefficients are integral presentations.
Uniqueness follows even
after specialization. In a nonzero relation \(Qf=R\) with
normalized divisor and \(\deg_{X_a}R<d\), divide by a maximal
coefficient of \(Q\) and reduce. Formal division in
\(k_0[[X]]\) then contradicts nonzero reduction of \(Q\).
Consequently every nonzero principal quotient is finite
over a changed copy of \(S_{a-1}\), so induction from
\(S_0=\Omega\) proves Noetherianity.

For a maximal ideal, the same induction gives residue field
\(\Omega\), since its contraction under the finite map is
maximal and \(\Omega\) algebraically closed. In positive
dimension the zero ideal is not maximal since evaluation
at zero kills the variables. The images of the variables
must have norm below one, as \(X_i-c\) is invertible for
\(|c|\ge1\) by the formal geometric series in \(X_i/c\)
with integral parameter \(1/c\). Translation by an open tuple
preserves the ring, adjoining its entries as parameters.
The ideal at an open point is generated by the translated
variables by grouping the monomials after translation.
The same calculation on a subset of coordinates identifies
the quotient by their differences with the substitution
ring in the remaining variables, since the latter already
embeds using those variables.
This proves the identification of maximal ideals with points.
It also identifies the local quotients modulo each power
of a point ideal with the corresponding truncated polynomial
rings.

At an isolated zero, translate it to zero and restrict to a
small closed polydisc of nonzero radius in the value group
containing no other zero. The affinoid Nullstellensatz
\cite[\S3.2, Theorem 4, p.~44]{eqBosch} over the complete
algebraically closed field gives powers of each variable
in the extended ideal on this disc. Expand at zero and
truncate the relations in every degree. They put these powers
in the given ideal modulo every power of the maximal ideal
in the local ring of \(S_a\). Krull intersection
\cite[Tag \stacks{00IP}]{Stacks} puts them in the localized
ideal. The point ideal is therefore minimal over the given
ideal. All minimal primes over the given ideal form a finite
set \cite[Tag \stacks{00FR}]{Stacks}. Their zero sets cover
the original zero set, including the empty union for the
unit ideal. Conversely a maximal ideal
minimal over the given ideal is isolated, by choosing in each
other minimal prime one function nonvanishing at the point
and using continuity on the open disc.
\end{proof}

\begin{proposition}[Why finite parameters matter]\ResultNode{Why finite parameters matter}\label{gl:seriesrank}
With the same definition of \(S_a\) suppose only that
\(\Omega\) is complete, with a coefficient field \(k_0\)
and \(0<|t|<1\). For \(E=k_0[[t]]\),
\[
                S_a\subseteq S^{\rm Lip}_{0,a}(E,\Omega).
\]
For \(a>0\) and value group of infinite rational rank
the inclusion is strict, even on restricted series, and
\(S_a\) is incomplete for the coefficient supremum norm.
\end{proposition}
\begin{proof}
Use Bartenwerfer's construction as in Lipshitz
\cite[Definition 2.1.1, pp.~9--10]{glLip}. With no restricted
variables one takes formal power series over the completed
centre localizations of \(E[b_0,b_1,\ldots]\) for null
sequences in \(\Omega^\circ\), their direct limit and scalar
extension from \(\Omega^\circ\) to \(\Omega\).
The first nonzero term gives the norm on \(E\), so it is
a complete discrete valuation ring, as required also in
positive characteristic. Padding \(y\) by zeros gives a
single such coefficient ring containing every coefficient
of \(G(y,X)\) by truncation in \(Y\). This proves inclusion.

For a presentation with \(s\) parameters, every ratio of
nonzero coefficients lies in the closure of \(k_0(y)\),
which adds no values. Thus their values have rational rank
at most \(s\) by Kuhlmann \cite[Lemma 2.5, p.~5]{eqK},
since the base is trivially valued. Choose independent
logarithmic values \(v_n>n\), scaling each new one by a
nonzero integer, and \(|b_n|=\exp(-v_n)\). Then
\[
                   1+\sum_{n\ge1} b_n X_1^n
\]
belongs to Lipshitz's ring by the single null sequence,
but violates the rank bound. The truncations belong to
\(S_a\), using their small coefficients as parameters,
and converge in supremum norm. Any limit must have the
displayed coefficients. Replacing \(b_n\) by \(t^n\)
would lose the obstruction, since one parameter gives the
entire geometric series.
\end{proof}

\begin{proposition}[Dimension and growth on open curves]\ResultNode{Dimension and growth on open curves}\label{mx:boundarygrowth}
Every prime quotient \(D=S_a/\mathfrak q\) is finite over an
embedded \(S_d\) in linear forms over \(k_0\), with \(d=\dim D\).
Every open point of its zero set has local dimension \(d\).
Thus fewer than \(d\) additional equations cannot isolate it.

If \(d=1\) and two \(k_0\)-linear forms \(L,L'\) approach norm
one along the same points of this zero set, the ratios
\(\log|L'|/\log|L|\) eventually belong to a fixed finite set
of positive rationals.
\end{proposition}
\begin{proof}
The division argument for Lemma~\ref{mx:isolated} gives the
finite inclusion by contracting the prime and repeating until
the contraction vanishes. At any point, the first \(i\)
translated coordinates cut out a copy of \(S_{a-i}\), by
grouping monomials as before. Thus the point ideal has height
at least \(a\), hence exactly \(a\) by the height theorem
\cite[Tag \stacks{0BBZ}]{Stacks}. Its localization is regular
and factorial \cite[Tag \stacks{0AG0}]{Stacks}, so all the
rings \(S_i\) are normal. Integral extensions preserve
dimension, and going down applies to our finite inclusion of
domains with normal base
\cite[Tags \stacks{00OK}, \stacks{00H8}]{Stacks}. Apply it
to the chain under the contracted point to obtain the local
dimension claim. The height theorem and the characterization
of isolated points give the assertion about further equations.

For \(f\in D\), the monic minimal polynomial \(P\) over
\(\operatorname{Frac} S_d\) has coefficients in \(S_d\),
since all the conjugates are integral. Monic division identifies
\(S_d[f]\) with \(S_d[T]/(P)\). Every root of the polynomial
at any open base point therefore lifts to a point of \(D\)
by lying over \cite[Tag \stacks{00GQ}]{Stacks}. This also
approximates any value \(u\) by a lifted value within
\(|P_{\mathrm{specialized}}(u)|^{1/\deg P}\), by factorization.
The same estimate for any monic polynomial gives roots
approaching \(u\) under coefficientwise convergence in
fixed degree to a polynomial vanishing at \(u\).

Take \(d=1\), name the chosen parameter \(t\) and write
\(P(T)=\sum_{i=0}^n b_i(t)T^i\) for \(f=L\).
All specialized roots have norm below one, so
\(|b_i(t)|<1\) at every point for \(i<n\).
The supremum on the open disc equals the coefficient norm,
by testing on successively larger inner Gauss circles
and choosing residues avoiding the zeros of the reduced
polynomials there. These radii tend to one since \(\Omega\)
is algebraically closed and nontrivially valued. Thus each
\(b_i\) has integral presentation by the normalization in
Lemma~\ref{mx:isolated}. Integral coordinate scalings also
preserve such presentations, by writing each multiplier as a
representative plus a small parameter.

For \(x=L(z)\) above \(t\) this gives
\[
  |x|^n\le\max\bigl(|t|,\max_{i<n}|b_i(0)|\bigr),
\]
so \(|t|\to1\). Each nonleading coefficient with zero
reduction is uniformly bounded below norm one. Every
other one has norm \(|t|^{k_i}\) near the boundary, where
\(k_i>0\) is the first surviving degree. Indeed the finitely
many lower terms are uniformly small and the higher terms
have norm at most \(|t|^{k_i+1}\). Set \(k_n=0\). When
\(|x|,|t|\) approach one the monic term excludes all uniformly
small terms from the maximum. Two terms at indices \(i<j\)
must share that maximum, whence
\[
              |x|^{j-i}=|t|^{k_i-k_j},\qquad k_i>k_j.
\]
This calculation applies to any monic polynomial with
the indicated coefficient bounds. With \(K\) the maximum
of one and the surviving orders \(k_i\), it suffices to
require \(|x|,|t|>\gamma\), where \(\gamma<1\) has
\(\gamma^{\max(K,n)}\) larger than the finitely many
uniform reduction errors. The positive exponents above
are then bounded by \(n,K\) respectively.
Using the same \(t\) for \(L'\) proves the assertion.
\end{proof}

\begin{proposition}[Infinitely many partners survive]\ResultNode{Infinitely many partners survive}\label{mx:survive}
Let \(G_\infty\subseteq G\) be closed fields containing \(P\).
Suppose there are infinitely many distinct embeddings \(T\)
of \(G\) into a common field, each close to one embedding
\(\xi\) and agreeing with it on \(G_\infty\). Assume
\(\alpha_G(s^0)\subset G_\infty\). Adjoin to \(G\) a
Gauss tuple \(Y\) of radius \(r\in(0,1)\), indexed by
\(s^*\), and put
\[
 N_1=\overline{G(Y)},\qquad
 \alpha_1(f)=(\alpha_{G*}\mathcal T_C f)(Y),\qquad
 D_1=\overline{G_\infty\alpha_1(C)} .
\]
Here \(\mathcal T_C\) translates just the moving entries
of the \(p\)-basis of \(C\). Assume the first conclusion of
Proposition~\ref{mx:test} for a finite extension \(D_2/D_1\)
in \(N_1\), with \(r''<r\). After extending the target there
are infinitely many of the given embeddings which extend to
\(N_1\) with identical restriction to \(D_1\).
\end{proposition}
\begin{proof}
All Taylor coefficients of the trivially valued field are
integral under \(\alpha_G\). In particular \(\alpha_1\)
is uniformly within \(r\) of \(\alpha_G\). This perturbation
works for any \(r\in(0,1)\) and any subfield in place of
\(G_\infty\). Complete the rational field with the weighted
Gauss norm, so polynomial norms are the weighted coefficient
maxima and rational functions are dense. Evaluation converges
since the input coefficients are integral. It preserves the
fixed entries and adds exactly \(Y\) on the moving ones,
including when either list is empty.

Choose \(\pi\in P\)
with \(|\pi|=r\). Write \(e=\#s^*\). The residues of \(Y/\pi\)
are independent over \(\widetilde G\) and each is algebraic
over \(\widetilde{D_1}\). Indeed if one were transcendental,
it would remain so over the algebraic residue extension
\(\widetilde{D_2}\). That variable \(Y_b\) would be Gauss
of radius \(r\) over \(D_2\). Translation by \(\pi\) would
give an isometry over \(D_2\), extending to an automorphism
in a sufficiently large ambient field by Lemma~\ref{fr:large}.
It would move \(\alpha_G(s_b^*)=\alpha_1(s_b^*)-Y_b\) by
\(r\), contrary to the hypothesis.

It follows that there are \(e\) elements
\[
                 z_i=\sum_l a_{il}\alpha_1(f_l),\qquad
                 a_{il}\in G_\infty,\ f_l\in C,
\]
integral with residues algebraically independent over
\(\widetilde G\). In fact residues of norm-one elements
of this form generate \(\widetilde{D_1}\) as a field, since
fractions are dense and one can scale the numerator and
denominator together by an element of \(P\). After adjoining
\(\widetilde G\) this field has transcendence degree at least
\(e\) by the preceding paragraph.
This residue argument only needs automorphism fixing
over the finite extension in every complete algebraically
closed overfield, since the contradiction uses the identity
and a single translation fixing that extension. One may
require the \(a_{il}\) in any subring of \(G_\infty\)
with dense fraction field, containing a subfield realizing
all real norms. The same density and simultaneous scaling
of numerator and denominator work there. If a scale of
norm \(r\) was given only in \(G\), take a second such
scale in this subfield for the translation over \(D_2\).
The two normalized residue tuples differ by a nonzero
scalar over \(\widetilde G\), sufficient for the same
transcendence degree count.

In an algebraically closed complete common overfield
\(\Omega\) choose a tuple \(y\) of \(e\) Gauss units over
the original target. For any \(T\), consider the functions
\[
         Q_{T,i}(V)=\sum_l \xi(a_{il})
                    ((T\alpha_G)_*\mathcal T_C f_l)(\xi(\pi)V).
\]
These are restricted and integral. Indeed before applying
\(T\) to the coefficients their norms are precisely those
of \(z_i\) by Gauss evaluation at \(Y/\pi\). Their reductions
are algebraically independent polynomials over
\(\widetilde{\xi(G)}\) by independence of the residues of
the \(z_i\). These polynomials have the same coefficients
for every \(T\), since \(T\) and \(\xi\) are close on \(G\).

The equations \(Q_T(V)=y\) have a finite nonempty set of
solutions in the closed unit polydisc over \(\Omega\).
More generally take any coefficient list in \(G\) giving
the independent unit residues above, using \(T(a_{il})\)
in the formula and \(T(\pi)\) as scale. It suffices that
\(T\) and \(\xi\) agree on leading terms and \(y\) be
residually generic over \(\xi(G)\), hence over \(T(G)\).
For nonemptiness take a fresh tuple \(V'\) of Gauss units
over the closed field of coefficients \(T(G)\). Then \(Q_T(V')\)
is Gauss over it by algebraic independence on reduction,
which persists over residue extensions by scalar extension
of the injective polynomial substitution. The isometry
sending \(Q_T(V')\) to \(y\) extends in a large overfield
by Lemma~\ref{fr:large}. This gives a solution there.
To see that all such solutions descend and are finite,
over the smaller residue field the \(e\) independent
polynomials in \(e\) variables have algebraic generic
fibre. Explicitly, localizing the polynomial ring at all
nonzero polynomials in these \(e\) functions gives a
finitely generated algebraic domain over their rational
function field, hence a finite field extension. Since
\(\bar y\) is algebraically independent, after scalar
extension to \(\widetilde\Omega\) the quotient by the
reduced equations is finite dimensional. Each coordinate
therefore satisfies a monic one-variable polynomial.
Lift its expression in the reduced ideal. The Tate ideal
contains for each coordinate a series differing from a monic
integral polynomial in that coordinate by norm below one.
Divide by the separate monic polynomials and correct the
errors by geometric iteration as in
Theorem~\ref{gl:bounded}. This gives a finite-dimensional
Tate quotient. Each coordinate of every solution is
algebraic over \(\Omega\), proving the assertion.

Put \(d_T=T\alpha_G(s^*)-\xi\alpha_G(s^*)\). The single system
\[
             \sum_l\xi(a_{il})
                 ((\xi\alpha_G)_*\mathcal T_C f_l)(Z)=y_i
\]
has a finite nonempty set of solutions in each ball
\(|Z-d_T|\le r\). Indeed substitute \(Z=d_T+\xi(\pi)V\).
The two coefficient maps on \(C\) agree on the basis
and are uniformly close by the larger of \(r\) and the
relative bound of \(T,\xi\), so agree everywhere by the box
argument. This gives the preceding equations. Every solution
in such a ball is isolated in the open disc.

Choose a coefficient field of \(\Omega\) containing
\(\xi\alpha_G(C)\). Such a field is obtained by extending this
trivially valued subfield maximally. Lifting a transcendental
residue would preserve triviality. The maximal field is
algebraically closed since algebraic extensions preserve
triviality, so exhausts the residues. The single system
now belongs to the ring of Lemma~\ref{mx:isolated}. Finitely
many isolated points account for infinitely many balls.
Consequently infinitely many of the \(d_T\) lie in one
ball of radius \(r\). Choose \(d_*\) among them. Take a
fresh Gauss tuple \(Y'\) of radius \(r\) over \(\Omega\)
and extend each corresponding \(T\) by
\[
                          Y\longmapsto Y'+d_*-d_T .
\]
Translation by a tuple of norm at most \(r\) preserves the
Gauss norm by contractivity in both directions. These are
therefore isometries, agreeing on the perturbed anchor
basis, hence throughout \(\alpha_1(C)\) by the same uniform
box argument. They agree on \(D_1\) by continuity. If \(e=0\)
the last argument applies directly without adjoining variables.
\end{proof}

\subsection{Finiteness and return to the invariant level}

\begin{theorem}[Finite fibre criterion]\ResultNode{Finite fibre criterion}\label{mx:finitecriterion}
For a bounded base tuple \(b_0\) with nonsingular Jacobian
at zero, the three estimates of Definition~\ref{mx:controls}
and separation at one exclude any infinite sequence of
nested factorizations as in Proposition~\ref{mx:lattice}
by towers of successively positive additional lengths.
In particular if \(b_0\) is homogeneous, the open fibre
of its value at zero is finite.
\end{theorem}
\begin{proof}
By Lemma~\ref{mx:sep} fix a separation bound \(c>1\).
Given such a sequence take its intersection field, first
choosing \(c_2,l_0,c_1\) by Lemma~\ref{mx:gap}, then
\(l,\gamma,n,r\) by Proposition~\ref{mx:test}. The
perturbation of Proposition~\ref{mx:survive} satisfies
all the conditions of that finite test. Its first
conclusion gives the required bound strictly below \(r\).
The infinite family of embeddings after
Proposition~\ref{mx:towerfield} therefore has infinitely
many members extending over the same copy of \(D_1\).
These restrictions to \(G\) are pairwise close, contradicting
the second conclusion of Proposition~\ref{mx:test}.
The first-break construction in \ref{gl:breaks} would supply
just such a sequence if the homogeneous tuple had infinite
fibre.
\end{proof}

\begin{theorem}[Finitely many points over the original base values]\ResultNode{Finitely many points over the original base values}
\label{mx:pairs}
In the invariant case at the beginning of this section,
let the enlarged normal flag have wound reduced relation
space at a finite degree sufficient to generate its reduced
ideal. Then
\[
             \{a\in D_j(P):\beta(a)=\beta(0)\}
                         \quad\text{is finite}.
\]
The same points suffice over every complete extension.
\end{theorem}
\begin{proof}
Apply the criterion to \(b_0=\beta'\). The tuple is homogeneous.
Indeed \(\beta\) is homogeneous by Theorem~\ref{mx:triangle}
and Proposition~\ref{eq:homog}. A change of centre for
\(\beta\) transports blocks, hence carries fibres of the
transported \(w\) to the corresponding fibres after
coefficient isometry, by Theorem~\ref{eq:transported}.
The descent argument of Proposition~\ref{eq:homdesc}
applies verbatim since it uses only constancy on tower
fibres and descent of bounded series. In particular the
Jacobian is nonsingular by the chain rule.

Write \(\Psi:J\to G\) for \(\theta\) followed by the Gauss
embedding. This is an isometry by the constant term and
coefficient bounds. Use the data
\[
   M_F=\Psi(A_F),\qquad b=\Psi(a),\qquad
   \alpha_G=\Psi\alpha,\qquad \Psi(u)=u+v .
\]
The diagonal of \(A_F\) belongs to \(P_0^\times\), fixed by
\(\theta\) since that field is perfect. The fixed anchor
coordinates are entries of \(\eta t_b\), hence give entries
of \(b_0\). For a pair \(S,T\) agreeing on \(P,b_0\), write
\(S_1=S\Psi,\ S_2=T\Psi\), \(A_i=S_i(A_F)\). These
isometries agree on \(\eta t_b\), and linkage restricts to
the requisite linkage on \(\alpha(C)\).

Theorems~\ref{eq:rigid} and \ref{eq:window} apply with the
present \(t_b\) in place of the terminal prefix. To check
this generality, in the proof of local agreement one uses
a basis \(u\) of \(J\) and the independence of the box on
\(u,\eta(y)\) for the complementary polynomials. The latter
is exactly the independence from Theorem~\ref{eq:flag},
which persists after Theorem~\ref{eq:normal}. The distinguished
entries become constants modulo the specified ideal and
the remaining scalar coefficients expand over \(u\).
This requires no equality between \(u\) and a rescaling of
the distinguished entries. The rest of that proof uses the
coefficient map with its weighted bounds, the exact kernel
and orthonormality. The proof of the matrix estimate uses
only these properties, the orthonormal basis of \(J\) and
woundness. In particular the terminal pair-field argument
is unnecessary here.

Local agreement gives the second estimate of
Definition~\ref{mx:controls} because every distinguished row
is \(\eta(t_i)e_0\). For the first estimate use \(q=p\).
A coefficient test for \(Sv\) also holds for \(S_1u\),
since \(Su\) in this formula comes from the perfect constant
field \(P\) and has integral \(p\)-th roots. Translation
in the box acts on the coefficient arrays by an integral
binomial matrix with integral inverse. Theorem~\ref{eq:window}
therefore gives the stated improvement, using just this one
direction of the coefficient test. For each moving entry
write its generator row as \(q_i\), either a coordinate row
or a row of \(a\). Then
\[
  w_i=(q_i-\alpha(s_i^*)e_0)A_F^{-1},\qquad |w_i|\le\rho
\]
by evaluating on \(x\) and using orthonormality. Under
agreement on \(b\),
\[
  (S_2\alpha(s_i^*)-S_1\alpha(s_i^*))e_0
                         =S_1(w_i) A_1 A_2^{-1}-S_2(w_i),
\]
since \(e_0 A_2^{-1}=e_0\). This gives the third estimate.

It remains to check separation at one. Suppose the pair is
close and agrees on \(b\), with both transitions integral.
Embed the target into a large field with residue cardinal
exceeding \(\max(\aleph_0,\#J)\), using the common embedding
of \(P\). By Lemma~\ref{fr:large} compose both maps with
one automorphism so that \(S_1\) becomes the original inclusion
of \(J\). The other restriction becomes a close isometry
\(\phi:J\to Q\), hence \(\phi=\operatorname{ev}_e\theta\)
for its open displacement \(e\) on \(u\). The two agreements
and the matrix bound are exactly those of
Proposition~\ref{mx:fixed}. We get \(e=0\), so \(S_1u=S_2u\)
also before composition. The identity \(\Psi(u)=u+v\) and
agreement on constants give \(Sv=Tv\), hence \(S=T\) by
closeness. This verifies separation and completes the
application of Theorem~\ref{mx:finitecriterion}.

Finally \(\beta=\beta'(w)\), with \(p^r\) points in every
open fibre of \(w\) by Theorem~\ref{eq:astower}. This proves
the assertion over \(P\). Any additional point over an
extension lies on an inner closed disc, so would already
belong to \(P\) by Lemma~\ref{mx:roots}, scaling the variables
by an inner radius containing the point and using the
nonvanishing Jacobian.
\end{proof}
\subsection{Removing all ambiguity in the base values}
\begin{corollary}[The flat level with a wound frame]\ResultNode{The flat level with a wound frame}\label{eq:flatlevel}
Suppose the polynomial family does not exist and \(j\) is
the smallest admissible level. There is an admissible model
at \(j>s\) with a tower separating equality of base values.
For its Taylor model and the transported tower the coefficient
and fibre conditions of \S\ref{eq:building} hold. Its algebra
has a normal flag with wound relation space. The tuple
\(\theta\eta(t_b)\) on the quotient is injective on open
points after every complete extension.
\end{corollary}
\begin{proof}
Start with a model at \(j\). By Theorem~\ref{eq:completelevel}
we have \(j>s\) and the deck group is finite with all the
properties of Theorem~\ref{mx:deck}. Corollary~\ref{gl:invbase}
therefore supplies a tower separating the blocks. Apply
Theorem~\ref{eq:completelevel} to this invariant quotient and
choose a flag by Theorem~\ref{eq:flag}, made normal by
Theorem~\ref{eq:normal}. Its relation space at the enlarged
generating degree is wound. Theorem~\ref{mx:pairs} gives
finiteness of \(F(\beta)\) for the returned model on \(M\).

That model is still admissible. The vertical independence
and the bound \eqref{eq:tailtest} are preserved under aligning
the two embeddings and applying a triangular change of
coordinates by Theorems~\ref{mx:triangle} and
\ref{mx:fullclosed}. Its base tuple is homogeneous. Apply
Theorem~\ref{eq:flattower} and repeat the construction with
the new tower for the flat relation. Again every required
flag is wound. The transported tower separates by
Theorem~\ref{eq:transported}. Since it is surjective on
open points over any large extension,
\(\beta=\theta\eta(t_b)(w)\) forces injectivity of the
outer tuple there. Embedding any complete extension in a
large one proves the last assertion.
\end{proof}
\clearpage
\section{Releasing one base coordinate}\label{eq:axis}

Take the flat level of Corollary~\ref{eq:flatlevel}, now
numbered \(\ell=j+1\) with \(s\le j<n\), and put \(m=n-j\).
We keep \(t_1,\ldots,t_j\) fixed and let \(t_\ell\) move.
There are two things to prove for the enlarged vertical disc.
Its \(m\) independent reduced series must be visible in the
span of field elements, and all ground entries no longer
fixed must move by a uniformly small amount. The latter
includes \(t_\ell\) itself when \(\ell\le s+e\).

Use \(\Phi\) for the returned model on \(M\) over \(P\),
\(K^{p^b}\subset M\), and \(\eta\) for its centre.
Write \(B=k(t_1,\ldots,t_j)\), \(L=\eta K\). Denote
the old total Taylor field by \(N_0\), its orthonormal
basis by \(\varepsilon\), its Taylor map by \(\tau_0\).
The coefficient field \(J\) has orthonormal basis \(u\)
and Taylor map \(\theta\). Thus
\[
 \begin{gathered}
   a=\eta(t_1,\ldots,t_\ell),\qquad
   \gamma=\theta(a),\qquad \beta=\Phi(t_1,\ldots,t_\ell)=\gamma(w),\\
   S=\tau_0(u)-u,\qquad S=w(c_1,\ldots,c_\ell),
     \qquad (\tau_0\eta)|_M=\Phi(c).
 \end{gathered}
\]
Here \(w\) is a tower, \(c\) radicial and \(\gamma\)
injective on open points after extension. Since \(\beta\)
has nonsingular linear part, so does \(\gamma\). Thus \(a\)
is a \(p\)-basis of \(J\). Indeed successive adjunctions
over \(J^p\) have degree \(p\), since a redundant entry
would give a dependence of differentials.

\subsection{A maximal line on the quotient}

\begin{proposition}[The two possibilities for the line]\ResultNode{The two possibilities for the line}\label{eq:flow}
There is an additive iterative expansion
\(\psi:J\to B_1(J)\) at the identity, with
\(\|\psi(h)\|=|h|\) and
\[
                    \psi(a)=a+\lambda T e_\ell
                            \qquad(\lambda\in P_0^\times).
\]
For each \(r>1\), some positive coefficient of \(\psi(u)\)
has norm greater than \(r^{-d}\) in its degree \(d\).
These conditions determine \(|\lambda|\), and the expansions
differ only by unit rescaling of time. Call the line
\emph{visible} if some positive coefficient of \(\psi(u)\)
has norm one, \emph{invisible} otherwise.
\end{proposition}
\begin{proof}
Solve \(\gamma(z(H))=a+He_\ell\) with \(z(0)=0\).
If \(C,D\ge1\) bound the inverse linear matrix and
the coefficients of \(\gamma\), respectively, the degree
\(h>0\) part has norm at most \(C^h(CD)^{h-1}\).
Indeed every nonlinear term uses at least two positive
degrees summing to \(h\), and its prefactor costs \(CD\).
Thus \(0<L_0=\sup_h|z_h|^{1/h}<\infty\) by the linear term.
Take \(|\lambda|=L_0^{-1}\), possible in \(P_0\), and set
\[
               U(T)=z(\lambda T),\qquad
               \psi(f)=\theta(f)(U(T)).
\]
This is contractive with the required values on \(a\).
Applying the expansion again to the coefficients is
translation by the sum of the two times, by uniqueness on
\(a\) and perfection of \(P_0\). This is the additive
iterativity of \cite[Definitions 2.1--2.2]{eqHK}.
Conversely any such expansion is determined on \(u\) by
formal inversion of \(\gamma-a\), so maximality is exactly
\(|\lambda|L_0=1\). Visibility means that the supremum is
attained.
\end{proof}

There is an integral tuple \(\phi(T,X)\) satisfying
\[
 \theta(f)(\phi(T,X))=\sum_{h\ge0}\theta([T^h]\psi(f))(X)T^h,
 \qquad
 \gamma(\phi(T,X))=\gamma(X)+\lambda T e_\ell .
\]
In fact define \(\phi\) by the first equation on \(u\),
subtracting \(u\) from its right side. It then holds everywhere
by basis uniqueness. We have \(\phi(T,0)=U(T)\),
\(\phi(0,X)=X\), and the additive composition law follows by
cancelling the formally invertible tuple \(\gamma-a\).

\subsection{When the line survives reduction}

In this subsection a bar means coefficientwise reduction,
also on bounded series of norm one without a coefficient
of norm one. The problem is to straighten the other
\(\ell-1\) entries of \(\beta\) on the original disc.
The line lives only on the quotient. We use its order of
contact after applying the finite free norm, so we never
need to choose a branch of its inverse image.

Let \(A=B_\ell(P)\), and let \(D_h\) be the coefficient
of time degree \(h\) under translation in coordinate
\(\beta_\ell\), fixing the others. This is defined formally
by solving
\[
              \beta(X+Z)=\beta(X)+T e_\ell,\qquad Z|_{T=0}=0.
\]
The coefficients in \(T\) are bounded series in \(X\):
the inverse Jacobian has bounded entries since the determinant
has dominant nonzero constant. Solving a degree at a time
uses that matrix and finitely many Hasse derivatives of
bounded series, themselves bounded. The resulting operators
are iterative by uniqueness, preserve boundedness and lower
the \(X\)-adic order by at most \(h\). The corresponding
operators in \(\gamma\) are compatible through \(w\), by the
same formal inverse on the quotient. The determinant bound
for \(\gamma\) follows from the chain rule, multiplicativity
and isometry of tower substitution. Put
\[
           A_N=\{f\in A:D_h f=0\ (0<h<p^N)\}.
\]

\begin{lemma}[Contact after the norm]\ResultNode{Contact after the norm}\label{eq:contact}
If the line is visible, there is an order \(\nu\) on
\(A^\circ\) additive on products and at least the minimum
on sums. It is zero exactly at unit constant terms and is
infinite on elements with zero coefficientwise reduction.
At least one variable has finite order. On \(A_N^\circ\)
every finite order is divisible by \(p^N\).
\end{lemma}
\begin{proof}
On reduction, each elementary step of \(w\) simply raises
one variable to power \(p\). Thus substitution by \(\bar w\)
is injective, and its image contains every \(d\)-th power
for \(d=p^{\operatorname{length}(w)}\). For integral \(f\)
define \(G_f\) by \(G_f(\bar w)=\bar f^{\,d}\). It is
the reduction of the norm \(F\) of \(f\) in \(A\) over
\(A(w)\), expressed in the quotient variables. Indeed the
multiplication matrix in the orthonormal basis is integral.
By Theorem~\ref{eq:astower}, \(f^d\) differs by norm below
one from a scalar \(g(w)\) whose reduction is \(G_f(\bar w)\).
Taking determinants gives \(\bar F^{\,d}=G_f^d\) and hence
\(\bar F=G_f\).

Use the ordinary order of \(G_f(\bar U)\) in \(T\), with
value \(\infty\) on zero. The map is a ring map by
injectivity of substitution by \(\bar w\). The constant
test follows since both tuples are centred. At least one
\(w_l\) has finite order since its image is \(\bar U_l^d\).
Writing \(w_l\) as a finite sum of variables times integral
series proves the assertion for an original variable.

Suppose \(f\in A_N^\circ\), \(q=p^N\). Modulo \(T^q\)
the translation carries the module basis to another basis
since its constant change is the identity. It fixes \(f\).
Thus the multiplication matrix, translated entrywise in
the quotient coordinates, is conjugate to the original one.
The determinant is unchanged. Its first \(q-1\) positive
translation coefficients vanish. Iterativity then kills
every degree \(cq+r\), \(0<r<q\), since
\(\binom{cq+r}{r}=1\) in the field. Evaluating at zero
with time \(\lambda T\) gives \(F(U)\). It has only degrees
divisible by \(q\), as does its reduction.
\end{proof}

\begin{theorem}[An invariant system of coordinates]\ResultNode{An invariant system of coordinates}\label{eq:visiblekernel}
If the line is visible, for some \(N\) there is a centred
integral tuple \(z=(y,h)\) with \(A_N=A(z)\).
Every \(\beta_i\) with \(i\le j\) belongs to \(A(y)\),
where here \(A(y)\) denotes bounded series in the \(j\)
indicated variables. Substitution by \(z\) is isometric
and injective on coefficientwise reductions.
\end{theorem}
\begin{proof}
For \(q=p^N\), \(D_q\) on \(A_N\) is a derivation into
\(A_N\) with \(D_q^p=0\) and kernel \(A_{N+1}\).
Indeed all degrees not divisible by \(q\) vanish there,
as in Lemma~\ref{eq:contact}, and
\(D_q^a=a!D_{aq}\) for \(a<p\) by the binomial law.
It is nonzero on \(\beta_\ell^q\). These are the truncated
additive operations of \cite[Lemma 3.2]{eqHK}.

Start with the original variables for \(A_0\). Suppose
centred integral coordinates \(z_l\) identify the integral
series algebra with \(A_N^\circ\), isometrically and
injectively on reduction. The maximum of
\(|(D_q z_l)(0)|\) bounds \(|(D_q f)(0)|\) for all
\(f\in A_N^\circ\), by the derivation rule and continuity
in the formal topology. It bounds \(\|D_q f\|\) as well.
For each open \(a\), use the homogeneity of \(\beta\)
in \S\ref{eq:twoquotients}. The transform
\(g_{a*}^{-1}(f\circ U_a)\) is integral in the same kernel
and its \(D_q\) at zero is \(g_a^{-1}((D_q f)(a))\).
This follows by conjugating the formal translation equation.
For each fixed coefficient, translation by an open constant
commutes with this calculation by convergence on inner radii.
Now take the supremum over \(a\).

Choose a maximizing coordinate \(x\), set
\(d_N=(D_q x)(0)\ne0\) and \(\delta=D_q/d_N\).
We need a slice of integral norm in this ring. Put
\[
   v=\delta^{p-1}(x^{p-1}),\qquad
   h_N=\delta^{p-2}(x^{p-1})/v .
\]
The integral \(v\) is killed by \(\delta\) and has constant
\((p-1)!\), since to survive at zero every factor must be
differentiated. Its inverse is integral. Thus
\(\delta h_N=1\), and similarly the linear part of \(h_N\)
in the old coordinates is \(x\). Use Okuda's projection
\cite[Theorem 2.3(1) and Proposition 2.4]{eqOk} on the other
coordinates,
\[
                  y_l=\sum_{r=0}^{p-1}
                         \frac{(-h_N)^r}{r!}\delta^r z_l.
\]
Only the finite projection identity is needed here.
Differentiating telescopes since \(\delta^p=0\). The linear
parts subtract multiples of \(x\) from the remaining entries,
so this is an integral automorphism. The derivation now
differentiates in \(h_N\), and \(h_N^p,y\) give coordinates
at the next level, preserving both norm and reduction tests.

Let \(n_N\) be the least order of these level \(N\) coordinates
before taking the power. It is the least order on integral
elements of \(A_N\) with nonunit constant, by factoring off
the coordinates after subtracting the constant. It is positive
and finite since an original variable of finite order has
\(q\)-th power in \(A_N\). Hence the integers \(n_N/q\)
are positive and nonincreasing, by taking \(p\)-th powers.
Fix \(N\) from which they are constant. Then \(h_N\) has
order \(n_N\), since the remaining entries belong to
\(A_{N+1}\). Expand
\[
          h_N^p=\sum_{a=0}^{p-1} b_a h_{N+1}^a,
                       \qquad b_a\in A_{N+2}^\circ .
\]
The constant of \(b_0\) is zero, so this term has order at
least \(n_{N+2}>pn_N\). The terms \(a\ge2\) also have
larger order. Hence \(b_1(0)\) is a unit. Applying
\(D_{pq}\) at zero yields \(d_N^p=b_1(0)d_{N+1}\).
Consequently \(h_N^{p^r}\) is a slice at every later level
for \(D_{p^rq}/d_N^{p^r}\), which still preserves integrality.

Keep \(h=h_N\). Project each transverse coordinate successively
using these slices. At stage \(r\) the change is divisible
by \(h^{p^r}\), so the coordinates converge formally to
integral series killed by every positive derivative. They
still give coordinates with \(h\), since their transverse
linear parts have not changed. A bounded series killed by
all \(D_a\), \(a>0\), is independent of \(h\). In fact \(D_q\)
forces all its exponents of \(h\) to be divisible by \(p\),
then \(D_{pq}\) does the same for \(h^p\), and so on.
This applies to every \(\beta_i\) except \(\beta_\ell\).
\end{proof}

\begin{theorem}[The lower model for a visible line]\ResultNode{The lower model for a visible line}\label{eq:visiblemodel}
For a visible line the same \(K,\eta,t\) admit a model
at level \(j\). To make it admissible it suffices to have
a universal vertical system \(\Psi\) on \(K\) fixing \(B\)
whose span contains \(m\) integral series independent after
coefficient reduction and for which
\[
          \|\Psi(t_i)-a_i\|\le\rho<1\quad (j<i\le s+e),
\]
where \(a_i=\eta(t_i)\) also for the remaining indices.
These two tests may be made over a common larger field.
\end{theorem}
\begin{proof}
Take \(q=p^N,z=(y,h)\) from Theorem~\ref{eq:visiblekernel}.
Put \(M'=B(M^q)\), containing \(K^{p^b q}\). In the old
base and vertical variables use \(C=(z(X),V^q)\).
Substitution by \(C\) is isometric by grouping vertical
coefficients. It has bounded preimages for the retained
\(\Phi(t_i)\), \(i\le j\), using \(y\) alone. It also has
bounded preimages for \(\Phi(M)^q\), since the base
coefficients are \(q\)-th powers and hence in \(A_N\).
These preimages have a common bound for each series by
isometry. The property is stable under field operations.
For inversion, a lifted nonzero element has constant of
norm equal to its series norm, so its reciprocal is bounded.
This defines a contracting expansion \(\Phi'\) of \(M'\)
with \(\Phi'(C)=\Phi|_{M'}\).

The field \(M'\) is thick by Proposition~\ref{eq:thick}.
Indeed its completion contains \(\widehat K^{p^b q}\)
and is contained in \(\widehat K\), hence has the same
\(p\)-degree by finite extension, just as \(M'\) does
inside \(K\). Take a virtual system \(\Phi_0\) there by
Theorem~\ref{gl:boxexact}. Write \([q]f(X)=f(X^q)\).
The map \(x\mapsto([q]\Phi_0(x^q))^{1/q}\) on \(M\) is
contracting, and factors as \(\Phi(\tau)\) by universality.
We claim \(C(\tau)=[q]\rho'\) for an integral centred tuple.
For the old vertical entries this is immediate. Expand
each base coordinate of \(z\) formally in \(\beta-a\).
The exponent of its last argument is divisible by \(q\)
because the lower derivatives vanish. After substitution
by \(\tau\) each earlier argument is
\([q](\Phi_0(t_i)-a_i)\), and the last argument occurs
only through its \(q\)-th power. This proves the formal
claim. Integrality is read from the composite itself,
independently of the norms of the inverse of \(\beta-a\).

Restrict to \(M'\) and cancel \([q]\) to get
\(\Phi_0=\Phi'(\rho')\). The reverse comparison is integral
by universality of \(\Phi_0\). Testing the composite on a
basis gives the identity by formal inversion, so both tuples
are integral automorphisms. Thus \(\Phi'\) is virtual.
For admissibility apply Proposition~\ref{mx:radial} to
this model. The vertical span test descends from \(\Psi\),
and the displacement of \(t_i^{p^b q}\) on the new
vertical disc is at most \(\rho^{p^b q}\) by isometry of
the radicial substitution.
\end{proof}

\subsection{How far the last entry can move}

We next construct the larger vertical system needed in
Theorem~\ref{eq:visiblemodel}. The first issue is that
integrality of a displacement after division by \(\lambda\)
does not follow from contractivity alone.

\begin{lemma}[Continuation of a bounded line]\ResultNode{Continuation of a bounded line}\label{eq:continuation}
Over an algebraically closed complete extension suppose
\(\gamma\) is bounded, injective on the open disc with
invertible derivative at zero. Suppose centred restricted
series \(x,f\) in one variable satisfy
\[
     \gamma(x)=\gamma(0)+\lambda e_\ell f,\qquad
     \|x\|\le r_0<1,\quad R=\|f\|>0.
\]
For the centred formal solution \(U\) to this equation with
\(f=T\) one has \(\max_h |U_h|R^h=\|x\|\). Given
\(r_0<r_1<1\) there is \(R'>R\) with
\(|U_h|(R')^h\le r_1\) and \(|U_h|(R')^h\to0\).
\end{lemma}
\begin{proof}
Divide \(f\) by its last maximal coefficient \(c\) of
degree \(d\), and write \(F=f/c\). Every restricted series
has a unique expansion \(\sum_{a<d}T^a H_a(F)\) with the
maximum norm on the restricted \(H_a\). Indeed for the monic
truncation of \(F\) this follows on polynomials by its
distinct leading degrees \(a+dh\), and then by completion.
Restoring the tail changes the operator by norm below one.
Modulo \(F^n\) we thus have the basis \(T^a F^h\),
\(a<d,h<n\). At each residue field of this finite algebra,
\(T\) has absolute value at most one since \(T-z\) is a
unit for \(|z|>1\). Each character is continuous by finite
dimension. Thus \(x\) specializes to an open point over
\(\gamma(0)\), hence to zero. Its coordinates are nilpotent
in this quotient. Formal inversion gives
\[
                 x\equiv\sum_{h<n}U_h c^h F^h\pmod{F^n}.
\]
Comparing coordinates for every \(n\) proves
\(x=h(F)\) with \(h(Y)=U(cY)\) restricted of norm \(\|x\|\).
This works also when \(f\) is inseparable.

We give the continuation argument allowing zeros of the
Jacobian along the lifted disc. Write \(\mathcal A_r\)
for the one-variable Tate algebra of radius \(r\ge1\).
By Weierstrass preparation
\cite[\S2.2, Corollary 9]{eqBosch}, write
\(\det D\gamma(h)=\mu D(1+\epsilon)\), with
\(\mu\ne0\), \(D\) monic integral and \(\|\epsilon\|_1<1\).
The determinant is nonzero at zero. Exact division by \(D\)
or \(D^2\) at radius one preserves overconvergence.
Indeed polynomial division by either has bounded quotient
and remainder operators at every radius \(r\ge1\), by
successively removing highest terms. Complete and compare
at radius one, where the given exact quotient has remainder
zero by polynomial approximation.

Take \(C\ge1\) bounding \(\gamma\), and \(0<\delta<r_1\)
with \(C^\ell\delta<|\mu|\). Approximating the quotient
of \(h\) on division by \(D^2\) while retaining the remainder
gives polynomial \(P_1\) arbitrarily near \(h\) modulo this
congruence. Take \(\|P_1-h\|_1<\delta\) sufficiently small
that
\[
 \begin{gathered}
    \det D\gamma(P_1)=D v,\qquad
    \gamma(P_1)-\gamma(0)-\lambda e_\ell cY=D^2 b_1,\\
    \|v/\mu-1\|_1<1,\qquad C^{\ell-1}\|b_1\|_1<|\mu|\delta.
 \end{gathered}
\]
Congruence follows by telescoping on a strictly smaller
disc and closedness of \((D^2)\) by multiplicativity.
The exact divisions preserve unit norms and give
overconvergent quotients since \(\|P_1\|_r<r_1\) for some
\(r>1\). Take \(r\) close enough to one to retain both strict
bounds there, with \(\|D\|_r\delta<r_1\). This is possible
by truncation of overconvergent series.

Taylor expansion at \(P_1\) in \(D z\) has nonlinear part
\(D^2 N(z)\) with Lipschitz constant for \(N\) at most
\(C\delta\) on \(\|z\|_r\le\delta\). Indeed the coefficients
of degree \(a\ge2\) are bounded by \(C\|D\|_r^{a-2}\).
The operator
\[
        z\longmapsto -v^{-1}\operatorname{adj}(D\gamma(P_1))
                                      (b_1+N(z))
\]
is a strict contraction of that ball with factor at most
\(C^\ell\delta/|\mu|\). Its fixed point at radius one is
\((h-P_1)/D\) by the same identity and uniqueness. Thus
\(h=P_1+Dz\) extends to radius \(r\) with norm at most
\(r_1\). Take \(R'=rR\).
\end{proof}

\begin{corollary}[Displacement bound]\ResultNode{Displacement bound}\label{eq:disp}
Any contraction \(\Psi\) on \(M\) over \(B\), at the given
embedding, has integral normalized displacement
\(f=(\Psi(t_\ell)-a_\ell)/\lambda\). This holds in any
number of variables after coefficient extension.
\end{corollary}
\begin{proof}
Enlarge the coefficients if necessary. By virtual universality
write the contraction as a substitution into \(\Phi\).
Applying \(w\) to its base tuple gives a centred integral
\(x\) with \(\gamma(x)=a+\lambda e_\ell f\).
If some coefficient of \(f\) has norm above one, restrict
to a line \(d T\) with \(|d|<1\) chosen so that the
corresponding homogeneous part still has norm above one.
Scale at an inner radius close to one and avoid the zero
set of its normalized reduction. The restricted \(x\)
has norm below one. Lemma~\ref{eq:continuation} gives
\(\|U\|_R<1\) for \(R>1\), contradicting maximality.
\end{proof}

\subsection{Lifting a line through the tower}

The first derivative suffices for formal inversion. The
need for an integral parameter forces an additional argument
at the Artin--Schreier steps. In particular the nonzero
linear coefficient may have arbitrarily small norm. We need
a unit coefficient in some degree.

\begin{lemma}[One equation over the line]\ResultNode{One equation over the line}\label{eq:asline}
Let \(D(z)=z^p-\pi^{p-1}z\), \(0<|\pi|<1\), and \(H\)
be a centred integral bounded series over \(P\). For each
open \(s\), let \(I_s\) consist of \(0<r<1\) for which
\(D(y)=H(s+T)\) has a solution restricted at radius \(r\).
If there are fewer than continuum many such sets, then
they all agree. There are centred integral series \(e,y\)
with \(D(y)=H(e)\), universal in the following sense.
At every open \(s\), any integral formal solution pair
\((x,z)\) of \(D(z)=H(x)\) based at \((e(s),y(s))\)
has the form
\[
                     (x,z)=(e(s+t),y(s+t))
\]
for unique integral centred \(t\). Here translations are
taken first, then arbitrary isometric extension and any
finite number of parameter variables are allowed. Either
\(e=T\) or \(e=q^{-1}(T^p-\xi T)\) for an integral
automorphism \(q\) and \(0<|\xi|<1\).
\end{lemma}
\begin{proof}
If \(I_0=(0,1)\), fix the solution constant zero by adding
a member of \(\pi\mathbf F_p\). Formal uniqueness makes all
the solutions coincide, with norm at most one at every
radius by dominance of the leading power. This gives the
first case with all its translates.

Otherwise let \(r\notin I_0\) and use the elementary
Artin--Schreier change of representative. Starting with
\(F_0=\pi^{-p}H\), put
\[
 F_{i+1}=\sum_{h>0}([T^{ph}]F_i)^{1/p}T^h,\quad
 g=\sum_{i=1}^N F_i,\quad
 G=\sum_{i<N}(F_i-F_{i+1}^p)+F_N .
\]
Then \(F_0=g^p-g+G\) and \(\|F_i\|\le|\pi|^{-p/p^i}\).
Take \(N\) with \(\|F_N\|<1/r\). We have \(\|G\|_r\ge1\),
since otherwise \(-\sum_{i\ge0}G^{p^i}\) solves the reduced
equation there. Thus \(L_1=\|G\|\ge1/r\). All terms of
degree divisible by \(p\) have a common bound below \(L_1\).
Hence \(\|G'\|=L_1\).

If \(|G_1|<L_1\), the norms \(\|G'\|_t\) on inner radii
near one are strictly increasing, since a maximizing
degree is positive. Each is attained as \(d=|G'(s)|\).
Take \(d>\sqrt{L_1}\). Then \(I_s=(0,1/d)\).
Indeed the right side \(G(s+T)-G(s)\) has norm below one
at every smaller radius, and at \(1/d\) the rescaled
reduction is nonzero linear since higher coefficients have
norm at most \(L_1\). A solution would have integral norm
there and give a polynomial whose \(p\)-th power minus
itself is nonzero linear. This is impossible. These distinct
intervals contradict the assumption. Thus \(|G_1|=L_1\)
and the same test gives the common interval \((0,1/L_1)\).
This also proves the dichotomy of one or continuum many
intervals without a cardinality assumption.

Take \(c_1^p=G_1\), \(q=G/G_1\), \(\xi=c_1/G_1\). Use
\[
      e=q^{-1}(T^p-\xi T),\qquad
      y=\pi(g(e)+c_1T).
\]
The bound \(1<|c_1|\le|\pi|^{-1}\) gives integrality.
For a competing solution put
\(h=(z-y(s))/\pi-(g(x)-g(e(s)))\).
Then \(h^p-h=G(x)-G(e(s))\) has norm at most \(L_1\).
Thus \(\|h\|\le |c_1|\). Substituting \(t=h/c_1\)
in the two formulas gives \(x=e(s+t)\), then \(z=y(s+t)\),
using the invertible \(q\) at \(e(s)\). Uniqueness also
follows from the nonzero derivative of \(e\).
\end{proof}

\begin{theorem}[The parameter over the entire tower]\ResultNode{The parameter over the entire tower}\label{eq:line}
There are centred integral series \(v(T),A(T)\) satisfying
\(w(v)=U(A)\), where \(A\) is scalar with nonzero linear
coefficient and a coefficient of norm one. Every centred
integral solution \(w(x)=U(f)\) with integral centred \(f\)
factors uniquely through this pair by an integral centred
parameter, also after isometric extension. The scalar \(A\)
is a composition of the maps \(e\) of Lemma~\ref{eq:asline}.
\end{theorem}
\begin{proof}
First consider all symmetries \(x\mapsto\tau(gx)\) with
\(\beta(\tau)=g_*\beta\), where \(g\) is an isometric
field automorphism. This group is transitive. Its subgroup
preserving the fibre partitions of every stage of \(w\)
has index at most
\[
                       \prod_{i=1}^r \frac{p^i-1}{p-1}
\]
where \(r\) is the length. Indeed it preserves the
final partition as a group since \(\gamma\) is injective.
For each translate of this chain take the subrings of
bounded series constant on the respective fibres. For an
untranslated chain these are exactly the substituted rings
by Theorem~\ref{eq:astower}, and translation transports
the equalities by the semilinear isometry. Each subring is
the intersection of its fraction field with the original
ring, by the free basis containing one. Its functions
distinguish different fibres. Each step of the fraction
fields down the chain is cyclic Galois of degree \(p\),
by the elementary translations and the degree computation.
At remaining degree \(p^i\) over the final field there are
at most \((p^i-1)/(p-1)\) subgroups of order \(p\) in the
automorphism group, hence at most that many choices of next
field by Galois theory. This proves the index bound.
The subgroup therefore has finitely many orbits. Its elements
induce semilinear disc automorphisms on each level by factoring
the coordinates and the inverse through the partitions,
with integrality by the point test.

Lift down the tower from the initial pair \(U,T\). At each
stage, for remaining map \(q\) to the top, keep
\(q(v)=U(A)\) and universality also for pairs based at
\((v(s),A(s))\), using the translated parameter \(s+t\).
An intervening automorphism poses no difficulty. For one
elementary step let \(H\) be the affected coordinate of \(v\).
We check the finiteness required in Lemma~\ref{eq:asline}.

Choose a point on the original disc above every \(v(s)\).
When two choices belong to one orbit of the subgroup, its
symmetry takes the corresponding centres to each other
and transports the line at \(s\) to a line at \(s'\) with
scalar increment
\[
            (g(\lambda)/\lambda)\,g_*(A(s+T)-A(s)).
\]
Indeed the symmetry respects \(\gamma q\) on this level
by surjectivity from the original disc. Equality after
\(\gamma\) with matching centres implies the required
identity before \(\gamma\), since the Jacobian of \(\gamma\)
is nonsingular there. Translated universality therefore
gives a centred integral reparametrization. The inverse
symmetry gives its inverse after reversing the coefficient
change, by uniqueness. On each closed radius \(t<1\)
a lift through the elementary map has norm below one,
since the centre and that radius are open and the leading
power dominates at norm at least one. The symmetry on the
preceding level therefore acts on this lift by convergent
substitution. Reparametrizing in both directions preserves
this same radius. Thus \(I_s=I_{s'}\), proving finiteness.

Apply Lemma~\ref{eq:asline}, taking \(y\) in the affected
coordinate and composing all other entries and \(A\) with
\(e\). To factor a competing pair, first project one stage
and obtain its parameter increment at \(e(s)\). Apply the
lemma to this parameter and the affected coordinate at
\(s\). This gives the translated universal property and
finishes the induction.
\end{proof}

At any open centre, the function
\(r\mapsto\|A(s+T)-A(s)\|_r\) is the composition, in the
same order, of the functions
\(r\mapsto\max(r^p,|\xi|r)\) for the nonsplit steps.
Indeed the intervening integral automorphisms and their
inverses preserve the norm of increments. In a tie of the
two contributing norms the first maximizing exponent of
the \(p\)-th power is larger than that of the linear term.
With \(h\) nonsplit steps one has
\(|A'(s)|=\prod|\xi|\), reduced order \(p^h\) and exactly
\(p^h\) open preimages of every open value, by the elementary
equations. The tuple \(v\) is injective on open points.
It starts injective by the line identity, and equality in
a nonsplit step forces equality first of \(e\), then of \(T\)
from the formula for \(y\).

\begin{corollary}[The extra vertical coordinate]\ResultNode{The extra vertical coordinate}\label{eq:goodline}
There is a universal vertical system \(\Psi\) on \(K\)
over \(B\). For every such system the displacement
\(f=(\Psi(t_\ell)-a_\ell)/\lambda\) is integral with a
coefficient of norm one. Writing \([K:M]=p^d\) and using
the scalar function \(\rho_A\) above, one has
\[
   \rho_A(r^{p^d})\le\|f\|_r\le\rho_A(r),\qquad
       \operatorname{ord}(\bar f)=p^h c_0,\quad 1\le c_0\le p^d .
\]
\end{corollary}
\begin{proof}
First use \(\Psi_0(x)=\Phi(x)(v(T),V)\) on \(M\), keeping
the \(m-1\) old vertical variables. This fixes \(B\),
has displacement \(A(T)\) and has nonsingular relative
Jacobian since the new determinant is the old vertical one
times \(\lambda A'(0)\). Every contraction over \(B\)
factors through \(\Phi\). Its base tuple \(x\) satisfies
\(\gamma(w(x))=a+\lambda e_\ell f\) with \(f\) integral
by Corollary~\ref{eq:disp}. Thus \(w(x)=U(f)\) by inversion,
and Theorem~\ref{eq:line} gives the desired factorization
through \(\Psi_0\). Extend by Theorem~\ref{eq:radextension}.
Each of the \(d\) steps consists of an integral automorphism
and one coordinate raised to power \(p\). The former and
its inverse preserve every common weighted norm and order
of reduction. The latter keeps monomials distinct and
multiplies their total degrees by factors between one and
\(p\). This proves both bounds, applying the order test to
the substituted first coordinate before composing with
\(A\). Changing the universal system amounts to another
integral automorphism.
\end{proof}

\subsection{The field at the other end of the line}

Use \(b\) henceforth for a new variable, independently of
the old power exponent. Embed the bounded series fraction
fields in a large \(Q\) by \S\ref{fr:hahn}, with
\[
       G=G_1(J)\subset N=G_1(N_0)\subset Q,\qquad P\subset Q,
              \qquad \#\widetilde Q>\max(\#N,\aleph_0).
\]
Arrange agreement on \(N_0\) by Lemma~\ref{fr:large}.
Write \(\kappa:J\to G\) for \(x\mapsto\psi_{-b}(x)\).
This means taking the bounded series as a member of its
fraction field. No substitution at a point of norm one is
involved. Put \(J_*=\kappa J\), \(C_0=\overline{J_*(b)}\)
and use Taylor expansion \(\tau\) on \(N\) in the orthonormal
basis \((\varepsilon,b)\), with last increment \(V\).
Write
\[
                S'=\tau(\kappa u)-\kappa u .
\]
The expansion \(\tau\) on \(N_0\) is just \(\tau_0\), ignoring
the extra variable, by comparison on a basis.

\begin{theorem}[The shifted chart]\ResultNode{The shifted chart}\label{eq:flowchart}
The tuples \((u,b)\) and \((\kappa u,b)\) are orthonormal
\(p\)-bases of \(G\). The latter is also one of \(C_0\).
For a centred integral automorphism \(\chi\),
\[
                S'(X,V)=\chi\big(\phi(-V,S(X))\big).
\]
The tuple \(S'\) is open-surjective and substitution by
it is isometric. Every contraction \(\Psi\) on \(K\) fixing
\(B\) at the prescribed centre has a unique integral centred
lift to the variables of \(\tau\), killing \(S'\).
Writing \(R\) for the expansion of \(N\) after this lift
and \(f=(\Psi(t_\ell)-a_\ell)/\lambda\), we have
\[
 R\eta=\Psi,\qquad R|_{J_*}={\rm id},\qquad
 R(b)=b+f,\qquad R|_J=\psi_f .
\]
The induced actions of Proposition~\ref{gl:hullring} for
this chart can be taken to fix
\(\tau(\kappa a_\ell)-\kappa a_\ell\). All assertions
persist over larger coefficient fields, using large fields
for surjectivity and actions.
\end{theorem}
\begin{proof}
On \(B_1(J)\) apply \(\psi_{-b}\) to the coefficients and
fix \(b\), using finite sums in each degree. This contraction
has inverse given by \(\psi_b\) by iterativity, hence extends
isometrically to \(G\). Apply Lemma~\ref{eq:immediate}
and also restrict the box calculation to rational functions
in \(b\) and their completion. This proves the basis assertions
and shows that \(b\) is Gauss over \(J_*\).

Let \(\theta_e,\theta_s\) be the two Taylor maps on \(G\)
in the listed order, and put
\(H(Y,V)=\theta_e(\kappa u)-\kappa u\).
Then \((H,V)\) is an integral change between the two bases
with integral inverse, by comparing on each basis. Thus
\(\chi=H(Y,0)\) is an automorphism. Write
\(B_e=\gamma-a\), \(B_s=\theta_s(\kappa a)-\kappa a\).
The latter uses only the first \(\ell\) variables, since
\(\kappa a\subset J_*\). Since \(\kappa a=a-\lambda b e_\ell\),
\[
       B_s(H(Y,V))=B_e(Y)-\lambda V e_\ell,\qquad
       B_s(\chi(Y))=B_e(Y).
\]
Thus \(B_s\) is formally invertible, and the identity
for \(S'=H(S,V)\) follows by applying \(B_s\).
Setting \(V=0\) gives surjectivity, hence isometry by
the open point test.

Let \(F(X)=(\tau_0\eta)(t)-\eta(t)\). Its linear part is
invertible by virtuality, and
\[
       B_s(S')=(F_1,\ldots,F_j,F_\ell-\lambda V).
\]
The formal quotient by \((S')\) therefore has coordinates
\(F_\ell,\ldots,F_n\). For a prescribed contraction the
first \(n\) increments are forced to be
\(F^{-1}(\Psi(t)-\eta(t))\), integral by virtual universality.
The last must equal \(f\), integral by Corollary~\ref{eq:disp}
on \(M\). This gives the lift, functorial by uniqueness.
It fixes \(J_*\) by comparison on \(\kappa u\), and agrees
with \(\psi_f\) on \(J\) by comparison on \(a\).

For an ambient isometry \(g\) fixing \(L\), take the old
changes \(T_g,U_g\) supplied by Theorem~\ref{eq:transported}
on the total and base variables. Then \((g_*B_e)(U_g)=B_e\)
by testing on \(a\) and cancelling substitution by \(S\).
Use
\[
   T'_g=(T_g,\lambda V/g(\lambda)),\qquad
   U'_g=(g_*\chi)\circ U_g\circ\chi^{-1}.
\]
Applying \(g_* B_s\) to both \((g_* S')(T'_g)\) and
\(U'_g(S')\) gives \(B_e(S)-\lambda V e_\ell\). Formal
inversion proves equality, with the last increment fixed.
The total tuple is determined by the equations on \(t\)
and this increment, the base tuple by substitution injectivity.
Thus for \(gh=g\circ h\), \(T'_{gh}=(g_*T'_h)\circ T'_g\),
and likewise on the base. The lift of \(g_*\Psi\) is
\((T'_g)^{-1}\) on the coefficient image of the old lift,
by the same equations.
\end{proof}

\begin{lemma}[Residues of the shifted field]\ResultNode{Residues of the shifted field}\label{eq:shiftres}
Every residue of \(N\) separably algebraic over \(\widetilde{J_*}\)
belongs to \(\widetilde{J_*}\). The relative algebraic
closure there embeds over \(\widetilde J\) in the relative
algebraic closure of \(\widetilde J\) in \(\widetilde{N_0}\),
identifying the two base fields by \(\kappa\).
\end{lemma}
\begin{proof}
More generally let \(A\subset D\) be fields and
\(l:A\to B_h(D)\) a contractive expansion at inclusion.
Consider a nonzero algebraic residue in
\(\widetilde{G_h(D)}\) over \(\widetilde{l(A)}\). Represent
it by \(x=f/g\) of norm one. Lift its monic minimal
polynomial to \(P_1\in A^\circ[T]\), with unit constant term.
For all inner radii \(r\) sufficiently close to one,
\(\|(l_*P_1)(x)\|_r<1\), since the weighted norms converge
also on fractions. Thus \(\|x\|_r=1\) by dominance of
the endpoints otherwise.

The lexicographically first maximizing index of a bounded
series at \(r\) adds under multiplication, by looking at
the first possible maximizing product. Clear denominators
in the strict inequality. If these indices on \(f,g\)
differ, the least of the first maximizing indices of the
terms cannot cancel, since at each unit coefficient of the
lifted polynomial its constant is strictly dominant. Thus
the indices agree. Let \(c\) be the ratio of the coefficients
there. If \(\|f-cg\|_r=\|g\|_r\), its first index is strictly
later. The same argument with \((l_*P_1)(c+T)\) gives a
contradiction, since every coefficient of weighted norm one
has first index zero and the leading coefficient is one.

Hence \(\|x-c\|_r<1\), which determines \(\bar c\) uniquely.
This residue is locally constant in \(r\) by continuity of
the weighted norms, hence constant on an interval ending at
one. It depends only on the residue of \(x\) by narrowing
that interval. Choosing one radius for any finite list proves
the field identities, with zero sent to zero. This gives
the asserted specialization embedding. For a separable
algebraic residue of \(D\) with lift \(c\) and monic lift
\(P_1\) of its minimal polynomial over \(\widetilde A\),
solve \((l_*P_1)(y)=P_1(c)\), \(y(0)=c\), degree by degree.
The unit derivative gives integral coefficients, so this
recovers every separable algebraic residue. Purely inseparable
residues can fail to lift. For the trivial valuations on
\(A=\mathbf F_p(t)\), \(D=\mathbf F_p(t^{1/p})\) and
\(l(t)=t+X\), the latter has no \(p\)-th root in \(D((X))\).

Take \(A=J,D=N_0,h=1,l=\kappa\).
By Theorem~\ref{eq:layer} the relative closure in
\(\widetilde{N_0}\) is purely inseparable, proving the result.
More precisely, write \(F_0\) for this relative closure
and take \(K^{q_0}\subset M\) with \(q_0\) a \(p\)-power.
Then \(F_0^{q_0}\subset\widetilde{J'}\), and
\[
 [F_0:\widetilde J]\le [J':J]\min([K:M],q_0^\ell).
\]
Indeed \([\widetilde{J'}:\widetilde J]=[J':J]\) by the
orthonormal basis. The \(\ell\) residue basis entries of
\(J'\) extend to a \(p\)-basis of \(\widetilde E\) by the
orthonormal basis of \(E\). Thus adjoining the indicated
roots to \(\widetilde{J'}\) has the same degree after
extension to \(\widetilde E\). It is at most
\([\widetilde{N_0}:\widetilde E]=[K:M]\), by the orthonormal
basis calculation in Theorem~\ref{eq:layerTaylor}.
\end{proof}

\begin{proposition}[The image of specialization]\ResultNode{The image of specialization}\label{eq:specimage}
In the general setting of Lemma~\ref{eq:shiftres} in
characteristic \(p\), take an algebraic residue \(z\) of
\(D\) over \(\widetilde A\). Choose \(q=p^a\) so that
\(z^q\) is separable and take the integral lift \(y\) of
\(z^q\) constructed there. Then \(z\) occurs precisely when
\[
 \Delta(y)=\max\left\{\sup_{I\notin q\mathbb N^h}|y_I|,
        \ \sup_J\operatorname{dist}(y_{qJ},D^q)\right\}<1.
\]
More generally \(\operatorname{dist}(f/g,G_h(D)^q)=
\Delta(fg^{q-1})/\|g\|^q\) for bounded series \(f,g\), \(g\ne0\).
\end{proposition}
\begin{proof}
For a bounded series \(u\), approximating the coefficients
\(u_{qJ}\) by powers up to any common error strictly above
\(\Delta(u)\) gives bounded roots and the upper bound.
To obtain the lower bound, observe that
\(\Delta(uv^q)=\Delta(u)\|v\|^q\).
Indeed the classes of exponents modulo \(q\) are preserved.
For the zero class use coefficients in the seminormed
\(D^q\)-space \(D/D^q\). Multiplication by a scalar series
multiplies the norm also for these coefficients, by the first
maximizing index argument at every inner radius and passage
to the limit. Thus \(\|uv^q-w^q\|\ge\Delta(u)\|v\|^q\).
Divide and use density to prove equality for \(u\), then
multiply by \(g^q\) to recover the formula for a fraction.

By injectivity of specialization, \(z\) occurs exactly when
the residue of \(y\) has a \(q\)-th root, which means distance
strictly below one from powers. The uniform bound matters
even for perfect \(D\). Take the completed perfect closure
of \(\mathbf F_p(t)((s))\), \(0<|s|<1\), with
\(A=\mathbf F_p(t)\) and \(l(t)=t+\sum_{i\ge1}s^{1/p^i}X^{pi+1}\).
This defines a contraction by its unit constants on nonzero
polynomials. For \(z=\bar t^{1/p}\), \(q=p\) one can take
\(y=l(t)\). Every positive coefficient is small but
\(\Delta(y)=1\).
\end{proof}

\subsection{Two tests for points near the boundary}

The new system \(\Psi\) has strictly small higher coefficients
on each ground entry by the graded basis argument of
Proposition~\ref{mx:radial}. A sequence of such coefficients
could still approach norm one. We shall use rigidity of the
old frame to produce a fixed system of equations, isolated
on each of the relevant fibres, on which this phenomenon
would give impossible rates of approach to the boundary.

\begin{example}[Strictness at one coefficient]\ResultNode{Strictness at one coefficient}\label{eq:coeff}
The individual inequalities in Proposition~\ref{mx:radial}
do not give a uniform one, even on a single input. Adapt
Khanduja's construction in \cite[Example 3.12]{eqDefect}.
Normalize \(v(w)=1\), \(|x|=r^{v(x)}\), \(0<r<1\). Write
\[
 E=\mathbf F_p(w)^{\rm perf},\qquad e_m=p^{-m!},\qquad
                     U_m=\sum_{j=1}^m w^{-e_j}.
\]
On \(E(u)\) for transcendental \(u\) use the eventual
valuations under \(u\mapsto U_l\). For a given polynomial,
expand in \(u-U_{m-1}\) for \(m\) large. Coefficients have
values in \(p^{-(m-1)!}\mathbb Z\), and the degree is below
\(p^{m!-(m-1)!}\). Thus for \(l\ge m\) the term values are
distinct with fixed minimum, proving existence and the
valuation laws. In particular \(v(u-U_{m-1})=-e_m\).
Evaluation at \(U_m\) therefore gives strict relative
approximation in \(E\), also for fractions. Translation by
\(X\) in \(u\) is contractive by the same expansion and
formal inversion. Its first coefficient on \(u-U_{m-1}\)
has relative norm \(r^{e_m}\to1\).

Pass to the increasing union of unit Gauss fields
\(E(u)(s_n)\), \(n\ge0\), via
\[
             s_n=s_{n+1}^p+a_n(u-U_{n+1}),\qquad
                         a_n=w^{2e_{n+2}} .
\]
The second term has norm below one, so the inclusions
are isometric and every element admits strict relative
approximation by a \(p\)-th power. Indeed in each polynomial
replace coefficients by approximants in \(E\) and \(s_n\) by
\(s_{n+1}^p\), then take fractions. Extend the translation by
\[
         s_n\longmapsto s_n+\sum_{j\ge0} a_{n+j}^{p^j} X^{p^j}.
\]
This respects the inclusions, is iterative by additivity and
contractive by the Gauss test. The sole basis entry is \(u\)
by the defining recursion and its nonzero first coefficient.
On \(s_0\) the positive coefficient norms
\(r^{2p^j e_{j+2}}\) tend to one.
\end{example}

Let \(\Omega\) be a large field, and \(F\subset\Omega\) a
field mapping isomorphically onto \(\widetilde\Omega\) by
reduction. It may be chosen to contain any prescribed trivially
valued subfield. Indeed take a maximal such extension in
\(\Omega\). It is algebraically closed, and a missing residue
would be transcendental, permitting adjunction of a lift.
In \(B_d(\Omega)\) use the closed subalgebra
\[
                   \mathcal A_d=\overline{\Omega\cdot F[[X]]},
\]
taking the linear span before closure.

\begin{lemma}[Boundary rates]\ResultNode{Boundary rates}\label{eq:rates}
For a fixed finite system in \(\mathcal A_d\), consider
open zeros where adjoining the equation fixing one coordinate
\(T\) gives a finite-dimensional quotient of the formal
series ring in the increments. No sequence of these points
can satisfy
\[
             |V(x_n)|\longrightarrow1,\qquad
             |V(x_n)|\le |T(x_n)|^n
\]
for any coordinate \(V\).
\end{lemma}
\begin{proof}
A nonzero series in this algebra attains its norm.
In a finite sum all coefficients lie in a finite-dimensional
\(F\)-space, hence have only finitely many nonzero absolute
values since vectors of distinct norms are independent.
Approximate to strictly smaller error. Moreover every element
of norm one differs by norm strictly below one from its
coefficient reduction lifted to \(F[[X]]\). Indeed subtracting
these lifts from an approximation with error below one adds
at most the span of \(1\) to its coefficient space.

For a series of norm one make its lifted reduction regular
in the last variable \(Z\), of order \(h\), by a linear
change over \(F\). Formal Weierstrass division by the lifted
reduction extends with operator norm at most one to
\(\mathcal A_d\), with remainders in
\(\sum_{i<h}\mathcal A_{d-1}Z^i\). Indeed the two \(F\)-linear
operators on \(F[[X]]\) extend first to finite sums using an
orthogonal basis of the coefficient space. Such a basis exists
by successive cancellation at each of the finitely many norms,
using that all residues lift from \(F\). Independence of the
scalars over \(F\) makes the extension well defined coefficient
by coefficient. Now pass to the closure. Perturbing the divisor
to the original series changes the inverse division operator
\((q,r)\mapsto q f+r\) by norm below one. Thus division
persists. Dividing \(Z^h\) gives modulo \(f\)
\[
          Z^h=\sum_{i<h}a_i(X')Z^i,\qquad
          \|a_i\|\le1,\quad |a_i(0)|<1 .
\]
The last assertion follows by reducing and setting \(X'=0\).

It follows inductively that \(\mathcal A_d\) is Noetherian,
since a quotient by a nonzero nonunit is finite over the
preceding algebra in suitable coordinates. For any prime
component, successive divisions down to zero contraction
give a finite inclusion of some \(\mathcal A_l\) into its
coordinate ring. Write \(w\) for the remaining coordinates,
linear over \(F\). On the open points of this component
\[
                    |x|\le\max(c,|w|^{1/D})
\]
for some \(c<1,D\ge1\), by composing the displayed monic
bounds and the isometries of variables. At every open point
the completed local ring of \(\mathcal A_d\) is the ordinary
formal series ring in the increments. Indeed translation
preserves the algebra by the norm-convergent Hasse expansion
on \(F[[X]]\) with an open increment, and at zero splitting
the tail by divisors of degree \(h\) identifies the quotients
by \((X)^h\) with the ordinary jets. The splitting operators
preserve the defining span and are contractive.

The local rings at these points are therefore regular.
Going down over the normal local ring at \(w\) gives local
dimension at least \(l\) on the component. The assumed
finite quotient after imposing one equation gives dimension
at most one by the principal ideal theorem and completion.
Pass to a common minimal component along a subsequence.
The displayed bound excludes \(l=0\), so \(l=1\),
\(|w|\to1\), and eventually \(|V|\le|w|^{n/D}\).
By finiteness take a nonzero relation
\(\sum b_i(w)V^i=0\) with \(b_i\in\mathcal A_1\).
Normalize the largest coefficient norm to one, and take the
least \(i\) with norm one. Near the boundary
\(|b_i(w)|=|w|^a\), where \(a\) is the first exponent
of a unit coefficient. This term dominates the earlier
terms eventually since its norm tends to one. It dominates
every later term once \(n/D>a\), a contradiction.
\end{proof}

\begin{lemma}[A generic restricted fibre]\ResultNode{A generic restricted fibre}\label{eq:genericfibre}
Take \(d\) integral restricted series \(P_i\) in \(d\)
variables over a small complete subfield \(H\subset\Omega\)
with algebraically independent reductions. For a tuple \(y\)
of units with independent residues over \(\widetilde H\),
\(P(x)=y\) has a closed unit solution. At every such solution
the quotient in formal increments is finite-dimensional.
\end{lemma}
\begin{proof}
Both \(P(y)\) and \(y\) are simultaneous Gauss tuples over
\(H\), so the isometry sending the former to the latter
extends by Lemma~\ref{fr:large}. Apply it to \(y\) to get
a solution. Each variable is algebraic over the field of
the reduced \(P_i\). Lift a polynomial equation for it with
coefficients polynomial in those reductions. The leading
coefficient after specializing at \(y\) is a unit. Thus
the ideal \((P-y)\) contains for each variable a monic
integral polynomial in that variable up to an error of norm
below one. Indeed subtract the lifted expression at \(P\)
from that at \(y\) and divide by this leading coefficient.
Ordinary division by the monic polynomials has integral norm
bounds and passes to restricted series. Replacing the divisors
by the ideal members leaves a uniformly contracted error.
Iterating gives finite-dimensional quotient spanned by the
same bounded-degree monomials. Its maps onto all formal jets
at a solution bound their dimensions, so the formal quotient
is finite-dimensional by Nakayama's lemma.
\end{proof}

\subsection{The displacement of the ground}

Use the wound normal flag from Corollary~\ref{eq:flatlevel},
with frame matrix \(A_F\), relation rows \(a^{\rm rel}\),
and anchor \(\alpha:C\to J\) on \((s^0,s^*)\) of
Proposition~\ref{eq:anchored}. Write
\(d=\#s^*\), \(x_i=\alpha(s_i^*)\), and keep the error
bounds \(\rho_0,\rho<1\) there.

\begin{lemma}[Pairs in the shifted chart]\ResultNode{Pairs in the shifted chart}\label{eq:shiftpair}
Let \(D\) be a complete extension of \(G\) and \(H\subset D\)
a closed field containing \(C_0\) and the image of a map on
\(C\) uniformly within a strict bound below one of \(\alpha\).
After a finite separable enlargement of \(H\) inside \(D\),
every isometric pair over it agrees on \(a^{\rm rel}\),
has integral frame transitions in both directions and differs
on \(x_i\) by at most \(\rho\).
\end{lemma}
\begin{proof}
Use the proof of Theorem~\ref{eq:pairfield}, with a different
Taylor perturbation. The local agreement and window results
hold at this level as explained in Theorem~\ref{mx:pairs}.
For a pair \(\sigma_1,\sigma_2\) over \(H\), with common
complete algebraically closed target \(\Omega\), apply both to
the coefficients of \(\theta_s\) in the basis \((\kappa u,b)\)
of \(G\) and restrict to \(J\). The results agree on \(a\):
\(\theta_s(\kappa a)\) has coefficients in \(J_*\) and
\(a_\ell=\kappa a_\ell+\lambda b\). They are linked on
\(\alpha(C)\) on every inner Gauss radius \(r\), by the
maximum of \(r\) and the assumed approximation error.
The increments of \((u,b)\) are an integral automorphism by
Theorem~\ref{eq:flowchart}, still isometric on the restricted
algebra of radius \(r\) and its completed fraction field.
Thus the box of the images of \(u,b\) has loss at most
\(r^{-(\ell+1)(p-1)}\) by the weighted box calculation
of Theorem~\ref{eq:pairfield}. In particular the same
inequality holds for the \(u\)-box alone. All the fixed
tensor coefficient maps there are continuous since their
entries now belong to \(G\subset D\). The identical open
and closed conditions with this loss therefore give the
finite separable enlargement and both transition assertions.
Finally \(\eta(s_i^*)=\beta_i^{\rm rel}\eta(h)\), with
\(\beta_i^{\rm rel}\) a coordinate row or a relation row.
The norm of \((\beta_i^{\rm rel}-x_i e_0)A_F^{-1}\) is at
most \(\rho\) by orthonormality. Apply the two maps, compare
using the integral transition and subtract. The zeroth row
of \(A_F\) is \(e_0\), so the difference of \(x_i\) has the
same bound.
\end{proof}

\begin{theorem}[A uniform ground bound]\ResultNode{A uniform ground bound}\label{eq:groundmotion}
For any universal system \(\Psi\) over \(B\) on \(K\) at
\(\eta\) the displacement on \(\kappa_g\) has supremum
strictly below one. This supremum equals
\[
             r_g=\max\big(\{0\}\cup
                \{\|\Psi(t_i)-\eta(t_i)\|:j<i\le s+e\}\big).
\]
In particular there is a homomorphism \(C\to C_0\)
agreeing with \(\alpha\) on \(s^0\) and differing from it
by a uniform strict bound below one on \(C\).
\end{theorem}
\begin{proof}
The equality follows by expanding the ground in arbitrarily
large power boxes. In any fixed degree the coefficient roots
contribute only through their constants, and all basis
monomials have displacement bounded by the maximum.
If \(j\ge s+e\) this settles the bound. Otherwise \(t_\ell\)
is a ground entry. Its normalized displacement \(f\) has
a unit coefficient by Corollary~\ref{eq:goodline}, and
\(|\lambda|<1\) by the strict higher-coefficient test of
Proposition~\ref{mx:radial} on \(K\). Put
\(F_i(T)=\psi_T(x_i)-x_i\). Every coefficient has norm
below one. Indeed \(F_i(f)\) has zero coefficientwise
reduction by Theorem~\ref{eq:flowchart}, since the lift
sends \(\eta(s_i^*)\) to \(\Psi(s_i^*)\) and the input
error is at most \(\rho\). Substitution by the nonconstant
centred \(\bar f\) is injective on one-variable series.
We must exclude \(\|F_i\|=1\).

Choose \(\pi\in P_0\) with \(\rho<r=|\pi|<1\).
In the completed Gauss field over \(G\) of \(d\) unit
variables \(U\), perturb \(\alpha\) on \(s^*\) by
\(\pi U\), fixing the other entries. The resulting map
\(\alpha'\) is obtained by the Taylor expansion on \(C\)
and is uniformly within \(r\) by the box bound.
Let \(H=\overline{C_0(\alpha'(C))}\).
Each \(\bar U_i\) is algebraic over \(\widetilde H\).
Otherwise it stays transcendental after the finite extension
of Lemma~\ref{eq:shiftpair}. Two isometries over that
extension could move this unit a distance one, by sending
it to an independent Gauss unit and extending in a common
large field as in Theorem~\ref{eq:endpos}. This moves
\(\pi U_i=\alpha'(s_i^*)-x_i\) a distance \(r>\rho\).

Consequently there are \(d\) norm-one restricted series
\[
         P_i(U)=\sum_l c_{il}\alpha'(q_l),\qquad
               c_{il}\in J_*[b],\quad q_l\in C,
\]
with reductions algebraically independent over \(\widetilde G\).
Indeed the residue field of the completed Gauss field is
\(\widetilde G(\bar U)\), algebraic over the compositum of
\(\widetilde G,\widetilde H\). The displayed sums form a ring
whose fractions are dense in \(H\). To represent a nonzero
residue, normalize both terms of an approximating fraction
by the same scalar in \(P_0\). Thus the reductions of the
displayed sums generate the desired field over \(\widetilde G\).

In a sufficiently large ambient \(\Omega\) choose \(d\)
units \(y\) with residues independent over \(\widetilde G\).
For every open \(\delta\), evaluate \(\theta_s\) at
\((0,\delta)\), obtaining an isometry \(g_\delta\) of \(G\)
into \(\Omega\) fixing \(J_*\), moving \(b\) to \(b+\delta\)
and acting on \(J\) by \(\psi_\delta\), as is seen on \(a\).
It preserves residues. Lemma~\ref{eq:genericfibre} gives a
closed solution \(U_\delta\) of \(g_{\delta*}P=y\) isolated
in the formal sense there.

These systems all come from one finite system in the algebra
of Lemma~\ref{eq:rates}. Choose a residue section containing
\(\alpha(C)\). Let \(D_C\) be the full Taylor expansion
based at \(\alpha\) in \((s^0,s^*)\); let \(v\) have entry
\(\lambda\) on \(t_\ell\) in the fixed list and zero elsewhere.
Write \(C_{il}(T)\) for \(c_{il}\) with \(b\) replaced by
\(b+T\). Use the equations
\[
          \sum_l C_{il}(T) D_C(q_l)(vT,V)-y_i=0.
\]
They lie in \(\mathcal A_{1+d}\) since \(|\lambda|<1\)
and the Taylor coefficients are in the section field.
At \(T=\delta\) substitute \(V=F(\delta)+\pi U\). The
equations become exactly \(g_{\delta*}P-y=0\).
Indeed the two maps on \(C\) agree on its basis and differ
from \(\alpha\) by at most \(\max(|\delta|,r)<1\).
Their difference on a power box is bounded by this number
raised to the box size, which proves equality. The affine
change of formal increments is invertible, so
\((\delta,F(\delta)+\pi U_\delta)\) is a point of the type
in Lemma~\ref{eq:rates}.

If \(\|F_i\|=1\), choose radii \(t_n<1\) for which
\(\|F_i\|_{t_n}\) tends to one, exceeds \(r\) and exceeds
the norms of the first \(n+1\) coefficients. Each maximizing
term has degree above \(n\), so this norm is at most
\(t_n^n\). Realize it at an argument \(\delta_n\) of norm
\(t_n\) by the inner radius test. The \(i\)-th coordinate
of \(F(\delta_n)+\pi U_{\delta_n}\) then has exactly this
norm, contradicting Lemma~\ref{eq:rates}. Thus all
\(\|F_i\|<1\). By the lift,
\(\|\Psi(s_i^*)-\eta(s_i^*)\|\le\max(\rho,\|F_i\|)<1\).
Taking the common power roots and including \(|\lambda|\)
proves the claim.

For \(c\in C\), \(\psi_f(\alpha c)-\alpha c\) differs
from \(\Psi(c)-\eta(c)\) by norm at most \(\rho_0\).
Substitution by \(f\) is isometric. Indeed on an inner
radius \(t\) its weighted norm is some \(s_t<1\), and
normalizing there gives a nonconstant reduced polynomial.
Substitution therefore measures one-variable series at
radius \(s_t\), which increases to one. Consequently
\[
 \max\left(\rho_0,\sup_{c\in C}|\kappa\alpha(c)-\alpha(c)|\right)
 =\max\left(\rho_0,\sup_{c\in C}\|\Psi(c)-\eta(c)\|\right)<1 .
\]
The latter supremum before the maximum lies between
\(r_g^{q'}\) and \(r_g\) for the power \(q'\) of
Proposition~\ref{eq:anchored}. In \(C_0\) start with
\(\kappa\alpha\) and restore the original values of the
fixed list \(s^0\), which belong to \(C_0\) by
\(a_\ell=\kappa a_\ell+\lambda b\). Taylor expansion at
these strictly small differences as in that proposition
gives the asserted homomorphism.
\end{proof}

\subsection{Removing the loss in the change of frame}

The field \(C_0\) is a completion of a rational function
field with its Gauss norm. A finite extension of it need not
be spherically complete. Accordingly, comparison by isometric
pairs first gives matrices with losses arbitrarily close to
one. We prove the strict approximation property needed to
remove that loss in Theorem~\ref{eq:exact}.

\begin{theorem}[Additive systems over Gauss fields]\ResultNode{Additive systems over Gauss fields}\label{eq:gaussapprox}
Let \(J_1\) be spherically complete of characteristic \(p\)
with finite orthonormal \(p\)-basis of units and all positive
real norms. Take the Gauss completion \(C_1\) of \(J_1\)
with finitely many independent unit variables. Let \(H/C_1\)
be finite and \(M_1/H\) immediate. Consider a vector \(P_1\)
of integral additive polynomials over \(H\) with top in variable
\(X_l\) of degree \(q_l=p^{d_l}\). Suppose the vector \(T\)
of these top terms satisfies
\[
                |T(X)|=\max_l |X_l|^{q_l}\qquad(X\text{ over }H).
\]
For \(x\) over \(M_1\) put
\[
 D=\max_l\operatorname{dist}(x_l,H)^{q_l},\qquad
 E_1=\max_i\operatorname{dist}(P_{1i}(x),H).
\]
Then \(E_1=D\) if either number is at least one, and
\(E_1\le D^{1/Q_1}\) if \(D<1\), where \(Q_1=\max_l q_l\)
for a nonempty system. In particular \(E_1<1\) forces
\(D<1\). No separability assumption on \(H/C_1\) is needed.
\end{theorem}
\begin{proof}
The empty list is immediate. The tuple \(u'\) of the basis
of \(J_1\) and the Gauss variables is an orthonormal basis
over powers of \(C_1\). Hence the degrees over powers of
\(C_1\) and of its residue field coincide. They do not change
in the two finite extensions to \(H,\widetilde H\). Lifting
a residue \(p\)-basis to units thus gives an orthonormal
\(p\)-basis of \(H\), by reduction after division by a largest
root coefficient to power \(p\). Pass to a spherical immediate
extension of \(M_1\), keeping this basis by
Lemma~\ref{eq:immediate}. The top isometry persists by
strict approximation of each entry from \(H\).

Write \(Q_1=q\). Over \(q\)-th powers consider the top
linear map with input spaces the fields of \(q_l\)-th powers
and argument \(X_l^{q_l}\). The power boxes give orthonormal
bases on inputs and outputs. Its matrix has entries in
\(H^q\) and a unit minor of full column size by isometry.
Projection to that minor and inversion, followed on block
\(l\) by the \(q_l\)-th root, give additive operators
\[
      U_l(T(X))=X_l,\quad |U_l(y)|^{q_l}\le |y|,\qquad
      U_l(c^q y)=c^{q/q_l}U_l(y).
\]
They take tuples over \(H\) into \(H\). Thus the distance of
the top vector from \(H\) in the maximum norm is exactly \(D\).
For \(D>1\) lower powers give errors at most \(D^{1/p}\),
and for \(D\le1\) at most \(D^{1/q}\). It remains to treat
the boundary \(D=1\).

Suppose \(E_1<1\), choose \(n_1\) over \(H\) with
\(|P_1(x)-n_1|<1\), and write \(B_1=P_1-T\). Put
\[
 F_l(X)=U_l(n_1-B_1(X)),\qquad
 d(X)=\max_k |x_k-X_k|^{q_k}.
\]
Then \(d(F(X))\le\max(1,d(X)^{1/p})\), by additivity and
the degrees of \(B_1\). On the ball over \(H\) given by
\(\max_k |X_k|^{q_k}\le\max(1,d(0))\), any map differing
from \(F\) by at most one preserves the ball and this estimate.
We construct such a map preserving a fixed product of
finite-dimensional \(J_1\)-spaces.

Use a \(C_1\)-basis \(e_s\) of \(H\), write
\(X_k=\sum_s e_s z_{ks}\), and let \(D_I\) be the root
coordinates in the \(q\)-box on \(u'\). Then, with \(a_{ki}\)
the lower coefficient vectors,
\[
  F_l(X)=U_l(n_1)-
  \sum_{k,s,I,\,i<d_k}
       U_l(a_{ki} e_s^{p^i}(u')^{I p^i})
                        D_I(z_{ks})^{qp^i/q_l}.
\]
The variable factors are uniformly bounded on the ball since
finite-dimensional norms are equivalent over the complete field
\(C_1\). Approximate the \(C_1\)-coordinates of all fixed
multipliers and constants by rational functions once, with
error small enough to change this map by at most one
throughout the ball. With common polynomial denominator
\(\Delta\) and \(a>\deg\Delta\), use
\[
      V_h=\{f/\Delta^h:\deg f\le ah,\quad
          f\text{ polynomial in the Gauss variables over }J_1\}.
\]
These increasing spaces contain the finitely many coefficients
in some \(V_{h_0}\). Products add indices and
\(D_I(V_h)\subset V_{\lceil h/q\rceil}\) by making the
denominator a \(q\)-th power first, then grouping exponents.
For large \(L_1\) put \(h_k=\lceil L_1/q_k\rceil\). Each
lower term satisfies
\[
        h_0+(qp^i/q_l)\lceil h_k/q\rceil\le h_l
\]
since the coefficient of \(L_1\) on the left is at most
\(1/(pq_l)\). Thus iterating the perturbed map from zero
stays in the product of \(\sum_s e_s V_{h_k}\).
After \(\nu\) steps the error \(d\) is at most
\(\max(1,d(0)^{1/p^\nu})\). Each space admits a best
approximant by spherical completeness of \(J_1\).
The errors are at most one, and equality can be strictly
improved by immediacy over \(H\). Thus \(D<1\).
\end{proof}

\subsection{Sharpness of the additive estimate}

Here are the exact losses below the threshold in
Theorem~\ref{eq:gaussapprox}. They distinguish a top
isometry over powers from linear independence of its columns
after reduction. We use \(d\) for distance to \(H\), taking
the maximum on vectors, and abbreviate \(Q_1,E_1\) by \(Q,E\).

\begin{proposition}[Possible output distances]\ResultNode{Possible output distances}\label{eq:distances}
Fix the \(m>0\) input powers \(q_l=p^{d_l}\), with
\(B=[H:H^p]>1\). The minimum number of outputs is
\(\lceil\sum_l B^{-d_l}\rceil\).
For \(0<D<1\) and any feasible number of outputs the
sharp ranges, allowing variation of the system, are
\[
\begin{array}{ll}
 \{D\} & Q=1,\\
 {}[D,D^{1/Q}] & Q>1,\ m=1,\\
 {}[D^Q,D^{1/Q}] & m>1,\ \text{exactly one }q_l>1,\\
 {}[0,D^{1/Q}] & \text{at least two }q_l>1 .
\end{array}
\]
If \(m\ge2\) and the top columns are independent after
reduction the range becomes
\([D^{(\prod_l q_l)/\min_l q_l},D^{1/Q}]\).
One pair of fields for each \(B>1\) realizes all these ranges.
\end{proposition}
\begin{proof}
First for one input and arbitrary coefficients \(c_i\)
in the field, at every distance,
\[
          d\Big(\sum c_i x^{p^i}\Big)
                       =\max_i |c_i|d(x)^{p^i}=S .
\]
The upper bound is immediate. If \(S>0\), translate \(x\)
by an approximant from \(H\) so close that all terms above
the largest maximizing index have norm below \(S\). Discard
them and scale input and output by divisors of norms \(d(x),S\).
The top coefficient is now a unit and the input distance is
one, so Theorem~\ref{eq:gaussapprox} gives equality.

A unit minor for the linear input columns makes them coordinate
columns by an integral row change with integral inverse.
Thus \(E=D\) for a linear system. With exactly one nonlinear
input \(X\) its top column retains norm one off the linear
block by the isometry. The preceding formula gives
\(E\ge d(x)^Q\), and all other input distances are at most
\(\max(E,d(x))\), proving the lower bounds.

For independent reduced columns take a left integral inverse
on the top matrix. Modulo the \(H^\circ\)-module of elements
of distance at most \(E\), the lower powers
\(x_l^{p^i}\), \(i<d_l\), span a Frobenius-stable module
containing all inputs, by that inverse. The error module
is stable since \(E\le1\). With \(R=\sum d_l\), any one
input and its next \(R\) powers therefore satisfy a linear
relation modulo errors with integral coefficients of maximum
norm one. Indeed take a normalized relation on their \(R+1\)
vectors of length \(R\). The scalar formula yields
\(E\ge d(x_l)^{p^R}\), proving the last lower bound.

For attainment take \(H=\overline{J_1(b)}\) for a single
unit Gauss variable, with \([J_1:J_1^p]=B/p\). One may use a
Hahn field of all real exponents with coefficient field rational
of the required rank over \(\mathbf F_p\). In a spherical
immediate extension there is an element of distance one.
Indeed choose scalars with \(|a_i|\downarrow1\) strictly.
The closed balls at \(s_n=\sum_{i\le n}a_i b^i\),
\(i\ge0\), of radii \(|a_{n+1}|\), are nested. A common
point cannot be within one of a fraction \(g/h\) in \(b\)
with \(\|h\|=1\). For large \(n\), the coefficient in
degree \(n\) of \(hs_n-g\) has norm \(|a_{n-j}|\) for the
last unit coefficient index \(j\) of \(h\), exceeding
\(|a_{n+1}|\). Scaling realizes arbitrary distances.

This example also disproves strict descent with weak output
bound by taking the identity polynomial, or without the top
isometry by multiplying it by a small scalar. Without
immediacy, take \(b=x^p-x\) for unit Gauss \(x\), enlarging
to \(\overline{J_1(x)}\). Translation by one forces
\(d(x)=1\), yet \(x^p-x\in H\).

The one nonlinear input alone gives any prescribed
\(e\in[D,D^{1/Q}]\) using \(X^Q+aX\) with
\(|a|=e/D^{1/Q}\). For the independent case order inputs with
\(q_1=Q\), \(q_m=\min q_l\) and take
\[
        X_1^{q_1},\qquad X_i^{q_i}-X_{i-1}\quad (2\le i\le m).
\]
Its top matrix is integral lower triangular with unit diagonal.
Start with \(d(x_m)=D^{1/q_m}\) and set
\(x_{i-1}=x_i^{q_i}\). Then \(E\) is the lower endpoint.
Adding to \(x_1\) an element of distance \(e\) in the
claimed interval preserves \(D\), gives the second output
distance \(e\), and leaves the first at most \(e\).
This also settles the case of one nonlinear and several
linear inputs, for which \(m\) outputs are necessary.

To see the minimum, compare dimensions over \(H^Q\)
of the top map. Conversely, in decreasing order of lengths
pack consecutive intervals of lengths \(B^{-d_l}\) starting at
zero. Each lies in one unit interval with endpoints aligned
to its length. Use one output per unit interval. Identify
the successive \(d_l\) digits inside that interval with
\(p\)-box indices \(I_a\) for an orthonormal basis \(w\)
of \(H\), and insert
\(w^{\sum_{a=1}^{d_l}p^{a-1}I_a} X_l^{q_l}\)
there. The \(Q\)-box supports in one output are disjoint
because no word extends another, giving the isometry.

When there are two nonlinear inputs the last interval, for
power \(Q\), can always share its output with another such
interval. If it starts at a unit boundary move another to the
right end of this unit interval, since both lengths are at
most half. Write these terms as \(aX^Q+cY^q\), subtract
\(X\) in this output and put all other inputs zero. Choose
\(d(y)=D^{1/q}\) and translate so \(|y|^q<D^{1/Q}\).
The contraction \(z\mapsto az^Q+cy^q\) on the ball
of radius \(|y|^q\) has a fixed point \(x\). Adding to
\(x\) an element of distance \(e\le D^{1/Q}\) preserves
\(D\) and gives output distance \(e\), since \(e^Q<e\)
for \(e>0\). For \(q=Q\) and two inputs one can add an
output \(\epsilon Y^Q\) with \(0<|\epsilon|<1\).
The top matrix then has full rank over \(H\), yet at the
fixed point \(E=|\epsilon|D\) can be arbitrarily small.
\end{proof}

\subsection{Transporting the frame}

\begin{theorem}[The frame over a finite extension]\ResultNode{The frame over a finite extension}\label{eq:flatmatrix}
There is a lower triangular matrix \(A'\) over a finite
separable extension \(H/C_0\) in \(G\), with the diagonal
of \(A_F\), such that both transitions between \(A'\) and
\(A_F\) are integral.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{eq:shiftpair} to \(G\) over \(C_0\),
using the last assertion of Theorem~\ref{eq:groundmotion}.
Take for \(H\) the finite extension obtained there.
The tuple \(w_0=(\kappa u,b)\) is an orthonormal \(p\)-basis
of \(C_0\) and \(G\), hence also of \(H\), by independence
in \(G\) and equality of degrees over powers under finite
extension. Write \(A=A_F\) with diagonal matrix \(D_0\).
Apply Theorem~\ref{eq:simtrans} to \(D_0^{-1}A\) with
weights \(|(D_0)_{ii}|^{-1}\), since \(D_0\) lies over
\(P_0\subset H\). Thus for \(r_n>1\) decreasing to one
there are \(A_n\) over \(H\) with the same diagonal
and both transitions bounded by \(r_n\), taking the
distance bound sufficiently near one for every entry.

Take a spherical immediate extension \(M_1/H\) as in
Lemma~\ref{eq:immediate}. With the same diagonal there is
a matrix \(F\) over \(M_1\) such that
\[
              \|FA_n^{-1}\|,\ \|A_nF^{-1}\|\le r_n .
\]
Indeed take the contractive \(H\)-linear retraction into
\(M_1\) fixing \(H\) constructed in Theorem~\ref{eq:simtrans}
on \(G\) and apply it to \(A\) entrywise to get \(F\).
This gives the first bound. The inverse bound follows by
inserting \(A_N\) in \(A_nF^{-1}\), using
\(\|A_nA_N^{-1}\|\le r_n r_N\) and the geometric inverse
on \(FA_N^{-1}\), then letting \(N\to\infty\).

In the projective tensor norm of \(G\otimes_H M_1\),
\(S_1=AF^{-1}\) and its inverse are integral, by insertion
of \(A_n\) and passage to the bound one. We will reduce
this identity in a field where \(\widetilde G\) still has
its original \(p\)-independence. To see that such a field
exists use the proof of Lemma~\ref{eq:pairs} with the two
different factors and extract an arbitrary box coordinate
\(L_1\) by
\[
 x\otimes y\longmapsto
 \sum_{I+J\equiv L_1\bmod p}
 x_I\otimes w_0^{(I+J-L_1)/p}y_J .
\]
The same carry rule gives balancing and
\(\|\sum_I w_0^I z_I^p\|_\pi=\max_I\|z_I\|_\pi^p\).
Thus the reduction of the integral tensor ring is reduced
and the box stays independent over powers. Localize at
any minimal prime. This gives a field, and independence
persists by clearing denominators and multiplying by
the \(p\)-th power of an annihilator outside that prime.
Both residue fields embed since the original fields embed
isometrically. In this common field \(\widetilde J\)
also retains its \(p\)-independence since \((u,b)\) is
another orthonormal basis on \(G\).

Let \(W\) be the normalized wedge of a monic triangular
basis of the wound reduced relation space. Use an integral
lift \(\widehat W\) as in Theorem~\ref{eq:window}, and write
\(L(g)\) for substitution of \(gX\) on the exterior power.
For a pair \(\sigma,\sigma'\) on \(G\) over \(H\), write
\(D_1=\sigma(A)\sigma'(A)^{-1}\). There is a common \(c<1\)
with
\[
       |L(D_1)\sigma(\widehat W)-\sigma'(\widehat W)|\le c .
\]
Indeed the pair agrees on all relation rows and \(D_1\)
is integral unitriangular. The complementary components
in the proof of Theorem~\ref{eq:window} have the same
strict bound \(\delta\) at transition norm one. Taking
wedges gives the estimate up to an integral scalar on the
second wedge. Increase the bound below one to include
all coordinates above the leading index of \(\widehat W\)
and normalize its leading coordinate to one. Triangularity
at that index puts the scalar within the same bound of one.

Consequently \(L(AA_n^{-1})\widehat W\) differs from
a vector \(Z_n\) over \(H\) by at most a fixed \(c'<1\)
for all large \(n\). Indeed applying \(L(\sigma'(A)A_n^{-1})\)
to the last inequality costs at most \(r_n^D\) for a fixed
polynomial degree \(D\). This bounds the differences under
all pairs, hence the projective norm of each corresponding
\(x\otimes1-1\otimes x\) by Lemma~\ref{eq:pairs}.
Projection on the line of \(1\) in the first factor, with
arbitrarily small loss on each finite presentation, bounds
\(\operatorname{dist}(x,H)\) by that norm. Take \(c<c'<1\).

Now \(L(S_1)\widehat W\) agrees on reduction with a vector
over \(M_1\), since the approximants
\(L(A_nF^{-1})Z_n\) have error at most \(c'r_n^D\).
Write \(W_F\) for this reduction over
\(\widetilde{M_1}=\widetilde H\). In the common field
constructed above it equals \(L(\bar S_1)W\), so by the
pivot minors represents a space over \(\widetilde H\).
This space is wound. Indeed the common field is separable
over \(\widetilde J\) by the basis test. A polynomial
curve in the new stabilizer over a separable closure of
\(\widetilde H\) would, after extension to the separable
closure of that common field and conjugation by \(\bar S_1\),
give one for \(W\) over a separable extension of
\(\widetilde J\). Specialization as in Theorem~\ref{eq:covariant}
contradicts woundness.

Use the sequence argument of Theorem~\ref{eq:exact} from
its determinant-line assertion onward, for \(H\subset M_1\)
and \(g_n=FA_n^{-1}\). Its hypotheses are satisfied.
The class \(g\) is integral lower unitriangular,
\(g_n^{-1}g_m=A_nA_m^{-1}\) lies over \(H\), and
\(L(g)W_F\) lies over the sequence algebra of \(H\).
For the last claim take one fixed lift from the approximants
over \(M_1\). Its error from \(L(S_1)\widehat W\) is
strictly below one. Applying \(L(g_n)\) retains a uniform
strict bound eventually, while
\(L(g_n)L(S_1)\widehat W=L(AA_n^{-1})\widehat W\)
was already within \(c'\) of \(Z_n\). The strict additive
approximation is Theorem~\ref{eq:gaussapprox}.
We obtain \(A'\) over \(H\) with both transitions to \(F\)
integral. Comparing first with \(A_n\) in \(M_1\) and
then with \(A\) in \(G\), and letting \(r_n\) decrease
to one, proves the assertion.
\end{proof}

\subsection{An extra independent direction}

\begin{theorem}[Independence on the larger vertical disc]\ResultNode{Independence on the larger vertical disc}\label{eq:flatindependent}
For every universal \(\Psi\) on \(K\) over \(B\) at \(\eta\)
the \(J_*\)-span of \(\Psi(K)\) contains \(m\) integral
series algebraically independent after coefficient reduction.
We allow extension to the chart field \(Q\).
\end{theorem}
\begin{proof}
Use the lift \(R\) of Theorem~\ref{eq:flowchart}. In
particular \(R(b)=b+f\), where \(\bar f\ne0\) by
Corollary~\ref{eq:goodline}. By universality there is an
integral centred substitution taking \(\Psi\) to the
old closed fibre on \(K\) in \(m-1\) variables.
After substitution \(R_0\) fixes \(b\) since the old
system fixes \(t_\ell\). It thus fixes \(G\) by comparison
on \((\kappa u,b)\).

The old frame \(x=A_F\eta(h)\) has the property that the
reductions of \(R_0(x_i)\) generate an algebra over
\(\widetilde Q\) containing \(m-1\) independent elements.
Indeed the old simultaneous Gauss units of \S\ref{eq:building}
are values on \(J[L]\), and their values are restricted.
Represent their preimages by integral restricted series
in the frame and truncate on reduction. This recovers
their independent reductions, also after extension of
the residue field. The property persists for
\(x'=A'\eta(h)\) by Theorem~\ref{eq:flatmatrix}, since
\(R_0\) fixes the two integral transition matrices.

Write \(L_* = J_*(L)\). Then \(b=(a_\ell-\kappa a_\ell)/\lambda\)
belongs even to \(J_*[L]\), so \(C_0\subset\overline{L_*}\).
Each \(x_i'\) is integral and algebraic over \(\overline{L_*}\).
Thus its residue is algebraic over \(\widetilde{L_*}\),
by reducing an equation normalized by a largest coefficient.
The lift \(R\) induces an embedding of \(\widetilde N\)
into formal series over \(\widetilde Q\) by contractivity
and its constants. In the algebra generated by the images
of \(\bar x_i'\) take \(m-1\) elements remaining independent
after the indicated substitution. Adjoining the image of
\(\bar b\) minus the scalar \(\bar b\) gives \(m\) independent
elements. Indeed the last is nonzero but vanishes on
substitution. Divide any relation by its smallest power
of this element in the domain before substituting.

The field generated over \(\widetilde Q\) by the image
of \(\widetilde{L_*}\) thus has transcendence degree at
least \(m\). It is generated by images of integral elements
of \(J_*[L]\), since a fraction can be scaled to have
denominator of norm one. Choose \(m\) independent elements
from these generators. Their series lifts under \(R\)
belong to the stated span because \(R\) fixes \(J_*\).
\end{proof}

\begin{corollary}[The starting algebra]\ResultNode{The starting algebra}\label{eq:shifted}
Over a sufficiently large chart field \(Q\), the four
conditions of \S\ref{eq:building} hold with coefficient
field \(J_*\), algebra \(A=\overline{J_*[L]}\), total
field \(N\), Taylor map \(\tau\) and tuple \(S'\).
The shortened base is \(B=k(t_1,\ldots,t_j)\), the
vertical dimension is \(m=n-j\), and the coefficient field
still has \(p\)-degree \(\ell=j+1\). Its induced actions
fix the increment of \(\kappa a_\ell\). For every
\(l\in L^\times\) there is \(c\in J_*\) with
\(|l-c|<|l|\).
\end{corollary}
\begin{proof}
Apply Theorem~\ref{mx:disc} to the single universal
vertical system on \(K\) over \(B\). Its three hypotheses
are the uniform estimate on the ground basis in
Theorem~\ref{eq:groundmotion}, independence in
Theorem~\ref{eq:flatindependent}, and the individual
coefficient bounds in the proof of
Proposition~\ref{mx:radial}. The last argument uses only
that the first \(s\) entries lie in \(B\). Thus no model at
the shorter level is required. Enlarge \(Q\) as necessary. An integral change
with integral inverse preserves independent reductions,
so the resulting closed system retains the \(J_*\)-span
condition. Its lift and the actions are given by
Theorem~\ref{eq:flowchart}, and closed-point homogeneity by
Proposition~\ref{mx:discaction}.

On the old ground \(C\) use \(\kappa\alpha\), within a
uniform strict error of \(\eta\) by Theorem~\ref{eq:groundmotion}
and the original anchor bound. One may now put the entire
ground basis in the moving list. Lemma~\ref{eq:shiftres}
gives the required separable closure of residues.
In condition 1 of \S\ref{eq:building} the length of
\(t_b\) is now \(j\), whereas the independent coefficient
basis \(\kappa u\) has length \(j+1\). In particular the
box at the end of Lemma~\ref{eq:hullfield} has length
\(j+1+m\), as does the absolute basis of \(N\). The graded expansion
still gives the one-power approximation of
Proposition~\ref{gl:leadscalar} since the first \(s\) entries
are fixed by \(\kappa\). Theorem~\ref{eq:affinoid} gives
the required finite generation of the residue algebra.
The proposition now gives the last assertion.
\end{proof}
\clearpage
\section{The line with no visible coefficient}\label{mx:invisible}

Suppose the expansion of Proposition~\ref{eq:flow} has
\[
       U(T)=\psi_T(u)-u,\qquad |[T^h]U|<1\quad(h>0).
\]
Every positive coefficient disappears in the residue field.
There are two points to the argument. First, the supremum of
their norms is nevertheless one. This controls all the
displacements on a certain algebra after moving the centre.
Second, the movement becomes an actual translation on one
element of that algebra. Truncating at a high Frobenius power
then leaves an action on the relations which can be realized
by polynomials.

\subsection{The radius of the line}

\begin{lemma}[The supremum at the endpoint]\ResultNode{The supremum at the endpoint}\label{mx:radius}
In either case of Proposition~\ref{eq:flow},
\(\|U\|=1\).
\end{lemma}
\begin{proof}
Suppose \(\|U\|\le c<1\), \(c>0\). Let \(G\) be the
completed fraction field of \(B_1(P)\) in \(T\), and
\(G_0=\overline{P(T)}\). The tuple \(U\) is an open
point over \(G\) with
\(\gamma(U)=a+\lambda T e_\ell\), since the substitution
converges in norm. Any two isometries of \(G\) over \(G_0\)
give the same point, by injectivity of \(\gamma\) over
large extensions. Both fields have orthonormal \(p\)-basis
\(T\) by the exponent calculation of Theorem~\ref{mx:compare}
applied to polynomials and bounded series. Thus the pair test
of Lemma~\ref{eq:pairs} puts each \(U_i\) in \(G_0\).

This alone would permit rational functions with poles on the
boundary. Iteration forces decay. Write \(u_m=[T^m]U_i\)
for a fixed component. Positive coefficients of \(\psi_T(y)\)
have norm at most \(c|y|\) by substitution in \(\theta(y)\).
Iteration gives
\[
 |u_m|\le c|u_{m-h}|\quad
       (0<h<m,\ \tbinom{m}{h}\ne0\text{ in }P).
\]
If \(D=\limsup_m |u_m|>0\), fix \(cD<D'<D\).
For every \(q=p^b\), all sufficiently large indices with
\(|u_m|>D'\) are divisible by \(q\). Otherwise take
\(h=p^i<q\) at a nonzero digit of \(m\). Its binomial
coefficient is nonzero by expanding \((1+T)^m\) using
the digits, whereas \(|u_{m-h}|\le D'/c\) eventually.
Approximate \(U_i\) rationally, writing
\(\|B U_i-A\|<D'\) for polynomials with \(\|B\|=1\).
Take \(q>\deg B\) and a unit coefficient \(B_l\). For
arbitrarily large such \(m\), only \(B_l u_m\) has norm
above \(D'\) at degree \(m+l\), a contradiction. Thus
\(U\) is restricted.

The continuation principle in Lemma~\ref{eq:continuation}, at \(f=T,\ R=1\), gives
a radius above one at which \(U\) is still strictly inside
the unit ball. This contradicts maximality.
\end{proof}

\subsection{An exact estimate on every bounded arc}

Pass to the chart of \ref{eq:shifted}, with ambient field
\(Q\), starting field \(J_*=\kappa(J)\) and
\(A=\overline{J_*[L]}\). Recall that the extra Gauss
coordinate \(b\) has norm one and
\[
    \kappa(a_i)=a_i\quad (i<\ell),\qquad
    \kappa(a_\ell)=a_\ell-\lambda b.
\]
Thus \(b\in A\). The total Taylor map \(\tau\) on \(N\)
has variables for \(\varepsilon\) and \(b\). Its restriction
to \(L\) is independent of the last variable and gives
virtual coordinates on \(K\).

For a contraction \(f\) into bounded series with identity
constant on a subring \(R\subseteq A\), put
\[
     d(f,R)=\sup_{y\in R,\ y\ne0}
                        \frac{\|f(y)-y\|}{|y|},\qquad
     G(t)=\sup_{i,h>0}|[T^h]U_i|t^h\quad(0\le t\le1).
\]
The supremum is over all \(\ell\) entries.

\begin{proposition}[Displacement on the starting algebra]\ResultNode{Displacement on the starting algebra}
\label{mx:arcdisplacement}
Let \(q=p^M\) and \(L,A^q\subseteq C\subseteq A\) for
any subring \(C\). Let \(f:C\to B_d(Q)\) be a contractive
homomorphism with identity constant term. Define
\[
  \alpha=d(f,J_*^q),\quad \delta=d(f,L),\quad
                      c=\max(\alpha^{1/q},\delta).
\]
Form \(F(y)\) by taking \(q\)-th roots on coefficients
of \(f(y^q)\) for \(y\in A\), and put \(z=F(b)-b\). Then
\[
 \begin{aligned}
   c&=\max(\delta,G(\|z\|)),\\
   d(F,A)&=\max(\delta,\|z\|),\\
   \max(\alpha,\delta)&\le d(f,C)\le d(F,A)\le G^{-1}(c).
 \end{aligned}
\]
Here \(G\) is an increasing homeomorphism of \([0,1]\)
with \(G(t)\le t\). If \(\alpha^{1/q}>\delta\), then
\(d(F,A)=G^{-1}(c)\) and \(d(f,C)\ge G^{-1}(c)^q\).
\end{proposition}
\begin{proof}
The first assertion about \(G\) follows from
Lemma~\ref{mx:radius}. On strict subintervals the tails
decay locally uniformly, and the left limit at one is one
by taking each term separately. For \(0<t<t'\le1\),
\(G(t')\ge (t'/t)G(t)>G(t)\).

The map \(F\) is contractive with identity constant. On \(C\)
it is \(f\) with all variables raised to the \(q\)-th power.
Thus \(d(F,L)=\delta\) and \(d(F,J_*)=\alpha^{1/q}\).
Factor \(F|_L\) through the virtual coordinates by an
integral centred tuple \(v\). Then \(\|v\|=\delta\).
Indeed the upper bound on that displacement is immediate
from the Taylor coefficient bounds. For the reverse bound
use the virtual generation of each variable in a box of
side \(p^a\) with any cost \(r>1\), as in
Theorem~\ref{mx:triangle}. After substitution, every positive
coefficient through total degree \(p^a-1\) is bounded by
\(r\delta\), since the discarded terms have at least
degree \(p^a\). Let \(a\) grow and \(r\) decrease to one.

In fact \(F(y)=\tau(y)(v,z)\) for all \(y\in A\).
The two maps agree on \(L,b,\lambda\), the last by perfection
of \(P_0\), hence on \(\kappa(a)\) and thus on \(J_*\)
by uniqueness on a \(p\)-basis. Pass to the closure by
contractivity. Testing on \(L\) and \(b\) now gives the
identity for \(d(F,A)\). The norm of the increment of
\(\kappa u\) is \(d(F,J_*)\), by the orthonormal expansion
in that basis. In \(\tau(\kappa u)(v,z)-\kappa u\), dropping
the variables \(v\) costs at most \(\delta\). The remaining
tuple is \(\kappa_* U(-z)\), since the shift in \(b\) alone
acts on \(\kappa(a)\) by subtracting \(\lambda z\) in
the last position, fixing the others, and a basis determines
the entire formal map.

For any bounded one-variable series \(R\), substitution by
a centred integral tuple of one entry \(z\) gives
\(\|R(z)\|_t=\sup_h |R_h|\|z\|_t^h\) on every inner
radius \(0<t<1\). For \(z\ne0\), normalize its rescaling
by a maximal coefficient. The resulting nonconstant reduced
polynomial gives an injective substitution on polynomials
in one variable, so there is no loss at the maximum for
the weighted outer series. The case \(z=0\) is immediate.
Let \(t\uparrow1\) and apply this to \(\kappa_*U(-z)\).
This proves the formula for \(c\), including unattained
suprema. The inequalities follow, using \(b^q\in C\) for
the last lower bound.
\end{proof}

The upper bound is sharp for prescribed bounds
\(\alpha\le\alpha_0,\ \delta\le\delta_0<1\) with
\(\delta_0\le\alpha_0^{1/q}<1\). Use \(C=A\) and
\(f=\tau(\,\cdot\,)(0,d_0 T)\), with
\(|d_0|=G^{-1}(\alpha_0^{1/q})\). This fixes \(L\), has
displacement \(G(|d_0|)\) on \(J_*\), and moves \(b\) by
\(d_0T\). Its series are even restricted. In particular
when \(c<1\) in the proposition, every integral element
of \(C\) has constant reduction on the arc.

\subsection{Polynomial coordinates in high Frobenius degrees}

We next isolate the algebraic reason for a high truncation.
The residue field on the base may be imperfect. A formal
additive group action there need not initially produce the
polynomial parameter required by Theorem~\ref{eq:curve}.

\begin{theorem}[The support rings of additive series]\ResultNode{The support rings of additive series}
\label{mx:additivesupport}
Over any field \(E\) of characteristic \(p>0\) let \(z\)
be a nonzero finite tuple of additive formal series and set
\[
                 B_M=E[z]\cap E[[T^{p^M}]] .
\]
For all sufficiently large \(M\), \(B_M\) is a polynomial
ring in algebraically independent additive polynomials
in \(z\). If \(z_*\) has least order \(p^e\) among the
entries, \(E[z]\) is free over each \(B_M\) on the first
\(p^{\max(M-e,0)}\) powers of \(z_*\), starting at one.
Over a perfect field the polynomial assertion holds at
every \(M\). In general one finite purely inseparable
extension suffices for all \(M\).
\end{theorem}
\begin{proof}
Formal additivity implies support on powers of \(p\), by
the binomial test in Lemma~\ref{gl:additive}. For \(M>e\)
kill the coefficients of each entry at orders \(p^{e+i}\)
successively for \(0\le i<M-e\) by subtracting multiples of
\(z_*^{p^i}\). The remainders and \(z_*^{p^{M-e}}\) belong
to \(B_M\). Over the algebra they generate, powers of \(z_*\)
up to exponent \(p^{M-e}-1\) span \(E[z]\). They are independent
even over \(B_M\) since the orders of nonzero summands have
distinct residues modulo \(p^M\). This proves freeness and
identifies the generated algebra with \(B_M\). For \(M\le e\)
we have \(B_M=E[z]\). Grouping the expansions over \(B_{M+1}\)
also shows that for \(M\ge e\), \(B_M\) is free on the first
\(p\) powers of \(z_*^{p^{M-e}}\) over \(B_{M+1}\).

Put \(V_d=\langle z_i^{p^a}:0\le a\le d\rangle_E\),
\(V_{-1}=0\), and \(V=\bigcup_d V_d\). The dimensions
of \(V_d/V_{d-1}\) decrease weakly as powers of basis lifts
span the next quotient. After stabilization at \(d_0\), the
powers of independent classes stay independent in the next
quotient by extending them to a basis. Choose \(M\) so large
that \(U=V\cap E[[T^{p^M}]]\) misses \(V_{d_0}\) except at
zero. Finitely many coefficients separate that finite space,
whose constants vanish. In the successive quotient images
of \(U\cap V_d\), retain the powers of the preceding basis
lifts and extend by new representatives. Their dimensions
are nondecreasing and bounded by the stabilized dimension,
so only finitely many new representatives \(y_i\) occur.
All \(y_i^{p^a}\) together form a basis of \(U\) by the
filtration. The first paragraph shows \(B_M=E[y]\), since
its generators there all belong to \(U\).

For a polynomial relation of smallest degree on \(y\),
subtract its values in the two individual blocks from its
value on their sum. The resulting polynomial has smaller
degree in each block and vanishes upon substitution of
\(y(T),y(S)\). Monomials of smaller degree on either tuple
are independent, hence so are their pairwise products, by
reading coefficients first in \(S\). Thus the relation
is additive and is a linear combination of the displayed
basis elements of \(U\), impossible.

Descend one step from polynomial additive generators \(y\)
of \(B_{M+1}\), \(M\ge e\). For \(x=z_*^{p^{M-e}}\)
the sole extra relation is \(x^p=P(y)\) by freeness,
with \(P\) additive by the two-block test. Its linear part
is nonzero by order \(p^{M+1}\). Take roots of the finitely
many coefficients in the higher terms and subtract their
polynomial \(p\)-th root from \(x\). The resulting equation
eliminates a linear coordinate among the \(y_i\), leaving
additive polynomial generators again. Intersections in the
definition of \(B_M\) commute with extension of the constants,
since any finite list of scalar coefficients can be expanded
on a linearly independent list over \(E\). Finitely many
steps prove the last two assertions.
\end{proof}

\begin{example}[Delayed polynomiality]\ResultNode{Delayed polynomiality}\label{mx:russell}
For \(a\in E\setminus E^p\), take \(z=(T,x)\) where
\(x+a x^p=T^{p^N}\), \(N\ge1\), with \(x\) solved recursively
and centred. Its order is \(p^N\) and it is additive.
The support calculation gives at \(0\le M\le N\)
\[
           B_M=E[x,Y]/(Y^{p^{N-M}}-x-a x^p),
                    \qquad Y=T^{p^M}.
\]
Freeness over \(E[x]\) follows using distinct orders modulo
\(p^N\). These are Russell's forms
\cite[Theorem 2.1 and Corollary 2.3.1, pp.~530--533]{mxRussell},
whose minimal splitting field is \(E(a^{1/p^{N-M}})\).
The same obstruction works for polynomiality as an algebra.
If the ring over an extension is polynomial in \(t\), then
\(x\) has degree \(q=p^{N-M}\) by freeness. For \(q>1\),
all its positive degrees below \(q\) vanish successively
by the equation. The coefficient of degree \(q\) is a
nonzero \(q\)-th power, and the coefficient of degree \(pq\)
in \(a x^p\) is a \(q\)-th power as well. Thus \(a\) must
be a \(q\)-th power. Conversely for \(a=c^q\) the substitutions
\(x=t^q,\ Y=t+c t^p\) generate the polynomial algebra by
solving down from \(t^q\), and give an isomorphism by equal
free ranks. The level \(M=N\) eliminates \(Y\) directly.
Thus the first polynomial level can be arbitrarily late.
\end{example}

\begin{corollary}[Unwinding a formal matrix]\ResultNode{Unwinding a formal matrix}\label{mx:formal}
Let \(g(T)\) be lower unitriangular over \(E[[T]]\) with
\(g(T+S)=g(T)g(S)\), \(g(0)=1\). There is a threshold
depending only on \(g\) with the following property. For
any \(M\) above the threshold let \(s(T)\) be a polynomial
matrix expression in \(g(T)\), of any size, supported on
multiples of \(p^M\). Suppose it is lower unitriangular,
\(s(0)=1,\ s\ne1\), and its substitution stabilizes a
space of polynomials of bounded degree over \(E\). Then that
space is unwound over \(E\) itself.
\end{corollary}
\begin{proof}
By symmetry the coefficient matrices commute. Since \(g^p=1\)
each positive coefficient has \(p\)-th power zero. They
generate a commutative nilpotent algebra \(V\) without
unit in the strictly lower matrices, with \(v^p=0\)
for each \(v\in V\). Take a basis \(v_i\) adapted to the
powers of \(V\). The polynomial map
\[
           (z_i)\longmapsto
            \prod_i\left(\sum_{h<p} z_i^h v_i^h/h!\right)
\]
is an additive group isomorphism onto \(1+V\) with polynomial
inverse. Each factor adds its parameters by the binomial
rule. Recover the coordinates successively modulo \(V^2\),
then \(V^3\) and so on, removing the already known factors
by their inverses. These identities work over formal series.
Thus \(g(T)\) has additive coordinates \(z(T)\). If \(g=1\)
the hypotheses on \(s\) are impossible.

Use Theorem~\ref{mx:additivesupport} for the threshold on
this tuple. The entries of \(s\) are polynomials in the
independent \(y_i\) there. All triangular and stabilization
identities still hold in the polynomial ring, since they
are detected on finitely many complementary coordinates in
the degree bound. The matrix is the identity at zero and
nonconstant. Specializing the successive \(y_i\) to powers
\(T^{b^i}\), with \(b>1\) greater than every individual
degree, separates all monomials in the matrix. This gives
the required nonidentity polynomial curve.
\end{proof}

\subsection{The truncation and the actions on its kernel}

Use the chart of \ref{eq:shifted} with coefficient field
\(J_*\), keeping the structural maps of \S\ref{gl:hulls}
in the form
\[
    \sigma:O=B_\ell(Q)\to\mathcal R,\qquad
    \tau:A\to\mathcal R,\qquad
    \tau|_{J_*}=\sigma\theta_* .
\]
Here \(\theta_*\) is Taylor expansion in \(u_*=\kappa u\).
For each isometric automorphism \(h\) of \(Q\) fixing \(L\)
there is the induced action \(H\) of \ref{eq:shifted},
fixing \(\tau(L)\) and the increment
\(\tau(\beta_*)-\sigma(\beta_*)\), where
\(\beta_*=\kappa(a_\ell)\) and \(\sigma(\beta_*)\)
uses the constant series. On constants in \(\sigma(O)\)
it acts by \(h\).

Define \(\Psi(y)=\tau(y)(0,T)=\sum_i D_i(y)T^i\) on \(A\).
It fixes \(L\) and sends \(b\) to \(b+T\). On \(J_*\),
\[
                 \Psi(\kappa y)=\kappa_*(\psi_{-T} y)
\]
as verified on the basis \(a\) of \(J\). Thus \(\Psi\)
has coefficients in \(A\), by generation and continuity.
The same argument gives the additive iterative law on
the closure, in particular
\(D_iD_l=\binom{i+l}{i}D_{i+l}\). If the line is
invisible, then
\[
             |D_i(y)|<|y|\qquad(y\in J_*^\times,\ i>0).
\]
Indeed in \(\theta(y')(U(-T))\) for \(y=\kappa y'\),
each summand in a fixed positive degree contains a
strictly small coefficient from \(U\).

For \(q=p^M\) take the closed subring
\[
           C_q=\{y\in A:D_i(y)=0\text{ for }0<i<q\}.
\]
It contains \(L,A^q\) and is the fixed algebra for
\(\Psi\) modulo \(T^q\).

\begin{proposition}[Integral coordinates and approximation]\ResultNode{Integral coordinates and approximation}
\label{mx:hiddenslice}
The homomorphism
\[
       C_q[X]/(X^q-b^q)\longrightarrow A,\qquad X\mapsto b
\]
is isometric in the coefficient maximum on representatives
of degree below \(q\). It exhibits a torsor for the additive
group \(T^q=0\), also on unit balls and on reduction.
For an invisible line there is an isometry
\(\iota:J_*\to C_q\) uniformly near the inclusion.
For each \(y\in C_q^\circ\), \(H\tau(y)\) can be approximated
to error strictly below one by finite sums
\[
                 \sum_i\sigma(f_i)\tau(m_i),
                      \qquad f_i\in O^\circ,\quad m_i\in C_q^\circ .
\]
\end{proposition}
\begin{proof}
Set \(\pi(y)=\sum_{i<q}(-b)^iD_i(y)\).
This is a contractive \(C_q\)-linear projection to \(C_q\).
Indeed applying \(\Psi\) modulo \(T^q\) gives in degree
of operator \(D_{i+l}\) the multipliers
\((-(b+T))^iT^l\binom{i+l}{i}\), \(i,l<q\). When
\(i+l\ge q\) a base-\(p\) carry makes the binomial zero,
and for each smaller sum \(d=i+l\) the result is \((-b)^d\).
Similarly
\[
          y=\sum_{i<q} b^i\pi D_i(y),\qquad
            \pi D_i(b^l)=\mathbf 1_{i=l}\quad(i,l<q),
\]
by the same cancellation with \(b,-b\). These are mutually
inverse contractions, giving the assertions on norms,
integral elements and reduction. The tensor square has
the second generator \(X_2=X_1+T\) with just \(T^q=0\)
over the first copy, proving the torsor assertion by
faithful freeness. This projection is generally not a ring
map. For \(q>1\) it kills \(b\) and fixes \(b^q\ne0\).

Under invisibility the tuple \(\pi(u_*)-u_*\) has norm
strictly below one, by the finitely many coefficient bounds.
Evaluating \(\theta_*\) there gives the desired uniformly
near isometry \(\iota\). Indeed \(\Psi\iota\) and \(\iota\)
agree modulo \(T^q\) on \(u_*\) and \(J_*^q\), hence on
all of \(J_*\), so that \(\iota\) takes values in \(C_q\).

To prove the approximation, extend \(\Psi\) modulo \(T^q\)
to a contraction
\(\widehat\Psi:\mathcal R\to\mathcal R[T]/(T^q)\).
On \(O\) use the substitution \(\partial\) fixing \(Q\)
and sending
\[
              X_i\longmapsto X_i+
                \sum_{0<l<q}\theta_*(D_l u_{*,i})T^l .
\]
All added coefficients have norm at most one common
\(r<1\). Each output coefficient involves only finitely
many input coefficients since \(T^q=0\). Thus
\(\|\partial f-f\|\le r\|f\|\). Also
\(\partial\theta_*=\theta_*\Psi\bmod T^q\) on \(J_*\),
again by testing the basis and the powers. On dense sums
the formula
\[
 \widehat\Psi\left(\sum_i\sigma(f_i)\tau(m_i)\right)
          =\sum_i\sigma(\partial f_i)\tau(\Psi(m_i))
                                             \pmod{T^q}
\]
is therefore compatible with rewriting on an orthonormal
basis of the finite \(J_*\)-span of the \(m_i\in A\).
After rewriting the maximum of the coefficient norms is
exactly the input norm by Theorem~\ref{eq:series}. This
proves contractivity and independence of all presentations,
hence the extension by continuity.

On \(\tau(A)\), \(\widehat\Psi H\) agrees with
\(H\widehat\Psi\) followed by the rescaling
\(T\mapsto \sigma(\lambda/h(\lambda))T\).
Indeed the two maps agree on \(\tau(L)\) and \(\tau(J_*^q)\).
Moreover
\[
       H\tau(\beta_*)=\tau(\beta_*)+
                                  \sigma(h(\beta_*)-\beta_*)
\]
by invariance of the increment. The first map adds
\(-\sigma(\lambda)T\) to that value, as does the rescaled
second. The remaining entries of the basis \(\kappa(a)\)
belong to \(L\), so the \(q\)-box gives agreement on
\(\tau(J_*)\) and density on all of \(\tau(A)\).

It follows that \(H\tau(y)\) is fixed by \(\widehat\Psi\)
when \(y\in C_q\). For integral \(y\) approximate this
element to error below one by a finite sum with integral
\(f_i,m_i\) using Proposition~\ref{gl:hullring}. Apply
\(\widehat\Psi\) and evaluate the representatives of degree
below \(q\) linearly at \(-\tau(b)\). Both operations are
contractive and their composite fixes the target. Replacing
\(\partial f_i\) by \(f_i\) costs at most \(r<1\).
The resulting sum uses \(\pi(m_i)\in C_q^\circ\), as required.
\end{proof}

\begin{theorem}[An invisible line gives the polynomial family]\ResultNode{An invisible line gives the polynomial family}
\label{mx:hidden}
In the situation of \S\ref{eq:axis}, if the maximal line is
invisible then \(K\) admits the polynomial family.
\end{theorem}
\begin{proof}
Take a flag by Theorem~\ref{eq:flag} at the shifted chart
of \ref{eq:shifted}. Theorem~\ref{eq:series} gives the
orthonormality over bounded series. The power approximation
there and Theorem~\ref{eq:tensor} give the field estimates
of Theorem~\ref{eq:curve}, since the total Taylor map restricts
to the virtual system on \(L\) with last variable set to zero.
We use \(C_q\) with \(q\) to be chosen. The frame entries
are integral over \(C_q^\circ\) by their \(q\)-th powers,
and the isometry and approximation conditions follow from
Proposition~\ref{mx:hiddenslice}. A contractive arc starting at
inclusion uniformly near on \(\iota(J_*),L\) is uniformly
near on \(J_*^q\) by inserting \(\iota(y)\) for \(y\in J_*^q\).
Thus Proposition~\ref{mx:arcdisplacement} gives constant
reduction on integral elements, exactly the arc assertion
needed in Theorem~\ref{eq:curve}.

Let \(\mathfrak k=\widetilde{J_*}\) and write
\(x=A_F\eta(h)\) for the frame. On reduction the formal flow
fixes \(\mathfrak k\) and acts on \(\bar x\) by
\[
                g(T)=\overline{\Psi(A_F)A_F^{-1}} .
\]
These coefficients are integral before reduction since
the frame is orthonormal over \(J_*\) and \(\Psi\) is
contractive. The diagonal becomes one because \(A_F\)
has diagonal in \(P_0\). Thus \(g\) is lower unitriangular.
It satisfies the additive group law by iteration and
linear independence of \(\bar x\). The assertion about
invisibility in \cite[\S8.7(3), following Definition 8.10]{LU}
must be restricted to the coefficient field. Already
\(\bar b\) moves to \(\bar b+T\), so the residue action
on the whole algebra is nontrivial.

Choose \(M\) large enough for Corollary~\ref{mx:formal}
applied to this \(g\), and put \(q=p^M\). Write
\(I\subset\mathfrak k[X]\) for the relations on \(\bar x\)
and \(B_1\) for the preimage of \(\widetilde{C_q}\).
It is a \(\mathfrak k\)-algebra by the near isometry.
Each \(X_i^q\) belongs to it. Every \(D_l\) preserves
\(C_q\) by commutativity, and on this subring \(D_l=0\)
unless \(q\mid l\). Otherwise choose a nonzero digit at
\(p^a<q\) and use \(D_{l-p^a}D_{p^a}=\binom{l}{p^a}D_l\).
Consequently \(g(T)\) preserves \(I\) and \(B_1\) after
extension to \(\mathfrak k[[T]]\). This follows by
coefficientwise evaluation at \(\bar x\), since all
coefficients for a fixed polynomial are in one bounded
degree and membership there is given by finite linear
equations.

Take a generating echelon basis of \(B_1/I\) as in
Proposition~\ref{gl:twoflags}. Substitution by \(g(T)\)
on the basis is lower unitriangular, polynomial in the
matrix entries of \(g\), and stabilizes the bounded relation
space in each degree. The matrix is supported on multiples
of \(q\) by independence of the chosen classes and the
preceding vanishing. It is nonconstant, since the classes
generate and \(\bar b^q\) is sent to \(\bar b^q+T^q\).
Corollary~\ref{mx:formal} therefore makes the relations
unwound in particular at a generating degree.
Theorem~\ref{eq:curve} now gives the polynomial family.
\end{proof}
\subsection{Return to the valued function field}

\begin{theorem}[The absolute polynomial family]\ResultNode{The absolute polynomial family}\label{eq:successor}
Let \(K/\kappa_g\) be a finitely generated extension of an
\(F\)-finite field of characteristic \(p>0\), with a nontrivial
real valuation trivial on \(\kappa_g\). Suppose it is thick,
normalized and of positive corank. Then Problem~\ref{eq:pff}
has a solution on \(K\). The family is polynomial on an absolute
\(p\)-basis and converges on every field element at the critical
radius itself.
\end{theorem}
\begin{proof}
Use the ordering of \S\ref{gl:induction} over \(k=\mathbf F_p\).
Every nonzero element of \(k\) has norm one by its finite order.
The ground \(\kappa_g\) retains its entire \(p\)-basis, including
the entries with dependent residues.

Suppose that no such family exists. At level \(n\) we can take
\(M=K\) by Proposition~\ref{gl:initial}, and both conditions of
Definition~\ref{gl:admissible} are empty. Take the least admissible
level \(\ell\). By Theorem~\ref{eq:completelevel} it is greater
than \(s\), and the deck group of the model at this level is
finite. This is the old deck group, before any change of field
in the invariant quotient. Corollary~\ref{eq:flatlevel} therefore
gives a normal flag with wound relations and an injective base
tuple on the quotient. Put \(j=\ell-1\).

Use the maximal line of Proposition~\ref{eq:flow}. The distinction
is whether any positive coefficient of the displacement of \(u\)
has norm one.
\begin{enumerate}
\item If one does, Theorem~\ref{eq:groundmotion} bounds the
motion of \emph{all} ground entries left after \(j\) by one
constant strictly below one. Theorem~\ref{eq:flatindependent}
gives \(n-j\) independent reductions on the larger vertical
disc. Apply Theorem~\ref{eq:visiblemodel} with these two tests
over a common extension. The model on \(B(M^q)\) is admissible
at \(j\ge s\), contradicting minimality.
\item If none does, Corollary~\ref{eq:shifted} supplies the
coefficient field and the integral algebra for
Theorem~\ref{mx:hidden}. The surviving translation of \(\bar b^q\)
there gives a nonconstant curve on the relations of the smaller
algebra. Theorems~\ref{eq:curve} and~\ref{eq:nearaction} give
the family on \(K\), again a contradiction.
\end{enumerate}

In both the stopping test and the second alternative, it is
the approximation in Theorem~\ref{eq:nearaction} that gives the
conclusion on \(K\). The strict bound on its error preserves
the obstruction at every larger radius. Decay at the endpoint
comes separately from the finite basis test, Lemma~\ref{eq:finitetest}.
The Gauss pair gives one constant for the group law in all degrees.
\end{proof}

\paragraph{Changing the presentation of the ground.}\label{gl:changeground}
In the ambient formulation of \cite[Theorem \(\mathrm{PF}_F\),
p.~37]{F}, replace the coefficient field by its image in \(K\).
This affects none of the tests. Indeed the field isomorphism
commutes with taking \(p\)-th powers and carries the box basis
bijectively to the box basis, in any ordering. The other entries
of the normalized tuple and all their values and residues in \(K\)
are unchanged. Applying the coefficient isomorphism to polynomial
relations and its inverse to their images shows that independence
in the residue field and in \(K\) is unchanged, hence so are both
transcendence degrees. The value group is the same. If the field
extension is given as essentially of finite type, generators of
the finite type algebra generate the localized field as a field,
since all the inverted elements already have inverses in its
fraction field. We have precisely the preceding hypotheses. The
conclusion involves the field \(K\), its norm and its absolute
basis alone. In particular the same radius and estimates work
inside any ambient complete algebraically closed field. No
assertion of linearity over \(\kappa_g\) is made.

\begin{corollary}[Local monomialization]\ResultNode{Local monomialization}\label{gl:fullLU}
Every thick finitely generated extension of an \(F\)-finite field
of characteristic \(p>0\), with a nontrivial real valuation
trivial on the ground, admits monomial chart uniformization
as in \S\ref{eq:lu}, with the denominator over the given model.
\end{corollary}
\begin{proof}
Apply Corollary~\ref{eq:pftolu} in the given transcendence degree.
Theorem~\ref{eq:successor} applies through that degree over every
\(F\)-finite ground of the induction. The family is needed only
after the change in Theorem~\ref{eq:normalize}, which preserves
the degree when the residue extension is algebraic.
Lemma~\ref{eq:adapt} gives adaptation and monomial denominators in
the asserted sense.
\end{proof}

\section{Gauss coordinates and changes of valuation}\label{mx:gaussfields}

Two questions about the use of generic points in
\S\S\ref{gl:virtual}--\ref{eq:layers} also arise in changing
a valuation. First, which norm on formal power series is forced
by the Taylor identities? Second, when a new variable is given
Gauss value, which features of a chart can be retained?
We begin with the distinction between restricted and bounded
coefficients.

\subsection{What a Taylor substitution detects}

Write \(B_n(F)\) for the bounded series over a normed
nonarchimedean field, using the coefficient supremum norm.
Multiplicativity, including when this supremum is not attained,
was proved in \S\ref{gl:boundeddisc}. The Hasse coefficients
\(D_I f=[H^I]f(X+H)\) have norm at most \(\|f\|\), by the
binomial formula. The product rule follows coefficientwise
since each coefficient of the formal translation uses finitely
many terms.

\begin{proposition}\ResultNode{Proposition}\label{mx:pgbox}
Let \(F\) be perfect of characteristic \(p>0\).
The completion \(G_n(F)\) of the fraction field of \(B_n(F)\)
has the coordinate tuple as an orthonormal \(p\)-basis. More
generally, any unital homomorphism \(\xi:B_n(F)\to E\) to a
field, followed by an augmented expansion \(\theta\) into
series over an extension of \(E\) sending the coordinate
images to \(\xi(X_i)+H_i\), has
\[
                [H^I]\theta(\xi f)=\xi(D_I f).
\]
In this formula the coefficient inclusion into the extension
is understood. No injectivity assumption is needed.
\end{proposition}
\begin{proof}
For \(q=p^a\) apply the grouping in Theorem~\ref{mx:compare}
before evaluating. In each coordinate degree \(<q\) only the
constant from a \(q\)-th power contributes. This uses
perfection to extract bounded coefficient roots. Thus the
same calculation works in the presence of a kernel. The norm
and basis statements are the fraction and completion steps
of that proof. Contractive Taylor expansion on \(G_n(F)\)
is given by these same boxes. The case \(n=0\) gives the
completion of \(F\) with the identity expansion.
\end{proof}

For any finite \(p\)-basis \(u\) of a field, even without
a norm, the box argument gives uniqueness of an expansion
from its constant map and the images of \(u\), by working
modulo terms of degree at least \(q\) for arbitrarily large
\(q\). In particular an expansion \(T\) in this basis with
\(T(u_i)=u_i+X_i\) has its coefficients in the same field.
If originally given over a larger field, this follows first
on every box. Comparing two successive expansions with
translation by the sum gives
\[
  D_A D_B=\binom{A+B}{A}D_{A+B},\qquad
  \det(\partial_{X_i}T(x_j))=T\big(\det(D_{e_i}x_j)\big).
\]
For a contractive expansion with nonzero last determinant
this last series has norm equal to its constant norm on the
whole open disc. In Theorem~\ref{eq:layerTaylor} these same
tests apply to \(\mathcal T,\theta,\tau\) in all three
quotients. On \(J\) the first expansion uses only base
variables by the identity \(\mathcal T|_J=\theta(w)\).
The second fixes the perfect coefficient field by the
arbitrarily high power test and takes the base list to
\(\beta'\) by definition.

There is a normed version of uniqueness with a ring as target.
For an orthonormal \(p\)-basis of a normed field \(E\), let
\(\phi:E\to R\) be contractive into a nonarchimedean normed
commutative ring. Two maps within \(c|x|\) of \(\phi(x)\)
on every \(x\), \(0\le c<1\), agreeing on the basis are
equal. Both are contractive, so their difference on the
\(q\)-box expression \(x=\sum_Au^A b_A^q\) is bounded by
\(c^q\max_A|b_A|^q=c^q|x|\). For complete \(R\) arbitrary
basis increments \(z_i\) of norm at most \(c\) are realized by
\[
                    x\longmapsto\sum_I\phi(D_I x)z^I .
\]
The terms are bounded by \(|x|c^{|I|}\), since the contractive
Taylor bound holds by orthonormality on every box. Only
finitely many terms can exceed a fixed positive error, also
for the double family in a product. Thus the unordered sums
converge and the product identity follows. This argument does
not require multiplicativity of the target norm.

\begin{proposition}[A kernel missed by all restricted tests]\ResultNode{A kernel missed by all restricted tests}\label{mx:pgkernel}
Keep \(F\) perfect of characteristic \(p\). Suppose a map
from \(B_n(F)\) into a complete normed field is contractive
and isometric on the restricted series, its image has dense
fraction field, and its coordinate images are an orthonormal
\(p\)-basis with contractive Taylor expansion. Such a map
with nonzero kernel exists exactly when \(n>0\) and the
norm of \(F\) is nontrivial.
\end{proposition}

For the existence of nonzero kernels of multiplicative
seminorms on the one-variable algebra over an algebraically
closed complete field compare Araujo \cite[Abstract]{mxAraujo}.
Here we need the differential identities and the specific
basis after quotient and completion.

\begin{proof}
The kernel is stable under every \(D_I\) by
Proposition~\ref{mx:pgbox}. For trivial norm on \(F\) the
ring is the full formal series ring. A derivative with
nonzero constant term is then a unit, excluding any nonzero
series from the kernel. For \(n=0\) the source is a field.

Take \(n>0,\ 0<|t|<1,\ q_j=p^{2j}\) for \(j\ge1\).
Put \(a_j^{q_j^2}=t\), \(r_j=|t|^{1/p^j}\). Translate by
\(a_j\) in the first coordinate and take the Gauss norm
\(N_j\) of radius \(r_j<|a_j|\) in all coordinates. Work
over the completion. A monomial of degree \(d\) has translated
norm at most \(|a_j|^d\), so truncations converge and give
a multiplicative seminorm on \(B_n(F)\) bounded by its
coefficient norm. Translation commutes with every \(D_I\)
by the polynomial identity and the same tail estimate after
lowering degrees by \(|I|\). Hence
\[
   N_j(D_I f)\le r_j^{-|I|}N_j(f),\qquad
   N_j(g)\ge r_j^d\|g\|\quad(\deg g\le d),
\]
the latter since inverse translation preserves the unit
Gauss norm of polynomials. Take a limit \(N\) along a free
ultrafilter. It is multiplicative, contractive on series,
isometric on polynomials and therefore on restricted series,
and satisfies \(N(D_I f)\le N(f)\).

The formal product
\[
                      f=\prod_{j\ge1}
                   (1-X_1^{q_j}/a_j^{q_j})
\]
has constant one, with norm at most
\(|t|^{-\sum_j 1/q_j}\), also with any factor omitted.
The \(j\)-th factor has \(N_j\)-norm
\((r_j/|a_j|)^{q_j}=|t|^{p^j-1/q_j}\) by Frobenius.
Thus \(N(f)=0\). Only formal convergence of the product
was used.

Complete the fraction field of \(B_n(F)/\ker N\). The
Taylor coefficients descend by the bounds for \(N\).
For a denominator of norm \(h>0\) the inverse expansion
has coefficients bounded by \(h^{-1}\) by the reciprocal
recursion. Thus the operators stay contractive on the
fraction field and extend to its completion by continuity.
For the coordinate images \(y_i\), each fraction has form
\(x=\sum_{A<p} y^A b_A^p\) by the box argument. For \(I<p\)
componentwise,
\[
      D_I x=\sum_{A\ge I}\binom AI y^{A-I}b_A^p .
\]
Descending in the indices gives \(|b_I|^p\le|x|\).
The opposite maximum bound follows by the triangle
inequality. This proves uniqueness and orthonormality,
and gives compatible limits of the root components on
the completion.
\end{proof}

\subsection{The size of the base}

A change of radius explains the cost condition in
Theorem~\ref{gl:boxexact}. The approximation by a linear
span in \cite[Definition 8.1]{LU} alone does not give the
maximal radius asserted just afterwards. In positive
dimension replace the variables in every expansion by
\(cX\), \(0<|c|<1\). Approximation in any finite jet still
holds by dividing an approximant by \(c\) after substitution,
starting at precision \(|c|\epsilon\). But every series now
converges with the required bound on closed discs with
\(1<R<|c|^{-1}\). With the cost bound, any extension of
that estimate to \(R>1\) would bound the linear coefficient
of a presentation of \(X_i\) by \(C/R<1\), choosing
\(1<C<R\). This is impossible.

Likewise the statement of \cite[\S8.5]{LU} on imperfection
of the residue of the coefficient field requires positive
base dimension. Each member of an orthonormal \(p\)-basis
has norm one and cannot reduce to a \(p\)-th power, by
subtracting a lifted power. With empty basis the field and
its residue are perfect. The following example shows that
a zero graded rank can occur even with positive corank.

\begin{example}\ResultNode{Example}\label{mx:pgzero}
Over \(\mathbb F_p\) use the rational function field
\(K=\mathbb F_p(x_0,y_0)\) and successive presentations
\[
              x_{i+1}=y_i,\qquad y_{i+1}=x_i/y_i^p-1 .
\]
At stage \(N\) use the Gauss valuation of additive weights
\(p^{-N},p^{-N-1}\) on \(x_N,y_N\). All earlier coordinate
weights have the corresponding values by backward substitution.
For either logarithmic coordinate derivation \(D\) at zero
write \(L(z)=Dz/z\). Then
\[
 L(x_{i+1})=L(y_i),\qquad
 L(y_{i+1})=(1+y_{i+1})L(x_i)/y_{i+1}.
\]
Thus \(|Df|\le C|f|\) at each stage with
\(C=\exp(\sum_{i\ge1}p^{-i-1})\), first on monomials, then
on polynomials by the Gauss norm and on fractions by division.
Take a free ultralimit on the original polynomial ring, with
norms bounded by one. Its kernel is closed under both ordinary
derivatives since the two coordinates have nonzero values.
A nonzero element of smallest degree in the kernel would have
both derivatives zero and hence be a \(p\)-th power, contradicting
minimality. This gives a norm on \(K\) bounding all derivations.

The value group contains \(\mathbb Z[1/p]\). A second
rationally independent value, or a transcendental residue,
would give with \(x_0\) a rational subfield of full
transcendence degree with finitely generated value group.
In the first case use distinct monomial values, in the
second group powers of \(x_0\) and reduce each coefficient
polynomial in the residue lift. Finite extension preserves
finite generation by the independence of distinct value
cosets. This contradicts the indicated subgroup. Hence the
rank is one and the residue algebraic. The value group
lies in \(\mathbb Q\) and is \(p\)-divisible, since its
quotient by \(\mathbb Z[1/p]\) is torsion of orders prime
to \(p\). For any initial form choose an element of one
\(p\)-th its value and then lift a residue root of the
remaining unit. This proves perfection of the graded ring.
\end{example}

\subsection{Attainment and the two norms at the origin}

Here we make explicit what is invariant under isometric scalar
extension, including for an arbitrary given level with its
two closed discs. A nonzero coefficient whose norm is
\emph{at least} a specified bound is a stronger witness than
the corresponding inequality for a supremum.

An isometric inclusion \(i:P\to Q\) gives a new tangent model
by retaining \(M\) and applying \(i\) coefficientwise to \(\Phi\).
It carries each finite-jet presentation with exactly the same
cost, and preserves base support. The argument for the
\(p\)-basis at the start of Theorem~\ref{mx:triangle} is
purely absolute. It applies for any ground and for a prefix
of length \(\min(j,n)\). A complementary list thus gives
the required absolute basis together with the prefix. In
the convention of adjoining generators of the intermediate
field before a relative basis, the generators here are empty
over the ground and are the prefix over the field it generates.
No independence over powers times an imperfect ground is
being asserted.

An integral tuple \(y\) of bounded series detects every
coefficient of every polynomial by an actual coefficient
of its substitution precisely when its coefficientwise
reductions are algebraically independent. Indeed divide
by a coefficient of largest norm and reduce, or lift a
nonzero relation with integral coefficients and a unit
coefficient. This independence persists over every extension
of residue fields even for formal series. For each finite
list of distinct monomials, their independence is witnessed
by an invertible finite coefficient minor. Thus the tuple
after applying \(i\) still detects norms. Finite span
conditions for the tuple transport through restriction
to the fibre by the same coefficient map.

\begin{proposition}\leavevmode\ResultNode{Proposition}\label{mx:flagnorm}\ignorespaces
Let \(H_M\) and \(H_K\) be the restricted vertical expansions
of a level, on \(M\) and \(K\) respectively. Let \(J'\) be
the coefficient field for \(H_M\). For any finite column
\(h\) in \(M\) and row \(c\) over \(Q\) we have
\[
 B_0(c,h)=\|c\,i_*H_M(h)\|=\|c\,i_*H_K(h)\|,
\]
where \(B_0\) is computed after extension. For \(c=i(c_0)\)
from \(J'\) the common value is \(|c_0\eta(h)|\).
It is unchanged under isometric automorphisms acting on
the row and fixing \(i(J')\).
\end{proposition}
\begin{proof}
We specify the compatibility used here to allow any of the
quotient levels. The vertical restriction of \(\Phi\) is
\(H_M\) followed by an origin-fixing integral substitution
with unit linear determinant. Such a substitution is isometric
on bounded series over any isometric extension, since solving
for its inverse successively in the homogeneous degrees
only requires the inverse linear matrix, which is integral.
Thus both substitutions contract, coefficient by coefficient.
The argument works over an arbitrary normed field. This proves
the first equality. For a row over \(J'\), the restricted sum
is the vertical restriction of the contracting Taylor expansion
of \(c_0\eta(h)\), by Proposition~\ref{mx:pgbox} and
Theorem~\ref{eq:layerTaylor}. Its norm equals that of its
constant.

For the automorphism assertion take a \(J'\)-orthonormal basis
\(w\) of the span of \(\eta(h)\). Here we use spherical
completeness and the full value group as in
Theorem~\ref{mx:independent}. Write \(\eta(h)=A w\)
with \(A\) over \(J'\). The preceding calculation carries
this relation to the corresponding series. Their
orthonormality over \(P\) is the finite matrix compatibility
of the hull, proved in Theorem~\ref{mx:compare} for the
constructed levels. It persists over \(Q\) by
Lemma~\ref{mx:array}. Thus \(B_0(c,h)=|c\,i(A)|_{\max}\),
proving the assertion.

For the last equality the lift of the vertical variables
through the coordinate change gives \(H_K|_M=\Phi\circ\rho\)
for an integral tuple of zero constant, by the lift identity
for the two expansions. Its base part satisfies
\(w_{\rm base}(\rho_{\rm base})=0\) for the quotient
coordinates. The linear matrix of the latter is invertible,
so comparison in the first nonzero degree forces
\(\rho_{\rm base}=0\). Consequently substitution contracts
from the first restricted expansion to the second. Here
is a direct test for equality, independent of how the lift
was produced.

Use the \(m\) independent integral restricted series in the
coefficient span of \(H_K(K)\) of the hull, where \(m\)
is the vertical dimension. Their reductions are algebraically
independent by attainment for restricted series, also after
scalar extension. Raise them to \(q=p^a\) with
\(K^q\subset M\). These powers are images under the second
expansion of finite rows in \(M\) whose images under the
first have norm at most one. Indeed for a presentation
\(\sum a_i H_K(f_i)\) with coefficients in the lower
coefficient field, the restricted Taylor isometry gives
\(|\sum a_i\eta(f_i)|\le1\). After taking powers the
coefficients are in \(J'\) and the constant calculation
applies. Thus the reduction of the algebra of integral first
images inside \(\widetilde Q[V_1,\ldots,V_m]\) maps under
substitution to an algebra of transcendence degree at least
\(m\). The map is injective. Otherwise a nonzero kernel
element together with \(m\) lifts of independent elements
would be algebraically independent, by cancelling a smallest
power of the kernel element in any relation and then applying
the map. This is impossible in \(m\) variables.
Scaling any nonzero first image to norm one now proves the
last equality, including all dependent rows.
\end{proof}
\sectionbreakifneeded
\routegroup{Relative resolution over a field}
\section{From relative resolution to one~centre~over~a~field}\label{fr:section}

Let \(k\) be a field of characteristic \(p>0\) with
\([k:k^p]=p^\delta<\infty\). There are two different uniformity problems.
For a variety one must keep \emph{every} point where the original boundary
has strict normal crossings. For the comparison in mixed characteristic one
must select an ideal \emph{before} testing a seminorm. A model chosen
separately for each test need not work for the comparisons on an overlap.

The common input here is relative resolution on frames,
formulated in \S\ref{fr:R}. Theorem~\ref{fr:induct} reduces this
input to the two valuation assertions proved in Corollary~\ref{fr:both}
under local monomialization. We give the deductions separately,
including a way of obtaining all the post-induction order assertions at once.
The geometric construction uses the anonymous author's weighted blowup
of strata \cite[\S11]{V} and the two ideals of \cite[Prop.~10.4]{F}.
The conormal calculation in Lemma~\ref{fr:weighted} and the simultaneous
extension in Proposition~\ref{fr:orders} are reconstructions for this account.

\subsection{One exponent along a whole stratum}\label{fr:lift}

First consider a normal variety \(X\) with invertible ideals
\(\pi,\varphi,E_1,\ldots,E_r\), all nonzero, with
\(V(\varphi),V(E_i)\subset V(\pi)\).
Here and below a variety is integral, separated and of finite type over
the field. Let \(Z\) be an integral closed subvariety of codimension
\(r>0\), with ideal \(P\supset E_1+\cdots+E_r\), meeting
\(U=X\setminus V(\varphi)\). At points of \(Z\cap U\) suppose that
exactly \(r\) branches of the strict normal crossings boundary \(V(\pi)\)
pass, that the \(E_i\) cut out these branches and that their sum cuts out
\(Z\). Write \(\rho\) for restriction to the normalization \(\widetilde Z\),
and put \(\varphi_Z=\varphi\mathcal O_{\widetilde Z}\).
A boundary on \(\widetilde Z\) is needed even though \(\pi\) restricts
to zero. We use \(\varphi_Z\).

\begin{lemma}[Lifting without extra transverse equations]\ResultNode{Lifting without extra transverse equations}\label{fr:weighted}
Let \(A\) be a coherent ideal on \(\widetilde Z\) containing a power
of \(\varphi_Z\), with \(Y=\operatorname{Bl}^{\nu}_A\widetilde Z\)
regular and \(V(\varphi_Z\mathcal O_Y)\) strict normal crossings.
The superscript \(\nu\) means normalization. Set
\[
 J=\rho^{-1}\bigl(\varphi_Z^s\,\overline{A^d}\bigr),\qquad
 H=J\left(\sum_{i=1}^r E_i+J^eP+J^{3e}\right).
\]
The bar denotes integral closure of ideals. For all sufficiently large
\(s,d\) and then all sufficiently large \(e\), the strict transform of
\(Z\) in \(\operatorname{Bl}^{\nu}_H X\) is \(Y\).
The ambient scheme is regular with strict normal crossings boundary
\(V(\pi\mathcal O)\) along that transform, and the modification is
trivial on \(U\) and outside \(Z\).
\end{lemma}

The first blowup realizes the desired scheme on \(Z\). Its ambient
space need not be regular. The second divides equations of the transform
by high powers of a local generator of \(J\), dividing the \(r\) prescribed
equations by a still higher power. This difference eliminates the other
generators of the conormal module.

\begin{proof}
The normalization of \(Z\) is finite and is an isomorphism over \(U\).
Thus a fixed power of \(\varphi\) kills the quotient of its direct image
ring by \(\mathcal O_Z\). Increase this exponent by one to bound \(s\).
Then \(J\subseteq\varphi+P\), \(J\supseteq\varphi^b\) for some \(b\),
and the image on \(Z\) is the full ideal indicated in the formula.
On the normal variety \(\widetilde Z\), the ordinary blowup of
\(\overline{A^d}\) is \(Y\) for \(d\) large (Lemma~\ref{gl:normal}).
Apply Lemma~\ref{gl:conductor} to \(\widetilde Z\to Z\) with
\(\mathfrak c=\varphi^s\mathcal O_Z\). This ideal is invertible
on \(Y\), since \(Z\) meets \(U\). Thus the ordinary blowup of
the image of \(J\) on \(Z\) is already \(Y\).
The quotient of Rees rings shows that this blowup is the strict transform
in the \emph{ordinary} blowup of \(J\), since the quotient is a domain
and agrees with \(Z\) over \(Z\cap U\).

Take a chart \(R=O[J/j]\) meeting that transform, where \(O\) is an
affine ring of \(X\) trivializing the indicated ideals and \(j\notin P\).
Write \(Q\) for the ideal of the transform, \(E_i=(x_i)\),
\(\pi=(g)\), \(\varphi=(h)\) and \(E=(x_1,\ldots,x_r)\).
For some \(t,c\ge0\) we have
\[
 j^t Q\subseteq PR,\qquad j^c Q\subseteq ER+Q^2.
\]
Indeed inverting \(j\) restores \(O[1/j]\) and the first inclusion there
is equality. On the part of \(Z\) where \(j\) is a unit, \(h\) is a
unit by \(J\subseteq(h)+P\), so \(P=E\) locally there. Away from \(Z\)
one has \(P^2=P\) locally. Finite generation clears both denominators.

The blowup of a product makes both factors invertible. Over \(R\), every
point of the strict transform lies in the chart
\[
 C=R\left[x_1/j^{3e},\ldots,x_r/j^{3e},P/j^{2e}\right].
\]
Indeed the other candidate generators of the second factor vanish at
the generic point of \(Z\), where \(j\) is a unit. Let \(Q'\) be the
kernel of \(C\to\operatorname{Frac}(R/Q)\). Its image is \(R/Q\)
and its kernel is generated by \(Q\) and the displayed fractions, since
the fractions map to zero and generate \(C\) over \(R\).
For \(2e\ge t\) one has \(Q\subset j^{2e-t}Q'\), whence
\[
 P/j^{2e}\subseteq
 j^{e-c}(x_i/j^{3e}:1\le i\le r)C+j^{2e-2t-c}(Q')^2
\]
as soon as the exponents are nonnegative. Here the second inclusion
for \(Q\) was divided by \(j^{2e+c}\).
Also \(Q\subseteq j^{2e-t}(P/j^{2e})C\).
Nakayama at every point of the transform now gives
\(Q'=(x_i/j^{3e}:1\le i\le r)\) locally. The quotient is regular.
The dimension difference is \(r\) by the dimension formula over a field
\cite[Tag 07NB]{Stacks}, since the residue fields at corresponding
points coincide and the transcendence degrees differ by \(r\).
The \(r\) fractions and lifts of parameters of the quotient therefore
form a regular system.

It remains to check the divisor, for which regularity alone would not
suffice. In \(O\) choose \(a\ge1\) with
\[
 h^a=f+u,\qquad f\in P,\qquad u\prod_i x_i\in\sqrt{(g)}.
\]
This is possible since \((\sqrt{(g)}:\prod_i x_i)+P\) is the unit
ideal away from \(V(h)\). In the local ring on the transform,
\(j\in(h)+P\) and \(P\subset j^{2e}Q'\), so \(j\in(h)\).
Thus for \(2e\ge a\), \(u\) is a unit times \(h^a\).
As \(h^b\in(j)\), multiplication by \((h^b/j)^{3er}\) gives
\[
 \sqrt{(g)}=\sqrt{\left(h\prod_i(x_i/j^{3e})\right)}.
\]
For the reverse containment use \(V(h),V(x_i)\subseteq V(g)\) on
the original scheme. In \(R/Q\), locally, the image of \(h\) is a unit
times a monomial in a subset of the chosen parameters. Lift the factors
from \((R/Q)_{\mathfrak p}\) through \(R\) localized at the inverse
image prime. The error lies in \(Q\), hence in \(hQ'\) when \(2e>t\).
It follows that \(h\) itself is a unit times this lifted monomial.
This proves the crossings assertion. Finitely many charts give one
bound on \(e\). Normalization changes nothing along the transform by
regularity. Outside \(Z\) and on \(U\) the ideal \(J\), hence \(H\),
is the unit ideal.
\end{proof}

\subsection{Absolute coordinates and the finite order bound}\label{fr:taylor}

We use Zariski log structures. A boundary section means a nonzero
function invertible off the boundary. At a log regular point its
monoid modulo units is a sharp fine saturated monoid
\(Q\subset Q^{\rm gp}=\mathbb Z^r\). In a chart write \(e^a\) for
the section attached to \(a\), allowing fractions for \(a\in Q^{\rm gp}\).
The boundary has the support of \(e^{a_0}\) for an interior \(a_0\).
The ideal \(I_Q=(e^a:0\ne a\in Q)\) in the local ring \(R\)
has regular quotient of dimension \(\dim R-r\). Choose \(y\) lifting
parameters there and \(W\) lifting an absolute \(p\)-basis of the
residue field. When \(Q=\mathbb N^r\) this says precisely that the
reduced boundary consists of a subset of a regular system of parameters.
An ideal generated by boundary sections will be called monomial.

\begin{lemma}[Absolute expansions, cf.\ {\cite[\S2]{F}}]\ResultNode{Absolute expansions}\label{fr:finite}
The rule
\[
 e_i\longmapsto e_i(1+X_i),\qquad
 y_j\longmapsto y_j+Y_j,\qquad W_l\longmapsto W_l+Z_l
\]
defines a unique expansion \(\tau\) of the function field, with identity
constant term, preserving \(R\). For an ideal \(L\), let \(D_n(L)\)
be generated by its coefficients through total degree \(n\), and
\(D(L)=\bigcup_nD_n(L)\). These ideals are intrinsic and commute with
pullback to normalized blowups of monomial ideals on the log regular
locus. There \(D(L)\) is the least monomial ideal containing \(L\).
On the log regular locus of a fixed model there is one integer
\(n\) with \(D_n(L)=D(L)\) everywhere for a given coherent \(L\).
\end{lemma}

The choice of \(W\) is essential. For example on the line over
\(k=\mathbb F_p(s)\) at \((u^p-s)\) take the empty boundary, \(y=s-u^p\),
\(W=u\). The expansion sends \(s\) to \(s+Y+Z^p\). Fixing the ground
would discard this transverse motion.

\begin{proof}
Write \(K=k(X)\) and \(d_p(E)=\log_p[E:E^p]\). For a finitely
generated field \(E/k\), \(d_p(E)=\delta+\operatorname{trdeg}_k E\).
Adjoining transcendental elements adds their number by grouping exponents
modulo \(p\), and finite extensions preserve the degree by comparing
the extension and its Frobenius image. Thus
\(d_p(K)=\dim R+d_p(\kappa(R))\).
The subring \(R^p[e^Q,y,W]\) surjects onto the residue field and
contains generators of the maximal ideal. Successive approximation gives
surjectivity modulo every power of that ideal. Since \(R\) is finite
over \(R^p\) by finite generation and localization, Nakayama over \(R^p\)
gives equality. On taking fractions the tuple \((e,y,W)\) therefore
generates \(K\) over \(K^p\), and the count makes it a \(p\)-basis.

For \(q=p^m\), use the expansion in basis monomials with exponents
below \(q\) over \(K^q\) and substitute the displayed values modulo
terms of degree \(q\). This is a homomorphism since the \(q\)-th power
relations hold, and it is forced at this precision. Passing to the
limit gives existence and uniqueness. The equality
\(R=R^q[e^Q,y,W]\) proves preservation at each precision.

Here are details that ensure the expansions glue. The completion is
\(\kappa(R)[[Q,y]]\) with \(W\) in the coefficient field. Indeed lift
a residue element by its expansion over \(q\)-th powers in \(\bar W\),
using arbitrary lifts of the roots. The result modulo
\(\mathfrak m^q\) is independent of the lifts, respects multiplication
by the power relations and is compatible as \(m\) increases. This
constructs the coefficient field. The map of series rings is onto by
maximal ideal generation, and injective by dimension, since the source
is a domain of dimension \(r+\#y\). For the latter facts, order the
monomials by a positive integral weight with ties broken lexicographically,
and apply the dimension formula and invariance of dimension under
completion to the affine monoid algebra at its vertex.

The following argument also proves the asserted monomial description.
An ideal preserved by \(\tau\) stays so in the completion, since a
coefficient of degree \(n\) lowers maximal ideal order by at most \(n\).
Set \(Z=0\), so the coefficient field is fixed by the same \(q\)-th
power argument. For a series in the ideal project to any given
\(e\)-exponent class modulo \(q\mathbb Z^r\). These projections
are linear combinations of coefficient operators in \(X\) with each
index below \(q\), since the \((1+X)^a\) for \(0\le a_i<q\) form a
basis modulo the \(X_i^q\) by triangularity. Let \(q\) increase. Only
finitely many monomials survive at each adic precision, so closure
of ideals gives each \(e^a f_a(y)\) separately. Choose a term of
least degree in a nonzero \(f_a\). The corresponding coefficient
in the translation in \(Y\) gives \(e^a\) times a unit. Contract by
faithful flatness. Thus every invariant ideal is monomial. Conversely
a boundary section divides a power of \(e^{a_0}\), so is a unit times
a monomial. For instance, in the complete series ring a product equal
to a monomial has this property for each factor. The least terms for
every strictly positive real weight on the cone and the \(y\)'s have
weights adding to one linear function. Each minimum is concave and
therefore linear, so a single least exponent in each factor works
for all weights. All differences from it lie in the cone and in its
lattice, hence in the monoid by saturation. Divisibility and unit
quotients descend. Monomial ideals are thus invariant. The action
law for \(\tau\), verified on the basis, makes the ideal of all
coefficients invariant by comparing coefficients of a second
expansion. This proves minimality.

To see uniformity, spread the monoid generators, the tuple and the
boundary radical identity to an affine neighbourhood \(A\), retaining
\(A=A^p[e^Q,y,W]\). This needs only the expressions for algebra
generators and a finite \(p\)-basis of \(k\). Inverting an extra \(s\)
works since \(1/s=s^{p-1}/s^p\). The same conditions persist after
adjoining \(e^{Q'}\) for a finitely generated saturated enlargement
inside the lattice. At any local ring of either chart, factor out
the group generated by the face of units. It is a direct summand
since the monoid is saturated and the face is cut out by a supporting
form. Use a splitting to obtain the sharp monoid of rank \(r'\).
Append a basis of unit characters to \(y,W\), calling the resulting
tuple \(z\). Modulo the nonunit monomials this tuple generates over
\(p\)-th powers. Choose a residual \(p\)-basis from it and subtract
polynomials in those chosen entries with \(p\)-power coefficients
from the remaining entries to make them vanish in the residue field.
In the quotient by the nonunit monomials and these differences,
a member of the maximal ideal has an expansion in the selected
basis monomials with \(p\)-power coefficients. Their roots lie in
the maximal ideal by independence. Hence that ideal equals its
square and is zero. This gives maximal ideal generators and precisely
\(\dim R-r'\) ordinary parameters at the new local ring \(R\), by
the count above. The same complete series argument proves log regularity
and normality there. For normality one may also realize the completed
sharp monoid ring inside a power series ring by the primitive facet
inequalities. Its series are exactly those supported in the image
lattice, so a fraction integral over it lies in the larger normal
ring and has no terms in other lattice cosets, by multiplying by its
denominator. In a monomial blowup chart the enlargement is the
saturation after adjoining the exponent differences from the selected
generator. Adjoining the saturation is finite integral and gives the
normalization by what we have just proved.

In each such local ring the expansions from the old and new coordinates
are invertible substitutions of each other. In either direction take
the increments on ordinary and residue coordinates and the relative
increments on lattice generators. The latter are integral since
boundary sections are multiplied by unit series, and lattice generators
are quotients of such sections. The two compositions are identities
by evaluation on the respective bases. Hence the ideals up to any
given order are unchanged, including after extending \(L\), by
the product rule. The coefficients on the affine charts therefore
give coherent ideals, and stabilization on a finite cover proves the
last assertion.
\end{proof}

\subsection{What the relative assertion must supply}\label{fr:R}

We specify the frame convention of \cite[Def.~3.2]{F} and
\cite[Defs.~2.2, 4.5, 4.6]{V}.
On a normal variety \(X\) with split torus action and an invariant
affine cover take a homogeneous
invertible ideal \(\pi\ne0\) such that \(X\setminus V(\pi)\) is regular.
Put \(n=\operatorname{trdeg}_k K^T\) and let \(j\) be the rank of the
lattice of weights occurring in \(K\). Include the formal torus action
at the identity, followed by an ordered finite list of families of
formal actions. A family is given on a finite affine cover, up to
invertible substitutions without constant term on overlaps. Its members
are ring maps \(q:K\to K[[U]]\) with constant term the identity,
fixing a common radius \(t\) and satisfying the coaction identity
for the component laws \(U_i+V_i+\epsilon_i t U_iV_i\),
\(\epsilon_i\in\{0,1\}\). Impose the following conditions.

\begin{itemize}
\item On its affine chart \(A\) the member preserves \(A\),
\(t\in A\), \(q(c)-c\in tA[[U]]\) for \(c\in k\), and \(q(f)\)
is rational modulo each \(t^m\) for \(f\in A\). This means that a
polynomial with constant term one clears the series to a polynomial
modulo \(t^m\). The radius is zero or a boundary section.
\item The maps preserve \(\pi\) coefficientwise. Earlier maps \(q\)
normalize later maps \(q'\), thus \(q'\circ q\) equals \(q\circ q'\)
after substituting \(g(U,V)\) for the later variables, with
\(g(0,V)=V,\ g(U,0)=0\) over the local ring.
\item Where a family's radius is a unit the point is log regular.
The torus followed by this action has full linear rank \(d_p(K)\)
modulo the maximal ideal on the increments of Lemma~\ref{fr:finite},
taken relatively in the lattice coordinates. The elements with rational
image under the member generate the local ring over its \(p\)-th powers,
and each boundary section has a unit multiple \(f\) such that
\(q(f)/f\) is rational.
\end{itemize}

An admissible ideal is homogeneous, coherent and contains a power of
\(\pi\). It is stable if its integral closure is preserved coefficientwise
by the members, and strictly stable if the ideal itself is so preserved.
This distinction matters. For the action \(y\mapsto y+xU\) with
boundary \(x=0\), \((x^2,y^2)\) is stable since its integral closure
is \((x,y)^2\), but the coefficient \(2xy\) violates strict stability
when \(p\ne2\).

Write \(X_s=\operatorname{Bl}^{\nu}_s X\). A point \(w\) of the tube
is a multiplicative real nonarchimedean seminorm trivial on \(k^\times\),
with centre on \(X\) and \(0<|\pi|_w\le1\). Equivalently it is a
valued residue field at a point outside the boundary, with a centre
of its valuation ring on \(X\). The link has \(|\pi|_w=e^{-1}\).
Centres on all \(X_s\) exist uniquely by properness and separatedness.
Use the maximum on generators at the centre as ideal norm. Norms of
admissible ideals are positive and the topology on the link is that of
the normalized analytic space, in particular these norms are continuous.
Set
\[
 s\triangleright_w L\quad\Longleftrightarrow\quad
 \text{the centre on \(X_s\) is log regular and }
 |D(L\mathcal O_{X_s})|_w=|L|_w .
\]
Write \(s\sim_w t\) for mutual control. The order of \(L\) for \(s\)
is at most \(b\) if the centre is log regular and
\(|D_b(L\mathcal O_{X_s})|_w=|D(L\mathcal O_{X_s})|_w\).
These tests are invariant under positive powers of \(w\).

\paragraph{Relative resolution \(\mathrm{(R)}\).}
For stable \(L,a,b,s\) and \(0<d'<d\), suppose \(s\) controls
\(L,a,b\) on a neighbourhood of every link point with
\(|a|\le d|b|\). Seek one stable \(t\) controlling \(L\)
everywhere on the link and equivalent to \(s\) on a neighbourhood
of every point with \(|a|\le d'|b|\). We need this assertion for all
frames over \(k\), in every \(n,j\), including invariant open
restrictions. We denote this full assertion by \(\mathrm R_k\).
The question of establishing it precedes both deductions below.

\subsection{Stable operations and comparison of centres}\label{fr:operations}

We record the geometric details required to apply \(\mathrm{(R)}\).
They also explain the need for the unit-radius conditions.

\begin{lemma}[Passing to models and strata]\ResultNode{Passing to models and strata}\label{fr:stability}
Stable ideals are closed under sums, products, integral closure and
extension of scalars to stable normalized blowups. These blowups
inherit the frame. A strictly stable ideal on an invariant open, equal
to the unit ideal off the boundary, extends by contraction, and a
composite of stable normalized blowups is given by one stable ideal.
The reduced ideal of the non-crossings locus is stable.

In the situation of Lemma~\ref{fr:weighted}, suppose that \(\varphi,E_i\)
are stable on a frame with boundary \(\pi\) and that at points where a
family has unit radius the boundary has strict normal crossings.
Then \((\widetilde Z,\varphi_Z)\) inherits a frame, and the ideal \(H\)
is stable whenever \(A\) is stable for that frame.
\end{lemma}

\begin{proof}
First work with a member at a local ring \(R\). Acting on coefficients
and fixing the variables defines an automorphism of \(S=R[[U]]\),
by successive inversion modulo \((U)^n\). It preserves the extension
of each invariant ideal in both directions, as is seen by the same
inversion. It fixes each minimal prime of the boundary separately,
since these extend to prime ideals in \(S\) and reduction modulo
\((U)\) is the identity. Thus it multiplies each boundary section by a
unit series. Indeed normality computes the divisor of the section on
these height-one primes, and these are the only prime divisors of a
power of the boundary equation.

For an ideal \(J\), if a series is integral over \(JS\), all its
coefficients lie in \(\bar J\). To see this, normalize the blowup
of \(J\) and on each normal chart divide the series by the generator
of \(J\). It is integral over the power series ring there and hence
belongs to it. Thus each coefficient belongs to the invertible
extension of \(J\) everywhere and so is integral over \(J\).
For this last test apply the valuative criterion, since every
valuation centred on \(R\) lifts. Alternatively the same test follows
by intersecting the homogeneous height-one localizations of the
normalized Rees ring, the homogeneous prime over the irrelevant ideal
testing only nonnegative degree. This proves that mapping \(J\)
into \(\bar J[[U]]\) suffices for stability, and proves the assertions
on sums, products and pullback. For the torus, coefficientwise
invariance implies homogeneity on each invariant affine by the
weight projections of Lemma~\ref{fr:finite}, applied to the finite
weight support of each section.

On a chart of the blowup of \(\bar J\) with generator \(f\), the
series \(q(f)/f\) is a unit because all coefficients lie on that
chart and the constant is one. Thus the new fractions are preserved.
The maps extend to its normalization by integral dependence and
normality of power series rings. They preserve all localizations
by the constant-term test. The same argument after taking the quotient
by the invariant ideal of \(Z\) gives actions on \(\widetilde Z\).
That ideal is invariant since at the generic point of \(Z\) it is
generated by the branch equations and it is contracted from there.
The torus lifts by functoriality of normalization (the product with
a split torus is normal). The substitution identities pass to the
new rings by restriction or by equality in their fields.

We detail the rationality issue in a larger chart \(B\) birational
over the old chart or its image. For \(f\in B\), write \(q(f)=N/D\)
with \(N,D\) rational modulo all \(t^i\), \(D\ne0\).
In \(B[[U]]\), Artin--Rees for \((D)\) and the \(t\)-adic filtration
gives \(c\) such that \(DZ\in(t^{m+c})\) implies \(Z\in(t^m)\).
Clearing the two series by polynomials with constant one gives
\(a q(f)\equiv b\bmod t^{m+c}\) for polynomials \(a,b\), with
\(a\equiv hD\) and \(h(0)=1\). In \(B[U]\) localized at
\(1+(U)\), truncation and Krull intersection give
\(b\in(a,t^{m+c})\), since \((U)\) is in the Jacobson radical
\cite[Tag 00IJ, Lemmas 10.51.2 and 10.51.5]{Stacks}.
Clear that localization to obtain \(u b\equiv a v\) with \(u(0)=1\).
The choice of \(c\) gives \(u q(f)\equiv v\bmod t^m\).
This works also for \(t=0\). The condition on constants passes
directly.

Where the radius is a unit, the full rank condition gives the absolute
Taylor expansion as a substitution in the combined action by formal
inversion on a nonsingular minor. Consequently \(\bar J\) is monomial
there by Lemma~\ref{fr:finite}. The new charts are saturated monomial
charts as in that lemma, and their full rank follows by the invertible
substitutions there. Old rational generators together with the new
monomials generate over \(p\)-th powers, also after localization.
For clarity, choose the lattice generators as quotients of unit
multiples of boundary sections with rational relative images. New
monomials then have rational relative images, and all new boundary
sections are unit multiples of them.

On \(Z\) any surviving boundary section is a boundary section for
\(\varphi_Z\), since off \(V(\varphi)\) all branches meeting \(Z\)
contain it. At any strict crossings point of \(Z\) in the ambient
space, \(Z\) is cut out by the \(r\) branches through its generic
point. Indeed localize the ambient crossing equations at that point
and contract the prime they generate, using regularity of their
quotient. The other branches give exactly the boundary of
\(\varphi_Z\). Its equation is monomial, uses none of the first
\(r\) branches, and missing another branch would put the generic
point of its intersection with \(Z\) outside \(V(\varphi)\) with too
many branches. Here normalization is trivial. Thus at a unit radius
we discard exactly \(r\) rows of the full-rank matrix, leaving full
rank \(d_p(K)-r\) on \(Z\), and the rational elements and normalized
branch images reduce to the required ones. This proves the frame
assertions. The numerator of \(J\) in Lemma~\ref{fr:weighted}
is invariant since \(\varphi_Z\) is principal and
\(\overline{A^d}\) invariant. Contraction and products now give the
claim for \(H\).

For extension from an open \(V\), take the intersection with the direct
image inside the sheaf of rational functions. This is coherent by
noetherianity and quasi-compactness, contains a boundary power and
is invariant by testing on generizations in \(V\). For composition put \(C=p_*(s^d\bar J)\) for
\(p:X_s\to X\) and second ideal \(J\). This is an ideal by normality
of \(X\), and contains a power of \(\pi\). Each coefficient belongs
to the direct image by testing at all points over the chart, since
the members lift and preserve both factors. For \(d\) large,
\(C\mathcal O_{X_s}=s^d\bar J\). Indeed on an affine of the base
take a generator chart \(f\) of the normalized blowup and a section
\(a\) of \(\bar J\) there. On each other generator chart \(g\)
we have \((f/g)^d a\in\bar J\) for large \(d\), by localization on
the intersection. Apply this to finite generating lists to extend
\(f^d a\) as required. Now \(sC\) gives the composite by normalized
blowup, since on dominant normal models its invertibility is
equivalent to first principalizing \(s\), then \(\bar J\). The same argument works with \(J\) itself for a strictly stable second ideal. The same extension from an open preserves
monomiality at a log regular point whenever the given ideal is
monomial at all its generizations in the open. In fact the absolute
Taylor map there preserves those localizations and their boundary
sections, so use Lemma~\ref{fr:finite}.

Finally let \(R\) be the ring at a bad point and \(\mathfrak q\)
the inverse image of \(\mathfrak m_R S\) under the automorphism
above. Put \(\mathfrak p=\mathfrak q\cap R\).
If the boundary had strict crossings at \(\mathfrak p\), it would
have them in \(S_{\mathfrak q}\). Indeed the map is regular by
excellence applied to polynomial extension and completion
\cite[Tags 07QS, 0AH2, 031E]{Stacks}, so parameters extend to part
of a system. Transport to \(S_{\mathfrak m_R S}\). This is faithfully
flat local over \(R\), with maximal ideal extended and the same
dimension. All the original branch primes extend to distinct primes,
so principality descends by counting minimal generators, and
independence in the cotangent space descends by field extension.
Regularity descends as well. This contradicts badness. Hence the
radical ideal of the bad set maps into \(\mathfrak m_R[[U]]\) at
every bad point, proving its invariance by testing each coefficient.
\end{proof}

On the log regular locus a normalized monomial blowup remains log
regular. There is one making that locus strict crossings and fixing
its strict crossings points. Indeed the divisorial log structure has
the Zariski fine saturated charts of Lemma~\ref{fr:finite}, so apply
Nizio{\l} \cite[Prop.~4.3, Thm.~5.8 and the construction following it]{frN}.
The support functions there are linear on regular cones, and the
subsequent multiplicity reductions subdivide only cones containing
a nonregular face. Thus free sharp monoids are preserved and all
resulting sharp monoids are free. Extend the monomial ideal as in
Lemma~\ref{fr:stability}. Call this operation the toric refinement.
It gives strict crossings in particular at all points of unit radius.

\begin{lemma}[Control and common centres]\ResultNode{Control and common centres}\label{fr:compare}
Given stable \(s,L\), there is a stable refinement \(s^+\) by a
monomial blowup over the log regular locus of \(X_s\), with
\(s^+\sim_w s\) there. At such \(w\),
\(s\triangleright_w L\) is equivalent to principality of \(L\)
at the centre on \(X_{s^+}\). Control is transitive.
Given any finite \(s_0,\ldots,s_h\), one can make such log
refinements \(S_i\) so the centres on \(X_{S_i},X_{S_0}\)
coincide wherever \(s_i\sim_w s_0\).
\end{lemma}

\begin{proof}
Blow up \(D(L)\) on the indicated locus, extending it first by
contraction and composing as above. Write \(s^+=P(s,L)\).
At a centre over this locus \(D(L)\) is now generated by a boundary
section \(d\), and \(L\subseteq(d)\). Equality of norms gives a
generator \(f\) of \(L\) in the sense of a member of its generating
list with \(|f|=|d|\). Then \(f/d\) is a unit at the centre. Conversely
a principal ideal supported on the boundary is monomial and control
descends by Lemma~\ref{fr:finite}. Mutual control follows since the
composite ideal restricts to \(s^b D(L)\) on the log regular locus
for some \(b\).

If \(t\) controls \(s\), the centre on \(X_{P(t,s)}\) dominates
the one on \(X_s\) by principality. Thus \(t\) controls any ideal
monomial at the latter centre, by pullback and descent. If also
\(s\) controls \(L\), apply this observation first to \(P(s,L)\),
then to \(L\) on that model. This proves transitivity.

For the finite family take
\[
 r_i=P(s_i,s_0),\qquad S_0=P(s_0,(r_i)_{i>0}),
 \qquad S_i=P(s_i,S_0)\quad(i>0).
\]
Where \(s_i\sim_w s_0\), \(s_0\) controls \(r_i\). For the list in the middle formula,
blow up the product of the individual monomial ideals \(D(r_i)\)
on the log regular locus of \(X_{s_0}\). Each factor becomes
principal, so the preceding unit test applies separately to each
controlled \(r_i\).
Then the \(S_0\)-centre dominates the \(r_i\)-centre. The latter
dominates the \(s_0\)-centre, so \(S_0\) is monomial there.
By pullback of \(D\) along \(X_{r_i}\to X_{s_i}\),
\(D_{X_{s_i}}(S_0)\) therefore becomes \(S_0\) at the \(r_i\)-centre
and is principal at the \(S_0\)-centre. Thus that centre dominates
the \(S_i\)-centre. Conversely \(s_i\) controls \(S_0\) by the
transfer just proved, giving the reverse domination.
\end{proof}

\subsection{Protecting strata}\label{fr:strata}

The following use of \(\mathrm{(R)}\) explains why the ratio of two
ideal norms occurs in a scheme-theoretic resolution problem.

\begin{lemma}[Protection by a principal ideal]\ResultNode{Protection by a principal ideal}\label{fr:protection}
On a frame satisfying \(\mathrm{(R)}\), let \(\sigma\) be stable
and invertible with log regular vanishing locus in the ambient pair.
There is a stable ideal \(A\) with \(X_A\) strict crossings for the
pulled-back boundary, and \(\overline A\) monomial wherever
\(\sigma\subseteq\pi\) on stalks.
\end{lemma}
\begin{proof}
Use \(a=\sigma,\ b=L=s=\mathcal O\), \(d'=e^{-1},d=1/2\).
On the open region \(|\sigma|<1\) the centres lie in \(V(\sigma)\)
and \(\sigma\) is principal. Thus the input is satisfied.
Apply toric refinement to the output. All link points now have
strict crossings centres, and agreement up to mutual control persists.
Every point over the boundary is such a centre. Indeed blow up
the maximal ideal of its local ring and localize the normalization
at a generic point of the exceptional divisor. The resulting discrete
valuation dominates the given local ring and can be rescaled to the
link. Off the boundary nothing changed.

On the open set where \(\sigma\subseteq\pi\) we thus have
\(|D(A)|=|A|\) at all link points, and by rescaling at all positive
boundary norms below one. This implies equality of the integral
closures. Indeed on the normalized blowup of \(A\) test containment
in its invertible extension at height one. Outside the boundary
it is automatic, and the other height-one valuations give exactly
the required tests. The converse containment follows from \(A\subseteq D(A)\).
The closure of a monomial ideal is monomial by invariance under the
Taylor action and Lemma~\ref{fr:finite}.
\end{proof}

\begin{proposition}[Strict preservation for frames]\ResultNode{Strict preservation for frames}\label{fr:strict}
The assertion \(\mathrm R_k\) implies that on every frame there is
a stable normalized blowup with strict crossings boundary, identical
over the full strict crossings locus \(G\).
\end{proposition}

The obstruction is that a log blowup can change a strict crossings
point. We first arrange that the closures of the original strata are
good everywhere. We can then compare the old and new divisors by
two powers of the same ideal. During the first operation the open
\(G\) and all its strata stay fixed. At each step the number of
strata without protected closure decreases.

\begin{proof}
Blow up the product of the ideal \(\varphi\) of the reduced complement
of \(G\) and the ideals \(E_i\) of the closures of its boundary
components, normalizing as always. These ideals are stable by
Lemma~\ref{fr:stability} and invariance at the generic points.
Their product was invertible on \(G\), so \(G\) is unchanged.
Keep their invertible total transforms, using \(\varphi\) to
distinguish \(G\).

A stratum means the generic point of a component of an intersection
of boundary components on \(G\), of rank the number of branches
through that point. There are finitely many. Keep a list of positive
rank strata whose closures are entirely strict crossings points of
the ambient pair. Take a missing stratum \(\xi\) of maximal rank \(r\).
If it belongs to a listed closure it can be entered at once.
Otherwise let \(\sigma\) be the product of the ideals of the closures
on the list, the empty product being the unit ideal. These ideals
are invariant by the branch equations at their generic points.
Blow up \(\sigma+\varphi\) and take the toric refinement. Over \(G\)
both steps are identities. Over \(V(\sigma)\) all points now have
strict crossings, since on the original listed closures \(\sigma\)
and \(\varphi\) were monomial. In fact a stratum through a strict
crossings point is cut out there by the corresponding subset of
the parameters, by localization and contraction. Every point of
unit radius is now a strict crossings point too.

The open sets
\[
 V=\{\varphi\subseteq\sigma\},\qquad V'=\{\sigma\subseteq\varphi\}
\]
cover the model, since in a local domain a principal sum of two ideals
equals one of them. No listed closure meets \(V\), as seen at its
generic point, and \(\xi\in V\). Also \(V'\) consists of strict
crossings points, since \(\sigma\) a unit there forces \(\varphi\)
a unit. On \(V\) the ideal \(\sigma\) is invertible. Let \(Z\)
be the closure of \(\xi\) in \(V\). At every point of \(Z\cap G\)
in \(V\) precisely the original \(r\) components pass, since a
further one would give a listed deeper stratum through the point.
Thus Lemma~\ref{fr:weighted} applies with the corresponding \(E_i\),
once we have the ideal on \(\widetilde Z\).

Use Lemma~\ref{fr:protection} on its induced frame, with the pullback
of \(\sigma\). It contains the pullback of \(\varphi\) and is a
unit generically on \(Z\). At a point on \(Z\) where \(\sigma\)
is proper the ambient pair has strict crossings. As in the proof
of Lemma~\ref{fr:stability}, the remaining branches cut out the
boundary of \(\widetilde Z\) and normalization is trivial there.
This checks the protection hypothesis. The resulting \(A\) gives
\(H\) on \(V\) by Lemmas~\ref{fr:weighted} and~\ref{fr:stability}.
On \(V\cap V'\) it is monomial. Indeed away from \(Z\) it is the
unit ideal, and on \(Z\) the preimage of a monomial ideal on the
stratum is generated by the \(r\) branch equations and lifts of the
remaining monomials. Apply this to
\(\varphi_Z^s\overline{A^d}\), using
\(\overline{A^d}=\overline{(\overline A)^d}\).

Extend by contraction to the whole model. On \(G\) this is the unit
ideal, since its restriction on the intersection with \(G\) was
the unit ideal. It is monomial throughout \(V'\) by the extension
argument. Its normalized blowup therefore gives log regularity over
\(V'\) and strict crossings along the new closure in \(V\). A toric
refinement finishes this step and preserves the open \(G\).
Enter \(\xi\) on the list and repeat.

Afterwards write \(\sigma\) anew for the product of the ideals of
the closures of the rank-one strata of \(G\). It is invertible and
monomial along its support by what was proved. Choose \(N\ge1\)
at least all the multiplicities of \(\pi\) there at the generic
points. Thus \(\sigma^N\subseteq\pi\) on \(G\), also when the list
is empty. Blow up \(l=\sigma^{2N}+\pi\), which equals \(\pi\) on \(G\).
Its vanishing locus upstairs lies over \(V(\sigma)\), hence is in
the log regular locus by monomiality. Apply Lemma~\ref{fr:protection}
with protecting ideal \(l\), obtaining \(A\supseteq\pi^m\). Set
\(c=2m+1\) and blow up
\[
                         \pi^c+A\sigma^{cN}.
\]
This equals \(\pi^c\) on \(G\). Where \(\sigma^{2N}\subseteq\pi\),
the ring is log regular and \(\bar A\) monomial by protection,
so this is a monomial blowup after replacing \(A\) by \(\bar A\),
which leaves the normalized blowup unchanged. In the other region,
\[
       \pi^c=\pi^m\pi^{m+1}\subseteq
       A\sigma^{2N(m+1)}\subseteq A\sigma^{cN}.
\]
Since \(\sigma\) is invertible this gives precisely the \(A\)-model
there. We now have log regularity everywhere. The last toric refinement
preserves \(G\), and composition gives a single stable ideal.
\end{proof}

\subsection{The two field conclusions}\label{fr:return}

\begin{proposition}[Strict modification of a variety]\ResultNode{Strict modification of a variety}\label{fr:variety}
The assertion \(\mathrm R_k\) implies the following conclusion of
\cite[Thm.~1.1]{F}. On a variety \(X/k\) with proper closed subset
\(D\), put \(B=D\cup\operatorname{Sing}X\). There is a coherent
ideal \(\mathfrak a\) with \(V(\mathfrak a)=B\) whose ordinary
blowup is integral, regular and proper over \(X\), with strict normal
crossings reduced preimage of \(B\). The invertibility locus of
\(\mathfrak a\) equals the full strict crossings locus of \((X,D)\).
\end{proposition}
\begin{proof}
The regular locus is open and normalization is finite by excellence
\cite[Tags 07QS, 07QV]{Stacks}. Blow up the radical ideal of \(B\)
and normalize. This gives a frame with invertible boundary, trivial
torus and no other actions. Every original strict crossings point
survives, because it is regular and the ideal there is the product of
the distinct parameter ideals. Apply Proposition~\ref{fr:strict}.
On \(X\) the quotient of the finite normalization by the structure
sheaf is supported on \(B\). Thus the first use of
Lemma~\ref{gl:normal} takes a power of \(I_B\) killing this
quotient. For all later uses the conductor exponent is zero.
By Lemma~\ref{gl:calculus} the composite is an ordinary blowup
supported in \(B\). Include the original radical as a factor
if necessary to obtain equality of zero sets. This does not change
the model since the radical is already invertible upstairs. On any
open set where the blowup is an isomorphism, regularity and the
crossing parameters descend by that isomorphism, and \(B\) there
coincides with \(D\). Thus the isomorphism locus is exactly as
claimed, as is the invertibility locus by the universal property.
\end{proof}

\begin{corollary}[Reduced schemes]\ResultNode{Reduced schemes}\label{fr:reduced}
For reduced separated finite type \(X/k\) and any closed \(D\)
containing no component, the conclusions hold with integrality
replaced by a disjoint union of integral models, one for each
component. In particular \(D\)
empty gives the assertion with centre supported on the singular locus
and preserved open the dense regular locus.
\end{corollary}
\begin{proof}
Let \(Z_i=V(q_i)\) be the irreducible components. On each use
Proposition~\ref{fr:variety} for the union of its intersections with
the other components and \(D\cap Z_i\). Thus the ideal on \(Z_i\)
vanishes precisely over \(B\cap Z_i\), because a regular local ring
has just one component. Take a high power so it lies in the image
of \(\bigcap_{j\ne i}q_j\), whose zero set is the union of those
intersections. The image identifies with that intersection as a
module since \(X\) is reduced. Lift the ideals this way and sum them.
Distinct summands multiply to zero. On the blowup, charts with
generators from distinct summands are disjoint since their product
is zero in the Rees ring. For a generator \(f\) in summand \(i\)
the chart is exactly the component chart, since \(f q_i=0\)
and the fractions of the other summands vanish after localization.
Thus the blowup is the disjoint union of the desired ones. The
strict crossings locus avoids all component intersections, so the
same preservation and converse apply. For the empty scheme take the
unit ideal.
\end{proof}

\begin{example}[An inseparable residual point]\ResultNode{An inseparable residual point}\label{fr:example}
Let \(k=\mathbb F_p(s)\), \(p\) odd, \(g=x^p-s\), and
\(X: y^2=g^3\). In its field put \(z=y/g\). The finite birational
ring \(k[x,z]/(z^2-g)\) is a localization of \(\mathbb F_p[x,z]\)
by eliminating \(s\), hence regular and the normalization.
The singular point of \(X\) is \((y,g)\), since away from it the
rings agree and there the equation has order two in a regular local
plane. The conductor is \((g,y)\) by the decomposition
\(k[x]\oplus g k[x]z\) inside \(k[x]\oplus k[x]z\). Its blowup has
the whole space in the \(g\)-chart, since \((y/g)^2=g\) and on
the \(y\)-chart \(1=g(g/y)^2\). Thus the blowup is the normalization
with reduced boundary \(z=0\), though it is not smooth over \(k\)
there. This is the distinction in \cite[Ex.~10.8]{F}.
\end{example}

\subsection{A single choice on the link}\label{fr:link}

The next deduction is local in the class of frames. In contrast,
the order assertion following it will use \(\mathrm R_k\) on all frames.

\begin{proposition}[Pointwise relative control]\ResultNode{Pointwise relative control}\label{fr:point}
Fix stable \(L,a,b,s\) and real \(x'<x\). Put
\(\psi=\log|a|-\log|b|\). If \(\mathrm{(R)}\) holds for invariant
open restrictions of stable models of the given frame, there is one
stable \(t\) with the following property at every link point \(w\).
If
\[
 \psi(w)\le x\ \Longrightarrow\
 s\triangleright_w L,\ a,\ b,
\]
then \(t\triangleright_w L\), and \(t\sim_w s\) if \(\psi(w)\le x'\).
\end{proposition}

\begin{proof}
We follow \cite[Prop.~10.6]{V}. Choose \(x'<y<z<x\) with
\(z=(u'-u)/N\) for nonnegative integers \(u',u\), \(N>0\).
Set \(\alpha=a^N\pi^{u'}\), \(\beta=b^N\pi^u\), so the logarithmic
ratio is \(N(\psi-z)\). Use
\(P(s,Lab(\alpha+\beta))\) and then blow up \(\alpha+\beta\).
Control of \(L,a,b\) implies control of the displayed product,
by the product rule, the maximum rule for sums, and multiplicativity
of ideal norms. Thus wherever the premise holds and \(\psi\le x\),
all the factors become principal after the first step, and the second
step is trivial at the centre.

Restrict the resulting model to the union of
\(\{\beta\subseteq\alpha\}\) and the log regular open where
\(Lab\) is principal. These are invariant opens by the torus case of
Lemma~\ref{fr:transfer}, whose proof uses only the action and
the local ring at the centre. Every test
point satisfying the premise is centred in the union. For \(\psi>x\)
this follows because \(|\beta|<|\alpha|\) and the sum is principal.
On the restricted link the open \(|\alpha|<|\beta|\) therefore
places centres in the second open. It contains \(\{\psi\le y\}\).
Apply \(\mathrm{(R)}\) there on the restricted frame, using the
unit starting model and thresholds \(e^{x'},e^y\).
Extend the integral closure of its output and compose. The centres
above the union are unchanged by extension, giving control as
claimed. On the smaller region mutual control with the unit model
there gives mutual control with \(s\) by Lemma~\ref{fr:compare}.
\end{proof}

Here is a further deduction. It avoids keeping a separate order
induction once relative resolution is available on all frames.
Only the post-induction application to the residue field is at issue.
Using it \emph{inside} an induction proving \(\mathrm R_k\) would
be circular.

\begin{proposition}[Simultaneous resolution after relative resolution]\ResultNode{Simultaneous resolution after relative resolution}
\label{fr:orders}
The assertion \(\mathrm R_k\) implies the following. For stable
\(L,s_0,\ldots,s_h\) there are stable \(t_0,\ldots,t_h\) whose
models have strict crossings and on which \(L,s_i\) are principal
on the corresponding model. At every tube point,
\[
 \begin{split}
 s_i\triangleright_w L &\ \Longrightarrow\ s_i\sim_w t_i,\\
 s_i\sim_w s_0 &\ \Longrightarrow\ t_i\sim_w t_0 .
 \end{split}
\]
In the second line one can require equality of centres as local
subrings of \(K\).
\end{proposition}

To enforce agreement, first identify centres while the models are log
regular. After blowing up the target these common centres may be singular.
Resolve on the distinguished model, and extend that choice to the
other models from their common opens. The extension must remain a
log blowup where the target had already been controlled.

\begin{proof}
First take \(S_i\) of Lemma~\ref{fr:compare}, then on each model
perform the step \(P(S_i,L)\) and blow up \(L\) itself, normalizing.
Call the resulting models \(Y_i\). Where \(s_i\) controls \(L\),
the last blowup is trivial at the centre, and the centre on \(Y_i\)
is log regular and equivalent to the \(s_i\)-centre. Where
\(s_i\sim_w s_0\), the centres on \(Y_i,Y_0\) still coincide.
Indeed the construction on their common log regular local ring
first blows up the same intrinsic ideal \(D(L)\), then the same
\(L\). Equality of local rings inside the field gives actual common
open neighbourhoods, by clearing finitely many denominators of
affine generators in both directions. Use the union \(W_i\) of
all the common opens of \(Y_i,Y_0\). This open is invariant under
the torus, since the two rational identifications are equivariant
and both inverse on their common domain. The members induced by
the original frame coincide there.

On \(Y_0\) take the toric refinement followed by
Proposition~\ref{fr:strict}. Denote the composite by the normalized
blowup of a stable ideal \(B\) on \(Y_0\). Its integral closure
is monomial on the log regular locus of \(Y_0\). Indeed the second
ideal is invertible over the toric resolution of this locus by
preservation. Its local generators there are boundary sections.
The composite ideal, expressed by direct image after multiplication
by a high power of the first ideal, is invariant under the absolute
Taylor map downstairs, since this map lifts over the monomial
modification and preserves all those local factors. This proves
monomiality, also after integral closure.

For each \(i>0\), extend \(\bar B|_{W_i}\) by contraction to
\(Y_i\). This is strictly stable. At every log regular point of
\(Y_i\) all generizations in \(W_i\) are log regular on \(Y_0\)
as well, with identical boundary. The extension is therefore
monomial there by Lemma~\ref{fr:stability}. Its normalized blowup
agrees over \(W_i\) with the chosen strict crossings model of
\(Y_0\). Take a toric refinement and then apply
Proposition~\ref{fr:strict} on the resulting frame. These two
operations fix the entire already resolved open over \(W_i\), and
over the log regular locus of \(Y_i\) only monomial modifications
have occurred. Composing back gives \(t_i\). At a point of original
control we have retained mutual control by Lemma~\ref{fr:compare}.
At every point of original equivalence with \(s_0\), the identified
centres lie over \(W_i\), which proves the stronger agreement.
\end{proof}

\begin{corollary}[Every order and the two residue-field operations]\ResultNode{Every order and the two residue-field operations}
\label{fr:mixed}
The assertion \(\mathrm R_k\) supplies the following pointwise
conclusions in every effective dimension and torus rank, with no
admissibility restriction on the frame.
\begin{enumerate}
\item For any \(\nu\ge0\), stable \(a,b,L,s_0,\ldots,s_h\)
and real \(x'<x\), there are stable \(t_0,\ldots,t_h\) working
at all link points. Suppose \(s_i\) controls \(a,b\), the order of
\(L\) for \(s_i\) is at most \(\nu\), and for \(i>0\)
\(\psi\le x\) implies \(s_i\sim s_0\). Then \(t_i\) controls
\(L,s_i\), and \(s_i\) controls \(t_i\) if it controlled \(L\).
For \(i>0\) and \(\psi\le x'\), \(t_i\sim t_0\).
\item In Proposition~\ref{fr:point} one may use ordinary ratios
\(|a|\le d|b|\), \(|a|\le d'|b|\) for arbitrary real \(d'<d\),
and obtain strict crossings and principality of \(L\) at the
centres where the premise holds.
\item On a strict crossings frame one stable model has strict
crossings and makes \(L\) principal everywhere, with
\(\mathcal O\triangleright_w L\) implying
\(\mathcal O\triangleright_w t\) throughout the tube.
\end{enumerate}
\end{corollary}
\begin{proof}
For (1) take the models of Proposition~\ref{fr:orders}. Their
choice is independent even of \(\nu\). For (2) use logarithms if
\(d,d'>0\), replace a nonpositive lower bound by any smaller
logarithmic threshold than \(\log d\) when \(d>0\), and for
\(d\le0\) take both comparison ideals equal to one with logarithmic
thresholds \(-2,-1\). Then perform the step for \(L\) and toric
refinement. For (3) take \(h=0,\ s_0=\mathcal O\) in
Proposition~\ref{fr:orders}. Equivalently use (1) with both comparison
ideals the unit ideal and the single order from
Lemma~\ref{fr:finite}, then the step and toric refinement.
All centres are initially log regular, so one order suffices.
For \(0<|\pi|_w<1\), the power \(-1/\log|\pi|_w\) reduces the
test to the link. At norm one everything is unchanged.
\end{proof}

These last two operations are the ones required on a localized
tilted frame in \cite[Lemma 9.16]{M}. They choose the model on that
frame before choosing a lift in a comparison. They do not, by
themselves, identify the models from different windows on a common
open. In equal characteristic the field inputs used for the return
to a scheme are instead Proposition~\ref{fr:variety} and
Corollary~\ref{fr:reduced}.
\section{A bounded translation and a rational slice}\label{eq:returnsec}

The methods are absolute Fitting ideals, torification and descent by
weights. We use the frame and control conventions of \S\ref{fr:R}.
The difficulty with the chart argument is that a seminorm can have
a nonzero kernel, and even a valuation of the function field need
not be invariant under translations in a full set of directions.
The construction of \cite[\S5]{F} adds a translation that is small
enough to preserve the given ideals, yet large enough at the support
of every seminorm to remove its kernel after taking a Gauss norm.

\subsection{The orbit and the dimension count}\label{eq:orbit}

A word at a centre \(z\) is the formal torus action followed in
the prescribed order by one member of each family defined at \(z\).
The composite \(q_1\circ q_2\) applies \(q_1\) to the coefficients
of \(q_2\). Write \(\tau\) for the composite of the word and
\(R=\mathcal O_{X,z}\). For a tube point \(w\) centred at \(z\)
define its Gauss point by
\[
                  |f|_\eta=\max_\alpha |[U^\alpha]\tau(f)|_w
                  \qquad(f\in R).
\]
The maximum exists because the coefficients generate a finitely
generated ideal. This is multiplicative. For each factor with positive
maximum take the first maximizing index in graded lexicographic order.
At their sum only one product of coefficients attains the product
of the maxima. The case of zero maximum is immediate.

The coefficient ideal is the least ideal containing \(f\) preserved
by the members. Indeed the product rule moves multiplication operators
to the left of coefficient operators. Interchanging adjacent families
into the given order expresses the operation as an \(R\)-linear
combination of ordered products by the normalization substitution.
Adjacent identical families combine by the group law. Each prescribed
coefficient requires finitely many terms. Substitutions on overlaps
give equality of the spans for either choice of member. This proves
both minimality and independence, and gives
\[
 |[V^\beta]q(f)|_\eta\le |f|_\eta
\]
for every member \(q\). Ratios of the image of a boundary section to
itself are unit series by Lemma~\ref{fr:stability}. Consequently the
boundary norm is unchanged. When \(\eta\) has zero kernel, the
inequality extends to \(K\) by inverting \(q(f)/f\), whose constant
term is one and coefficients have norm at most one.

\begin{proposition}[Testing stability on the tube]\ResultNode{Testing stability on the tube}\label{gl:stabletest}
For a coherent \(J\) cosupported on the boundary, the least
coefficient-stable ideal containing \(J\) is coherent and
homogeneous. Denote it by \(J^{\rm st}\). On the entire tube
\[
          |J^{\rm st}|_w=|J|_{\eta(w)} .
\]
An admissible ideal is stable precisely when this equals
\(|J|_w\) for every \(w\). Every member fixes the Gauss point
at its own centre, which is the generic translate of the
original centre.
\end{proposition}
\begin{proof}
Sum the coefficient ideals above over local generators.
The product rule and minimality give agreement on overlaps,
and finite generation holds on Noetherian charts. Stability
under the formal torus implies homogeneity. Indeed each
function on an invariant affine is a finite sum of weight
vectors. Their distinct Laurent characters remain linearly
independent after expansion at the identity, so finitely many
coefficients recover all components by scalar linear combinations.

The centre of \(\eta\) on the original local scheme is the
prime of functions all of whose word coefficients vanish at
\(z\). This is the kernel of the map to the fraction field of
the residual series ring, hence gives exactly the generic
translate. The coefficient inequality above extends to that
localization by inverting series with constant of norm one.
An orbit coefficient of order zero is the input itself, giving
the reverse inequality for the resulting Gauss norm. The formula
for \(J^{\rm st}\) follows on generators and also gives uniqueness
of the Gauss point, since the function formula specifies its
entire seminorm.

Integral dependence leaves every ideal norm unchanged, by the
monic equation. Conversely equality on the tube implies
\(J^{\rm st}\subseteq\overline J\). Indeed on each chart of the
normalized blowup of \(J\) divide a section of \(J^{\rm st}\) by
the generator of \(J\). The result is regular at every prime of
height one, by testing the corresponding divisorial valuation,
which is trivial on the ground and nonzero on the boundary
equation. The quotient is regular by normality
(\cite{Stacks}, \stacks{0AVB} with the free module of rank one).
In the notation \(R=A[Jz]\), \(N=\overline R\) of
Lemma~\ref{gl:normal}, this says \(gz\in N_{fz}\) for the
tested section \(g\) and every generator \(f\) of \(J\).
Clearing these finitely many denominators gives
\(gz R_{\ge h}\subseteq N\) for large \(h\). Since \(N\) is
finite graded over \(R\), multiplication by \(gz\) preserves
\(N_{\ge h+d}\) for \(d\) bounding the generator degrees.
This is a faithful finite \(R\)-module. The determinant trick
gives \(gz\in N\), as required. Thus the ideal and its hull have the same integral
closure. By the integral-dependence calculation of
Lemma~\ref{fr:stability} the latter is preserved. In the opposite
direction a stable \(J\) already has a preserved integral closure,
so that closure contains the hull, giving equality of norms.
\end{proof}

A frame is \emph{admissible} if every such \(\eta\) is a valuation
of \(K\) invariant under an \'etale ball. This means that for a
\(p\)-basis \(t\), a flow \(q\) sending each \(t_i\) to \(t_i+V_i\)
or \(t_i(1+V_i)\), and some \(r>0\), one has
\[
              |[V^\beta]q(f)|_\eta\, r^{|\beta|}\le |f|_\eta
                 \qquad(f\in K).
\]

For the codimension bound, let \(\Omega_z\) be the field generated
over \(\kappa(z)\) by the reductions of \(\tau(f)\) for \(f\in R\)
and \(\tau(b)/b\) for boundary sections \(b\), inside the fraction
field of the residual series ring. Codimension at \(z\) is
\(\operatorname{trdeg}_k K-\max_\tau\operatorname{trdeg}_{\kappa(z)}
\Omega_z\), with the maximum over the words. A bound applies at
all centres. One may test a lower bound on the second term by
choosing algebraically independent members of the indicated generating
set. These remain independent on passing to a dominating centre
where the actions lift. Indeed the original reductions are series
over \(\kappa(z)\), and a field extension of the coefficients
preserves independence by expanding any putative relation in a
basis of the extended field. Appending a family cannot increase
codimension, since setting the new variables equal to zero recovers
the witnesses.

\begin{theorem}[Return from admissible frames]\ResultNode{Return from admissible frames}\label{eq:return}
Let \(A=(X,\pi,c)\) have effective dimension \(n\), torus rank
\(j\) and codimension bounded by \(m\ge0\). Suppose that for every
admissible frame over \(k\) of effective dimension \(n\), torus
rank \(j+1\) and codimension at most \(m\), relative resolution
holds on every irrational wall. Then \(A\) satisfies \(\mathrm{(R)}\).
\end{theorem}

An irrational wall is the subset of the link on which the difference
of the logarithms of two stable ideal norms has a fixed irrational
value. On such a subset the hypothesis in \(\mathrm{(R)}\) is imposed
only at its points and both conclusions are required on neighbourhoods
of the indicated points in the whole link. We first produce an
admissible frame. We then prove the descent needed to dispose of
the extra variable.

\subsection{The cube and the Jacobian ideal}\label{eq:cube}

For a positive integer \(N\) add a variable \(\lambda\) of weight
one for a new torus factor, fixed by the old families. On an affine
with \(\pi=(h)\) the cube \(C\) is the normalization of
\[
                  B[\lambda,h^N/\lambda]\subset K(\lambda).
\]
These charts glue since changing \(h\) multiplies the numerator by
a unit. The boundary is still \(\pi\). Its complement is the product
of the old complement with a torus. The rank increases by one and
the invariant field stays the same. In the codimension calculation
the new ratio \(1+U_*\) for \(\lambda\) is independent of all old
witnesses, paying for the increase in transcendence degree.
Over \(w\) the possible radii are
\(|\pi|_w^N\le|\lambda|\le1\). For any such radius first extend
the seminorm on polynomials by the Gauss rule over the valued residue
field of the support. This is bounded on the displayed ring, hence
also on its normalization by integral dependence, since inverting
\(\pi\) already gives a normal ring.

Here and below, pulling back a stable model \(s\) to the cube gives
the same construction over \(X_s\). On a chart adjoin the ratios
of generators of \(s\) and the cube fractions in either order,
then normalize in the common field. Over a log regular centre with
\(h\) associated to \(e^a\), this gives a log chart by adjoining
\((0,1),(Na,-1)\) to \(Q\oplus0\) and saturating in
\(Q^{\rm gp}\oplus\mathbb Z\). The boundary has full support in this
chart because \((Na,0)\) dominates both new generators. The argument
of Lemma~\ref{fr:finite} applies with one additional basis element
\(\lambda\). Its multiplicative Taylor map restricts to the old
Taylor map on \(K\). Thus, at any such lift \(u\), denoting extension
by a vertical bar,
\[
         s|\triangleright_u L|\quad\Longleftrightarrow\quad
         s\triangleright_w L .
\]
The old families preserve the cube rings since they multiply \(h\)
by unit series. The rational approximation argument of
Lemma~\ref{fr:stability} applies first to \(B[\lambda]\) and then
to the normal chart. At a unit radius the new torus derivative on
\(\lambda\) adds a unit in the relative increment row. The old
rational generators and the new monomials give the required
generation over \(p\)-th powers as in that lemma. Thus the cube
is a frame.

Put \(d=d_p(K)\), \(d_p(k)=\delta\), and use the absolute Jacobian
ideal
\[
                  H=\operatorname{Fitt}_d(\Omega_{X/\mathbb F_p}).
\]
On \(B=k[\theta_1,\ldots,\theta_q]\) choose homogeneous generators
and a \(p\)-basis \(s\) of \(k\). The relation matrix has columns
for \(\theta,s\), differentiating coefficients in the \(s\)-columns.
Use the minors of size \(q+\delta-d\) of a generating list of
relations. Presentation independence and base change are
\cite[Lemmas 15.8.2 and 15.8.4]{Stacks}. At a point \(z\) the
minimal number of generators of the differential module is
\[
             \dim_{\kappa(z)}\mathfrak m_z/\mathfrak m_z^2
                         +d_p(\kappa(z)).
\]
Indeed the conormal sequence is injective on the left by splitting
the residue map modulo \(\mathfrak m_z^2\) as in Lemma~\ref{eq:unit}.
Since \(d=\dim R+d_p(\kappa(z))\), the minor criterion identifies
\(V(H)\) with the singular locus. Thus \(\pi^{M_0}\subseteq H\)
for a single \(M_0\ge0\).

Every flow preserving \(R\) preserves \(H_R\). Extend it to
\(R[U]/(U)^a\) by fixing \(U\). Its difference from the identity
raises the filtration, so it is an automorphism over
\(\mathbb F_p[U]/(U)^a\). Relative differentials over this truncated
base are the scalar extension of \(\Omega_{R/\mathbb F_p}\).
Their Fitting ideal is invariant for each \(a\), giving the assertion
coefficient by coefficient. Applying this to the torus and the log
Taylor maps proves homogeneity and monomiality at log regular points
by Lemmas~\ref{fr:stability} and~\ref{fr:finite}.

\subsection{A translation small enough for every mark}\label{eq:translation}

Take \(M\ge M_0+2\). On \(C\) use the stable ideal
\[
                    S=H\pi\big((\lambda)+H^2\pi^M\big)
\]
with pullbacks understood. In \(X_{C,S}\) retain the invariant
open \(F'\) where \(\lambda\in H^2\pi^M\). This contains the entire
complement of the boundary. A point with
\(|\lambda|<|H|^2|\pi|^M\) has centre in \(F'\), since the sum is
principal there on the blowup and the smaller term cannot generate.
Over a log regular centre downstairs the cube is log regular and the
ideal \(S\) is monomial. Thus this preliminary blowup is a log
refinement there.

Choose a generating minor \(\Delta\) of \(H\) at a centre on \(F'\).
With \(\mu\) running over all the minors put \(D=B[\mu/\Delta]\).
The affine chart is the normalization \(O\) of
\[
             O_0=D[\lambda,\lambda/(\Delta^2 h^M),h^N/\lambda].
\]
Indeed the ratios for the generator \(\Delta^3 h^{M+1}\) of \(S\)
give exactly the additional fractions in the cube chart. Use
homogeneous relations so the minors are homogeneous, as each
determinant term has the total row weight minus the total column
weight. The complementary columns of \(\Delta\) give elements
\(t_1,\ldots,t_d\) of \((\theta,s)\) forming a \(p\)-basis of \(K\).
The relations express all the other differentials in terms of theirs,
and the count gives independence. An independent list of differentials
gives \(p\)-independence, since an element in the field generated by
its predecessors over \(K^p\) would have differential in their span.

Let \(T\) translate this basis by \(U\), fixing \(\lambda\), and let
\(\mathcal N=T(\lambda U)\). These maps and the addition law are
determined on the enlarged \(p\)-basis \(t,\lambda\) by
Lemma~\ref{eq:basis}. The crucial estimate of
\cite[Proposition 5.7]{F} is
\[
       [U^\alpha]T(f)\in\Delta^{1-|\alpha|}D
                \qquad(f\in B,\ |\alpha|>0).
\]
For the linear terms of the nonbasis columns use Cramer's rule on
the chosen rows. Each replaced determinant is one of the admitted
minors. At degree \(b\ge2\), the nonlinear remainder of a polynomial
in the chart entries has coefficients in \(\Delta^{2-b}D\) by
induction. Indeed a product of \(i\ge2\) positive increments of
total degree \(b\) contributes \(\Delta^{i-b}D\). For constants use
\(c=\sum s^J c_J^p\) with \(c_J\in k\). The additional increments
\((T(c_J)-c_J)^p\) also have at least two factors, so this same
induction works simultaneously for all constants. The linear
remainder uses exactly the absolute Jacobian. Solving the chosen
rows loses one more \(\Delta\), proving the estimate first for all
entries and then for every \(f\).

It follows that \(\mathcal N(f)-f\) is divisible by \(\lambda\)
for functions from the original chart, also after localization
by expanding inverses of units. On the larger chart the needed bound
is different. The substitution \(T(\Delta h U)\) changes elements
of \(B\) by multiples of \(\Delta h\), so it preserves all ratios
in \(O_0\) by unit inversion, and preserves \(O\) by the normalization
argument of Lemma~\ref{fr:stability}. Now put
\[
           \rho=\lambda/(\Delta h),\qquad
           \rho^2/\lambda=h^{M-2}\lambda/(\Delta^2h^M)\in O_0 .
\]
Both \(\rho\) and \(\rho^2/\lambda\) are integral on this chart.
Rescaling by \(\rho\) shows that the coefficients of
\(\mathcal N(f)\) for \(f\in O\) in degrees at least \(2b\) belong
to \(\lambda^b O\). This gives polynomiality modulo every
\(\lambda^b\).

\begin{proposition}[The enlarged frame]\ResultNode{The enlarged frame}\label{eq:enlarged}
Append \(\mathcal N\) on the charts of \(F'\) to the lifted chain.
The result is an admissible frame with invariants \(n,j+1\) and
codimension at most \(m\). The ideals \((\lambda),\pi,H\) and
the pullbacks of all stable ideals containing \(\pi^{M-1}\)
remain stable.
\end{proposition}

The radius can vanish at the centre of a seminorm. It is a unit
at its support, which is where we shall test injectivity.

\begin{proof}
On overlaps use \((\mathcal N'(t_i)-t_i)/\lambda\) as new
variables. These series are integral by the estimate on the
original chart. Evaluating on the basis in both directions proves
invertibility. For an earlier nontoric member \(q\) fixing
\(\lambda\), the substitution for moving \(\mathcal N\) past \(q\)
has entries
\[
            \frac{\mathcal N(q(t_i))-q(t_i)}{\lambda}.
\]
Apply \(\mathcal N\) coefficientwise. The coefficients of \(q(t_i)\)
are in the old local ring, so these entries are integral. Setting
the old variables to zero gives the new variables, and setting the
new variables to zero gives zero. For the torus, if \(t_i\)
transforms by the unit character series \(u_i\), take
\(u_i U_i/(1+U_*)\), with \(U_*\) the extra torus variable.
The normalization identities follow on \(t,\lambda\), hence on the
field. The asserted ideal stability now follows on the old generators
from \(\lambda\in(\Delta^2 h^M)\) and
\(\mathcal N(\lambda)=\lambda\). Codimension was checked in
\S\ref{eq:orbit} and \S\ref{eq:cube}.

Where \(\lambda\) is a unit, \(h\) is a unit and the local ring
is regular. The linear operators of the translation and the extra
torus send the list \(t,\lambda\) to \(\lambda\) times the identity
matrix. This list generates the normal local ring over its \(p\)-th
powers. Indeed for a coordinate \(b\) with increment \(\lambda Y\)
and other entries fixed, the operator
\[
         \sum_{e=i}^{p-1}\binom ei(-b)^{e-i}\lambda^{-e}
                       [Y^e]q_b
\]
extracts the coefficient of \(b^i\) from a \(p\)-basis expansion,
leaving the other variables untouched. This follows by expanding
\((b+\lambda Y)^j\) and using that \(p\)-th powers are constant
modulo \(Y^p\). For \(b=\lambda\) use the extra torus. Successive
extraction puts each coefficient in the ring, and its root belongs
there by normality. Thus the rationality requirement holds, since
the listed elements have polynomial images and all boundary sections
are units. The differentials of \(t,\lambda\) and of any regular
parameter and residue basis list are both bases by the differential
presentation, so the full rank assertion holds in those coordinates.

At the support of a tube point, \(h\) is a unit and
\(h^N\in(\lambda)\). Reduce the word there, keeping just the torus
and the translation. The initial form of any nonzero local function
is a nonzero homogeneous polynomial in regular parameters
\cite[Tag 00NO]{Stacks}, and the linear forms of their images are
independent. Its initial form remains nonzero. Thus the full word
has a coefficient outside the support for every nonzero function,
and the resulting \(\eta\) is a valuation. For the ball estimate
apply the extra torus to the coefficients of \(\mathcal N\).
The images are \(t_i+\lambda(1+V)U_i,\lambda(1+V)\).
All coefficients on \(f\) have norm at most \(|f|_\eta\) by
\S\ref{eq:orbit}. Replacing \(U_i\) by
\(Y_i/(\lambda(1+V))\) costs at most \(|\lambda|_\eta^{-b}\)
in total degree \(b\). This proves ball invariance with radius
\(|\lambda|_\eta>0\).
\end{proof}

\begin{example}\ResultNode{Example}\label{eq:nullcurve}
On \(y^2=x^p-s\) over \(\mathbb F_p(s)\), \(p\) odd,
the relative Jacobian is \((y)\), while the absolute row is
\((0,2y,1)\). The translation \(y\mapsto y+U\) fixing \(x\)
moves \(s\) to \(s-2yU-U^2\), and fails to preserve \((y)\).
For boundary \(y=0\) and minor \(1\) translate both \(x,y\)
with radius \(\lambda\). The image of \(s\) is then
\(s+\lambda^p U_1^p-2y\lambda U_2-\lambda^2 U_2^2\).
The first coefficient in \(U_2\) on \(\lambda/y^M\) is
\(-M\lambda^2/y^{M+1}\). For \(p\nmid M\) and \(N>M\)
it need not lie in \(\lambda O\), as the valuation with
\(v(y)=1,v(\lambda)=M\) shows. This explains why the stronger
congruence was asserted only on the old ring. The minor \(2y\)
of \cite[Example 5.18]{F} gives another basis \(x,s\) on the
field. Its minor chart inverts \(2y\) and does not meet the
link, since the minor \(1\) is also present.
\end{example}

\subsection{The ideal of weights}\label{eq:weights}

We need a quotient with the \emph{given} boundary. Consider the
example of \cite[Example 9.19]{V}. On the cube over \(k[x,t]\)
with boundary \(x=0\), divide \((\lambda^2,x)(t^2,x)\) by
\(x^2\) on the corresponding blowup chart and invert
\(v=\lambda^2/x\). The normalization is
\[
        k[\lambda,\omega,v^{\pm1}],\qquad \omega=\lambda t/x.
\]
Indeed \(\omega^2=vt^2/x,\ x=\lambda^2/v,\ t=\lambda\omega/v\)
and \(x^N/\lambda=\lambda^{2N-1}/v^N\).
The weights for the last torus are \(1,1,2\).
The invariants form the quadratic cone \(k[x,t,t^2/x]\),
as one sees by pairing factors of weight one. The reduced
boundary at its vertex is just one ruling. This pair fails log
regularity. The sharp monoid would have rank at most one by taking
orders on that ruling, forcing the ambient ring to be regular.
But blow up the ideal \((\lambda,\omega)\) of weight-one generators
first. On the two charts one obtains invariant rings
\[
       k[x,t/x],\qquad k[t^2/x,x/t].
\]
On the second \(x=(t^2/x)(x/t)^2\), so both pairs have strict
crossings. The construction below uses this idea of torification
by character ideals, cf.\ \cite[Def.~3.1.1]{eqAKMW}.

Let \(a,b\) be stable downstairs and \(e\ge1\).
On a stable model of the cube call a point a wall point if locally
\(a=(f), b=(g)\), with generators chosen from the base, and
\[
                     v=\lambda^e g/f
\]
is a unit. These points form an invariant open. Changing a
generator changes \(v\) by a unit of weight zero. On this open
use the ideal
\[
       T_e(R)=\prod_{i=0}^{e-1}W_i(R),\qquad
       W_i(R)=(z\in R:\ z=c\lambda^i,\ c\in K)
\]
at a local ring \(R\). We record precisely what happens on the
normalized blowup.

\begin{lemma}[Torification]\ResultNode{Torification}\label{eq:torify}
The ideal \(T_e\) is coherent and strictly stable on the wall
open. If \(R\) is log regular there and \(R'\) a local ring over
it on this blowup, both \(R'\) and \(R'\cap K\) are log regular
for the pulled-back boundary \(\pi\).
\end{lemma}

\begin{proof}
Use the grading for \(\lambda\) alone. On a graded affine
\(E\) with \(v^{\pm1}\in E\), each \(E_i\) is finite over \(E_0\),
and \(E_0\) is of finite type. Indeed for a homogeneous generator
\(x\) of weight \(s\) put \(x^e v^{-s}\) among the invariant
generators. Reduce exponents modulo \(e\), multiplying the remaining
bounded monomials by suitable powers of \(v\) to attain the desired
weight. Such affines cover the wall open by using invariant affine
charts and inverting homogeneous elements. One can use \(f,g\)
from homogeneous generating lists downstairs.

At a prime \(P\) a homogeneous fraction in \(E_P\) of weight \(i\)
has a representation with denominator of weight zero. From any
denominator take one component \(d\notin P\), say of weight \(s\),
and use the corresponding numerator component of weight \(s+i\).
Then multiply both by \(d^{e-1}v^{-s}\). Thus \(W_i\) is generated
by \(E_i\), and \(E_P\cap K=(E_0)_{P\cap E_0}\).
The old operators preserve weights since they fix \(\lambda\)
and act on \(K\), and the extra torus acts by the prescribed
character. Lemma~\ref{fr:stability} gives preservation on local
rings. This proves strict stability, including homogeneity.
The product contains \(\prod_i\lambda^i\) and hence a boundary power.

\paragraph{Homogeneous coordinates.}
Let \(R=E_P\), \(R_0=R\cap K\), and let \(\mathfrak p\) be
generated by all homogeneous elements of \(P\). It is prime,
as seen by taking highest remaining components of a product.
The local ring \(S=E_{\mathfrak p}\) is log regular by generization.
All homogeneous elements of \(S\) belong to \(R\), by the denominator
calculation, with the same units among them. Also \(S\cap K=R_0\).

Choose homogeneous log coordinates at \(S\). To justify this,
a principal boundary ideal there is preserved by the formal
torus by Lemma~\ref{fr:stability}. A numerator generating it can
be decomposed into weight components which still belong to this
ideal, by the finite projections of Lemma~\ref{fr:finite}. One
component must generate. Choose such representatives for monoid
generators. Taking products and quotients representing a basis
of the group gives a multiplicative system of homogeneous
representatives \(z^q\) for the sharp monoid \(Q\). For ordinary
parameters \(y_1,\ldots,y_c\) choose among the homogeneous
generators of \(\mathfrak p\) modulo the boundary monomial ideal.
The unit weights are a subgroup \(l\mathbb Z\) with \(l\mid e\).
Choose a unit \(\nu\) of weight \(l>0\). Then
\[
                   \kappa(S)=\kappa(R_0)(\bar\nu)
\]
with \(\bar\nu\) transcendental. Each surviving component divided
by a power of \(\nu\) has weight zero, and a relation among distinct
powers would have all its components in \(\mathfrak p\), after
clearing homogeneous denominators. Lift a \(p\)-basis of
\(\kappa(R_0)\) to \(W\) in \(R_0\).
Thus \(z,y,\nu,W\) is a \(p\)-basis of \(K(\lambda)\)
by Lemma~\ref{fr:finite}. Write
\[
 B=Q\oplus\mathbb N^c\oplus\mathbb Z\epsilon,\qquad
 \chi(q,b,t)=z^q y^b\nu^t,\qquad
 d:B^{\rm gp}\longrightarrow\mathbb Z
\]
for the monoid, its characters and their weights. The boundary
generator \(h\) is associated to \(z^{q_0}\) for an interior
\(q_0\in Q\). As \(\lambda\) divides \(h^N\), it is associated
to a \(Q\)-monomial. Its unit factor is homogeneous, so there
is \(m_1\in Q\oplus0\oplus\mathbb Z\epsilon\) of weight one.

\paragraph{Which monomials generate?}
The homogeneous elements of \(S\) of weight \(i\) form a finite
\(R_0\)-module \(V_i\). It is generated by \(\chi(x)\) with
\(x\in B,\ d(x)=i\). To see this, a homogeneous unit is already
a power of \(\nu\) times an invariant unit. A homogeneous nonunit
is a sum of the generators of the maximal ideal
\(z^{q_j},y_j\) times homogeneous elements of complementary weight.
Indeed clear denominators in an expression at \(S\), and compare
weights using one denominator component outside \(\mathfrak p\).
Iterate on the coefficients. After more than \(e\) times the
number of generators, each remaining product contains the \(e\)-th
power of some generator \(x\). Then \(x^e v^{-d(x)}\) lies in
\(\mathfrak m_{R_0}\), and the term lies in
\(\mathfrak m_{R_0}V_i\). Nakayama proves the claim.
Here \(d(x)\) on a function means its weight.

Applying the first step to invariant nonunits shows that
\(\mathfrak m_{R_0}\) is generated by nontrivial monomials from
\(B_0=B\cap\ker d\). This is a sharp fine saturated monoid with
group \(\ker d\). In fact two exponents of the same weight can
both be brought to weight zero by adding the same multiple of
\(m_1\) and adjusting by \(\epsilon\). Finiteness follows by
intersecting a rational polyhedral cone with the lattice.
The rank is \(\operatorname{rk} Q^{\rm gp}+c=d_p(K)-\#W\).
As in Lemma~\ref{fr:finite} this gives
\(R_0=R_0^p[\chi(B_0),W]\). Localize \(E_0\) near this point to
obtain \(D\) with
\[
          D=D^p[\chi(B_0),W],\qquad E\subseteq D[\chi(B)]\subseteq R .
\]
For the first containment use the expressions just proved for
finitely many homogeneous generators. For the second use the
homogeneous denominator argument. Both \(R\) and \(S\) are
localizations of the middle ring. We can further arrange that
\(h^e/\chi(e q_0-d(q_0)(e/l)\epsilon)\) is a unit in \(D\),
since this is a homogeneous unit of weight zero at \(S\).

\paragraph{Separating the ordinary directions.}
Choose exponents \(g_i\in B,\ d(g_i)=i\) whose monomials
generate the invertible transforms of \(W_i\) at \(R'\). This
is possible by the generation just proved. In the lattice of \(B\)
form
\[
 B'=\operatorname{Sat}\big(B+\langle x-g_i:
               x\in B,\ d(x)=i,\ 0\le i<e\rangle\big).
\]
Only finitely many differences are needed, by reducing the
multiplicities of each generator modulo \(e\) and adjusting by
\((e/l)\epsilon\). Let \(F_0\) consist of indices \(j\) of
ordinary variables absent from every \(g_i\), and let
\(\epsilon_j\) denote their exponents. Write
\[
        d(\epsilon_j)=i+e t,\qquad
        b_j=\epsilon_j-t(e/l)\epsilon-g_i,\quad 0\le i<e .
\]
Then \(b_j\) belongs to \(B'\), has weight zero and has the \(j\)-th
unit vector for its \(F_0\)-coordinates. Subtracting
\(\sum_{j\in F_0}x_jb_j\) and recording those coordinates gives
\[
          B'=Q'\oplus\mathbb N^{F_0},\qquad
          B'\cap\ker d=(Q'\cap\ker d)\oplus\mathbb N^{F_0}.
\]
Indeed on \(B\) this replaces each \(\epsilon_j\) in question by
\(t(e/l)\epsilon+g_i\), still in \(B\) and of unchanged weight.
Thus it works also on the differences, and the splitting passes
to saturation. Here \(Q'\) is the part with zero \(F_0\)-coordinates.

In \(Q'\), \(q_0\) is an order unit, meaning that every element
is at most some multiple of it in monoid order. It dominates
the original \(Q\) in this sense. For \(j\notin F_0\) we have
\(\epsilon_j\le g_i\le i m_1\) for some \(i\), and
\(x-g_i\le x\). The same bound holds after saturation since
\(x\le b x\) for \(b\ge1\). In the invariant part use
\(e q_0-d(q_0)(e/l)\epsilon\), which has weight zero and differs
from \(e q_0\) by a unit.

Now \(D[\chi(B')]\) is generated over its \(p\)-th powers by
these monomials and \(W\). Its group rank plus \(\#W\) is
\(d_p(K(\lambda))\). For its invariant subring
\(D[\chi(B'\cap\ker d)]\) both counts drop by one.
In each ring the order unit gives exactly the radical boundary
of \(h\), by the unit arranged in \(D\). The chart criterion
proved in Lemma~\ref{fr:finite}, with the \(\chi(b_j)\) as ordinary
entries, proves normality and log regularity of both rings.
The first gives the normalized blowup chart after localization.
Indeed the unsaturated differences give precisely the ratios
of generators, and saturation is integral. The second gives
\(R'\cap K\) after localization by the homogeneous denominator
calculation. For this use that \(v\) is a unit at \(R\), so we
may invert it homogeneously on the chart first. This finishes
the proof.
\end{proof}

\subsection{Descent of the wall model}

\begin{lemma}[Quotient on the wall]\ResultNode{Quotient on the wall}\label{eq:quotient}
For a stable ideal \(Z\) on the cube and wall data \(a,b,e\)
there is a stable \(r\) downstairs with the following property.
At every wall point \(R'\) on the normalized blowup of \(Z\),
\(R'\cap K\) is a point on \(X_r\) where \(a,b\) are principal,
and \(R'\) is a point on the normalized blowup of
\(r|\cdot(\lambda^e b|+a|)\) on the cube.
\end{lemma}

\begin{proof}
We give the descent calculation of \cite[Prop.~9.14]{V}.
First blow up and normalize downstairs with ideal
\[
                  a b(a+b)(a+\pi^{Ne} b).
\]
On the open where \(a\subseteq b,\ \pi^{Ne}b\subseteq a\)
take affine charts \(D\) with \(a=(f),\ b=(g),\ \pi=(h)\).
The wall point dominates a point on this open. Indeed the two
ratios required in the blowup charts are
\(\lambda^e/v\) and \((h^N/\lambda)^e v\), both present.
Changing generators by units makes no difference.

Let \(D^*\) be the normalization of \(D[v^{\pm1}]\) in
\(K(\lambda)\), with \(v=\lambda^e g/f\). It contains the cube
ring over the original affine, since the \(e\)-th powers of
\(\lambda\) and \(h^N/\lambda\) belong to \(D[v^{\pm1}]\).
Its intersection with \(K\) is \(D\) by normality of \(D[v^{\pm1}]\).
For homogeneous generators \(y_i=c_i\lambda^{b_i}\) of \(Z\) on
the cube affine put
\[
       t_i=y_i^e v^{-b_i}=c_i^e(f/g)^{b_i}\in D,\qquad
       r_0=\overline{(t_i)}=D\cap\overline{Z^e D^*}.
\]
For the last equality, the \(e\)-th powers of the generators
generate \(Z^e\) up to integral closure, by raising each product
to that power. Integral closure of an ideal contracts through an
integral extension of domains by transitivity on the Rees rings.
For the intervening Laurent extension specialize \(v=1\) in an
integral equation for an element of \(D\). This proves the equality.

The contraction description glues, contains a boundary power and
is strictly stable. Indeed the members below lift to the first
blowup and multiply \(f,g\) by unit series there, since these are
boundary sections. Extend by fixing \(\lambda\). This preserves
the Laurent ring locally, thus its normalization and the integral
closure on the right by Lemma~\ref{fr:stability}. Take the
intersection coefficientwise. The torus is included in this
argument. Extend \(r_0\) by contraction and compose with the first
blowup by the same lemma to obtain \(r\).

Choose \(y_j\) generating \(Z\) at \(R'\). We have \(D^*\subset R'\)
by normality, and the quotients \(t_i/t_j\) belong to \(R'\) by
the formula for \(t_i\). Thus \(t_j\) generates \(r_0\) there.
Let \(D_0\) be the resulting local ring of \(X_r\) dominated by
\(R'\). Normalize \(D_0[v^{\pm1}]\) in \(K(\lambda)\) and localize
at the prime under the maximal ideal of \(R'\), obtaining \(D_1\).
It contains the cube affine and
\[
                  (y_i/y_j)^e=(t_i/t_j)v^{b_i-b_j}
\]
lies in it, so \(y_i/y_j\) lies in it. Hence \(D_1\) contains
the normalized \(y_j\)-chart of \(Z\). It contains also its
localization at the point in question since it is dominated by
\(R'\). This gives \(D_1=R'\).
The degree-zero part before localization was \(D_0\), by the same
Laurent ring argument. Normalization preserves the grading by
lifting the torus action. The homogeneous denominator calculation
now gives \(R'\cap K=D_0\).
Finally the centre below \(R'\) on the last blowup in the statement
contains \(D_0\) by principality of \(r|\), and \(v^{\pm1}\) by
principality of the sum and the unit condition. Being normal
and dominated by \(R'\), it therefore contains \(D_1\).
\end{proof}

\begin{proposition}[Simultaneous slices and the slicing rule]\ResultNode{Simultaneous slices and the slicing rule}\label{eq:slice}
Fix \(e\ge1\). For finitely many triples \((a_i,b_i,\Xi_i)\)
of stable ideals, the first two downstairs and the last on the cube,
there are stable \(r_i\) downstairs with the following properties.
Use indices starting at zero. Suppress the index in the conditions
for a single triple. If \(u\) is over \(w\) with
\[
              |\lambda|_u^e |b|_w=|a|_w,\qquad
              \Xi\triangleright_u a|,b|,
\]
then
\begin{enumerate}
\item \(r\triangleright_w a,b\) and \(r|\triangleright_u\Xi\).
\item If \(|\lambda|_u=1\), or if \(\Xi=s|\) with \(s\) log regular
at the centre of \(w\), then \(\Xi\triangleright_u r|\).
\item Whenever the conditions hold for \(0,i\) at the same \(u\)
and \(\Xi_i\sim_u\Xi_0\), we have \(r_i\sim_w r_0\).
\end{enumerate}
In particular, let \(a,b,L,s_1,s_2\) be stable downstairs and
\(\Xi\) stable upstairs. There is one stable \(r\) downstairs such
that, on the link, if
\[
       t=(\log|a|_w-\log|b|_w)/e\in[-N,0]
\]
and \(\Xi\) controls \(a|,b|,L|\) over \(w\) at \(\log|\lambda|=t\),
then \(r\triangleright_w L\). Also \(r\sim_w s_i\) for each \(i\)
such that \(s_i\triangleright_w a,b\) and \(s_i|\sim\Xi\)
over \(w\) on that slice.
\end{proposition}

\begin{proof}
This is the construction of \cite[Props.~9.13--9.18]{V} with
the absolute coordinates of \cite[Prop.~4.6]{F}.
Refine each \(\Xi\) using \(P\) of Lemma~\ref{fr:compare} with
\[
                    a|\, b|\,(\lambda^e b|+a|).
\]
At the indicated point this product is controlled, by
Lemma~\ref{fr:cube}, since \(\lambda\) is a boundary section.
Thus all three factors become principal. Apply the simultaneous
refinement of Lemma~\ref{fr:compare} to the resulting models.
The new centre \(R\) remains log regular. It lies on the wall
open since the two entries of the principal sum have equal norms
and hence both generate. These local rings agree for \(0,i\)
under the hypotheses of (3), since equivalence survives the
refinements.

On each model extend \(T_e\) from the wall open and compose,
obtaining the model of a stable ideal \(Z\) on the cube. Write
\(R'\) for the new centre. By Lemma~\ref{eq:torify} both \(R'\)
and \(R'\cap K\) are log regular. If two previous centres agree,
so do these new ones, since the ideal of weights is intrinsic
to \(R\) and the same centre is taken on its normalized blowup.
Apply Lemma~\ref{eq:quotient} to obtain \(r\). Its centre at
\(w\) is precisely \(R'\cap K\). This proves (3) by principality
of both ideals there and gives \(r\triangleright_w a,b\).
By cube pullback \(r|\) controls the product
\(r|\cdot(\lambda^e b|+a|)\). On the model of this product the
centre is \(R'\), where \(\Xi\) is principal. Transitivity proves (1).

For (2), \(T_e\) is the unit ideal when \(\lambda\) is a unit.
If \(\Xi=s|\) as stated, \(R\) is reached by monomial blowups
from the cube over the log regular centre on \(X_s\). It is
therefore a local ring of
\[
             G=D[\chi(B)],\qquad \chi(q,t)=z^q\lambda^t,
\]
where \(D\) is a log chart downstairs and \(B\) a saturated
enlargement as in \S\ref{eq:cube}. To see this at each further
blowup, boundary sections are units times monomials there by
Lemma~\ref{fr:finite}, so adjoin the corresponding exponent
differences and saturate again. For a homogeneous fraction of
weight \(i\) in \(R\) choose a homogeneous denominator outside
the prime. One of its monomial terms is a unit. Divide the
numerator by this term, which changes the fraction by a unit
of weight zero. All terms now belong to the ideal of boundary
monomials of weight \(i\), since the chosen denominator monomial
is invertible there. This proves monomiality of \(W_i\), thus
of \(T_e\). In both cases \(R'\) was reached by log refinements
from \(\Xi\), and \(r|\) is principal there. Control descends
by Lemma~\ref{fr:finite}.

Finally take \(\Xi,s_1|,s_2|\) with the same \(a,b\), and choose
the first \(r\). A lift of the given radius exists by
\S\ref{eq:cube}. Part (1) and transitivity give control of \(L|\),
hence of \(L\) downstairs. For each applicable \(s_i\), (1) and
(2) give mutual control of the corresponding pullbacks, hence of
the two ideals downstairs, and (3) gives the conclusion for \(r\).
Clearing denominators, using \(a^{d_b},b^{d_a},e=d_a d_b\) for
\(d_a^{-1}\log|a|-d_b^{-1}\log|b|\), proves the slicing rule
required by Theorem~\ref{gl:patch}. The closed graph argument there gives its neighbourhood form.
\end{proof}

\subsection{The irrational level and the rational level}

\begin{proof}[Proof of Theorem~\ref{eq:return}]\SeparateProof{eq:return}
Start with the data of \(\mathrm{(R)}\) in \S\ref{fr:R}.
Pass to the frame on \(X_s\) and replace \(s\) by the unit ideal.
This preserves \(n,j\) and the bound on codimension by
Lemma~\ref{fr:count}. The links are identified, norms are unchanged
and the control tests for \(s\) have become those for the unit ideal.

Here is the rule for returning from any such replacement, including
a further restriction to an invariant open. A stable answer \(I\)
on the new frame gives a stable answer \(t\) on the old one, with
assertions over the open. By Lemma~\ref{fr:stability} they give the
same final centres there, and \(t\) pulls back to \(s^b\bar I\)
on the open for some \(b\). In particular if \(I\sim_w\mathcal O\)
then \(t\sim_w s\). One direction follows since \(s\) is principal
at the final centre. For the other use Lemma~\ref{fr:gauss} at
the initial centre on \(X_s\). Both \(s\) and \(I\) retain their
norms at the absolute Gauss point, hence so does \(s^b\bar I\).
That point has centre generalizing the given centre and so stays
in the open. This proves the rule.

After the replacement choose \(m_B\ge0\) with
\(\pi^{m_B}\subseteq B\) for \(B=L,a,b\). Put
\[
 \begin{aligned}
      M&=M_0+m_L+m_a+m_b+3,& N&=2M_0+M+2,\\
      \ell&=1-(2M_0+M)-\sqrt{2},&
      d_1&=(d+d')/2,\quad d_2=(d_1+d')/2 .
 \end{aligned}
\]
Then \(-N<\ell<-(2M_0+M)\), and \(d'<d_2<d_1<d\).
Use the enlarged frame of Proposition~\ref{eq:enlarged}.
The three pullbacks are stable there, and so are \((\lambda)\)
and the unit ideal. The former contains \(\pi^N\).

On the irrational wall \(\log|\lambda|=\ell\), the hypothesis of
relative resolution holds for \(L|,a|,b|\), the unit model and
threshold \(d\). Indeed when \(|a|\le d|b|\), all three are
controlled by the old unit model near the projected point. They
remain controlled on the cube by \S\ref{eq:cube}, and after the
preliminary blowup of \(S\) since it is monomial over the log
regular locus. Use continuity to pull back the neighbourhoods.
The assumed wall assertion with smaller threshold \(d_1\)
gives a stable \(I\) controlling \(L|\) near the wall, equivalent
to the unit ideal near its part with \(|a|\le d_1|b|\).

We claim that for some \(\varepsilon>0\) these two conclusions
hold throughout
\[
           |\log|\lambda|-\ell|\le\varepsilon
\]
in the link of \(C\), the second with threshold \(d_2\).
First choose a closed band strictly inside
\((-N,-(2M_0+M))\). Throughout it,
\[
       |\lambda|<\exp(-(2M_0+M))\le |H|^2|\pi|^M,
\]
so the centres lie in \(F'\). By Lemma~\ref{fr:cube} the link
of \(F'\) is compact and maps continuously and injectively into
the Hausdorff cube link, so has the subspace topology. Were the
claim false, intersect narrower closed bands with the closed
complement of the first neighbourhood, or with the closed complement
of the second and \(|a|\le d_2|b|\). One of these two nested
families would have nonempty intersection by compactness. Either
intersection contradicts the assertion on the wall.

Forget the appended family and use the replacement rule for \(S\)
and \(F'\). The resulting stable \(\Xi\) on \(C\) controls \(L|\)
throughout the band. Where \(|a|\le d_2|b|\) it is equivalent to
\(S\). There the old centre is log regular by hypothesis, so
\(S\) is equivalent to the cube unit model.

Choose \(e>1/\varepsilon\) integral and set
\(q=\lfloor-\ell e\rfloor\). Shrink \(\varepsilon\) first so
the closed band lies in the indicated interval. Then \(q>0\)
and \(\ell\le-q/e<\ell+\varepsilon\).
Use Proposition~\ref{eq:slice} with \(\pi^q,\mathcal O,L\),
exponent \(e\), both comparison models the unit ideal, and
\(\Xi\). The first two ideals are invertible and hence controlled
wherever \(\Xi\) controls \(L|\). The prescribed rational level
is the same over every point of the old link because
\(\log|\pi|=-1\). The resulting stable \(r\) controls \(L\)
everywhere and is equivalent to the unit model where
\(|a|\le d_2|b|\). Its strict sublevel contains the required
closed sublevel for \(d'\). Applying the replacement rule to
the initial \(s\) proves \(\mathrm{(R)}\).
\end{proof}

Thus the extra torus direction is removed at the cost of an
irrational-wall assertion with the same bound on codimension.
Theorem~\ref{eq:return} supplies the return step of the induction.
It leaves the construction of the required models on the walls
to the geometric inputs of Theorem~\ref{gl:patch} and
Proposition~\ref{gl:fill}.
\clearpage
\section{A radius valid on an entire tube}\label{gl:radsec}
We use the Gauss norm, homogeneous Taylor coefficients and normalized
monomial blowups. The point at which one chooses a chart can be a
valuation of the function field. The formula needed after that choice
is stronger. It tests every seminorm centred at the same point of
the new model, including seminorms with nonzero kernel.

\subsection{Two tests for an exact radius}
Use the frames of \S\ref{fr:R}. Let \(y\) be a log regular point on
\(X_t\). Let \(x\) be a point of \(X_W\) dominating \(y\), with
\(X_t,X_W\) normalized blowups of the original frame. Write
\(S=\gO_y\subset R=\gO_x\), let \(\pi\) be a local generator of
the boundary and let \(\tau\) be the Taylor homomorphism of
Lemma~\ref{fr:finite} at \(y\). A boundary section at either ring is
a divisor of a power of \(\pi\). For \(w\) centred at \(x\), evaluate
coefficients at its support, which lies off the boundary. For
\(0\le r\le1\) put
\[
   \|F\|_{w,r}=\sup_d |F_d|_w r^{|d|},\qquad
   B_t(W,r)(w)=\max_{g\in T}\|\tau(g)\|_{w,r},
\]
where \(T\) generates \(WS\) and \(0^0=1\). The maximum is independent
of \(T\) since \(\tau(S)\) has bound one. We require coefficients
to be defined at the support whenever a norm is taken. Define the
radius test to be \(B_t(W,r)(w)\le |W|_w\).

\begin{lemma}[Testing the local ring]\ResultNode{Testing the local ring}\label{gl:ball}
The radius test is equivalent to the simultaneous bounds
\[
    \|\tau(f)\|_{w,r}\le1\quad(f\in R),\qquad
    \|\tau(h)\|_{w,r}\le |h|_w\quad(h\text{ a boundary section in }R).
\]
These bounds are unchanged on replacing \(R\) by the local ring at
the lifted centre of a normalized monomial blowup.
\end{lemma}
\begin{proof}
The algebra of series of finite norm has multiplicative seminorm.
For \(0<r'<r\) the weighted terms tend to zero at \(r'\);
the first maximizing exponent in graded lexicographic order in
each factor gives a unique maximal product at their sum. Take the
increasing limit over \(r'\), which commutes with each supremum.
At zero use constant terms. A series whose constant is invertible
at the support and has norm equal to the nonzero norm of the series
has inverse of reciprocal norm by the formal geometric series.
This argument only uses boundedness at the endpoint.

Choose \(j\in T\) generating \(WR\). It has norm
\(|W|_w>0\), and \(R\) is the centred localization of the
normalization of \(S[T/j]\). Indeed a fraction chart for \(W\)
on the original scheme is contained in \(R\); extending it by
\(S\subset R\), normalizing and localizing at the same centre
gives the same local ring by the two inclusions. One may take
\(T\) from the original scheme. Under the test, \(\tau(j)\)
has norm \(|j|_w\) and therefore \(\tau\) is bounded by one on
\(S[T/j]\). Every integral element lies in \(S[1/j]\) by normality
of \(S\) in the common field. Thus its image already has finite
norm with coefficients defined at the support. Its monic equation
forces norm at most one, since otherwise its highest power strictly
dominates. Local denominators have constant norm one and invert.
This proves the bound on \(R\). For \(ha=\pi^b\) use
\(\|\tau(\pi)\|_{w,r}=|\pi|_w\) and
\(\|\tau(a)\|_{w,r}\ge |a|_w\). Conversely each \(g\in T\)
is a multiple in \(R\) of the boundary section \(j\).
For the monomial blowup repeat the same argument on a chart
adjoining \(h_i/h_0\) with \(|h_i|_w\le |h_0|_w\). The reverse
direction is restriction.
\end{proof}

Normality in this proof cannot be replaced by a monic equation alone.
In characteristic \(p\) take \(0<|c|<1\). The solution of
\(F^p-cF=X\) with zero constant has coefficients
\(-c^{-(1+p+\cdots+p^i)}\) at \(X^{p^i}\) and zero elsewhere.
For \(r>|c|^{p/(p-1)}\) its norm is infinite although the
equation is integral over the unit ball when \(r\le1\).
This tests the finite-norm step in \cite[Lemma 14.8]{V}.

\begin{proposition}[Taylor radius formula]\ResultNode{Taylor radius formula}\label{gl:radius}
Assume \(x\) log regular. The relation needed in
Proposition~\ref{gl:fill} is that there are boundary sections \(a,b\)
of \(R\) and \(N\ge1\) such that for \emph{all} \(w\) centred at \(x\)
\[
 |a|_w\le |b|_w,\qquad
 B_t(W,r)(w)\le |W|_w\quad\Longleftrightarrow\quad
                  r^N|b|_w\le |a|_w .
\]
Each of the following suffices.
\begin{enumerate}
\item The ideals \(D_n(WS)R\) through a stabilization index \(\nu\)
of Lemma~\ref{fr:finite} are principal. With
\(L=\operatorname{lcm}(1,\ldots,\max(1,\nu))\), set
\(A_n=(WR)^{L/n}\), \(B_n=(D_n(WS)R)^{L/n}\) for \(1\le n\le\nu\),
and \(A_0=B_0=R\). Suppose all \(A_iB_j+A_jB_i\) are principal.
Then one may take \(N=L\).
\item For a boundary section \(v\in R\) the scaled map
\(\tau(vX)\) preserves \(R\) and sends each boundary section
to itself times a unit series over \(R\). Some positive-degree
coefficient is a unit, either in the image of an element of \(R\)
or in the quotient of the image of a ratio of boundary sections
by that ratio. Then take \((a,b,N)=(v,1,1)\).
\end{enumerate}
\end{proposition}
\begin{proof}
In the first case, for \(r\le1\) the test through degree \(\nu\)
suffices: larger coefficients belong to \(D_\nu\), and carry no
larger weight. The product rule for series permits including all
elements of \(WS\) in the test. For each \(n\) the resulting
inequality is \(r^n|D_n|_w\le|W|_w\). Raising to \(L/n\)
gives \(r^L|B_n|_w\le|A_n|_w\). The generators are boundary
sections since the ideals contain powers of the boundary. The sums
in the hypothesis totally order their ratios by divisibility,
as one of two generators of a principal ideal in a local domain
generates it. Take the smallest ratio in this order, including
\(1\). It works on the entire tube, with no need to choose a
strict minimizer. This gives the least-common-multiple version of
\cite[Lemma 14.11]{V}.

In the second case Lemma~\ref{gl:ball} gives the inequalities
up to and including \(r=|v|_w\). Above this radius the witnessing
coefficient of total degree \(d\) contributes
\((r/|v|_w)^d>1\). For a ratio, divide the two bounded normalized
series using the inverse calculation of Lemma~\ref{gl:ball}.
This contradicts the test in either case. The criterion is unchanged
by any invertible substitution without constant term over \(S\):
after scaling one has \(v^{-1}g(vX)\), whose linear part is
unchanged and whose coefficients of degree \(d\ge1\) acquire a factor
\(v^{d-1}\). Reduction modulo the maximal ideal and the inverse
substitution preserve nonconstancy. This is the visibility criterion
in \cite[Lemma 14.10]{V}.
\end{proof}

\subsection{Using a finite list of direction charts}
The following calculation isolates the simultaneous choice in
\cite[Proposition 14.14]{V}. We specify the chart input separately,
since the existence of a single chart respecting many translations
is a further geometric problem. Take old variables \(\mu_b\),
frozen variables \(u_a\), and a base valuation \(\eta\).
Fix the frozen radii \(c_a\), and vary the old radii \(r_b\).
Gauss extension here means taking the maximum of the norms of the
weighted monomials in each Laurent polynomial and extending by
fractions. One may take the two groups in either order by the
finite maximum formula.

Use a stable refinement \(t_1\) of the old model and a stable
frozen model \(I\). Suppose the following chart data are given.
\begin{enumerate}
\item At the frozen Gauss centre \(z\) the model is log regular,
and the base target \(J_0\) and coefficient ideals \(J_d\) are
principal. For some monomial \(P\) in the old variables one has
\(\overline{t_1P}=\overline{\sum_d J_d\mu^d}\).
The product cube over \(z\) has the ordinary normalized charts
adjoining \(\mu_b,\pi/\mu_b\), with \(\pi\) a boundary generator
from the base. Assume \(z\) is in a homogeneous affine chart,
with homogeneous local generators for principal boundary ideals.
\item Finitely many cells cover the specified compact set of old
radii. Each has a point \(r_\gamma\), and at the corresponding
centres on the refinement there are homogeneous log coordinates,
valid over the cell. The translation along coordinate \(l\) has
weight \(e_{\gamma l}\), the weight of the coordinate for additive
translation and zero for multiplicative translation. Together
with the new coordinate tori these axes give log Taylor coordinates
at the product centres over the cell.
\item In cell \(\gamma\) there is a copy
\(u'_b=u_{\mathrm{cp}_\gamma(b)}\) of the old variables at radii
\(r_{\gamma b}\), and a scaling variable \(u_{a(l)}\) outside
that copy for each axis. Transport each translation by
\(\mu\mapsto u'\), fixing the remaining variables. When rescaled
by \(u_{a(l)}\) it preserves \(\gO_z\) and its boundary sections
up to units as in Proposition~\ref{gl:radius}(2). For \(l\in F_\gamma\)
it has a unit witness there. For some \(D\ge1\),
\[
 D^{-1}\le (r/r_\gamma)^{e_{\gamma l}}\le D,\qquad
 Dc_{a(l_1)}\le1,\qquad
 D^2c_{a(l_1)}\le c_{a(l')}\quad(l'\notin F_\gamma)
\]
with some \(l_1\in F_\gamma\) in each cell.
\end{enumerate}

\begin{proposition}[One comparison ideal for all cells]\ResultNode{One comparison ideal for all cells}\label{gl:product}
Under these data there is one stable model on the product cube
where all joint Gauss centres are log regular with \(J_0\) principal.
On the specified cells the radius formula holds for the old refined
model pulled back to the product, with \(N=1\).
\end{proposition}
\begin{proof}
The candidates are
\(v_{\gamma l}=u_{a(l)}(\mu/u')^{e_{\gamma l}}\) and \(1\).
Choose a common boundary monomial \(b\) clearing all negative powers,
and set
\[
          W=I\,t_1P\,\prod_{\{v,v'\}}\big((bv)+(bv')\big)
\]
over all unordered pairs of candidates. Each comparison ideal
is stable since variables are torus eigenvectors fixed by the other
members. The product dominates the model of \(I\). Above \(z\)
the additional factors are monomial up to integral closure by the
coefficient identity. Indeed equations of integrality persist
after extension, and the \(J_d\) become principal boundary ideals.
The normalized product charts before these monomial blowups are
log regular: adjoining \(\mu_b,\pi/\mu_b\) adjoins the two
exponents \(e_b,[\pi]-e_b\) to the old monoid, followed by
saturation. At a Gauss centre one localizes at the face of units
and splits off its lattice of units, as in Lemma~\ref{fr:finite}.
The same chart argument applies to the further normalized monomial
blowup. This proves the first assertion, including radii not in a cell.

Fix a cell and its Gauss centre \(x\) on \(W\).
Divisibility of any two candidates is decided by comparing their
norms there: one quotient belongs to \(\gO_x\), and a quotient
of norm one in this ring is a unit by the centre condition.
The inequalities imply
\[
  |v_{\gamma l_1}|\le Dc_{a(l_1)}
    \le \min(1,|v_{\gamma l'}|)\qquad(l'\notin F_\gamma)
\]
with the bound by \(1\) also when the outside list is empty.
Choose a minimum \(v_0\) \emph{among the visible axes}.
It is a minimum of the entire cell list including \(1\).
Thus \(v_0\) and all \(v_0/v_{\gamma l}\) are regular at \(x\).
The comparison with \(1\) makes \(v_0\) a boundary section.

We check that a witness survives the change of variables. Suppress
\(\gamma\) and fix one axis. Let \(\Phi\) be the old translation
scaled by \(v_{\gamma l}\), fixing \(u\), and \(\Psi\) the transported
one scaled by \(u_{a(l)}\). For a homogeneous generator \(hu^n\)
with \(h\) in the base field one has
\[
 M_b=\Phi(\mu_b)/\mu_b=\Psi(u'_b)/u'_b,\qquad
 \Phi(hu^n)=\Psi(hu^n)\prod_b M_b^{-n_{\mathrm{cp}_\gamma(b)}} .
\]
Indeed conjugate the original translation by the generic torus
\(\mu_b\mapsto L_b\mu_b\). The conjugate rescales the translation
variable by \(L^{-e_{\gamma l}}\), as seen on the coordinate
\(p\)-basis with the indeterminates \(L_b\) appended. Equality on
that basis implies equality in every truncation by expansion over
sufficiently high \(p\)-powers. A coefficient of degree \(d\)
therefore changes weight by \(-d e_{\gamma l}\). The scale
\((\mu/u')^{e_{\gamma l}}\) compensates for exactly this weight
change. Multiplicativity gives the displayed identities. Using the
generic torus avoids an inference from the points of a finite field.

All \(M_b\) are integral unit series at \(z\). Thus \(\Phi\)
preserves the homogeneous chart ring locally and its boundary
sections up to units, by the identities and inversion of local
denominators. It preserves the ring with \(\mu_b,\pi/\mu_b\)
adjoined. On normalization each coefficient remains integral in the
following precise sense. If \(R_0\) is an affine ring being normalized
and \(R_1\) its normal ring in the same field, the image of an element
integral over \(R_0\) satisfies a monic equation over \(R_1[[X]]\).
It belongs to the fraction field of that ring by writing the element
as a ratio in \(R_0\) and applying the map. Normality of the power
series ring gives the result. For any boundary factor of \(\pi^a\)
the unit-multiple assertion follows by comparing its product with
the complementary factor: in the normal power series ring every
height-one prime over a height-one divisor of \(\pi\) is its extended
prime, and constant terms bound the multiplicities above by the
original ones. Their sums are unchanged, hence each multiplicity
is unchanged. Equivalently localize at each height-one prime of
the coefficient ring and compare the minimum valuations of
coefficients of the two series, which add by reduction over a
discrete valuation ring. This last argument also works on every
subsequent normalized boundary ratio chart. Localizing at a centre
only inverts series with invertible constant term.

If a positive coefficient of some \(M_b\) is a unit, \(\mu_b\)
itself detects the motion. Otherwise reduction of the two actions
agrees on the local ring at \(z\), and also after dividing transforms
of boundary sections by the sections, using homogeneous local
generators in the displayed formula. Thus a unit witness for
\(\Psi\) survives for \(\Phi\) on every visible axis, including
a witness on a boundary ratio. It remains a unit at \(x\).

Finally combine the axes, including the additional multiplicative
coordinate directions, at common scale \(v_0\). In the joint Taylor
expansion one can first scale each axis separately and then substitute
the regular quotients \(v_0/v_{\gamma l}\). For this assertion about
mixed coefficients, compose the separately scaled translations:
earlier translations change each later scaling monomial by a unit
series. Undo these factors by triangular substitutions in the
later variables. This is invertible over the local ring and leaves
the restriction to each individual axis unchanged. Thus all
coefficients have the required integrality. On a minimizing visible
axis the final quotient is one and the witness persists.
Proposition~\ref{gl:radius}(2) gives the formula on the entire tube.
\end{proof}

This construction fixes \(W\) before the old radii vary. To deduce
the first operation of Proposition~\ref{gl:fill} one still needs
the existence of the simultaneous direction charts. Transport
from a Gauss representative to every point of the level class
is treated at \ref{fr:transfer}. The
direction data use the absolute, possibly constant-moving translations
in \cite[\S8.5]{F}. Replacing them by ground-linear derivations
would change the problem.

\clearpage
\section{Induction for the relative problem}\label{fr:relative}

We now work towards \(\mathrm R_k\) itself. The methods are the
ordered formal actions of \cite[\S4]{V}, comparison of monomial
models, and the shifted patching theorem \ref{gl:patch}. We isolate
the geometric inputs still needed below. In particular, the
simultaneous construction of Proposition~\ref{fr:orders} is
unavailable inside the induction.

\subsection{Which values are fixed by the actions?}\label{fr:codim}

Use the word, admissibility and codimension of
\S\ref{eq:orbit}. Denote the reductions of the word \(q\) and
its boundary ratios by \(\theta_z\) and \(\chi_z\), and let
\(c(z)=n+j-\max_q\operatorname{trdeg}_{\kappa(z)}\Omega_z\).
We use \(c(A)\le m\) for the bound at every point, with \(m\ge0\).
Here \(n+j=\operatorname{trdeg}_k K\). Indeed
in a graded affine choose homogeneous fractions with weights a basis
of the occurring lattice. Distinct Laurent monomials are independent
over \(K^T\) by their weights and every homogeneous element is an
invariant times such a monomial. The invariant field is generated
by ratios of homogeneous elements of equal weight, by comparing
weights after clearing a denominator.

\begin{lemma}[Two Gauss points]\ResultNode{Two Gauss points}\label{fr:gauss}
For \(w\) centred at \(z\) define
\[
 |f|_{\eta_c(w)}=\max_\alpha |[U^\alpha]q(f)|_w\quad(f\in\mathcal O_z).
\]
This gives a tube point, independent of the word, with the same
stable ideal norms as \(w\). It is fixed by repeating the operation.
Two link points have the same stable ideal norms precisely when
they have the same \(\eta_c\).
On a log regular centre of a model \(s\), apply the same maximum
construction to the absolute Taylor map of Lemma~\ref{fr:finite}
to get \(\eta_s(w)\). It preserves \(|\pi|\) and
\[
 s\triangleright_w L\quad\Longleftrightarrow\quad
                        |L|_{\eta_s(w)}=|L|_w .
\]
\end{lemma}

\begin{proof}
The coefficient ideal of \S\ref{eq:orbit} commutes with
localization by the product rule and is coherent by noetherianity.
The Gauss seminorm is centred at \(\ker\theta_z\), is trivial on
\(k^\times\) by bounded inverses and retains the boundary norm.
The norm of any ideal is unchanged by integral closure by testing
an equation at the seminorm. The assertion for stable ideals follows
by taking their closures, and idempotence by the coefficient bound
in \S\ref{eq:orbit}, also after localization at the new centre.

For the converse the two Gauss centres are fixed primes for all
coefficient operators. If either centre is outside the closure of
the other, take the least preserved enlargement of the ideal of
that closure plus \(\pi\). Its norm is one at the former and strictly
less at the latter. Hence the centres coincide. At the common centre
test any regular \(f\) with the preserved enlargement of
\((f)+\pi^b\) for all \(b\), first extending the original ideal by
contraction from its domain of definition. At a fixed seminorm the
test returns \(\max(|f|,e^{-b})\). This determines the two seminorms
on the whole local ring.

For the absolute Taylor map the same maximum proof applies and gives
\(|D(L)|_w\) on \(L\), directly from the definition. The normalized
model is identical off the boundary so this gives the stated point.
\end{proof}

The symbols \(\eta_s\) and
\(\eta_c\) serve different purposes. The first detects control
on a particular model, the second detects the entire level class.

\begin{lemma}[Counting residual directions]\ResultNode{Counting residual directions}\label{fr:count}
The bound \(c\le m\) persists on stable normalized blowups and
invariant open restrictions. On the normalized closure of a strict
crossings stratum of rank \(r\), with the induced frame of
Lemma~\ref{fr:stability}, we have
\[
 n'\le n,\qquad n'+j'=n+j-r,\qquad c'\le m.
\]
\end{lemma}

\begin{proof}
The series downstairs map to the corresponding series upstairs
under a blowup. Independence survives extending residue fields.
Indeed in a polynomial relation one can expand the finitely many
scalar coefficients in a basis over the old field and compare series
coefficient by coefficient after clearing denominators.

For the closure, invariant homogeneous ratios on the closed variety
lift at its generic point \(\xi\) by lifting numerators and
denominators in their weight spaces. Dependence over \(k\) descends
to the residues. This gives the first inequality and dimension
gives the equality. At \(z'\) over \(z\) the function part of the
residual map survives by restriction, using invariance of the
stratum closure. For the character part the group of boundary
sections at \(z\) maps to \(\mathbb Z^r\) by branch orders at
\(\xi\). An element of its kernel restricts as a rational unit
at \(\xi\). Off \(V(\varphi_Z)\) this restriction and its inverse
are regular, since there the only branches through the stratum
are those containing it. Clearing a power of the new boundary
equation realizes it as a quotient of new boundary sections at
\(z'\). Its relative series restricts to the required one, as may
be checked at \(\xi\) before taking residues at \(z'\).
Thus at most \(r\) character generators are lost, covered by the
dimension loss, as in \cite[Thm.~11.9]{V}.
\end{proof}

\subsection{The cube and the two sides of a cut}

Use the cube of \S\ref{eq:cube}, iterated with variables
\(\mu_a\) for \(a\in S\) of exponents \(N_a\). Since all generators
are independent of the order of adjunction and normalization acts
by integrality, all projections are compatible. The first \(i\) variables in a
degree-\(i\) box have exponent one. Additional variables of
arbitrary exponent will be sliced away.

\begin{lemma}[Cube calculus]\ResultNode{Cube calculus}\label{fr:cube}
The result is a frame, with \(n\) unchanged, \(j\) increased by
\(\#S\) and the same upper bound on \(c\). Its link and the stable
models, with log functions \(\lambda=d^{-1}\log|J|\) for stable
\(J\), \(d>0\) integral, satisfy the basic control rules of
\S\ref{gl:patchsection}, with dimension bound \(n+j\) in degree zero.
Every link point lifts with any prescribed new logarithms in
\([-N_a,0]\).
\end{lemma}

\begin{proof}
The algebraic and lifting assertions follow by iterating
\S\ref{eq:cube}. Its chart computation proves preservation also of
each \(D_b\) on pulling back base ideals at good centres.

Here are the topological details. On an affine the bounded
seminorms form a closed subset of the product of intervals
\([0,1]\) indexed by the ring, by the defining relations.
Imposing the norm of \(\pi\) is closed, using a finite generating
list. Take the quotient of the finite disjoint union of these
compact spaces by identifying representatives of the same point.
The relation is closed since on two affines it is the image of
the compact space for their intersection, affine by separatedness.
Thus the link is compact Hausdorff. Morphisms preserving the boundary
give continuous maps by choosing affine refinements over the target
charts. In particular the proper normalized modifications above
identify the links homeomorphically by uniqueness and existence of
centres. Norms are continuous by finite generation. The inverse
image of a closed subscheme under taking centres is open, given
by the strict bound \(<1\) on its ideal.

Products and sums give sums and maxima of log functions after
clearing denominators. For the control equivalences use
Lemma~\ref{fr:gauss} with \(\eta_s\). No norm decreases, so equality
on a product requires equality on each factor. Equality on two
ideals implies equality on their sum. In particular control is
independent of presentation for log functions. If the model controls
both entries of a difference then \(\eta_s\) stays in its fibre.
Equality of functions throughout that fibre now gives the locality
rule. Principal boundary sections are controlled at every good
point, giving the rules for the model itself, the coordinates and
\(-1\). Use Lemma~\ref{fr:compare} for transitivity.
Finally, a list of rationally independent log norms yields that
many algebraically independent functions by choosing maximizing
generators. Distinct monomials in a polynomial over \(k\) have
distinct norms so cannot cancel at the largest term.
\end{proof}

\begin{lemma}[Two ideals across a strip]\ResultNode{Two ideals across a strip}\label{fr:glue}
Pointwise gluing in \S\ref{gl:patchsection} holds for these models.
\end{lemma}

\begin{proof}
Clear denominators and write \(\psi=\log|a|-\log|b|\) with cut
values \(x<y\). Let \(s,t\) be the low and high models.
Choose \(N>0\), \(u,u'\ge0\) integral with
\(Nx+1\le u'-u\le Ny-1\). Set
\(\alpha=a^N\pi^{u'}\), \(\beta=b^N\pi^u\).
On the two models use \(P\) of Lemma~\ref{fr:compare} for \(ab\)
and respectively for \(\alpha+\beta\pi,\beta+\alpha\pi\).
Thus the indicated ideals are principal on the respective good sides,
as the sums are controlled wherever both factors are controlled.
Make the two centres coincide on the overlap by that lemma. Write
\(B_1,B_2\) for the results and take
\[
                  I=B_1\beta^M+B_2\alpha^M,\qquad
                  \pi^M\subseteq B_1\cap B_2
\]
as in \cite[Prop.~9.8]{V}.

At the first centre for \(\psi<x\), the inequality
\(|\alpha|\le|\beta\pi|\) gives \(\alpha\subseteq\beta\pi\)
by principality of their sum. Hence \(I=B_1\beta^M\) there,
so this centre dominates the \(I\)-centre. Conversely at the
\(I\)-centre any member of \(I\) of maximal norm generates it,
including a product from the first summand. Hence \(B_1\) is
principal there, giving the reverse domination. The other strict
side follows by interchanging the indices. On the strip \(I\)
is monomial at the common centre, and its own centre dominates
that one by the maximal summand argument. It is therefore a
monomial refinement, giving both equivalences.
\end{proof}

\subsection{Seeing the missing direction at a critical radius}

Use \(m\) as codimension bound. We assume relative resolution for
all frames with this \(n\) and bound \(m-1\) when \(m>0\), at all
torus ranks. No assumption is made for \(m=0\).
This hypothesis will supply both the family operation and the
second operation of Proposition~\ref{gl:fill}.

\paragraph{The case \(m=0\).}\label{fr:zero}
At a log regular centre \(z\) of a stable model every proper ideal
preserved by the members lies in the ideal \(P\) of nonunit boundary
sections. At unit radius this follows by full rank and
Lemma~\ref{fr:finite}. Otherwise the residual map \(\theta_z\)
fixes \(k\), since each change on a constant is divisible by the
corresponding nonunit radius, itself zero or a boundary section
preserved up to a unit by all earlier members. Its kernel contains
\(P\) and every proper invariant ideal. Write \(r\) for the log rank.
The domain \(\mathcal O_z/P\) has codimension \(r\) by the chart,
and the character field needs at most \(r\) further generators
over the function part, since units have their ratios in that part
over \(\kappa(z)\). A kernel strictly larger than \(P\) would thus
give residual transcendence degree at most \(n+j-r-1+r\),
contradicting Lemma~\ref{fr:count}. This avoids applying a
\(k\)-linear orbit argument at unit radius, the issue in
\cite[Prop.~3.7]{F}.

It follows that a good model controls every stable \(J\).
Indeed pass to \(P(s,J)\) where the Taylor ideal is \((d)\).
The invariant ideal \(d^{-1}\overline{J\mathcal O}\) contains
\(J/d\) with unit Taylor ideal by pullback and the relative
expansion of \(d\). Hence it is the unit ideal by the preceding
paragraph and invariance of \(P\) under Taylor expansion.
The norm test gives the assertion.

\paragraph{Finite radius calculation.}
At a good centre of \(s\) put
\[
 B(J,r)=\max_{i\ge0}|D_i(J)|r^i,\qquad 0\le r\le1 .
\]
By Lemma~\ref{fr:finite} a bounded list suffices. This is the norm
at a seminorm \(\eta_{s,r}(w)\), using the weighted maximum proof
of \S\ref{eq:orbit} for the Taylor expansion. It is unchanged on
replacing \(J\) by its integral closure. The rule
\[
 B(J,r)(\eta_{s,t}(w))=B(J,\max(r,t))(w)
\]
follows by composing the two expansions. Substitution of the
component group laws into the weighted maximum gives the upper
bound, and setting either group of variables to zero gives the
other bound. The same chart works at the new centre by
Lemma~\ref{fr:finite}. The smallest \(d\) such that
\(B(J,r)\ge B(J,1)r^d\) for all \(r\) is precisely the order of
\S\ref{fr:R}, by looking just below one. Equivalent models give
the same function since their log refinements have a common centre.

We may calculate throughout with \(J\) replaced by \(\bar J\)
on the base. Then the extended ideal is strictly stable.
So is every \(D_i\) on the good open. Indeed conjugating the Taylor
action by a member gives a substitution in the Taylor variables
over the ring of series in the member variables. This follows by
taking increments and relative increments on the absolute basis,
since both the member and its formal inverse preserve boundary
sections up to units. The substitution has no constant term in
the Taylor variables, hence does not use higher Taylor orders to
compute through order \(i\). The coefficient product rule proves
stability. Such ideals on the good open can be used as ideals
downstairs after extension and a common twist by \(s^d\), by
Lemma~\ref{fr:stability}. We will specify ratios directly on the
open. Both entries of a ratio are twisted alike so the norms and
the wall equations are unaffected.

We use the following form of the valuative test. In a normal local
domain essentially of finite type over \(k\), bounds
\(|f|\le|g|\) for every real valuation of its fraction field
dominating it imply \(f/g\) regular. Otherwise some height-one
valuation has \(|g/f|<1\). Equivalently one may choose a valuation
containing the ring and satisfying this strict inequality.
There is a prime of \(R[g/f]\) containing \(g/f\) above the maximal
ideal of \(R\), since the contraction of \((g/f)\) is proper and
the quotient is a quotient of \(R\). Localize at that prime.
A height-one point over the closed point on the normalized blowup
of the maximal ideal gives a dominating discrete valuation, a
contradiction. This also constructs a dominating valuation at any
nonfield local ring, with the trivial valuation used for fields.
Thus if a finitely generated ideal has the norm of a principal
fraction throughout such a tube, the ideal equals the principal
fraction, by dividing and testing for a unit.

\begin{lemma}[The additional family, {\cite[Thm.~6.8, Prop.~10.5]{V}}]\ResultNode{The additional family}
\label{fr:round}
Let \(m>0\), and work on an invariant log regular open \(V\)
of \(X_s\). Given strictly stable ideals \(H,A,B_0,C\) there,
fix integers \(M>0,e\ge0\). Write
\(\Lambda^M=|A|/|B_0|\). On the entire tube of \(V\) suppose
\[
 \begin{gathered}
 0<\Lambda\le1,\qquad B(J,\Lambda)=|J|
                 \quad(J=A,B_0,C),\\
 B(H,\Lambda)=|C|\Lambda^e<B(H,r)\quad(\Lambda<r\le1)
 \end{gathered}
\]
where the equality is required also at \(\Lambda=1\).
Require \(A,B_0,C\) principal at centres with \(\Lambda=1\).

On a cube with variable \(T\) form over \(V\) the normalized blowup
of
\[
                 AB_0C\,(A+T^M B_0)
\]
and keep the open \(A=T^M B_0\) as ideals. Its tube consists
exactly of lifts with \(|T|=\Lambda\) over the tube of \(V\).
Appending the Taylor actions of radius \(T\) on \(V\), fixing \(T\),
makes this open a frame of bound \(m-1\), with \(n\) unchanged.

At any lift in that tube where a stable model of this new frame is
good, its extension to the cube controls the original \(s\) and
the wall entries. For \(|T|=1\) it is equivalent to the pullback
of \(s\). If
\[
                 |D_i(H)|\Lambda^i=|C|\Lambda^e
                 \quad\text{for some }i<e ,
\]
the order of the pulled back \(H\) for this model is at most \(e-1\).
\end{lemma}

\begin{proof}
The tube assertion follows from principality of the three ideals
and the sum, since equal norms then mean both summands generate.
Use the ball \(p(f)=\tau(f)(TU)\) in the coordinates of
Lemma~\ref{fr:finite}. The assumed norm bounds and the valuative
test show that every coefficient for each wall generator belongs
to its now principal ideal. Thus the blowup fractions are preserved
and the normalization argument of Lemma~\ref{fr:stability} applies.
Overlaps use substitutions \(T^{-1}g(TU)\). The formal group laws
give the prescribed laws with radius \(T\). Earlier members normalize
by the same conjugation as for derivative ideals, with \(T\)
changed at most by a unit from the new torus. Dividing the resulting
substitution by that unit times \(T\) leaves integral coefficients
since the original substitution has zero constant term in the ball
variables. On an old chart extended by \(T\), rationality modulo
powers of \(T\) follows by truncation, and changes to constants
are divisible by \(T\). Use Lemma~\ref{fr:stability} on the other
charts.

Where \(T\) is a unit the modification is monomial over the
log regular cube since \(A,B_0,C\) were principal below.
This checks the strengthened requirement of \cite[Prop.~3.8(b)]{F}.
The old absolute coordinates and \(T\) give a unit minor by the
ball and the torus of \(T\). They have rational images, as do
the new chart monomials, and generate with those monomials over
\(p\)-th powers. The minor gives \(d_p(K)+1\) algebraically
independent residual increments or ratios, by formal inversion.
Thus the codimension here is at most zero. Every further stable
model is monomial up to integral closure here, proving equivalence.

Where \(T\) is a nonunit, choose a dominating valuation. The old
independent residual generators remain unchanged after appending
the ball, since its positive coefficients on functions and relative
boundary expansions below are divisible by \(T\), preserved up to
a unit. The extra character of \(T\) remains as well. Let \(g\)
generate \(CT^e\) here. Some positive-degree coefficient of
\(p(f)\), for a generator \(f\) of \(H\), has norm \(|g|\).
Otherwise the finite maximum for \(B(H,r)\) is constant just to
the right of \(\Lambda\). Every coefficient is divisible by \(g\)
by the test on the entire tube, in particular \(f/g\) is regular.
For the extended word \(q\circ p\) the residue of
\[
          \frac{(q\circ p)(f)}g
          =\frac{(q\circ p)(g)}g\,(q\circ p)(f/g)
\]
belongs to the character and function field of the orbit. It
depends on the new variables even after setting the earlier
variables to zero. Such a series is transcendental over the
fraction field of series in the old variables. Subtract its
specialization at zero in the new variables and use the positive
order valuation in those variables, trivial on the old field and
therefore on every algebraic extension. This proves the drop.

Extend stable models by integral closure, contraction and composition,
forgetting the last family. On the open their ideals acquire a
factor which is a power of the first modification ideal, hence
principal and generated by a boundary section on their centres.
Consequently equivalence on the open persists under extension,
and \(s\) and both wall entries are controlled. At a good centre
of such a model, \(H\subseteq CT^e\) gives an upper bound
\(|C|\Lambda^e\) on the Taylor ideal. The lifted ball preserves
this local ring and its boundary, so is a substitution in its
absolute expansion. Thus \(|D_i(H)|\Lambda^i\) from the old chart
is bounded by the new degree-\(i\) norm, since degree \(d\le i\)
has been multiplied by \(T^d\). The hypothesized equality gives
the order assertion.
\end{proof}

\begin{proposition}[Simultaneous order reduction within the induction]\ResultNode{Simultaneous order reduction within the induction}
\label{fr:por}
Let \(\psi=\log|a|-\log|b|\), \(x'<x\), \(I,s_0,\ldots,s_h\)
stable, \(d\ge0\). Under the lower codimension hypothesis of this
subsection there exist stable \(t_i\) satisfying the following
test at every point \(w\) and index \(i\).

Assume \(s_i\) controls \(a,b\) and the order of \(I\) for \(s_i\)
is at most \(d\). If \(i>0\) and \(\psi\le x\) assume in addition
\(s_i\sim_w s_0\). Then \(t_i\) controls \(I,s_i\), is equivalent
to \(s_i\) wherever \(s_i\) controls \(I\), and is equivalent to
\(t_0\) if \(i>0\) and \(\psi\le x'\).
In particular the family operation of \S\ref{gl:patchsection} holds.
\end{proposition}

\begin{proof}
Induct on \(d\) simultaneously over all frames of this \(n\) and
codimension bound \(m\), without rank restriction. Use \(t_i=s_i\)
for \(d=0\) or \(m=0\). In the remaining case replace \(I\) by
\(\bar I\). On each good open let \(D_i^*=D_i(I)\), temporarily
using \(i\) as derivative index. First make \(D(I)\) principal
by \(P(s,I)\). On that model \(D_d^*\subseteq D(I)\) and the two
are equal at the centre whenever the order is at most \(d\), by
the maximal norm generator test. Apply \(P\) as well to \(ab\)
and then align the resulting models with the distinguished model
by Lemma~\ref{fr:compare}. Keep the log regular open over the
original good locus where \(ab\) is principal and the two derivative
ideals agree. It contains all required centres. Denote these models
by \(s_i^*\), their indicated opens by \(V_i\).

On each \(V_i\) put \(M=d!\) and, now writing \(D_l=D_l(I)\), take
\[
 H=I,\quad e=d,\quad C=D(I),\quad B_0=C^M,\quad
 A=\sum_{l<d} D_l^{M/(d-l)} C^{M-M/(d-l)} .
\]
We use the Newton polygon construction of \cite[Prop.~10.2]{V}.
The resulting \(\Lambda\) is the first radius with
\(B(I,r)=|C|r^d\), since the terms below degree \(d\) require
\[
            r\ \ge\ \max_{l<d}(|D_l|/|C|)^{1/(d-l)} .
\]
Equality holds at \(\Lambda\) in at least one lower term. The
identity for composing radii gives, at \(\eta_{s_i^*,\Lambda}(w)\),
the same \(|C|\) and \(B(I,\Lambda)\) as at \(w\).
Thus \(|D_l|\Lambda^l\le|C|\Lambda^d\) there as well, so
\(|A|\) cannot increase. This proves the norm conditions of
Lemma~\ref{fr:round}, including strict increase above \(\Lambda\).
If \(\Lambda=1\), \(A=B_0\) at the centre by containment and
equal norms. In particular this holds wherever \(I\) was controlled.

Use on all \(V_i\) the same \(T\) and a cube exponent large enough
that every \(\Lambda\) occurs on the link. Indeed the twisted
numerator contains a boundary power, and the denominator has norm
at most one. Denote the resulting frames of Lemma~\ref{fr:round}
by \(C_i\). Over common centres on \(V_i,V_0\) the constructions
agree literally. The ideals were computed intrinsically there,
and changes of Taylor chart give invertible substitutions. In more
detail, equality of the local rings inside \(K\) identifies open
neighbourhoods by clearing finitely many denominators in affine
charts in both directions. Take the union of these common opens.
This is invariant by the torus, since the modifications are
equivariant, and the old families are restrictions of the same
families. Thus stable ideals for one new frame restrict to stable
ideals for the other on the corresponding common open.

Choose \(x'<y<x\). On \(C_0\) take a stable model good everywhere
on the link by lower codimension relative resolution with trivial
target and empty comparison region. Transport its integrally closed
ideal on the common open and extend by contraction to \(C_i\).
Use this as prescribed model in Proposition~\ref{fr:point} on
\(C_i\) with target the unit ideal, comparison \(a,b\) and thresholds
\(y,x\). Lemma~\ref{fr:count} and the codimension drop verify its
hypothesis, including every localization. Extend all the results
to the original cube, obtaining models \(q_i\).

Fix a test point of the proposition and any lift with
\(|T|=\Lambda_i\). If comparison with index zero is required,
equivalence gives the same order for \(s_0\), hence the same
aligned centre and the same \(\Lambda\). The lift then lies on
the common open of the two frames. The transported model is good
there and controls both comparison ideals, principal already on
\(V_i\). Otherwise the pointwise comparison premise for \(i>0\)
is empty. Thus \(q_i\) is good at the lift and
\(q_i\sim q_0\) there if \(i>0,\ \psi\le y\), by the extension
assertion of Lemma~\ref{fr:round}. Moreover \(q_i\) controls
the pullbacks of \(s_i^*,a,b\) and the wall entries, and the order
of \(I\) has dropped to at most \(d-1\). Here the extended model
is considered with the old cube families only.

Apply induction on this cube to \(q_i\) and \(x',y\). At every
specified lift the resulting \(t_i'\) control \(I,q_i\), hence
also the two wall entries and \(s_i^*\). Slice all \(t_i'\)
simultaneously by \ref{eq:slice} at their respective walls with
common exponent \(M\). On the Gauss lift the pullback of the good
slice controls \(t_i'\), so by Lemma~\ref{fr:cube} the slice \(t_i\)
controls \(I,s_i^*\) downstairs. If \(s_i\) controlled \(I\), then
\(\Lambda_i=1\), \(q_i\sim s_i^*|\), and \(t_i'\sim q_i\) by
induction. The unit face clause of slicing gives reverse control,
hence equivalence with \(s_i\). Where \(\psi\le x'\) and \(i>0\),
the wall lifts agree and \(t_i'\sim t_0'\), so the simultaneous
clause gives \(t_i\sim t_0\). This proves the induction.

For the family operation take a common order bound by
Lemma~\ref{fr:finite} and use an intermediate lower threshold
strictly between the given thresholds. Near any required point
either \(\psi>x\) persists or the prescribed equivalence holds
nearby. The conclusions thus hold in the required interiors,
including the smaller comparison set by strict slack.
\end{proof}

\subsection{An interval of radii for interpolation}\label{fr:interpolate}

For two models \(t,W\) use the following relation at \(z\).
The good \(W\)-centre \(x\) dominates the good \(t\)-centre, and
on the entire tube at \(x\) the largest radius \(r\) with
\(B_t(W,r)=|W|\) satisfies
\[
                  r^q=|m_1/m_2|
\]
for \(q\ge1\) and boundary sections \(m_1,m_2\) at \(x\).
The subscript specifies the Taylor chart on the \(t\)-model.
This is the Taylor radius formula of \cite[Def.~10.10]{V}.

\begin{proposition}[Interpolation]\ResultNode{Interpolation}\label{fr:p5}
With this relation and the same lower codimension hypothesis,
operation 2 of Proposition~\ref{gl:fill} holds.
\end{proposition}

\begin{proof}
If \(m=0\) take \(t|\), exponent four and thresholds \(-3,-2\)
by \S\ref{fr:zero}. Assume \(m>0\). Write \(W\) also for its
integral closure, take \(b\ge1\) with \(\pi^b\subseteq W\),
and use a variable \(v\) of exponent \(b+4\), with
\[
           h_0=-b-3,\qquad h_1=-b-2 .
\]
Over the good part of \(t|\) make \(\pi^{b+1}+(v)\) and
\(G=\pi+(v)\) principal by monomial refinements. Put
\(\rho=|v|/|G|\), \(L=W|\). For the Taylor map on this model
take \(d\ge1\) bounding the order of \(L\) and write
\(F_i=D_i(L)G^d\), \(M=d!\). Use
\[
\begin{aligned}
 C&=\sum_{i=0}^d D_i(L)(v)^i G^{d-i},&
 H&=LG^d,\qquad e=0,\\
 A&=C^M,& B_0&=C^M+\sum_{i=1}^d F_i^{M/i}C^{M-M/i}.
\end{aligned}
\]
Then \(|C|=|G|^d B(L,\rho)\) and
\[
 \Lambda=\min\left(1,\min_{1\le i\le d}
                  (|C|/|F_i|)^{1/i}\right)
\]
is the last radius with \(B(L,r)\le B(L,\rho)\). In particular
\(\Lambda\ge\rho\), \(B(H,\Lambda)=|C|\) and the strict
inequality of Lemma~\ref{fr:round} holds. At the Gauss point for
\(\Lambda\), \(\rho\) is unchanged and the composition formula
leaves \(|C|\) unchanged. The bounds \(|F_i|\Lambda^i\le |C|\)
there give the required upper bound \(|C|^M/\Lambda^M\) on
\(|B_0|\). Thus every wall ideal is controlled at \(\Lambda=1\).
Apply \(P\) to the twisted product \(AB_0C\) to obtain
principality there. Call the resulting model \(s\).
All formulas persist on its log regular open over the initial
good part, by monomial pullback. Use Lemma~\ref{fr:round} there
with a second variable \(T\) of sufficiently large exponent, and
call the resulting open frame \(E\) and the underlying model in the
two variables \(R\).

We verify the comparison for small \(v\), the issue in
\cite[Prop.~10.11]{V}. Over a point \(z\) of the prescribed set
with \(|v|\le|\pi|^{b+1}\), every lift to \(E\) has a log
regular \(R\)-centre, equivalent to \(W||\). First
\(\rho\le|\pi|^b\le |L|\), so \(B(L,\rho)=|L|\).
On \(E\) one has \(H\subseteq C\) with \(C\) principal and
equality of norms here, so \(L\) is principal. The centre thus
dominates the model of \(W||\).

For the converse comparison start on \(W|\) and pull through
the monomial modifications from \(t|\) to \(s\), taking the
normalized product model \(W|\,s\). At the point in question
this is a log refinement of \(W|\). Indeed \(x\) dominates the
\(t\)-centre and monomial generators stay boundary sections, so
successive normalized ratio charts are monomial charts after
pullback. The product gives these same centres by the two
universal properties. On the tube at this refined centre the
inequality \(|v|\le|\pi|^{b+1}\) persists by principality of the
sum and the generator test. Thus \(|C|=|L||G|^d\) throughout,
giving principality of \(C,A\). The relation at \(x\) gives
\[
             |B_0|^q=|A|^q |m_2/m_1|^M
\]
throughout by the formula for \(\Lambda\), since all Taylor norms
are those of \(t\) below. Thus \(B_0^q\), hence \(B_0\), is
principal by the valuative test. This proves control of both wall
entries by \(W|\). On adding \(T\), the \(R\)-centre dominates
this refined centre by the first comparison, and its remaining
modification is monomial by the second. This proves the claim.

On \(E\) use Proposition~\ref{fr:point} to obtain a good model
with prescribed unit model on the small side, with test
\(\log|v|\) and thresholds \(-b-2,-b-1\). Its hypothesis on
the smaller codimension frames follows from Lemma~\ref{fr:count}.
The pointwise premise holds above the prescribed set by the
small-\(v\) claim, and everywhere over good points of \(t\)
when \(\log|v|>-b-1\). Extend to the two-variable cube.
The extension controls \(t||\) and the wall entries at all those
lifts. On the prescribed interval it is equivalent to \(R\),
hence to \(W||\). For \(\log|v|\ge-1\) we have
\(\rho=\Lambda=1\), giving equivalence to \(t||\) and control
of both wall entries by \(t|\). Slicing away \(T\) with
comparisons \(W|,t|\) by \ref{eq:slice} gives all three
requirements.
\end{proof}

\subsection{Transfer along the formal orbit}

\begin{lemma}[Gauss representatives suffice]\ResultNode{Gauss representatives suffice}\label{fr:transfer}
Over a base level class fix the norms of all cube variables. For
a fixed stable model, log regularity, control of a stable ideal
and the Taylor radius formula at the Gauss extension of
\(\eta_c(w)\) imply the corresponding assertions throughout this
set of lifts. For the last assertion the formula at a centre means
a formula throughout its tube.
\end{lemma}

\begin{proof}
First, at a cube point the word Gauss seminorm is the Gauss
extension at the indicated radii of the base word seminorm.
On a polynomial in the variables the separate torus columns
recover every homogeneous term by the weight projections of
Lemma~\ref{fr:finite}, before taking the maximum in the remaining
variables. This gives the weighted maximum formula, which extends
over the normalized chart since off the boundary the cube is
Laurent polynomial. On a stable modification the word Gauss point
projects to the old one by compatibility, hence is its unique lift.
Lemma~\ref{fr:gauss} therefore identifies the representative.

Let \(R\) be the local ring at the centre of a lift on a stable
model. Its representative has local ring \(R_{\mathfrak p}\),
\(\mathfrak p=\ker\theta_z\). We explain the descent in
\cite[Prop.~4.12, Lemma~14.5]{V}. Set
\(S=R[[U]]_{\mathfrak m_R R[[U]]}\).
The ordinary map \(R\to S\) is faithfully flat local with extended
maximal ideal. The word induces a regular local homomorphism
\(R_{\mathfrak p}\to S\), being obtained by localizing the ordinary
regular homomorphism into \(R[[U]]\) and composing with its word
automorphism as in Lemma~\ref{fr:stability}. An invariant ideal
in \(R\) extends to the same ideal of \(S\) along either map.
Thus principality at the representative descends. This works
for a stable ideal too, by applying it to the integral closure
and observing that an ideal with principal integral closure in
a normal local ring is itself principal. Divide by the generator
to see that a proper quotient ideal would make one integral over
the maximal ideal.

Every branch prime of \(R\) is contained in \(\mathfrak p\), since
the word preserves it. The ideal imposing given nonnegative orders
on the branches is invariant. Indeed it is an intersection of
symbolic powers, preserved after localization at each prime and
contraction. If this divisor is principal in \(R_{\mathfrak p}\)
its ideal is therefore principal in \(R\). The generator has
exactly the prescribed divisor, as seen by localization at all
height-one primes. Consequently the sharp monoids of boundary
sections modulo units coincide. Let \(P\) be the ideal of nonunit
boundary sections. If \(R_{\mathfrak p}\) is log regular, then
\(S/PS\) is regular by the word homomorphism and
\(R/P\) is regular by faithful flatness. Moreover \(P\) is now
prime, its height unchanged on localizing at \(\mathfrak p\).
Hence the rank and dimension condition for log regularity holds
by catenarity. The same proof with the torus alone verifies
invariance of the log regular open used throughout, since a torus
generic translate corresponds on an affine to the largest homogeneous
ideal in the point prime, by the weight projections.

For control use the invariant derivative ideals of the extended
integrally closed base ideal. Their norms agree at the two points
by the coefficient bound in \S\ref{eq:orbit}. Thus the entire
function \(B(J,r)\) agrees. For the radius comparison, principality
of \(t\) at the \(W\)-centre descends, giving domination.
Lift the two boundary sections at the representative modulo units
using the equality of sharp monoids. For \emph{any} seminorm centred
at the given \(W\)-centre, its word point has centre the same
\(\mathfrak p\), its boundary norms are unchanged and the same
comparison of Taylor norms applies on \(X_t\). This proves the
formula on the entire tube.
\end{proof}

\subsection{Trading one level for one torus rank}

\begin{proposition}[Interiors from independent values]\ResultNode{Interiors from independent values}\label{fr:p6}
Suppose \(c(A)\le m\), and assume \(\mathrm{(R)}\) for all frames
of smaller \(n\), and for those of equal \(n\), codimension at most
\(m\) and rank \(j'\) with \(j'+s<j(A)\), where \(s\ge0\).
If a model \(Z\) controls \(J\) on a set and at each point there
controls \(s+1\) stable ideals with independent logarithms, one
model controls \(J\) near that set, equivalent to \(Z\) wherever
\(Z\) controlled \(J\).
\end{proposition}

\begin{proof}
Use \(P(Z,J)\), a toric refinement and the normalized blowup of
\(J\). This retains equivalence at every point of control and
makes its centre strict crossings with \(J\) principal. Now
execute just the list construction of Proposition~\ref{fr:strict}
through ranks \(>s\), stopping before the final protection of
the ambient frame. Its only invocations of \(\mathrm{(R)}\)
are on normalized closures of strata of rank \(r>s\).
By Lemma~\ref{fr:count} either \(n\) decreases or the rank there
is \(j(A)-r\), as required. All the specified centres are fixed
by this construction.

At any point of the given set each controlled value is the value
of a boundary monomial at the resulting centre, by the norm of the
monomial Taylor ideal. Independence forces at least \(s+1\) branches.
Thus the centre lies on one of the processed closures. Its entire
inverse image under taking centres is open by Lemma~\ref{fr:cube},
and throughout it \(J\) is principal with good centre. This proves
the conclusion, without any compactness assumption on the set.
\end{proof}

We can now state the remaining inputs as assertions only at
valuations. In the first, no uniformity in a box is required.
In the second the model must work for every old tuple with the
\emph{same} auxiliary radii.

\begin{enumerate}
\item For each admissible frame and its word point \(\eta\) over
a link point of irrational level, for every stable \(J\), seek
a cube with finitely many variables of positive exponents \(N_u\),
levels \(c_u\in(-N_u,0)\), and a stable model controlling \(J\)
at the Gauss extension of \(\eta\) with those levels. Zero variables
are allowed.
\item For an admissible frame take the box, subset \(P\), model
\(\Xi\) and target \(J\) of Proposition~\ref{gl:fill}(1). With
\(\eta\) the word point at the given base class, seek a fixed
additional cube and levels as above, and a stable \(W\) controlling
\(J\) at the joint Gauss extension of \(\eta\) for every tuple
in the box. Require the Taylor radius formula for \(\Xi|,W\) at
these representatives over \(P\).
\end{enumerate}

\begin{theorem}[From the two valuation inputs to relative resolution]\ResultNode{From the two valuation inputs to relative resolution}
\label{fr:induct}
The two assertions imply \(\mathrm R_k\). It suffices to prove them
for \(n\le n_0\) to obtain \(\mathrm{(R)}\) for all frames with
\(n\le n_0\).
\end{theorem}

\begin{proof}
Induct lexicographically on \((n,m,j)\) for arbitrary frames, with
\(c\le m\). By Theorem~\ref{eq:return} it suffices at this step
to prove relative resolution on irrational walls of admissible
frames of invariants \(n,m,j+1\), with \(m\) still a bound.
Fix such a frame. On its cubes of degree \(r\), including any
auxiliary variables, the invariants are \(n,m,j+1+r\).
Thus the induction supplies the lower codimension hypothesis of
Propositions~\ref{fr:por} and~\ref{fr:p5} at every degree.
For Proposition~\ref{fr:p6} take \(s=r+1\). At equal \(n\)
its precise requirement is
\[
                 j'+r+1<j+1+r,\quad\text{or}\quad j'<j.
\]
Smaller \(n\) is available at every rank and bound. We have
therefore proved operation 3 of Proposition~\ref{gl:fill} with
shift one. Its first operation follows from valuation input 2 by
Lemma~\ref{fr:transfer}. Lemmas~\ref{fr:cube}, \ref{fr:glue}
and slicing \ref{eq:slice} supply the remaining calculus.

For the local model near a level class with an irrational level
take a stable \(a\) with irrational \(\log|a|\), by clearing
denominators and choosing one irrational entry. Apply valuation
input 1 to \(Ja\). Transfer gives control throughout the fixed
auxiliary levels over the class. Retain a maximal sublist of
these levels independent together with \(1,\log|a|\).
Slice away each omitted level at its rational expression in these
numbers, using \(\log|\pi|=-1\). The presentation is controlled
wherever \(Ja\) is, and the value of \(a\) is fixed on the base
class. With \(r\) retained levels we now control \(r+2\)
independent logarithms, including those of \(\pi,a\).
Proposition~\ref{fr:p6} gives interior control. By compactness
the projection of the failure of interior control over the class
misses a neighbourhood of the retained tuple. Slice at any nearby
rational tuple in that neighbourhood. Closed projection for the
slices as in \S\ref{gl:patchsection} gives interior control near
the original class. This works also with no retained levels.

Theorem~\ref{gl:patch} now applies on each irrational wall, compact
and saturated with one independent level. Use its target
\(\log|J|\), comparison \(\log|a|-\log|b|\) for the given
comparison ideals, and thresholds \(\log d',\log d\).
This is precisely the assertion required by Theorem~\ref{eq:return},
completing the induction. Every starting frame satisfies the bound
\(m=n+j\).
\end{proof}

In valuation input 1 a unit family radius at the centre on \(X_J\)
settles the question immediately by taking this very model.
In input 2 a unit family radius on the base makes every stable
model good over that centre and every stable ideal monomial up to
integral closure, by Lemmas~\ref{fr:stability} and~\ref{fr:cube}.
Take \(W=\Xi\), with no extra variables and radius identically one.
For the varying-radius calculation of \S\ref{gl:radsec},
Propositions~\ref{gl:radius} and~\ref{gl:product} give the formula
under the stated chart hypotheses. If the refinement of \(\Xi\)
is monomial above the indicated good centres the formula is the same
for \(\Xi\) by pullback of the absolute Taylor ideals.
The next sections derive both assertions from a single simultaneous
chart theorem, returning at \ref{fr:frozen} and
\ref{gl:directions-return}. Corollary~\ref{fr:both} will show why the formal actions
available here suffice for these two uses.
\clearpage
\section{From automorphisms to a stable centre}\label{fr:pointsec}

We use Hahn extensions, rational approximation at a Gauss tuple
and extraction of coefficients modulo powers of a maximal ideal.
The purpose is the first valuation input to Theorem~\ref{fr:induct}.
The additional axes in the chart assertion below explain its use
also in the second input.

An isometry at a generic parameter does not by itself preserve a
local ring. The parameter will have residue transcendental over
the residue field of the valued function field. We will approximate
after evaluation and use that transcendence to obtain divisibility
of \emph{every} Taylor coefficient before evaluation. This is
the role of the condition on small elements in \ref{eq:small}.

\subsection{The ambient valued field}\label{fr:hahn}

Take a coefficient field \(\kappa\) and let
\(\Omega=\kappa((t^{\mathbb R}))\) be the Hahn field, with
well-ordered supports, \(|f|=\exp(-\min\operatorname{supp} f)\)
for \(f\ne0\). The coefficient at exponent zero on the valuation
ring gives residue field \(\kappa\), and \(t^{-\log r}\) has
norm \(r>0\). Nonzero constants have norm one.
We use Poonen's construction and embedding theorem
\cite[\S5, Thms.~1--2, Cor.~4]{frP}. Spherical completeness
can be seen directly. A closed ball of radius \(r>0\) prescribes
all coefficients with exponent \(<-\log r\). In a nested system
the prescriptions agree. Fill unprescribed places with zero.
The support is well ordered since each nonempty subset has a
nonempty initial segment belonging to the support of one centre.
A ball of radius zero settles the assertion immediately.
This includes pairwise intersecting systems by the ultrametric
inequality and gives completeness by taking shrinking balls
along a Cauchy sequence.

For any spherically complete subfield \(D\subset E\) and \(z\in E\)
there is a best approximation \(a\in D\). Indeed the balls in
\(D\) with centres \(b\) and radii \(|z-b|\), for all \(b\in D\),
are nested and any common point works. In particular there is no
proper immediate extension. Equal groups and residues would permit
subtracting an element with the same leading term as the nonzero
error \(z-a\).

Suppose now that \(\kappa\) is algebraically closed. Then
\(\Omega\) is algebraically closed by Poonen's Corollary~4,
since its value group \(\mathbb R\) is divisible.

In particular a real-valued field \(K\) trivial on \(k\) embeds
isometrically over \(k\) in such an \(\Omega\) with \(\kappa\)
of any sufficiently large cardinality. Take \(\kappa\) containing
\(k\) algebraically closed with
\(\#\kappa>\max(\#K,\aleph_0)\). Its transcendence degree over
\(k\) equals its cardinality by counting finite rational expressions
and algebraic roots. The residue field of \(K\) has cardinality
at most \(\#K\), so embeds over \(k\) in \(\kappa\), and the value
group embeds in the real value group as specified. These are the
extension hypotheses in Poonen's Theorem~2 with initial subfield
\(k\). For a change of chart one needs an automorphism of the
ambient field extending a given identification.

\begin{lemma}[Isometries on small subfields]\ResultNode{Isometries on small subfields}\label{fr:large}
In a spherically complete algebraically closed field \(E\) with
all positive real values, suppose the residue field has uncountable
cardinality \(\lambda\). Every isometric embedding into \(E\) of
a subfield of cardinality \(<\lambda\) extends to an isometric
automorphism of \(E\).
\end{lemma}

\begin{proof}
We give the two-sided version of the extension argument
\cite[Thm.~2]{frP}. For two complete algebraically closed ambient
fields extend a given partial isometric isomorphism to a maximal
one \(D\simeq D'\) by unions of chains and Zorn's lemma. Both
subfields are closed, since the isometry and its inverse extend
by limits. They are algebraically closed as well. A root on the
first side of an irreducible polynomial can be paired with any
root on the second. The extended norms agree by Conrad's uniqueness theorem
\cite[Theorem 6.4]{glAbs} over the complete base, with the
trivial case as in Lemma~\ref{gl:amalgam}.

If both ambient groups are \(\mathbb R_{>0}\), maximality forces
all values to occur on both subfields. Otherwise choose elements
on both sides of the same missing radius. Its class has infinite
order modulo the common divisible group. Distinct terms in one
variable have distinct norms, so matching these elements extends
the isometry. Next, if the first ambient residue field is algebraic
over that of \(D\), it equals that of \(D\) by algebraic closedness.
For any missing \(z\) on this side the distances \(|z-b|\),
\(b\in D\), have no minimum, by the same leading term subtraction
as above. In the second ambient field, assumed spherically complete,
intersect the closed balls of radii \(|z-b|\) about the images of
\(b\). A point \(z'\) there realizes all distances \emph{exactly},
by using for each \(b\) one strictly closer approximation. Linear
factorization over \(D\) gives an isometric extension, impossible.
This proves surjectivity of that projection of the graph, with the
other projection treated independently by symmetry.

For the statement choose transcendence bases of the ambient residue
field over the two residue images of the small field. Both have
cardinality \(\lambda\) by the cardinal calculation above, without
a regularity assumption. Biject them and pair unit lifts. They
give an isometric extension since in each polynomial one can divide
by a largest coefficient and reduce, obtaining a nonzero polynomial
in independent residues. Both ambient residue fields are now
algebraic over the enlarged residue images. The maximal extension
just constructed is onto in both projections.
\end{proof}

\begin{remark}[Separable agreement in a prescribed ambient field]\ResultNode{Separable agreement in a prescribed ambient field}\label{fr:separable}
The spectral argument of Lemma~\ref{eq:clopen} works also with
any prescribed isometric inclusion \(E\subset H\) in a complete
algebraically closed field. Let \(D\subset E\) be as there and
\(B\) the closure in \(H\) of the algebraic closure of \(D\).
It is algebraically closed by the completion theorem used in
Lemma~\ref{gl:amalgam}. Then
\[
  \Sigma_B(H)\longrightarrow\Sigma_D(E)
\]
has image exactly the pairs agreeing on \(E\cap D^{\rm sep}\).
Indeed extend such a pair to the algebraic closure of \(E\)
inside \(H\), with agreement on the algebraic closure of \(D\),
as in Lemma~\ref{eq:clopen}. Amalgamate the target with \(H\)
over the first copy of this algebraic extension and then over
the second, by Lemma~\ref{gl:amalgam}. The embeddings still
agree on the algebraic base, hence on \(B\) by continuity.
The converse and continuity of restriction follow on pure
tensors and their finite sums. For two different extensions
of the algebraically closed base the same compact spectrum
description applies. Their separated completed tensor is a
nonzero domain by \cite[Theorem 9]{eqBen}, so their spectrum
is nonempty and connected by \cite[Theorems 2.14, 2.18]{eqSch}.
\end{remark}

\begin{proposition}[Prescribing Gauss values]\ResultNode{Prescribing Gauss values}\label{fr:gaussweights}
For any extension \(L\subset E\) of valued fields of arbitrary
rank, use additive notation. Given values \(\gamma_i\in vE\) for
\(i\in I\), let
\[
 H=\{h\in\mathbb Z^{(I)}:h\cdot\gamma\in vL\}.
\]
There is a tuple \(b\in E^I\) giving
\(v(\sum c_db^d)=\min_d(v(c_d)+d\cdot\gamma)\)
on nonzero polynomials over \(L\) if and only if
\[
      \operatorname{rank} H
        \le\operatorname{trdeg}_{\widetilde L}\widetilde E.
\]
For \(L\) of cardinality less than that of an uncountable
coefficient field \(\kappa\) in a Hahn field with any ordered
exponent group, a single choice \(b_i=\alpha_i t^{\gamma_i}\)
with \(\alpha_i\in\kappa^\times\) works simultaneously for all
assignments of exponents exactly when \(\# I\le\#\kappa\).
\end{proposition}

\begin{proof}
The separate value and residue tests appear in Kuhlmann
\cite[Thms.~5.1, 5.3, Lemmas 6.35, 6.37 and Exercise 6.5]{frK}.
We give the relation test and uniform choice by reconstructing
the argument with a finitely generated subgroup of relations of full rank
in each finite test.
For any rational basis \(h_j\in H\) choose \(a_j\in L^\times\)
of value \(h_j\cdot\gamma\). For a tuple of the required values
the exact test is independence of the residues of
\(b^{h_j}/a_j\). Indeed a relation would lift to a Laurent sum
of distinct exponents, all of value zero with sum of positive
value or zero as an element, contrary to the formula after
clearing negative powers. Conversely divide a polynomial by one
term of minimal value. The other minimal terms then have exponent
differences in \(H\). Take finitely many basis vectors spanning
those differences rationally, and an integral basis of the subgroup
generated by these vectors and the differences. Its rank equals
the number of selected vectors. Normalize its monomials by elements
of \(L\) as above. Their residues are independent since they
generate a field containing that many independent old residues.
The minimal terms give distinct Laurent monomials on reduction
with nonzero coefficients. This proves the formula.

For existence choose indices \(S\) giving a basis of the value
classes in their rational span modulo \(vL\). For each remaining
index \(j\) take a relation \(h_j\in H\) supported in \(S\cup\{j\}\)
with positive \(j\)-entry, clearing denominators and torsion.
Projection onto the remaining coordinates shows these form a
rational basis of \(H\). Start with arbitrary elements of the
given values on \(S\). Process the remaining indices in the initial
ordinal of their cardinality. At each step the previous residues
generate a field of strictly smaller transcendence degree than
the number of these indices. If the next normalized residue is
algebraic over that field, multiply \(b_j\) by a unit lifting a
transcendental residue. Its positive power contributes a new
independent factor, changing no earlier test. For the Hahn assertion
take independent coefficients over the subfield generated by all
leading coefficients from \(L\), which still has cardinality
\(<\#\kappa\). The initial coefficient of any evaluated polynomial
is nonzero by independence. Necessity follows with all weights
zero. In particular arbitrary finite Gauss tuples exist in the
large Hahn field, including the empty tuple.
\end{proof}

\begin{example}[Scope of the large field assertions]\ResultNode{Scope of the large field assertions}\label{fr:hahnscope}
For \(\kappa\) the algebraic closure of a rational function field
over \(\mathbb F_p\) on an uncountable set of variables including
\(x_0,x_1,\ldots\), the subfield generated by this countable
list is small even though of infinite transcendence degree.
On the entire field there can be no new unit Gauss coordinate
\(b\), by testing \(X-b\). Shifting the displayed variables one
place, fixing the rest and extending to the algebraic closure,
also gives a coefficientwise isometry of the entire Hahn field
whose image misses \(x_0\). It cannot be extended to an automorphism.
An embedding on a small domain must still be isometric. Already
\(t\mapsto t^2\) on \(\mathbb F_p(t)\) fails this test.

Countability of the residue field would preclude
\(\max(\#L,\aleph_0)<\#\kappa\) even for the prime field.
Algebraic closedness requires a condition on residues, as
\(X^2+1\) has no root over the Hahn field with coefficients
\(\mathbb F_3\), by reduction. Completeness alone cannot provide
all values, as ordinary Laurent series lack radius
\(e^{-\sqrt 2}\). Finally the Hahn series
\(z=\sum_{i\ge1}t^{-1/p^i}\) has well-ordered support and
\(z^p-z=t^{-1}\) by shifting exponents, although its finite
partial sums are not Cauchy.
\end{example}

\subsection{Strict preservation of leading terms}\label{fr:leadsec}

An extension that only preserves the norm can change a residue.
For controlling coefficient supports the following strengthening
of the maximal extension argument is useful. It applies without
a cardinal bound. Write \(a\equiv_* b\) if both vanish or
\(|a-b|<|a|\). This relation is symmetric and multiplicative,
and passes to inverses. It can fail under addition.

\begin{proposition}[Strict extension]\ResultNode{Strict extension}\label{fr:lead}
Let \(E\) be real valued, spherically complete and algebraically
closed. An embedding \(\sigma:D\to E\) of a subfield satisfying
\(\sigma(a)\equiv_*a\) for all \(a\) extends to an automorphism
with the same property.
\end{proposition}

\begin{proof}
Choose a maximal extension among such partial isomorphisms by
Zorn's lemma. Continue to write \(\sigma,D\) for its map and
domain. To adjoin \(b\notin D\) one wants a corresponding \(y\)
with
\[
              b-c\equiv_* y-\sigma(c)\qquad(c\in D).
\]
Writing \(r_c=|b-c|\), success with a particular \(c\) implies
success with every \(d\) for which \(r_d\ge r_c\). Indeed the
two errors differ by \(\sigma(c-d)-(c-d)\), of norm strictly
less than \(r_d\), using \(|c-d|\le r_d\). More generally it
suffices that the error at \(c\) be strictly less than \(r_d\).

If \(b\) is algebraic, one can even take \(y\) a root of the
transported minimal polynomial. We give the root argument.
If monic \(g\) and a polynomial \(f\) have corresponding coefficients
equivalent under \(\equiv_*\) and \(f(a)=0\), then some root
of \(g\) is equivalent to \(a\). For \(a=0\) this follows from
the constant term. Otherwise
\[
             |g(a)|<\max_i|g_i||a|^i
                   =\prod_{g(t)=0}\max(|a|,|t|),
\]
with multiplicities, by coefficient comparison and the weighted
Gauss product. Hence one factor \(|a-t|\) is strictly smaller
than its bound. Apply this argument after translating the variable
by \(c\) in the original monic polynomial over \(D\), then
transporting by \(\sigma\). The finite set of transported roots
contains a candidate at each \(c\). The closest among any finite
list of centres gives a candidate for the whole list. Thus a
single root works at all centres.

If \(D\) failed to be algebraically closed choose an irreducible
polynomial over \(D\) of least degree \(>1\) and take such a pair
\(b,y\) of roots. Every polynomial of smaller degree splits over
\(D\), so the linear factor test proves strict equivalence on all
representatives of degree below that of the polynomial. This
extends the isomorphism to \(D(b)\), contradicting maximality.
Consequently \(D\) is algebraically closed.

For an arbitrary missing \(b\), if \(r_c\) has a minimum take
\(y=\sigma(c)+b-c\) at a minimizer. Otherwise intersect the
closed balls of radii \(r_c\) about \(\sigma(c)+b-c\).
They are nested by the error comparison, and a strictly closer
centre gives the required strict bound at each \(c\).
Then \(y\notin \sigma(D)\), so linear factorization extends the
isomorphism to \(D(b)\), again impossible. Apply the same
argument to the inverse for surjectivity.
\end{proof}

\begin{corollary}[Coefficient support]\ResultNode{Coefficient support}\label{fr:support}
If \(D\) is an algebraically closed subfield of \(E\) as above
and \(|b'-b|<|b-c|\) for every \(c\in D\), an automorphism
preserving leading terms over \(D\) takes \(b\) to \(b'\).
In the real Hahn field over algebraically closed \(\kappa\) take
a constant ground \(k\) and a \(k\)-embedding
\(P:K\to\Omega\) with coefficients in \(\kappa_0\supset k\).
Let \(d=\operatorname{trdeg}_k K<\infty\).
Suppose a class of \(k\)-embeddings, for an equivalence relation
respecting postcomposition by \(k\)-automorphisms, is fixed by
every leading-term-preserving automorphism fixing \(P(K)\).
It has a representative with all coefficients in an algebraically
closed subfield of \(\kappa\) of transcendence degree at most \(d\)
over \(\kappa_0\). Thus every coefficient automorphism fixing that
subfield fixes the class.
\end{corollary}

\begin{proof}
Both \(b,b'\) are outside \(D\) and hence transcendental over it.
The linear factor test and Proposition~\ref{fr:lead} prove the
first assertion. Start with \(A\) the relative algebraic closure
of \(\kappa_0\) in \(\kappa\). If a series has first coefficient
outside \(A\) at exponent \(\gamma\), its distance to every element
of \(D=A((t^{\mathbb R}))\) is at least \(e^{-\gamma}\).
The field \(D\) is algebraically closed by \S\ref{fr:hahn}.
Thus one may replace the entire tail strictly after \(\gamma\)
by any other tail via such an automorphism over \(D\).
Apply this to the images of successive elements of a transcendence
basis, deleting that tail and adjoining only the first new coefficient
to \(A\), followed by relative algebraic closure. Earlier images
and \(P(K)\) are fixed, so the class is unchanged. At the end every
algebraic element over the field of these images lies in the final
\(D\), since \(D\) is algebraically closed. This proves the bound.
\end{proof}

\subsection{Substitution when the constants move}\label{fr:sharp}

Take the large Hahn field of \S\ref{fr:hahn}, algebraically closed
of characteristic \(p>0\), with coefficient cardinal uncountable.
A subfield is small if its cardinality is strictly smaller.
Let \(k\subset\Omega\) be trivially valued and \(F\)-finite,
with absolute \(p\)-basis \(s\). We follow
\cite[Defs.~7.4--7.5, Lemma~8.5]{F}.
For \(L\supset k\) write \(L^\sharp\) for the coordinates of
solutions in the \emph{metric closure} of \(L\) of finite square
systems
\[
                  G(Y,\Phi(Y))=0
\]
having nonzero Jacobian determinant after composition. The
polynomials \(G\) have coefficients in \(L\), and the finitely
many formal series \(\Phi\) over \(k\) take as arguments subtuples
of norm \(<1\) at the solution. Infinite sums with terms tending
to zero converge here, since every finite tail sum is bounded
by the largest remaining term. In particular all the evaluations
and their formal derivatives converge.

For \(D\supset k\) a subring of the valuation ring write \(D_{(v)}\)
for the localization at elements of norm one. Its \emph{local}
sharp ring consists of polynomial values in the solutions and
series values, with coefficients of the systems and polynomials
in \(D_{(v)}\), requiring an initial tuple in \(D_{(v)}\)
with the series arguments of norm \(<1\), errors of norm \(<1\)
and determinant of norm one. Use the solution within distance
\(<1\) of this tuple. Indeed on that ball all Taylor coefficients
are bounded by one. Solving the linear correction with the inverse
Jacobian keeps determinant norm one and squares the error bound.
The corrections therefore converge, and two distinct solutions
in the ball are impossible since the linear part is isometric
and the remainder strictly smaller. This ring lies in the metric
closure of \(D_{(v)}\). The iterations stay there because each
series is a limit of polynomials and inverses of units of norm
one in the closure are limits of inverses from \(D_{(v)}\).

\begin{lemma}[Transport of the sharp field]\ResultNode{Transport of the sharp field}\label{fr:transport}
The set \(L^\sharp\) is a field. Let \(K/k\) be finitely generated
and \(\phi:K\to\Omega\) have image in the closure of \(L\),
with \(\sup_{c\in k}|\phi(c)-c|<1\). If it sends some \(p\)-basis
of \(K\) into \(L^\sharp\), it sends \(K\) into \(L^\sharp\).
An isometric automorphism \(g\) of \(\Omega\) satisfying the
same ground bound and \(g(L)\subset L^\sharp\) also satisfies
\(g(L^\sharp)\subset L^\sharp\).
\end{lemma}

\begin{proof}
Concatenate systems and adjoin equations for sums, products or
inversion of a nonzero element. The Jacobian is block triangular.
The same argument allows coefficients from \(L^\sharp\), treating
them as new unknowns with their own systems.

For \(c\in k\) put \(T_s(c)\) equal to the absolute additive Taylor
expansion. With \(E=\phi(s)-s\) we have
\[
                      \phi(c)=T_s(c)(E).
\]
Indeed both maps agree on \(s\) and differ on \(k\) by at most
some \(\rho<1\). Expand \(c\) in basis monomials over \(k^{p^n}\).
The bound improves to \(\rho^{p^n}\) by the Frobenius power.
Now write \(t\) for the chosen \(p\)-basis of \(K\).
There exists a finitely generated \(k\)-algebra \(B\subset K\)
with fraction field \(K\), containing \(t\), with \(B=B^p[t]\).
Start with such generators, use finiteness over the \(p\)-powers
and equal fraction fields to clear the finite module quotient
by one nonzero element of the smaller ring, and invert that element.
Choose generators \(h\) including \(s,t\), and write
\(h_i=\sum_I t^I P_{iI}(h)^p\). Then \(\phi(h),E\) solve
\[
 Y_i-\sum_I \phi(t)^I
       \left(\sum_\alpha T_s(c_{iI\alpha})(E)Y^\alpha\right)^p=0,
 \qquad E_l-Y_{s_l}+s_l=0
\]
for the coefficients \(c_{iI\alpha}\) of the \(P_{iI}\).
The diagonal blocks are identities since the \(p\)-powers have
zero derivatives. This puts \(\phi(h),E\) in \(L^\sharp\),
and the Taylor identity puts \(\phi(k)\) there too.

For the automorphism assertion transform every ground series
\(\sum c_I Z^I\) to
\(\sum T_s(c_I)(E)Z^I\), with \(E=g(s)-s\in L^\sharp\).
Regard this as a series over \(k\) in the combined variables
and adjoin equations prescribing \(E\). Its evaluation and
its derivatives agree with the transported ones by convergence
at the two strict bounds. The transported determinant remains
nonzero and the coordinates lie in the closure of \(L\) by
continuity. This proves the last assertion.
\end{proof}

\subsection{Values of formal actions at generic parameters}

A unit Gauss tuple \(a\) over \(K\) is one giving the coefficient
maximum on all polynomials. For a bounded series \(F\) over \(K\)
write \(\|F\|=\sup |F_i|\). A polynomial pair \((N,Q)\)
approximates \(F\) to precision \(\epsilon\) if
\[
 Q(0)=1,\qquad \|Q\|\le1,\qquad \|FQ-N\|\le\epsilon.
\]
Use \(a\) only for series admitting approximations to all precisions.
Then \(N(a)/Q(a)\) has a unique limit denoted \(F[a]\).
Indeed \(Q(a)\) is a unit in the valuation ring and for any two
approximations the cross difference has norm bounded by the worse
precision. The limit is in the closure of \(K(a)\) and has norm
\(\|F\|\), since multiplication by \(Q\) is isometric by bounded
formal inversion. This avoids summing a series at its convergence
boundary.

\begin{lemma}[Evaluation calculus]\ResultNode{Evaluation calculus}\label{fr:eval}
Evaluation is a homomorphism on the ring of approximable series.
Rational series in that ring have their rational values.
The ring admits inversion of elements of constant term one and
norm one. Evaluation commutes with isometric transport and with
rational substitutions of norm at most one, zero constant, bounded
polynomial numerators and denominators of constant term one and
norm one, whenever the substituted tuple is again unit Gauss.
\end{lemma}
\begin{proof}
Multiply denominators to add and multiply approximations. The errors
for a product are bounded by the larger of the two individual
errors times bounds for the other factors. The polynomial identity
for a rational series proves the rational evaluation assertion,
since nonzero polynomials do not vanish at a Gauss tuple. For
inversion change the numerator of an approximation by a constant
of norm at most \(\epsilon<1\) to make its constant one. It is
then a permissible denominator and exchanging numerator and
denominator approximates the inverse. Transport follows by
transporting approximants. For substitution clear all finitely
many denominators appearing in the two substituted polynomials by
the same power of their product. The error cannot grow, since
the formal substitution into each coefficient is a finite sum
and has operator norm at most one.
\end{proof}

Say a formal action \(q\) is \emph{carried} at a local ring
\(R_0\) by \(S\subseteq R_0\), \(\operatorname{Frac}S=K\),
if it preserves \(S\), is rational modulo every power of
\(t\in S\cap\mathfrak m_{R_0}\), satisfies
\(q(c)-c\in tS[[X]]\) for \(c\in k\), and the elements of \(K\)
with rational transforms over \(K\) generate \(K\) over \(K^p\).
Here \(t\) may vanish. We use this condition with a valuation
centred on \(R_0\) and fixed by \(q\) on the unit ball, so
\(\|q(f)\|=|f|\) for \(f\in K\). The action law has parameters
\(\delta_i\in K\), \(|\delta_i|\le1\), fixed by \(q\), with
\[
                      X*Y=X+Y+\delta XY
\]
componentwise, including additive directions. Embed \(K\) in
\(\Omega\) as a small field, omitting the embedding in formulas.
Choose a finite unit Gauss tuple \(a\) with a distinct slot for
each variable of \(q\), padding by unused slots as necessary.
Extend \(\delta\) by zeros.

\begin{proposition}[Realization of a family]\ResultNode{Realization of a family}\label{fr:family}
There exists an isometric automorphism \(g\) of \(\Omega\)
fixing \(a\), with \(g(f)=q(f)[a]\) on \(K\),
\(\sup_{c\in k}|g(c)-c|<1\) and \(g(K(a)^\sharp)=K(a)^\sharp\).
For unit Gauss parameters \(a',a''\) jointly over \(K\),
evaluating first at \(a'\), then evaluating the transported
action at \(a''\), is exactly evaluation at \(a'*a''\).
\end{proposition}

\begin{proof}
On \(S\) use the rational approximations modulo \(t^m\), with
errors at most \(|t|^m\). For a fraction \(x/y\) use
\(q(x)/y\) divided by \(q(y)/y\), whose norm and constant term are
one. Lemma~\ref{fr:eval} gives an isometry
\(\chi:K\to\Omega\). It moves constants by at most \(|t|\).
The assignment extending \(\chi\) and fixing \(a\) is isometric
on \(K(a)\). Indeed for \(P=\sum P_dX^d\) the transformed value
is evaluation of \(\sum q(P_d)X^d\). At an index of least total
degree among the largest coefficients of \(P\), the coefficient
is the original one plus terms strictly smaller. Thus the norm
is unchanged. Apply Lemma~\ref{fr:large}.

For iteration, let \(b,c\) be two joint unit Gauss tuples, or
take \(c=b\). Let \(\chi_b\) denote evaluation of \(q\) at \(b\).
The tuple \(c\) is Gauss over \(\chi_b(K)\), by independence over
the closure of \(K(b)\) in the joint case and by the preceding
isometry in the diagonal case. If \(F\) is approximable and
\(q_Y(F)\), acting on coefficients, has a value at \((b,c)\)
in variables \(Y,X\), then
\[
      q_Y(F)[b,c]=(\chi_b)_*F[c].
\]
In the diagonal case take the value of the series after diagonal
substitution. To check the assertion apply \(q_Y\) to the error
\(FQ-N\). Neither this operation nor identification of variables
increases the bound. The polynomials \(N,Q\) evaluate with
coefficients transported by \(\chi_b\), and the resulting
denominator still has norm one. Thus the two quantities differ
by at most each precision \(\epsilon\). For \(F=q(f)\) in the
joint case the required value exists by the formal group identity
and substitution. The tuple \(b*c\) is Gauss since substitution
preserves polynomial coefficient maxima, by setting the second
group to zero for the reverse inequality. This proves the group
identity, also under arbitrary isometric transports with the stated
images of \(K,a\).

For the inverse use \(\iota_i(X)=-X_i/(1+\delta_iX_i)\).
The tuple \(\iota(a)\) is unit Gauss. Indeed on polynomials of
component degrees at most \(d_i\), substitution followed by
multiplication by \(\prod(1+\delta_iX_i)^{d_i}\) is a contraction
and an involution. Apply diagonal iteration to
\(F=q(f)(\iota(X))\). The diagonal series equals \(f\) since
\(q\) fixes the \(\delta_i\). Hence \(F[a]=g^{-1}(f)\).
Both \(g,g^{-1}\) send \(K\) into the closure of \(K(a)\), and
send its rational-transform \(p\)-generators into \(K(a)\).
A \(p\)-basis can be selected among these generators by successively
adjoining elements outside the intermediate field over \(K^p\),
each increasing degree by \(p\). Both automorphisms satisfy the
ground bound by isometry. Apply Lemma~\ref{fr:transport} to each
with \(L=K(a)\), using that both fix \(a\). This proves equality
of the sharp fields.
\end{proof}

\subsection{The simultaneous chart input}\label{fr:sc}

Here is the exact conditional input we need from
\cite[\S7.3, Theorem \(\mathrm{SC}_F\)]{F}. Its hypotheses use
the following conventions.

\begin{itemize}
\item A valuation chart of \(K/k\) consists of a local ring \(R\)
at the valuation centre of an affine model over \(k\), with absolute
\(p\)-basis \((x,y,W)\) of \(K\). The \(x,y\) are parameters and
\(\bar W\) a \(p\)-basis of the residue field of \(R\). The
\(|x_i|\) are multiplicatively independent of number the rational
rank, and the valuation residue field is algebraic over
\(\kappa(R)\). A regular coordinate system dispenses with these
last two requirements. Its translations add a variable to one
coordinate, or multiply it by one plus a variable for an \(x_i\),
fixing the other coordinates.
\item A monomial is a Laurent monomial in \(x\) times a unit in
\(R\). It is adapted if it belongs to \(R\) when its norm is at
most one and is divisible there by \(\prod x_i\) when its norm
is strictly smaller. Monomial denominators over \(D\) mean
\(D\subset R\) and for every \(f\in R\) there is a monomial
\(b\in D\) with \(bf\in D\).
\item An automorphism family is an isometry \(g\) of \(\Omega\)
as in Proposition~\ref{fr:family}, required to fix \(a\) and
preserve \(K(a)^\sharp\) with the strict uniform bound on ground
movement. For a group law it suffices to have the indicated
transport identity up to relative error uniformly \(<1\) on
\(K^\times\). We need only families satisfying exact identity.
Precisely, let \(j_1,j_2,j_3\) be isometric automorphisms sending
\(a\) respectively to \(a',a'',a'*a''\), with \(j_1,j_3\) fixing
\(K\) and \(j_2|_K=j_1g|_K\). We have \(j_2g=j_3g\) on \(K\).
A coordinate torus fixes the coefficient field and the other
torus coordinates, multiplying its own by \(1+a_i\) for one slot.
Stability at a chart means preservation in both directions of
the local sharp ring of \(R[a]\), with \(g(x_i)/x_i\) belonging
to this ring for all \(i\).
\end{itemize}

\begin{question}[Stable charts after adding variables]\ResultNode{Stable charts after adding variables}\label{fr:scproblem}
Take \(K_0/k\) finitely generated and small, \(k\) trivially
valued and \(F\)-finite. Suppose local monomialization holds at
all thick embeddings of \(K_0\) over the image of its ground,
meaning charts with monomial denominators for any prescribed
affine model and adaptation of any finite list of nonzero field
elements. Let \(K=K_0(\chi)\) be purely transcendental and thick,
with a finite nonempty unit Gauss tuple \(a\) over \(K\).
Take finitely many automorphism families with group laws, including
the separate coordinate tori of \(\chi\). Fix an affine model
\(A\) over \(k\), a finite \(\Psi\subset K^\times\), finitely
many translations \(\alpha_i\) of regular coordinate systems
over \(k\), \(0<d<1\) and \(\gamma>1\).

Find a finite Gauss tuple \(u\) over \(K(a)\) of radii
\(c_b\in(0,1)\), a valuation chart over \(k\) of \(K(u)\)
with monomial denominators over \(A[u]\) adapting \(\Psi,u\),
and automorphism families over \(K(u)\) stable at it. These
must include one agreeing on \(K\) with each given family and
fixing \(u\), and a separate coordinate torus for every \(u_b\).
For each translation choose an index \(b=b(i)\) with
\(c_b\le d\) and \(c_b<\gamma r\) whenever
\(\alpha_i\) fails to preserve the valuation at radius \(r>0\).
Require on extending the translation fixing \(u\), and scaling
its variable by \(u_b\), that the chart ring be preserved and
each \(x_l\) go to a unit multiple. If \(c_b<d\), some
positive-degree coefficient on a ring element or in an image
ratio for an \(x_l\) must be a unit.
\end{question}

Theorem~\ref{fr:sharpfull} proves this assertion, including
the case of distinct caps. We first explain its use for frame
actions. One must descend from the value at a generic parameter
to every coefficient of the original ring map.

\begin{lemma}[Divisibility before evaluation]\ResultNode{Divisibility before evaluation}\label{fr:divide}
Suppose \(K\) thick and \(R\) the ring of a valuation chart over
\(k\). Let \(a\) be a unit Gauss tuple and \(q\) a carried action
as above with carrier \(S\subset R,\ t\in\mathfrak m_R\).
If \(h\in S\), \(0\ne b\in R\), and \(q(h)[a]/b\) is in the
closure of \(R[a]_{(v)}\), then
\[
                            q(h)\in bR[[X]] .
\]
\end{lemma}

\begin{proof}
View \(X\) as the full list of slots, permitting unused variables.
Write \(z=q(h)[a]\) and \(\mathfrak m=\mathfrak m_R\).
The regular parameters and lifted residue basis generate \(R\)
over \(R^p\) by Lemma~\ref{fr:finite}. Fix \(n>0\) and take
\(\epsilon<\varepsilon_n\) of Lemma~\ref{eq:small}.
Choose \(l\ge n\) with \(|t|^l\le\epsilon\).
By the carrier hypothesis
\(Qq(h)-P\in t^l S[[X]]\), with polynomials over \(S\) and
\(Q(0)=1\). Thus \(|zQ(a)-P(a)|\le\epsilon\).
Choose polynomials \(G,H\) over \(R\) with \(|H(a)|=1\) and
\(|z-bG(a)/H(a)|\le\epsilon\). It follows that every coefficient of
\[
                              PH-bGQ
\]
has norm at most \(\epsilon\), by the Gauss condition, and so lies
in \(\mathfrak m^n\). Modulo \(I=(b)+\mathfrak m^n\), multiplication
by \(H\) on polynomials is injective. Indeed its reduction is
nonzero, so it acts injectively on each graded piece of the
finite maximal ideal filtration, a free polynomial module over
the residue field. Thus \(P=0\bmod I\), and \(Q\) is formally
invertible. All coefficients of \(q(h)\) belong to \(I\).
Intersect over \(n\) by Krull intersection on \(R/(b)\)
\cite[Tag 00IJ, Lemma 10.51.5]{Stacks}.
\end{proof}

\begin{corollary}[From stability to preservation]\ResultNode{From stability to preservation}\label{fr:preserve}
In the setting of Lemma~\ref{fr:divide}, assume monomial denominators
over \(S\), and that the automorphism representing \(q\) is stable
at the chart. Then \(q\) preserves the chart.
\end{corollary}

\begin{proof}
For \(f\in R\) choose a monomial \(b\in S\) with \(bf\in S\).
The exponents of \(b\) are nonnegative by regular parameters.
Stability puts \(g(b)/b\) and \(g(bf)/b\) in the local sharp
ring of \(R[a]\), hence in the required closure by
\S\ref{fr:sharp}. The lemma applied to \(b,bf\) gives the two
series divisible by \(b\). The first quotient is a unit series,
so \(q(f)\in R[[X]]\). For \(f=x_i\), \(bx_i\) is itself a
monomial and the same argument gives \(q(x_i)/x_i\) integral
with constant term one.
\end{proof}

\begin{theorem}[Chart with specified translation axes]\ResultNode{Chart with specified translation axes}\label{fr:vc}
Assume the local monomialization assertion of \S\ref{eq:lu}
in transcendence degrees at most \(n\) over all \(F\)-finite
fields of characteristic \(p\), and an affirmative solution of
Problem~\ref{fr:scproblem}. Let \(K=K_0(\chi)\) be purely
transcendental with \(K_0/k\) finitely generated of transcendence
degree at most \(n\). Let a nontrivial real valuation of \(K\),
trivial on \(k\), be invariant under an \'etale ball. Take \(A\)
an affine model over \(k\) and finitely many actions carried at
its centre \(R_0\), preserving the valuation at radius one, including
the coordinate tori of \(\chi\). Take \(\Psi,\alpha_i,d,\gamma\)
as in the problem.

Then one can select \(c_b,b(i)\) with exactly the bounds there,
so that on every purely transcendental Gauss extension \(K(v)\)
of radii \(c_b\) there is a valuation chart with centre essentially
of finite type over \(k\), monomial denominators over \(A[v]\),
adapting \(\Psi,v\), preserved by all given actions extended
fixing \(v\), by the variable tori and by the indicated scaled
translations. Each translation has the specified unit witness
when \(c_{b(i)}<d\).
\end{theorem}

\begin{proof}
Choose \(\Omega\) as in \S\ref{fr:hahn} large enough for \(K\)
and identify \(K\) with its isometric image over \(k\). We check
the hypotheses of Problem~\ref{fr:scproblem}.
Proposition~\ref{eq:thick} gives thickness. For any embedding
of \(K_0\) with thick image, an affine model over the image of
\(k\) exists only if this new ground is trivially valued. It
remains \(F\)-finite. When the entire field image is trivially
valued use that field as local ring, no parameters and a
\(p\)-basis as residue coordinates. Otherwise apply
\S\ref{eq:lu} to the image over the moved ground. This is the
only place in the argument requiring all those embeddings,
which need not preserve the original valuation.

Take a unit Gauss tuple \(a\) over \(K\) with at least one slot
and enough separate slots for the actions. Proposition~\ref{fr:family}
gives the automorphism families and the stronger exact group laws.
The coordinate tori have the required values by rational evaluation.
For every carrier \(S\subset R_0\) choose \(0\ne b_S\in S\)
clearing a finite set of \(k\)-algebra generators of \(A\) into
\(S\). Include these denominators in \(\Psi\).

Apply the assumed solution. The resulting tuple \(u\) over \(K(a)\)
gives the joint Gauss maximum over \(K\), so \(a\) remains unit
Gauss over \(K(u)\) by clearing denominators. This field is thick
by Proposition~\ref{eq:thick}. Transport the chart by the isometric
identification \(K(v)\to K(u)\). The chart contains \(R_0\)
because all norm-one elements of \(A\) are units in it. Its
monomial denominators over \(A[v]\) imply monomial denominators
over \(S[k][v]\) for every carrier. Indeed clear the finitely many
coefficients in each numerator and denominator by a power of
\(b_S\), now a monomial.

The action extended fixing \(u\) is carried by \(S[u]\).
The coefficient bound follows on polynomials by Gauss and then
on fractions by formal inversion. The rational-transform
generators are enlarged by \(u\). Evaluation on \(K(u)\) with
parameter \(a\) agrees with the new automorphism there, since
both give the same values on \(K,u\). Each variable torus has
the analogous properties with carrier \(A[u]\) and exact rational
evaluation. We explain why Corollary~\ref{fr:preserve} applies
even if a carrier does not contain \(k\). The argument of
Lemma~\ref{fr:divide} only requires that for the elements tested
in \(S[k][u]\), the transform lie in \(R[[X]]\) and admit rational
approximations modulo \(t^l\) over \(R\). The first follows from
the constant displacement condition. For the second express the
element as a fraction in \(S[u]\), and apply the Artin--Rees
denominator argument of Lemma~\ref{fr:stability} in the
noetherian ring \(R[[X]]\) to this individual series. The resulting
polynomial approximations over \(R\subset K(u)\) compute its same
value by uniqueness. Thus the corollary with these denominators gives
preservation by all the actions. For the translations the identities and unit
conditions transfer by isometry and uniqueness of extensions
on a \(p\)-basis with the new variables adjoined. This proves
the conditional assertion in exactly the form needed from
\cite[Thm.~1.6]{F}.
\end{proof}

\begin{corollary}[One frozen point]\ResultNode{One frozen point}\label{fr:frozen}
Under the hypotheses of Theorem~\ref{fr:vc} on local
monomialization and stable charts, valuation input 1 of
Theorem~\ref{fr:induct} holds for \(n(A)\le n\), even without
the irrational level restriction.
\end{corollary}

\begin{proof}
Take the word valuation \(\eta\) on \(X_J\). Its centre already
has \(J\) principal. If a family has unit radius there it is log
regular, as required. Otherwise choose a homogeneous affine
presentation \(A_0\) at the centre, a local generator \(h\)
of \(\pi\), and the actions and homogeneous basis \(\chi\)
of Lemma~\ref{gl:carry}. The invariant field \(K_0\) is finitely
generated. Indeed with finitely many homogeneous generators of
the affine, take their invariant multiples after division by
basis monomials in \(\chi\). They generate a subfield \(F\)
with \(K=F(\chi)\), and weight comparison gives \(K^T=F\).

Apply Theorem~\ref{fr:vc} with \(\Psi=\{h\}\) and no translations.
Write \(R\) for its ring for \(K(v)\). Since
\(|h|=e^{-1}<1\), adaptation means that \(h\) is a unit times
a monomial with every exponent positive. Each \(v_a\) is an
integral monomial too. Choose \(N\) simultaneously large enough
for \(h^N/v_a\in R\) and \(e^{-N}<|v_a|\) for all \(a\).
Thus here one can choose the exponent after reading the monomials,
without a further subdivision. The chart dominates the centre
on the exponent-\(N\) cube of \(X_J\), since it contains all the
displayed fractions, is normal, and is centred at the same valuation.
Its denominators over \(A_0[v]\) work over that centre as well.
All members of a lifted word preserve it, the torus being the
product with the variable tori. Lemma~\ref{gl:realize} realizes
exactly this local ring on a stable model of the cube. Its strict
crossings boundary and principality of \(J\) give control at the
required point. The levels are \(\log|v_a|\).
\end{proof}

This proof isolates two separate questions. Local monomialization
requires control of the valuation under changes of ground.
Problem~\ref{fr:scproblem} requires one chart respecting several
actions and their relative displacement bounds. The former supplies
a hypothesis of the latter. Neither conclusion follows from the
isometric extension lemma alone.
\sectionbreakifneeded
\section{Simultaneous charts for the varying radii}\label{gl:directions}

We prove the second valuation assertion of \S\ref{fr:interpolate}
from the axis chart assertion of \cite[Theorem 1.6]{F}.
There are two choices of scales. A finite set of representative
radii must detect the failure of invariance with a uniform margin.
The scale for each of their axes is then supplied by \emph{one}
application of the chart assertion to a field with many independent
copies of the old variables. Applying it to the representatives
in succession would require preservation of all previous witnesses.

\subsection{Realizing a chart without changing its local ring}

In this section a coordinate system \((C;x,y,W)\) at a valuation
has regular local ring \(C\) essentially of finite type over \(k\)
with the given fraction field, parameters \(x,y\) and lifts \(W\)
of a residue \(p\)-basis. A monomial is \(u x^a\), \(u\in C^\times\),
\(a\) integral, possibly negative. A monomial is adapted if at
value at most one it belongs to \(C\), and at value less than one
it is divisible there by \(\prod x_i\).
A chart requires in addition that the values of \(x\) be independent
and span the value group rationally and that the valuation residue
field be algebraic over \(\kappa(C)\). Monomial denominators over
\(S\) mean \(S\subset C\) and for every \(h\in C\) some monomial
\(b\in S\) satisfies \(bh\in S\). Preservation means preservation
of the ring and unit scaling of all the \(x_i\).

\begin{lemma}[Realization at the given valuation]\ResultNode{Realization at the given valuation}\label{gl:realize}
Let \(R\) be the centre on a stable model, with boundary generator
\(p_0\). Suppose a coordinate system at the valuation has monomial
denominators over \(R\), is preserved by one word there, member by
member including the torus, and \(p_0\) is monomial divisible by
all the \(x_i\). Then \(C\) itself is the centre on a stable model
and is a strict crossings point there.
\end{lemma}
\begin{proof}
We give the identity case of the descent of \cite[7.3--7.5]{V}.
Choose a common denominator \(b\) for finite affine generators of
\(C\) before localization, and put \(I=R\cap bC\).
It contains \(b\) and a power of \(p_0\). The image of \(b\)
under a member is \(b\) times a unit series over \(C\), so each
coefficient of the image of \(f\in I\) belongs to both \(R\)
and \(bC\). The word thus preserves \(I\), as do alternative members
by substitution. The centred localization of the normalization
of \(R[I/b]\) is exactly \(C\). Indeed the fractions lie in \(C\),
normality retains the inclusion, and conversely they include the
chosen affine generators. All localizations here are at contractions
of the same valuation prime.

Spread \(I\) to an affine neighbourhood, extend by contraction,
and add the boundary power already in \(I\). Take the least preserved
enlargement as in \S\ref{eq:orbit}. This operation is coherent,
commutes with localization, includes all torus projections and
leaves our stalk unchanged. Compose the normalized blowups by
Lemma~\ref{fr:stability}. Since \(p_0\) is a monomial with every
exponent positive the boundary has the asserted branches.
\end{proof}

\begin{lemma}[Adapting a finite list]\ResultNode{Adapting a finite list}\label{gl:adapt}
A finite set of monomials of a chart can be adapted in a dominating
chart of the same numbers of coordinates. Old adapted monomials
remain adapted, monomial denominators persist, and all preserving
actions still preserve the chart. A positive unit coefficient on
the ring or on a normalized branch image survives as a witness
of the same kind on the new ring or its branches.
\end{lemma}
\begin{proof}
Apply the cone construction in the proof of
Lemma~\ref{eq:adapt} to the given chart, as in
\cite[Proposition 7.13]{V}. It uses only the rational independence
of the branch values. With no branches keep the chart. Otherwise
include the inverse of each listed monomial of norm greater
than one. For the resulting positive unimodular rays \(v_j\)
and dual basis \(b_j\), the elements \(x'_j=x^{b_j}\)
have norm below one and \(x_i=\prod_j(x'_j)^{(v_j)_i}\).
Thus old strict inequalities of exponents persist. The new
centre has the same residue field and parameters \(x',y\)
by Lemma~\ref{fr:finite}.

Preservation follows by taking Laurent
products of the old relative unit series. A unit coefficient on the
old ring remains a unit. If all new normalized branch series were
constant on reduction then their products would be too.
For a fraction \(g/h\) of polynomials in \(x'\) with coefficients
in \(C\), \(h\) a unit at the new centre, multiply both by one
old monomial to put them in \(C\) and then by common old monomial
denominators to put them in \(S\). The new denominator is still
monomial, as \(h\) is a unit.
\end{proof}

\begin{lemma}[Families at a word valuation]\ResultNode{Families at a word valuation}\label{gl:carry}
Take a word valuation on a stable modification over a point with
no unit family radius. At its centre \(R\) the members, the torus,
and the separate coordinate tori of a homogeneous weight basis
give the torus-invariant data of \cite[Definition 8.1]{F} for any
affine presentation of \(R\).
\end{lemma}
\begin{proof}
Take homogeneous rational functions \(\chi_i\) with weights a basis
of the occurring lattice. All homogeneous rational functions are
invariant multiples of their Laurent products, and distinct weights
are independent over \(K^T\). Homogeneous affine generators therefore
give \(K=K^T(\chi)\) purely transcendental. Weight projection in
the torus part of the word shows the valuation is Gauss in \(\chi\):
for a finite sum of eigenvectors the coefficient bound of
\S\ref{eq:orbit} bounds each projected value by the value of the
sum. The unit action of each coordinate torus thus fixes the valuation,
and it preserves the homogeneous affine chart with rational images
and fixed ground. The same applies to the original torus.

The other members preserve the valuation at unit polyradius by
the same coefficient bound and passage to fractions. A carrier
for one member is its affine ring \(S\) at the centre on the
modification. Lemma~\ref{fr:stability} gives preservation,
rationality modulo all powers of its radius \(t\), and displacement
of constants divisible by \(t\), with \(t\in S\cap\mathfrak m_R\).
For \(t=0\) rational images already occur on \(S\), which generates
\(K\) over \(K^p\) since \(a/b=ab^{p-1}/b^p\). If \(t\ne0\)
it is a unit at the generic point of this chart, where the frame
axiom gives precisely the required generation by elements with
rational images. For a torus one can take zero for the carrier
parameter. This verifies even the absolute generation requirement.
\end{proof}

\subsection{Freezing a unit ball}

For clarity let an invariant unit ball on a good model mean that
its full absolute Taylor expansion fixes the valuation at radius
one. This is equivalent to control of all admissible ideals there.
One direction is immediate. Conversely for \(f\) in the local
ring on the original frame use \((f)+\pi^a\), extended by contraction
from the open where \(f\) is defined, and let \(a\) tend to infinity.
This gives the coefficient bound on that ring, then on the field
by division of the normalized series. The assertion passes to
monomial refinements by Lemma~\ref{fr:finite}.

We use repeatedly that the derivative ideals \(D_n(L)\) of a
strictly preserved \(L\) on the good locus are strictly preserved.
Here are the details. For a member \(q_V\), compare \(q_V\tau_X\)
and \(\tau_X q_V\). The increments of the latter on a coordinate
basis, normalized by \(q_V(e_i)\) on lattice elements, have coefficients
in \(R[[V]]\), vanish at \(X=0\), and reduce to the coordinate
increments when \(V=0\). For the lattice assertion use
\(q_V(e_i)=e_i U_i\) with \(U_i\) a unit series, valid also for
ratios. The change in \(X\) is invertible. After substitution the
maps agree on the absolute basis and hence everywhere by the
\(p\)-power argument of Lemma~\ref{fr:finite}. Comparing coefficients
through degree \(n\) proves the claim. This applies after pullback
to any stable model. Replacing \(L\) by its integral closure before
testing a Taylor norm makes no difference, by multiplicativity and
an equation of integral dependence at each radius.

\begin{proposition}[One invariant tuple suffices]\ResultNode{One invariant tuple suffices}\label{gl:freeze}
In valuation assertion 2 before Theorem~\ref{fr:induct}, suppose
that at one tuple in \(P\) the \(\Xi\)-ball is invariant at radius
one. Then assertion 2 holds, with one frozen copy of the old tuple.
\end{proposition}
\begin{proof}
Copy the cube with the same exponents and rename \(\Xi\) on it,
freezing its variable values at that tuple. Pull this copy back to
the product, calling the result \(W_0\). Every joint representative
is invariant on \(W_0\). Indeed the new log chart adjoins the
old variables and their complementary ratios, with saturation,
and the new absolute Taylor directions are multiplicative in those
variables. This follows by adjoining their free lattice summand in
Lemma~\ref{fr:finite}. The action on a Laurent sum respects its
weighted maximum, and the inverse argument gives the same bound
on the field. This also proves goodness for all the old radii.

Write \(t=\Xi|\) for the original pullback. Apply
Lemma~\ref{fr:compare} to \(W_0,t\) and replace the resulting ideal
by its integral closure \(W_1\). At each joint representative it
has good centre dominating the \(t\)-centre, and the unit ball
on \(W_1\) is still invariant. On the open where \(t\) is principal
and its centre good, pull to \(X_{W_1}\) all the comparison ideals
of Proposition~\ref{gl:radius}(1) for \(t,W_1\), including the
derivative ideals themselves. One stabilization bound suffices.
These ideals are preserved by the preceding argument, and the
open is invariant since principality and goodness are. Extend
their product, multiplied by the base target, to \(X_{W_1}\)
by contraction, taking integral closure of the target first.
On the good locus blow up the monomial hull of this product
and extend and compose as in Lemma~\ref{fr:compare}. Denote the
result by \(W\). The product is controlled at our representatives
by unit invariance, hence all its factors present there are now
principal. Principality of the closed target implies that of the
target by the local argument of Lemma~\ref{fr:transfer}.

In particular for the tuples in \(P\) the comparison ideals give
a single smallest ratio at the final centre. To see that the
formula still computes the right test, on that centre use their
generators for the inequalities \(r^n|D_n(W_1)|\le |W_1|\),
as in Proposition~\ref{gl:radius}(1). These inequalities test \(W_1\)
at every point of its tube coming from the final centre.
Lemma~\ref{gl:ball} identifies this with testing \(W\), since the
last modification is monomial over the good locus of \(W_1\).
\end{proof}

\subsection{Separating the moving directions}

Let \(P\) now denote the nonempty compact set of old radii, written
multiplicatively, and \(\zeta_r\) the Gauss extension of \(\eta\)
at \(r\). Suppose none of these representatives is invariant under
the full unit ball on \(\Xi\).

\begin{lemma}[Finite simultaneous tests]\ResultNode{Finite simultaneous tests}\label{gl:cells}
After one stable monomial refinement \(t_1\) of \(\Xi\) over its
good locus there are finitely many sets covering \(P\), each with
a representative \(r_\gamma\) and one homogeneous coordinate
system at the common centre on \(t_1\). With the weights of
\S\ref{gl:radsec}, some \(m>0,D>1\), \(mD^3<1\), satisfy
\[
       D^{-1}\le (r/r_\gamma)^{e_{\gamma l}}\le D
\]
on each set, and at each representative some coordinate translation
fails to fix the valuation already at radius \(m\).
\end{lemma}
\begin{proof}
Take the toric refinement after Lemma~\ref{fr:stability} to obtain
strict crossings. The ball tests have not changed. Choose a finite
affine cover of the good locus on \(t_1\) with absolute Taylor
coordinates. The set of radii with centre in an affine \(k[G]\)
is closed in \(P\), being the inequalities \(|g|\le1\) for a finite
generating list. Indeed the value of a rational function is a
quotient of maxima of Laurent monomial values and the valuation
has a unique centre. On any one such closed set, at each radius
the failure is witnessed by a rational function and a specific
coefficient of its Taylor series of degree \(d>0\). Their strict
inequality persists with a factor \(m_0^d\) for some \(0<m_0<1\)
and throughout a relative neighbourhood, by the same continuity.
These tests on field elements are independent of the Taylor
coordinates at the centre, by the invertible substitutions of
Lemma~\ref{fr:finite}. Finitely many tests suffice on each closed
set. Taking the largest \(m_0\) gives the stated \(m\).

There are only finitely many centres. On a homogeneous affine chart
each generator is \(a\mu^b\); use generators homogeneous also for
the separate variable tori. Only generators of norm one can survive
in the residue field. For a fixed subset of such generators, a
polynomial in them has the same norm at all these radii. Indeed
group its terms by cube exponent and factor one monomial in the
generators in each group. It has norm one and the remaining sum
is in the base field of rational functions. Distinct groups take
the Gauss maximum. This determines the centre prime.

That prime is homogeneous by the word bound, and each branch prime
is homogeneous by preservation under the torus, using the projections
in Lemma~\ref{fr:finite}. On contracting the branch ideals to the
affine ring choose homogeneous generators of the contractions. One
of each list generates locally. Complete their classes to a basis
of the cotangent space using homogeneous generators of the centre
prime. The residue field is generated by homogeneous residues and
the ground, so a \(p\)-basis can be extracted from those residues
and a ground \(p\)-basis. These choices give the required homogeneous
coordinates, including the residual ones. Choose \(D>1\) with
\(mD^3<1\). For each centre separately use a finite net in its
set of logarithmic radii, sufficiently fine for the finitely many
linear forms \(e_{\gamma l}\) to vary by at most \(\log D\).
Total boundedness suffices, even for a nonclosed set. The ball
is the composite of its axes on the absolute \(p\)-basis, hence
on the field. If every axis fixed the valuation at \(m\), applying
the bounds successively to coefficients would give the same for
the ball. This proves the last assertion.
\end{proof}

\begin{lemma}[Coefficients over the base]\ResultNode{Coefficients over the base}\label{gl:coeff}
For a stable ideal \(t_1\) on the old cube there are a monomial
\(P_0=(\prod_b\mu_b)^h\) and finitely many strictly stable base
ideals \(J_d\) with
\[
               \overline{t_1 P_0}
                    =\overline{\sum_d J_d\mu^d}.
\]
\end{lemma}
\begin{proof}
Over an invariant affine base \(\operatorname{Spec}A\) trivializing
the boundary up to a homogeneous generator, the cube algebra \(B\)
lies in \(A[\mu^{\pm1}]\), since the latter is normal and contains
the unsaturated algebra. The same applies with a boundary ideal
in place of a generator. Thus coefficients of homogeneous generators
are in \(A\). Choose one \(h\) on a finite cover so that the shifted
exponents in generating lists of \(t_1\) are nonnegative. For each
exponent occurring define
\[
                J_d(A)=\{a\in A:a\mu^d\in\overline{t_1P_0}(B)\}.
\]
This is a submodule of a finite module, given by a kernel which
commutes with localization, and so gives a coherent homogeneous
ideal. It contains a boundary power because each \(\mu_b\) divides
a boundary power on the cube. Lifting a member while fixing \(\mu\)
shows that its coefficients preserve \(J_d\), testing on all points
over the base chart. Each shifted generator occurs in the sum and
the sum lies in the integral closure. This proves the equality.
\end{proof}

\begin{theorem}[One chart for all copied axes]\ResultNode{One chart for all copied axes}\label{gl:directions-return}
The axis chart assertion \(\mathrm{VC}_F\) in the effective dimension
of the admissible base implies valuation assertion 2 before
Theorem~\ref{fr:induct}. Consequently, if available in the relevant
dimensions, it supplies operation 1 of Proposition~\ref{gl:fill}
for this induction.
\end{theorem}
\begin{proof}
We specify the input of \cite[Theorem 1.6]{F} used here.
For data as in Lemma~\ref{gl:carry} at a valuation invariant under
an \'etale ball, one may specify finitely many nonzero field elements
and finitely many axes in coordinate systems at that valuation.
Given \(0<a<1<g\), there are finitely many Gauss variables \(v_j\)
of values \(c_j\in(0,1)\) and an index \(j(l)\) for each axis,
with \(c_{j(l)}\le a\) and \(c_{j(l)}<gt\) if that axis fails to
fix the valuation at radius \(t\). On the Gauss extension there is a
chart with monomial denominators over the affine presentation with
\(v\) adjoined, adapting the specified elements and the \(v_j\).
It is preserved by the families extended fixing \(v\), the extra
variable tori, and all the axes scaled by \(v_{j(l)}\) after extension
fixing \(v\). The last have visible motion when \(c_{j(l)}<a\).
This input is the simultaneous assertion, including the order of
these quantifiers.

By Proposition~\ref{gl:freeze} we may assume the moving case. No
family radius is a unit at the base centre. Otherwise the full rank
minor of \S\ref{fr:R}, on the old cube and its stable modification,
would express the entire Taylor map by the torus and that member
with integral substitutions. Both fix the word valuation at unit
radius, a contradiction.

Use Lemmas~\ref{gl:cells} and \ref{gl:coeff}. Make a separate
copy \(u_{\gamma b}\) of the old variables for each representative.
Use their joint Gauss valuation at values \(r_{\gamma b}\).
As the absolute \(p\)-basis is enlarged by independent variables,
the original \'etale ball together with the multiplicative directions
of these variables fixes this valuation on a positive polydisc.
Indeed on Laurent polynomials apply the old coefficient bounds
and take the Gauss maximum, then invert. This valuation is the
word representative by Lemma~\ref{fr:transfer}. The invariant
field is unchanged, because the added variable tori are independent.

On this copied cube take the stable product of the base target,
all \(J_d\), and for every \(\gamma\) the renamed \(t_1\) pulled
back from that copy. At the centre \(R\) on its normalized blowup
all factors are principal. Use Lemma~\ref{gl:carry}. For each
\(\gamma\) transport its coordinate system to its own copy and
adjoin all the remaining copy variables as additional monomial
parameters. Localize the resulting polynomial algebra at the old
maximal ideal plus these parameters. This is the joint centre there
since all additional values are below one, and the residue basis
is unchanged. Its original axes are exactly the transported axes
fixing the other copies, by absolute uniqueness. Their failures
at \(m\) persist by restriction. In particular one need not find
a single set of parameters for \(R\) before invoking the input.

Specify a homogeneous local generator \(p_0\) of the base boundary
and all original axes of these coordinate systems. Take \(g>1\)
so close to one that \(a=gmD^2<1\). For each \(\gamma\), at least
one axis \(l_1\) has \(c_{j(l_1)}<gm\). Mark all axes with
\(c_{j(l)}<a\). Then
\[
     D c_{j(l_1)}<1,\qquad
     D^2 c_{j(l_1)}<a\le c_{j(l')}\quad(l'\text{ unmarked}).
\]
Pick integral lengths \(N_j\) so \(e^{-N_j}<c_j\). The chart
provided by the input also has monomial denominators over the
centred localization of \(R[v]\), since it dominates \(R\).

Adapt the monomials \(p_0^{N_j}/v_j\) by Lemma~\ref{gl:adapt}.
The resulting chart dominates the centre \(R'\) on the pullback
of the copied model to this longer cube. Indeed that centre is
obtained by adjoining just these complementary ratios to \(R[v]\),
normalizing and localizing, and the chart ring is normal.
Its monomial denominators work over \(R'\) too. The old and new
tori together with the extended families include a word on this
cube, using composition for the torus. The element \(p_0\) is
adapted and small. Thus Lemma~\ref{gl:realize} realizes this very
chart on one stable model \(I\). All witnesses have survived,
and \(J_d\) and the target are still principal.

This gives exactly the data of Proposition~\ref{gl:product}.
For the homogeneous local generators there, at the new Gauss centre
use the homogeneous branch argument of Lemma~\ref{gl:cells}.
At the product centres the old coordinate system extends by the
multiplicative directions of the appended variables as in
Proposition~\ref{gl:freeze}. The resulting model controls the base
target for every old tuple. For the tuples in \(P\) the formula
passes from \(t_1\) back to \(\Xi\) by monomial pullback of all
Taylor ideals. Lemma~\ref{fr:transfer} now gives the last assertion.
\end{proof}

\subsection{An extension with prescribed residues}

The isometry result used for automorphisms can be sharpened.
We record the extra step since the action on the entire residue
field may be part of a lifting problem.

\begin{proposition}[Lifting a residue isomorphism]\ResultNode{Lifting a residue isomorphism}\label{gl:liftres}
Let \(E,E'\) be algebraically closed spherically complete
valued fields with value group \(\mathbb R_{>0}\). Suppose
an isometry \(D\simeq D'\) of subfields is given, together with
an isomorphism \(\rho\) between the full residue fields extending
its residue map. Then the isometry extends to an isomorphism
\(E\simeq E'\) inducing \(\rho\).
\end{proposition}
\begin{proof}
Pair unit lifts of a residue transcendence basis with lifts of
their prescribed images. This is isometric by normalization of
the leading coefficients and independence on reduction. The new
residue fields are exactly the rational extensions, by applying
the same calculation to quotients. Next take any separable algebraic
residue \(\alpha\) outside the current residue field. Lift its
monic minimal polynomial coefficientwise over the current subfield
and transport this lift by the isometry. Each polynomial splits
in its ambient field, and every root is integral by monicity and
the coefficient bound. On reduction they therefore have roots
\(\alpha,\rho(\alpha)\) respectively. Choose those lifts. They
are unique for those residues since the reduced roots are simple.
Powers up to one below the degree are residue independent, so any
sum in those powers takes the maximum coefficient norm. In particular
both lifts have precisely the specified degree. Pairing the lifts
extends the isometry and its prescribed residue action on the whole
simple extension. Taking unions exhausts the separable part.

The residue extensions left are purely inseparable. Take closures
of the paired fields, preserving residues by approximation, and
then algebraic closures inside the ambient fields. Extend the
isometry by algebraic conjugacy and uniqueness of extended norms
over the complete fields, as in Lemma~\ref{fr:large}. The induced
map on the remaining residues is forced since a sufficiently high
\(p\)-power of each is in the separable part. In residue characteristic
zero there is no such remainder. The residue fields are now full,
as algebraically closed valued fields have algebraically closed
residue fields by lifting monic polynomials. Apply the maximal
extension argument of Lemma~\ref{fr:large}. Only after the residue
fields are full can maximal extension be used without keeping track
of new algebraic residue choices. Every extension of the resulting
isometry induces the prescribed map.
\end{proof}
\clearpage
\routegroup{One chart for all the actions}
\section{Stable charts at an Abhyankar valuation}\label{fr:stablecharts}

Call a valuation of \(K/k\) Abhyankar if
\[
 \operatorname{trdeg}_k K
       =\operatorname{rr}(K)+\operatorname{trdeg}_k\kappa_v .
\]
This is corank zero in \S\ref{eq:lu}. We prove
Problem~\ref{fr:scproblem} in this case. There is no restriction
on how the given isometries move the coordinates, beyond the
sharp-field and ground conditions. Even the group laws will be
unnecessary here. We use the toric strategy of
\cite[\S7.6]{F}, with a direct calculation of the radii from
a single chart. We include the issue of infinitely many
coefficients of a translated rational function.

\subsection{Finitely many implicit values}

\begin{lemma}[Integral implicit presentations]\ResultNode{Integral implicit presentations}\label{fr:integral}
Let \(F\supset k\) be a subfield, with \(k\) trivially valued.
Every element \(b\in F^\sharp\) with \(|b|\le1\) belongs to the
local sharp ring over the valuation ring of \(F\). A presentation
uses only finitely many bounded scalars from \(F\) besides the
coefficients of the series over \(k\). One may choose the initial
point zero with residual Jacobian the identity.
\end{lemma}

\begin{proof}
In the trivial case the closure is \(F\), so use \(Z=0\) and a
constant output. Otherwise write \(b\)
as one coordinate of a solution \(y\) in the closure of \(F\)
of \(H(Y)=G(Y,\Phi(Y))=0\), as in \S\ref{fr:sharp}.
Use the maximum norm on vectors and matrices. Let \(H_N\)
use the truncations of the ground series in degrees \(<N\).
On a small closed polydisc about \(y\) all series arguments
have norm at most \(\rho<1\), with \(\rho=|e|\), \(e\in F^\times\).
Indeed each nonzero argument at the centre has the value of an
element of \(F\) by approximation. Shrink the disc if necessary.
Then \(H_N,DH_N\) converge uniformly to \(H,DH\) there, and
the coefficients in the polynomial expansion of \(H_N\) about
any point of this disc are bounded independently of \(N\) and
the point. For the last assertion, each translated argument
power has integral binomial coefficients and bounded centre,
and the outer polynomial has fixed degree. There is a common
bound \(B\ge1\) for these coefficients and for the inverses of
\(DH_N\) on a smaller disc for all sufficiently large \(N\), by
invertibility at \(y\) and continuity.

Choose \(\delta\in F^\times\) of norm at most \(\rho\) so small
that \(B^2|\delta|<1\), then \(h\in F^m\) so close to \(y\)
that \(|h-y|<|\delta|\) and \(|H(h)|<|\delta|/B\).
For large \(N\), with \(J=DH_N(h)\), the polynomial
\[
                  \delta^{-1}J^{-1}H_N(h+\delta Z)
\]
has small constant, identity linear part and strictly small higher
coefficients. It remains to include the discarded series with
\emph{bounded polynomial coefficients}. For each series argument
introduce an unknown \(U_i=h_i+\delta Z_i\) by its own equation.
Group each discarded tail into a finite sum
\(\sum_{|I|=N}U^I\Phi_I(U)\), distributing monomials according
to any fixed choice of a degree \(N\) divisor. In the factor
\(U^I\) substitute \(h+\delta Z\). Its coefficients are bounded
by \(\rho^N\). Thus the extra terms in the transformed system
are polynomials in \(Z,\Phi_I(U)\) with coefficients bounded
by \(C|\delta|^{-1}\rho^N\), for fixed \(C\) independent of \(N\).
This follows by expanding the fixed polynomial \(G\), with
at least one discarded factor in each term and the remaining
truncated series polynomial in \(Z\) of coefficient norm at
most one.

Use \(N\) large enough for this bound to be strict below one.
At \(Z=0,\ U=0\) the errors are small since the designated
entries of \(h\) are small. Writing the added equations as
\(U_i-h_i-\delta Z_i=0\), the residual Jacobian is the identity. The actual solution
\(Z=(y-h)/\delta,\ U=y_{\rm arg}\) lies in that residue class.
The desired output \(h_j+\delta Z_j\) has integral coefficients
since \(|y_j|\le1\). This gives exactly the presentation claimed.
\end{proof}

For a local sharp ring \(\mathcal H(D)\), compositions with
new local implicit systems whose coefficients are in
\(\mathcal H(D)\) and whose approximate point is in
\(\mathcal H(D)\) still give elements of \(\mathcal H(D)\).
Indeed use a combined system, with equations also for the
polynomial outputs used as inputs. Its Jacobian at the solution
is triangular in blocks with unit determinant. Each coordinate of
the solution has a representative of the same residue in \(D_{(v)}\)
by Newton approximation as in \S\ref{fr:sharp}, hence one obtains
an allowed initial point there. In particular any norm-one element
has its inverse in the ring, by its linear equation.

\begin{lemma}[Finite toric refinement]\ResultNode{Finite toric refinement}\label{fr:capture}
Let \(R\) be a valuation chart with no \(y\) parameters, \(a\)
a unit Gauss tuple, possibly empty. After a toric refinement
one may simultaneously
\begin{enumerate}
\item adapt any finite list from \(K^\times\),
\item put any finite list of bounded elements of \(K(a)^\sharp\)
in \(\mathcal H(R[a])\) for the new \(R\),
\item make finitely many automorphism families stable.
\end{enumerate}
Each conclusion persists under further toric refinement. The
analogue of the last two assertions for ordinary henselizations
holds when the field and local implicit systems are polynomial
and the families fix \(k\).
\end{lemma}

\begin{proof}
For \(0\ne f\in R\) expand in parameters \(x\), using arbitrary
residue representatives and retaining a remainder in
\(\mathfrak m^N\) with \((\max |x_i|)^N<|f|\). In the empty
case \(R\) is a field and no expansion is needed. Distinct
monomials in the finite sum with nonzero coefficients have
distinct norms. There is one largest, of norm \(|f|\).
Include the degree \(N\) monomials of the remainder and divide
all terms by this largest monomial. Lemma~\ref{gl:adapt} makes
the resulting Laurent monomials integral on one refinement.
The quotient of \(f\) by the largest monomial is now a unit.
Apply this to the numerators and denominators of the finite
request and then adapt the ratios. This also proves that
\(|K^\times|\) is generated by the \(|x_i|\) and
\(\kappa_v=\kappa(R)\), by comparing two terms of equal norm.

For \(b\in K(a)\) of norm at most one, divide numerator and
denominator by a largest coefficient of the denominator.
There are now finitely many bounded coefficients to include in
the new ring. The evaluated denominator has norm one. For sharp
elements use Lemma~\ref{fr:integral} first and treat its finite
list by this argument. The presentations continue to work on
larger centred rings.

Write \(R\) as a centred localization of \(k[h]\) for a finite
tuple \(h\). For each \(g\) and its inverse include in the finite
sharp list the images of \(h\) and of the ground basis \(s\),
and \(g(x_i)/x_i\) for every old boundary coordinate (also
for the inverse). Include the initial requests. If \(z\) are
the new parameters, each \(g(z_i)/z_i\) is a Laurent product of
these norm-one ratios and belongs to the new local sharp ring.
The identity \(g(c)=T_s(c)(g(s)-s)\) of Lemma~\ref{fr:transport}
puts all ground images there. Hence the images of the enlarged
ring generated and localized using \(h,z,a,k\) are in this
local sharp ring. For a general local implicit value use exactly
the ground-series substitution of Lemma~\ref{fr:transport}.
Its new small arguments are the entries of \(g(s)-s\).
The transported approximate point is allowed by the composition
argument above. This proves inclusion. Applying it to the inverse
gives equality. The same reasoning with the new ratios proves
persistence. For ordinary henselizations take the algebraic
implicit descriptions inside the completion, omitting every
ground series. A simple polynomial root over the field lies in
the closure in this description, and the rescaling in
Lemma~\ref{fr:integral} makes it a simple local root.
\end{proof}

For the convention using only \emph{monic} one-variable polynomials
for ordinary local henselizations, the calculation is equally
valid. Apply the rescaling to a separably algebraic \(b\) in
the closure with its minimal polynomial. The equation for the
small root has form
\(a_0+Z+a_2 Z^2+\cdots+a_n Z^n=0\) with \(a_0\) small.
If \(a_0=0\) the root is zero. Otherwise put \(U=-a_0/Z\).
Then \(U=1+\sum_{i=2}^n a_i Z^{i-1}\) is a unit of residue one
and
\[
             U^n-U^{n-1}-\sum_{i=2}^n
                        a_i(-a_0)^{i-1}U^{n-i}=0
\]
is monic with simple residue root one. Thus \(Z\) is obtained
by one simple monic root and unit inversion. This argument also
works for a noncomplete ambient field since all roots in use
are already given there.

\subsection{The endpoint of a translation}

Let \(\tau:K\to K[[X]]\) be a homomorphism with constant term
the identity preserving a centred affine local model \(S\).
Write \(\tau_e=[X^e]\tau\). Assume \(S\) contains a field
\(p\)-basis \(t\). For \(0<d<1\), put
\[
 r=\max\{0\le w\le d:\ |\tau_e(f)|w^e\le |f|
                       \text{ for all } f\in K,\ e\ge0\}.
\]
Call this endpoint tight if equality occurs for some
\(f\ne0,\ e>0\). The set is a closed lower interval containing
zero. A translation as in Problem~\ref{fr:scproblem} satisfies
these hypotheses by Lemma~\ref{fr:finite}. Its law is
\(X+Y+\epsilon XY\), where \(\epsilon=1\) for a multiplicative
coordinate and zero otherwise, by checking the basis.
The hypotheses also cover formal flows on such a model.

\begin{lemma}[Finite upper bounds and tightness]\ResultNode{Finite upper bounds and tightness}\label{fr:tight}
If \(K\) is thick then \(r>0\). Whenever \(r>0\) and \(\gamma>1\),
preservation of finitely many norms by an embedding of \(K\) in
a valued field forces the endpoint of the transported coefficients
with the same cap to be \(<\gamma r\). For a tight endpoint one
can force it to be \(\le r\). In corank zero, \(r=d\) or the
endpoint is tight.
\end{lemma}

\begin{proof}
By Proposition~\ref{eq:thick} take \(C\ge1\) such that in
\(f=\sum_{I<p} t^I a_I^p\) we have \(|a_I|^p\le C|f|\).
Iteration gives the analogous bound \(C^{(q-1)/(p-1)}|f|\)
for the coefficients raised to \(q=p^n\). For \(e>0\) use
the first \(q>e\), so \(q\le pe\). The \(q\)-th powers contribute
only constants through degree \(e\), and the coefficients of
\(\tau(t^I)\) have norm at most one. Thus \(r\) is at least
\(\min(d,C^{-p/(p-1)})\). For the finite bounds use the cap
when \(r=d\), otherwise choose \(r<w<\min(d,\gamma r)\).
Preserving the two norms of \(f,\tau_e(f)\) from any violation
at \(w\) preserves the violation. In the tight case preserve
the two norms in its equality, which gives a violation above \(r\).

Now suppose \(K\) Abhyankar. Use Theorem~\ref{eq:zero} to choose
a valuation chart with \(p\)-basis \(x,W\) and no \(y\).
Every basis expansion over \(K^q\) satisfies
\[
            \left|\sum x^I W^J a_{IJ}^q\right|
                  =\max_{I,J}|x^I|\,|a_{IJ}|^q .
\]
Indeed by Lemma~\ref{fr:capture} the values of the \(x\)'s
freely generate the value group, so ties require equal \(I\)
for exponents below \(q\). For fixed \(I\) divide by the
\(q\)-th power of a largest coefficient root and use residue
independence of the \(W\)-monomials. Consequently the endpoint
inequalities need testing only on \(x,W\), by taking \(q>e\)
and multiplying series.

Write each such test element as \(a/b\) in the fraction field
of \(S\). Both \(\tau(a)\) and \(\tau(b)\) have bounded
coefficients. This does not ensure decay at \(d\) after division.
If no equality occurs at \(r<d\), the inequalities are strict
in all positive degrees on both \(a,b\), and persist at some
\(w>r\) since \(d^e\to0\). Use one \(w\le d\) for the finite list.
Dividing the series by the constant-normalized denominator
preserves the bounds at \(w\) by formal recursion. This contradicts
maximality.
\end{proof}

\begin{proposition}[Several prescribed scales]\ResultNode{Several prescribed scales}\label{fr:scales}
Suppose \(K/k\) Abhyankar. In addition to the finite sharp
stability and adaptation requests, give finitely many maps
as above with scales \(z\in K,\ |z|=r\). There is one chart
with monomial denominators over a prescribed affine model \(A\)
and over \emph{every} affine presentation of each \(S\),
adapting the scales, with all given families stable. For each
map the scaled expansion \(\tau(f)(zX)\) is integral on the
chart and takes every boundary coordinate to itself times a unit
series. At a tight scale one of the positive-degree coefficients
on the chart ring or in a boundary ratio is a unit.
\end{proposition}
\begin{proof}
Join \(A\) and one affine presentation of each \(S\) over \(k\).
Include in the monomial requests denominators for a fixed finite
set of generators of this join over each constituent. Apply
Theorem~\ref{eq:zero} and Lemma~\ref{eq:adapt} to the join.
For a chart element written as a fraction over the join with
monomial denominator, a common product of the chosen denominators
clears both terms into any one constituent. Any other presentation
of \(S\) works as well, since a finite pair in \(S\) can be
cleared into that presentation by a norm-one element. Include
a tight witness \(f\) for each tight scale in the monomial requests.

For each \(t\) in the chart basis \(x,W\), write \(t=a/b\)
with \(a,b\in S\), \(b\) monomial. Then \(a\) is monomial too.
For \(h=a,b\) consider the normalized coefficients
\[
                       z^e\tau_e(h)/h.
\]
All have norm at most one. They already belong to the chart
for large \(e\), since \(\tau_e(h)\in S\), \(h\) is monomial
and \(z\) divisible by every branch. Apply
Lemma~\ref{fr:capture} to the finitely many remaining coefficients
and the automorphism families. Formal division now gives integral
normalized series on \(x,W\), and hence on the new parameters
which are Laurent monomials in \(x\). The \(p\)-basis expansion
of the new ring as in Lemma~\ref{fr:finite} gives integrality
on the entire ring. If all positive terms on this ring and
all positive terms in the boundary ratios vanished on reduction,
so would the positive terms in the normalized series of every
monomial, including the witness \(f\). This is impossible.

In particular the same proof works for a configuration in which
a scale is already a distinguished variable. No additional
variables are needed, and every prescribed index can be retained.
There is no choice of extension on the unchanged field.
\end{proof}

\begin{theorem}[Abhyankar valuations]\ResultNode{Abhyankar valuations}\label{fr:sczero}
Problem~\ref{fr:scproblem} has an affirmative answer in corank
zero, even for distinct caps. Local monomialization at other
embeddings is unnecessary in this case.
\end{theorem}

\begin{proof}
Take a Gauss tuple \(u\) over \(K(a)\), one entry per translation,
with radii the respective endpoints of Lemma~\ref{fr:tight}.
An empty tuple is allowed. Appending one Gauss variable increases
rational rank by one if its value is rationally independent of
the old group. Otherwise a positive power times a base element
has norm one and transcendental residue by the Gauss test.
The Abhyankar inequality therefore forces equality at every
stage. Reordering the variables by clearing denominators shows
that \(a\) remains unit Gauss over \(K(u)\).

For each old family \(g\), \(u\) remains Gauss over the closure
of \(K(a)\) by approximation, hence over \(g(K(a))\). Extend
\(g|_{K(a)}\) fixing \(u\) to an ambient isometry by
Lemma~\ref{fr:large}. It preserves \(K(a)^\sharp\) as the old
isometry does, because both agree on the closure. Thus it and its
inverse take \(K(a,u)\) into \(K(a,u)^\sharp\). Apply
Lemma~\ref{fr:transport} in both directions. Similarly each
substitution \(u_i\mapsto(1+a_1)u_i\) fixing \(K(a)\) and the
other variables is an isometry with rational inverse and extends
to a family.

Extend each translation fixing \(u\), preserving the centred
localization of \(S[u]\) by formal inversion of units. Its
endpoint is unchanged, since the coefficient bound extends by
Gauss to polynomials and by normalized division to fractions.
Each strict-cap endpoint is tight already on \(K\). Apply
Proposition~\ref{fr:scales} to \(K(u)\) with model \(A[u]\),
using \(u_i\) itself as the scale of the corresponding translation.
The required strict comparison with \(\gamma t\) follows since
failure of the bound at \(t\) implies \(t>r\). This proves every
clause, including visibility in the enlarged field.
\end{proof}

For positive corank the finite toric argument breaks at the
first expansion in Lemma~\ref{fr:capture}. A small parameter
outside the boundary may occur in a term of greatest norm,
and changing the basis of the boundary lattice cannot turn
that term into a boundary monomial. A separate argument is
needed there.
\sectionbreakifneeded
\section{Pushing a valuation by one translation}\label{fr:push}

We work towards the positive-corank assertion
in Problem~\ref{fr:scproblem}. The construction below combines
the displacement argument for a separating translation with the
orbit descent of \cite[Propositions 7.3, 13.6--13.8]{V}.
It gives an induction step whenever the actions remain bounded
at the pushed valuation and have a common centre of definition
as specified below. In particular we can treat a list of
coordinate translations of the same system at a corank-one
valuation when one direction has a nontight endpoint below its
cap. The actions of a general frame need not commute.

\subsection{Transporting scales and parameters}

In Lemma~\ref{fr:tight} the endpoint and the finite upper tests
only use the coefficient inequalities, for any field-valued
homomorphism with identity constant term. At most four elements
are required to keep both the strict violation above \(r\) and
a tight equality at \(r\), when present. When two successive
choices have losses bounded respectively by \(\lambda\) and
strictly by \(\lambda\), take
\(\lambda=\sqrt{\min(\gamma,\rho)}\) for a required second
upper factor \(\rho>1\). The final scale then has norm
\(<\min(\gamma,\rho)r\). All transported caps are unchanged.
\begin{lemma}[Detecting a unit coefficient]\ResultNode{Detecting a unit coefficient}\label{fr:strictprincipal}
Let \(\tau:L\to L[[T]]\) have identity constant term,
\(R\subset L\) be bounded, \(x_i\in R\) nonzero and \(z\)
any ambient scalar. Write \(F(f)=\tau(f)(zT)\) and
\(U_f=F(f)/f\) for \(f\ne0\). Assume the coefficients of
\(F(R)\) and of each \(U_{x_i}\) belong to \(R\).
If \(f=h x^\alpha\) for \(h\in R\) of norm one and
\(\alpha\) integral, one positive coefficient of norm
\(|f|\) in \(F(f)\) forces a positive coefficient of
norm one in some \(F(g)\), \(g\in R\), or some \(U_{x_i}\).
\end{lemma}
\begin{proof}
A \emph{strict principal unit} has constant one and each
higher coefficient of norm less than one. These series
form a group by reduction of bounded series and formal
inversion. If the conclusion fails, \(U_h\) and all
\(U_{x_i}\) belong to this group. Then so does \(U_f\),
a contradiction. This argument requires no uniform bound
below one on the higher coefficients and no monomial
condition on the witnessing coefficient.
\end{proof}

\begin{lemma}[Fixed Gauss variables]\ResultNode{Fixed Gauss variables}\label{fr:fixed}
Adjoin to \(K\) a finite Gauss tuple \(b\) of any positive radii,
and in the centred ring adjoin the bounded choice of \(b_i\)
or \(b_i^{-1}\) and localize at the valuation.
A map as in Lemma~\ref{fr:tight} extends uniquely fixing \(b\).
It preserves the new ring, its coefficient bounds at every scale
are equivalent to the old ones, and tightness at an admissible
scale is unchanged. Any law \(X+Y+cXY\), with \(c\) fixed by
the map, persists.
\end{lemma}
\begin{proof}
Apply the map to coefficients of polynomials and invert on the
field. This preserves the localization by recursive inversion of
series with invertible constant. The two maps expressing the law
agree on \(K\) and \(b\). On a polynomial the Gauss maximum
preserves both weak and strict coefficient bounds, the strict
one because the polynomial is finite. Pass to quotients using
normalized series. This calculation works at every nonnegative
scale, without convergence. Restriction gives the converses.

An absolute \(p\)-basis of the ring and field is enlarged by
the bounded variables, by sorting exponents modulo \(p\)
and clearing denominators using their \(p\)-th powers. A monic
simple presentation over a separating tuple, when given over a
perfect ground, is still one over the enlarged tuple. The equation
and derivative are unchanged and separable algebraicity passes
through rational extension. If an old family is extended fixing
the variables and agreeing on \(K\), its convergent formula on
\(S\) at scale \(|z|<1\) continues on the enlarged centred ring.
Indeed all coefficients on this ring are bounded, and multiplication
and inversion of a norm-one denominator commute with evaluation
at that strict scale. Agreement on the old completion already
follows from agreement on the field.
\end{proof}

\begin{proposition}[Realizing a scaled flow]\ResultNode{Realizing a scaled flow}\label{fr:formal}
In the setting of Lemma~\ref{fr:tight} suppose the homomorphism
\(\tau\) has law \(X+Y+cXY\), where \(\tau(c)=c,\ |c|\le1\),
and takes a field \(p\)-basis into polynomials. Take \(K\) small,
\(a\) unit Gauss over it with a chosen slot \(j\), and
\(z\in K,\ \tau(z)=z,\ |z|\le r\).
There is an automorphism family fixing \(z\) with
\[
         g(f)=\sum_{n\ge0}\tau_n(f)(za_j)^n\qquad(f\in S).
\]
Its law is exact with parameter \(cz\) in slot \(j\) and zeros
elsewhere. If the scale is nontight then
\(|g(f)-f|<|f|\) for \(0\ne f\in K\). Over a perfect ground,
when the polynomial images are on a tuple \(t\) over which
\(K\) is separably algebraic, the ordinary field henselization
is also preserved. For this assertion it suffices in place
of smallness that isometric \(k\)-embeddings of intermediate
fields of finite transcendence degree extend to isometric
\(k\)-automorphisms of the ambient field.
\end{proposition}
\begin{proof}
Set \(q(f)=\tau(f)(zX_j)\). Its norm is \(|f|\). On \(S\)
its terms decay at least as \(|z|^n\), so truncation suffices
for the approximations of Lemma~\ref{fr:eval}. The ground movement
is at most \(|z|\). Thus the proof of Proposition~\ref{fr:family}
applies without any assumption \(z\in S\). Only the construction
of those approximations used the carrier. In the ordinary case
apply the ambient extension property to the isometry on
\(K(a)\). The perfect ground is fixed since its
elements are \(p^n\)-th powers for every \(n\). The hypothesis
on polynomial images holds when \(\tau\) is polynomial on any
finite tuple over which \(K\) is separably algebraic, since its
entries generate \(K\) over \(K^p\). Both \(g\)
and its inverse have rational values on \(t\)
by the inverse substitution of that proof, hence separably
algebraic values on \(K(a)\). This property passes to separably
algebraic elements in the closure, by transitivity and continuity,
and gives both inclusions on the ordinary henselization.
At a nontight scale the positive terms on \(S\) are individually
strict and tend to zero. They have strict maximum relative to
each fixed nonzero input. Pass to fractions by dividing the two
values of relative residue one.
\end{proof}

For comparison, suppose thickness over a perfect ground is
formulated by a chart on which the norms of logarithmic Jacobians
relative to all dominating charts have a positive lower bound
\(\epsilon\), and assume local monomialization. This implies the
hypothesis of Lemma~\ref{fr:tight}. Indeed for each \(f\ne0\)
choose a dominating chart making \(f\) monomial and retaining
the old boundary coordinates as monomials. For this take the
original affine model and include the old boundary in the
requests. The transition matrix from the new logarithmic
derivations on the old coordinates, dividing by the old boundary
coordinates in their rows, has entries of norm at most one.
The inverse has entries bounded by \(1/\epsilon\). The new
derivations on \(f\), divided by \(f\), are bounded by one.
Thus each old logarithmic derivation is bounded on the field,
and Proposition~\ref{eq:thick} applies. A basis inside \(S\)
always exists since \(S\) generates its fraction field over
\(p\)-th powers. In corank zero every such Jacobian has norm
one. The value and residue calculation in Lemma~\ref{fr:capture}
gives a unimodular change of value bases and the same residue
field. On reduction the boundary block is this change of basis,
the lower left block is zero by the boundary factors in the
derivations, and the residue block is an invertible change
of differential bases.

\begin{lemma}[Strict multipliers]\ResultNode{Strict multipliers}\label{fr:letters}
Assume additionally that the polynomial basis \(t\) in
Proposition~\ref{fr:formal} is a ring \(p\)-basis of \(S\).
At a nontight scale, replacing \(a_j\) by any \(|v|\le1\)
and transporting coefficients by an isometric embedding \(P\)
of \(K\) gives another isometric embedding \(Q\) with the same
leading terms. For each \(0\ne f\in K\), the multiplier
\(Q(f)/P(f)\) has a single integral implicit presentation of
residue one over \(\mathcal O_K[v]\), uniform in \(P,v\).
Here the variable \(v\) is bounded and may have arbitrary residue.
\end{lemma}
\begin{proof}
The strict estimate and extension on fractions work unchanged.
We give the presentation, suppressing \(P\) in the coefficients.
For \(z=0\) use the constant one. Otherwise let \(w\) be affine
generators together with the ground basis \(s\), and introduce
unknowns \(H_i=(Q(w_i)-w_i)/z\). For \(b\in S\) one can express
\[
                 Q(b)=b+z B_b(H)
\]
using only integral polynomial operations, ground series on small
arguments, and unit inversion. Indeed evaluate ground coefficients
\(h\) by \(T_s(h)(zH_s)\) as in Lemma~\ref{fr:transport}, since
the ground displacement is at most \(|z|\). Each difference
from its constant has the factor \(z\) in this expression,
by assigning each positive monomial to its first occurring
variable and removing one copy. Polynomial differences telescope.
For \(b=N/D,\ |D|=1\), use
\(B_b=(B_N-bB_D)/(D+zB_D)\). The inverse is a simple linear
equation.

Write \(w_i=\sum_{I<p}t^I b_{iI}^p\), \(b_{iI}\in S\), and put
\(U_I=\tau(t^I)(zv)\). The equations
\[
 H_i=\sum_I\left(\frac{U_I-t^I}{z}\,b_{iI}^p+
                   U_I z^{p-1}B_{b_{iI}}(H)^p\right)
\]
have integral polynomial coefficients in \(v\), residue solution
\(H_i=v\tau_1(w_i)\) and identity Jacobian in \(H\).
Adjoin the linear equations for the arguments \(zH_s\) and
for the inverses just used. They have invertible triangular
Jacobian for fixed \(H\), and the main equations have zero
derivative in these additional unknowns. The actual difference
quotients satisfy the equations and residues by convergence.

For \(0\ne f\in S\) choose \(q=p^a\) with \(|z|^q<|f|\), and
write \(f=\sum_{I<q}t^I b_I^q\). Then the output is
\[
           \frac{\sum U_I b_I^q}{f}
                +\frac{z^q}{f}\sum U_I B_{b_I}(H)^q .
\]
The first term is a polynomial in \(v\) reducing to one. In
degrees \(n<q\) its coefficients are \(z^n\tau_n(f)/f\), and
higher coefficients have norm at most \(|z|^q/|f|\).
The second term has a small scalar factor. Products and inverses
of such outputs give all fractions. The identities are
equivariant under isometries, by convergence on \(S\). Thus a
transport of the family with parameter \(v\) agrees with this
map. For the additive law the inverse uses \(-v\), since the
two evaluations compose by addition. Indeed the double series
on \(S\) has terms bounded by \(|z|^{i+j}\) and the coefficient
law applies.
\end{proof}

\subsection{A translation with no uniform gain}

\begin{theorem}[The first motion]\ResultNode{The first motion}\label{fr:start}
Let \(K\) be thick and \(R\) a valuation chart with an ordinary
parameter \(y\), belonging to the nonboundary part of its
parameter tuple. Let \(\tau\) translate \(y\) and fix the
other basis entries. The uncapped endpoint \(r\) in \([0,1]\)
lies in \((0,1)\). At \(r\) every positive-degree coefficient
inequality on every nonzero \(f\) is strict, yet
\[
                  \sup_{n>0,\ f\ne0}
                        |\tau_n(f)|r^n/|f|=1 .
\]
\end{theorem}
\begin{proof}
The interval is closed, \(r>0\) by Lemma~\ref{fr:tight},
and \(r\le |y|<1\) by the linear term. Use a scalar of norm
\(r\) to rescale the variable. On the valuation ring of \(K\)
coefficientwise reduction of the resulting bounded series
factors through \(\kappa_v\). It is constant as a series on
\(\kappa(R)\), since \(R\) is preserved before scaling. It is
therefore constant on \(\kappa_v\), algebraic over \(\kappa(R)\).
Indeed a series algebraic over a field of constants is constant,
by factoring its equation over an algebraic closure. For any
\(f\ne0\), some \(f^m/x^I\) has norm one, since the boundary
values span rationally. Thus the reduction of the normalized
image of \(f\) has \(m\)-th power one, hence is one, even for
\(p\mid m\). This gives strictness. Each individual series
converges on a slightly larger disc. Write \(f=a/b\) in
\(\operatorname{Frac}R\) and note that the positive terms
of the denominator are strictly dominated by the constant on
a slightly larger disc by uniform tail decay. Invert by the
geometric series there.

Suppose the displayed supremum were \(<\lambda<1\). Choose
\(\lambda^{p-1}<D<1\) so close to one that the supremum is
\(<D\lambda\). There is a vector space basis \(b_i\) over
\(K^p\) with
\[
   f=\sum b_i a_i^p \quad\Longrightarrow\quad
                     |b_i|\,|a_i|^p\le |f|/D .
\]
Indeed in fixed coordinates the supremum of the absolute determinant
of a tuple divided by the product of its norms is positive and
finite by Proposition~\ref{eq:thick}. Choose a tuple attaining
more than \(D\) times this supremum and replace one column by
\(f\). By the individual convergence just proved there exists
\(r<\rho<1\) at which all positive terms on these finitely many
basis vectors are bounded by \(D\lambda |b_i|\).
Induct on \(n>0\) in the expansion of \(\tau_n(f)\).
The weighted terms from the constant of \(\tau(a_i)^p\) are
bounded by \(D\lambda |b_i|\,|a_i|^p\). All others are bounded
by \(\lambda^p |b_i|\,|a_i|^p\), using lower indices on the
roots. Both are \(\le\lambda |f|\), a contradiction.
\end{proof}

In particular take a Gauss variable \(u\) of radius \(r\) over
any prescribed small field containing \(K(a)\), and scale by
\(u\) after extending the map fixing \(u\). By Lemma~\ref{fr:fixed}
and Proposition~\ref{fr:formal} the family at \(a_j\) is trivial
on leading terms. It is not uniformly near the identity on
\(K^\times\), since \(ua_j\) is Gauss over \(K\) and hence the
supremum of the relative displacements is one by
Theorem~\ref{fr:start}. Lemma~\ref{fr:letters} supplies both
parameter directions. Further fixed Gauss variables may be
included throughout without changing these tests.

\subsection{Increasing the rank}

Let \(S\) be a regular coordinate system over \(k\), with
fraction field \(K\) and valuation \(\eta\) thick on \(K\).
Here \(S\) denotes its local ring. Let \(\tau\) be any one
coordinate translation, ordinary, residue or multiplicative.
Assume its endpoint \(r\) is nontight and strictly below its cap.
In particular the preceding theorem applies to every ordinary
parameter of a valuation chart upon choosing the cap above
the parameter norm. Fix any finite set of nonzero tests in \(K\).

\begin{proposition}[A one-variable push]\ResultNode{A one-variable push}\label{fr:raise}
There is a scale \(t>r\), arbitrarily close to \(r\) and rationally
independent multiplicatively of \(|K^\times|_\eta\), such that
\[
             |f|_\nu=\max_{e\ge0}|\tau_e(f)|_\eta\,t^e
                         \quad (f\in S)
\]
defines a valuation of \(K\) centred on \(S\) and trivial on \(k\).
It agrees with \(\eta\) on the finite tests, is thick and has
corank one less than \(\eta\). The translation preserves \(\nu\)
at scale \(t\). Every other commuting coordinate translation
of \(S\) has at least its old endpoint for \(\nu\). Each strict
upper bound \(\gamma r_i\), \(\gamma>1\), on the new endpoint of
a finite list of those translations can be imposed simultaneously,
where \(r_i\) are the old endpoints.
\end{proposition}

\begin{proof}
On \(S\), the terms above decay as \(t^e\) for \(t<1\).
Multiplicativity follows by the least maximizing index argument,
and the constant term ensures injectivity and the assertion
about the centre. At \(r\) the constant term strictly dominates
all others for each fixed nonzero \(f\in S\), by nontightness
and tail decay. This persists on a slightly larger disc. Apply
this test to numerators and denominators of the finite requests,
to the transport witnesses of Lemma~\ref{fr:tight} and to elements
whose norms form a rational basis of the old value group.
The group is countable since its rational rank is finite.
One may therefore choose \(t\) as asserted, below the cap.

The new value group is contained in the old group times
\(t^\mathbb Z\). Some \(f\in S\) has a dominant term of positive
degree. Otherwise the coefficient bounds extend to all fractions
at \(t\), contradicting maximality of \(r\). Hence the rational
rank increases by one. The old residue transcendence degree
cannot decrease if we also keep the initial terms of a finite
set lifting a residue transcendence basis. Indeed evaluate in
the completion of the rational Gauss extension by an argument
of norm \(t\). The indicated residues and those of \(k\) are
unchanged. This latter extension has the same residue field as
\(\eta\), by independence of \(t\), since maximal terms of equal
norm in a numerator and denominator have equal exponents.
Thus the residue transcendence degree is unchanged.

Use the ordinary basis derivatives, multiplied by the corresponding
coordinate for multiplicative translations. They commute with
\(\tau\), as one checks on the basis, differentiating the
expansions over high Frobenius powers. They preserve \(S\)
and are bounded for \(\eta\) by Proposition~\ref{eq:thick}.
Taking the weighted maximum gives the same operator bound for
\(\nu\) on \(S\), then on fractions by the quotient rule.
This proves thickness. The group law in two variables preserves
the coefficient bound at \((t,t)\) by substitution, proving the
assertion for \(\tau\). For a commuting axis \(\alpha\), move
\(\alpha_e\) through each \(\tau_n\) on \(S\) and apply its old
bound before taking the maximum. Both conclusions extend to
fractions by normalized division. The upper tests were imposed
before choosing \(t\).
\end{proof}

Adjoin a variable \(u\) of value \(t\) to both valued fields by
the Gauss rule, and any further finite tuple \(v\) of Gauss
variables at the same respective radii on both sides, all
below one. Write \(L=K(u,v)\), retaining the notation
\(\eta,\nu\) on \(L\). A Gauss adjunction leaves corank
unchanged even at positive corank. Indeed, if some positive power
of the radius is in the group, choose the least such power \(m\).
The residue of the \(m\)-th power of the variable divided by an
old element of that norm is transcendental and generates the
new residue field. For a norm-one fraction all maximal exponents
of numerator and denominator agree modulo \(m\), proving generation
after division by a common monomial. The value group has unchanged
rational rank. The independent case was proved above. In particular,
on \(L\) the two rational ranks are \emph{equal} and
\[
 \operatorname{trdeg}_k\kappa_\nu
                   =\operatorname{trdeg}_k\kappa_\eta+1 .
\]
Indeed adjoining \(u\) makes the rational value groups coincide.
Write \(B\) for the common centred localization of \(S[u,v]\)
and \(q(f)=\tau(f)(uX)\), extending \(\tau\) to fix all variables.
Then \(q\) preserves \(B\), fixes \(u\) and has law
\(X+Y+\epsilon uXY\). We have
\[
                |f|_\nu=\max_e |[X^e]q(f)|_\eta\qquad(f\in B).
\]
For polynomials this follows by exchanging maxima. For the
localization, denominators have norm one at both points and
normalized inversion preserves the required bounds. Also
\([X^e]q(B)\subset u^e B\).

\subsection{Returning one chart}

\begin{lemma}[Descent with a residual dimension bound]\ResultNode{Descent with a residual dimension bound}\label{fr:harbour}
Suppose a valuation chart \(C_1\) at \(\nu\) has monomial
denominators over \(B\), adapts \(u\) and is preserved by \(q\).
Suppose also given finitely many other formal actions preserving
both \(B\) and \(C_1\), with each taking \(u\) to a unit multiple
in \(B[[X]]\) (using their own variables).
There is a valuation chart \(C\) at \(\eta\) with monomial
denominators over \(B\), adapting \(u\), preserved by all these
actions and \(q\). It has \(C_1\) as a localization. If one
of the other actions commutes with \(q\) and has a unit witness
on \(C_1\), it has one on \(C\). The action \(q\) itself has
a unit witness on \(C\).
\end{lemma}

\begin{proof}
Use the local construction of Lemma~\ref{gl:realize}. Choose
a common monomial denominator \(b\in B\) for affine generators
of \(C_1\) before localization and set \(I=B\cap b C_1\).
It contains a power of \(u\) and is preserved by all the actions,
since each sends \(b\) to a unit multiple in \(C_1\).
On the normalized blowup of \(I\) the centre of \(\nu\)
has ring exactly \(C_1\), by the two inclusions in that lemma.
All actions lift by the ideal and normalization argument of
Lemma~\ref{fr:stability}. Let \(C\) be the local ring at the
centre of \(\eta\) there.

For \(h\in C\), the maximum of the \(\eta\)-norms of the
coefficients of \(q(h)\) exists by finite generation of the
coefficient ideal and is multiplicative by \S\ref{eq:orbit}.
This valuation on \(L\) agrees with \(\nu\) on \(B\), hence
everywhere. Its centre on \(\operatorname{Spec}C\) is
\[
     \mathfrak p=\ker\big(C\xrightarrow{q}C[[X]]
                                  \longrightarrow\kappa(C)[[X]]\big).
\]
Uniqueness of the centre by separatedness gives \(C_{\mathfrak p}=C_1\).
For the boundary \(V(u)\), the argument of Lemma~\ref{fr:transfer}
with the single action \(q\) proves that \(C\) has strict
crossings, with the same sharp monoid as \(C_1\). Indeed all
height-one boundary primes are preserved by that action and
lie in \(\mathfrak p\), the prescribed divisor ideals descend
by faithful flatness, and the quotient by the branch equations
descends as a regular ring. Here the sharp monoid is free, so
those equations are part of regular parameters. Use branch
generators in \(C\), which become those of \(C_1\) up to units.
Their values coincide at \(\eta,\nu\), since \(q\) scales them
by unit series over \(C\). Thus they have independent values
of the required number. The exponents of \(u\) are still positive.
The other actions preserve the branches by the same boundary
argument. There are monomial denominators over \(B\) at \(C\):
choose an element of \(I\) generating its transform there. It
divides a power of \(u\). The normalized affine blowup chart
lies in \(B\) localized at this element since \(B\) is normal.
Clearing denominators and then inverting chart units proves the
assertion.

We must still show that \(\kappa_\eta\) is algebraic over
\(\kappa(C)\). The image of \(\kappa(C_1)\) in
\(\kappa(C)((X))\) obtained from the displayed map lies in fact
in \(\kappa(C)(X)\). To see this, write \(h\in C\) as \(a/d\)
over \(B\). In \(q(d)q(h)=q(a)\) divide by a coefficient of
\(q(d)\) of largest \(\eta\)-norm. The two series from \(B\)
now have bounded coefficients tending to zero for \(\eta\),
since \(\nu(a)\) in multiplicative notation is at most \(\nu(d)\)
and the unnormalized coefficients are divisible by \(u^e\).
On reduction they give polynomials over \(\kappa_\eta\), with
nonzero denominator polynomial. Thus the reduced image of \(h\)
is rational over \(\kappa_\eta\). It is rational over
\(\kappa(C)\) as well. Indeed for fixed numerator and denominator
degree bounds the equations on their coefficients are linear
over \(\kappa(C)\), of finite rank even for infinitely many rows.
A nonzero denominator solution over the extension implies one
over the smaller field. Localize to obtain the assertion for
\(\kappa(C_1)\).

The embedding of \(k\) in this calculation is constant because
the positive terms on \(B\) are small. Consequently
\[
 \operatorname{trdeg}_k\kappa_\eta+1
 =\operatorname{trdeg}_k\kappa(C_1)
 \le \operatorname{trdeg}_k\kappa(C)+1
 \le \operatorname{trdeg}_k\kappa_\eta+1 .
\]
This proves the missing residue condition. It also proves that
\(q\) acts nontrivially after reduction, giving its witness.
Finally suppose a commuting action has no witness on \(C\).
Its reduction on \(C\) is constant and the reduced branch ratios
are one. Apply \(q\) to its series. By commutation all the
positive coefficients of that action map to zero modulo
\(\mathfrak m_C\), hence belong to \(\mathfrak p\). For a branch
\(x\), write \(q(x)=xU\). The commuting action on \(U\) reduces
to \(U\), so applying \(q\) to its normalized branch series again
gives one after reduction. Localization at \(\mathfrak p\) and
changing branch generators by units give absence of a witness
on \(C_1\), a contradiction.
\end{proof}

\begin{theorem}[Commuting axes in corank one]\ResultNode{Commuting axes in corank one}\label{fr:one}
In Problem~\ref{fr:scproblem} take \(K=K_0\) with corank one
and no initial families. Suppose all requested translations are
coordinates of the same regular system \(S\) and at least one
has nontight endpoint strictly below its cap. Then the problem
has an affirmative answer. In particular one may take all axes
of any valuation chart with its ordinary parameter of norm below
the cap.
\end{theorem}
\begin{proof}
Choose such an axis as \(\tau\) and write \(S\) as a centred
localization of \(D=k[h]\). Choose \(0\ne b\in A\) clearing \(h\)
into \(A\). Write each of \(b\), the nonzero affine generators
of \(A\), and the requests in \(\Psi\) as fractions in \(D\).
Include all nonzero numerators and denominators among the
finite tests in Proposition~\ref{fr:raise}. Require \(t<\gamma r\)
and the corresponding upper tests for all other axes.

Use \(u\) of radius \(t\) for this first axis, and one variable
\(v_i\) per remaining axis with radius its endpoint at \(\nu\).
These variables at \(\eta\) may be taken Gauss over \(K(a)\).
Use the construction of the preceding lemma with the two
valuations on the same rational field \(L\). At \(\nu\) this
field is Abhyankar. For the first axis change its cap to \(t\)
so that its new endpoint is \(t\). The Gauss adjunction does
not alter any of these endpoints by Lemma~\ref{fr:fixed}.
Apply Proposition~\ref{fr:scales} at \(\nu\) with the scaled
translations, requesting adaptation of all the tested elements,
the original fractions and all the variables. There are unit
witnesses on this chart for all remaining axes strictly below
cap by Lemma~\ref{fr:tight}.

Also require stability for every new variable torus by the
construction of Theorem~\ref{fr:sczero}, using a unit Gauss tuple
for \(\nu\) in a sufficiently large ambient. These tori preserve
the chart as formal maps by Corollary~\ref{fr:preserve} with
carrier \(D[u,v]\) and zero carrier parameter. Indeed the
coordinate weight actions are rational there and bounded on
\(L\) by Gauss. They preserve \(B\) as well. All the scaled
translations preserve \(B\), fix \(u\) and commute with \(q\)
by their coordinate formulas. Lemma~\ref{fr:harbour} supplies the
chart at \(\eta\) with the required witnesses, including one for
the first axis.

A tested element of \(D\) is still a monomial on this chart.
Its orders along all branches are unchanged on localization,
so dividing by those powers of the branch generators gives a
regular element by factoriality. This quotient is a unit, since
the branch values and the tested norm agree at the two valuations.
The same argument applies to every new variable. The tested
fractions are therefore monomials with unchanged exponents, so
adaptation persists and the chart contains \(A[u,v]\).
Its monomial denominators over \(B\) can first be cleared into
\(D[u,v]\) by norm-one elements, then into \(A[u,v]\) by powers
of \(b\), itself now monomial.

Finally the new variable tori on the original valued field
extend to automorphism families with the original \(a\), by the
Gauss substitution fixing \(K(a)\) in Theorem~\ref{fr:sczero}.
Their formal preservation implies the required local sharp
stability here. Indeed each image of a chart element, and each
branch ratio, is a rational function of the torus parameter \(Y\)
and belongs to \(C[[Y]]\). It therefore belongs to
\(C[Y]_{(\mathfrak m_C,Y)}\). Clear its rational denominator
there and contract the resulting principal ideal from \(C[[Y]]\)
by faithful flatness of adic completion. Thus evaluation at the
Gauss parameter is in the centred localization of \(C[a]\).
The same holds for the inverse by \(Y\mapsto -Y/(1+Y)\).
A norm-one denominator stays invertible by isometry, and the
ground is fixed. The composition argument of
Lemma~\ref{fr:capture} gives stability of the entire local sharp
ring. This proves the assertion with the specified model and
radii.
\end{proof}

For arbitrary actions the equality still needed before applying
this descent is invariance of the pushed valuation. Isometry
of the original field alone gives no commutation of the
coefficients with the chosen translation. A chart at the new
point must moreover admit simultaneous descent of all the
witnesses. The preceding proof uses commutation at both steps.
For general families and for translations from unrelated
coordinate systems we will construct a new moving direction
with compatible comparisons instead.
\clearpage
\section{A change of valuation in several parameters}\label{gl:corank}
The role of several parameters in \cite[\S7.6]{F} is to
accommodate symmetries other than the initial translation.
We give the decrease of corank for an arbitrary number of
parameters simultaneously. There is a useful simplification
for the other condition on the new valuation. Its thickness
can be read off at the constant term, by differentiating
\emph{before} evaluation.

\subsection{Series on the closed polydisc}

In passing from an action to its coefficients we need to
specialize the coefficients again. Even when the solution is
a restricted series, its presentation as such need not give
equations for those specializations. The following finite
construction does so before a point has been chosen.

Let \(A\) be a ring, \(I\) an ideal, \(S\) a tuple of \(e\)
indeterminates and \(B=A[S]\). Consider the square system
\[
 G(S,Y,U)=0,\qquad
 U_l=\phi_l(Y_{a_l(1)},\ldots,Y_{a_l(n_l)}).
\]
Here \(G\) is polynomial over \(A\). In the ordinary case \(U\)
is absent. In the other case the \(\phi_l\) are arbitrary formal
series over a subfield \(\kappa\subset A\). This includes the
case of an \(F\)-finite ground of positive characteristic.
Repeated arguments are allowed. Require a polynomial tuple
\(y^0\) over \(A\) whose selected entries are in \(IB\), with
\(G(S,y^0,\phi(0))=0\bmod IB\). Require also that
\[
 J_0=G_Y+G_U L,\qquad
 L_{la}=\sum_{i:\,a_l(i)=a}[Z_i]\phi_l
\]
be invertible over \((A/I)[S]\), the derivatives being taken
at that same tuple. A presented output with residue \(b\in B\)
is specified by a polynomial \(z(S,Y,U)\) whose value there
is \(b\bmod IB\). At every bounded point sending \(IB\)
into the open unit ball, the output is required to agree with
\(z\) on every solution within distance less than one of \(y^0\).

\begin{lemma}[Coefficients of an implicit solution]\ResultNode{Coefficients of an implicit solution}\label{gl:hensseries}
For each \(d\in\mathbf N^e\) there is a presentation of the
same kind over \(A\), of residue \([S^d]b\), with the following
property. For every complete nonarchimedean field \(F\) and
every \(\pi:A\to F^\circ\) taking \(I\) into the open unit ball,
these presentations have well-defined values \(c_d(\pi)\) in
the closure of \(\pi(A)\). They tend to zero outside finite sets
and at every \(\sigma\in(F^\circ)^e\) the original output equals
\[
                    \sum_d c_d(\pi)\sigma^d .
\]
\end{lemma}
\begin{proof}
First fix \(\pi\). Work in \(F\langle S\rangle\) with the
Gauss norm, using the completeness and summation criterion of
Bosch \cite[\S\S2.1--2.2, in particular \S2.2, Definition~2
and Proposition~3]{eqBosch}. For the trivial norm one just
has polynomials and all small arguments vanish. Lift the
residual inverse to a polynomial matrix \(D\). Choose
\(\epsilon<1\) bounding the norms of the selected entries of
\(y^0\), the residual equations at \((y^0,\phi(0))\) and
\(1-DJ_0\). Only finitely many elements of \(I\) occur.

Put \(H(Y)=G(S,Y,\phi(Y_a))\), using \(Y_a\) for the selected
tuples. On the ball of radius \(\epsilon\) about \(y^0\) every
series converges uniformly, its terms of degree \(n\) bounded
by \(\epsilon^n\). For \(Y,Y'\) in this ball,
\[
 \|H(Y)-H(Y')-J_0(Y-Y')\|
                 \le\epsilon\|Y-Y'\|.
\]
Indeed each nonlinear series difference has a further small
factor after removing one difference. In the outer polynomial
the same assertion applies after translation by
\((y^0,\phi(0))\). Thus \(Y\mapsto Y-DH(Y)\) preserves the ball
and contracts by at most \(\epsilon\). Its fixed point solves
the equations since \(DJ_0\) is invertible by geometric summation,
hence \(D\) is invertible by determinants. Iteration from \(y^0\)
and polynomial truncation keep each coefficient in the closure
of \(\pi(A)\). Evaluation commutes with the limits. At a point
any competing nearby solutions fit in a common ball of radius
less than one, so the same estimate gives uniqueness. Applying
\(z\) gives the asserted restricted expansion and unordered sum.

To recover one coefficient, work over \(A\) in the box
\(S_i^{d_i+1}=0\) for all \(i\). Replace \(Y\) by
\(\sum_{b'\le d}Y_{b'}S^{b'}\) with independent vector
unknowns and put \(V=Y-Y_0\). Replace each series by
\[
 \sum_{|J|\le |d|}\phi_{l,J}(Y_{0,a_l}) V_{a_l}^{J},
 \qquad \phi_{l,J}(Z)=[T^J]\phi_l(Z+T).
\]
The new formal functions are in the constant unknowns only.
The formula is exact after evaluation at small constant
arguments, by the binomial formula and the vanishing of
terms of degree greater than \(|d|\) in \(V\). Equivalently
one may pass from polynomial truncations to the limit, since
at most \(|d|\) factors lose their small bound.

Take each coefficient in the box of the resulting equations
and the coefficient \(d\) of the output. Use the coefficients
of \(y^0\) as initial tuple. All selected constant entries
are small modulo \(I\), and all selected positive coefficients
also vanish there. Consequently the residual equations and
output are exactly the prescribed coefficients. A variation
in block \(b'\) contributes modulo \(I\) the corresponding
column block of \(S^{b'}J_0(S)\), by the displayed translation
formula applied over the dual numbers. In order of increasing
total degree the Jacobian is triangular in blocks with diagonal
\(J_0(0)\). This proves simplicity over \(A/I\). The restricted
solution supplies a nearby solution in the box and uniqueness
identifies its output. The empty tuple gives just the constant
block. No formal functions were added in the ordinary case.
\end{proof}

\begin{example}[Three tests on a presentation]\ResultNode{Three tests on a presentation}\label{gl:tatetests}
Work over \(\mathbf F_3[t]\) with \(I=(t)\) and take
\(F=\mathbf F_3((t))\). With initial value zero,
\[
 (1+tS)Y=t(1+S)+\sum_{j\ge2}Y^{j!}
\]
has a solution supported in \(\deg_S\le\deg_t\), since
iteration after division by \(1+tS\) preserves this cone
and contracts on the ball of radius \(|t|\).
The linear matrix at the initial tuple in the coefficient
system has \(1\) on the diagonal and \(t\) immediately below.
For \((1+tS)Y=tS+\phi(Y,Y)\) with
\(\phi(Z,W)=Z+W+ZW\), the diagonal is instead \(-1\).
Counting only one argument would give a zero diagonal.
For \(Y^3-Y+tS=0\) the solution is
\(\sum_{j\ge0}(tS)^{3^j}\) by Frobenius, and \(1+S+Y\)
has residue one in each of degrees zero and one.

Three failures isolate the hypotheses. Over the incomplete
\(\mathbf F_3(t)\), the equation \(Y^3-Y+t=0\) has no root
at the inclusion. A pole at infinity on the left of
\(Y^3-Y=-t\) has order divisible by three. Over the complete
field, \(t(Y-1)=0\) has no small root at the inclusion and
its derivative fails the unit test. With no variables \(S\)
in either example, prescribe the first output to be the small
root when it exists and the second to be zero whenever there
is a small root. The first small root is unique by subtraction.
Assign \(t^{-1}\) when there is none. The universal condition
on solutions holds with observables \(Y\) and \(0\), yet the
value at the inclusion is unbounded by one.

Finally take \(A=\mathbf F_3\), \(I=0\), \(Y=S=y^0\)
and output \(\sum_{n\ge0}Y^n\) with any convention, for
instance zero, at divergence. The selected initial entry
fails the smallness test. A restricted representative \(C\)
would make \((1-S)C-1\) vanish at every \(t^n\), \(n>0\).
The lowest nonzero term of a bounded series dominates near
zero, so this series vanishes identically. Then every
coefficient of \(C\) is one.
\end{example}

\begin{lemma}[Evaluation with completed coefficients]\ResultNode{Evaluation with completed coefficients}\label{gl:gausseval}
Let \(\sigma\) be a Gauss tuple over a subfield \(D\) of a complete
nonarchimedean field, of arbitrary positive radii \(R_i\).
For \(c_I\in\widehat D\) with \(|c_I|R^I\) tending to zero
outside finite sets one has
\[
                   \left|\sum_I c_I\sigma^I\right|
                       =\max_I |c_I|R^I .
\]
\end{lemma}
\begin{proof}
Finite sums have this property by approximating their coefficients
in \(D\). If any weighted term is nonzero only finitely many are
at least that large. The maximum is attained, and after retaining
a sufficiently large finite set containing all the maximizers
the entire tail is bounded by a strictly smaller number.
Completeness and the strong triangle inequality finish the proof.
The zero family and the empty tuple give the formula directly.
\end{proof}

\begin{example}[Bounds in the Gauss test]\ResultNode{Bounds in the Gauss test}\label{gl:coeflimits}
In \(\mathbf F_3(U,V)((q))\) set \(t=q^2\) and
\(D=\mathbf F_3(t)\). The pair \(qU,qV\) is Gauss over \(D\).
After division by the lowest power of \(q\) the tying terms
have distinct residue monomials, even though \(|q|\) lies
outside the value group of \(D\). For
\(a=\sum_{j\ge0}t^{3^j}\) the coefficients
\(t^{n^2-4n}(1+a)\) are all in \(\widehat D\setminus D\)
by Example~\ref{gl:tatetests}. The weighted orders at \(qU\)
are \(n^2-4n+n/2\), so the same leading-term calculation applies.

The element \(t\) is Gauss over \(\mathbf F_3\), yet the
polynomial \(X-t\) with its coefficient outside that closed
field vanishes at \(t\). Using \(|t|^2\) instead as radius
would preserve every polynomial lower bound over \(\mathbf F_3\)
but lose equality for \(X\). Finally \(U/t\) is Gauss over
\(D\) of radius \(|t|^{-1}\). Coefficients \(t^n\) decay,
yet their evaluated terms \(U^n\) have norm one. The same
failure occurs at unit radius with argument \(U\) and constant
coefficients one. This is why Lemma~\ref{gl:gausseval} uses
weighted decay.
\end{example}

\subsection{Choosing the point before adjoining the last variable}

For any presented output over \(A\) its value at an admissible
point belongs to every closed subfield containing \(\pi(A)\),
by Lemma~\ref{gl:hensseries} with \(e=0\). The element \(a\)
just exhibited shows the need for closure. Admissibility too
is essential. With \(A=I=\mathbf F_3\) there are no admissible
points. Thus even the constant function \(t\) satisfies the
condition with empty system and observable zero at admissible
points, yet at the inclusion its value lies outside \(\mathbf F_3\).

Here are the data needed from the last two charts. Let
\(R_3\subset R_4\subset K^\circ\) have fraction field \(K\).
For every \(b\in R_3\) suppose the fourth chart map \(T_4\)
has a presented output on \(R_4[S]\) of residue \(b\),
using the ideal extended from \(R_4\cap\mathfrak m_K\).
Write \(D(\sigma)\) for the resulting ring map on \(R_3\)
at inclusion and \(S=\sigma\), for \(|\sigma_i|\le1\).
Suppose it fixes the prime field and
\[
             D(\nu_4 x)=\Theta(\iota_K,x)|_{R_3}
                       \quad (|x_i|\le1),
\]
where the right side restricts a field embedding and
\(0<|\nu_4|\le\rho^{-1}<1\), \(\nu_4\in K\).

\begin{proposition}\ResultNode{Proposition}\label{gl:pushpoint}
Let \(K\) be a small function field over a trivially valued
subfield in a complete ambient field admitting finite Gauss
tuples of any positive radii over every small subfield.
For any small \(M\) and finite tuple \(a\) in this field
put \(L=MK(a)\). There exist
\(\rho^{-1}<b_*<1\), no positive power of which is a
\(K\)-value, and a tuple \((u,s',c)\) Gauss over \(L\)
of radii \((b_*,1,1)\), with \(s',c\) of length \(e\),
such that
\[
       Q:K(u)\longrightarrow\Omega,\qquad
       Q(u)=u,\qquad Q|_{R_3}=D(\nu_4s'/u)
\]
is an embedding. In fact \((\tau,c)=(s'/u,c)\) is Gauss
over \(L\) of radii \((b_*^{-1},1)\) and \(u\) is Gauss
over \(L(\tau,c)Q(K)\). No independence of \(a\) is required.
\end{proposition}
\begin{proof}
For every \(h\in R_3\), Lemma~\ref{gl:hensseries} gives one
restricted expansion for \(D(\sigma)h\) with coefficients in
\(\widehat K\) for all bounded arguments. Its constant coefficient
is \(\Theta(\iota_K,0)h\), hence nonzero for \(h\ne0\).
The zero action need not be inclusion. At \emph{any} Gauss
tuple over \(K\) of positive radii at most one,
Lemma~\ref{gl:gausseval} proves injectivity and hence unique
extension to \(K\).

The logarithms of values of \(K\) span a finite-dimensional
rational space. Indeed elements with independent values are
algebraically independent over the trivially valued ground
by the unique largest term test. Avoid this countable span
when choosing \(\log b_*\). Take \((\tau,c)\) as asserted,
then \(u\) Gauss over \(L(\tau,c)\) of radius \(b_*\).
Both fields used for the choices are small, by the bound
on the cardinal of rational expressions in their generators.
The tuple \(\nu_4\tau\) is Gauss over \(K\) of radius
\(|\nu_4|/b_*<1\). The resulting image field lies in
\(\overline{K(\tau)}\) by the expansion and passage to
fractions. Hence \(u\) remains Gauss over the compositum
by Lemma~\ref{gl:gausseval} and can be fixed on extending
the embedding.

Finally in a polynomial in \(u,s',c\) substitute
\(s'=u\tau\). Each exponent \((j,I,J)\) goes to
\((j+|I|,I,J)\), injectively and with its weight unchanged.
Taking first the Gauss maximum in \(u\) and then in \(\tau,c\)
gives every coefficient inequality, including for empty tuples.
\end{proof}

The rescaling works whenever \(u\) is Gauss over a field
containing \(L(\tau,c)\) with the indicated positive radius.
For the necessity of nesting take the trivial norm, ground
\(\mathbf F_3\), independent \(t,s\), \((\tau,c)=(t,s)\)
and \(u=t\). Each separate test holds over the ground but
\(u\tau=u^2\). Without the inner test use
\(\tau=c=1,\ u=s\). Without the outer test take the inner
tuple empty and \(u=1\). If inverse radius at zero is defined
as zero, \(\tau=u=0,\ c=s\) pass both tests at the specified
zero and unit radii by taking constant terms in the zero
coordinates. The product \(u\tau\) still has radius zero.

\begin{corollary}[Transport with the same bound]\ResultNode{Transport with the same bound}\label{gl:pointtransport}
Take any data satisfying the Gauss and evaluation conditions
in the conclusion of Proposition~\ref{gl:pushpoint}. The
cardinality assumptions are needed only to choose the data.
Let \(P:K\to\Omega\) be isometric and \((u,s'')\) Gauss
over \(P(K)\) of the same radii as \((u,s')\). There is
an embedding \(Q'\) of \(K(u)\) fixing \(u\), giving
the same norm as \(Q\) and obtained on \(R_3\) by the
fourth chart at \(P,\ P(\nu_4)s''/u\). If \(s''=s'\),
every relative bound \(\theta<1\) for \(P\) against inclusion
holds for \(Q'\) against \(Q\) on all of \(K(u)\).
\end{corollary}
\begin{proof}
Extend \(P\) to an isometry
\(j:K(u,s')\to P(K)(u,s'')\) by matching the displayed
Gauss variables, then to the closures. The proof of
Proposition~\ref{gl:pushpoint} puts \(Q(K(u))\) in the
source closure. Take \(Q'=jQ\). Applying \(j\) carries
each implicit solution to a solution with transported data,
since all formal series converge there and their coefficients
are transported as well. Uniqueness gives the chart identity.
For fixed variables the Gauss formula bounds the difference
on polynomials term by term by \(\theta\) times the norm.
Subtraction of fractions and continuity give the claim.
The premise at one forces \(\theta\ge0\).
\end{proof}

Translation of a trivially valued transcendental \(z\) by one
already precludes a bound of zero from fixed coefficients.
Conversely fixing \(z\) leaves the coefficient estimate necessary,
as \(t\mapsto t/(1+t)\) on \(\mathbf F_3(t)\) with \(|t|=q<1\)
shows. Its relative bound is \(q\) by telescoping monomials
and taking fractions. Even with this bound, mere transcendence
of the fixed variable fails. Take independent Gauss variables
\(t,w\) of norms \(q,q^2\). Fix \(z=t+w\) by sending
\(w\mapsto w+t^2/(1+t)\). This substitution is isometric.
On polynomials the leading weighted form undergoes the invertible
substitution \(t\mapsto t,\ w\mapsto w+t^2\), so cannot vanish.
The map is invertible since \(z\) is fixed and the change of
\(t\) is invertible. Yet \(w=z-t\) changes by its own norm.

\subsection{Why thickness survives}

\begin{proposition}[An invertible constant term]\ResultNode{An invertible constant term}\label{gl:pushthick}
Let \(K\) be thick of characteristic \(p>0\) and finite \(p\)-degree.
Let \(R\subset K\) have fraction field \(K\).
Suppose \(\Psi:R\to\widehat K\langle S_1,\ldots,S_e\rangle\)
is a homomorphism into restricted series whose constant term
\(\Psi_0\) satisfies, for one \(d<1\),
\[
                |\Psi_0(b)-b|\le d|b| \quad(b\in R).
\]
For any Gauss tuple \(\sigma\) over \(K\) of radii at most one,
evaluation gives an embedding \(Q:K\hookrightarrow
\widehat{K(\sigma)}\) with thick image. It stays thick on
adjoining any finite tuple of further Gauss variables.
\end{proposition}
\begin{proof}
The constant term extends to fractions with the same bound by
cross multiplication and is isometric. Extend by continuity
to \(\widehat K\). The resulting map \(T\) is an automorphism.
In the additive operator norm the series
\(\sum_{m\ge0}(1-T)^m\) converges and is its inverse.
Lemma~\ref{gl:gausseval} shows that no nonzero element of \(R\)
vanishes under the evaluation, proving the embedding assertion.

Choose an absolute \(p\)-basis \(t\) in \(R\) by adjoining
elements of \(R\) outside the field already generated over
\(K^p\). It remains a \(p\)-basis of \(\widehat K\) by
Proposition~\ref{eq:thick}. Let \(\partial_j\) be the associated
bounded derivations. Extend them fixing \(\sigma\), first to
polynomials by the Gauss inequality and then to fractions by the
quotient rule, with the same bound. They extend continuously to
the completion. In particular
\[
 \det(\partial_j Q(t_i))=
 \left.\det\left(\sum_I\partial_j([S^I]\Psi(t_i))\,S^I
                \right)_{i,j}\right|_{S=\sigma}.
\]
The differentiated series are restricted. The constant term of
this determinant is \(\det(\partial_j T(t_i))\ne0\) since the
automorphism \(T\) takes a \(p\)-basis to a \(p\)-basis. Indeed
the derivatives of the old basis expressed in the new one give
a left inverse by the chain rule. So the determinant is nonzero
at \(\sigma\) by Lemma~\ref{gl:gausseval}.

Thus the \(Q(t_i)\) are \(p\)-independent even in the ambient
completion. Otherwise the first dependent entry lies in the field
generated by the preceding entries over the \(p\)-th powers,
and its derivative row lies in the span of their rows.
Consequently they remain independent over the powers in the
closure of \(Q(K)\), as required. For the final assertion
first take the bounded dual derivations on \(Q(K)\) itself
by Proposition~\ref{eq:thick}. Append \(u\partial_u\)
for each new Gauss variable \(u\), extending those dual
derivations to kill it. On polynomials the new derivative is bounded
with constant one by the Gauss rule. Subtracting fractions
and then taking limits gives the same bound on the completed
field. The determinant gains the nonzero factor \(u\).
\end{proof}

The converse test also works with derivations valued in an
overfield. If a bounded family has invertible matrix on a
finite \(p\)-basis, multiply it by the inverse matrix.
The resulting bounded derivations have values in the original
field, since their values on the basis determine their values
by the \(p\)-expansion. Proposition~\ref{eq:thick} therefore
gives a positive lower constant for every fixed finite
independent list over the powers, vacuously for the empty list.
In the transcendental-series example following
Lemma~\ref{eq:small}, write \(y=\sum_{i<p}x^i a_i^p\) in
the completion and approximate the \(a_i\) by rational functions.
The resulting differences tend to zero with coefficient of
\(y\) still one. The abstract dual derivations there cannot
all be bounded.

The series variable here is the actual Gauss tuple. If it is
presented in the form \(\nu\tau\) one differentiates fixing
\(\sigma=\nu\tau\), which is again Gauss. The argument needs
no estimate uniform in the chosen push on the inverse of the
Jacobian. It also allows the homomorphism to move the ground.

\subsection{An independent radius and an additional residue}

\begin{theorem}[Decrease for a bounded family]\ResultNode{Decrease for a bounded family}\label{gl:pushdrop}
Let \(K/k\) be a thick valued function field over a trivially
valued \(F\)-finite field. Write \(r,s\) for its rational rank
and residue transcendence degree. Take \(R\) as above in the
valuation ring, containing \(k\), elements \(x_1,\ldots,x_r\)
of rationally independent values and units \(W_1,\ldots,W_s\)
of algebraically independent residues over \(k\).

Suppose \(\Psi\) is as in Proposition~\ref{gl:pushthick}, with
integral coefficients. Assume \(\Psi(x_i)/x_i\) differs from
one in Gauss norm by less than one, and that reduction of
\(\Psi\) is the constant inclusion on \(W,k\).
Let \(0<|\nu|<1\), \(\nu\in K\). Assume some evaluation at
\(S=\nu a,\ |a|\le1\), fails to be uniformly close to the
inclusion on \(R\), meaning that no \(d'<1\) bounds all its
relative displacements. We may evaluate in an extension field.

For every \(1<\rho\le|\nu|^{-1}\), choose
\(\rho^{-1}<b<1\) independent of the original group, so that
\(b^m\notin |K^\times|\) for \(m>0\). Take \(e\) Gauss variables
\(\tau_i\) of radius \(b^{-1}\), and let \(Q_0\) be evaluation of
\(\Psi\) at \(\nu\tau\). Adjoin a further Gauss variable \(u\) of
radius \(b\) over \(\widehat{K(\tau)}\). Then
\(F=Q_0(K)(u)\) is thick and, over \(Q_0(k)\),
\[
 \operatorname{trdeg}F=\operatorname{trdeg}_k K+1,\qquad
 \operatorname{rr}F=r+1,\qquad
 \operatorname{trdeg}\widetilde F\ge s+1 .
\]
In particular the corank drops by at least one.
\end{theorem}
\begin{proof}
The rational span of the logarithms of the old values is
countable by finite rank. Avoid it in \((-\log\rho,0)\) when
choosing \(\log b\). All tuples in the argument can be made
in Gauss extensions followed by completion. One may first adjoin
any prescribed auxiliary field and take the variables Gauss
over it. The tuple \((u,u\tau)\) is jointly Gauss of radii
\((b,1,\ldots,1)\) over \(K\) by the invertible Laurent change of
exponents. Write \(s'=u\tau\).

Put \(A=|\nu|/b<1\). For \(h\in R\) write
\(\Psi(h)=\sum c_I S^I\). By Lemma~\ref{gl:gausseval},
\[
                 |Q_0h|=\max_I |c_I|A^{|I|}.
\]
For some \(h\ne0\) a positive degree occurs in this maximum.
Otherwise for all \(h\) and all \(|a|\le1\),
\[
             |\Psi(h)(\nu a)-\Psi_0(h)|
                 \le b|\Psi_0(h)|=b|h|.
\]
Together with closeness at zero this contradicts the hypothesis.
In particular failure of uniform closeness on \(K\) for an
embedding suffices for the hypothesis, by the fraction estimate.

Choose one such \(h\). All maximizing terms have the same degree
\(m>0\), since nonzero coefficients in \(\widehat K\) have norms
in \(|K^\times|\) and \(b\) is independent. Choose a maximizing
index \(I_0\). Put \(\gamma=c_{I_0}\nu^m\), and let
\(H(Z)=\sum_I(c_I/c_{I_0})Z^I\) over the maximizing indices only.
It has integral coefficients and nonzero homogeneous reduction
of degree \(m\). Discarding the remaining terms gives
\[
             |u^m Q_0(h)/\gamma-H(s')|<1 .
\]
The denominator here need not belong to the new field. Choose
\(N>0\) and integral \(\alpha\) with
\(|\gamma|^N=|x^\alpha|\), using the old rational basis.
Now
\[
       z=\frac{(u^m Q_0(h))^N}{Q_0(x^\alpha)}\in F,\qquad
       \widetilde z=
       \widetilde{\gamma^N/x^\alpha}\,
                   \widetilde H(\widetilde{s'})^N .
\]
Indeed \(Q_0(x^\alpha)/x^\alpha\) has residue one even for
negative exponents. The last expression is transcendental over
\(\widetilde K\), since the entries of \(\widetilde{s'}\)
are independent there and distinct powers have distinct degrees.
The \(Q_0(W)\) and \(Q_0(k)\) retain their residues, giving
the asserted residue inequality.

Every value of \(Q_0(K)\) lies in \(|K^\times|b^{\mathbb Z}\)
by the maximum formula and passage to fractions. The same is true
after adjoining \(u\) by the Gauss formula. Conversely
\(Q_0(x_i),u\) exhibit \(r+1\) independent values. The new
transcendence degree follows from injectivity and the independent
Gauss variable, and Proposition~\ref{gl:pushthick} gives thickness.
Subtracting the two ranks proves the decrease.
\end{proof}

\clearpage
\begin{corollary}[The valuation supplied by the tower]\ResultNode{The valuation supplied by the tower}\label{gl:allpush}
In the ambient field of Proposition~\ref{gl:pushpoint},
let \(K\) be a small thick function field over a trivially
valued \(F\)-finite field \(k\) of characteristic \(p>0\).
Take four successive valuation charts as in \S\ref{fr:sc},
each dominating the preceding one, the first with centre
of finite type over \(k\). Use the fourth chart map and
scale of Proposition~\ref{gl:pushpoint}. Suppose that
\begin{enumerate}
\item for every chart monomial \(h\in R_3\) its output
is \(h\) times a presented output of residue one,
\item for every \(\sigma\) with \(|\sigma_i|\le1\) there is
\(\theta_\sigma<1\) with
\(|D(\sigma)c-c|\le\theta_\sigma\) for all \(c\in k\),
\item \(\Theta(\iota_K,0)\) is uniformly relatively close
to inclusion, but for some bounded parameter the corresponding
field map has no such bound below one.
\end{enumerate}
For any auxiliary small field and tuple as there, the same
embedding \(Q\) has the transport property of
Corollary~\ref{gl:pointtransport} and all the conclusions of
Theorem~\ref{gl:pushdrop}. It preserves the norms of the
monomials of \(R_3\), takes small elements there to small
elements and satisfies
\[
              \sup_{h\in R_3}|Q(h)-h|<1 .
\]
Its image is a small valued function field over \(Q(k)\)
of the same rational rank as \(K(u)\). This holds for
every choice with the stated Gauss and evaluation properties.
The existence assertion applies in particular in the Hahn
field of \S\ref{fr:hahn}.
\end{corollary}
\begin{proof}
The ground passes through the three dominations by
Corollary~\ref{mx:grounded}, whose proof uses only the
chart coordinates and denominators. Write \(R_3=B_v\)
over \(k\). Apply Proposition~\ref{gl:pushpoint}, using
Proposition~\ref{fr:gaussweights} in the Hahn case.
The restricted expansions give a homomorphism \(\Psi\)
into \(\widehat K\langle S\rangle\). Indeed evaluate the
putative identities at one unit Gauss tuple and apply
Lemma~\ref{gl:gausseval} to their differences.
For an output of constant residue, subtraction of that
constant has Gauss norm strictly below one, since every
coefficient is small and the coefficients tend to zero.
This applies separately to \(h\) with its prescribed residue
and to the multiplier of each monomial. Hence both absolute
and relative tests hold where claimed.

For uniformity, any two bounded maps on \(B_v\), the first
centred, differing pointwise by less than one, satisfy the
same upper bound on \(B_v\) as on \(k\) and a finite system
of algebra generators together. Telescope products, then
subtract fractions, since both maps take the denominators
to units. Apply this with inclusion and \(Q\). Thus \(Q(B[u])\)
is a bounded affine model of the image over \(Q(k)\), whose
Frobenius degree is unchanged. Adjoining one element preserves
smallness, and \(u\) has norm strictly between zero and one.

For \(x\) take the monomial coordinates of the third chart.
For \(W\) lift a transcendence basis of its residue field
over \(k\). The valuation residue field is algebraic over
this chart residue field. The two tests on \(\Theta\)
apply by the scaled evaluation formula, the second by
the fraction argument of Theorem~\ref{gl:pushdrop}.
Thus the theorem applies with \(\nu=\nu_4\). The initial
field \(K(u)\) gains one rational rank by the Gauss rule
and independence of the radius. Both coranks are actual
nonnegative integers. Indeed independent values together
with independent residues give algebraically independent
elements by grouping in the first variables and comparing
leading terms. This bounds both ranks and their sum by
the finite transcendence degree, so that the two maxima
are attained and subtraction loses nothing.
\end{proof}

\paragraph{Where the hypotheses enter.}
For the identity on \(\mathbf F_p(t)(u)\) with \(u\) Gauss
of independent radius over the \(t\)-adic field,
the rational rank rises by one and no new residue occurs.
Indeed in a fraction of norm one the two leading \(u\)-degrees
must agree. The corank stays zero. At radius \(|t|\) the
terms of \(t+S\) tie in different degrees and no independent
value is gained. An ordinary evaluation can also kill \(1-S\)
at \(S=1\), despite its unit constant.

The uniformity conditions have separate content. Over
\(\mathbf F_p(z)((t))\), coefficient Frobenius fixing \(t\)
is isometric with relative bound one, but its image omits
\(z\) by the order at \(z=0\). In a Hahn field let \(z_n\)
be independent residue variables. On the algebra they generate
over \(\mathbf F_p\) send \(z_n\) to \(z_n+T^{1/n}\).
Every nonzero polynomial has the same nonzero residue before
and after substitution. The two maps are pointwise close on
the centre localization, while the errors on the generators
tend to one.
\clearpage
\sectionbreakifneeded
\section{An invariant push for a word of a frame}\label{fr:invariant}

The preceding translation can be used even when it need not
commute with the old frame. We will prove that the pushed
valuation itself is invariant in corank one. In higher corank
we obtain an invariant valuation of strictly smaller corank
by taking the whole orbit. We distinguish these assertions
because returning a chart requires control of the intermediate
centres.

Let \(B\) be the centre of a nontrivial thick valuation \(\eta\)
on the link of a frame, with no unit family radius, and suppose it is fixed
by a word \(Q\) of the frame in the sense of \S\ref{eq:orbit}.
Write \(K=\operatorname{Frac} B\). We include coordinate tori
in a basis of the occurring weights. They are equivalent to the
torus for the coefficient-ideal operation, by weight projection.
Use any regular coordinate system \(S\) at \(\eta\) and any
coordinate translation \(\tau\) on it whose endpoint \(r\) is
nontight and below its cap. We will also explain how to supply
such a system under the local hypothesis of
Problem~\ref{fr:scproblem}.

\begin{theorem}[Saturating by the frame]\ResultNode{Saturating by the frame}\label{fr:saturate}
Use Proposition~\ref{fr:raise}, writing \(\xi\) for its pushed
valuation at a sufficiently close independent scale \(t>r\).
Then \(\xi\) is centred on \(B\), and the formula
\[
           |h|_\omega=\max_I |[U^I]Q(h)|_\xi\qquad(h\in B)
\]
gives a thick valuation of strictly smaller corank than \(\eta\),
fixed by the word. One can keep the \(\eta\)-norms of any given
finite list in \(K\) at both \(\xi,\omega\), and keep the centres on
any finite list of centred affine local models. In corank one
one has \(\xi=\omega\), so the push by \(\tau\) alone is fixed by
every original member.
\end{theorem}

\begin{proof}
First, fixing a finite list of norms suffices for the assertion
about centres. Include affine generators over \(k\) and nonzero
generators of the centre prime. Boundedness and inclusion of
the prime follow. A unit denominator in such a localization
must also retain norm one. For \(\xi\), write the affine
generators as fractions on \(S\), with a common denominator.
Choose \(t\) so numerator and denominator have strictly dominant
constant terms in the scaled expansions. Every ground coefficient
moves by at most \(t<1\). Thus all residues on this affine algebra
are unchanged in the completed Gauss extension used for \(\xi\).
Apply this in particular to \(B\).

For \(h\in B\), choose finitely many coefficients generating
the coefficient ideal of \(Q(h)\) in \(B\). Its \(\eta\)-norm
is \(|h|_\eta\). Prescribing their nonzero norms under \(\xi\)
therefore forces \(|h|_\omega=|h|_\eta\). Apply this to numerators
and denominators of all the desired tests, including the
generators and prime generators just indicated. The choice
depends only on the original ring and word, before \(t\).
By \S\ref{eq:orbit} the maximum is multiplicative, bounded on
\(B\) and invariant. To verify the centre condition for a second
affine algebra, express its generators with common denominator
\(d\in B\) and include \(d\) among the tests. Every element \(f\)
of this algebra can be cleared into \(B\) by a power of \(d\).
Thus
\[
                        |f|_\omega\ge |f|_\xi
\]
by the constant coefficient and the equality on \(d\).
All its unit denominators stay units. This proves the claims
about centres, including that of \(\omega\) on \(B\).
There is no requirement that \(B\) be contained in \(S\).

Include independent values spanning the original group rationally
and representatives of a residue transcendence basis in the
finite tests. Their residues are independent for \(\omega\)
as well, by the last inequality on the algebra generated by
those representatives. The value group of \(\omega\) is contained
in \(|K^\times|_\eta t^{\mathbb Z}\), since the maxima on \(B\)
are attained. We verify it gains the additional rank. If all
values of \(\omega\) on \(B\) belonged to the divisible hull of
the old group, every maximizing nonzero coefficient \(h_I\) would
have its \(\xi\)-norm in that hull. Write \(h_I=a_I/d_I\) in
\(S\). Independence of \(t\) implies the two dominant degrees
coincide, which alone would not imply the original norm equality.
Instead write \(B\) using its fixed affine generators over \(k\)
as above. For every element of this affine algebra the denominator
is a power of the common denominator in \(S\), of dominant degree
zero. Denominators for localization have norm one and unchanged
residues, hence dominant degree zero as fractions as well.
Thus any \(h_I\in B\) with \(\xi\)-norm in the old divisible
hull has exactly its old norm. It follows that
\(|h|_\omega\le |h|_\eta\) on \(B\), whereas
\(|h|_\omega\ge |h|_\xi\ge |h|_\eta\) there by the same choice
of denominators. Equality on \(B\) contradicts the increase in
rank of \(\xi\). This proves the strict corank decrease.

Here is the thickness calculation for the word with variables
of radius one. In the fraction field of the ring of bounded
series over \((K,\xi)\) use the coefficient supremum norm.
It is multiplicative by taking the limit of the multiplicative
Gauss norms at radii below one. The map \(Q\) sends \(B\) to
this ring and embeds \((K,\omega)\) isometrically in the fraction
field. Choose a field \(p\)-basis \(w\) in \(B\). Its dual
derivations \(\partial_i\) are bounded for \(\xi\) and therefore
also on bounded series coefficientwise and on their fraction
field by the quotient rule. The matrix
\(J=(\partial_i Q(w_j))\) has determinant with constant term one,
so is invertible over that field. For \(f\in K\) the chain rule
gives
\[
            (\partial_i Q(f))_i=J\,(Q(\partial_j f))_j .
\]
This identity follows on a basis over \(p\)-th powers. Applying
\(J^{-1}\) gives a uniform bound on all the derivatives for
\(\omega\), as required by Proposition~\ref{eq:thick}.

In corank one both new valuations are Abhyankar. Their residue
transcendence degree is exactly the old one and their rational
value spans agree. Choose the residue representatives \(w_l'\)
above written as fractions in \(B\), and ensure both numerator
and denominator retain their original norms at both points.
Let \(\pi_0\) be the local boundary generator, also included
among the tests. It is small in the situation considered here,
which is on the link. At \(\omega\) choose an Abhyankar chart
with monomial denominators over \(B\) adapting \(\pi_0\) and
the numerators and denominators just chosen. Require preservation
by the word. This is exactly the empty-axis case of the proof
of Theorem~\ref{fr:vc}, using Theorem~\ref{fr:sczero} directly.
No auxiliary variables are required for that theorem when
the axis list is empty. No hypothesis of local monomialization
at other embeddings occurs in the Abhyankar proof.

By Lemma~\ref{gl:realize} this ring is realized on one stable
normalized blowup. The centre of \(\omega\) on it is a
generalization of the centre of \(\xi\). Indeed the coefficient
maximum for \(Q\) computed on the local ring at the latter
centre agrees on \(B\) with \(\omega\), hence agrees on \(K\).
As in Lemma~\ref{fr:transfer}, the centre of \(\xi\) has strict
crossings with exactly the same branches, up to units, of
unchanged values. Each chosen numerator and denominator is
therefore a monomial there too. Divide by the prescribed branch
powers. This gives a regular function by factoriality, and its
\(\xi\)-norm is one by the norm tests. The ratios \(w_l'\)
are consequently units there, since their value is one and
the branch values are independent. Their residues at \(\xi\)
are algebraically independent. Thus the two centres have
the same residue transcendence degree and coincide by the
dimension formula. Finally a chart without ordinary parameters
determines a centred valuation from its independent parameter
values, by the finite expansion in Lemma~\ref{fr:capture}.
This proves \(\xi=\omega\).
\end{proof}

\begin{corollary}[A single further translation]\ResultNode{A single further translation}\label{fr:singlemore}
In corank one, let \(\alpha\) be a coordinate translation at
any centred regular system \(S'\), preserving \(\eta\) at
\(0<s<1\). For \(t\) sufficiently close to \(r\) as in the theorem,
\(\alpha\) preserves \(\xi\) at the same \(s\).
\end{corollary}
\begin{proof}
Adjoin a Gauss variable \(z\) of value \(s\), replacing \(S,S'\)
by the centred localizations after adjoining \(z\); extend
both translations fixing \(z\). The first push on the enlarged
field gives precisely the Gauss extension of \(\xi\), by exchanging
maxima as in \S\ref{fr:raise}. Exclude the divisible hull of
the enlarged value group when choosing \(t\).
Use the preceding proof with \(B=S'[z]_{(v)}\), \(Q=\alpha(zU)\)
and boundary \(z\). The maximum is \(Q\)-invariant by the
one group law with coefficient zero or \(z\). The proof that
the two centres coincide needs no global frame in this case.
At the Abhyankar orbit valuation use Proposition~\ref{fr:scales}
with scale \(z\) and cap \(s\), valid since the scaled map
is now bounded there. Adapt \(z\) and the residue tests.
Realize the chart by the single ideal \(B\cap b C_1\) as
in Lemma~\ref{fr:harbour}, using only \(Q\) and \(z\).
The generalization, crossing descent and residue comparison
of Theorem~\ref{fr:saturate} apply verbatim. Thus the scaled
action fixes the Gauss extension of \(\xi\), proving the claim
by restriction.
\end{proof}

\subsection{A uniform commutator estimate survives a push}

Here is a finite test for transporting an estimate on the entire
field. This step matters even when both actions have very small
displacement on every prescribed finite list. Those bounds alone
need not imply a common strict bound on the whole field.

\begin{lemma}[Strict compositions]\ResultNode{Strict compositions}\label{fr:strictwords}
Take finitely many coordinate translations \(\beta_i\), possibly
in different centred regular coordinate systems. Assume that at
their respective scales \(0<s_i<1\) every positive coefficient
inequality is strict on each nonzero field element. For a fixed
finite word, use distinct variables in its successive applications.
On each element of \(K\) its series is restricted on a slightly
larger polydisc and its positive terms on the given polydisc
have maximum strictly smaller than the norm of that element
when it is nonzero. The enlargement can be chosen simultaneously
for finitely many elements.
\end{lemma}
\begin{proof}
Induct on word length, adjoining the innermost letter \(\beta\)
to the word \(W\). Keep the additional bound that on \(k\)
the already constructed word has coefficient norm at most one
on a common slightly larger polydisc. It therefore has the same
bound on any one prescribed centred local ring \(D\) of an
affine model, after shrinking the enlargement. Indeed take a
finite set of affine generators. The prescribed control on this
set bounds the affine algebra by one. For every denominator of
norm one the positive terms are individually strict, and they
tend to zero on a common intermediate polydisc because the
weighted coefficients on the larger one are at most one.
At that intermediate radius one needs strict dominance for
\emph{all} such denominators. This follows by writing each
as a polynomial in the generators, since on the given polydisc
the positive terms on the generators have a common strict bound
and so do those on \(k\). The latter bound, also kept in the
induction, starts at zero. There is a single enlargement retaining
a strict bound for the positive terms on \(k\), by interpolating
with the larger bound one. Thus all these inversions are allowed.

Use for \(D\) the coordinate ring of \(\beta\). In
\(W(\beta(f))\), \(f\in D\), each coefficient in the new variable
has old norm at most one on that enlarged polydisc. Hence on
a slightly smaller enlargement all its coefficients are restricted,
and multiplying by the new weights gives geometric decay even
at a scale a little above \(s_\beta\). At the original scales
the coefficients of positive new degree have norms at most
\(|\beta_n(f)|s_\beta^n\), strictly below \(|f|\) for
\(f\ne0\). The old positive terms in degree zero have the
asserted bound by induction. Division extends both assertions
to fractions, shrinking the enlargement for an individual
denominator. On \(k\subset D\) the new positive degrees are
bounded uniformly by \(s_\beta\) at the original scales and
by one at the enlarged scales. This supplies the two additional
bounds for the induction.
\end{proof}

\begin{lemma}[Persistence of a basis estimate]\ResultNode{Persistence of a basis estimate}\label{fr:nearbase}
For every \(0<D<1\) there is a vector space basis \(b_i\)
of \(K/K^p\) such that, for the pushed valuation \(\xi\) of
Proposition~\ref{fr:raise} with \(t>r\) sufficiently close,
\[
         \left|\sum_i b_i f_i^p\right|_\xi
            \ \ge\ D\max_i |b_i f_i^p|_\xi .
\]
The choice of basis precedes \(t\).
\end{lemma}
\begin{proof}
Put \(m=[K:K^p]\). Choose \(d<1\) with \(d^{mp}>D\).
Take a basis with estimate \(d\) for \(\eta\) by the determinant
argument of Theorem~\ref{fr:start}. In the completion \(H\) of
\(K(X)\) at the \(\eta\)-Gauss radius \(t\), the \(mp\)
vectors \(b_iX^j\), \(0\le j<p\), have the same estimate over
\(H^p\). This follows by grouping polynomial degrees modulo
\(p\), clearing denominators and taking limits. They form a
basis by density and closedness of their finite span.

Replace the vectors by \(\tau(b_i)X^j\). Their individual norms
are unchanged for the chosen \(t\), by strict dominance on this
finite set. The matrix of the replacement, with columns the new
vectors in the old basis, has determinant of norm at least one.
Indeed its entries are series in \(X^p\) with coefficients in
\(K^p\), obtained by the old basis expansion coefficientwise.
They converge in \(H\) by the estimate \(d\) and the individual
overconvergence of Lemma~\ref{fr:strictwords}. Since the old
degrees \(j\) run only from zero through \(p-1\), there are no
negative powers. At \(X^p=0\) the matrix is triangular in blocks
ordered by \(j\), with identity diagonal blocks. Hence the Gauss
norm of the determinant is at least one.

Writing \(w_h\) for the norm of the \(h\)-th old vector,
the \((h,l)\)-entry has norm at most \(d^{-1}w_l/w_h\).
The cofactor formula bounds the same entry of the inverse by
\(d^{-(mp-1)}w_l/w_h\). Thus the new basis has estimate
\(d^{mp}\). Apply it to the sublist \(j=0\), with coefficients
\(\tau(f_i)^p\) where the evaluation on fractions is the field
embedding giving \(\xi\). This proves the estimate.
\end{proof}

\begin{proposition}[Transport of uniform nearness]\ResultNode{Transport of uniform nearness}\label{fr:near}
Assume \(\alpha,\tau\) have strict positive terms for \(\eta\)
at \(s,r\), as in Lemma~\ref{fr:strictwords}, and that
\[
       \|(\tau_X\alpha_Y-\alpha_Y\tau_X)(f)\|_{\eta;r,s}
                              \le c|f|_\eta\qquad(c<1)
\]
for all \(f\in K\). Take \(\xi\) as above and \(s'\) tending
to \(s\) as \(t\downarrow r\), with \(\alpha\) bounded for
\(\xi\) at \(s'\). Then for \(t\) sufficiently close the same
estimate holds for \(\xi;t,s'\) with some constant \(c'<1\)
independent of \(t\).
\end{proposition}
\begin{proof}
Choose \(c<c'<1\), then \(D<1\) with
\(c<Dc'\) and \((c')^{p-1}<D\). Take the basis of
Lemma~\ref{fr:nearbase}. For each \(b_i\), apply \(\tau_Z\)
coefficientwise to the difference in the hypothesis. On the
original polydisc of radii \(r,r,s\) this has norm at most
\(c|b_i|_\eta\) by the coefficient bound for \(\tau\).
By Lemma~\ref{fr:strictwords} both triple series converge on
a slightly larger polydisc. Their difference thus has norm
at most \(Dc'|b_i|_\eta\) at \(t,t,s'\) for all sufficiently
close choices, by continuity of the coefficient maximum.
On the \(Z\)-coefficients this computes exactly the pushed norm.
Indeed the formal images of the individual coefficients converge
there and agree with the embedding by multiplication with a
nonzero denominator from \(S\). Also \(|b_i|_\eta=|b_i|_\xi\).

Both composite homomorphisms \(U,V\) have the coefficient
bounds for \(\xi;t,s'\). For \(f=\sum b_i f_i^p\), expand
\[
          U(f)-V(f)=\sum_i
           \big((U-V)(b_i)U(f_i)^p
                       +V(b_i)((U-V)(f_i))^p\big).
\]
Induct on positive total degree, the constant term vanishing.
A term in the second part uses only a lower degree in the
difference on \(f_i\). The two weighted bounds are therefore
\(Dc'|b_i f_i^p|_\xi\) and \((c')^p|b_i f_i^p|_\xi\).
The asserted estimate follows from Lemma~\ref{fr:nearbase}.
\end{proof}

\subsection{Obtaining the initial chart}

\begin{lemma}[Tori and monomialization]\ResultNode{Tori and monomialization}\label{fr:torusLM}
A coordinate torus family on every variable of
\(K=K_0(\chi)\), as in Problem~\ref{fr:scproblem}, forces
the weighted Gauss rule for \(\chi\) over \(K_0\).
Local monomialization with adaptation and monomial denominators
passes to every such extension. In positive corank the value
group of a thick field here is dense in \(\mathbb R_{>0}\).
\end{lemma}
\begin{proof}
For one variable the isometry takes \(P(\chi_i)\) to
\(P(\chi_i(1+a_j))\) with coefficients in the field of the other
variables. Translation by one in the polynomial variable preserves
the coefficient maximum since it and its inverse are contractions.
The Gauss rule for \(a_j\) gives the desired equality. Apply it
to successive variables. Clearing denominators gives the same
assertion over each earlier intermediate field.

It suffices to append one Gauss variable \(z\), inverted to be
bounded if necessary. Start with an affine model \(A\) below.
First solve the problem over \(A[z]\). For any other model
\(B\) above, include in the requests the nonzero generators of
\(B\) and nonzero denominators in \(B\) for the generators of
\(A[z]\). Adaptation gives \(B\) inside the new chart. Powers
of the product of these denominators clear each pair from
\(A[z]\) into \(B\), preserving monomial denominators.

Write the requested functions as polynomial quotients over the
base field, and choose a valuation chart \(R\) of that field
adapting all nonzero coefficients with monomial denominators
over \(A\). In the exponent lattice on \(x,z\) use additive
weight \(-\log|\cdot|\). Split off its kernel, saturated and of
rank at most one. In any free quotient with injective weight,
one can choose a positive basis making a finite list of positive
vectors strictly positive in all coordinates. Indeed sign-adjust
an initial basis, then apply the cone construction in
Lemma~\ref{gl:adapt} and lift the new basis through the splitting.
This argument works for a kernel of any rank. At quotient rank zero
the positive list must be empty.

For each polynomial choose a term of maximal norm. Include the
positive vectors among the coordinate vectors of \(x,z\), differences
of term exponents from the chosen exponent, and numerator minus
denominator chosen exponents for each request. These last
differences measure the actual norms by Gauss. Write \(Z\) for
the new positive monomials and \(\zeta\) for the kernel monomial
if present. Its exponent on \(z\) is nonzero, so its residue is
transcendental even over the entire old valuation residue field,
by the distinct exponents and Gauss. Localize \(R[Z,\zeta]\)
at the centre, omitting \(\zeta\) if absent. The old coordinates
\(x,z\) belong to this ring, and its maximal ideal is generated
by \(Z,y\), since a polynomial in \(\zeta\) reduces to zero only
if all coefficients do. Its residue field is the old chart
residue field with \(\bar\zeta\) adjoined when present. The
dimension and basis calculation in Lemma~\ref{fr:finite}, and
the Gauss residue computation following Proposition~\ref{fr:raise},
give a valuation chart. Dividing each polynomial by its chosen
term leaves a unit, by the weight inequalities and Gauss.
Indeed, in the kernel case write \(\zeta=x^\alpha z^m\) with
\(m>0\), changing its sign in the lattice if necessary. Every
norm-one monomial \(b z^n\), \(b\) in the base field, satisfies
\[
          (b z^n)^m=(b^m x^{-n\alpha})\zeta^n .
\]
The factor in parentheses has norm one. Thus the full residue
field is algebraic over the old one with \(\bar\zeta\) adjoined,
by normalizing numerators and denominators by largest terms.
The exponent \(m\) need not be prime to the characteristic.
Over a perfect ground the residue basis of the \emph{chart}
remains separating after this rational extension. Clearing
denominators in the separable minimal polynomial of a residue
gives the corresponding polynomial with unit derivative.
With independent value there is no new residue. In both cases
every requested ratio of norm below one contains all the \(Z\)
as factors, and every ratio of norm one is a unit.

For denominators, localize
\(A[z]\) at its elements monomial on this chart. This localization
contains \(R\) by the old denominator property. It is closed
under inversion of its own elements monomial on the new chart,
by clearing a denominator. Hence it contains the Laurent
generators and all needed unit inverses. This proves the claim.

Finally a nondense nontrivial subgroup of the reals in additive
notation is cyclic, since otherwise the infimum of its positive
elements is zero by subtraction and multiples approximate every
real. The discrete case after Theorem~\ref{eq:zero} has corank
zero for a thick field. The trivial case has corank zero too.
\end{proof}

\subsection{Returning all the axes}

The preceding transport estimate provides a sufficient condition
for simultaneous descent. At corank one there is a second way
to compare the two maps. It is enough to commute on the graded
field at the Abhyankar point. The geometric argument in
\ref{gl:commute} gives precisely this conclusion.

\begin{theorem}[All prescribed axes in corank one]\ResultNode{All prescribed axes in corank one}\label{fr:criterion}
Consider the instance of Theorem~\ref{fr:vc} arising at the
word valuation in Lemma~\ref{gl:carry}. Suppose the valuation
has corank one and local monomialization holds for its invariant
field at this valuation. Then the conclusion of Theorem~\ref{fr:vc}
holds for arbitrary finite lists of the indicated regular
coordinate systems and axes.
\end{theorem}
\begin{proof}
Use Lemma~\ref{fr:torusLM} and the identification of the
invariant field and coordinate tori in Lemma~\ref{gl:carry}.
Choose \(S\) with monomial denominators over each of the
original frame centre \(B\), the given affine model \(A\)
and the centred rings \(S_i\) of the requested translations.
This is the finite join and denominator argument in
Proposition~\ref{fr:scales}. Adapt the original requests.
For each tight endpoint strictly below cap include also one
witnessing element \(f_i\) in these requests, making it monomial.
There is exactly one ordinary parameter by the dimension formula.
Choose \(\tau\) as in Theorem~\ref{fr:start}, giving it a cap
above the norm of that parameter.

Push to \(\xi\) by Theorem~\ref{fr:saturate}. By
Corollary~\ref{fr:singlemore}, all old endpoints \(s_i\)
are admissible at \(\xi\), after choosing \(t\) sufficiently close
and avoiding finitely many additional rational spans. The new
endpoints \(s_i'\) tend to \(s_i\) by Lemma~\ref{fr:tight},
whose finite tests hold eventually for every fixed enlargement.
A tight endpoint stays unchanged by the equality test, and a
capped endpoint stays capped. Choose the push close enough to
have \(s_i'<\gamma s_i\) for all \(i\).
The centres on \(S_i\) are unchanged by the finite tests.

Take \(u\) at scale \(t\), and \(v_i\) at scales \(s_i'\),
as independent Gauss variables at both valuations. As in
Lemma~\ref{fr:harbour} the rational ranks now agree. At the
Abhyankar valuation over \(\xi\), obtain a valuation chart
\(C_1\) with monomial denominators over
\(D=S[u,v]_{(\xi)}\). Adapt all the variables and the old
boundary coordinates of \(S\). Require preservation by
\(q=\tau(uX)\) and \(q_i=\alpha_i(v_i Y)\), using
Proposition~\ref{fr:scales} with cap \(t\) on \(\tau\).
There are unit witnesses for the axes below cap. Here the
coefficient rings for these actions can be taken to be the
centred localizations of \(S[u,v]\) and \(S_i[u,v]\).

Require at the same time preservation by the frame word
extended fixing the variables and by the variable tori. Indeed
all preserve the new valuation. Use
the finite isometry list in Proposition~\ref{fr:scales} and the
carrier proof of Theorem~\ref{fr:vc}, choosing the model as
the join and making the same finite requests for carrier
denominators. No further extension is needed. The denominators
over \(D\) work since the centres of \(\eta,\xi\) agree on \(D\).

Apply Lemma~\ref{fr:harbour} over \(D\) with just \(q\) and
the variable tori. In the resulting ring \(C\) at \(\eta\)
every old branch of \(S\) is still monomial, because its
norm was unchanged by the push and its branch orders agree
on localizing. The same holds for all the added variables.
Adaptation of the original requests follows as they were
already adapted in \(S\), and the old small branch coordinates
are adapted in \(C\). More explicitly each such coordinate
is divisible by every new branch and each old unit stays a
unit. Monomial denominators over \(A[u,v]\) follow by composing
denominators over \(D\) with those over \(A\). A norm-one
denominator of the intermediate localization is cleared before
the finite coefficient list, as in Proposition~\ref{fr:scales}.

For the actions other than \(q\) we need a further argument,
since they may not preserve \(D\). We have inside \(L=K(u,v)\)
\[
                    C=C_1\cap C[1/u].
\]
Indeed every height-one prime of \(C\) over \(u\) lies under
the prime giving \(C_1\), and normality gives the intersection.
For a word member or a scaled requested axis, coefficients on
\(S\) lie in \(C[1/u]\). Write its element as a fraction over
the corresponding \(B\) or \(S_i\) with monomial denominator
on \(S\), now invertible in \(C[1/u]\). The action preserves
the coefficient ring with the variables adjoined, and division
of series works since that denominator is the constant term.
This proves the assertion on \(D\) as well, because its additional
denominators are units in \(C\). Finally every element of \(C\)
has a monomial denominator over \(D\), also invertible after
inverting \(u\). Thus its coefficients belong to \(C[1/u]\)
and to \(C_1\). The intersection proves preservation of \(C\).
All the actions fix \(u\) or multiply it by a unit series, so
the height-one branch argument gives the required unit ratios.

For the tight old endpoints use the old witnesses \(f_i\),
still monomials in \(C\), and the normalized series test of
\S\ref{fr:push}. For a nontight endpoint strictly below cap,
assume \(s_i'\) also lies below cap. We apply \ref{gl:commute}
to the two scaled maps \(q,q_i\). Here are the required finite
controls, all imposed when choosing \(t\). Choose affine generators
of a bounded \(k\)-model of \(K\) and choose old independent
value and residue lifts. For every nonzero element \(f\) of this
finite list the positive terms of \(\tau\) at \(t\) and
\(\alpha_i\) at \(s_i'\) are strictly smaller than
\(|f|_\xi=|f|_\eta\) for the pushed coefficient norms. Indeed
apply Lemma~\ref{fr:strictwords} to the double compositions
with outer letter \(\tau\), enlarging the two strict scales
slightly. The \(\xi\)-norms are computed by this outer letter
as in Proposition~\ref{fr:near}. Thus each series is restricted
on a slightly larger disc at \(\xi\). On \(k\) the same holds
uniformly with bound one. Hence every element of the affine
model has polynomial initial transform. Both maps preserve
\(\xi\) at the stated scales and fix the additional variables.
The initial forms of those variables are independent by Gauss,
so adjoining them introduces no new relative transcendence
degree over the fixed data. The remaining transcendence degree
is one, since \(\xi\) is Abhyankar and the original corank
was one.

By Theorem~\ref{gl:commute} the two compositions have equal
graded actions on \(K\). This comparison persists on \(L\)
for the scaled actions. Indeed the scales \(u,v_i\) are fixed
by both maps. On a polynomial over \(K\) in the new variables
each coefficient of the difference is strictly smaller than
the weighted maximum of the input terms, by applying the bound
term by term. This maximum is exactly its \(\xi\)-norm. On
fractions, divide each image series by its own constant term.
The resulting series have coefficients of norm at most one,
constant term one, and equal reductions for the two words on
each polynomial. Formal division preserves these equalities.
Thus on every nonzero element of \(L\) each coefficient of the
difference is strictly smaller than its \(\xi\)-norm.
On \(C\) the two maps therefore agree on
reduction at the original point, as \(|h|_\eta\le |h|_\xi\)
for \(h\in C\). For a branch \(x\) their difference divided
by \(x\) again reduces to zero, by the relative bound and
integrality of both normalized images. These are exactly the
two uses of commutation in the witness argument at the end of
Lemma~\ref{fr:harbour}. That argument therefore returns every
required witness. The bounds on the scales hold by construction.
The whole proof used only the Gauss rule, so it gives a chart
for every Gauss extension with the stated radii.
\end{proof}

\subsection{Two finite tests for an inductive push}

Here we work with unrestricted corank. There are two distinct
difficulties in repeating the push. For an old family one wants
an inequality on the \emph{new} valuation, uniformly over an
entire field. For a scaled translation the induction might return
a chart at a scale slightly \emph{above} its endpoint for the
new valuation. Its series need not even be bounded there on
the field. We give two tests with different quantifiers to
address these difficulties. They concern a proposed direction
of motion. They do not give the direction.

Continue to use \(X\) for the first translation \(\tau\) with
strict endpoint \(r\) from Proposition~\ref{fr:raise}. Write
\(\beta_Y\colon K\to K[[Y]]\) for a homomorphism with identity
constant term preserving a centred local ring \(B\) of an
affine model over \(k\). The variable \(Y\) may be a tuple.
Assume the coefficient bound
\(\|\beta(f)\|_{\eta;s}\le |f|_\eta\) for \(f\in K\), \(0<s\le1\).
One may take \(s=1\) even if the series are only bounded at
this radius. Let \(h\in K[[Y]]\) have constant term one and
\(\|h\|_{\eta;s}\le1\).

\begin{proposition}[A sufficient condition for preservation after pushing]\ResultNode{A sufficient condition for preservation after pushing}
\label{fr:normalize}
Suppose for some \(c<1\), on all of \(K\),
\[
 \left\|\tau_X\beta_Y(f)
       -\sum_{i\ge0}\beta_Y(\tau_i(f))h(Y)^i X^i
                \right\|_{\eta;r,s}\le c |f|_\eta .
\]
Then \(\beta\) preserves \(\xi_t\) at \(s\) for every sufficiently
close enlargement \(t>r\) of Proposition~\ref{fr:raise}.
\end{proposition}

The estimate is one of uniform nearness after a change in the
first parameter. The idea is to compare two series in \(Y\)
over the Gauss field of \(X\). One is bounded for the new norm
by construction. For the other a basis test survives enlargement
even if the \(Y\)-tails have no decay at their prescribed radius.

\begin{proof}
Fix \(c<c'<1\) and take \(D<1\) with \(c<Dc'\) and
\((c')^{p-1}<D\). In Lemma~\ref{fr:nearbase} choose the basis
\(b_l\) in \(B\). This is possible by clearing denominators
by \(p\)-th powers, which does not affect any basis estimate.
Let \(H_t\) be the completed Gauss field of \(X\) at \(t\)
over \((K,\eta)\), and \(P_t\colon(K,\xi_t)\to H_t\)
the field embedding used in Proposition~\ref{fr:raise}.
Define two homomorphisms into \(H_t[[Y]]\) by
\[
        U=P_t\circ\beta_Y,\qquad
        V(f)=\sum_i \beta_Y(\tau_i(f))h(Y)^i X^i
                    \quad(f\in S)
\]
where \(S\) is the coordinate ring for \(\tau\). The sum for
\(V\) converges in the \(s\)-weighted coefficient norm since
its terms are bounded by \(t^i\). The norm of \(V(f)\) is at
most \(|f|_{\xi_t}\), with equality at \(Y=0\).
Thus normalized inversion extends \(V\) to the field with
the same bound. Both constant terms in \(Y\) equal \(P_t\).

At some fixed \(t_0>r\), the map \(\tau_X\) sends \(B\) into
the restricted series of norm at most one at \(t_0\), with
constant reduction on \(B\). To see this, use finite affine
generators and the uniform control on the ground and unit
denominators of Lemma~\ref{fr:strictwords} for the single
letter. Thus \(U(b_l)\) has bounded coefficients in \(X,Y\)
at \(t_0,s\). Here we use \(\beta_J(b_l)\in B\) for every
coefficient. Shrink \(t_0\) so all \(\tau_X(b_l)\) converge
there as well. The formula for \(V\) on these elements then
agrees with the convergent sum by clearing a denominator over
\(S\). It also has bounded coefficients at \(t_0,s\).
In particular the tails in \(X\) are uniformly small on
a smaller disc, still of radius greater than \(r\).
The hypothesis at \(r,s\) gives, for \(t\) sufficiently close,
\[
          \|(U-V)(b_l)\|_{s}
                \le Dc' |b_l|_\eta = Dc' |b_l|_{\xi_t}.
\]
Indeed after removing the uniformly small \(X\)-tail there are
only finitely many powers of \(t\) in the supremum. For each
such power the entire weighted supremum over \(Y\) is a fixed
coefficient.

We prove \(\|(U-V)(f)\|_s\le c'|f|_{\xi_t}\) by induction
on total \(Y\)-degree for all \(f\) at once. Use
\(f=\sum b_l a_l^p\) and the expansion
\[
 (U-V)(f)=\sum_l\left(
 (U-V)(b_l)V(a_l)^p+U(b_l)((U-V)(a_l))^p\right).
\]
The first part costs at most \(Dc'|b_la_l^p|_{\xi_t}\) termwise.
For the second, \(U(b_l)\) already has bound \(|b_l|_{\xi_t}\)
by the basis test. The remaining factor costs at most
\((c')^p |a_l|_{\xi_t}^p\) in the relevant degrees, since the
constant difference vanishes. Apply Lemma~\ref{fr:nearbase}
to conclude. In particular the coefficients of \(U(f)\)
have the desired bound, precisely the preservation of \(\xi_t\)
by \(\beta\).
\end{proof}

\begin{lemma}[A logarithmic volume test]\ResultNode{A logarithmic volume test}\label{fr:vol}
Let \((K,\xi)\) be thick of finite absolute \(p\)-degree and
let \(0<D<1\). There is a finite tuple \(f_i\in K^\times\)
with the following property for \emph{all} finite Gauss
extensions \(L=K(v)\) of arbitrary positive radii. Let \(C_1\)
be a valuation chart of \(L\) making all \(f_i,v_j\) monomials.
Suppose \(F,G\colon L\to L[[Z]]\) are homomorphisms with
identity constant terms preserving \(C_1\) and multiplying
its branches by unit series. Use the coefficient supremum for
\(\xi\) at unit polyradius. If
\[
       \left\|\frac{F(a)-G(a)}a\right\| <D^2
           \qquad (a=f_i,\ v_j),
\]
then the two maps agree after reduction on \(C_1\) and on
the normalized images of its branches.
\end{lemma}

The test uses derivatives only to bound an inverse matrix.
A first-order estimate on the action itself at radius one
would lose the higher powers of Frobenius. Instead we choose
a smaller radius where the two maps differ by just enough
to make the linear comparison effective.

\begin{proof}
Relative to any fixed absolute differential basis of \(K\)
over the prime field, take \(M\) to be the supremum of the
absolute determinants of tuples of logarithmic differentials
\(da/a\), \(a\in K^\times\), of length the size of the basis.
This is positive and finite by boundedness of the dual
derivations. Choose \(f_i\) attaining more than \(DM\).
Append \(dv_j/v_j\) to the reference basis on \(L\).
The analogous supremum on \(L\) is still \(M\).
For a sum of distinct Laurent terms \(b_Iv^I\) its logarithmic
differential is a linear combination of \(db_I/b_I\) and
\(dv_j/v_j\) with bounded coefficients by Gauss. Differences
give the same assertion for quotients. Multilinearity proves
the upper bound, and appending \(dv_j/v_j\) to old tuples gives
the reverse one.

Use \(dx_i/x_i,dy_j,dW_l\) for the differential basis of
the chart. Its determinant has norm at most \(M\) in the
reference basis since every ordinary differential here is a
logarithmic one multiplied by a bounded element. The matrix
\(J\) expressing the logarithmic differentials of \(f_i,v_j\)
in this chart basis is therefore of determinant norm \(>D\).
Its entries belong to \(C_1\) by monomiality. More precisely
they are the linear coefficients in the normalized logarithmic
Taylor series \(\mathcal T(a)/a\) on the chart, which have
integral coefficients in all degrees by the branch and unit
formulas.

Form a tuple of series
\[
       H=\left(
       \frac{F(x_i)}{G(x_i)}-1,\
       F(y_j)-G(y_j),\
       F(W_l)-G(W_l)\right).
\]
They are integral with zero constants. Applying \(G\) to the
coefficients of \(\mathcal T\) and substituting \(H\) gives
\(F\), by equality on the absolute basis and uniqueness of
formal lifting over powers of Frobenius. In particular if all
coefficients of \(H\) reduce to zero then so do all required
differences, including the normalized branch differences.
Otherwise the unit-polyradius supremum of \(H\) is one.
Choose \(d<D\) so close that the hypothesis has right side
\(Dd\) in place of \(D^2\). There exists \(0<\rho<1\)
with \(\|H\|_\rho=d\), since the common-radius maximum is
continuous below one by uniform tail decay and tends to one.

In the expansion of the vector \(F(a)/G(a)-1\), the linear
part is \(G(J)H\) and the remaining terms have norm at most
\(d^2\) at \(\rho\). All entries of \(G(J)\) have norm at most
one there, while the determinant has norm \(>D\) by the
constant coefficient. The adjugate identity and multiplicativity
give \(\|G(J)H\|_\rho>Dd\). Thus the entire vector has norm
\(>Dd\), contradicting the hypothesis because each
\(G(a)/a\) is a unit series with integral inverse.
\end{proof}

\subsection{An induction for formal actions}

For the rest of this section it is useful to dispense with the
ambient automorphisms. The following assertion is about the maps
on the field itself. It suffices for the two frame applications
of Theorem~\ref{fr:vc}. We state a sufficient criterion on a
single direction for the induction to work.

\begin{question}[Formal chart assertion]\ResultNode{Formal chart assertion}\label{fr:fc}
Take a finitely generated field \(K/k\) over a trivially valued
\(F\)-finite ground, with a nontrivial thick valuation \(\eta\).
Give finitely many maps \(\beta_Y\) as before
Proposition~\ref{fr:normalize}, each at radius one, with its own
centred local model. Give \(A,\Psi,\alpha_i,\gamma\) as in
Problem~\ref{fr:scproblem}, permitting separate caps
\(d_i\in(0,1)\). Require the chart of that problem on a finite
weighted Gauss extension \(K(v)\), with the same denominator,
adaptation, scaled translation and witness conclusions. Require
also formal preservation, including branch ratios, by every
\(\beta_Y\) extended fixing \(v\), and every coordinate torus of
\(v\). No automorphisms of an ambient field are asked for.
\end{question}

The frame members preserve their respective centres by
Lemma~\ref{gl:carry}. Here the centres are the local rings at
the given valuation. Thus the formal requirements accept the
data of both applications. The converse passage from an
arbitrary automorphism of a sharp field to a formal map of a
local model is not assumed.

\begin{theorem}[Induction with a normalizing translation]\ResultNode{Induction with a normalizing translation}
\label{fr:successor}
The formal chart assertion holds in corank zero. At positive
corank assume that it holds in smaller corank and that local
monomialization holds at \(\eta\). Write \(s_i\) for the old
endpoints. It suffices that there be a valuation chart \(S\)
and a coordinate translation \(\tau\) on \(S\) with a strict
endpoint \(r\) below cap, as follows.
\begin{enumerate}
\item Choose \(S\) with monomial denominators over \(A\), the
local models of the \(\beta\)'s and the coordinate rings of
the \(\alpha_i\)'s. Adapt \(\Psi\), and make one witnessing
element of each tight axis below cap monomial in \(S\).
\item For every \(\beta\) at unit scale and every
\(\alpha_i\) at \(s_i\), require the estimate of
Proposition~\ref{fr:normalize}. In the case of an axis
strict at \(s_i<d_i\), require this with \(h=1\).
\end{enumerate}
\end{theorem}

The first condition alone is automatic by the finite join in
Proposition~\ref{fr:scales} and Theorem~\ref{fr:start}. The
second controls what happens under extension of the first
radius. For the return of the witnesses one must reserve
\emph{another} small enlargement, this time of the newly found
endpoints. Lemma~\ref{fr:vol} permits doing this before the
inductive chart and even its number of variables are known.

\begin{proof}
In corank zero adjoin variables of the endpoint radii and use
Proposition~\ref{fr:scales}, including affine presentations for
the models of the old maps after Gauss extension in the finite
join. For each such map and each of the variable tori, let \(B\)
be its centred local model. For the initial chart coordinates
\(x,W\), write each as \(a/b\) with \(a,b\in B\) and \(b\)
monomial in the chart. Then \(a\) is also monomial. The ideal
of coefficients of \(\beta(a)\) in \(B\) has a finite set of
generators among them. Their quotients by \(a\) have norm at
most one. Likewise for \(b\). Put all these finitely many quotients
in the chart by Lemma~\ref{fr:capture} together with the other
finite refinements of Proposition~\ref{fr:scales}. The entire
normalized series are now integral. Taking quotients, Laurent
products and using the ring basis over Frobenius gives preservation
as in that proposition. This proves the first assertion. The
coefficient ideal shortcut here uses a ring \(B\) for each
action, information unavailable for the arbitrary automorphisms
in Theorem~\ref{fr:sczero}.

For the induction choose \(\xi=\xi_t\) by
Proposition~\ref{fr:raise}. Include the finite centre tests
of Theorem~\ref{fr:saturate} for every old model, the old
boundary parameters of \(S\), the tight equality tests and
the finite upper tests of Lemma~\ref{fr:tight}.
Proposition~\ref{fr:normalize} gives boundedness of all old
maps and all axes at their former radii simultaneously.
Consequently the new endpoints \(s_i'\) satisfy
\(s_i\le s_i'\) and tend to \(s_i\) as \(t\) decreases to \(r\).
Arrange \(s_i'<\gamma s_i\). The endpoints for the old tight
axes and those at cap are unchanged.

Consider only those indices with \(s_i<d_i\) strict.
For \(t\) sufficiently close, Proposition~\ref{fr:near} gives
a common \(c'<1\) for the commutators at \(\xi;t,s_i'\).
We explain the use of this bound for the possibly larger scales
returned by induction. Fix an affine \(k\)-algebra \(E\subset S\)
with fraction field \(K\). We can and do choose \(t\) sufficiently
close that, on \emph{every} element of \(E\), both ordered
compositions of \(\tau,\alpha_i\) are restricted for \(\xi\)
on a slightly larger polydisc than \(t,s_i'\).
Indeed apply Lemma~\ref{fr:strictwords} at \(\eta\) to both
orders preceded by \(\tau_Z\), on the finite affine generators
and with its uniform assertion on \(k\). Evaluation of that
outside variable at radius \(t\) computes the \(\xi\)-norm on
the individual coefficients by clearing denominators in \(S\),
as in Proposition~\ref{fr:near}. The assertion extends by
polynomial operations. The choice of \(E\) thus precedes the push.

Choose \(\sqrt{c'}<D<1\) and the tests \(f_l\) of
Lemma~\ref{fr:vol} on \((K,\xi)\), in \(E\). Indeed multiplying
by a \(p\)-th power clears a denominator without changing the
logarithmic differential. On this finite set the two compositions
continue to differ by less than \(D^2|f_l|_\xi\) at radii
\(t,w_i\) with \(w_i\le\lambda s_i'\) for some \(\lambda>1\),
by continuity at \(t,s_i'\). Decrease \(\lambda\) to have
\(\lambda s_i'<\gamma s_i\) for every axis. If the list of
strict indices below cap is empty, omit these commutator tests.

Adjoin one Gauss variable \(u\) of radius \(t\) to both fields.
At the pushed valuation on \(K(u)\) use the induction hypothesis.
The old maps fix \(u\), and we include two more old maps,
the torus of \(u\) and \(q=\tau(uX)\). Each has its required
centred local model by adjoining \(u\) and localizing. In
particular \(q\) is bounded for this valuation by
Proposition~\ref{fr:raise}. The old coordinate systems extend
by \(u\) as an extra parameter, with the old axes fixing it.
Use an affine presentation of the centred localization of
\(S[u]\), and require adaptation of \(u\), the boundary
parameters of \(S\) and all \(f_l\). Use loss factor
\(\lambda\). For axes originally tight or capped set the new
cap to \(s_i\), for all others keep \(d_i\). By the Gauss
calculation in \S\ref{fr:raise} the corank here is one smaller.

Write \(v\) for the tuple returned by induction, \(w_i\) for
the chosen radius of axis \(i\) and \(C_1\) for the returned
chart. Necessarily \(w_i\ge s_i'\). Indeed below \(s_i'\)
every positive-degree coefficient inequality on a nonzero field
argument is strict, also over the Gauss variables by
Lemma~\ref{fr:fixed}. A unit coefficient on a ring element of
norm at most one or in a normalized branch image is then
impossible, and \(w_i\) is below the new cap. Thus the old
tight and capped endpoints have exactly their old scales.
For the others \(w_i\le\lambda s_i'\), by taking a decreasing
limit of violating radii if \(s_i'<d_i\). All scale bounds
are satisfied.

On \(L=K(u,v)\) apply Lemma~\ref{fr:harbour} with \(q\)
and the variable tori over the common centred localization of
\(S[u,v]\). The denominators from the affine presentation work
over this localization. We obtain \(C\) at \(\eta\), with
localization \(C_1\). The proof of Theorem~\ref{fr:criterion}
using \(C=C_1\cap C[1/u]\) applies to each old map using its
own coefficient ring, and to each scaled translation. It shows
preservation, adaptation and the required denominators over
\(A[u,v]\). Old tight witnesses descend as there.

Finally for a strict old endpoint below cap with \(w_i<d_i\),
compare \(q\) and the indicated scaled axis in both orders on
\(C_1\). Their compositions fix \(u,v\). The normalized difference
on every \(f_l\) has coefficient supremum less than \(D^2\)
by the choice of \(\lambda\), since each variable used in scaling
is fixed by both maps. Lemma~\ref{fr:vol} gives equality on
reduction at \(C_1\), including branch ratios. These equalities
hold also on reduction at \(C\) for its functions and branch
ratios, since the differences belong to \(C\) and the maximal
ideal of \(C_1\) contracts into that of \(C\). Thus the
commutation argument of Lemma~\ref{fr:harbour} returns the
inductive unit witness. The desired output tuple is \((u,v)\).
\end{proof}

\subsection{Several parameters and a finite change of variables}

The criterion just proved uses one direction and an explicit
change of variable. A finite additive polynomial relation
between parameters is more flexible, particularly in positive
characteristic. We next prove the induction step for such
relations without a separability assumption. A finite relation
need not define a substitution on a disc, even formally. We use
a finite free algebra and remove the auxiliary variable by
a norm comparison. This addresses the passage from an
equivariance estimate to a new invariant valuation. The
construction of the maps satisfying the estimate is a separate
problem.

Let \(S\) be as in Theorem~\ref{fr:successor}(1).
Now allow \(\tau_X\colon K\to K[[X_1,\ldots,X_e]]\), \(e\ge1\),
to be any homomorphism preserving \(S\) with identity constant
term. Assume it has a strict endpoint \(0<r<1\) for common
radius. Thus all positive terms are individually strict on every
nonzero field element at \(r\), and at every larger radius
some coefficient bound fails. Continue to define \(\xi=\xi_t\)
at slightly enlarged common radius \(t\) by the coefficient
maximum on \(S\), with \(t\) independent of the old values.

The finite test and strict word arguments of
Proposition~\ref{fr:raise} and Lemma~\ref{fr:strictwords}
apply unchanged, using total degree for decay. In particular
this defines a valuation and an embedding \(P_t\) in the
completed Gauss field \(H_t\) of \(X\). Its rational rank
increases by one. Indeed a positive-degree term must dominate
for some element of \(S\), and all dominating terms of that
element have the same degree. The old independent residues
can be retained, but there may now be further residues.
The corank decreases by at least one. The new valuation is
thick by Proposition~\ref{gl:pushthick} with constant term the
identity. Equivalently differentiate the series on a field
basis in \(S\) as in the proof of
Theorem~\ref{fr:saturate}. The determinant still has constant
term one. This proof needs no group law.

Lemma~\ref{fr:nearbase} also holds in this setting. Use
the \(mp^e\) vectors \(b_i X^J\) with \(0\le J_l<p\),
choose \(d^{mp^e}>D\), and order the blocks by total degree.
A term surviving after setting \(X_1^p,\ldots,X_e^p\)
to zero can only increase each exponent. Equality of total
degrees requires no increase, giving again identity diagonal
blocks. The cofactor estimate is unchanged with \(mp^e\)
in place of \(mp\). With this basis estimate the proof of
Proposition~\ref{fr:near} also works for the enlarged tuple.

Fix a map \(\beta_Y\) preserving its own centred ring \(B\)
and bounded on the field at \(s\) as in
Proposition~\ref{fr:normalize}. For a power \(q\) of \(p\),
allow the equations
\begin{equation}\label{fr:equations}
 Z_i^q=\sum_{|J|\le q}a_{iJ}(Y)X^J
                      +\sum_{|J|<q}b_{iJ}(Y)Z^J
                      \qquad(1\le i\le e).
\end{equation}
All coefficients are series over \(K\) of \(s\)-weighted norms
at most \(r^{q-|J|}\). At \(Y=0\), \(Z=X\) must solve the
equations identically. This includes the equivariance test
with additive polynomials of common top degree, with the
\(Z\)-side monic in the displayed sense. For a self-comparison we use a different expression,
as explained in Corollary~\ref{fr:several}.

Use bounded series in \(Y\) over \(H_t\) at radius \(s\),
with \(X\) the tuple in \(H_t\). Adjoin \(Z\) by
\eqref{fr:equations}. In this algebra use the norm
\[
       \left\|\sum_{J_l<q}d_J Z^J\right\|_{t,s}
                          =\max_J\|d_J\|_s t^{|J|}.
\]
Indeed the indicated monomials form a free basis. Replacing
a \(q\)-th power strictly decreases \(Z\)-degree, and a choice
between two different replacements has a common continuation
by replacing the second power in every term. Induction on
total degree gives a unique remainder. It annihilates multiples
of the relations, proving independence. The norm is complete
and submultiplicative for \(t\ge r\) by the coefficient bounds.
The norm of a product by a base scalar is the product of norms
by freeness and multiplicativity of the bounded-series norm.

In the algebra with \(t=r\), require the following test for
some \(c<1\). For every nonzero \(f\in B\) there is a power
\(Q\) of \(p\) such that
\begin{equation}\label{fr:finiteestimate}
 \big\|(U_r(f)-V_r(f))^Q\big\|_{r,s}
                   \le (c|f|_\eta)^Q,
\end{equation}
where
\[
 U_t(f)=P_t\big(\beta_Y(f)\big),\quad
 V_t(f)=\sum_J\beta_Y(\tau_J(f))Z^J .
\]
Here \(P_t\) acts coefficientwise. For \(V_r\) the formula
uses convergent series. For \(t>r\) the same formula works
on each fixed finite set for sufficiently small enlargement.
On \(S\) it works for every \(t<1\).
Allowing powers avoids testing nilpotents in an inseparable
change of variables.

\begin{lemma}[Testing only on roots]\ResultNode{Testing only on roots}\label{fr:roots}
In place of \eqref{fr:finiteestimate} it suffices that, at
\(t=r\), every simultaneous root in an algebraic closure of the
completed normed fraction field of the base have
\[
                  |U_r(f)-V_r(f)|\le c_0 |f|_\eta
\]
for every \(0\ne f\in B\), with \(c_0<1\) independent of \(f\).
\end{lemma}
\begin{proof}
Use multiplication by the difference on the finite free
algebra. Over that algebraic closure its eigenvalues are the
values at roots. Indeed the commuting matrices of multiplication
by \(Z_i\) are simultaneously triangularizable by successive
common eigenvectors on invariant subquotients, and their diagonal
entries solve the equations. In triangular form a power of a
matrix of size \(n\) has entries given by sums over paths with
at most \(n-1\) off-diagonal factors. For \(c_0>0\) this bounds
the norm of its \(Q\)-th power by
\(C(f)(c_0|f|_\eta)^Q\), even after undoing the basis change
and taking the weighted norm on the image of one. All constants
are fixed before \(Q\). If \(c_0=0\) high powers vanish.
Use any \(c_0<c<1\).
\end{proof}

\begin{theorem}[Preservation from a finite correspondence]\ResultNode{Preservation from a finite correspondence}
\label{fr:correspondence}
Under \eqref{fr:equations} and \eqref{fr:finiteestimate}, for
every sufficiently close enlargement \(t>r\), \(\beta_Y\)
preserves \(\xi_t\) at radius \(s\).
\end{theorem}

For a single-valued substitution the induction on \(Y\)-degree
in Proposition~\ref{fr:normalize} sufficed. A finite relation
introduces other components at \(Y=0\). We first construct a
bounded function by iterating the Frobenius decomposition. It
is enough to identify this function with the desired one on
a germ of a single component, since the latter function comes
from the base.

\begin{proof}
Choose \(c<c'<1\), \(D<1\) with \(c<Dc'\) and
\((c')^{p-1}<D\). Take the basis \(b_l\in B\) with estimate
\(D\) for \(\xi_t\) given above. Take one \(Q\) for all \(b_l\)
in \eqref{fr:finiteestimate}, possible by submultiplicativity.
For \(t>r\) close enough,
\[
       \|(U_t(b_l)-V_t(b_l))^Q\|_{t,s}
                               \le (Dc' |b_l|_{\xi_t})^Q .
\]
In fact \(U_t(b_l)\) has a common bound in the \(X\)-variables
at some \(t_0>r\) by the argument for \(B\) in
Proposition~\ref{fr:normalize}. For \(V_t(b_l)\) use individual
overconvergence of \(\tau_X(b_l)\) and the coefficient bound
for \(\beta_Y\). Thus truncated polynomials in \(X,Z\), with
bounded series coefficients in \(Y\), approximate both uniformly
in a slightly smaller interval containing \(r\). Reduction of
each polynomial by the relations is independent of \(t\)
and nonexpanding at each \(t\). Its norm is a finite maximum
of monomials in \(t\), by the Gauss norm on \(X\). The same
approximation applies after taking the fixed power, proving
the inequality by continuity.

For the rest of the proof give \(Y\) any smaller positive
radius \(s'<s\), leaving \(X,Z\) at \(t\).
On \(S\), \(V=V_t\) now satisfies
\[
        \|V(f)\|\le |f|_\xi,\qquad
        \|V(f)^q-P_t(f)^q\|< |f|_\xi^q\quad(0\ne f\in S).
\]
For the second assertion, \(\|Z_i^q-X_i^q\|<t^q\).
Indeed lower terms in \eqref{fr:equations} are strict by
\(t>r\), and nonconstant terms of the top coefficients are
strict by \(s'<s\). At \(Y=0\) the top form is \(X_i^q\).
Also the positive terms in each \(\beta_Y\) have the common
relative bound \(s'/s\). Apply these facts to the series,
whose tails converge at \(t\). This proves the assertion.
For nonzero \(f\), \(P_t(f)\) is invertible in the base field,
so the geometric series makes \(V(f)^q\), hence \(V(f)\),
invertible with inverse norm at most \(1/|f|_\xi\) for
\(V(f)^{-1}\). Thus \(V\) extends to \(K\) with the same bound.
Its values on the basis agree with the earlier formula by
clearing denominators over \(S\).

Write \(\mathcal A\) for the finite free normed algebra at
\(t,s'\). On functions from \(K\) to \(\mathcal A\) define
\[
     W_0(f)=V(f)^Q,\qquad
     W_{n+1}(f)=\sum_l U_t(b_l)^Q W_n(a_l)^p,\qquad
                        f=\sum_l b_l a_l^p .
\]
We claim the differences satisfy
\[
        \|W_{n+1}(f)-W_n(f)\|\le (c_n |f|_\xi)^Q,\quad
            c_0=c',\qquad c_{n+1}=c_n^p/D.
\]
For \(n=0\) subtract the corresponding identity for \(V(f)^Q\)
and use the basis test and estimate \(D\). In particular
\(\|U_t(b_l)^Q\|\le |b_l|_\xi^Q\). For later differences
use this inequality together with Frobenius additivity and
the basis estimate. Since \((c')^{p-1}<D\), \(c_n\to0\).
The limits \(W(f)\) are bounded by \(|f|_\xi^Q\) and satisfy
the displayed recursion with \(W\) on both sides.

Now extend scalars to the full formal ring \(H_t[[Y]]\),
forming \(\mathcal A_{\rm for}\). The ideal
\(\mathfrak p=(Y,Z-X)\) is maximal there by the specialization
condition. The map \(U_t\) on \(K\) has values in \(H_t[[Y]]\)
by applying the field embedding to each coefficient, regardless
of bounds. Modulo \(\mathfrak p\) both \(V\) and \(U_t\)
equal \(P_t\). Hence \(W(f)\) and \(U_t(f)^Q\) agree modulo
\(\mathfrak p\), by the recursion starting with \(W_0\)
and continuity of evaluation at \(Y=0,Z=X\). Since the two
functions satisfy the same recursion, induction gives agreement
modulo \(\mathfrak p^{p^j}\) for every \(j\).
Krull intersection in the noetherian local ring at
\(\mathfrak p\) gives equality there
\cite[Tag 00IJ]{Stacks}.

For \(f\in B\), both functions have values in \(\mathcal A\).
Multiplication by their difference therefore has a nonzero
annihilator in \(\mathcal A_{\rm for}\), by the localization
equality. Its determinant in the free basis is zero over
\(H_t[[Y]]\), hence over the bounded-series subring. Passing
to the fraction field of the latter and clearing denominators
gives a nonzero annihilator \(d\in\mathcal A\). Now \(U_t(f)\)
belongs to the base, so
\[
    \|d\|\,\|U_t(f)\|^Q=\|d\,U_t(f)^Q\|
        =\|d\,W(f)\|\le\|d\|\,|f|_\xi^Q.
\]
Cancel and let \(s'\) increase to \(s\). This gives the
coefficient bound on \(B\), then on \(K\) by normalized
division, as claimed.
\end{proof}

\begin{corollary}[Several moving parameters]\ResultNode{Several moving parameters}\label{fr:several}
Theorem~\ref{fr:successor} still holds for an arbitrary
\(\tau_X\) on \(S\) as above, under the following hypotheses
in place of condition 2 there.
\begin{enumerate}
\item For each strict axis \(\alpha_i\) with \(s_i<d_i\)
one has the uniform commutator bound of
Proposition~\ref{fr:near} at \(\eta;r,s_i\).
\item For the remaining axes at \(s_i\) and for the old maps
at scale one, one has the finite change of variables and estimate
\eqref{fr:equations}--\eqref{fr:finiteestimate}, with separate
equations allowed for each map.
\item The first motion satisfies the approximate additive identity
\[
          \| \tau_X\tau_Y(f)-\tau_{X+Y}(f)\|_{\eta;r,r}
                          \le c |f|_\eta \qquad(c<1)
\]
for every \(f\in K\).
\end{enumerate}
\end{corollary}

\begin{proof}
The first condition implies preservation after pushing by taking
\(Z=X\) in Theorem~\ref{fr:correspondence}. That theorem also
applies to the remaining axes and old maps. We give the detail
for the self-comparison, where keeping the second radius at \(r\)
would be insufficient. Use the two maps \(U=P_t\circ\tau_Y\)
and \(V(f)=\tau_{X+Y}(f)\) on \(S\), with the same constant
in \(Y\). The latter has bound \(|f|_\xi\) at common radius
\(t\) by substitution and extends with this bound to the field.
Choose the basis in \(S\). On these elements both expressions
converge up to any common radius below one since the coefficients
of \(\tau\) on \(S\) remain there. Thus the finite basis
inequality of Proposition~\ref{fr:normalize} persists at
\(t,t\) by the approximate additive identity at \(r,r\).
The proof there by induction on \(Y\)-degree shows that
\(\tau\) preserves \(\xi\) at \(t\).

The estimates for the commutators, the logarithmic volume test
and the choice of induction requests in
Theorem~\ref{fr:successor} now apply unchanged. Use the
single Gauss variable \(u\) of radius \(t\) for all the
parameters of \(q_0=\tau(uX)\). This map is admissible as
an old map at the pushed point by the self-comparison. We
explain the descent since the number of variables in \(X\)
can exceed the corank drop.

The two valuations on \(K(u,v)\) still have equal rational
value spans. The value group of the pushed field before the
Gauss extensions is contained in
\(|K^\times|_\eta t^{\mathbb Z}\), and all the original rational
basis values have been kept. In Lemma~\ref{fr:harbour} the
argument down to the monomial denominator property works for
\(q_0\) with any finite tuple \(X\). Indeed the normalized
blowup construction only needs preservation, and the series
automorphism over the centre and its residue kernel use only
the identity constant term. The coefficient maximum on the
original ring is the pushed valuation by the Gauss calculation.
It follows that the returned ring \(C\) is regular with
independent branch values, having \(C_1\) as a localization.
All \(u,v\) and the old branches of \(S\) are monomials in \(C\)
by their unchanged norms and orders.

To prove the residue clause directly, the old residues of \(S\)
are in \(\kappa(C)\) because this is a domination. For the
added Gauss variables take the kernel of the rational weight
map on the exponent lattice of the old branches and \(u,v\),
tensored with \(\mathbb Q\). Use an integral family forming a
rational basis of that kernel. Projection of the kernel onto
the new exponents is injective by independence of the old
branch values. Hence the associated Laurent monomials of
norm one have algebraically independent residues over the
old valuation residue field by Gauss. All are units in \(C\),
since they are monomials of norm one and its branch values
are independent. The number of these residues equals the
number of added variables minus the increase in rational rank.
By the Gauss calculation in \S\ref{fr:raise} this accounts
for the entire increase of residue transcendence degree.
Thus \(C\) is a valuation chart. The witness argument requires
only the kernel description for \(q_0\), so it completes the
descent as in Theorem~\ref{fr:successor}. No witness for
\(q_0\) itself is required.
\end{proof}

How much compatibility with the old maps can one ask of the
strict translation in Theorem~\ref{fr:start}? First we compare
two axes on initial forms. For the general construction we
will let the motion determine its own ring
(Theorem~\ref{fr:algebra}).
\subsection{Commutation on the new graded field}

For a push by one variable there is a way to compare axes that
does not require a uniform commutator estimate at the original
valuation. We give the argument also in higher corank, separating
the strict coefficient conclusion from the operator estimate.

\begin{theorem}[Two axes after a one-variable push]\leavevmode\ResultNode{Two axes after a one-variable push}\label{gl:commute}\ignorespaces
Let \(\xi=\xi_t\) be the valuation of
Proposition~\ref{fr:raise} from an axis \(\tau\) of strict
endpoint \(r\) at \(\eta\), with \(t>r\) approaching \(r\)
and independent of the original values. Here strict means that
all positive coefficient inequalities are strict on every
nonzero argument at the indicated radius. Let \(\alpha\) be
a coordinate translation in another system, strict at radius
\(0<s<1\) for \(\eta\). Suppose it is bounded at \(\xi\) at a
radius \(s'\) tending to \(s\). Then for sufficiently close choices,
for every nonzero \(f\in K\) and every pair \(i,j\ge0\),
\[
          |\tau_i\alpha_j f-\alpha_j\tau_i f|_\xi\,t^i(s')^j
                              < |f|_\xi .
\]
If \(\xi\) is Abhyankar, the ratio is bounded by a single number
\(c_\xi<1\), independent of \(i,j,f\). All choices of closeness
work simultaneously for any prescribed finite list of such axes.
\end{theorem}
\begin{proof}
Write \(G_\nu=\operatorname{gr}_\nu K\) for a valuation \(\nu\).
Its summand of radius \(a>0\) is the quotient of elements of
norm at most \(a\) by those of norm below \(a\). Denote the
initial form of \(f\ne0\) by \([f]_\nu\). All nonzero homogeneous
elements are invertible. We will use the ordinary fraction field
as well.

\paragraph{The old directions.}
Choose \(x\) representing a rational basis of the old value group
and units \(W\) lifting a transcendence basis of the old residue
field over the ground \(k\). Choose once and for all a finitely
generated \(k\)-subalgebra \(B\) of the coordinate ring of \(\tau\)
with fraction field \(K\). Use Lemma~\ref{fr:strictwords} at
\(\eta\) for the single axes and the two double words and also
for these words preceded on the outside by \(\tau_Z\). Use the
finite set of generators of \(B\), \(x,W\), and the uniform
ground bounds from that proof. In the outside variable we
evaluate with weight \(t\), so the Gauss norm of each coefficient
after this additional operation is its \(\xi\)-norm. For a
fraction in the finite list this follows by strict dominance
of its denominator on a slightly enlarged disc. For coefficients
of the words it follows by multiplicativity in the Gauss
fraction field: whenever \(\tau_Z(h)\) converges, multiply the
series by the image of a denominator in the coordinate ring
and use the numerator formula there.

These tests have two consequences after shrinking the enlargements.
Both orders of composition are restricted at the new scales on
the generators, hence on all of \(B\) by polynomial operations.
Also the two actions still fix the initial forms of \(x,W,k\)
at the new valuation. For \(x,W\) this follows by persistence of
strict dominance of the constant over every positive term on a
slightly larger polydisc. For \(k\) use the common strict bound
and common enlargement of Lemma~\ref{fr:strictwords}. The images
of the old \(x,W,k\) under the original push likewise still have
constant leading terms.

\paragraph{One rational variable.}
Write \(E=\operatorname{Frac}G_\xi\), \(D_0=\operatorname{Frac}G_\eta\).
The Gauss realization of the push gives
\[
                  G_\xi\ \lhook\joinrel\longrightarrow\
                            D_0[Z,Z^{-1}].
\]
Indeed each nonzero element of the coordinate ring has one
dominant exponent in its \(\tau_Z\)-series by independence of
\(t\). Its leading term is \([a]_\eta Z^m\). Taking ratios
gives single Laurent monomials for the homogeneous images of
all nonzero field elements. This is an injection since the
initial term has precisely the assigned norm with \(Z\) of
weight \(t\). Equal norms force equal exponents, so addition in
each graded summand is also respected.

The field \(D_0\) is algebraic over
\(D_* = k([x]_\eta,[W]_\eta)\). In fact every homogeneous
element has a power which, divided by a Laurent monomial in
\([x]_\eta\), is in the old residue field, algebraic over
\(k([W]_\eta)\). We have \(D_*\subset E\) by the finite tests.
The exponents occurring in homogeneous images constitute a
nonzero subgroup \(m\mathbb Z\) of \(\mathbb Z\) by the positive
dominant term in Proposition~\ref{fr:raise}. Choose a homogeneous
image \(U=a Z^m\) with \(m>0\) the positive generator. Dividing
any other homogeneous image by the corresponding power of \(U\)
leaves an element of \(D=E\cap D_0\). Consequently
\[
                        E=D(U),\qquad D/D_* \text{ algebraic}.
\]
In particular \(U\) is transcendental over \(D\). There is a
nonzero \(h\in B\) with \([h]_\xi=d U^l\), \(d\in D^\times\),
\(l>0\). Indeed elements of \(B\) have nonnegative exponents
and their ratios give the entire field \(K\).

\paragraph{What an axis can do to that variable.}
For either action \(\beta\) with new scale \(v\), define its
action on a homogeneous form of radius \(a\) by
\[
     [f]_\xi\longmapsto
     \sum_{i\ge0} [\beta_i(f)]_{a/v^i}\,Y^i .
\]
The bracket with a radius denotes the class in that summand,
zero in case of strict inequality. Boundedness makes this
well defined and multiplicative on the graded ring. Its
constant term is the identity, so it extends to \(E\to E[[Y]]\).
It fixes \(D_*\), hence \(D\), since any series algebraic over
a constant field is constant, by factoring over an algebraic
closure. The formal law on this graded action is additive.
Indeed a multiplicative coordinate contributes terms with at
least one extra factor of weight \(v<1\) in every use of the
quadratic term of the original law, so they disappear. The law
holds first on each initial form and then on fractions.

The action sends all \([b]_\xi\) for \(0\ne b\in B\) to
polynomials by restrictedness, hence sends \(E\) into \(E(Y)\).
Write \(F(U,Y)\) for the image of \(U\). Its \(l\)-th power
is polynomial in \(Y\) by the choice of \(h\); clearing a
reduced denominator over the field \(E\) shows \(F\in E[Y]\).
The inverse law with parameter \(-Y\) makes \(F\) a rational
function of degree one in \(U\) over \(D(Y)\). Indeed degrees
of nonconstant rational maps of the line multiply by homogeneous
substitution of relatively prime pairs, since such pairs have
no common projective zero over an algebraic closure. Write
\(F=P(U,Y)/Q(U)\) in lowest terms with \(P\in D[U,Y]\).
The polynomials remain coprime over \(D(Y)\), so both degrees
in \(U\) are at most one. Since \(P(U,0)=UQ(U)\), the denominator
is constant. Thus \(F=A(Y)U+B(Y)\) with polynomial coefficients.
Now \(A(Y)A(-Y)=1\) and \(A(0)=1\), so \(A=1\).
Both actions translate \(U\) by polynomials over \(D\).
They commute. Reading off each bidegree in the graded ring gives
the strict inequality claimed in the theorem.

\paragraph{The uniform estimate.}
If \(\xi\) is Abhyankar the graded basis in
Corollary~\ref{eq:defect} is a full orthogonal basis \(b_l\)
of \(K/K^p\). We may put it in \(B\) by clearing denominators
by \(p\)-th powers. The two words are restricted on each
\(b_l\), so the strict bounds there give one common
\(0\le c_\xi<1\). Denote the two homomorphisms by \(F_1,F_2\)
and use the weighted coefficients at \((t,s')\).
Induct on total degree for all inputs simultaneously. In
\(f=\sum b_l a_l^p\) the difference is the sum over \(l\) of
\[
    (F_1-F_2)(b_l)F_1(a_l)^p+
                        F_2(b_l)((F_1-F_2)(a_l))^p .
\]
The first summand costs at most \(c_\xi |b_l a_l^p|_\xi\).
In positive total degree the second uses the difference only
in smaller degrees on \(a_l\), so costs at most
\(c_\xi^p |b_l a_l^p|_\xi\). Degree zero cancels. Orthogonality
proves the bound. This step requires no bound on the chosen
basis as \(t\) varies.
\end{proof}
\clearpage
\section{An affine model generated by a motion}\label{fr:orbitsec}

A motion given on a field basis need not preserve the chart.
Adjoining its coefficients and uniformizing again changes the
basis. We break this circle by constructing a possibly singular
affine model on which the motion acts. Regularity is needed only
at the end of the descent.

Two ideas in the construction are worth distinguishing. A map
uniformly near the identity can be made integral by controlling
one logarithmic Jacobian. An approximately additive motion
need not be uniformly near the identity. For that map we use the
first fact for the defect in its addition law. We then adjoin
the coefficients of the motion on a suitable chart, dividing
the higher coefficients by a fixed monomial. The defect estimate
makes the new algebra invariant. A calculation with Taylor
series proves it is finitely generated despite this description.

\subsection{Changing coordinates with a small error}

A chart \(S\) has logarithmic differential basis
\((dx_i/x_i,dy_j,dW_l)\) as in Lemma~\ref{fr:vol}. For its
coordinate list \(z=(x,y,W)\), an increment refers to the
tuple of relative increments on \(x\) and ordinary increments
on \(y,W\). The same convention is used for series with
zero increment at the origin. All derivatives are absolute.

\begin{lemma}[The determinant on a dominating chart]\ResultNode{The determinant on a dominating chart}\label{fr:det}
Suppose local monomialization holds at the given thick valuation.
For \(0<D<1\) choose a chart \(S_0\) with monomial denominators
and adaptation of any prior finite requests, adapted also to the
tuple of Lemma~\ref{fr:vol} for \(D\). Let \(S\) dominate it
with monomial denominators and with its old branches monomial.
Write \(F(T)\) for the increments of the coordinates of \(S_0\)
under Taylor expansion in the chart \(S\), so that \(F(0)=0\).
Then the determinant \(\Delta\) of \(J=DF(0)\) is a monomial
of \(S\) and \(|\Delta|>D\). Moreover
\[
                     \det DF(T)=\Delta\,U(T)
\]
with \(U\) an integral unit series over \(S\).
\end{lemma}
\begin{proof}
The supremum \(M\) of Lemma~\ref{fr:vol} bounds the determinant
of the logarithmic basis of \(S\) in the reference basis used
there. The logarithmic basis of \(S_0\) has determinant norm
\(>DM\) by expressing the adapted tuple in this basis, exactly
as in that lemma. Thus \(|\Delta|>D\). The series \(F\) is
integral because the old branches are monomials. After inverting
the branches of \(S\), its ring is a localization of \(S_0\).
Indeed each denominator in the hypothesis becomes invertible
there, and so does every old branch. Conversely one may invert
in \(S_0\) all its elements becoming units in that localization.
This gives all of \(S\), and then the inverses of the branches
by clearing denominators. The two bases there are ordinary
differential bases rescaled by units. Thus \(\Delta\) is a unit
after inverting the branches, hence a monomial by regularity.

For the last identity, compose the Taylor expansion in \(T\)
with a second expansion in an increment \(V\), using
\(T_i+(1+T_i)V_i\) in the branch slots and \(T_i+V_i\)
elsewhere. The coefficient of \(V\) gives
\[
 DF(T)\operatorname{diag}(1+T_i,1,\ldots)
  =\operatorname{diag}(1+F_i(T),1,\ldots)\,\mathcal T_T(J),
\]
where the nonconstant diagonal factors are precisely in the
branch slots of the corresponding systems and \(\mathcal T_T\)
is the Taylor map on \(S\). Its value on \(\Delta\) is
\(\Delta\) times an integral unit series. Taking determinants
proves the identity.
\end{proof}

\begin{lemma}[Division by the determinant]\ResultNode{Division by the determinant}\label{fr:jet}
In this setting, let a formal homomorphism with identity
constant term have increments on \(S_0\) in
\(\Delta^3 S[[Y]]\). Its increments on \(S\) belong to
\(\Delta^2 S[[Y]]\). In particular it preserves \(S\) and
all its branches up to units.
\end{lemma}
\begin{proof}
If \(P\) is its tuple of increments on \(S\), then \(F(P)\)
is its tuple on \(S_0\) by equality on the absolute basis.
Write \(P=\Delta^2 R\) over the fraction field. The identity
\[
        F(\Delta^2 R)=\Delta^2 JR+\Delta^4 H(R)
\]
has integral remainder \(H\) of order at least two. Multiply by
the adjugate of \(J\) and divide by \(\Delta^3\).
In each positive total degree the coefficient of \(R\) is
integral by induction on smaller degrees. The assertion on the
whole ring follows from the chart Taylor formula.
\end{proof}

\subsection{From an analytic motion to polynomial increments}

Write \(H=\widehat{(K,\eta)}\). A series over \(H\) is restricted
if its coefficients tend to zero. A bounded homomorphism into
bounded series extends coefficientwise to \(H\) by continuity.
All series maps below have the indicated weights on their own
variables, with distinct slots used in a composition.

The moving parameter now has common radius \emph{one}.
There is no conflict with the requirement that auxiliary
variables have radius less than one. At the enlarged radius
\(t>1\) we use a Gauss variable \(u\) of radius \(1/t\)
and the motion at \(X/u\).

Suppose a homomorphism \(\Phi_X\colon K\to H\langle X\rangle\), for a nonempty
finite tuple \(X\), satisfies
\[
   \|\Phi_X(f)-f\|<|f|_\eta\quad (f\ne0),\qquad
       \sup_{f\ne0}\|\Phi_X(f)-f\|/|f|_\eta=1.
\]
Assume its constant map is uniformly near the identity and
there exists \(c<1\) with
\[
      \|\Phi_X\Phi_Y(f)-\Phi_{X+Y}(f)\|\le c |f|_\eta
                                            \quad(f\in K).
\]
Here and in the rest of this section uniform nearness means
a common relative bound strictly less than one on the entire
field. For the formal data of Problem~\ref{fr:fc} impose on
\(\Phi\) the commutator and remaining finite correspondence
conditions of Corollary~\ref{fr:several}(1),(2) at \(r=1\).
Use the root test of Lemma~\ref{fr:roots} for the latter,
with \(\Phi\) in place of \(\tau\). The coefficients of the
equations may remain in \(H\). The maps \(\beta\) on those
coefficients act by continuity. The tuple \(X\) is Gauss in
the completed field of that lemma, and at any root \(|Z_i|\le1\):
otherwise a maximal \(|Z_i|^q\) strictly dominates the right
hand side of \eqref{fr:equations}. Thus the test is defined
by convergent evaluation for the restricted series in \(Z\).

\begin{lemma}[Polynomial increments on a chosen chart]\ResultNode{Polynomial increments on a chosen chart}\label{fr:poly}
Suppose local monomialization holds. One may replace \(\Phi\)
by a map \(\tau_X\colon K\to K[[X]]\) with identity constant
term and the same conditions, allowing an increase of the
uniform constants to a common \(c_1<1\). For any \(D<1\) one
may arrange that the increments of \(\tau\) on a chosen chart
\(S_0\) as in Lemma~\ref{fr:det} are polynomials with
coefficients in \(K\). All finite requests on \(S_0\) in
Theorem~\ref{fr:successor}(1) can be included. The constant
\(c_1\) may be fixed before \(D\).
\end{lemma}

The point of polynomial increments is that the defects of
addition can then be tested on fractions over an actual chart.
We approximate on a ring basis, using an almost orthogonal
field basis to keep the approximation uniform.

\begin{proof}
The constant map extends to an automorphism of \(H\), since
its difference from the identity has operator norm strictly
below one and the geometric inverse converges. Compose
coefficientwise with this inverse. The change has uniform
relative bound strictly less than one. Any two such motions
differing uniformly by at most \(b<1\) have corresponding
compositions differing by at most \(b\) relatively. Indeed
replace one entry at a time, using boundedness on coefficients
and the ultrametric inequality. The same applies to
substitution by \(X+Y\), and for the root test by evaluation
at bounded roots. Thus the normalized map keeps all hypotheses
with enlarged constants. Denote it again by \(\Phi\).

Fix \(0<b<1\) and choose \(D_0>b^{p-1}\), \(D_0<1\).
Use an almost orthogonal vector space basis \(b_i\) of
\(K/K^p\) with estimate \(D_0\) as in Theorem~\ref{fr:start}.
Choose \(S_0\) also adapting the \(b_i\), and approximate the
increments of \(\Phi\) on its coordinate tuple by polynomials
over \(K\) with zero constant term, to norm error \(<D_0 b\).
All original increments have norm strictly below one, even
after normalizing the branch images, so the new increments
do as well. Substitute into the Taylor map of \(S_0\) to get
\(\tau\). Substitution of the original increments gives \(\Phi\)
on \(S_0\) by equality on the absolute basis. The two maps
differ there by at most \(D_0 b\), by the integral Taylor
coefficients. Their normalized branch series have this same
difference bound, as do their normalized series on units.
Hence the difference on each \(b_i\) has bound
\(D_0 b |b_i|_\eta\), by Laurent products and normalization.
On \(f=\sum b_i a_i^p\), use
\[
      (\tau-\Phi)(f)=\sum_i\big(
        (\tau-\Phi)(b_i)\Phi(a_i)^p+
                           \tau(b_i)((\tau-\Phi)(a_i))^p\big).
\]
Induction on total degree gives the uniform bound \(b|f|_\eta\),
since the constants agree and \(b^p<D_0 b\). It follows that
\(\tau\) has all the strict bounds and still fails uniform
nearness. The uniform estimates for compositions persist as
above. All these bounds can be fixed before selecting \(S_0\).

On \(S_0\) the resulting series converge on a slightly larger
polydisc with coefficient norm at most one, by polynomiality
and smallness of the increments. The positive terms have a
common bound strictly below one there. For fractions use
strict dominance of the constant terms of the denominators,
shrinking the enlargement for each fraction. In particular
the operator endpoint of \(\tau\) is one. A coefficient bound
on the entire field at any larger radius would give a uniform
strict bound on the positive terms at radius one.
\end{proof}

We need a coefficient estimate over finite models. Its role
is to turn strict control at finitely many arguments into
divisibility of \emph{every} coefficient on a later chart.

\begin{lemma}[Coefficients of a finite word]\ResultNode{Coefficients of a finite word}\label{fr:coefword}
Let \(W\) be a fixed finite composition of copies of the map
\(\tau\) of Lemma~\ref{fr:poly} in distinct tuples of variables,
allowing also a final homogeneous linear substitution over the
prime field, in particular repetitions, sums and negatives.
For finitely many \(f\in K^\times\) one has the following
conclusions.
\begin{enumerate}
\item The series \(W(f)/f-1\) are restricted on a slightly larger
polydisc than the unit one. At sufficiently small enlargement
their norms are below one.
\item For a suitable \(b\in K\) with \(|b|<1\) arbitrarily close
to one, the coefficients after dividing each variable by \(b\)
belong, in degree \(n\ge1\), to
\[
                        a^{\lceil n/M\rceil}D_1
\]
for some integer \(M\ge1\), \(0<|a|<1\), \(a\in K\),
and a finitely generated algebra \(D_1\) over \(S_0\) in the
valuation ring. A common choice works for finitely many words.
\end{enumerate}
\end{lemma}

\begin{proof}
We are in positive corank, so small elements with norm arbitrarily
close to one exist by Lemma~\ref{fr:torusLM}. We may always
increase \(|b|\) by adjoining the bounded ratio of the old
element to the new one. To combine finitely many bounds choose
a common larger \(M\), choose \(|a|\) close enough to one and
adjoin the analogous bounded ratios. The bounds are closed
under sums, products and inversion of series with constant one,
by the ceiling inequality for sums of degrees. The first
conclusion follows from the second.

First suppose such bounds hold for the increments on \(S_0\).
Then the differences \(W(g)-g\) on \(g\in S_0\) have the
same bounds by Taylor substitution. On the unit polydisc every
nonconstant coefficient on \(0\ne g\in S_0\) is strictly
smaller than \(|g|\), by applying the strict field bound at
the first positive index in the composition. To divide the
difference by \(g\), take \(m\) with \(|a|^m<|g|\) and
adjoin \(a^m/g\). In degrees \(n\ge2M(m+1)\) this gives
the bound with \(2M\) in place of \(M\). For the remaining
finite coefficients of the normalized difference increase
\(|b|\) towards one to have strict norm below one. Divide each
by an element of norm close enough to one, still below one,
and adjoin these quotients, increasing the common \(M\) beyond
all these degrees. Combining bounds as explained above gives
the result on a finite list in \(S_0\), then on fractions by
products and inversions.

For a single copy the increments are polynomials with coefficients
of norm less than one. The finite-coefficient argument just given
applies. For the induction write \(W=W'\circ\tau_X\). On the
coordinates of \(S_0\) the new contributions to the increments
are \(W'(c_I)X^I\) with the finitely many nonzero coefficients
\(c_I\) of the polynomial increments. In branch slots one must
also multiply by the old normalized image. Use the induction
on \(W'(c_I)/c_I\) and the finite-coefficient calculation on
\(c_I X^I\). The product rule proves the assertion for the
increments, hence on all the desired fractions. The allowed
linear substitutions preserve degree and all the bounds.
\end{proof}

\subsection{Making the defects integral}

Choose \(D<1\) so close to one that \(c_1<D^4\) for the
constant in Lemma~\ref{fr:poly} and use its \(S_0,\tau\).
Let \(\tau_L\) denote substitution of a tuple \(L\) in the
variables of this map. Put
\[
 \delta_0=\tau_{-X-Y}\tau_{X+Y},\qquad
 \delta_1=\tau_{-X-Y}\tau_X\tau_Y .
\]
Both differ from the identity by at most \(c_1\) relatively,
by the approximate additive identity applied once for the
first map and twice for the second. In compositions each map
acts on coefficients, fixing the displayed variables.
A map of the coefficient field with identity constant extends
to a formal automorphism in the variables by this convention.
Indeed its difference from the identity raises total degree.

\begin{lemma}[One chart for the defects]\ResultNode{One chart for the defects}\label{fr:defects}
There is a chart \(S\) dominating \(S_0\) as in
Lemma~\ref{fr:det}, adapting also each nonzero coefficient
of the polynomial increments of \(\tau\) on \(S_0\), and
an adapted \(b\in S\) with \(0<|b|<1\), such that on
replacing \(X,Y\) by \(X/b,Y/b\) in the \emph{finished}
series of either defect its increments on \(S\) belong to
\(\Delta^2 S[[X,Y]]\).
\end{lemma}

\begin{proof}
Apply Lemma~\ref{fr:coefword} to both defects on the coordinates
of \(S_0\). All positive coefficients of the increments have
norm at most \(c_1\) before scaling, since the ordinary
coordinates are bounded. By taking \(|b|\) closer to one make
their norms after scaling strictly less than \(D^4\), using
the uniform tail estimate. Choose the dominating chart by local
monomialization with monomial denominators, including the finite
generators of \(D_1\), \(a,b\), the old branches and the
polynomial coefficients in the requests. Include also the
finite set of scaled increment coefficients up to degree \(mM\),
where \(|a|^m<D^4\).

Its determinant has norm \(>D\) and is monomial by
Lemma~\ref{fr:det}. The quotients by its cube of all the
listed nonzero increment coefficients and of \(a^m\) are
monomials of norm below one. A toric refinement as in
Lemma~\ref{gl:adapt} puts all these quotients in the ring.
The logarithmic determinant changes at most by a unit, since
the branch basis changes by a unimodular matrix and the old
ordinary and residual entries can be retained. The high
coefficients are covered by \(a^m\). Thus the increments of
both scaled defects on \(S_0\) are divisible by the cube of
the determinant on the final \(S\). The scaling, done after
composition, is a substitution homomorphism with identity
constant term on the inputs. Apply Lemma~\ref{fr:jet}.
\end{proof}

\subsection{The finite generation argument}

Choose \(t>1\) sufficiently close to one, independent of the
old value group, and \(t<1/|b|\). On adjoining a Gauss
variable \(u\) of radius \(t^{-1}\), put
\[
      L=K(u),\qquad D_2=S[u,b/u],\qquad
      q_X(f)=\tau_{X/u}(f),\quad q_X(u)=u .
\]
Let \(P(X)\) be the tuple of increments of \(q\) on the
coordinates of \(S\). All of these series have coefficients
bounded by one tending to zero for the Gauss extension of
\(\eta\), by Lemma~\ref{fr:coefword} with this finite list.
This uses the strict estimate before enlargement and we shrink
the enlargement as needed. Take \(N\ge1\) such that the
coefficients in degrees at least \(N\) have norm at most
\(|\Delta|^2\).

\begin{theorem}[A finite invariant algebra]\ResultNode{A finite invariant algebra}\label{fr:algebra}
In \(L\) form the algebra
\[
     B=D_2\big[P_I\ (0<|I|<N),\
                          P_I/\Delta^2\ (|I|\ge N)\big],
\]
using all entries of the coefficient vectors. This is a
finitely generated algebra over \(S\), contained in the
valuation ring and in \(S[u,1/(u\Delta)]\). Both \(q_X\)
and the coordinate torus of \(u\) preserve \(B\).
\end{theorem}

For finiteness one might try to divide successive Taylor
coefficients by a Jacobian determinant. This introduces more
and more powers of the same denominator. Instead we linearize
at the entire low-degree polynomial. Its Jacobian determinant
is a fixed monomial times a formal unit by
Lemma~\ref{fr:det}. After the correction the higher coefficients
solve an equation with a quadratic remainder over a noetherian
ring.

\begin{proof}
Let \(F\) be as in Lemma~\ref{fr:det}. There is an identity
\(F(P)=G\), where \(G\) is the polynomial tuple of increments
on \(S_0\) rescaled by \(1/u\). The coefficients of the
unscaled polynomial belong to \(S\). Solving for the coefficients
of \(P\) successively by total degree uses only the inverse
of \(J=DF(0)\), hence gives the stated localization bound.
The norm bounds follow by construction.

Write \(P_0\) for the truncation in degrees below \(N\),
\(R=(P-P_0)/\Delta^2\) and \(D_3=D_2[P_I:0<|I|<N]\).
By Lemma~\ref{fr:det},
\[
      A=\Delta\, DF(P_0)^{-1}
                         \quad\text{belongs to }M_h(D_3[[X]])
\]
where \(h\) is the tuple length. Expand to obtain
\[
 \begin{aligned}
    G &= F(P_0)+\Delta^2 DF(P_0)R+\Delta^4 H(X,R),\\
    R &= \Delta^{-3} A(G-F(P_0))-\Delta A H(X,R).
 \end{aligned}
\]
The series \(H\) is integral over the coefficients in the sense
that \(H\in D_3[[X,R]]^h\), with every term at least quadratic
in the \(R\)-variables. All substitutions are defined by zero
constant terms. The coefficients of the first term on the
right of the second equation belong to \(B\), by that equation.
They also belong to
\[
                        u^{-d}\Delta^{-3}D_3
\]
where \(d\) bounds the degree of \(G\). This module is
noetherian. Hence finitely many of those coefficients generate
all of them as a \(D_3\)-module. Adjoin just this finite list
to \(D_3\). The equation for \(R\) puts all its coefficients
in the resulting ring by induction on degree, since the
nonlinear terms involve only lower coefficients of \(R\).
This proves finite generation.

For stability the torus assertion follows from homogeneity.
The coefficients \(P_I\) themselves are all in \(B\). Taylor
substitution shows \(q_X(S)\subset B[[X]]\) with normalized
branch images integral unit series. This applies also to
the monomials \(b,\Delta\), so \(q_X\) carries \(D_2\) into
\(B[[X]]\).

Substitute \(X/u,Y/u\) into the two defects, extending them
to fix \(u\), and call the resulting formal maps
\(\delta'_0,\delta'_1\). Their increments on \(S\) are
divisible by \(\Delta^2\) over \(D_2\), by
Lemma~\ref{fr:defects} and the additional substitution
\(X\mapsto (b/u)X,\ Y\mapsto (b/u)Y\).
They preserve \(D_2\) since \(b/u\) goes to a unit multiple.
This holds for their inverses as well, by formal recursion
using the identity constant terms. Congruence to the identity
modulo \(\Delta^2\), including on normalized branch images,
is preserved by composition and inversion because \(\Delta\)
itself goes to a unit multiple. Since \(u\) is fixed by all
maps we have the \emph{exact} identity
\[
        q_X q_Y=q_{X+Y}\delta,\qquad
                        \delta=(\delta'_0)^{-1}\delta'_1 .
\]

For an ordinary or residual coordinate \(z\) of \(S\) this
gives
\[
 q_X q_Y(z)= q_{X+Y}(z)+\Delta^2 H_z(X,Y),\qquad
                              H_z\in B[[X,Y]] .
\]
Indeed \(q_{X+Y}\) sends \(D_2\) into \(B[[X,Y]]\) and
multiplies \(\Delta\) by a unit. On a branch \(z\) the
corresponding formula reads
\[
 \frac{q_X q_Y(z)}{q_X(z)}
   =\frac{q_{X+Y}(z)}{z}
           \left(\frac{q_X(z)}z\right)^{-1}
                           (1+\Delta^2 H_z(X,Y)).
\]
Thus the images \(q_X(P_I)\), \(I\ne0\), belong to \(B[[X]]\)
by reading off \(Y^I\). For \(|I|\ge N\) they are divisible
by \(\Delta^2\) there. Indeed the terms from \(q_{X+Y}\)
use only coefficients of total degree at least \(|I|\), and
in the branch identity the middle factor is independent of
\(Y\). Dividing by \(q_X(\Delta)^2\) proves preservation of
all the remaining generators of \(B\).
\end{proof}

\subsection{The induction with an analytic motion}

\begin{theorem}[Reduction to the analytic motion]\ResultNode{Reduction to the analytic motion}\label{fr:analytic}
At positive corank assume local monomialization at \(\eta\)
and the formal chart assertion in smaller corank. Suppose
there exists a map \(\Phi\) as specified before
Lemma~\ref{fr:poly}, with the stated uniform estimates.
Then the formal chart assertion holds for the data in question.
\end{theorem}

The new model of Theorem~\ref{fr:algebra} serves two purposes.
It supplies a coefficient ring for the induction at the pushed
point. It also makes the push a coefficient maximum at the
lower point, which will let us use descent. These points can
have different centres even on this first affine model.

\begin{proof}
Apply the preceding constructions, using a chart \(S_0\)
adapted to all the initial requests of
Theorem~\ref{fr:successor}(1). We specify the estimates from
the previous section which remain valid with endpoint one and
with \(\tau\) no longer preserving that chart.

\paragraph{Convergent words.}
The extension of Lemma~\ref{fr:strictwords} needed here permits
\(\tau\) and any of the strictly bounded axes in the same finite
word. In the proof by induction on word length, consider the
new case where the innermost letter is \(\tau\). The outside
word \(W\) has coefficient bound one on \(S_0\) on a slightly
enlarged polydisc, as proved there using affine generators and
unit denominators. Each of the finitely many polynomial
increment coefficients of \(\tau\) on \(S_0\) is small, so
its image by \(W\) stays small on a slightly enlarged polydisc.
Thus the Taylor substitution with these transformed increments
converges even if the new radius also exceeds one slightly.
The increments have norm bounded by one common number below
one there. On \(S_0\) this gives bound one, with a uniform
strict bound for the terms involving the new variables. In
degree zero of these variables the old bound on the ground
remains. At the original radii the positive terms are individually
strict on every field argument by the coefficient inequalities
in each application. As in that lemma one passes to fractions
by strict dominance of the constant on each denominator.
This proves the required extension.

\paragraph{The raised point.}
Use \(P_t\) by convergence on \(S_0\) and passage to fractions,
and denote the induced valuation by \(\xi\).
The rank, thickness and basis arguments preceding
\eqref{fr:equations} now hold by convergence on \(S_0\).
In particular if every positive term on \(S_0\) were bounded by
the input norm at \(t\), this bound would pass to the field
and contradict the endpoint calculation of Lemma~\ref{fr:poly}.
Choose \(t>1\) close enough for all former finite centre, norm
and upper-endpoint tests, including the centre on \(S\) and
the norms of its branch parameters.

Theorem~\ref{fr:correspondence} gives preservation of \(\xi\)
under the old maps and the axes at their former radii. For
clarity the bounds on \(U_t\) there use the common bound for
\(\tau\) on any one centred local model, just verified.
The series for \(V_t\) on \(S_0\) converge by the enlarged
coefficient estimate and the old bound on \(\beta\).
The proof allows relation coefficients over \(H\), since the
base field \(H_t\) contains \(H\) and the reduction to the
free basis uses only their bounded norms.
For \(\tau\) itself the approximate addition test on a finite
basis in \(S_0\) works at \(t,t\) by convergence of the
double word. Thus \(\tau\) preserves \(\xi\) at \(t\), by
the self-comparison in Corollary~\ref{fr:several}.

Use Proposition~\ref{fr:near} for the strictly bounded axes
below cap, with the several-parameter basis estimate and the
convergent words just proved. As in
Theorem~\ref{fr:successor} choose the logarithmic volume
tests and the factor \(\lambda\) controlling the second
enlargement. The triple words used on a finite set of affine
generators in that argument are covered by the same convergence
calculation. All restrictions on \(t\) may be imposed together.
In particular take \(t\) and \(u\) as in
Theorem~\ref{fr:algebra}.

\paragraph{A common model.}
Give \(L=K(u)\) both Gauss valuations extending \(\eta,\xi\).
On \(S\), \(\tau\) converges at \(t\) by the bounds on its
increments and Taylor substitution, and computes \(P_t\) by
clearing denominators over \(S_0\). Hence on \(S[u]\)
\[
                     |f|_\xi=\max_I |[X^I]q_X(f)|_\eta .
\]
Indeed the additional factor \(u^{-|I|}\) contributes
\(t^{|I|}\) to the norm of each coefficient. For a polynomial
in \(u\) the distinct exponents stay distinct in a fixed
coefficient. Both valuations are bounded on \(B\) of
Theorem~\ref{fr:algebra}. For \(\eta\) this was proved there.
For \(\xi\), the coefficient maximum on \(B\) at \(\eta\)
exists by noetherianity and gives a multiplicative norm
which agrees on \(S[u]\), hence on the field. This proves
boundedness on \(B\) and shows that the centre of \(\xi\)
is a generalization of that of \(\eta\).

Replace \(B\) by its normalization. Both valuations are still
centred, and \(q_X\) and the variable torus still act there
by the normalization argument of Lemma~\ref{fr:stability}.
Their constant terms are the identity, so they preserve every
localization as series maps. The same coefficient calculation
gives the same ordering of the two centres on this normalization.
The ring is essentially of finite type and has a finite
presentation by generators over \(S\), since normalization is
finite for these rings. Its elements have denominators over
\(S[u]\) dividing powers of \(u\Delta\), by normality after
inverting that element.

\paragraph{Application and descent.}
Apply the induction on \(L\) at \(\xi\) to the old maps, the
torus of \(u\) and \(q_X\), and to the old axes fixing \(u\),
with the caps and \(\lambda\) of Theorem~\ref{fr:successor}.
The Gauss extension fixes the corank. The centred model of \(q_X\)
is the localization of the normalized algebra just constructed,
and the coefficient bound follows from that of \(\tau\) at \(t\).
Take as affine input a finite presentation before localization
of this algebra over \(k\). More explicitly take an affine
presentation of \(S\) at its centre and append the finite
algebra generators of the normalization over \(S\).
Include \(u\), the branches of \(S\) and the volume tests
among the requests. The inductive chart \(C_1\) on a further
Gauss extension by \(v\) has monomial denominators over the
local ring \(D_4\) of the normalized algebra with \(v\) adjoined,
at the centre of \(\eta\). Indeed this ring is contained in
\(C_1\), since denominators inverted there have norm one
also at \(\xi\), by the ordering of centres. The denominator
property over the affine input continues to work over this
larger ring.

Apply the normalized blowup argument of
Lemma~\ref{fr:harbour} over \(D_4\), with \(q_X\) and the
variable tori. The argument with several moving parameters
at the end of Corollary~\ref{fr:several} needs only that
\(D_4\) be normal, that these maps preserve it, that \(q_X\)
fix \(u\) and that the coefficient maximum on it be the raised
valuation. These conditions hold. The maximum gives the Gauss
extension to \(v\) by exchanging maxima, then passes to the
localization by unit inversion. Thus \(C_1\) is the localization
of a regular ring \(C\) at \(\eta\) with the same branches,
and the old parameters of \(S\) that were branches remain
monomials by the unchanged norms. The residue computation in
that corollary uses \(t^{\mathbb Z}=(1/t)^{\mathbb Z}\)
and gives exactly the required residue degree.

Every denominator over \(D_4\) can be cleared to one over
\(S[u,v]\) by powers of \(u\Delta\) and by the norm-one
denominators of localization. These are all monomials on
\(C\). Return to \(A[u,v]\) by composition. For the other
actions use \(C=C_1\cap C[1/u]\) and these denominators,
as in Theorem~\ref{fr:criterion}. Finally the volume test of
Theorem~\ref{fr:successor} applies unchanged to the two
orders of the scaled maps. The coefficients on a test from
\(K\) simply have \(t^{|I|}\) as the weight from \(u^{-|I|}\).
This returns the witnesses and completes the induction step.
\end{proof}

The remaining hypothesis of this theorem is the existence
of \(\Phi\) with the stated simultaneous estimates. A single
ordinary coordinate translation gives the strict movement
and failure of a uniform bound. It does not provide the
required comparisons with the other motions.
\sectionbreakifneeded
\section{Why the group on a fibre is nilpotent}\label{gl:fibregroup}

The coordinate actions of a frame need not commute. On the fibre where
all leading terms are fixed, their conjugates can nevertheless be
controlled by a finite central series. Two bounds enter for different
reasons. The number of independent coefficients needed to describe a
permutation bounds the length of a strictly decreasing chain of groups.
The number of field elements one must fix to leave only finitely many
embeddings bounds the exponent. We prove both bounds, including the
case in which the constants move.

\subsection{The parameters of an orbit}
Let \(\kappa\) be algebraically closed of infinite transcendence degree
over \(L\), and let \(\Gamma\) act through the full group
\(\operatorname{Aut}_L\kappa\) on the coefficients. Write
\(\langle A\rangle\) for the relative algebraic closure of \(L(A)\)
and \(d(C/A)\) for the transcendence degree of \(C\) over \(L(A)\).
All parameter sets have finite rank \(d(A/\varnothing)\), though they
may be infinite. Put \(C\perp_A B\) if \(d(C/A)=d(C/AB)\), where
juxtaposition of parameter sets denotes union. For an action of
\(\Gamma\) on a set, \(A\) \emph{supports} \(y\) if the pointwise
stabilizer \(\Gamma_A\) fixes \(y\).

\begin{lemma}[Least parameters]\ResultNode{Least parameters}\label{gl:support}
Every element with a finite-rank support has a least closed such
support \(S_y\), contained in \(\langle D\rangle\) for every support
\(D\). It satisfies \(S_{\sigma y}=\sigma S_y\).
Over a closed \(A\), an orbit has just one orbit over \(AB\) among
its elements whose supports are independent of \(B\) over \(A\).
\end{lemma}

\begin{proof}
Here are the three facts on which the argument depends. They also
give the lemma for any matroid with a group preserving its geometry,
using relative rank for \(d\).

\emph{Free placement.} One may move \(C\) over \(\langle A\rangle\)
to be independent of \(B\). Send a transcendence basis to a fresh
one. An isomorphism of subfields of finite rank over \(L\) fixing
\(L\) extends to an automorphism by matching the remaining
transcendence bases, of the same infinite cardinality, and extending
to algebraic closures.

\emph{Stationarity.} If \(A\) is closed and \(C,\sigma C\) are
independent of \(B\) over \(A\), with \(\sigma\in\Gamma_A\), one
can agree with \(\sigma\) on \(C\) while fixing \(AB\).
Indeed, for \(D=\langle AB\rangle\) and a finite tuple \(c\) from
\(C\), independence is equivalent to
\[
                 D\otimes_A A[c]\xrightarrow{\ \sim\ }D[c].
\]
The source is a domain since \(A\) is algebraically closed. Its
dimension is \(\operatorname{trdeg}_A A(c)\), unchanged by the
extension, and a proper prime quotient would decrease that dimension
(\cite{Stacks}, \stacks{0FWF}, \stacks{00P0}, \stacks{00P3},
\stacks{06RP}). Thus the map fixing \(D\) and carrying \(c\) to
\(\sigma c\) respects precisely the same relations. Pass to the
union and apply extension.

\emph{Intersection.} Suppose \(A,B\) are closed in \(D\), and \(C\)
is independent of \(D\) over each. Replace \(D\) by its closure.
For each finite \(c\) and degree bound the space of polynomial
relations over \(D\) is defined over \(A\) and over \(B\) by the
tensor test. Its unique reduced echelon matrix has entries in
\(A\cap B\). This gives the tensor test over that algebraically
closed intersection, hence \(C\perp_{A\cap B}D\).

Now suppose closed supports \(A,B\) satisfy
\(d(\sigma B/B)\le d(B/A)\) for every \(\sigma\in\Gamma_A\).
Move \(B\) to \(B'\perp_A B\) by such a \(\sigma\). Then
\[
       d(B'/AB)=d(B/A)\ge d(B'/B)\ge d(B'/AB).
\]
By intersection \(B'\perp_C AB\) for \(C=A\cap B\), giving
\(B\perp_C A\). To see that \(C\) supports \(y\), take
\(g\in\Gamma_C\). Move \(B\) once more over \(A\), to a support
\(B''\perp_A g^{-1}A\). Transitivity gives
\(B''\perp_C A g^{-1}A\). Thus both \(B''\) and \(gB''\) are
independent of \(A\) over \(C\). By stationarity some \(u\in\Gamma_A\)
agrees with \(g\) on \(B''\). Both \(u\) and \(u^{-1}g\) fix \(y\).

Choose a closed support \(A\) of minimal rank and among its images
\(B\) under the stabilizer of \(y\) maximize \(d(B/A)\).
Every \(\sigma\in\Gamma_B\) fixes \(y\), so
\(d(\sigma A/A)\le d(B/A)=d(A/B)\).
The preceding argument in reverse order makes the intersection
a support. Minimality gives \(A=B\). Thus the maximum is zero and
the stabilizer preserves \(A\) setwise. Move \(A\) independently
of itself over any support \(D\). It stays fixed, whence
\(d(A/D)=0\). This proves leastness and covariance. Stationarity
applied to least supports gives the last assertion.
\end{proof}

\subsection{From generic ratios to a central series}
Suppose \(\Gamma\) acts by automorphisms on a group \(G\) and
all its elements have supports of rank at most \(m\). Write
\(r_A(x)=d(S_x/A)\), and use independence of elements to mean
independence of their supports. For a closed \(A\) set
\[
 O_A(g)=\Gamma_A g,\qquad
 H_A(g)=\langle xy^{-1}\mid x,y\in O_A(g)\rangle .
\]
We call a group of the latter form \emph{connected}. This use of
connectedness refers only to the coefficient action. Since
\(S_{xy}\subseteq\langle S_x S_y\rangle\) and
\(S_{x^{-1}}=S_x\), either multiplication by \(x\) preserves rank
over a base containing \(S_x\).

\begin{proposition}[Generic elements]\ResultNode{Generic elements}\label{gl:generic}
If \(H=H_A(g)\), let \(e=\max_{h\in H} r_A(h)\).
Over every larger closed base \(B\) the same maximum is attained
and the elements attaining it, called generic over \(B\), form one
orbit. Every member of \(H\) is a ratio of two such elements.
In particular \(H=H_B(u)\) for any generic \(u\). Also
\(H=H_B(g')\) for any \(g'\in O_A(g)\) independent of \(B\)
over \(A\).
\end{proposition}

\begin{proof}
Take \(O=O_A(u)\) for \(u\) of rank \(e\) in \(H\). For any orbit
\(O\) the elements \(h\) such that \(hx\in O\) for one
\(x\in O\) independent of \(h\) form a subgroup \(T(O)\).
Indeed one witness works for all such \(x\) by stationarity.
To multiply two elements choose \(x\) independent of both together.
After the first multiplication its rank over their two supports
is unchanged and it is still in \(O\), so the second multiplication
is allowed. For the inverse take \(hx\) as witness.

The essential observation works for any \(O\). Take \(a,a'\) in
a common \(A\)-orbit and \(x\in O\) with \(a,x,a'\) independent
as a triple over \(A\). If \(r_A(a'a^{-1}x)\le r_A(x)\), then
\(a'a^{-1}\in T(O)\). In fact \(b=a^{-1}x\) satisfies
\[
 r_A(x)=r_{AS_a}(b)\le r_A(b)
       =r_{AS_{a'}}(a'b)\le r_A(a'b)\le r_A(x).
\]
Thus \(b\) is independent of \(a\) as well as \(a'\). Carrying
\(a\) to \(a'\) over \(A S_b\) carries \(x\) to \(a'b\).

For our maximal orbit the bound holds whenever \(a,a'\in O_A(g)\).
For an arbitrary such pair insert a third independent of both
and factor their ratio into two independent ratios. This proves
\(H\subseteq T(O)\), and a witness gives the opposite inclusion.
Consequently if \(h\in H\) and \(x\in O\) is independent of \(h\),
then \(h=(hx)x^{-1}\) is a ratio in \(O\). For \(h\) of rank \(e\)
this pair is independent since \(r_{AS_x}(hx)=e\). All independent
ordered pairs in \(O\) are conjugate under \(\Gamma_A\), by
stationarity. Comparing with the pair for \(u\) shows \(h\in O\).

Free placement and stationarity now give the same assertions over
\(B\), by choosing \(x\) independent of \(B S_h\) over \(A\).
It follows that \(e=\min_C\max_{h\in H}r_C(h)\), by enlarging
\(C\) to contain \(A\). Call this integer \(\dim H\).
Nested connected subgroups of equal dimension coincide, since a
generic of the smaller over a common base generates both by ratios.
Finally express \(u\) as a product of ratios from \(O_A(g)\)
and move the entire tuple independently of \(B\) over \(A\).
All factors now come from \(O_B(g')\), while the product has rank
\(e\) over \(B\). Equal dimension gives the last assertion.
\end{proof}

\begin{proposition}[Connected subgroups]\ResultNode{Connected subgroups}\label{gl:connected}
Strict inclusion increases dimension, which is at most \(m\).
Finite connected groups are trivial. The subgroup generated by
any collection of connected subgroups is connected and is generated
by finitely many of them. If \(H\) is connected, then for every
subgroup \(J\) and positive integer \(q\) so are
\[
 [H,J],\qquad
 \Phi_q(H)=\langle h^q\mid h\in H\rangle[H,H].
\]
In forming \([H,J]\) one may restrict the second entry to a finite
set in \(J\). A connected solvable group of exponent dividing a
power of a prime \(p\) is nilpotent of class at most its dimension.
\end{proposition}

\begin{proof}
The dimension statements follow from Proposition~\ref{gl:generic}.
For a finite group put the supports of all elements in the base.
The single generic orbit of a connected group of dimension zero
is then a singleton.

Over a common base \(A\), choose independent generics \(a,b\) of
two connected groups. Their join is \(H_A(ab)\). Indeed, allow
\(a\) to take two prescribed generic values, choosing a common \(b\)
independent of both. The two products are conjugate under
\(\Gamma_A\), so their ratio gives the first group. Varying \(b\)
gives the second up to conjugation by a member of the first.
Now take a finite join of largest dimension.

Fix \(b\in J\), let \(f(x)=xbx^{-1}b^{-1}\), and put \(D=H_A(f(u))\)
for a generic \(u\) of \(H\) over a defining base containing
\(S_b\). For any \(h\in H\) one can compute \(D\) using generics
over \(\langle AS_h\rangle\), by the last assertion of
Proposition~\ref{gl:generic}. Left multiplication by \(h\)
permutes these generics. Since \(f(hx)=hf(x)h^{-1}f(h)\),
\(h\) normalizes \(D\).
For \(x\) generic over \(A\), the coset \(Dxbx^{-1}\) is independent
of \(x\). It is fixed by conjugation by \(h\), as one sees by
taking \(x\) generic over \(AS_h\). Conjugating by \(x^{-1}\)
identifies this coset with \(Db\), so \(f(h)\in D\) for every
\(h\). This proves the commutator assertion by taking the join over
\(b\). For powers take the join of \([H,H]\) and \(H_A(u^q)\).
In the abelianization this contains the \(q\)-th power of every
generic ratio, hence of every element of \(H\).

Finally take the lower central series of \(H\). Its terms are connected.
A stable nontrivial term \(C\) would satisfy \(C=[C,H]\), using just
a finite set \(S\) of second entries. The subgroup \(P=\langle S\rangle\)
is a finite \(p\)-group. Indeed a finitely generated solvable group
of bounded \(p\)-power exponent has finite abelianization of \(p\)-power
order. Its derived group, of finite index, is finitely generated by
Schreier's lemma, so induction on derived length applies.
For \(V=C/[C,C]\) this gives \(V=IV\), with \(I\) the augmentation
ideal acting by conjugation. Modulo \(p\), \(I^{|P|}=0\)
by the finite \(p\)-group theorem \cite[Theorem 2.32]{glSimon}.
Hence \(V=pV\), impossible for a nonzero group of bounded
\(p\)-power exponent. A solvable perfect \(C\) is trivial.
All nontrivial terms therefore decrease strictly in dimension.
\end{proof}

The last argument only needs solvability, bounded \(p\)-power
exponent and \(C=[C,H]\) with finitely many second entries.
For abelian \(C\) one can even drop solvability if those entries
act by commuting operators. Their differences from the identity
are nilpotent modulo \(p\), hence nilpotent on \(C\). In general,
if \(W\le V\) is stable under finitely many commuting nilpotents
\(T_i\) with \(T_i^{e_i}=0\), then \(V=W+\sum T_iV\) forces
\(V=W\). On \(V/W\) iterate the equality more than
\(\sum(e_i-1)\) times. The subgroup condition matters. In
\(\mathbb Z/9\), multiplication by \(3\) preserves the proper set
\(\{0,1,2,3,6\}\), which meets every coset of its image.

\subsection{Fixing one field element at a time}

Take the Hahn field \(\Omega=\kappa((t^{\mathbb R}))\) of
\S\ref{fr:hahn}, with \(\kappa\) algebraically closed of
characteristic \(p>0\). Let \(K/k\) be finitely generated of
transcendence degree \(n\), and fix an embedding \(P:K\to\Omega\)
over the constants \(k\subseteq\kappa\). Choose \(\kappa_0\)
containing the coefficients of \(P(K)\), with
\(\kappa/\kappa_0\) of infinite transcendence degree.

Take embeddings \(Q\) with \(Q(a)\equiv_*P(a)\) for all \(a\).
Identify \(Q,Q'\) when
\[
        \sup_{a\in K^\times}
        \frac{|Q(a)-Q'(a)|}{|P(a)|}<1.
\]
Use either embeddings over \(k\), or embeddings satisfying
\(\sup_{a\in k}|Q(a)-a|<1\) when \(k\) has finite \(p\)-basis.
Let \(X\) be the resulting set of classes, \(o=[P]\), and \(N\)
the group of automorphisms of \(\Omega\) preserving every leading
term and satisfying the corresponding condition on \(k\). Write
\(G\) for the group of \(N\)-equivariant permutations of \(X\).
Coefficient automorphisms over \(\kappa_0\) act by conjugation.
Set \(m=n\) in the first case and \(m=n+d_p(k)\) in the second.

\begin{theorem}[Displacement on the leading-term fibre]\ResultNode{Displacement on the leading-term fibre}\label{gl:hnil}
Every element of \(G\) has support of rank at most \(m\) over
\(\kappa_0\). Every connected subgroup is nilpotent of class
at most \(m\) and exponent dividing \(p^m\).
\end{theorem}

The idea is to lift a generic permutation to an automorphism of
the ambient field, then inspect the first coefficient of one
coordinate which is not fixed by the parameters. Above that scale
all generic lifts agree. Below it every error can be corrected.
The quotient at the scale itself is additive in characteristic \(p\).

\begin{proof}
By Proposition~\ref{fr:lead}, \(N\) acts transitively, since the
extension of \(P(a)\mapsto Q(a)\) already has the required
restriction to \(k\). Thus evaluation at \(o\) embeds \(G\) as a
set in \(X\), equivariantly for the coefficient group. Every
automorphism in \(N\) fixing \(P(K)\) fixes \(\gamma o\) for
\(\gamma\in G\). In the fixed case Corollary~\ref{fr:support}
gives the bound.

In the moving case prefix a transcendence basis of \(K/k\) by
a \(p\)-basis \(b\) of \(k\). In the proof of
Corollary~\ref{fr:support} truncate the images of this longer list.
The automorphisms used fix \(k\) and \(P(K)\). For a resulting
representative \(Q\), write \(a=\sum_{I<q}a_I^qb^I\) in \(k\),
\(q=p^j\). Then
\[
 \left|Q(a)-\sum_{I<q} a_I^qQ(b)^I\right|
 \le \left(\sup_{c\in k}|Q(c)-c|\right)^q .
\]
Thus the final complete algebraically closed Hahn subfield contains
\(Q(k)\), hence \(Q(K)\). The same calculation shows that a member
of \(N\) fixing \(b\) fixes \(k\) pointwise.

For \(T\subseteq K\) let
\[
 F_T=\{(\gamma,g)\in G\times N:\gamma go=o,\quad
                              g|_{P(T)}=1\},\qquad H_T=\mathrm{pr}_1 F_T .
\]
The two actions commute, so these are groups. Transitivity gives
\(H_\varnothing=G\). For \(T\) containing the chosen list,
\(H_T\) is finite. Indeed \(\gamma o=g^{-1}o\), and there are
only finitely many images of \(P\) over the fixed field \(P(k(T))\).

Let \(J\le H_T\) be connected and \(z=P(a)\). Impose the additional
condition \(|g(z)-z|\le r\) on \(F_T\), obtaining a subgroup
\(F(r)\). We claim that some \(r\ge0\) satisfies
\[
 J\subseteq\mathrm{pr}_1 F(r),\qquad
 |e|<r\ \Longrightarrow\ \exists(1,h)\in F_T,\quad h(z)=z+e .
\]
Take \(\gamma\) generic in \(J\) over a closed defining base \(A\)
and \((\gamma,g)\in F_T\). Put \(w=g^{-1}z\).
Let \(r\) be the norm of the first term of \(w\) with coefficient
outside \(A\), or zero if none exists. For any two coefficient
automorphisms fixing \(A\), the two images \(g_1,g_2\) of \(g\)
satisfy
\[
   |g_1g_2^{-1}z-z|=|g_2^{-1}z-g_1^{-1}z|\le r.
\]
The corresponding generic ratios exhaust \(J\) by
Proposition~\ref{gl:generic}. If \(|e|<r\), the distance of \(w\)
to \(A((t^{\mathbb R}))\) is at least \(r\).
Corollary~\ref{fr:support} moves \(w\) to \(w+g^{-1}e\) by some
\(u\in N\) over that subfield. It fixes \(o\), hence
\(g^{-1}o=\gamma o\), and fixes \(g^{-1}P(T)=P(T)\) pointwise.
Take \(h=gug^{-1}\). This proves both claims.

On \(F(r)\), displacement \(g(z)-z\) modulo elements of norm
\(<r\) is additive, since \(g\) preserves leading terms. At
\(r=0\) take the modulus to be zero. Its kernel projects into
\(H_{T\cup\{a\}}\). Indeed for a lift \((\eta,v)\) in the kernel
choose the correcting \(h\) with \(h(z)=v^{-1}z\), using the
identity at zero radius. Then \((\eta,vh)\) fixes the extra
coordinate. Since the target has exponent \(p\), lifting the
generators gives
\[
                         \Phi_p(J)\subseteq H_{T\cup\{a\}}.
\]
Iterate through the \(m\) entries. Each group remains connected
by Proposition~\ref{gl:connected}, and the last is finite, hence
trivial. This proves solvability and the exponent bound. The same
proposition gives the class bound.
\end{proof}

\subsection{The stabilizer of a class}\label{gl:actual}

The coefficient group depends on a choice of Hahn coordinates.
We now remove that choice. Take \(Y\) to be all uniform-nearness
classes of isometric embeddings in either convention, without the
leading-term restriction. Let \(\mathcal A\) be all isometries
of \(\Omega\) subject to the same ground condition and
\(\Gamma=\mathcal A_o\). Here \(o\) may be any class in \(Y\).
Write \(L\) for the residue field of a representative \(P\).
An element of \(\Gamma\) acts trivially on \(L\). Conversely
every \(\tau\in\operatorname{Aut}_L\kappa\) lifts to \(\Gamma\)
by Proposition~\ref{gl:liftres} with the identity on \(P(K)\).
In the moving case fixing \(P(k)\) gives the same uniform estimate
on \(k\) by comparison with \(P\). More generally, that proposition
matches any two embeddings by an isometry with prescribed compatible
residue action, using the isometry between their images. The residue
field has rank at most \(n\) over \(k\), by lifting independent residues
and applying \cite[Lemma 2.5]{eqK} over \(P(k)\).

\begin{corollary}[Intrinsic support bound]\ResultNode{Intrinsic support bound}\label{gl:resbound}
An element of \(Y\) fixed by the kernel of the residue action of
\(\Gamma\) has support of rank at most \(m\) over \(L\). On the
leading-term fibre of \(o\), take the subgroup of \(N\)-equivariant
permutations with finite-rank support for this action. Its connected
subgroups satisfy the same class and exponent bounds as in
Theorem~\ref{gl:hnil}.
\end{corollary}
\begin{proof}
Conjugate by a leading-term preserving automorphism to arrange that
\(P(K)\) has coefficients in an algebraically closed \(\kappa_0\)
of rank at most \(m\) over \(k\). This normalization itself
needs neither infinite transcendence degree of \(\kappa/k\)
nor finite generation of \(K/k\). Indeed start the truncation procedure
over the algebraic closure of \(k\) in \(\kappa\) with the list for
\(P\) itself. At most one new coefficient is adjoined at each
step. Thus \(\kappa_0\) is algebraic over \(k(D)\) with
\(\#D\le m\). This changes no residue coordinates. For arbitrary
\(P\) in the moving case the proof of Theorem~\ref{gl:hnil} works
unchanged with \(P(b)\) in place of \(b\), since fixing \(P(b)\)
and moving \(k\) uniformly implies fixing \(P(k)\) by the same
\(p^j\)-power expansion.

For \(y\in Y\) fixed by the kernel, all leading-term preserving
automorphisms fixing \(P(K)\) fix \(y\). Thus the truncation applied
to a representative of \(y\) over \(\kappa_0\) puts its coefficients
in a closed \(B\) of rank at most \(m\) over \(\kappa_0\). If
\(g\in\Gamma\) induces the identity on \(B\), the coefficient lift
of its residue action fixes both representatives. It differs from
\(g\) by an element of the kernel. Hence \(B\) supports \(y\)
for \(\Gamma\). In particular \(y\) has a least support over \(L\).
Move it independently of \(\kappa_0\) over \(L\). The bound just
proved over \(\kappa_0\) applies to the translated point, so its
rank over \(L\) is at most \(m\). This part requires only finite
transcendence degree of \(K/k\).

Evaluation at \(o\) is injective and \(\Gamma\)-equivariant,
so the same proof applies to supported permutations. Enlarge the
defining base of a connected subgroup to include \(\kappa_0\)
and take a generic element over this base. Its orbit under the
base stabilizer is exactly its coefficient orbit, since lifts differ
by the kernel. Ratios recover the subgroup by
Proposition~\ref{gl:generic}. Apply Theorem~\ref{gl:hnil}.
\end{proof}
\subsection{Constants and changes of the parameter field}

For a comparison of two families we will need both the field of
definition of an additive relation and the freedom to choose some
additional parameters independently. We record the exact field
hypotheses for these two operations.

\begin{lemma}[Coefficients and connected images]\ResultNode{Coefficients and connected images}\label{mx:orbitfields}
Let \(\kappa/L\) be as in Lemma~\ref{gl:support}, of characteristic
\(p>0\). For any \(S\subset\kappa\) the field fixed by
\(\Gamma_S\) in \(\kappa\) is the perfect closure of \(L(S)\).
If \(B\) is closed of finite rank and
\(\sigma x-x\in B\) for all \(\sigma\in\Gamma_B\), then \(x\in B\).

For groups as in Proposition~\ref{gl:connected}, a homomorphism
equivariant under \(\Gamma_S\) for a finite-rank \(S\) carries
connected subgroups to connected subgroups of no larger dimension.
Every subgroup \(T\) has a largest connected subgroup \(T^0\),
preserved by all elements of \(\Gamma\) preserving \(T\). If \(T\)
is stable under \(\Gamma_B\) then \(\sigma(t)t^{-1}\in T^0\)
for \(t\in T,\ \sigma\in\Gamma_B\). If a connected subgroup lies
in a finite union of right cosets of such a \(T\), it lies in \(T\).
\end{lemma}

\begin{proof}
A purely inseparable root over \(L(S)\) is unique. An algebraic
element outside the perfect closure can be sent to a different
conjugate, by fixing a transcendence basis and extending to
algebraic closures. A transcendental element can be included in
a transcendence basis and translated by one. This proves the
fixed field assertion. For \(x\notin B\) one can even send \(x\)
to \(x^2\) over \(B\), since replacing it by its square still
gives a transcendence basis. The difference is transcendental
over \(B\).

Enlarge a closed defining base of a connected \(C\) to a closed
finite-rank \(D\) containing \(S\). By Proposition~\ref{gl:generic},
\(C=H_D(u)\) for a generic \(u\). Its image under the homomorphism
\(f\) is \(H_D(f(u))\), and for \(x\in C\) the field
\(\langle D S_x\rangle\) supports \(f(x)\). Hence
\(r_D(f(x))\le r_D(x)\le\dim C\). Proposition~\ref{gl:connected}
applied to the join inside \(T\) gives \(T^0\). Transport by
\(\sigma\) takes \(H_D(u)\) to \(H_{\sigma D}(\sigma u)\),
proving invariance. For \(T\) stable over \(B\), each \(H_B(t)\)
lies in \(T\). Finally enlarge a defining base of \(C\) to include
\(B\) and the supports of all the coset representatives. The
generic orbit of \(C\) now lies in one \(Tt\). Its ratios exhaust
\(C\), and all belong to \(T\). In particular a finite connected
group is trivial.
\end{proof}

Thus finite-dimensional spaces of coefficient arrays invariant
under \(\Gamma_S\) have bases over the stated perfect closure.
The unique reduced echelon matrix of a basis is fixed entry by
entry. In particular, to find an additive relation on specified
coordinates of a connected vector subgroup it suffices that those
coordinates be dependent at its generic point over a closed
defining field. Indeed the group is irreducible algebraic by
Lemma~\ref{fr:vectors} below, and the generic orbit is dense.
For the latter assertion, the echelon test descends its ideal
degree by degree to the closed field, over which rank of a tuple
is transcendence degree. The closure of the projected group is
then a proper subgroup. A polynomial of least degree vanishing
there is additive, by the subtraction argument in that lemma.
The same echelon test on the bounded degrees gives descent for
these additive characters.

There is also a useful kernel test, valid without polynomiality.
Suppose a homomorphism \(f\colon(\kappa^e,+)\to G\) is equivariant over a closed
finite-rank \(B\), with \(G\) as in Lemma~\ref{mx:orbitfields}.
If \(r_B(f(x))=e\) somewhere, then
\(\ker f\subset B^e\). Indeed
\(S_{f(x)}\subseteq\langle Bx\rangle\), so equality of ranks
makes \(x\) generic and \(\langle B S_{f(x)}\rangle=\langle Bx\rangle\).
The latter identity therefore holds at every generic tuple.
Given \(z\in\ker f\), choose \(x\) generic over \(B,z\). Applying
the identity to \(x,x+z\) puts \(z\) in \(\langle Bx\rangle\)
and hence in \(B^e\) by independence. In particular no nonzero
additive polynomial line can lie in this kernel, since a nonzero
coordinate would be surjective. It is enough that the image have
dimension \(e\), by the generic rank formula and the bound
\(r_B(f(x))\le e\).

\begin{corollary}[Isometries over a field of finite transcendence degree]\ResultNode{Isometries over a field of finite transcendence degree}
\label{mx:finhahn}
In the Hahn field \(\Omega\) of \S\ref{fr:hahn}, let \(k\) be any
constant subfield and \(\kappa\) algebraically closed of infinite
transcendence degree over \(k\). Every isometric \(k\)-embedding
of an intermediate field \(D\) of finite transcendence degree
extends to an isometric \(k\)-automorphism of \(\Omega\). Finite
Gauss tuples over \(D\) exist at all prescribed positive radii.
\end{corollary}
\begin{proof}
The residue field of \(D\) has finite transcendence degree over
\(k\), since lifts of independent residues are independent.
The isomorphism of residue images extends by matching the
remaining transcendence bases and extending to algebraic closures.
Apply Proposition~\ref{gl:liftres}, using spherical completeness
and algebraic closedness from \S\ref{fr:hahn}. To realize radii
\(r_i\) put \(u_i=t^{-\log r_i}\). The residue field of \(D(u)\)
still has finite rank. Choose constants \(\xi_i\) algebraically
independent over it. For any nonzero polynomial divide
\(\sum a_I(u\xi)^I\) by one of the largest \(a_Iu^I\) in norm.
The result reduces to a nonzero polynomial evaluated at \(\xi\),
hence has norm one. This proves the Gauss rule, also for the
empty tuple. The field \(\kappa\) may be countable.
\end{proof}

For clarity, let \(K\) be such an intermediate field and \(a\)
a unit Gauss tuple. An ambient isometry over \(k\) fixing \(a\)
and preserving \(E=K(a)^{\mathrm h}\) in both directions
can be used either on \(\Omega\) or on \(E\). Here \(E\) denotes
the separably algebraic part of the closure of \(K(a)\).
Indeed \(K(a)\) is dense in \(E\), and \(E\) has finite
transcendence degree. A change of embedding on \(E\) therefore
extends to \(\Omega\) by Corollary~\ref{mx:finhahn}. Conversely
each ambient change restricts to such an embedding. Precomposing
with either sign of the given isometry and restricting to \(K\)
gives exactly the same pairs of embeddings in the two descriptions.

Here is the composition test in a form that also permits other,
possibly incomplete, parameter fields. At a class \(y=[Q]\)
let \(L_y\) be the residue image of \(Q(K)\). Suppose a positive
move at a residue tuple \(\alpha\) independent over \(L_y\) is
realized for every lift \(b\) of \(\alpha\) in the valuation ring
by an ambient change of embedding as above. Suppose the new
residue field is algebraic over a subfield of \(L_y(\alpha)\).
Assume at the inclusion of \(K\) that successive moves at jointly
unit Gauss \(b,c\) and the one move at \(b+c+\delta bc\) always
give uniformly near outputs, for a fixed bounded tuple
\(\delta\) in \(K\), with componentwise operations.
For \(\alpha,\beta\) jointly independent over \(L_y\) we obtain
\[
    M(\beta)M(\alpha)y=M(m)y,\qquad
    m=\alpha+\beta+\overline{Q(\delta)}\,\alpha\beta .
\]
Indeed \(\beta\) is legal after the first move. Choose lifts
\(b,c\) of \(\alpha,\beta\). The pair \(\alpha,m\) is also
independent, since the change in the second tuple is affine with
nonzero slopes over \(L_y(\alpha)\). Realize the three moves
using \(b,c,b+c+Q(\delta)bc\), respectively. Extend \(Q\) to an
ambient automorphism and apply its inverse to all three
realizations. This gives the comparison at the inclusion, and
transport back preserves uniform nearness. The proof only uses
realization of the positive moves. In particular it applies
independently at each index of a collection of families.
\clearpage
\section{Working over generic parameters}\label{fr:genericsec}

The comparison of two actions on a family of valuations
naturally gives equations over the \emph{residue field} of
the parameters. Coefficients can have poles at the origin.
We prove that a generic comparison suffices in
Theorem~\ref{fr:analytic}. In this form we can construct a
motion on a Gauss extension directly from a generic word,
without specializing the word to ground constants.

\subsection{The comparison on the generic fibre}

For an old map \(\beta_Y\) take its variables at unit radius.
An axis \(\alpha_i\) may also be treated this way by adjoining
a Gauss variable \(z_i\) at its endpoint \(s_i\) beforehand and
using \(\alpha_i(z_iY)\) fixing the new variables. Require,
as before, that the coefficient norm on \(K\) be at most
the input norm, and that the map preserve its own centred
local model \(B\). In this subsection assume also that
\(\beta_Y(f)\) is approximable in the sense of
Lemma~\ref{fr:eval} for \(f\in K\).

Let \(E\) be the completion of the fraction field of the bounded
series in \(Y\) over \(H=\widehat{(K,\eta)}\), with the
coefficient supremum norm. The inclusion \(K(Y)\subset E\)
is isometric for the unit Gauss norm. The image of any
approximable series is its generic value in
\(\widehat{K(Y)}\subset E\), by the approximation inequalities.
Let \(X\) be Gauss over \(E\) of common radius \(t\), and
\(Z\) another tuple of the same length \(e\). Consider equations
\begin{equation}\label{fr:genpol}
 Z_i^q=\sum_{j=1}^e a_{ij}X_j^q+
            \sum_{|I|<q} (b_{iI}X^I+c_{iI}Z^I),
                 \qquad 1\le i\le e ,
\end{equation}
where \(q\) is a power of \(p\), the coefficients belong
to the valuation ring of \(\widehat{K(Y)}\), and
\(|\det(a_{ij})|=1\). At \(t=1\) all roots are bounded.
At \(t>1\) each root is a Gauss tuple over \(E\) of common
radius \(t\). Indeed in either case \(\max |Z_i|\le t\)
by comparison with the top powers. At \(t>1\) the lower terms
are strictly smaller than \(t^q\). For a polynomial in \(Z\)
take its \(q\)-th power. Substituting the linear map with
matrix \(a\) in \(X_j^q\) gives exactly the weighted maximum,
since this linear substitution and its inverse are contractions.
The remaining terms are strictly smaller, proving the claim.

\begin{theorem}[A generic comparison suffices]\ResultNode{A generic comparison suffices}\label{fr:generic}
In Theorem~\ref{fr:analytic} the finite correspondence and
its root test for any old map may be replaced by
\eqref{fr:genpol} and
\[
   |\Phi_X\beta_Y(f)-\beta_Y\Phi_Z(f)|
                 \le c |f|_\eta\qquad(f\in K,\ c<1)
\]
on all roots at \(t=1\). The first expression uses the action
of \(\Phi_X\) on the coefficients of the generic value of
\(\beta_Y(f)\), fixing \(Y\). The second uses \(\beta_Y\)
on the coefficients of \(\Phi_Z\) and then evaluates at the
root. If the comparison is verified on \(K\) and the two
maps agree on a Gauss tuple adjoined to \(K\), both inducing
isometries on the enlarged field, the same comparison holds
on that field.
\end{theorem}

For the last assertion apply the estimate on polynomials
term by term and then use the quotient rule. Both expressions
in the test have the asserted meanings. Indeed the coefficient
action fixing \(Y\) is isometric on \(K(Y)\) for the Gauss
norm since \(\Phi\) preserves initial terms, hence extends
continuously to \(\widehat{K(Y)}\). The other coefficient
action is isometric on \(K\) and extends to \(H\).
The main point is to retain the inequality when enlarging
\(t\), where the first evaluation is no longer given by
continuity in the old field norm.

\begin{proof}
Take the polynomial approximation \(\tau\) of
Lemma~\ref{fr:poly}. The root estimate still holds with a
possibly larger \(c<1\), by the same uniform argument.
Specifically the bound for differences acting on \(K(Y)\)
passes from polynomials to quotients because the two coefficient
actions are isometric there, and then to the completion.
In particular the constant is fixed before prescribing the
volume bound on the chart \(S_0\). We use the following
refinement of the almost orthogonal basis argument.

\paragraph{A basis for both the ring and the field.}
Write \(z_1,\ldots,z_h\) for the entire coordinate tuple
of \(S_0\). Suppose its logarithmic determinant relative
to the reference basis of Lemma~\ref{fr:vol} has norm
\(>DM\) as in Lemma~\ref{fr:det}. Then the basis \(z^I\)
over \(p\)-powers, \(0\le I_j<p\), has estimate
\(D^{h(p-1)}\). In fact the determinant of
\((dz_i/z_i)_i\) has norm at least the chart determinant,
by dividing ordinary differentials by their bounded coordinates.
Cramer's rule expresses every \(df/f\) in that basis with
coefficients of norm at most \(1/D\), by the definition of
\(M\). Thus \(z_i\partial_i\), with \(\partial_i\) dual to
\(dz_i\), has operator norm at most \(1/D\). The projection
onto the \(z^I\) summand is
\[
         \prod_{i=1}^h\ \prod_{\substack{a\in\mathbb F_p\\a\ne I_i}}
                \frac{z_i\partial_i-a}{I_i-a}.
\]
It has norm at most \(D^{-h(p-1)}\), proving the estimate.
For \(f\in S_0\) the expansion \(f=\sum z^I f_I^p\) also
has \(f_I\in S_0\), by the ring basis property.

Fix \(c<c'<1\) and \(D_0<1\) so close to one that
\(c<D_0c'\) and \((c')^{p-1}<D_0\). By making \(D\)
sufficiently close to one before the polynomial approximation,
the basis estimate after pushing is at least \(D_0\) by
the several-variable proof of Lemma~\ref{fr:nearbase}.
The loss there raises the old estimate to the fixed power
\([K:K^p]p^e\). Keep the norms of the \(z_i\).

\paragraph{The two field maps.}
For \(f\in B\), the series
\[
       U_t(f)=\sum_J P_t(\beta_J(f))Y^J
\]
is well defined as a restricted series in \(X\) over \(E\).
Indeed \(\tau_X\) is uniformly bounded by one on \(B\)
on a slightly larger polydisc by the finite generator and
ground argument in Theorem~\ref{fr:analytic}. Hence grouping
coefficients in \(X\) gives tails tending uniformly to zero.
This is a homomorphism on \(B\), injective by its \(X\)-constant
term, and extends to the field. Its norm on \(B\) is exactly
\(\sup_J|\beta_J(f)|_\xi\), by commuting the two suprema,
where \(\xi=\xi_t\). At \(t=1\) it computes the generic
value in the hypothesis. To verify this use approximants
\(N,Q\) of \(\beta_Y(f)\). Applying \(\tau_X\)
coefficientwise to the error does not increase its coefficient
bound at \(1,1\), and the transformed denominator has norm
one. Thus \(U_1(f)\) is the limit of the transformed rational
approximants. In particular \(|U_1(f)|=|f|_\eta\).

At any simultaneous root put
\[
             V_t(f)=\sum_I\beta_Y(\tau_I(f))Z^I
                       \qquad(f\in S_0).
\]
The sum converges for all \(f\in S_0\). For \(t>1\) it has
norm \(|f|_\xi\) by the Gauss assertion for \(Z\), giving an
isometric field embedding from \((K,\xi)\). For \(t=1\)
use strictness of the increments to get norm \(|f|_\eta\).
For every fixed finite list from \(K\) the formula remains
valid after sufficiently small enlargement, by individual
overconvergence and clearing denominators in \(S_0\).

\paragraph{Retention of a finite test.}
For any finite list of nonzero elements from \(B\), at all
roots and all sufficiently close \(t>1\) one has
\[
            |U_t(f)-V_t(f)|\le D_0c' |f|_\eta .
\]
Here are the details of the continuity assertion.
The free basis and weighted norm calculation of
\eqref{fr:equations} works over the completed Gauss field
of \(X\) over \(E\). At \(t=1\) the triangularization
argument of Lemma~\ref{fr:roots} bounds a fixed power of
each difference in the free algebra norm, with any fixed
constant strictly between \(c\) and \(D_0c'\). For \(t\) close
to one, \(U_t(f)\) and \(V_t(f)\) admit uniform polynomial
approximations in \(X,Z\) with coefficients in \(E\), as just
proved. The remainder modulo \eqref{fr:genpol} of each
polynomial has norm a finite maximum of monomials in \(t\).
Consequently the power bound persists with constant \(D_0c'\).
Evaluating at any root and taking the corresponding real
root proves the claim.

This works for any finite list in the field by testing
numerators and denominators in \(B\) and retaining their old
norms at \(\xi\). In particular perform the test on the basis
monomials and on affine generators for \(S_0\).
On \(k\) the difference has a uniform bound strictly below
one. Indeed the \(X\)-positive terms of \(U_t\) have that
bound by the common strict bound on \(B\), and the
\(Z\)-positive terms of \(V_t\) by the uniform strict bound
on \(S_0\), while the constant terms are both \(\beta_Y(f)\).
All these assertions allow a single enlargement. Polynomial
operations on the affine generators now give a common
\(\lambda<1\) with \(|U_t(f)-V_t(f)|\le\lambda\) on the
entire ring \(S_0\). Indeed any denominator of norm one there
still has norm one under \(V_t\), hence under \(U_t\).

\paragraph{Removing the absolute error.}
On \(S_0\) subtract the two Frobenius expansions on the basis
\(z^I\). If \(\epsilon\) is an absolute error term in
\[
     |U_t(f)-V_t(f)|\le\max(c'|f|_\xi,\epsilon)
                                     \qquad(f\in S_0),
\]
one can replace it by \(\epsilon^p\). In fact the first
contribution
\((U_t-V_t)(z^I)V_t(f_I)^p\) is bounded by
\(D_0c' |z^I f_I^p|_\xi\). The other contribution is at most
\[
 |z^I|_\xi \max\big((c')^p |f_I|_\xi^p,\epsilon^p\big)
                  \le \max(c' |f|_\xi,\epsilon^p)
\]
using the basis estimate and \(|z^I|_\xi\le1\).
Start at \(\epsilon=\lambda\) and iterate. Hence \(U_t\)
has the same field norm as \(V_t\), by taking fractions.
The coefficient norm formula on \(B\) proves that \(\beta\)
preserves \(\xi\). This is exactly the conclusion needed in
the proof of Theorem~\ref{fr:analytic}.
\end{proof}

\subsection{Which formal actions enter the induction?}

We now restrict Problem~\ref{fr:fc} to a class containing the
actions of a frame and closed under the construction. Keep the
individual centred coefficient rings and unit-polyradius bounds.
Assume each old map \(\beta_Y\) is of one of the following
two types.
\begin{enumerate}
\item The map is carried as before Proposition~\ref{fr:family},
with the exact law there. For this argument the rational
generation clause of a carrier is unnecessary. One may take
a coefficient model containing the carrier. Require the
approximating denominators modulo powers of the small element
to have bounded coefficients and constant term one as in
Lemma~\ref{fr:eval}.
\item The map has polynomial increments in a regular coordinate
system with norms strictly below one. Its law at unit radius is
additive up to uniform nearness, in the precise sense
\[
 \|\beta_X\beta_Y(f)-\beta_{X+Y}(f)\|\le c|f|
                                    \quad(f\in K,\ c<1).
\]
The given coefficient model need not be this regular local ring.
\end{enumerate}
For type one the approximant conditions follow on a frame by
Lemma~\ref{fr:stability}. The carrier and the coefficient
model there are taken at the indicated centre. In particular
the finite tests for preserving the centre preserve boundedness
of the carrier as well.

\begin{lemma}[Persistence of the two types]\ResultNode{Persistence of the two types}\label{fr:types}
At the pushed point of Theorem~\ref{fr:analytic}, using the
generic comparison of Theorem~\ref{fr:generic}, the old maps
retain their types. The new map \(q=\tau_{X/u}\) has the second
type. Gauss extension fixing the new variables preserves these
conditions, and the variable tori have the first type.
\end{lemma}

\begin{proof}
For the first type keep the centres, the norm of the small
element when nonzero and the norms of nonzero law coefficients.
The formal identities and congruences do not change. For the
second type keep the regular centre and norms of the finitely
many nonzero increment coefficients. In both cases the common
field bound at the raised point has already been proved.

To check persistence of an approximate law, on a basis \(b_l\)
of \(K/K^p\) in the coefficient model of \(\beta\) apply
the outside map \(\tau_Z\) to the difference of the two words.
Their coefficients lie in that model, on which \(\tau_Z\)
is uniformly bounded by one on a slightly larger polydisc.
Hence for \(t\) sufficiently close to one the norm of the
difference on \(b_l\) for \(\xi_t\) is at most
\(D_0 c' |b_l|_{\xi_t}\), with \(c<c'<1\),
\(D_0 c'>c\), \(D_0>(c')^{p-1}\). This is the finite-tail
argument of Proposition~\ref{fr:normalize} in the outside
variable. Use a basis with the estimate \(D_0\) at the
pushed valuation as in Lemma~\ref{fr:nearbase}. Both words
are now bounded on the field, so the last induction of
Proposition~\ref{fr:near} gives the required uniform inequality.

For \(\tau\) itself use the same argument at common radii
\(t,t,t\) by convergence of the triple words. Its approximate
additive law therefore holds at \(\xi_t\) at radius \(t\).
Its polynomial increments on \(S_0\) have norm strictly
below one at \(\xi_t,t\), by testing the finite list with the
outside letter once more. On adjoining \(u\) the regular
coordinate system adds \(u\) as a parameter, with \(q\) fixing
it. The increments at unit radius are the rescaled polynomials
just tested. For a further Gauss extension the regular
coordinate systems likewise extend by the bounded choices
of variables of norm less than one used in the induction.
The law estimate extends to polynomials and fractions by
the finite Gauss maximum and division, and for type one use
the extended carrier as in Theorem~\ref{fr:vc}. The variable
tori have rational images on the polynomial algebra and fix
the ground.
\end{proof}

For all these maps the induced homomorphism
\[
               g_\beta\colon\widehat{K(Y)}\longrightarrow
                              \widehat{K(Y)},\qquad
             f\longmapsto\beta_Y(f)[Y],\qquad Y\longmapsto Y
\]
is an isometric automorphism, with
\(\sup_{a\in k}|g_\beta(a)-a|<1\). For type one this is the
proof of Proposition~\ref{fr:family} through the inverse
calculation. For type two, Taylor substitution makes the
series restricted on the regular ring and its displacement
uniformly below one there. On fractions use normalized
inversion as in Lemma~\ref{fr:eval}, since the map is bounded
at unit radius on the field. The comparison at the least
degree of maximal polynomial terms in
Proposition~\ref{fr:family} proves isometry while fixing \(Y\).
In the approximate law the two compositions are approximable.
Indeed one can act coefficientwise on an approximant and
then approximate its finitely many coefficients. The denominators
have norm one and constant term one, as required in that lemma.
Substitution of \(-Y\) into the second block preserves
approximability and the bound. Hence the two evaluations
at \(Y,-Y\) composed in either order differ from the identity
uniformly by less than one on \(K\), and on \(K(Y)\) by the
Gauss argument. The geometric inverse on the completion gives
surjectivity. For either type the inverse moves ground
elements by the same strict uniform bound.

\subsection{Actions on embeddings}

Use \(\mathcal Y=Y\), \(\mathcal A,N,\Omega,\kappa\) of
\S\ref{gl:actual} and Corollary~\ref{gl:resbound}, with
uniform ground error. Write \(L_y=\widetilde{P(K)}\)
for the residue field at \(y=[P]\), constant on each
leading-term fibre. A tuple of residues is generic over a
field if its entries are algebraically independent over that
field. It is legal at \(y\) if it is generic over \(L_y\).
All algebraic closures below are taken inside \(\kappa\).

\begin{lemma}[Independence of lifts]\ResultNode{Independence of lifts}\label{fr:lifts}
Let \(E\) be a valued field containing a dense subfield
\(K(a)\), with \(a\) a finite unit Gauss tuple over \(K\).
For an isometric embedding \(P\colon K\to\Omega\) and a unit
Gauss tuple \(b\) over \(P(K)\) of the same length, there is
a unique isometric extension \(j_{P,b}\colon E\to\Omega\)
taking \(a\) to \(b\). For a second pair \(P',b'\) with
\(P'\) near \(P\) and \(\bar b'=\bar b\), the two extensions
are near. Thus for either sign and any isometric automorphism
\(g\) of \(E\) fixing \(a\), the class of
\(j_{P,b}g^{\pm1}|_K\) depends only on the class of \(P\),
the residues of \(b\) and the sign.
\end{lemma}
\begin{proof}
Use the Gauss rule and completeness of \(\Omega\) to extend
from the rational field by continuity. Take \(d<1\) bounding
both the relative difference on \(K\) and the finitely many
\(|b'_i-b_i|\). On polynomials compare the terms separately,
telescoping products. The Gauss maximum gives the same
relative bound \(d\), preserved by division and passage to
limits. Finally precomposition by an isometry preserves it.
\end{proof}

\begin{lemma}[Moves and composition]\ResultNode{Moves and composition}\label{fr:moves}
Each old map defines a move \(M_\beta(b)\) at every legal
parameter \(b\), a bijection of the whole fibre onto another
fibre with inverse given by \(g_\beta^{-1}\) at the same
parameter. At the target \(y'\), \(b\) is still legal and
\(L_{y'}\subset L_y(b)\). Both moves commute with \(N\)
and are covariant under ambient isometries acting on parameters
by residue. For two jointly generic parameters \(b,c\) the
positive moves in that order equal a positive move with
parameter
\[
                   d=b+c+\overline{P(\delta)}\,bc
\]
componentwise, with \(\delta=0\) for type two. In particular
\((b,d)\) is jointly generic over \(L_y\).
\end{lemma}

\begin{proof}
Choose any lifts of \(b\), which are unit Gauss over \(P(K)\).
Extend \(P\) by using these for \(Y\), then by continuity to
\(\widehat{K(Y)}\). Precompose with \(g_\beta\) or its inverse
and restrict to \(K\). This preserves the ground requirement.
Use Lemma~\ref{fr:lifts} for independence of the choices. For changes only preserving leading terms
the same argument works on each individual polynomial and
fraction, hence by approximation on each nonzero element of
the completion. Thus both moves are well defined on classes
and carry a fibre to a fibre. The image of the extended field
is unchanged. The tuple remains Gauss over the new copy of
\(K\) since the parameter variables are fixed by the isometry.
The inverse move is consequently legal, giving the claimed
bijection. The residue field of the completion is \(L_y(b)\),
by reduction of normalized rational functions. Covariance
follows by transporting the lifts.

Use the first lifted action on coefficients of the second with
jointly Gauss parameter tuples. The evaluated group law of
Proposition~\ref{fr:family}, or its uniform estimate above,
gives the displayed equality of classes. The combined tuple
is legal because the change \(c_i\mapsto b_i+
(1+\overline{P(\delta_i)}b_i)c_i\) is invertible over
\(L_y(b)\).
\end{proof}

\subsection{A word that absorbs every move}

Pad the parameters of the moves with unused entries to one
common size. A word in the moves and their inverses uses
a separate parameter tuple for each letter unless specified
otherwise. Write \(U_a\) for the corresponding map when its
whole array \(a\) is generic over the residue field of the
starting fibre. All letters are legal successively by the
field inclusion of Lemma~\ref{fr:moves}. A word applied to
one class determines its map of the entire fibre, since it
commutes with \(N\). We may extend any move by the identity
where its parameter is illegal.

Only the following properties of a system of moves enter
the argument. They are available also for dense extensions
as in Lemma~\ref{fr:lifts}, in either ground convention.
The classes and fibres form transitive ambient spaces with the
residue stabilizers, support bound and fibre transitivity
of Corollary~\ref{gl:resbound}. The moves satisfy the
covariance, inverse and residue assertions of
Lemma~\ref{fr:moves}. For the composition assertion we need
only a combined tuple \(d\in L_y(b,c)\) with \(b,d\)
jointly generic over \(L_y\), for every jointly generic
\(b,c\). The formula of that lemma has this property.
Connected nilpotence enters only after absorption.

The point of the next result is to keep just one word shape
when conjugating by an arbitrary move. We will use the word
on the outside of a commutator, so that the reparametrization
can be made independently of the parameter in the middle.

\begin{lemma}[Absorption]\ResultNode{Absorption}\label{fr:absorb}
There is a word \(U\) with the following property. For every
move \(m=M_i(c)\) legal at \(y\) and every field \(E\) of
finite transcendence degree over \(k\) containing \(L_y,c\),
\[
                U_a=U_{a'}\,m
\]
on the fibre of \(y\), with \(a,a'\) each generic over \(E\).
Either of the two arrays may be prescribed.
\end{lemma}
\begin{proof}
For a word \(V\) minimize the rank of \(T\) over \(B\)
where \(B\) is a closed field of finite rank over \(k\)
containing \(L_y\), \(a\) is generic over \(B\), and
\(B,T\) support \(V_a y\) under the stabilizer of \(y\).
Here a support means that fixing the specified elements in
residue fixes the class. If the point space is empty,
absorption is vacuous. One cannot use an attaining witness
in that case. Even with both groups trivial, no move indices
and rank bound zero, the empty word has no starting point.
The natural-number infimum of the empty set is zero but
is unattained. Assume therefore that a point exists.
The minimum \(\mu(V)\) exists,
is bounded by the uniform rank in Corollary~\ref{gl:resbound}, and can
be attained at any given \(y\) by ambient transitivity.
Indeed the parameter array is already one finite support.
The minimizing base can be placed independently of any
specified finite-rank data over the starting residue field,
by a stabilizer lift. Choose \(U\) maximizing \(\mu\).

Consider first a positive move. Put \(x=my\).
Enlarge \(E\) by algebraic closure and choose \(b\) generic
over \(E\). If an array of \(U\) has been prescribed, choose
\(b\) independently of it as well. Set \(y_0=M_i(b)^{-1}y\).
By the residue inclusions, \(b\) is legal at \(y_0\)
and \(c\) is independent over \(L_{y_0}(b)\), since this field
is contained in \(L_y(b)\). Thus \(x=M_i(d)y_0\) with
\(b,d\) both individually generic over \(L_{y_0}\) by
Lemma~\ref{fr:moves}. Put \(D=\operatorname{acl}(E,b)\);
it contains \(d,L_{y_0},L_x\).

Take \(V\) to apply \(M_i\) first and then \(U\).
At \(y_0\) place a minimizing base \(B\) for \(V\)
independently of \(D\) and the prescribed array over
\(L_{y_0}\). Choose \(a,a'\)
generic over the closure \(D'\) of \(B,D\).
The prescribed array remains generic over that closure.
Both \((b,a)\) and \((d,a')\) are generic over \(B\).
Use the stabilizer of \(y_0\) to move the minimizing witness
first to \((b,a)\), then to \((d,a')\), fixing \(B\) in
residue. Denote the transported extra support at the first
array by \(T\), and the second transport by \(g_1\) with
residue \(\sigma_1\). Then
\[
      z=U_a y,\qquad z'=U_{a'}x=g_1z
\]
are supported by \(B,T\) and \(B,\sigma_1T\) respectively
under that stabilizer. An element fixing \(y\) and fixing
\(D'\) in residue fixes \(y_0\), by the inverse at \(b\).
One fixing \(x\) instead also fixes \(y_0\), by using \(c\)
and then \(b\). Thus each of the two supports gives a witness
for \(U\) with base \(D'\). For \(R=T,\sigma_1T\),
\[
       \mu(U)\le\operatorname{trdeg}(R/D')
       \le\operatorname{trdeg}(R/B)=\mu(V)\le\mu(U).
\]
Here \(\operatorname{trdeg}(R/D')\) denotes the rank of the
adjoined set. Consequently the two supports are independent
of \(D'\) over the algebraically closed \(B\).

By independence the isomorphism on \(B,T\) induced by
\(\sigma_1\) extends to a residue automorphism fixing \(D'\)
pointwise, by the field calculation of \ref{gl:support}.
Lift it to an element \(g\) fixing \(y\). It fixes \(x,y_0\)
as well, and \(g_1^{-1}g\) fixes \(z\) by the supporting
property. Thus \(gU_a y=U_{a'}x\). Applying \(g^{-1}\) and
covariance gives one pair of matched arrays generic over \(E\).
The equality holds on the fibre by \(N\)-transitivity.
Finally the stabilizer of \(y\) fixing \(E\) in residue fixes
\(x\) too. It can send either of the two arrays to any array
generic over \(E\), retaining the matching equality.
For a negative move apply the positive assertion at its target
and compose with the inverse. The input field \(E\) contains
the target residue field as well.
\end{proof}

\begin{remark}[Matching at a common endpoint]\ResultNode{Matching at a common endpoint}\label{mx:forwardmatch}
One can avoid the stationarity step in absorption. In the notation
of the proof let \(a_1\) be prescribed on the side of \(x\).
Choose \(b\) generic over \(E,a_1\), so
\[
        t=M_i(b)x=M_i(d)y,\qquad d\in L_y(c,b).
\]
Both \(b,d\) are legal at \(t\). Put \(D=\operatorname{acl}(E,b)\).
Minimize for the word which applies the \emph{inverse} letter
before \(U\), at \(t\) with a closed base \(B\) independent of
\(D,a_1\) over \(L_t\). Thus \(b,d\) are separately generic over
\(B\) and \(a_1\) is generic over \(D'=\operatorname{acl}(B,D)\).
Move the minimizing witness to \((b,a_1)\) over \(B\) by a
stabilizer lift. The resulting extra support \(T\) supports
\(z=U_{a_1}x\) together with \(B\) at \(t\), hence together
with \(D'\) at \(x\), since fixing \(x,b\) fixes \(t\).
Its rank over \(D'\) lies between \(\mu(U)\) and its rank over
\(B\), which is at most \(\mu(U)\). Thus \(T\) is independent
of \(D'\) over \(B\).

Now take \(b\) to \(d\) fixing \(B,T\), and place the resulting
image \(a_2\) of \(a_1\) freely with respect to \(D'\) over
\(B,T,d\). Then \(a_2\) is generic over \(B,d\). Since \(T\)
is independent of \(D'\) over \(B,d\), transitivity gives
genericity of \(a_2\) over \(D'\). Lift this composite at \(t\).
It fixes \(z\) and sends \(x\) to \(y\) by the two inverse
moves, giving \(U_{a_1}x=U_{a_2}y\). The stabilizer fixing \(y\)
and \(D'\) in residue also fixes \(x\), so either array can
now be prescribed over \(D'\). For any two separately generic
arrays over \(D'\), the endpoints are in the same orbit of this
stabilizer.
\end{remark}

\subsection{Extracting an additive motion from a nilpotent group}

Suppose the list includes one move \(\rho\) given by a strict
translation as in Theorem~\ref{fr:start}, rescaled to its
endpoint by a Gauss variable \(z\) fixed by that translation.
Thus on generic residues the move depends on one parameter
slot. It has an extension \(\rho_s\) for \emph{every}
\(s\in\kappa\), acting on each fibre. Indeed evaluate the
translation at \(P(z)\) times any lift of \(s\) of norm at
most one. On the coordinate ring the series are restricted
and the positive terms are strictly smaller for each fixed
nonzero input. Consequently the normalized series are
restricted on all fractions and have constant reduction one.
Changing the lift by a difference of norm \(d<1\) changes
the normalized values by at most \(d\), by termwise subtraction.
Near changes of the starting embedding likewise give near
changes of the outputs by the coefficient bound on all field
elements. Composition is by addition by the original translation
law and convergence on the coordinate ring. Covariance holds
as for ordinary moves. At a generic scalar the map is nontrivial
by the displacement supremum of Theorem~\ref{fr:start}.

Call an index vertical if its legal moves send each fibre
to itself. Verticality can be tested at one class and one
generic array by ambient transitivity and the stabilizer lifts.
In particular each scaled axis which is strict at its
endpoint is vertical. On a fixed fibre form the group \(W\)
generated by the loops
\[
                  U_a^{-1}M_i(b)U_a
\]
for every ordinary word \(U\), vertical \(i\) and jointly
generic \((a,b)\). Let \(V\) be generated by the loops from
the distinguished \(\rho\) alone. The group letters are
composed in the usual order of functions.

\begin{lemma}[Conjugates on a fibre]\ResultNode{Conjugates on a fibre}\label{fr:conjugates}
These are connected groups for the support calculus of
\ref{gl:generic}--\ref{gl:connected}. Their generating arrays
may be required to be generic over any larger finite-rank
field. A legal word identifies both groups with the corresponding
groups on the target fibre by conjugation. In particular
\(1\ne V\triangleleft W\), and \(W\) is nilpotent.
\end{lemma}

\begin{proof}
The loops commute with \(N\), so evaluation at a point of
the fibre is injective on the permutation group they generate.
Each loop has finite support under the stabilizer by covariance,
and products retain finite support. For a fixed word and
index, the generators with arrays generic over a fixed
closed finite-rank field \(B\supset L_y\) form one orbit
under the stabilizer fixing \(B\) in residue. Each is a ratio
of two members of this orbit. Indeed choose \(c\) generic
over \(B,a,b\) at the endpoint of \(U_a\). By the composition
law \(M_i(b)M_i(c)=M_i(d)\) there, with \(d\) generic over
\(B,a\) by the composition property for \((c,b)\), and
\(M_i(b)=M_i(d)M_i(c)^{-1}\). This is an equality of loops
because \(i\) is vertical. Conjugate by \(U_a\).

In this argument joint genericity of \(c,d\) over the
residue field at the endpoint together with the rational
formula for \(d\) implies their joint genericity over \(B,a\).
Indeed \(b,c\) are generic over this larger field, and are
algebraic over \(c,d\) and the endpoint residue field, by
equality of transcendence degrees.
The orbit-ratio criterion of \ref{gl:generic} applies.
Its independent base change applies as well, since the least
closed support is contained in the closure of the starting
residue field and the generic array. Thus each of these
generator sets gives a connected subgroup unchanged by an
enlargement of the base. Their joins are connected by
\ref{gl:connected}. The same argument applies to any
subcollection of vertical indices, and its resulting subgroup
is transported by ambient covariance. For a single move with parameter \(c\)
choose the generating arrays at its target generic over
both residue fields and \(c\). Prepending this move to the
word makes each transported generator a defining generator
at the source. The inverse proves equality. Iterate over
any legal word, with either sign allowed. This proves normality
since the generators themselves are legal words. Nontriviality
follows using the empty word for \(\rho\), and nilpotence is
Corollary~\ref{gl:resbound}.
\end{proof}

\begin{theorem}[One central word]\ResultNode{One central word}\label{fr:word}
There exists a fixed finite expression \(h_a(s)\) in ordinary
moves, their inverses and \(\rho_{\pm s}\), with ordinary
slots \(a\) used with equal positive and negative multiplicities
for each index, satisfying the following conditions.
\begin{enumerate}
\item On each fibre and for any generic array \(a\) the expression
is legal for all \(s\in\kappa\) and defines a nontrivial
homomorphism of the additive group into \(Z(W)\).
\item For any legal move \(m\) and any finite-rank field
containing the starting residue field and its parameters, the
two families \(m^{-1}h_a(s)m\) and \(h_{a'}(s)\) coincide
on matching arrays, each generic over that field. Either array
can be prescribed and a single match works for every \(s\).
\end{enumerate}
\end{theorem}

The last nonzero commutator makes the dependence on \(s\)
additive. The absorbing word is needed for the other requirement,
namely transport of the same family by motions which do not
preserve the fibre.

\begin{proof}
Put \(V_0=V\), \(V_{j+1}=[V_j,W]\), and take \(m\)
last with \(V_m\ne1\). Ambient covariance gives the same
integer everywhere. For fixed \(w_1,\ldots,w_m\in W\) the
iterated left-nested commutator
\[
             v\longmapsto [\cdots[[v,w_1],w_2],\ldots,w_m]
\]
is a homomorphism \(V\to Z(W)\), where
\([v,w]=vwv^{-1}w^{-1}\). Indeed each new bracket at level
\(j\) is homomorphic in its first argument modulo \(V_{j+2}\),
by expanding the product and using \([V_{j+1},W]=V_{j+2}\).
Changing its input by \(V_{j+1}\) changes the result by
\(V_{j+2}\), so the successive quotients give the assertion.

Write \(Z_l(W)\) for the upper central series starting at one.
Since \(V_m\ne1\), \(V\) is not contained in \(Z_m(W)\).
Choose a generating conjugate \(U_a^{-1}\rho_sU_a\)
outside this term. For the same array this expression belongs
to \(V\) at every scalar \(s\), since any \(s\) can be written
as the difference of two scalars separately generic over the
parameters, and unused slots can be filled generically. If a
partial commutator is outside \(Z_l(W)\) for \(l>0\), choose
a generator of \(W\) whose bracket with it lies outside
\(Z_{l-1}(W)\). Such a generator exists by the definition of
centrality in the quotient. Require its array generic over
all previous data using Lemma~\ref{fr:conjugates}. Iteration
gives a fixed commutator expression nontrivial for one
generic array and some scalar, hence for every generic array
at a possibly different scalar by covariance. Its ordinary
letters are paired with their inverses in the indicated slots.
The commutator calculation proves additivity for every generic
array.

Finally conjugate this expression by the word of
Lemma~\ref{fr:absorb}, using fresh slots for that word.
The group assertions persist by Lemma~\ref{fr:conjugates}.
To transport the resulting expression, match the absorbing
word arrays, adjoining the parameters of the inside expression
to the base for this matching. The inside expression can now
be used unchanged on the common target fibre. This proves
the second assertion in both directions.
\end{proof}

\begin{example}[Why a fibre needs a point]\ResultNode{Why a fibre needs a point}\label{mx:unusedindex}
For the abstract group argument, nontriviality is asserted on
the fibre through a point. Indeed the argument only needs a
covariant additive family preserving the fibres, agreeing on
legal parameters with the designated letter in one slot and
moving some point. Writing an arbitrary scalar as a difference
of two generic scalars shows that a generic move is nontrivial
somewhere. Transitivity and the stabilizer lifts give this at
every point and every generic parameter. Centrality gives
commutation also between separately generic words, and with
every legal vertical letter by taking the empty conjugating word.

The qualification on the fibre is necessary if the indexing map
is allowed to miss indices. Let \(\mathcal Y=\kappa\) map
constantly to \(0\) in \(\{0,1\}\), with field \(k\) at both
indices. Let the ambient group act by
\(y\mapsto\sigma(y)+t\) for \(\sigma\in\operatorname{Aut}_k\kappa\),
\(t\in\kappa\), with residue action \(\sigma\) and normal
subgroup of translations. Take \(M(b)y=y+b\), with inverse
translation by \(-b\), and the same translations for the
additive family. The change \((b,c)\mapsto(b,b+c)\) preserves
genericity and covariance is immediate. Each \(\sigma\) lifts
at \(y\) by taking \(t=y-\sigma(y)\). One coefficient \(z-y\)
supports \(z\) at \(y\). Translations act transitively and their
equivariant permutations are translations, so nilpotence holds.
Yet the permutation group on the fibre at \(1\) is trivial.
\end{example}

\subsection{Additive coordinates and their leading terms}

We need the exact form of the change between two systems of
additive parameters. Merely knowing that the relation is
algebraic would allow the Frobenius degrees on its two sides
to differ. Then enlarging the radius on one side might enforce
a larger enlargement on the other side. We show that generic
choices from the same word have exactly balanced degrees.

Fix a fibre, put \(L=L_y\), and take the family of
Theorem~\ref{fr:word}. For a list \(a=(a_1,\ldots,a_l)\)
of arrays generic together over \(L\), put
\[
      T_a(x)=\prod_{j=1}^l h_{a_j}(x_j),\qquad H_a=\operatorname{im} T_a.
\]
The following argument uses only the support of the permutations
and equivariance of the scalar parametrizations. The slots will
be realized by extra variables after making the comparison.

\begin{lemma}[Choosing the length]\ResultNode{Choosing the length}\label{fr:length}
There is an integer \(e\ge1\), the same on every fibre, such
that for every jointly generic length-\(e\) list \(a\),
\(H_a\) equals the subgroup generated by all generic values
of \(h\). Every entry of a vector in \(\ker T_a\) is algebraic
over \(L(a)\).
\end{lemma}
\begin{proof}
The image at length \(l\) is connected. Indeed take the orbit
of the image of a generic \(l\)-tuple of scalars over the
closed field of the slots. Every vector is the difference of
two such tuples, so their image ratios generate the entire
image. Its dimension \(d_l\) is at most \(l\), since each
image is supported by the slots and the vector. By covariance
the integer is independent of the jointly generic list.
It is nondecreasing and bounded by the uniform support rank.
We have \(d_1=1\) by nontriviality, since a connected group of
dimension zero is trivial. Choose \(e\) just before the first
index with \(d_l<l\). Then \(d_e=d_{e+1}=e\). An extra
independent array does not enlarge the group, by equality of
dimensions in Proposition~\ref{gl:generic}. Consequently two
jointly independent lists of length \(e\) give the same group,
by including each row of one in the group of the other.
A third list independent of all other data gives the same
conclusion for separately generic lists and shows the inclusion
of any single generic array image.

Put \(D=\operatorname{acl}(L,a)\). Some \(T_a(x)\) has
rank \(e\) over \(D\), and therefore \(x\) is generic over
\(D\) and algebraic over \(D\) and that element's least
support. Covariance gives the same for every generic \(x\).
For \(z\in\ker T_a\) take \(x\) generic over \(D,z\).
Both \(x,x+z\) are algebraic over \(D\) and the same support,
which lies in \(\operatorname{acl}(D,x)\). Thus \(z\) is
algebraic over \(D,x\), hence over \(D\) by independence.
\end{proof}

Call \(\sum a_i T^{p^i}\) an additive polynomial and write
\(\partial P\) for its largest index with nonzero coefficient,
taking \(-\infty\) at zero. For a vector or a character
\(\sum_i P_i(x_i)\) take the maximum of these degrees.
Nonzero additive polynomials are surjective over \(\kappa\)
with finite fibres, and degrees add under composition. If
\(P,Q\) have leading coefficients \(a,b\) respectively,
that of \(P\circ Q\) is \(a b^{p^{\partial P}}\). Thus over
any perfect coefficient field one can subtract \(P\) composed
on the right with a suitable scalar times a Frobenius power
to divide by \(P\), leaving a remainder of lower degree. Any two nonzero ones
have a nonzero common right multiple \(P\circ U=Q\circ V\).
Indeed write the unknown coefficient of \(T^{p^i}\) in each
of \(U,V\) as the \(p^i\)-th power of a scalar. Taking the
\(p^j\)-th root of the equation in degree \(p^j\) gives a
linear system over \(\kappa\). Up to index \(d\) in both
unknowns there are \(2d+2\) unknowns and at most
\(d+1+\max(\partial P,\partial Q)\) equations. For large
\(d\) a nonzero solution exists and neither polynomial vanishes.
The same result for a finite list follows by iteration, over
any perfect coefficient field.

\begin{lemma}[Algebraic relations in a subgroup]\ResultNode{Algebraic relations in a subgroup}\label{fr:vectors}
Let \(E\subset\kappa\) contain \(k\) and have finite
transcendence degree over it. If an additive subgroup
\(S\subset\kappa^n\) is invariant under
\(\operatorname{Aut}_E\kappa\), there is a largest irreducible
closed algebraic subgroup \(C\subset S\).
Every element of \(S\) lies in a translate of \(C\) by a
point algebraic over \(E\). The group \(C\) is cut out by
additive characters and is parametrized by additive polynomials.
\end{lemma}
\begin{proof}
Over \(\overline E=\operatorname{acl}(E)\), take a point
of \(S\) of maximal rank \(d\) and let \(V\) be its irreducible
locus. Every generic point of \(V\) belongs to \(S\).
The closure \(C\) of \(V-V\) is irreducible, and its dimension
is at most \(d\) by taking two independent generic points.
Indeed their image is generic in the closure, by the injection
on coordinate rings of a dominant map. Each translate
\(V-v\), \(v\in V\), already has dimension \(d\), so equals
\(C\). The equalities \(C-(v-v')=C\) show that \(C\) is a
group. Its generic points belong to \(S\), hence so does
every point by writing it as a difference of two generic points.

Any two such groups of dimension \(d\) defined over \(\overline E\)
coincide by applying the same dimension bound to the closure
of their sum. For \(s\in S\), choose \(x\in C\) generic
over \(\overline E,s\). Then \(s+x\) has rank \(d\) over
\(\overline E\), so its locus is a translate of \(C\)
by the preceding construction. That locus has a point over
\(\overline E\) by algebraic closedness and contains
\(s+C\), by genericity of \(x\). This proves the coset assertion.
Every irreducible algebraic subgroup contained in \(S\),
even if defined over a larger field, lies in \(C\).
Indeed its generic point over a field of definition containing
\(\overline E\) lies in one of the indicated closed cosets,
hence so does the entire subgroup. The coset contains zero.

Here is the additive parametrization argument. A nonzero
polynomial \(P\) of smallest total degree vanishing on a
proper closed subgroup is additive. The polynomial
\(P(X+Y)-P(X)-P(Y)\) vanishes on the product and has smaller
degree in each block. Fixing first one argument on the
subgroup, then the other, gives the zero polynomial.
Separating coordinates and using the binomial expansion gives
a sum of additive polynomials. Indeed for an exponent other
than a power of \(p\), the product expansion
\((1+T)^n=\prod_i(1+T^{p^i})^{n_i}\) in base-\(p\) digits
has a nonzero intermediate term.

By invertible additive coordinate changes reduce this one
relation to a nonzero polynomial on a single coordinate.
If two slots occur, subtract from the larger degree term a
composition of the smaller with a scalar times a suitable
Frobenius power to kill its leading term. This is a shear
of the coordinate with the smaller degree by a polynomial
in the other. It is possible since \(\kappa\) is perfect.
Iteration terminates by the decrease of the sum of degrees
plus the number of nonzero slots. On an irreducible subgroup
the resulting coordinate vanishes, as it ranges over a finite
set and is zero at the origin. Induct in the remaining slots.
The result is a coordinate subspace under an additive polynomial
automorphism. This gives both the equations and the
parametrization. All the operations may be carried out over
the perfect closure of \(E\). Indeed \(C\) is invariant over
\(E\) by uniqueness. In each degree bound the vector space
of vanishing polynomials has a reduced echelon basis fixed
under \(\operatorname{Aut}_E\kappa\), hence defined over
the perfect closure, by extension of field isomorphisms
and uniqueness of purely inseparable roots. The shears use
only field operations and such roots.

In particular \(C\) is precisely the largest connected
subgroup of \(S\) in the sense of Proposition~\ref{gl:generic}.
A vector space \(\kappa^d\) is connected of dimension \(d\),
since each vector is a difference of independent-coordinate
tuples, and the least support of a tuple is the closure of
its entries. The additive parametrization therefore makes
\(C\) connected of its algebraic dimension. Conversely in
any connected subgroup take generics over a closed field
containing \(\overline E\) and a defining base. They lie in
a single coset of \(C\), by the coset assertion and conjugacy.
Their differences exhaust the subgroup.
\end{proof}

The proof also shows that if a scalar family \(h_a\) is
parametrized by a maximal list \(b\) in the sense of group
images, there are additive polynomials \(P\ne0,Q_j\) such that
\begin{equation}\label{fr:polyline}
               h_a(P(s))=T_b(Q_1(s),\ldots,Q_e(s))
                              \qquad(s\in\kappa).
\end{equation}
Indeed apply Lemma~\ref{fr:vectors} to the relation subgroup in
\((s,z)\) defined by \(h_a(s)=T_b(z)\), over \(L(a,b)\).
Its projection contains every scalar, so the largest irreducible
subgroup has nonzero first projection by the coset assertion.
One of its additive parameter axes gives the required line,
over the perfect closure of \(L(a,b)\). This argument works
unchanged for any additive maps with the indicated image
inclusion and equivariance over a finite-rank field, since
only their relation subgroup is needed.

\begin{lemma}[No increase of degree]\ResultNode{No increase of degree}\label{fr:degree}
If \((a,b)\) in \eqref{fr:polyline} is jointly generic, every
nonzero \(Q_l\) has \(\partial Q_l=\partial P\).
For separately generic \(a,b\) one can still choose such a line
with \(\partial Q_l\le\partial P\) for every \(l\).
\end{lemma}

\begin{proof}
Interchange the slot arrays \(a,b_l\) by a field automorphism
over \(L\) fixing the other arrays in \(b\). Transporting the
identity, and moving the \(l\)-th and scalar terms across the
equality, gives another line, with scalar polynomial of degree
\(\partial Q_l\) and \(l\)-th output polynomial of degree
\(\partial P\). Signs do not affect the degrees. For any two
lines with scalar polynomials \(P,P'\ne0\) choose a common
right multiple \(P\circ U=P'\circ U'\). The difference of
the output vectors after these substitutions is a polynomial
line in the kernel of \(T_b\). By Lemma~\ref{fr:length}
it is zero, since a nonzero additive coordinate is surjective.
Consequently the degree difference \(\partial Q_l-\partial P\)
is unchanged by the exchange. The same comparison for any
fixed additive character of the output shows that vanishing
and, in the nonzero case, the corresponding degree difference
are intrinsic. It equals its own negative,
so vanishes.

For the second assertion use a third list \(d\) jointly
generic over \(L(a,b)\). Take a line from \(a\) to \(d\)
and one from each \(d_j\) to \(b\), using the first part.
For clarity let \(P,Q_j\) be the first line and \(P_j,R_j\)
the latter lines, with \(R_j\) vector valued. There exist
\(U\ne0,V_j\) with \(Q_j\circ U=P_j\circ V_j\) simultaneously.
Take zero for \(V_j\) when \(Q_j=0\), otherwise take a common
right multiple for each pair and then one for all the resulting
right factors on the \(Q_j\)'s. Now \(P\circ U\) and the sum
of the \(R_j\circ V_j\) give the desired line, since
\[
       \partial(R_j\circ V_j)
        \le\partial P_j+\partial V_j
        \le\partial P+\partial U
\]
for the nonzero contributions.
\end{proof}

\begin{theorem}[The equations of a changed list]\ResultNode{The equations of a changed list}\label{fr:graph}
Let \(m\) be a move with legal parameter \(c\) at \(y\).
Take length-\(e\) lists \(a,b\), each generic over \(L_y(c)\).
There are equations of the form
\[
 Z_i^q=\sum_j A_{ij}X_j^q+
       \sum_{\substack{1\le j\le e\\0\le l,\ p^l<q}}
              (B_{ijl}X_j^{p^l}+C_{ijl}Z_j^{p^l})
\]
over \(L_y(c,a,b)\), \(q\) a common power of \(p\),
with invertible \(A\). At every solution
\[
                      m^{-1}T_a(X)m=T_b(Z)
\]
on the fibre of \(y\). The same holds with \(m\) the identity
and \(c\) absent.
\end{theorem}

The two leading matrices must be invertible at once.
We first show that every nonzero additive relation on the
connected part of the graph has equal degrees on the two
sides. We then select relations over the specified field,
keeping the common degree by taking Frobenius powers.

\begin{proof}
Use the relation subgroup in \(\kappa^e\times\kappa^e\)
given by the claimed equality. Its two projections are
surjective. Indeed each \(m^{-1}h_{a_i}m\) equals some
generic scalar family on the source fibre by
Theorem~\ref{fr:word}. Conversely transport each \(h_{b_i}\)
to a generic scalar family on the target fibre. All these
families have image in the respective groups of
Lemma~\ref{fr:length}. In the identity case only that lemma
is needed. The relation subgroup is invariant over
\(E=L_y(c,a,b)\) by covariance. Apply
Lemma~\ref{fr:vectors}, and let \(C\) be its largest
irreducible algebraic subgroup.

Suppose the additive character \(P(X)+Q(Z)\) vanishes on \(C\).
For each \(i\) use Theorem~\ref{fr:word} to replace
\(m^{-1}h_{a_i}m\) by a scalar family with a generic array
on the source. By Lemma~\ref{fr:degree} its parametrization
by \(T_b\) has output degrees at most its scalar degree.
The corresponding line with \(X\) supported at \(i\) is in
\(C\), since its closure is an irreducible algebraic subgroup
in the relation. More explicitly the image of a polynomial
additive line is closed. The same shear reduction as in
Lemma~\ref{fr:vectors}, now dividing two coordinate
polynomials by subtracting a polynomial in the other
coordinate, reduces its parametrization to one nonzero
coordinate, which is surjective. Reading the relation on that
line gives \(\partial P_i\le\partial Q\). For the reverse
inequality match each \(h_{b_i}\) on the target fibre and
parametrize it by \(T_a\). Genericity over \(L_y(c)\) suffices
there since \(L_{my}\subset L_y(c)\). Thus
\[
                        \partial P=\partial Q .
\]

In each degree bound \(n\), the space of additive relations
on \(C\) is a vector space invariant under
\(\operatorname{Aut}_E\kappa\), by uniqueness of \(C\).
It has a basis over the perfect closure of \(E\), by
the echelon argument of Lemma~\ref{fr:vectors}. Let \(V_n\subset\kappa^e\) be the space of leading
\(Z\)-rows in degree \(n\), taking \(p^n\)-th roots entrywise
and allowing zero. These spaces increase by taking powers.

Eventually \(V_n=\kappa^e\). Indeed \(C\) has dimension at
most \(e\). Over a generic first tuple the fibre cannot have
positive dimension, since differences in a fibre are in the
kernel of \(T_b\), whose coordinates are algebraic over \(E\).
The same argument applies over the image of the first projection.
For each \(Z_i\) the closure of the projection to \((X,Z_i)\)
is therefore a proper algebraic subgroup. The first projection
alone is dense, by the coset assertion applied to a tuple of
independent entries in the full relation. Thus a minimal
polynomial equation on \((X,Z_i)\), additive as in
Lemma~\ref{fr:vectors}, must involve \(Z_i\). Its leading
row gives the \(i\)-th coordinate direction in some \(V_n\).

Choose a basis adapted to the increasing spaces \(V_n\)
and, at each first occurrence, lift the new basis vectors to
relations of degree \(n\). All choices can be made over the
perfect closure of \(E\). The resulting \(e\) relations
imply all others. Indeed in any degree subtract a linear
combination of their suitable Frobenius powers to cancel the
leading \(Z\)-row. Equality of the two degrees decreases
the entire degree. Induct, using degree zero for the linear
relations. Thus the chosen equations cut out precisely \(C\)
by Lemma~\ref{fr:vectors}.

Raise the equations to equal top degree by Frobenius.
The matrix of leading \(Z\)-rows is invertible by construction.
The matrix on \(X\) must be invertible as well, since a
nonzero combination killing its top degree could not kill
the top degree on \(Z\). Normalize the \(Z\)-matrix to the
identity and take a final common Frobenius power clearing
all purely inseparable coefficients. The zero locus is
unchanged, giving the required equations.
\end{proof}

The leading matrix also controls the parametrizations themselves.
For example if the two lists are jointly generic and \(m=1\),
take any row parametrizations
\(h_{a_i}(P_i)=T_b(Q_{i1},\ldots,Q_{ie})\) and write
\(d_i=\partial P_i\). Their rows
\(([T^{p^{d_i}}] Q_{ij})_j\) form an invertible matrix.
Indeed these polynomial lines lie in the connected relation
by the proof just given. Reading the highest terms in its
equations yields the columns of the invertible matrix \(A\),
rescaled by the \(q\)-th powers of the leading coefficients
of the \(P_i\), as the transposed rows to the \(q\)-th power.
Consequently for any nonzero character \(\chi\) of degree \(D\),
some row gives \(\partial(\chi\circ Q_i)=d_i+D\).
Otherwise the leading coefficient vector of \(\chi\) would
annihilate all rows raised to the power \(p^D\).

\subsection{Realizing the word as one analytic motion}

We return to a valued field \(K/k\) in Problem~\ref{fr:fc},
with the two types of old maps above. The variables used in
the proof have three functions. We mark the original endpoints
by \(z\), realize the ordinary parameter slots by ratios of
a further tuple \(v\), and then push with the additive
parameters \(X\). Only \(z,v\) are appended to the field at
this step. In particular, there is no choice of a rational
point specializing a slot.

\begin{proposition}[The simultaneous motion]\ResultNode{The simultaneous motion}\label{fr:motion}
Suppose the corank is positive and local monomialization holds
at \(\eta\). After adjoining finitely many Gauss variables of
norms below one there is a homomorphism \(\Phi\) satisfying
the hypotheses of Theorem~\ref{fr:analytic}, using the generic
comparison of Theorem~\ref{fr:generic}. The old maps and
requested axes fix the extra variables, and the old maps now
include all the extra coordinate tori.
\end{proposition}

\begin{proof}
Choose a valuation chart. It has an ordinary parameter \(y\),
since the number of these parameters is the corank by the
dimension formula. Take the corresponding translation
\(\tau^0\) of Theorem~\ref{fr:start}, with endpoint \(r\).
Let \(s_i\) be the capped endpoint of the \(i\)-th requested
axis. Adjoin to \(K\) a Gauss tuple \(z=(z_0,z_1,\ldots)\)
of norms \(r,s_1,\ldots\), all positive and strictly below
one. Use the following list of moves over \(K_*=K(z)\):
the old maps, the \(z\)-tori, and
\[
                  \rho_X=\tau^0(z_0 X),\qquad
                  \alpha_i(z_iY).
\]
The two scaled expressions fix all of \(z\). They have the
first type. In fact on their own regular systems with \(z\)
adjoined they are polynomial modulo every power of the
respective multiplier, with constant reduction modulo the
multiplier. Their laws have coefficient zero or the multiplier.
The centre may be localized since a denominator inverted
there has invertible constant term. The field bounds and the
strictness assertions at the old endpoints are unchanged by
Gauss extension, by Lemma~\ref{fr:fixed}. We use the scaled
expressions as moves in the construction only. The axes
requested of the chart still have their original caps.

\paragraph{Ordinary slots.}
Apply Theorem~\ref{fr:word} and Lemma~\ref{fr:length} on
\(K_*\), and use \(e\) copies of the word. For all their
ordinary slots together adjoin Gauss variables \(v_1,\ldots,v_D\)
and one more \(v_0\), of a common norm \(b\in(0,1)\). Put
\[
             F=K_*(v),\qquad H_F=\widehat F,\qquad
             A_j=v_j/v_0 \quad(1\le j\le D).
\]
The \(A_j\) are jointly unit Gauss over \(K_*(v_0)\) by the
invertible Laurent change of variables. Write \(A\) as an
array of \(e\) rows with these entries. Each ordinary letter
is realized by the isometric automorphism \(g_\beta\) at
its own slots of \(A\), or the actual inverse for a negative
letter. Extend it to \(H_F\) fixing \(v_0\) and all remaining
slots. This is possible by the Gauss rule, first on rational
functions over the completed field of the indicated slots
and then by continuity. In particular it fixes all of \(v\).

\paragraph{The scalar slots.}
The homomorphism \(\rho_X\) takes \(K_*\) into
\(\widehat{K_*}\langle X\rangle\). Indeed the strict
coefficient inequalities and decay on the chart give strict
dominance of the constant on every nonzero denominator. This
remains true over \(F\) with \(v\) fixed, by Gauss and
inversion. Extend it to \(H_F\) by the coefficient norm.
The same construction works for \(\rho_{-X}\).
They are inverse under composition with a common parameter,
by the translation law.

Realize \(T_a(x)\) by these letters using \(A\) for the
ordinary slots and \(X=(X_1,\ldots,X_e)\) for the scalars.
The resulting field homomorphism is denoted by
\[
                      \Phi_X\colon F\longrightarrow H_F\langle X\rangle.
\]
The order is precomposition on embeddings. For example,
applying a move \(g\) and then a move \(g'\) to \(P\)
gives \(Pgg'\). To compose series, act on coefficients and
extend by continuity, identifying any repeated variables
at the end. All norms are at most one as operator norms,
so these procedures preserve restrictedness. At \(X=0\)
the word cancels exactly, by its construction as a conjugate
of iterated commutators with the initial letter \(\rho_0=1\).
The homomorphism fixes \(v\), and also fixes \(z\). Indeed,
the only letters moving \(z_i\) are its coordinate torus and
the inverse, acting by multipliers \(1+A_j\) and their
reciprocals. They are paired at the same slots, which all
letters fix.

\paragraph{Evaluation.}
For any admissible isometric embedding \(P:F\to\Omega\),
write \(a=\overline{P(A)}\). If \(x\in\Omega^e\) has norm
at most one, then
\[
  [\,P\Phi_x|_{K_*}\,]
        =T_a(\bar x)[\,P|_{K_*}\,].
\]
Here \(P\) acts on coefficients before evaluation. At every
intermediate stage the current embedding of \(F\) is isometric
and satisfies the uniform ground bound. For an ordinary
letter this follows from the automorphism construction, and
for a scalar letter from strictness on each element and the
uniform bound on the ground by \(|z_0|\). All slots remain
Gauss over the current \(K_*\), since the embedding of \(F\)
is isometric and fixes the values of the slots. Thus even
the repeated ordinary letters are legal. The equality follows
successively from Lemma~\ref{fr:lifts} and the construction
of \(\rho_s\). The identification of iterated evaluation
with evaluation of the composed series follows first for
finite sums and then by continuity. No independence of
\(\bar x\) from the slots is used here.

For unit Gauss \(x\) over \(P(F)\), the right side stays
in the initial fibre. Thus every normalized positive term
of \(\Phi\) is strictly small on \(K_*^\times\), and on
\(F^\times\) by the Gauss rule with \(v\) fixed. On the other
hand, the operator displacement supremum is one. Indeed
\(T_a\) is nontrivial, so some scalar vector moves the
starting class, by commutation with the transitive \(N\).
Every lift of that vector tests the supremum from below.

Take two independent unit Gauss tuples \(x,x'\) over \(P(F)\).
By additivity of \(T_a\), the evaluations of
\(\Phi_X\Phi_{X'}\) and \(\Phi_{X+X'}\) are uniformly near
on \(K_*\). This extends to \(F\) with the same relative
bound, by the Gauss calculation of Theorem~\ref{fr:generic},
since both isometries fix the values of \(v\). The joint
Gauss norm computes the coefficient maximum, giving the
required approximate law.

For an axis strict at \(s_i<d_i\), the move of
\(\alpha_i(z_iY)\) at a generic scalar belongs to \(W\)
on this fibre. Hence it commutes with \(T_a\). Evaluate
with \(X,Y\) jointly unit Gauss. The same argument gives
the uniform commutator estimate on \(F\). In this calculation
the series of the scaled axis on every element are restricted,
by strictness and inversion, and \(\Phi\) fixes \(z_i\).
Consequently removing \(z_i\) gives precisely the required
coefficient estimate at radii \(1,s_i\).

\paragraph{The other comparisons.}
Take \(\beta_Y\) to be one of the other old maps, one of
the extra tori or any remaining scaled axis. Choose \(Y\)
unit Gauss over \(P(F)\) and use its generic value. Write
\(c=\bar Y\), \(y=[P|_{K_*}]\), and \(m\) for its move at
\(y\). A \(v\)-torus has \(m=1\). For the resulting embedding
\(P'\) on \(F\), let \(a'=\overline{P'(A)}\). Either \(a'=a\),
or an entry has been multiplied by \(1+c\), or every entry
has been divided by \(1+c\), the last case for the torus
of \(v_0\). Thus each list is generic over \(L_y(c)\).

We want
\[
                   m T_a(\bar X)=T_{a'}(\bar Z)m .
\]
Apply Theorem~\ref{fr:graph} with the target list \(a'\)
and source list \(a\). Exchange the roles of \(X,Z\) in its
equations and multiply by the inverse leading matrix to make
the \(Z\)-powers monic. Their coefficients lie in
\(L_y(c,a,a')\), contained in the residue field of \(F(Y)\).
Lift them to bounded elements of \(F(Y)\). We obtain
\eqref{fr:genpol}, with determinant of norm one.

Now take \(X\) unit Gauss over the completed \(F(Y)\).
All algebraic roots \(Z\) can be taken in \(\Omega\).
They have norms at most one, so their reductions satisfy
the required equality. The evaluation calculation identifies
its two sides on \(y\) with the near classes on \(K_*\)
of the two maps in Theorem~\ref{fr:generic}. For the first
side, \(P\Phi_X\) preserves leading terms on \(F\), so \(Y\)
is still legal and the generic value is computed by transporting
the approximants. For the second side one uses \(P'\) on the
coefficients before evaluating at \(Z\), hence the changed
slots \(a'\). The two embeddings of \(F\) agree on \(v\),
also in the case of a \(v\)-torus, since \(\Phi\) fixes
\(v\) and acts on coefficients fixing \(Y\). Their uniform
nearness on \(K_*\) therefore extends to \(F\). There are
only finitely many roots by the free basis calculation for
\eqref{fr:genpol}, so the bound can be chosen simultaneously
below one. This is the generic comparison. Enlarging the
coefficient field to \(E\) as in Theorem~\ref{fr:generic}
does not change the test, since the roots are already algebraic
over the completed Gauss field of \(X\) over \(\widehat{F(Y)}\),
which has a unique extended norm on its algebraic closure.
\end{proof}

\subsection{The simultaneous chart for frames}

\begin{theorem}[All coranks for formal actions]\ResultNode{All coranks for formal actions}\label{fr:close}
In Problem~\ref{fr:fc} take \(K=K_0(\chi)\) purely
transcendental and suppose local monomialization holds for
all thick valuations of \(K_0/k\). Assume the old maps have
the two types specified before Lemma~\ref{fr:types} and
include the coordinate tori of \(\chi\). Then the formal
chart assertion holds, with separate caps and with all
the prescribed unit witnesses.
\end{theorem}

\begin{proof}
Induct on corank, allowing any finite tuple \(\chi\), including
the empty tuple. At every stage the coordinate tori force
the weighted Gauss rule by Lemma~\ref{fr:torusLM}. Its proof
uses only the preservation bound on polynomials, with the
reverse inequality given by the constant term. The restriction
to \(K_0\) is thick. Indeed a basis over \(K_0^p\) is part
of a basis over \(K^p\), obtained by adjoining the monomials
of exponents below \(p\) in \(\chi\). Thus the basis estimate
of Proposition~\ref{eq:thick} restricts. A trivial valuation
on \(K_0\) has the field itself as a chart. Consequently
local monomialization holds at every stage by
Lemma~\ref{fr:torusLM}. The corank-zero assertion is proved
in Theorem~\ref{fr:successor}.

In positive corank use Proposition~\ref{fr:motion}. On
\(F=K(z,v)\) use the affine model \(A[z,v]\), requesting
adaptation of \(\Psi,z,v\). Enlarge each regular coordinate
system by \(z,v\) as ordinary parameters, localizing at
the centre. The old endpoints, strictness and caps have
not changed. This Gauss extension leaves the corank unchanged.
Apply the construction in Theorem~\ref{fr:analytic}, using
Theorem~\ref{fr:generic} for the comparisons just obtained.
Include all \(z_i\) in the finite norm tests for the raised
point. Thus preservation for a scaled axis at unit radius
there gives preservation of the original axis at \(s_i\)
by reading the coefficients divisible by the corresponding
powers of \(z_i\).

There is only one invocation of the inductive assertion in
that construction. It is on \(F(u)\) at the raised point,
of strictly smaller corank. By Lemma~\ref{fr:types} its
old maps are of the allowed types, and include all the
coordinate tori of \((\chi,z,v,u)\). Its ground and \(K_0\)
are unchanged. The inductive hypothesis therefore applies.
The descent of Theorem~\ref{fr:analytic} now gives the chart
over the original valuation on \(F\) with further Gauss
variables. Concatenation is a Gauss extension of \(K\),
and monomial denominators are over the original \(A\)
with all those variables adjoined. The old maps fix the new
variables, all their tori preserve the chart, and the returned
scales and witnesses are those for the original axes. The
construction depends only on the prescribed weights up to
isometric transport of the resulting rational field.
\end{proof}

\begin{corollary}[The two valuation inputs]\ResultNode{The two valuation inputs}\label{fr:both}
Under the local monomialization hypothesis of
Theorem~\ref{fr:vc}, both valuation inputs for
Theorem~\ref{fr:induct} hold in the indicated dimensions.
\end{corollary}
\begin{proof}
For the uses of Theorem~\ref{fr:vc} in
Corollary~\ref{fr:frozen} and Theorem~\ref{gl:directions-return},
Lemma~\ref{gl:carry} supplies actions of the first type
with their centred coefficient models. The word valuations
are thick by Proposition~\ref{eq:thick}. The invariant
field has transcendence degree at most the effective dimension
bound, unchanged on adjoining independent variables with their
own tori. Thus Theorem~\ref{fr:close} gives exactly the needed
conclusion of Theorem~\ref{fr:vc} in each use. The rest of
both arguments applies verbatim.
\end{proof}

This proves the simultaneous assertion for the actions of
the frames. Problem~\ref{fr:scproblem} also permits ambient
automorphisms without a supplied formal action on a centred
model. Its full scope in positive corank is unnecessary for
the induction.

\begin{corollary}[Frames given by \'etale arrows]\ResultNode{Frames given by \'etale arrows}\label{fr:Vframe}
The relative conclusion of Theorem~\ref{fr:induct}, with
the same local monomialization hypothesis as in
Corollary~\ref{fr:both}, holds if the rational generation
and rational relative boundary clauses at unit radius are
omitted from \S\ref{fr:R}. In particular it applies to the
frames of \cite[Definitions 4.5--4.6]{V} over a perfect field.
\end{corollary}
\begin{proof}
At a point where a family has unit radius, the Taylor
comparison uses only the full linear rank there. The proofs
of stability, extension to cubes, and restriction to strata
preserve that rank by monomial substitutions or deletion of
rows, independently of rational generators. The same is
true of the additional families of Lemma~\ref{fr:round}
and Theorem~\ref{eq:return}. Thus throughout the induction
one can omit verification of the two extra clauses for
every family. At a word valuation without unit family radius,
Lemma~\ref{gl:carry} still gives the first type of action
preceding Lemma~\ref{fr:types}. Its last generic-point
argument would require rational generation, but the only
use of this generation in Proposition~\ref{fr:family} was
to preserve the sharp field. The direct construction of
Theorem~\ref{fr:close} uses only isometric evaluation with
the exact law. Hence Corollary~\ref{fr:both} applies with
the weaker clauses throughout.

For the last assertion the logarithmic rank is the absolute
rank since the ground is perfect, and the flows fix it.
It remains to obtain rationality modulo all powers of the
radius \(t\). Write \(A\) for the affine chart and
\(A[X]\subset B\subset A[[X]]\) for the \'etale algebra
containing the transformed ring. The projection induces
trivial residue extensions at every prime of \(B\) over
\(V(t)\). For each minimal prime \(\mathfrak p\) over \(t\)
reduce series into \((A/\mathfrak p)[[X]]\). The image of
\(B\) lies in \(\operatorname{Frac}(A/\mathfrak p)(X)\)
by applying the residue hypothesis to the kernel of this map.
Each such series admits a clearing denominator with constant
one over \(A/\mathfrak p\). Indeed if \(aF=b\) with \(a,b\)
polynomials and \(a\ne0\), contraction of \((a)\) to the
polynomial ring localized at \(1+(X)\) gives the claim,
as in Lemma~\ref{fr:stability}.

Multiply the finitely many lifted denominators for each
element. The product times the series is polynomial modulo
\(J=\sqrt{tA}\), by taking the maximum of the finitely many
degrees. Thus reduction of \(B\) factors through
\((A/J)[X]_{1+(X)}\), which injects into the series ring.
For each \(m\ge1\) the ideal \(J/(t^m)\) is nilpotent
by Noetherianity. Formal \'etaleness
\cite[Lemma 10.150.3, \stacks{00UP}]{Stacks} lifts this
factorization to \((A/t^m)[X]_{1+(X)}\). By uniqueness its
expansion is the given reduction into the series ring.
This proves the required rationality, also for \(t=0\).
When \(t\) is a unit the congruences are vacuous.
\end{proof}

\subsection{What can be inverted at the original centre?}\label{fr:legacy}

There is a difference between inverting an action on a completed
valued field and representing its inverse at a centre. For the
second question consider the simple-root presentation of
\cite[Definition 7.1(6)]{V}. A ring \(S\) inside the local centre
\(R\), with the same fraction field \(K\), is preserved and one
root \(\theta\in S[[X]]\) of a monic \(G\in S[X,Z]\) suffices
to write each transform of \(S\) as a fraction over \(S[X,\theta]\).
Modulo \(\mathfrak p=S\cap\mathfrak m_R\) the derivative and
all denominators are nonzero series and the root reduces to
a rational function.

Even for nonnormal \(S\), \(S[X,\theta]\) embeds in
\(D^h\) for \(D=S[X]_{\mathfrak p[X]}\) by choosing this
simple residue root. Indeed map \(D^h\) to the henselization
of \(S[[X]]\) localized at the kernel of coefficient reduction.
The root maps to \(\theta\) there, so any relation on the
henselian root holds on the series. For the converse normalize
\(S\) in \(K\), getting \(U\). The integral extension
\(D^h\hookrightarrow U\otimes_S D^h\) is injective by flatness.
At any maximal ideal on the right, with contraction
\(\mathfrak q\) in \(U\), the \(X\)'s remain independent over
the algebraic extension \(\operatorname{Frac}(U/\mathfrak q)\)
of \(\operatorname{Frac}(S/\mathfrak p)\). Thus
\(D'=U[X]_{\mathfrak q[X]}\) maps locally to this localization.
Now \((D')^h\) has field generic fibre, since on each \'etale
stage the generic idempotents descend by normality
\cite[Tags \stacks{00U3}, \stacks{03GE}]{Stacks}, and one takes
pointed local stages. Its map to the corresponding localized
series henselization over \(U\) is injective, being injective
on \(D'\). Every relation on \(\theta\) therefore holds on
the root in \((D')^h\), hence in the henselization at each of
the indicated maximal ideals by simple-root uniqueness.
Faithful flatness and localization prove it in \(D^h\).

If the action fixes \(k\), one may replace \(S\) by \(k[S]\)
using common denominators. This choice matters for adapting
denominators in \cite[Proposition 12.10]{V}. For instance
take \(k=\mathbb F_p(z)^{\rm perf}\) and
\(S=\mathbb F_p[x,y,(x+y)z^{1/p^i}: i\ge0]\) in \(k[x,y]\)
at the origin, with the identity action and independent positive
weights on \(x,y\). Even though the fields coincide, \(d,zd\in S\)
forces \(d\) to vanish modulo \(x+y\), since the image is
\(\mathbb F_p[y]\). No nonzero such \(d\) is monomial.
Nor can powers of one nonzero \(b\in S\) clear all constants.
Specialize \(z\) to an algebraic value where a nonzero coefficient
of \(b\) survives, possible at a finite root level. The inverse
of its minimal polynomial evaluated at \(z\) cannot be cleared.

Suppose the common law coefficient \(T\) of the multiplicative
axes is fixed. If \(T\in R\), adjoin it to \(S\). Substitution
\(I_i=-X_i/(1+\epsilon_i T X_i)\) then presents the inverse.
Indeed for \(L=\prod(1+\epsilon_i T X_i)\) use
\(L^{md}G(I,Z/L^m)\), \(d=\deg_ZG\), \(m\gg0\), and clear
the other fractions likewise. Nonzero reductions persist by
invertibility of the residue substitution. If some multiplicative
axis acts nontrivially, choose a nonzero coefficient \(a_i\) of
positive degree \(i\) on \(S\). Composing that axis \(q=p^r\)
times with equal input sends the argument to \(T^{q-1}X^q\),
so \(a_i T^{i(q-1)}\in S\). For a Noetherian normal centre
the increasing ideals generated by these elements stabilize.
Cancellation of \(a_i\) gives a monic equation for \(T\), hence
\(T\in R\). At any invariant valuation the same compositions
bound these coefficients by the value of the input, forcing
\(|T|\le1\). When all such axes are trivial one can reset \(T\)
to zero. Even for the identity this may be needed after translation:
weights \(1,10\) on \(x,y\) become \(1,3\) after a Gauss
translation of radius \(e^{-3}\), taking \(y/x^4\) from norm
\(e^{-6}\) to norm \(e\).

\begin{example}[Failure for every choice of inverse carrier]\ResultNode{Failure for every choice of inverse carrier}\label{fr:legacyfail}
Take \(B=k[t,s,x]\), \(A=k[t+s,ts]+xB\), \(R=A_{xB}\)
with the \(x\)-adic valuation. This is an affine centre since
\(B\) is generated by \(1,t\) over \(k[t+s,ts,x]\).
The action fixing \(t\) and sending
\[
                         s\mapsto s+Y,\qquad x\mapsto x(1+tX)
\]
preserves \(S=k+xB\) polynomially and preserves the valuation,
by the \(x\)-filtration and passage to fractions. The inverse
has no simple-root presentation on any carrier \(C\subset R\).
Indeed any residue \(f\) of \(C\) is symmetric and \(f(t,s-Y)\)
has symmetric coefficients. Hence \(f(t,s-Y)=f(t-Y,s)\)
and \(f\in L=k(t+s)\) by independence of \(t,t-Y\) over \(L\).

For each fixed \(x\)-degree, all coefficients in \(X,Y\) of
any element of \(C[X,Y,\theta]\) would span a finite-dimensional
\(L\)-space. For \(\theta\) this follows by induction since
its coefficient of positive \(x\)-degree is multiplied by
the nonzero reduced derivative in \(L[[X,Y]]\) to give an
expression in lower coefficients. Division preserves the span
bound, by injectivity of multiplication on series with coefficients
in the quotient vector space. Choose \(g\in C\) of positive
\(x\)-order \(r\) with initial coefficient \(a(t,s)\ne0\),
by writing \(x\) as a fraction. In its inverse transform the
coefficient in degree \(r\) is \(a(t,s-Y)/(1+tX)^r\).
Dividing by the nonzero reduced denominator gives the same finite
span conclusion, impossible at \(Y=0\) since infinitely many
independent \(a(t,s)t^i\) occur up to scalars.

With \(s,Y\) absent this also rules out retaining the prescribed
\(k+xk[t,x]\) at \(k[t,x]_{(x)}\) by taking \(L=k\).
It rules out every carrier at \(R=k+xk(t)[x]_{(x)}\) as well.
This latter ring is normal by reducing an integral equation in
the discrete valuation ring, but its cotangent space is \(k(t)\)
over \(k\). These examples explain why the inverse in
Proposition~\ref{fr:family} is constructed by isometry.
\end{example}
\sectionbreakifneeded
\section{Stable charts for automorphisms of the~sharp~field}
\label{fr:sharpsec}

\begin{theorem}[Simultaneous stable charts]\ResultNode{Simultaneous stable charts}\label{fr:sharpfull}
Problem~\ref{fr:scproblem} has an affirmative answer, allowing
a separate cap \(d_i\in(0,1)\) for each translation. Thus in
Theorem \(\mathrm{SC}_F\) of \cite[\S7.3]{F}, local
monomialization at thick embeddings suffices.
\end{theorem}

The new difficulty is that the image of a function under
an automorphism may only be given by implicit equations.
Even its coefficients as a series in a parameter at zero
need not be defined there. We have already arranged that
the comparison on the generic fibre takes place at Gauss
parameters. We now use this to transport the automorphisms
themselves through the change in the valuation. The opposite
direction, returning one chart, requires division in a
local sharp ring. We shall make the errors of a single
presentation divisible by arbitrarily high powers of every
boundary branch, at the two centres simultaneously.

\subsection{The generic action and the induction statement}

Use \(Y\) for a tuple of unit Gauss variables and set
\[
                  E_\eta(Y)=\widehat{(K(Y),\eta)} .
\]
In addition to the formal maps of Theorem~\ref{fr:close},
allow finitely many isometric automorphisms \(g\) of such
fields fixing \(Y\), preserving \(K(Y)^\sharp\) over \(k\),
and satisfying \(\sup_{a\in k}|g(a)-a|<1\). The tuple can
be different for different automorphisms. Require that for
\(Y'\) a second independent copy there exists a bounded
tuple \(\delta\) in \(K\) with
\begin{equation}\label{fr:law}
 \big|g_Yg_{Y'}(f)-g_{Y+Y'+\delta YY'}(f)\big|
                  \le c |f|_\eta\qquad(f\in K,\ c<1).
\end{equation}
Here \(g_Y\) fixes \(Y'\) and the last map substitutes its
subscript for \(Y\) in the value of \(g(f)\). This is an
isometric substitution by the triangular change of parameters
of Lemma~\ref{fr:moves}. We do not require the \(\delta_i\)
to be fixed under \(g\). In the enlarged chart assertion
these automorphisms must preserve the local sharp ring
of the chart with \(Y\) adjoined, and multiply its branch
parameters by units of that ring. They fix the new Gauss
variables. We require this sharp conclusion for every new
variable torus in addition to its formal preservation.

\begin{lemma}[Passage to the completed parameter field]\ResultNode{Passage to the completed parameter field}\label{fr:complete}
The automorphisms of Problem~\ref{fr:scproblem} restrict to
automorphisms as above. Their law on moved embeddings is
equivalent to \eqref{fr:law}. Any such automorphism over a
small field with a specified tuple \(Y=a\) extends to an
ambient automorphism. Extension fixing a new finite Gauss tuple
preserves all the hypotheses.
\end{lemma}

\begin{proof}
The sharp field contains \(K(Y)\) and is contained in
\(E_\eta(Y)\), so it has the latter as its completion.
For either sign a move of an embedding at a unit Gauss tuple
is obtained by the unique isometry on this completion
extending the embedding and transporting \(Y\) to the tuple.
Indeed an ambient lift restricts to it by density, and
conversely an isometry on \(K(Y)\) with this prescription
has an ambient lift by Lemma~\ref{fr:large}. This also gives
the ambient extension of an automorphism by applying the
lemma to its restriction to \(K(Y)\). Thus the possible
values of the three moves at jointly Gauss parameters are
exactly the three evaluations used in \eqref{fr:law}.
Their comparison depends only on the Gauss norm, so nearness
for one such pair gives the same uniform estimate for every
pair. This verifies the law as in
\cite[Definition 12.4(5)]{V}, including when \(k\) moves
as allowed in \cite[Definition 7.5(4)]{F}.

For a Gauss extension fix the new variables. The two isometries
extend by the Gauss rule and remain inverse. The law extends
by the same rule on polynomials and by division on fractions.
Preservation of the sharp field in both directions follows from
Lemma~\ref{fr:transport}. The same passage between actions
and moves works for the ordinary henselization, the separable
algebraic part of the closure of \(K(Y)\), when the ground
is fixed. In that case the intermediate field is algebraic
over \(K(Y)\) and has the same finite transcendence degree.
In either case the dense intermediate field inside the
completion, can be used in Lemma~\ref{fr:lifts}.
\end{proof}

To obtain Theorem~\ref{fr:sharpfull} it suffices to prove the
enlarged assertion. Include each original coordinate torus
also as a formal map of the first type on its polynomial
or Laurent model. These tori force the Gauss rule in \(\chi\),
by Lemma~\ref{fr:torusLM}. The local monomialization
hypothesis of the problem supplies that of
Theorem~\ref{fr:close}, by embedding a thick valuation into
the prescribed ambient field as in \S\ref{fr:hahn}. Conversely
a chart on the resulting abstract Gauss extension transfers
to one over \(K(a)\) with all the required radii by
Proposition~\ref{fr:gaussweights}. Here it is the new
variables which are Gauss over \(K(a)\), and the chart field
is \(K\) with those variables adjoined. The ambient lifts
of Lemma~\ref{fr:complete} give the required automorphisms
at this tuple.

We argue by the same induction on corank. At corank zero
use the finite sharp requests of Lemma~\ref{fr:capture}
in the base case of Theorem~\ref{fr:successor}, simultaneously
with the finite coefficient requests there. No law is needed
at this stage. If the ground of a presentation is embedded
as a nonconstant trivially valued field in the Hahn field,
the identification with a constant ground made in
\S\ref{gl:actual} is allowed. The isometry between that
field and its residue copy extends by Lemma~\ref{fr:large}.
All equations and norms transport along it.

At positive corank include the additional automorphisms as
moves in the proof of Proposition~\ref{fr:motion}.
Lemma~\ref{fr:lifts} and the proof of Lemma~\ref{fr:moves}
apply verbatim to isometric automorphisms of \(E_\eta(Y)\).
Composition on classes follows by \eqref{fr:law}, applied
after isometric transport. In particular the combined residue
tuple is defined over \(L_y\) and the two original tuples,
and is jointly generic with the first one. Thus the word and
its realization apply with the new ordinary slots. For each
\(g\) we obtain equations \eqref{fr:genpol} and the test
\[
    |\Phi_X g_Y(f)-g_Y\Phi_Z(f)|\le c |f|_\eta
                   \qquad(f\in K,\ c<1)
\]
on every root at unit radius. Here and below \(K\) denotes
the field already enlarged by the preliminary Gauss variables
\(z,v\) in that proof. For an inverse automorphism the same
test follows directly by using its signed move in
Theorem~\ref{fr:graph}. There is no law condition on the
inverse as a new positive generator. This distinction lets
us transport the inverse without any assumption on the
images of the law coefficients.

\subsection{Keeping the same implicit values at two valuations}

For a regular coordinate ring \(D\) as in \S\ref{fr:sc},
write \(D(Y)\) for \(D[Y]\) localized at the Gauss centre.
Write \(\mathcal H(D[Y])\) for its local sharp ring.
This notation does not require \(D\) to be preserved
by the automorphisms.

\begin{lemma}[A common ring of presentations]\ResultNode{A common ring of presentations}\label{fr:common}
Suppose two thick valuations have the same centre on \(D\),
and let \(Y\) have unit Gauss norm for each. Their metric
closures of \(D(Y)\) identify by the identity on \(D(Y)\).
This identifies the two local sharp rings as well.
If local monomialization holds at \(\eta\), any finite
collection of bounded elements of \(K(Y)^\sharp\) for \(\eta\)
belongs to \(\mathcal H(D[Y])\) for a valuation chart \(D\)
at \(\eta\). The chart may be required to dominate any
given valuation chart with monomial denominators.
\end{lemma}
\begin{proof}
The localizations are the same, since the prime in \(D[Y]\)
is extended from \(D\). Their closures are the completion
of that one ring by Lemma~\ref{eq:small}. Indeed a ring
basis over the \(p\)-th powers adjoins the powers of \(Y\)
of exponents below \(p\), and both Gauss extensions are thick
by Proposition~\ref{eq:thick}. The residual condition on an
implicit presentation and its determinant is the same in this
completion. The series evaluations and Newton iterates agree
there by adic convergence. For the last assertion apply
Lemma~\ref{fr:integral}. Each bounded rational coefficient
in \(K(Y)\) is a quotient of polynomials with bounded
coefficients in \(K\) and denominator of norm one, by dividing
both by a largest denominator coefficient. Include the finite
list of bounded coefficients in the adaptation requests and
use the common model argument of Proposition~\ref{fr:scales}.
\end{proof}

The generic root test for \(g\) now has an analogue of
Theorem~\ref{fr:generic}. The earlier proof transported a
formal map by estimating each coefficient of its action.
For implicit functions we transport the entire value on
a finite type ring, using the common completion to keep
track of equalities.

\begin{proposition}[Transport of a sharp family]\ResultNode{Transport of a sharp family}\label{fr:sharpup}
Use the motion obtained above, its polynomial approximation
\(\tau\) and chart \(S_0\) of Lemma~\ref{fr:poly}.
Choose \(S_0\) with its volume sufficiently close to the
supremum. There is a further valuation chart \(D\) dominating
\(S_0\), chosen before the enlargement \(t>1\), such that
the following assertions hold for every sufficiently small
enlargement in Theorem~\ref{fr:analytic}.
\begin{enumerate}
\item The raised valuation \(\xi=\xi_t\) has the same centre
on \(D\) as \(\eta\).
\item Each \(g\) gives an isometric automorphism
\(g^\xi\) of \(E_\xi(Y)\), with all the same hypotheses,
including \eqref{fr:law} with a possibly increased constant
below one.
\item For both signs,
\(g^{\pm1}(S_0)\subset\mathcal H(D[Y])\) and the common
identification in Lemma~\ref{fr:common} takes these values
to \((g^\xi)^{\pm1}|_{S_0}\).
\end{enumerate}
These choices can be made for the whole finite list.
\end{proposition}

The role of the volume bound is to permit testing isometry
and the uniform law on one basis over \(p\)-th powers.
In the isometry test the two maps being compared have
different sources of boundedness. The map defined by the
implicit equations is a priori bounded only on a ring,
while the comparison map on the finite correspondence is
isometric on a field.

\begin{proof}
Apply the approximation in Lemma~\ref{fr:poly} to the complete
list of tests, including those for both signs of each sharp
family. The generic test is retained, as in
Theorem~\ref{fr:generic}, by the uniform estimate on the
completed Gauss field fixing \(Y\). Take \(c<1\) bounding
all errors after this approximation and all the errors of
\eqref{fr:law} at \(\eta\). Fix \(c<c'<1\) and \(D_*<1\)
with
\[
             c<D_*c',\qquad (c')^{p-1}<D_*.
\]
Choose \(S_0\) so that its coordinate monomials \(z^I\),
\(0\le I_j<p\), give basis estimate at least \(D_*\)
at \(\xi\) as in Theorem~\ref{fr:generic}. This estimate
also holds after adjoining \(Y\), using the basis \(z^IY^J\)
with the analogous bounds on \(J\). Indeed first group a
polynomial by its \(Y\)-exponents modulo \(p\), then use
Gauss on the coefficient expansions. Multiply fractions by
a denominator to the \(p\)-th power.

\paragraph{Two finite lists.}
Choose a chart \(D_0\) dominating \(S_0\) by
Lemma~\ref{fr:common}. Require it to contain all law
coefficients \(\delta_i\), and put the images under both
signs of the affine generators of \(S_0\) and of the ground
basis in \(\mathcal H(D_0[Y])\). Thus the entire ring
\(S_0\) maps there. For \(k\) use the Taylor formula of
Lemma~\ref{fr:transport} on the small differences of its
basis images, and use unit inversion for the localization.
Next choose \(D\) over \(D_0\) to do the same for all
images of \(D_0\). In particular, for either sign and every
map,
\[
   g^{\pm1}(S_0)\subset\mathcal H(D_0[Y]),\qquad
   g^{\pm1}(D_0)\subset\mathcal H(D[Y]).
\]
Require \(D,D_0,S_0\) to keep their centres. This needs
only finitely many tests as in Theorem~\ref{fr:saturate}.

\paragraph{The isometry test.}
Use \(g\) to denote either sign. Transfer \(g\) on \(S_0(Y)\)
into the common completion of \(D(Y)\). This is possible
since \(g\) fixes \(Y\) and is an isometry, so norm-one
denominators are units. We must show that its outputs taken
at \(\xi\) have the correct norms on the entire source.

Use the Gauss field of \(X\) at \(t\) over \(E_\eta(Y)\).
The embedding \(P_t\) extends fixing \(Y\) to an isometric
embedding of \(E_\xi(Y)\) there. Indeed it takes \(K\)
into the Gauss completion in \(X\) over \(\widehat{(K,\eta)}\),
over which \(Y\) is still unit Gauss. Compose the transferred
map with this embedding, writing \(U_t\) for the result on
\(S_0(Y)\).

In fact these values are given by restricted series in \(X\)
on a common slightly larger polydisc, including at \(t=1\).
On \(D\) use the finite generator estimate for \(\tau\)
from the convergent-word argument of
Theorem~\ref{fr:analytic}. On some polydisc of radius \(t_0>1\)
all images are bounded by one and their positive terms have
a uniform bound strictly below one. After adjoining \(Y\)
this extends to \(D(Y)\) by strict dominance of the constant
for every norm-one denominator. Each generator of the maximal
ideal has entire image of norm \(<1\), shrinking \(t_0\)
once. Thus the homomorphism into the restricted series ring
extends continuously to the adic completion of \(D(Y)\).
It agrees at \(t\le t_0\) with the embedding just described
on this completion by density. At \(t=1\) it agrees with
coefficient action by \(\tau\) fixing \(Y\), by continuity
for the original norm.

At every root of the finite comparison equations use
\[
                     V_t(f)=\sum_I g(\tau_I(f)) Z^I
                              \qquad(f\in S_0(Y)),
\]
with \(\tau\) extended fixing \(Y\). These expressions
converge by the same restriction estimates on \(S_0(Y)\)
and the isometry of \(g\) at \(\eta\). At \(t>1\) the root
is Gauss over \(E_\eta(Y)\) by \eqref{fr:genpol}, so
\(|V_t(f)|=|f|_\xi\). At \(t=1\) use strict dominance
of the constant on each nonzero argument, which follows
from the Gauss rule for \(Y\) and strictness of \(\tau\).

The generic comparison at \(1\) holds also on the enlarged
field with \(Y\), because both isometries fix it.
For each of the finitely many basis monomials and affine
generators the argument by a fixed power and polynomial
truncation in Theorem~\ref{fr:generic} applies to \(U_t,V_t\)
just constructed. Thus for these \(f\), all roots and all
sufficiently close \(t>1\),
\[
                      |U_t(f)-V_t(f)|\le D_* c' |f|_\xi .
\]
We have kept the norms of the tested elements. On \(k\)
the two constant terms in \(X,Z\) are \(g(f)\), and the
uniform strict bounds on the positive terms proved above
give absolute error strictly below one uniformly. Therefore
the error has a common absolute bound \(<1\) on \(S_0(Y)\)
by polynomial operations and unit inversion. For inversion
use \(|V_t(f)|=1\) on a unit, so \(|U_t(f)|=1\) as well.
The last Frobenius induction of Theorem~\ref{fr:generic}
replaces any absolute error \(\epsilon\) supplementing
\(c'|f|_\xi\) by \(\epsilon^p\), using the basis \(z^I Y^J\).
Thus \(U_t\) has the same norms as \(V_t\). Taking fractions
and completing defines the desired isometric embedding \(g^\xi\)
of \(E_\xi(Y)\) into itself.

\paragraph{Compatibility of compositions.}
For \(f\in D_0\) the value of \(g^\xi(f)\) is still given
by transfer of \(g(f)\) in the completion of \(D(Y)\).
Write \(f=a/b\) over \(S_0\) and transfer the equality
\(g(b)g(f)=g(a)\), using injectivity just proved on
\(S_0\). This identity of transfers extends to the
completions on the two charts by continuity. More precisely
\(g\) on \(D_0(Y)\) takes the maximal ideal into that of
the completion of \(D(Y)\), by isometry at \(\eta\).
The same holds at \(\xi\). The two maps on the adic
completions are identical, as they coincide on a dense subring.
Thus the old inverse identities on \(S_0\) hold for the two
transferred maps. They hold on the field and completion by
fixing \(Y\), taking fractions and using continuity.
In particular the transferred maps are automorphisms.
The bounds on the ground basis differences remain strict at
\(\xi\), and the Taylor expressions for all ground elements
give a common strict bound. By Lemma~\ref{fr:transport}
the two automorphisms preserve the sharp field, since their
images of \(S_0\) are in it. One can apply that lemma after
extending the isometry on \(K(Y)\) to the ambient field as
in Lemma~\ref{fr:complete}.

For the first word of \eqref{fr:law} use the same composition
argument with \(Y,Y'\) together. The outside map fixes the
independent tuple \(Y'\). For the second word substitute
\(Y+Y'+\delta YY'\) on \(D_0(Y)\), using a fresh name for
the input tuple. This gives a continuous map into
\(D_0(Y,Y')\) for both valuations, since \(\delta\in D_0\)
and the substitution is Gauss. Thus on \(S_0\) both word
values are represented in the common completion of \(D(Y,Y')\).
The difference on the basis monomials and affine generators
retains the bound \(D_*c'|f|_\xi\) for \(t>1\) sufficiently
close to one. Indeed for each element of this completion
the norm is continuous at \(1\) along these enlargements,
by the restricted expansion in \(X\) on \(D(Y,Y')\) just
proved. On the ground use the uniform estimates of the two
words separately against the identity. As before get an
absolute error \(<1\) uniformly on \(S_0\), and apply
the same Frobenius induction with the basis \(z^I\).
Division extends the comparison to \(K\), proving
\eqref{fr:law} at the raised point.
\end{proof}

The proof allows any further finite requests on the dominating
chart \(S\) of Lemma~\ref{fr:defects}. In particular we may
require that \(S\) dominate \(D\) and adapt every member
of a regular parameter tuple of \(D\). We shall use this
even for the parameters outside the boundary of \(D\).
Neither \(D\) nor \(D_0\) has to be invariant under any
automorphism.

\subsection{Division at the original centre}

We give the local argument for the return of the implicit
values. It uses approximations inside powers of an ideal,
which is stronger than approximating their norms.

\begin{lemma}[Congruences in the local sharp ring]\ResultNode{Congruences in the local sharp ring}\label{fr:congruent}
Let \(R\) be a regular coordinate ring, \(Y\) a unit Gauss
tuple and \(H=\mathcal H(R[Y])\), with
\(\mathfrak m\) the maximal ideal of \(R(Y)\). Then
\(H=R(Y)+\mathfrak m^N H\) for every \(N\ge1\).
At a thick valuation \(H\) is contained in the adic
completion of \(R(Y)\), and division of two elements of
\(H\) inside that completion gives an element of \(H\).
\end{lemma}

The congruence follows directly from the implicit equations.
The assertion about division uses a noetherian subring for
each finite list of presentations. We include the argument
to distinguish it from an assertion about closure under
arbitrary metric limits.

\begin{proof}
The containment in the completion follows from
Lemma~\ref{eq:small}. Write \(R'=R(Y)\) and choose finitely
many systems with solution tuples \(y\), initial tuples
\(y^0\) and series arguments \(w\). Over \(R'\) form the
subring generated by the solution entries and the values
of \emph{all} formal series over \(k\) in the combined finite
tuple \(w\), and localize it at its norm centre. This ring
\(B\) is contained in \(H\), by concatenating presentations,
allowing additional series outputs and inverting units.
It is noetherian. Indeed \(R'\) is essentially of finite type
over \(k\), and before localization the ring is an image
of the polynomial algebra in the solution variables over
\(R'\otimes_k k[[W]]\), using \(W\mapsto w\).
This tensor product is a localization of a finite type
algebra over \(k[[W]]\).

Write \(M=\mathfrak mB\) and let \(I\) be generated in
\(B\) by the differences \(y-y^0\). All series arguments
belong to \(M+I\). The constant and linear expansion of a
ground series has remainder in the square of its argument
ideal, by factoring two variables from each term of the tail
and grouping into finitely many series. The equations
therefore imply
\[
                       J(y-y^0)\equiv0\pmod {M+I^2},
\]
with \(J\) invertible over \(B\) by the residual Jacobian
test. Thus \(I\subset M+I^2\) and Nakayama gives \(I\subset M\).
Every series value agrees modulo \(M\) with its constant,
so \(B=R'+M\), also after localization by inversion of
norm-one representatives. In particular \(M\) is its
maximal ideal. Replacing coefficients of products of its
generators by residue representatives gives \(B=R'+M^N\)
for all \(N\). This proves the congruence for \(H\).

At a thick valuation put \(\widehat R'=\varprojlim R'/\mathfrak m^N\).
Inside it \(B\cap\mathfrak m^N\widehat R'=M^N\). Indeed use
the just proved approximation and contract to \(R'\).
For \(b,c\in B\) with \(c=bq\) in the completion, approximate
\(q\) modulo \(\mathfrak m^N\) by elements of \(R'\).
The contraction gives \(c\in bB+M^N\) for every \(N\).
Thus \(c\in bB\) by Krull intersection in \(B/bB\)
\cite[Tag \stacks{00IP}]{Stacks}. Taking \(B\) containing the two
given elements proves the last assertion.
\end{proof}

\begin{lemma}[Returning a monomial quotient]\ResultNode{Returning a monomial quotient}\label{fr:sharpdown}
Let \(C,C_1\) be valuation charts at two thick valuations,
with \(C_1=C_{\mathfrak p}\) and the same branches up to
units. Suppose \(D\subset C\) is a regular coordinate ring
on which the two centres agree and which both rings dominate.
Assume that each member of a parameter tuple of \(D\) is
divisible in \(C\) by the product of all its branches.
Let \(l\) be a polynomial in finitely many elements of \(C\)
with coefficients in \(\mathcal H(D[Y])\). Write \(l_0,l_1\)
for its two values in the corresponding local sharp rings,
the coefficients identified by Lemma~\ref{fr:common}.
For an integral monomial \(d\ne0\) in \(C\),
\[
                l_1/d\in\mathcal H(C_1[Y])
                 \quad\Longrightarrow\quad
                l_0/d\in\mathcal H(C[Y]).
\]
\end{lemma}
\begin{proof}
Let \(N\) be at least one and larger than every branch
exponent of \(d\). Approximate the finitely many coefficients
by elements of \(D(Y)\) by Lemma~\ref{fr:congruent},
with errors in \(\mathfrak m_D^N\mathcal H(D[Y])\).
They work at both valuations since the completion identification
preserves the local sharp rings and the generators of the ideal.
All the errors are divisible by \(d\) in both target rings.
The resulting ordinary value \(l'\in C(Y)\) satisfies
\(l'\in d\mathcal H(C_1[Y])\). Thus \(l'\in d C_1(Y)\)
by containment in the adic completion and contraction of
ideals under completion \cite[Tag 00MC]{Stacks}.
Every branch of \(C\) still gives a prime in the localization
\(C_1(Y)\), since its generator belongs to \(\mathfrak p\).
Factoriality of the regular local ring \(C(Y)\) therefore gives
\(l'\in d C(Y)\). Adding the original error proves the
assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fr:sharpfull}]\SeparateProof{fr:sharpfull}
We finish the induction specified at the start of this
section. At positive corank the generic word and the marked
variables have already been chosen. Use
Proposition~\ref{fr:sharpup} before constructing the finite
algebra of Theorem~\ref{fr:algebra}. Require \(S\) to dominate
\(D\) and adapt its parameters, as above. Keep all earlier
tests on \(t\), including the centres on the intermediate
rings and the norms of the branches of \(S\).

Use the smaller-corank assertion in
Theorem~\ref{fr:analytic} with the additional sharp families
\(g^\xi\) fixing the new variable \(u\), and its coordinate
torus in both the formal and the sharp list. Keep the original
coordinate tori in both lists throughout. Their sharp transports
are the actual coordinate tori by the formulas on the field,
which are rational identities and so are preserved under
the common identification after clearing denominators.
As in Theorem~\ref{fr:close}, the old and the new formal
maps remain of the two allowed types, the rational coefficient
field remains \(K_0\) and the corank has decreased.
The induction gives a chart \(C_1\) on a further Gauss extension
by a tuple denoted here by \(w\). Apply the descent of
Theorem~\ref{fr:analytic}, using only the formal maps for this
step. It gives the chart \(C\) with all formal assertions,
including unit witnesses. By construction \(C_1\) is the
localization of \(C\) with the same branches, and the old
branches of \(S\) remain adapted in \(C\). In particular
the generators of \(\mathfrak m_D\) have the divisibility
required by Lemma~\ref{fr:sharpdown}. Both centres dominate
\(D\), since its centre was unchanged.

It remains to prove sharp stability on \(C\). Use the old
automorphism \(g\) and its transported one \(g^\xi\),
extending both to fix \(u,w\). For either sign and every
\(a\in S_0[u,w]\), the two values of \(g^{\pm1}(a)\) are
of the form \(l_0,l_1\) in Lemma~\ref{fr:sharpdown}, by
Proposition~\ref{fr:sharpup}. For each \(f\in C\) write
\(f=a/d\) with \(a,d\in S_0[u,w]\) and \(d\) monomial
in \(C\). This is possible by composition of the monomial
denominators obtained in the descent, using those over
\(S_0\) when choosing \(S\). By stability on \(C_1\),
\[
        (g^\xi)^{\pm1}(a)/d,\qquad
        (g^\xi)^{\pm1}(d)/d
                      \quad\text{belong to }\mathcal H(C_1[Y]).
\]
Indeed the second is a unit since \(d\) is a monomial also
there, and the first is its product with the image of \(f\).
Apply Lemma~\ref{fr:sharpdown} to both. The returned second
quotient has norm one by the original isometry, hence is a
unit in \(\mathcal H(C[Y])\). Division gives
\(g^{\pm1}(f)\in\mathcal H(C[Y])\).
For \(f\) a branch parameter use the same lemma with
denominator \(fd=a\), now itself a monomial, to get the
unit ratio \(g^{\pm1}(f)/f\). Both maps fix \(Y\), send
all norm-one denominators to units and act on ground series
by the uniformly small Taylor substitution of
Lemma~\ref{fr:transport}. Thus they preserve the entire
local sharp ring by the composition argument following
Lemma~\ref{fr:integral}.

For the coordinate tori of \(u,w\), the same proof works
directly. Their two actions on \(S_0[u,w]\) are the same
rational multiplications by \(1+Y_j\) or its inverse on one
variable, with the other variables fixed. Their values therefore
have the required common presentations and their stability
on \(C_1\) is included in the induction. The preliminary
marking and slot variables already had their tori included
among the old maps at this step. Their sharp and formal
actions both use the indicated torus formula.

This proves the enlarged induction assertion. The extension
to the prescribed ambient field and all the conclusions
for the original tuple follow from Lemma~\ref{fr:complete}
and the Gauss transport at the start of the section.
\end{proof}

\subsection{The ordinary henselization}

In the perfect-ground version of the problem the given
automorphisms preserve the separable algebraic part of the
completed parameter field. On the output chart the required
ring is then the ordinary henselization. The comparison
raised in \cite[Remark 7.6(iii)]{F} follows from approximation
once the topology on the chart is identified.

\begin{proposition}[Algebraic elements of the completed chart]\ResultNode{Algebraic elements of the completed chart}\label{fr:intersection}
For a regular coordinate ring \(R\) at a thick valuation,
let \(A=R(Y)\) as above and \(F=\operatorname{Frac}(A)\).
Write \(F^{\mathrm h}\) for the separable algebraic part of
its metric completion. Then
\[
        \mathcal H(R[Y])\cap F^{\mathrm h}
           =\widehat A\cap F^{\mathrm h}=A^{\mathrm h},
\]
where \(\widehat A\) denotes the adic completion and
\(A^{\mathrm h}\) the ordinary henselization.
\end{proposition}
\begin{proof}
Lemma~\ref{eq:small} identifies the adic completion with
the metric closure of \(A\), containing its local sharp ring.
The local domain \(A\) is excellent, being essentially of
finite type over a field. Thus by Artin approximation in
the form \cite[Theorem 16.13.2 and Example 16.13.3,
\stacks{07QZ}, \stacks{0A1W}]{Stacks}, the elements of
\(\widehat A\) algebraic over \(F\) are precisely \(A^{\mathrm h}\).
Explicitly, a polynomial over \(A\) satisfied by such an
element has solutions in \(A^{\mathrm h}\) approximating
that root to every adic precision. There are only finitely
many roots in the fraction field of the regular completion,
so one equals it.

The henselization is the filtered colimit of pointed
\'etale neighbourhoods inducing the identity on the residue
field. Each neighbourhood is standard \'etale after localization
at the specified point \cite[\stacks{0BSK}, \stacks{00UE}]{Stacks}.
Thus every element lies in a localization obtained by adjoining
a simple root of a monic polynomial with a prescribed initial
residue in \(A/\mathfrak m_A\). Conversely these adjunctions
are pointed \'etale locally. This gives exactly the convention
in \cite[Definition 12.4(1)]{V}, puts the henselization in
\(F^{\mathrm h}\) and realizes its elements in the local sharp
ring by polynomial equations and unit inversion. The prescribed
residue matters. Mere membership in the metric closure need
not exclude the other conjugates, as suggested after
\cite[Definition 7.4]{F}. Over \(\mathbb F_2(t)\) the two
roots of \(X^2+X+t\) both lie in the \(t\)-adic completion,
namely \(\sum_{i\ge0}t^{2^i}\) and its translate by one.
The simple pole at infinity excludes a rational root.
\end{proof}

\begin{corollary}[The perfect-ground assertion]\ResultNode{The perfect-ground assertion}\label{fr:ordinary}
Theorem SC of \cite[\S12.3]{V} holds, with its ordinary
henselizations and the stated infinite transcendence degree
condition on the residue field.
\end{corollary}
\begin{proof}
Recall that fullness there means a positive lower bound on
the absolute logarithmic Jacobian on charts dominating one
chosen chart \(C\). By the given local monomialization on
\(K_0\) and the coordinate tori, Lemma~\ref{fr:torusLM} gives
local monomialization on \(K\). Thus \(K\) is thick by
\cite[Remark 7.6(iii)(a),(b)]{F}. Indeed, adapt any \(f\ne0\)
on a chart dominating \(C\). Each dual logarithmic derivation
there sends \(f\) to an element of norm at most \(|f|\).
The inverse change of basis has entries bounded by the
reciprocal Jacobian bound, by the adjugate identity. This
bounds all the original derivations, as needed in
Proposition~\ref{eq:thick}. The coordinate systems agree
with the absolute ones because \(k\) is perfect.

The given Hahn field \(\Omega\) may lack the smallness
inequality used in Theorem~\ref{fr:sharpfull}. Embed it in a
larger real Hahn field by extending its coefficient field.
Every valuation of \(K_0\) trivial on \(k\) already embeds over
\(k\) into \(\Omega\), by Poonen's embedding theorem
\cite[\S5, Theorem 2]{frP}. Indeed its residue field has
finite transcendence degree over \(k\) by the Abhyankar
inequality, so embeds in the prescribed algebraically closed
residue field. The value group is already a subgroup of
the reals. Consequently local monomialization at embeddings
in \(\Omega\) suffices in the larger field as well, by
transporting the whole valued field with its ground. The
hypothesis only concerns images on which the ground is
trivially valued.

Write \(F=K(a)\). Use the given automorphisms on its
completion, unchanged in the larger ambient. Preservation of \(F^{\mathrm h}\)
implies preservation of \(F^\sharp\) by
Lemma~\ref{fr:transport} in both directions, since
\(F^{\mathrm h}\subset F^\sharp\). Equation~\eqref{fr:law}
is unchanged. To see its equivalence with the ambient law
in the original field, the lift in Lemma~\ref{fr:complete}
is available by Proposition~\ref{gl:liftres}. All prescribed
isometries on the finite transcendence degree fields over
\(k\) have residue isomorphisms extendible to the whole
coefficient field by matching transcendence bases.

Apply Theorem~\ref{fr:sharpfull} and realize its added variables
also in \(\Omega\) by Proposition~\ref{fr:gaussweights}.
Transport the chart and the completed-field actions by
Gauss identification, and extend the latter to the original
ambient field by the preceding lifting argument. They fix
\(k\), as the initial actions do. With the new variables
fixed, both signs of every old action still carry the new
rational field into its separable algebraic closure in the
completion. This follows on the old field from the hypothesis,
and the new torus images are rational. Thus each action
preserves the separable algebraic part of the new completion,
by transitivity of separability. The resulting field and
chart are thick in the sense needed for
Proposition~\ref{fr:intersection} by the Gauss rule.
Intersect sharp stability with this separable algebraic
part, also for every branch ratio. This gives the required
ordinary stability. Monomial denominators, adaptation, caps
and unit witnesses are the unchanged ring assertions of
Theorem~\ref{fr:sharpfull}.
\end{proof}
\section{Points on a chart when the ground moves}\label{fr:joins}

A chart chosen after a change of valuation may be given over
a different ground from the image of the old one. The local
sharp ring depends on this choice, since its implicit systems
allow entire series of ground coefficients. We first recover
the required finite type condition.

\begin{lemma}[Changing the ground of a centre]\ResultNode{Changing the ground of a centre}\label{fr:reground}
Let \(R\) be a valuation chart ring with fraction field \(L\).
If an \(F\)-finite subfield \(\eta\subset R\) makes \(L/\eta\)
finitely generated, the same \(R\) is the localization at the
centre of a bounded affine \(\eta\)-model of \(L\).
\end{lemma}
\begin{proof}
Write \(E=\kappa(R)\), \(d=\dim R\), \(z=(x,y)\) and
\(b(J)=\log_p[J:J^p]\). Finite extension preserves \(b\) by
the tower formula, and rational extension adds the transcendence
degree. The affine dimension formula over the original ground
\cite[Tags \stacks{00P0}, \stacks{00P1}]{Stacks} therefore
gives \(d=b(L)-b(E)=\#z\). Since \(z\) generates the maximal
ideal, \(R\) is regular.

Any residue tuple algebraically independent over \(\eta\)
lifts to a tuple which, together with \(z\), is algebraically
independent over \(\eta\). Indeed the lowest-degree terms
of a relation in \(z\) cannot cancel in the polynomial graded
ring \cite[Tag \stacks{00NO}]{Stacks}. Hence \(t=\operatorname{trdeg}_\eta E\)
is finite and \(d+t\le n=\operatorname{trdeg}_\eta L\).
By taking finite algebraic subextensions over a transcendence
basis we have \(b(E)\le b(\eta)+t\). But \(d+b(E)=b(\eta)+n\),
so \(d+t=n\).

Choose lifts \(u\) of such a transcendence basis and put
\(L_0=\eta(u,z)\). Then \(L/L_0\) is finite. Any residue
family independent over \(\eta(\bar u)\) lifts to an
\(L_0\)-independent family. Clear denominators in a putative
relation and again compare the first homogeneous terms in \(z\).
Thus \([E:\eta(\bar u)]\le[L:L_0]\).
Take an affine \(\eta\)-subalgebra in \(R\) containing \(z\),
residue generators and numerators and denominators of generators
of \(L/\eta\). Normalize it and localize at the centre, obtaining
\(D\subset R\) by normality of \(R\). This is again essentially
of finite type and excellent
\cite[Tags \stacks{07QW}, \stacks{035S}]{Stacks}.

The residue fields agree and \(\dim D=n-t=d\).
Lifting coefficients of successive monomials in \(z\) gives
a surjection \(\widehat D\to\widehat R\). The source is a
normal local domain and dimensions are unchanged
\cite[Tag \stacks{0C23} and \stacks{07NU}, Lemma 15.44.1]{Stacks},
so the kernel vanishes. Since the fraction fields agree,
contraction of principal ideals by faithful flatness
\cite[Tag \stacks{00MC}]{Stacks} gives \(D=R\).
\end{proof}

In particular the proof never needs the compositum of the
grounds to lie in \(R\). Both \(\mathbb F_p(t)\) and
\(\mathbb F_p(t+x)\) lie in \(\mathbb F_p(t)[x]_{(x)}\),
although their compositum contains \(1/x\).

\subsection{Product charts and their local sharp rings}

For a field \(L\) of arbitrary \(p\)-rank use thickness on
each finite list independent over \(L^p\), namely a lower norm
bound by a positive constant times the largest norm of the
coefficients in every combination. This agrees with
Proposition~\ref{eq:thick} for finite \(p\)-rank.

\begin{lemma}\ResultNode{Lemma}\label{fr:join-gauss}
Thickness descends through any finite tuple of independent
indeterminates and ascends through every finite Gauss tuple
of arbitrary positive radii. Suppose \(F\) thick, \(F/\kappa\)
finitely generated over an \(F\)-finite ground, and take \(b\)
Gauss over \(F(\alpha)\), with \(\alpha\) unit Gauss over \(F\).
Let \(R\) be a valuation chart of \(F(b)\) containing \(\kappa\).
Then \(A=(R[\alpha])_{(v)}\) is a valuation chart over \(\kappa\)
of the thick field \(F(b,\alpha)\), with the same parameters
and the residue basis enlarged by \(\alpha\).
\end{lemma}
\begin{proof}
For descent, independence over \(L^p\) persists over \(L^p(b^p)\)
by coefficient comparison. For ascent choose an absolute
\(p\)-basis of \(L\). Its box monomials times \(b^I,\ I<p\),
form the new box by sorting exponents and clearing denominators
by \(p\)-th powers. Each finite sublist has a lower bound.
Indeed for polynomial coefficients in the \(b_i^p\), different
exponent classes do not mix, so apply the old bound on each
coefficient and the Gauss maximum, allowing the finitely many
weights \(|b^I|\). Clear denominators to obtain the general
bound. Any finite independent list uses only finitely many
box terms, and an invertible minor gives its bound.

Joint Gauss norms interchange the two blocks by clearing
denominators. Apply Lemma~\ref{fr:reground} to \(R\). With
\(\mathfrak m=\mathfrak m_R\) the centre in \(R[\alpha]\)
is exactly \(\mathfrak m[\alpha]\), and the quotient field
of its residue algebra is \(E(\bar\alpha)\), \(E=\kappa(R)\).
The valued residue field is likewise enlarged rationally,
by dividing a pair of polynomials of equal norm by one
largest coefficient. Thus the algebraicity test persists,
the value group is unchanged, and the coordinate and residue
bases extend by the box calculation. This proves all chart
conditions, also for an empty block.
\end{proof}

Write \(H_\eta(A)\) for the local sharp ring of
\S\ref{fr:sharp} using series over \(\eta\). A centred map to
the complete ambient field is bounded by one and takes small
elements to small elements. In particular it sends units to
elements of norm one. Boundary conditions, when specified,
add preservation of the norms of the branch parameters.

\begin{proposition}\ResultNode{Proposition}\label{fr:joinpoints}
Let \(A\) be a chart ring of a thick field with finite type
centre over \(\eta\), and \(H=H_\eta(A)\). Then
\[
 A\subset H\subset\widehat A=\overline A,\qquad
 \mathfrak m_H=\mathfrak m_AH,\qquad
 H=A+\mathfrak m_A^N H\quad(N\ge1).
\]
Every centred point on \(A\) extends uniquely to \(H\). Pointwise
distance \(<1\) between two such points on \(A\), or any uniform
upper bound on their distance there, persists on \(H\).
Every \(h\in H\) has one implicit presentation with residue in
\(A\) giving its value at every extended point.
\end{proposition}
\begin{proof}
Lemmas~\ref{eq:small} and \ref{fr:congruent} give the topology,
inclusion and congruences, allowing no extra variables. The
case \(N=1\) gives the residue and maximal ideal, since unit
inverses are implicit values. The image of the finite parameter
ideal generators under any centred map has a common bound \(d<1\).
Hence the map extends uniquely to \(\widehat A\), and on \(H\)
any centred extension agrees by the congruences with errors
\(\le d^N\). This gives the distance assertions by approximation,
using the maximum of the two bounds for \(d\). For the pointwise
strict assertion a single approximation modulo the maximal
ideal suffices. The formal series in a presentation converge
adically on their arguments in \(\mathfrak m_H\). Consequently
the extended map transports the system to its evaluated system
at the point, including its residue class. Uniqueness of the
small solution gives the last assertion.
\end{proof}

\begin{proposition}[Transport of the ground]\ResultNode{Transport of the ground}\label{fr:jointransport}
An ambient isometry \(g\) transports \(H_\eta(A)\) onto
\(H_{g\eta}(gA)\) for every bounded centred ring with ground
\(\eta\). In Lemma~\ref{fr:join-gauss} suppose \(g\) fixes
\(\alpha\), has \(\sup_{c\in\kappa}|g(c)-c|<1\), and
\(g(R)\subset H=H_\kappa(A)\). Then \(g(H)\subset H\).
If \(g^{-1}(R)\subset H\) as well, \(g(H)=H\).
For each branch with \(g(x)/x\in H\), both signs then have
boundary ratios in \(H^\times\).
\end{proposition}
\begin{proof}
Transport the coefficients, residue tuple and equations by
\(g\). Convergence and the unit Jacobian condition are preserved
in both directions. For the second assertion \(g(A)\subset H\)
by inversion of norm-one denominators. Replace every transported
series coefficient \(g(c)\) by the Taylor series of \(c\) in
\(g(s)-s\), where \(s\) is a finite \(p\)-basis of \(\kappa\),
as in Lemma~\ref{fr:transport}. These extra arguments are small
elements of \(H\). Concatenate their presentations and those of
the finitely many polynomial coefficients and initial entries
with the transformed system. Small arguments are zero modulo
\(\mathfrak m_H\), and every new initial entry has a representative
in \(A\). The residual Jacobian is block triangular with invertible
diagonal. This proves the inclusion. The inverse has the same
uniform bound on the original ground by isometry. Finally the
forward ratio has norm one and the inverse ratio is its inverse
transported by \(g^{-1}\).
\end{proof}

\subsection{Lifts of a family on the second chart}

Write \(\alpha=(a,c)\) and \(B=(R[a])_{(v)}\). Thus
\(A=(B[c])_{(v)}\) by clearing unit denominators.
Two maps on \(B\) are in the same unit ball if their uniform
distance is \(<1\) and their values on each branch differ by
strictly less than its norm. A map in this ball about a centred
boundary point is again such a point.

\begin{lemma}\ResultNode{Lemma}\label{fr:join-near}
Let \(\sigma_0\) be a centred point on \(H\). A map on \(B\)
within \(\theta<1\) uniformly of \(\sigma_0|_B\) and new parameter
values \(t_i\) with \(|t_i-\sigma_0(c_i)|<1\) admit a centred
extension to \(H\) within
\(\delta=\max(0,\theta,\max_i|t_i-\sigma_0(c_i)|)\) of \(\sigma_0\).
Omit the last maximum for the empty tuple.
\end{lemma}
\begin{proof}
Algebraic independence suffices to substitute in \(B[c]\).
Termwise subtraction gives the asserted bound on every polynomial,
since all factors are bounded. Denominators of norm one retain
norm one, giving the same bound by subtraction of fractions.
This part only requires that the target ring of the original
point contain the unit inverses. Apply Proposition~\ref{fr:joinpoints}
for the extension to \(H\).
\end{proof}

Here is the precise comparison of lifts used with two successive
charts. Let \(R_1\subset R_2\) be chart rings on a thick field
\(K\) with centres essentially of finite type over \(k\), and
\(R_1\) containing an affine model \(D\) of \(K\) over \(k\).
Set \(B_i=(R_i[a])_{(v)}\) for \(a\) unit Gauss over \(K\),
and allow auxiliary variables \(u\) over \(K(a)\). Let \(Q:K(u)\to F\) be a field isomorphism onto
the image field, fixing \(u\), with \(Q(k)=\kappa\),
and use Lemma~\ref{fr:join-gauss} over that image. Assume
\(R\) contains \(Q(R_2),u,b\). In the application its model
already contains \(Q(D),u,b\), so contains \(\kappa\),
as required there. Suppose \(Q\) is centred on \(R_2\) and
sends its branches to monomials in \(R\) of the original norms.
These conditions hold in particular for a presented change
reducing to the identity on a dominating chart and multiplying
each old branch by a factor of residue one, once the images
are adapted.

A lift of a point \(P\) on \(B_1\) with specified auxiliary
values \(u,b\) is a centred map \(\pi:B\to\Omega\) with those
values and \(\pi Q=P\) on \(R_1\), agreeing also on \(a\).
Call the point generic when this lift is the restriction of an
ambient isometry \(j\) fixing \(a\). Equality or existence of
lifts in the same unit ball defines the corresponding relation
on points with auxiliary values.

\begin{theorem}\ResultNode{Theorem}\label{fr:join-family}
There is a centred boundary map
\[
 \rho:H_k(B_2)\longrightarrow H_\kappa(B)\subset H
\]
extending \(Q\) and fixing \(a\). Suppose the two signs of a
family move on \(R_1\) are given by elements \(G_\pm(f)\)
of \(H_k(B_2)\), evaluated at a centred boundary point there.
The moves fix the values of \(a,u,b\).
Suppose they are transported on \(F\) to the two signs of an
automorphism family preserving \(F(a,c)^\sharp\), with a
stable isometric extension \(g\) fixing \(a,c,u,b\), as in
Proposition~\ref{fr:jointransport}, for all branches. In other words
the transported values at \(Q(f)\) are \(\rho(G_\pm(f))\)
and \(g\) agrees with the forward family on \(F(a,c)\).
Then either move takes generic points to generic points and
preserves the unit-ball relation based at any generic point.
\end{theorem}
\begin{proof}
The two Gauss rules for \(a\) show that \(Q\), extended by
fixing \(a\), is centred from \(B_2\) to \(B\). A unit polynomial
has a unit coefficient whose image remains a unit. Concatenate
presentations as in Proposition~\ref{fr:jointransport}, now
transporting the ground exactly. This gives \(\rho\), with
independence of presentations by Proposition~\ref{fr:joinpoints}.
The inclusion into \(H\) follows by the same equations.
Boundary norms persist at every centred boundary point of \(B\).
For a Laurent monomial in the ring, clear negative exponents
before applying the point and divide the nonzero scalar images
afterwards.

Isometries agreeing on \(F(a,c)\) agree on its metric closure,
hence on the sharp field. Since the given family preserves
that field onto itself, inverse agreement holds on \(F(a,c)\)
as well. Thus for a centred point \(\sigma\) of \(H\) extending
a boundary lift, \(\sigma\rho\) is a permissible evaluating
point and
\[
      \sigma g^{\pm1} Q(f)=\sigma\rho(G_\pm(f)).
\]
Consequently \((\sigma g^{\pm1})|_B\) lifts the moved point.
It is centred at the boundary since the branch ratios are units.
If two extensions have uniform distance \(\le\delta<1\) on \(H\)
and their restrictions lie in one unit ball, precomposition
by either sign keeps this property. Indeed for \(x\mapsto xw\)
the two summands in the difference are each strictly smaller
than \(|x|\), by the old relative estimate and the bound on
the difference of the values of \(w\).

A generic point has just one lift even among arbitrary ring
maps with the prescribed restrictions. They agree with \(j\)
on \(Q(D)[u,b,a]\), of fraction field \(F(b,a)\). Thus every
denominator used to compare them has nonzero image. The generic
image is now witnessed by \(jg^{\pm1}\). For any other point in
the same ball, extend its witnessing lift near \(j|_H\) by
Lemma~\ref{fr:join-near}, prescribing \(j(c)\) unchanged.
The two precomposed lifts give the required unit ball. This
also shows that a separately specified isometric realization
of the original move is immaterial, since the argument uses
only its restrictions.
\end{proof}
\sectionbreakifneeded
\section{Specialization of point actions and translation~discs}\label{fr:act}
The rational-function comparison in \S\ref{fr:genericsec}
can be made before specifying a point of a chart. In applications
that actually specialize the parameters, one needs a stronger
order of choices. A single scale must work for all points of
all sufficiently high charts. Furthermore an inverse translation
whose parameter depends on the point must recover a whole ball.
We prove these two assertions independently.

\subsection{A finite list before varying the chart}

Use a complete nonarchimedean field \(\Omega\).
For a pair \((A,I)\) call \(\alpha:A\to\Omega\) admissible
when \(\alpha A\subseteq\Omega^\circ\) and
\(\alpha I\subseteq\mathfrak m_\Omega\).
A henselian function is a polynomial output on a square system
\(G(Y)=0\) over \(A\), with a prescribed root \(y_0\) modulo
\(I\) and Jacobian determinant invertible there. Its residue
is the approximate output modulo \(I\). At an admissible map
use the unique root within distance \(<1\) of \(\alpha y_0\).
Indeed the linear inverse has norm at most one by the adjugate,
and Newton iteration squares the error at each step. Uniqueness
follows since the linear term dominates the remaining terms
in a nonzero difference of norm below one. Thus the output
differs by less than one from the evaluation of any residue
representative. Functions are constrained only at admissible
maps. Juxtaposing systems gives ring operations with their
expected residues. An invertible residue allows inversion
by adjoining \(Zh(Y)=1\) for output \(h\) and prescribing
the residual inverse. In particular products and all integer
powers of residue-one functions have residue one.

\begin{lemma}[Testing one value]\ResultNode{Testing one value}\label{fr:actid}
For a normal domain \(A\) and connected nonempty
\(\gSpec(A/I)\), equality of two such functions at one
injective admissible map implies equality at all admissible
maps.
\end{lemma}
\begin{proof}
Use their difference \(z\) on the \'etale algebra \(B\)
obtained by inverting the Jacobian determinant on the system
\cite[\S10.143]{Stacks}. The approximate solution gives
\(B\to A/I\), and each distinguished solution gives a map
to \(\Omega^\circ\) with that prescribed reduction.
By flatness \(B\) embeds in its generic algebra, a finite
product of fields \cite[Tag \stacks{00U3}]{Stacks}. The
idempotent equal to one precisely on the factors where
\(z\ne0\) lies in \(B\) by commutation of integral closure
with \'etale base change \cite[Tag \stacks{03GE}]{Stacks},
applied to \(A\subset\operatorname{Frac}A\). It vanishes at
the injective test since this test factors through one
generic field. Thus it is zero in \(A/I\) by connectedness
and hence at every distinguished solution. Multiplication by
this idempotent fixes \(z\), proving the assertion.

Connectedness matters. For \(A=\mathbf F_3[t]\),
\(I=(t(t-1))\) use \(Y^2-Y=0\) with approximate root \(t\).
The two injective admissible maps to \(\mathbf F_3((u))\)
sending \(t\) to \(u\) and \(1+u\) select zero and one.
\end{proof}

Let \(K\) be nontrivially valued with valuation ring \(O\).
Use \(A_R=R[T]\) for bounded subrings \(R\subset O\),
and \(I_R=(R\cap\mathfrak m_O)A_R\). It is prime by
reduction of coefficients. Evaluation at a bounded tuple
over a map bounded on \(R\) and strictly small on its
small elements is admissible by finite sums and products.

\begin{proposition}[A prescribed divisor]\ResultNode{A prescribed divisor}\label{fr:actscale}
Suppose a henselian function \(f\) over \((A_O,I_O)\)
has norm \(<|\varpi|\) at one isometric coefficient map
and unit Gauss tuple, \(0\ne\varpi\in O\). There exists
\(0\le\rho<1\) such that for each \(\rho<|\nu|\le1\)
in \(K\) a finite \(S_\nu\subset O\) works for every
\(S_\nu\subset R\subset O\). Namely there is a henselian
function \(h\) over \((A_R,I_R)\) of residue zero with
\[
          f(P,s)=P(\varpi)\,h(P|_R,P(\nu)s)
\]
for every isometric coefficient map and bounded tuple.
The divisor itself is not needed as a coefficient of \(h\).
\end{proposition}
\begin{proof}
Let \(z\) denote the output polynomial and lift the
residual determinant to \(c\in O^\times\), since a unit
in a polynomial ring over a field is constant.
In the Gauss norm on polynomials put
\[
 y_{n+1}=y_n-c^{-1}\operatorname{adj}(J_G(y_n))G(y_n).
\]
If \(\epsilon<1\) bounds the initial error and determinant
difference from \(c\), all \(y_n\) have the initial reduction,
the determinant difference remains bounded by \(\epsilon\),
and \(\|G(y_n)\|\le\epsilon^{n+1}\) by the linear term
and the quadratic remainder. Choose
\(0<|\delta|<|\varpi|\) and take \(y=y_n\) with
\(\|G(y)\|<|\delta|\). At the test the selected root is
within \(|\delta|\) of \(y\), so \(\|z(y)\|<|\varpi|\)
by the Gauss hypothesis. The polynomials
\[
 H=\delta^{-1}\operatorname{adj}(J_G(y))G(y+\delta W),
       \qquad Z=\varpi^{-1}z(y+\delta W)
\]
satisfy \(\|H-cW\|<1,\ \|Z\|<1\).
For every sufficiently large \(|\nu|\le1\) these inequalities
persist after \(T\mapsto T/\nu\), by the finite coefficient
list. Include the resulting coefficients and \(c,c^{-1}\)
in \(S_\nu\). The scaled equation \(H=0\) now has simple
residual root zero and \(Z\) gives the required output.
At the parameters \(P(\nu)s\) the original equations are
recovered, since the adjugate is invertible there and the
lifted root has the prescribed reduction. This proves the
identity with the same finite controls at every later ring.
\end{proof}

Let \(k\subset K\) be trivially valued. Use a directed
system of normal local subrings \(R_i\subset O\) over \(k\)
with finite boundary lists \(x_i\subset R_i\setminus\{0\}\).
They are localizations of finite type algebras at the
valuation centre. Assume that later rings contain earlier
ones, old boundary entries become Laurent monomials in new
ones up to units, and any finite list of nonzero field
elements can be made monomial with its bounded entries
in the ring. An element monomial in a chart keeps its norm
under every centred map, meaning an admissible coefficient
map over \(k\) retaining all boundary norms. Indeed clear
negative exponents, evaluate and divide by the nonzero
boundary values. Units and their inverses are bounded.

For example use all valuation charts under local
monomialization over a perfect ground, ordered by
domination with monomial denominators. A common upper chart
comes from combining finite affine models, requesting
old branches and denominators of each generating list
over each initial model. Products with multiplicities
then clear numerator and denominator of every later
fraction, since local unit denominators remain units.
This is also transitive by the same calculation. The rings
are regular by the parameter count and hence normal.
All these conditions persist under any bijective
reindexing preserving the order and ring and boundary data.

\begin{theorem}[Extension of a point action]\ResultNode{Extension of a point action}\label{fr:actextend}
Suppose that an isometric \(k\)-embedding \(P:K\to\Omega\)
with a unit Gauss tuple of the given arity exists.
Let \(\ell(P,s)\) be \(k\)-embeddings for every isometric
\(P\) and bounded \(s\). For each \(f\in K^\times\)
assume \(\ell(P,s)(f)/P(f)\) given by one henselian
function over \(O[T]\) of constant residue \(c_f\in O^\times\).
For each initial \(i\) there is \(\rho<1\) such that for
every \(\rho<|\nu|\le1\) some \(j_0\ge i\) works for
\emph{every} \(j\ge j_0\). The element \(\nu\) belongs
to \(R_j\) and is monomial, and for each admissible
\(\alpha:A_{R_j}\to\Omega\) there is a ring map
\(T_\alpha:R_i\to\Omega\) agreeing on \(k\) with \(\alpha\)
and satisfying
\[
        T_{(P|_{R_j},P(\nu)s)}=\ell(P,s)|_{R_i}.
\]
For every \(b\in R_i\), \(T_\alpha(b)\) is henselian
in \(\alpha\), with constant residue giving a homomorphism
on \(R_i\) killing the small elements. Centred evaluations
give centred maps.

If all multipliers preserve leading terms, the residue
is \(b\) itself modulo \(I_{R_j}\), and for every monomial
\(b\in R_i\) one has \(T_\alpha(b)=\alpha(b)Y_b(\alpha)\)
for a henselian function of residue one. These conclusions
apply in particular to the multipliers of Lemma~\ref{fr:letters}
over perfect constants.
\end{theorem}
\begin{proof}
For a finite list \(S\) of affine generators and boundary
entries, apply Proposition~\ref{fr:actscale} with divisor
one to each multiplier minus \(c_f\). Take the maximum
radius, then for the chosen \(\nu\) include all its finite
controls together with \(\nu,c_f\) in the monomialization
requests. Omit zero. Thus over every later ring there are
generator functions \(z_f(\alpha)=\alpha(f)(\alpha(c_f)
+h_f(\alpha))\), of constant residue represented by
\(r_f=f c_f\), realizing the embeddings on the indicated
evaluations. For a zero generator use zero.
Every multiplier has unit norm at isometric evaluations,
so the embeddings are isometric.

Here is the localization step, which also works for any
generator functions with constant residues and the same
realization. The ring \(A_{R_j}\) is normal by
\cite[Tag \stacks{030A}]{Stacks}. The scaled Gauss
evaluation is injective by the coefficient maximum, since
\(\nu\ne0\). Thus every polynomial relation among the
generators holds on the functions at all admissible maps by
Lemma~\ref{fr:actid}, using \(\alpha\) on the coefficients.
If \(|q(S)|=1\), evaluation there gives \(|q(r)|=1\)
by the residue estimate. Hence \(q(r)\) has its inverse
in \(R_j\), and \(q(z)\) has norm one everywhere admissible.
Now \(p(z)/q(z)\) gives the unique extension to the
localization with residue represented by \(p(r)/q(r)\).
These classes are independent of the fraction, since
evaluation at the isometric point detects differences of
constant representatives modulo small elements. They
give a ring map and vanish on small inputs by the same test.
For centred maps each old boundary norm persists by its
monomial expression and the unit norm of the multiplier.
This proves centredness.

In the leading-preserving case \(c_f-1\) is small by
evaluation at \(s=0\), so every residue is the original
element. For a unit \(b\) divide by its invertible constant
evaluation to get \(Y_b\). For each boundary entry use
the constructed multiplier. For a Laurent monomial times
a unit multiply the corresponding factors with their
integer exponents. The identity holds at a scaled Gauss
point by the field calculation and hence everywhere by
Lemma~\ref{fr:actid}. In particular this proof never
divides by a possibly zero boundary image at an arbitrary
admissible map. For a given extension with constant residues
the residue and ground assertions also follow directly from
evaluation at zero and comparison at the scaled Gauss tuple,
respectively. If maps on inadmissible points are required
one may use any fixed field embedding there.
\end{proof}

For a field \(K\) of finite transcendence degree inside
a large field as in \S\ref{fr:hahn}, the Gauss hypothesis
holds over each isometric image by
Proposition~\ref{fr:gaussweights}. The scale interval need
not meet the value group of a discretely valued field.
The radius in the original parameter is \(1/|\nu|\),
with the threshold chart chosen only after \(\nu\).

\subsection{Translation with an error in the law}

The following calculation isolates the part of stability that
does not require exact commutation. Use decreasing domains
\(L_0\supset\cdots\supset L_6\) in a point set.
For parameters \(s\) in an abelian group \(G_0\) let
\(\Theta_s,\Psi_s\) take \(L_{i+1}\) into \(L_i\)
for \(0\le i<6\), be inverse in both orders on \(L_2\)
and satisfy
\[
        \Theta_c\Theta_s Q\approx\Theta_{s+c}Q
                                            \qquad(Q\in L_3)
\]
for a symmetric relation \(\approx\). Write \(s\equiv t\)
for congruence modulo a subgroup \(G_1\). A designated
genericity condition on \(s\) at \(P\) is unchanged under
this congruence. Fix two sets of centres \(E_0,E_1\),
\(E_0\subset L_6\). Generic translates of either kind
lie in \(E_1\). Assume the following.
\begin{enumerate}
\item Balls \(B(Q)\) are equivalence classes. At \(Q\in E_1\)
the ball lies in \(L_6\), absorbs \(\approx\)-neighbours of
all its members, and
\(\Theta_{c'}B(Q)=B(\Theta_c Q)\) for generic \(c\)
at \(Q\) and \(c'\equiv c\).
\item For \(P\in E_0\) and generic \(s,s'\) at \(P\)
one can find \(t\) generic there such that \(t-s,t-s',s-t\)
are generic at \(\Theta_sP,\Theta_{s'}P,\Theta_tP\),
respectively.
\end{enumerate}

\begin{proposition}[The disc and its tests]\ResultNode{The disc and its tests}\label{fr:actdisc}
For \(P\in E_0\) and generic \(s\) there,
\(\mathcal D(P)=\Psi_s B(\Theta_sP)\) is independent of
\(s\), contains \(P\) and lies in \(L_5\).
For \(Q\in L_4\) and \(s'\equiv s\),
\[
        Q\in\mathcal D(P)
       \quad\Longleftrightarrow\quad
        \Theta_{s'}Q\in B(\Theta_sP).
\]
For a further map \(A\) and \(Q\in\mathcal D(P)\)
with \(AQ\in L_4\), \(\Theta_s AQ\approx A\Theta_s Q\),
membership of \(AQ\) is equivalent to
\(A\Theta_s Q\in B(\Theta_sP)\).
\end{proposition}
\begin{proof}
For a fixed \(s\) the inverse laws give the level bound,
self-membership and the equivalence when \(s'=s\), even
for \(Q\in L_2\). For \(Q\in L_3\) and
\(\Theta_{s'}Q\in B(\Theta_sP)\) one has
\[
 \Theta_{s'+c'}Q\in B(\Theta_{s+c}P)
                  \quad(c\text{ generic at }\Theta_sP,\ c'\equiv c).
\]
Indeed translate the ball and absorb the two errors at the
centre \(\Theta_c\Theta_sP\in E_1\). No transitivity of
\(\approx\) is needed. Thus translation from \(s'\) to \(t\)
and then to \(s\) in the second hypothesis gives inclusion
of the corresponding discs, using equal parameter increments
at each step. Interchanging \(s,s'\) gives equality.

For the congruence test take \(t\) for the pair \(s,s\).
Go from \(t\) to \(s\) and \(s'\) with the congruent
increments \(s-t,s'-t\) to prove necessity. For sufficiency
use \(t-s,t-s'\) to return to \(t\). The last test follows
by absorption in both directions at \(\Theta_sP\).
\end{proof}

\begin{corollary}[A variable inverse]\leavevmode\ResultNode{A variable inverse}\label{fr:actvar}\ignorespaces
Suppose \(\lambda\) is \(G_0\)-valued on \(L_1\) and
unchanged under both moves there. Put \(a=\lambda(P)\)
and let \(s=a+c\) be generic at \(P\in E_0\).
Suppose \(V\subseteq L_6\) contains \(\Theta_aP\),
\(\lambda\equiv a\) on \(V\) and \(B(\Theta_sP)\),
and
\[
       \Theta_c V=B(\Theta_c\Theta_aP).
\]
Then \(\mathcal D(P)=\{\Psi_{\lambda(Q)}Q:Q\in V\}\).
\end{corollary}
\begin{proof}
The last ball equals \(B(\Theta_sP)\) by absorption.
For \(Q\in V\), \(d=\lambda(Q)\),
\(R=\Psi_d Q\in L_5\), we have
\(\Theta_{d+c}R\approx\Theta_c Q\). Since \(d+c\equiv s\),
Proposition~\ref{fr:actdisc} gives \(R\in\mathcal D(P)\).
Conversely for \(R\) there, \(d=\lambda(R)
=\lambda(\Theta_sR)\equiv a\). Thus \(Q=\Theta_d R\in L_4\)
satisfies \(\Theta_c Q\in B(\Theta_sP)\), by the test and
absorption. Surjectivity on \(V\) and injectivity of
\(\Theta_c\) on \(L_2\) give \(Q\in V\). Now
\(\lambda(Q)=d\) and \(\Psi_d Q=R\).
\end{proof}

\begin{corollary}[Compatible changes of point]\ResultNode{Compatible changes of point}\label{fr:actcompat}
Suppose \(\Phi,\Phi^-\) have the same level losses and
inverse laws as the two moves, preserve \(E_0,E_1\), and
take balls at \(E_1\) into the balls of their respective
images. Suppose the following comparisons are available
for \(P\in E_0\).
\begin{enumerate}
\item For generic \(s,t_0\) at \(\Phi P,P\), respectively,
\(\Theta_s\Phi P\approx\Phi\Theta_{t_0}P\). For each
\(Q\in\mathcal D(P)\) the same comparison holds at \(Q\)
with \(s\) fixed and some \(t\equiv t_0\).
\item For generic \(s_0,t\) at \(P,\Phi^-P\), respectively,
\(\Theta_{s_0}P\approx\Phi\Theta_t\Phi^-P\).
For each \(Q\in\mathcal D(P)\) the same comparison holds
with \(t\) fixed and some \(s\equiv s_0\).
\end{enumerate}
One pair in each clause suffices. Then each map carries
the disc into the disc of the image.
\end{corollary}
\begin{proof}
In the first clause \(\Theta_tQ\in B(\Theta_{t_0}P)\).
Apply \(\Phi\) and absorb both errors in the ball of
\(\Theta_s\Phi P\). Since \(\Phi Q\in L_4\) this proves
the first assertion. In the second clause
\(\Theta_s Q\in B(\Theta_{s_0}P)\), so both compared
images under \(\Phi\) belong to this ball. Apply \(\Phi^-\)
at its centre \(\Phi\Theta_t\Phi^-P\in E_1\).
Cancellation is valid since \(\Phi^-Q\in L_4\) and
\(\Theta_t\Phi^-Q\in L_3\). Use the disc test at
\(\Phi^-P\).
\end{proof}

\subsection{Recognizing the specialized ball}

The parameters that occur on a changed chart are rational
functions of the Gauss coordinates. The precision needed
in Corollary~\ref{fr:actvar} can be fixed before choosing
the degrees of these functions.

Write \(w=(u,b_1,\ldots,b_m)\) with \(r=|u|\in(0,1)\)
and each \(0<|b_l|<1\). Points have a chart component
and a tuple \(w(P)\) fixed by both moves, with the prescribed
norms on \(L_1\). At the inclusion point \(I\in E_0\)
write \(w(I)=w\). Use \(G_0=\{s:|s|\le\rho\}\) with
\(1<\rho r\), \(G_1=\{s:|s|r<1\}\), with maximum norms.
At \(I\) genericity means \(us\) is unit Gauss for the
coefficients of the point and \(w\). For example let these
chart coefficients belong to \(K(a)\), let \(u,s_*\) be
jointly Gauss over \(K(a)\) at radii \(r,1\), and let \(b\)
be Gauss over \(K(a)(u,s_*)\). Then
\(\beta=s_*/u\) is generic. Indeed group the polynomial
maximum first by \(b\), then by \(s_*\), interchange the
finite maxima and clear one common denominator. This gives
the full coefficient condition over \(K(a)(u,b)\).

\begin{lemma}[Finite norm controls]\ResultNode{Finite norm controls}\label{fr:actcontrol}
Suppose \(q:E\hookrightarrow\Omega\) fixes the tuple \(w\)
in \(E\), and \(R\) is the centre localization of \(q(A_0)\)
for a fixed algebra \(A_0\subset E\). Each \(w_l\) is a
monomial in the chart \(R\) and belongs to it.
Suppose members of \(B(\Theta_s I)\), \(s\) generic at \(I\),
are either the centre or given by two lifts on a common
extension of \(R\) evaluating \(w\) at the respective tuples.
Require that the first lift be centred, that their differences
on the ring have norm \(<1\), and their relative differences
on branches have norm \(<1\).

For specializations \(\vartheta:E\hookrightarrow\Omega\)
fixing \(w\), use a chart \(R'\) with ring the centre
localization of \(\vartheta(A_0)\) and branches transported
from \(R\) via \(\vartheta q^{-1}\). Use any set
\(\mathcal U\) containing \(I\) whose points lift over an
extension \(S\supseteq R'\) containing \(w\), with the same
difference bounds relative to inclusion and with the
prescribed tuple evaluations. There is a finite
\(H\subset E\) such that if \(|\vartheta f|=|q f|\)
for \(f\in H\), then
\[
       |w_l(P)-w_l|<|w_l|\quad\text{for all }l,\qquad
         P\in\mathcal U\ \text{or}\ P\in B(\Theta_s I).
\]
\end{lemma}
\begin{proof}
For the original ball a unit of \(R\) and its inverse are
bounded under the first lift. Thus its image has norm one
and its two images have ratio in \(1+\mathfrak m_\Omega\).
So do the branch images. Clear negative powers in the
monomial identity before evaluation and use that this group
is closed under integer powers. The centre itself has the
same tuple as \(I\), giving also the diagonal case.

For the second calculation write each unit coefficient
as \(qg_l\), with \(g_l=a_l/d_l,\ a_l,d_l\in A_0\),
\(|qd_l|=1\). Include \(g_l,d_l\) in \(H\).
Then \(\vartheta g_l\) is a unit of \(R'\) and the
transported monomial identity holds by the two field
embeddings. This finite choice also works for any specified
finite list of localized elements by retaining their actual
denominators. Apply the same ratio calculation with inclusion
as the first lift. In this case a norm-one coefficient in
\(S\) is enough even without its inverse there.
\end{proof}

\begin{proposition}[Equality for a specialized chart]\ResultNode{Equality for a specialized chart}\label{fr:actball}
Under the preceding assumptions choose \(j\) with \(|b_j|=r\)
and polynomials \(c_i\) with integral coefficients. Put
\[
 \lambda(P)_i=\frac{c_i(w_j(P)/w_0(P))}{w_0(P)},\qquad
 F(P)=\Theta_{\lambda(P)}P,\qquad d=\beta-\lambda(I).
\]
Assume that after finite norm controls chosen before the
specialization, polynomials and points, one has
\[
 \mathcal U,\ F(\mathcal U)\subseteq L_6,\qquad
 \Theta_d F(\mathcal U)=B(\Theta_d\Theta_{\lambda(I)}I).
\]
Then after one such finite choice \(\mathcal U=\mathcal D(I)\)
for every controlled specialization and all the polynomials.
\end{proposition}
\begin{proof}
Combine the given finite tests with Lemma~\ref{fr:actcontrol}.
On \(L_1\) the quotient in \(c_i\) has norm one, so
\(|\lambda|\le1/r<\rho\) and both moves preserve \(\lambda\).
On either tested ball the quotient differs from \(b_j/u\)
by less than one, by the two strict relative bounds.
An integral polynomial is \(1\)-Lipschitz on the unit ball
by the difference of powers formula, and for \(|z|\le1\),
\(|v-u|<r\) we have \(|z/v-z/u|r<1\). Thus \(\lambda\)
is congruent to \(\lambda(I)\) on both balls, hence also
on \(F(\mathcal U)\). Use Corollary~\ref{fr:actvar} with
\(V=F(\mathcal U)\) and \(c=d\), since \(d\in G_0\) and
the sum is generic. Its inverse image is exactly
\(\mathcal U\) by the inverse law on \(L_2\).
\end{proof}

In particular one may impose on the specialized lifts
agreement on the full intersection of the two chart rings,
preservation of the unit Gauss parameters modulo small
elements, and the tuple evaluations, using a uniform error
bound below one on the entire extended ring. Inclusion
witnesses \(I\) in that case. The level and two image
hypotheses must hold for the resulting set of points with
all these restrictions. In \S\ref{eq:symmetries} the
corresponding tests are carried out over a valued ground.
\section{The displacement of a translation}\label{fr:dist}

Let \(P:K\hookrightarrow\Omega\) be an isometric point in
Theorem~\ref{fr:start}. Write \(D_n=\tau_n\) for the divided
derivatives in the ordinary parameter \(y\) of the chart \(R\).
In the complete ambient field set \(D(s)=\{b:|b|\le s\}\) and
\[
 U_n=\sup_{f\in K^\times}|D_nf|r^n/|f|,\qquad
 W(s)=\sup_{n>0} U_n(s/r)^n\quad(0\le s\le r).
\]
A shift by \(b\), \(|b|<1\), prescribes \(y\mapsto P(y)+b\),
leaves the other coordinate images unchanged and requires the
embedding \(Q_b\) to be within uniform distance \(<1\) of \(P\)
on \(R\). We impose no isometry in this definition.

\begin{proposition}\ResultNode{Proposition}\label{fr:displacement}
A shift is unique when it exists. On \(D(r)\) it exists and
preserves initial forms. Write
\(B(b)=\sup_{f\ne0}|Q_bf-Pf|/|f|\).
For \(b\) Gauss over \(P(K)\), \(0<|b|=s<1\), it always exists and
\[
 B(b)=\begin{cases}
 W(s)=\sup_{a\ge0} U_{p^a}(s/r)^{p^a}&s\le r,\\
 \infty&s>r .
 \end{cases}
\]
The function \(W\) maps \([0,r]\) homeomorphically and increasingly
onto \([0,1]\), with \(W(s)\le s/r\).
\end{proposition}
\begin{proof}
On \(R\) evaluate \(\sum P(D_nf)b^n\), which is within \(|b|\)
of \(P\). Two candidates at distance at most \(\theta<1\)
on \(R\) have distance at most \(\theta^q\) for every
\(q=p^h\), by expansion over \(R^q\) in the common coordinate
monomials (Lemma~\ref{fr:finite}). For \(s\le r\) evaluation
on the field follows from Theorem~\ref{fr:start}. For Gauss \(b\)
the maximum formula on \(R\) gives injectivity at all \(s<1\).
Above \(r\) some \(f\in R\) must increase in norm, since otherwise
the coefficient bounds on \(R\) would extend to fractions by
formal division. Its powers give infinite displacement.

On \(D(r)\), \(B(b)\le W(|b|)\), with equality for Gauss
parameters by applying the maximum formula to the difference
series. For \(n\) not a power of \(p\), choose a nonzero
base-\(p\) digit in position \(a\). Then
\(D_{p^a}D_{n-p^a}=\binom n{p^a}D_n\) by additivity, and the
binomial equals that digit in the prime field by expanding
\((1+T)^n\). Thus \(U_n\le U_{p^a}U_{n-p^a}\). This gives the
formula and, off the prime powers, the stronger bound \(W(s)^2\)
for the weighted term. The tails tend to zero locally uniformly
below \(r\). At \(r\) the supremum is one by Theorem~\ref{fr:start},
and every smaller value is beaten by a single term already below
\(r\). Strict increase follows from \(U_1>0\) and the bound
\(W(s')\ge(s'/s)W(s)\) for \(s'\ge s>0\).
In fact \(\limsup_a U_{p^a}=1\), since \(U_{pn}\ge U_n^p\)
by testing on powers.
\end{proof}

\begin{theorem}[Exceptional directions]\ResultNode{Exceptional directions}\label{fr:directions}
For \(0<t<r,\ |\pi|=t\), let \(i,j\) be the extreme indices
\(a\) attaining the maximum defining \(W(t)\) on prime powers.
The condition \(B(b)<W(t)\) for \(b\in D(t)\) cuts out an
\(\mathbb F_p\)-space of residues \(\overline{b/\pi}\) of dimension
at most \(j-i\). On the whole closed disc
\[
   \sup_{f\ne0}|Q_bf-Q_cf|/|f|=B(b-c),\qquad
   \{b\in D(r):B(b)\le W(t)\}/D(t)\quad\text{is finite}.
\]
At \(|\pi|=r\), the residues giving \(B(b)<1\) form an at most
countable \(\mathbb F_p\)-space.
\end{theorem}
\begin{proof}
Take additive maps \(K\to\Omega\) of operator norm \(\le W(t)\)
modulo those of smaller norm. This is a residue vector space.
By the uniform tail bound and the preceding product estimate the
difference has class
\[
  \sum_{a=i}^j [\pi^{p^a}P D_{p^a}]\,
                             \overline{b/\pi}^{\,p^a}.
\]
The last coefficient is nonzero even if its norm is a supremum.
Compose with a linear functional nonzero on that coefficient.
After factoring out the initial Frobenius on the variable the
scalar polynomial has degree \(p^{j-i}\), giving the bound.
Ties are locally finite on \((0,r)\), by uniform decay, positivity
of the linear term and pairwise intersection of distinct powers
at most once.

Simultaneous translation of two evaluations by \(d\in D(r)\)
does not increase their distance. Indeed
\(Q_{b+d}f=\sum Q_b(D_n f)d^n\) by overconvergence and iterativity,
and \(|D_nf|r^n\le|f|\). Translate back to prove equality.
Thus the indicated sublevel \(A\) is a subgroup containing
\(D(t)\). Choose \(t<s<r\) with no tie in \((t,s]\), so
\(A\cap D(s)=D(t)\). Choose \(f\in K^\times,\ n>0\) witnessing
\(|D_nf|s^n>W(t)|f|\). Truncate \(\tau(f)\) after applying
\(P\) and subtracting \(P(f)\), to a polynomial \(G\) with
error \(<W(t)|f|\) at \(r\). For \(b\in A\), in \(G(b+X)\)
the \(n\)-th term at \(s\) beats the constant, since the
untruncated \(n\)-th coefficient is \(Q_b(D_nf)\). Thus
\(b+D(s)\) contains a root over an algebraic closure, by
factoring \(G\). Distinct cosets give disjoint discs, hence at
most \(\deg G\) cosets occur. Taking \(t\uparrow r\) along a
sequence gives the last assertion by the distance identity.
\end{proof}

\begin{example}[Every permitted dimension]\ResultNode{Every permitted dimension}\label{fr:dsharp}
Fix \(0\le i\le j\) and any \((j-i)\)-dimensional
\(\mathbb F_p\)-space \(V\) in \(k=\overline{\mathbb F}_p\).
In Example~\ref{gl:critical} write \(s,y\) for \(t,x\), and
\(F=k(s,y)\). For \(j=0\) the derivative norm there gives
the sole maximizing index zero below the endpoint. Otherwise
put \(Q=p^j\), choose \(Q-1+1/Q<\gamma_1<\alpha<Q\) there
and, in the algebraically closed Hahn field, solve
\[
 H(x)=s+y,\qquad H(T)=\Big(\prod_{c\in V}(T-sc)\Big)^{p^i}.
\]
The product is additive by induction, since adding one direction
changes \(G\) to \(G^p-G(sc)^{p-1}G\). Both extreme degrees
\(p^i,Q\) occur, and each nonzero coefficient at \(n\) has
norm \(\rho^{Q-n}\). Thus \(|x|=\rho^{1/Q}\).
The powers of \(x\) below \(Q\) have distinct value classes
modulo \(F^\times\), whose additive values in units of that
of \(s\) lie in \(\mathbb Z_{(p)}\). They are an orthogonal
basis of \(K=F(x)=k(s,x)\), with residue field still \(k\)
by comparison of unique largest terms in ratios. Every derivation
on \(K\) is bounded on \(F\) by Example~\ref{gl:critical} and
the values at \(s,y\). On the orthogonal basis one adds only the
bound \(|Dx|/|x|\). Thus \(K\) is thick by
Proposition~\ref{eq:thick}.

Translate \(x\) on \(k[s,x]_{(s,x)}\), keeping \(s\) as
boundary. The induced translation in \(y\) is by \(H(T)\).
The radius is \(r=\rho^{\alpha/Q}<|x|\), since
\(\|H\|_r=r^Q\) and the orthogonal expansion preserves the
bound. At any larger radius the leading term of \(H\) strictly
dominates, so substitution into a polynomial gives its Gauss norm
at the \(Q\)-th power of the radius. Apply this to the translated
minimal polynomials of the partial sums to exclude every increase.
At \(t=\rho\) the first derivative in \(y\) times \(H\) contributes
operator norm \(W=\rho^{Q-\alpha}\) at each nonzero degree of \(H\).
Higher terms in \(H\) have bound \(W^2\), and motion of the basis
powers contributes at most \(\rho^{1-1/Q}<W\). Thus the extreme
indices are \(i,j\). At the inclusion point with \(\pi=s\), each
\(b=sc,\ c\in V\), fixes \(F\). Its error is at most the last
basis bound. These directions exhaust Theorem~\ref{fr:directions}.

For clarity these rational planes admit the full monomialization
test. Starting with small parameters \(u,v\), \(|u|\ge|v|\),
replace \(v\) by \(v'=v/u-c\) using its quotient residue \(c\).
Keep the old divisor at ties when possible. Commensurability
gives a tie in finitely many steps by the Euclidean algorithm.
There both parameters become powers of one times units.
Each polynomial of order \(h>0\), divided after substitution
by \(u^h\), restricts on \(u=0\) to a nonzero polynomial in
\(v'\) of degree \(\le h\). Order cannot increase. A persistent
positive order would force the pure term \((v')^h\) at every
step. Then \(|v'|>|u|\) would make the next transform a unit,
so \(u\) could be retained forever, subtracting the same positive
value from the polynomial at every step. This is impossible.
Treat numerators and denominators of the model generators,
tests and denominators expressing the first two coordinates
over the model, then continue through another tie. All are
monomials times units on the final chart. Clearing successive
parameter divisions now gives monomial denominators over the
model, since each old parameter is itself monomial there. A
common clearing factor handles localization at a unit. The final
parameters still freely generate the rational field, the residue
is \(k\), and every small test has positive boundary exponent.
\end{example}

\subsection{An endpoint supplied by a single immediate extension}

For comparison, consider the simultaneous perturbation theorem
of Temkin \cite[Theorem 3.1.9]{eqTop}. The first composition in
its proof requires care. In the completed two-variable unit
Gauss field over \(\mathbb F_p((u))\), first changing \(x\)
to \(x+uy\) and then \(y\) to \(y+u\) introduces an extra \(u^2\)
in the image of \(x\). Instead, let \(r_i>0\) be the distances
from the generators to the algebraic closures of the completed
fields generated by the others. Factoring a polynomial in the
\(i\)-th variable gives the bound \(r_i^{-n}\) on its relative
divided derivative of order \(n\). Iterate on the resulting
polynomials to get \(|D_I f|r^I\le|f|\). Thus simultaneous changes
strictly smaller than \(\delta r_i,\ 0<\delta<1\), change each
nonzero polynomial by less than \(\delta|f|\), since it uses
only finitely many variables. Subtraction of fractions and
approximation within \(\delta|f|\) give the same estimate on the
completion, and density gives the asserted isomorphism.
We now allow equality in one radius test.

\begin{proposition}\ResultNode{Proposition}\label{fr:immediate}
In a complete valued field \(\Omega\) take an algebraically closed
subfield \(F\) and \(x\notin F\) with positive unattained distance
\(r\) from \(F\). This holds in particular for \(F\) complete and
\(F(x)/F\) immediate. Take \(u\) Gauss over \(F(x)\) of radius
\(r\), \(L=F(x,u)\), \(H=\widehat L\). The substitution
\(x\mapsto x+uT\) fixing \(F,u\) defines an isometric map
\(\Theta:H\hookrightarrow H\langle T\rangle\) with iterative
coefficients \(D_n\). For each isometric \(P:H\to\Omega\) and
\(|s|\le1\), its evaluation \(\ell(P,s)\) gives an additive
action on points with external parameters, fixing the images of
\(\overline F\) (topological closure) and \(u\). For \(s\ne0\)
and every \(f\ne0\)
\[
 |\ell(P,s)f-Pf|<|s||f|,\qquad
 \sup_{f\ne0}|\ell(P,s)f-Pf|/|f|=|s|.
\]
The same holds on \(L\), where each series converges on a
strictly larger disc.
\end{proposition}
\begin{proof}
Completeness of \(F\) implies positive distance. If a minimum
occurred at \(c\), immediacy would supply an element of \(F\)
with the same initial form as \(x-c\), improving it.
Compare Temkin \cite[\S3.2.3, Lemma 3.2.4]{frSmallT}. In (ii)
there the real factor in the bound requires the absolute value
of the binomial coefficient, as \(X^p+cX\) in characteristic
\(p\), \(0<|c|<r^{p-1}\), shows at \(i=p,\ j=1\).

For \(f=A(x,u)/B(x,u)\ne0\), factor every nonzero coefficient
polynomial in \(x\) of \(A,B\) over \(F\). Choose \(0<q_f<1\)
bounding \(r/|x-c|\) over all roots. The product formula for
translation and the Gauss maximum in \(u\) give
\(|D_n f|\le q_f^n |f|\), since the bound for a normalized
denominator persists under geometric inversion. Thus evaluation
also gives the unique rational substitution on the generators,
and the product and iterativity formulas follow by formal
substitution twice. The map extends isometrically to \(H\)
in the complete restricted series ring. Its positive coefficients
on each nonzero \(f\in H\) have norms at most
\(\max(q_g,|f-g|/|f|)|f|\), for any \(g\in L\) closer than
\(|f|\). This proves strictness. The elements \(x-c\) give the
supremum. Addition of the external scalars on generators gives
the law and inverse on \(L\), hence on \(H\) by continuity.

If \(\Omega\) is algebraically closed and spherically complete,
one may take \(s=a_j\) in a joint unit Gauss tuple over \(L\)
and fix the entire tuple. Indeed the same estimate applies to
polynomials in \(u,a\) by the joint Gauss maximum. The finite
substitution thus preserves leading terms and extends to an
ambient automorphism by Proposition~\ref{fr:lead}. This gives an
extension for each prescribed substitution individually.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:ground-bound}
Let \(\lambda_0\subset F,\ \lambda_0\subseteq\lambda\subseteq H\)
be trivially valued fields. For finitely generated \(\lambda/\lambda_0\)
there is a uniform bound \(q|s|\), \(q<1\), on the displacement
of \(\lambda\) at every point. In characteristic \(p>0\), if
\(\lambda=\lambda_0\lambda^p(B)\), for each point the exact bound is
\[
 \sup_{c\in\lambda,\ 0<|s|\le1}
      \frac{|\ell(P,s)c-Pc|}{|s|}
 =\sup_{c\in\lambda,\ n>0}|D_n c|
 =\sup_{b\in B,\ n>0}|D_n b|,
\]
with empty supremum zero. Thus finite relative \(p\)-degree
suffices, and \(\lambda=\lambda_0\lambda^p\) gives fixedness.
\end{proposition}
\begin{proof}
A common strict coefficient bound on a finite generating list
passes to polynomials and fractions, as all nonzero denominators
have norm one. In characteristic \(p\) iterate the generation
identity with \(p^h>n\). Every \(c\) is polynomial in finitely
many \(b\)'s over \(\lambda_0\lambda^{p^h}\), which is fixed
modulo \(T^{n+1}\). Thus every positive contribution in degree
\(n\) uses a positive coefficient on \(B\). For each individual
nonzero difference series, divide by a largest coefficient and
reduce. A unit \(s\) avoiding the roots of the resulting nonzero
polynomial exists because the residue field contains that of \(F\),
an infinite field. This realizes the coefficient maximum.
\end{proof}

\begin{example}\ResultNode{Example}\label{fr:limits}
For infinitely many generators the supremum can be one.
Let \(k=\mathbb F_p(d_1,d_2,\ldots)\) be rational, and let
\(F\) be the relative algebraic closure of \(k(t)\) in the
spherically complete Hahn field with algebraically closed
coefficients \(\bar k\), with \(0<|t|<1\).
Choose integers \(m_1\ge2,\ m_{n+1}>n\prod_{i\le n}m_i\),
\(z_i^{m_i}=t,\ c_n=\sum_{i\le n}t/z_i\).
The nested balls of centres \(c_n\) and radii
\(|t|^{1-1/m_{n+1}}\) have a common \(x\), at the exact indicated
distances by comparison with the next centre. For \(c\in F\)
within \(|t|\), the powers of \(c-c_n\) below \(m_{n+1}\)
would have distinct value classes over \(k(t)\), yet lie in an
extension of degree at most \([k(t,c):k(t)]\prod_{i\le n}m_i\),
a contradiction for large \(n\). Adjoin a Gauss variable of norm
\(|t|\) and complete. The elements
\(g_n=d_n+z_{n+1}^2(x-c_n)/t\) have independent residues and
generate a trivially valued rational field. Their first
coefficients have norms \(|t|^{2/m_{n+1}}\to1\).

In every model of Proposition~\ref{fr:immediate}, in any
characteristic, some completed series has radius exactly one.
Choose \(q_n=r/|x-c_n|\uparrow1\) strictly and put
\(f_n=a_n/(x-c_n)\), \(a_n\in F^\times,\ M_n=|f_n|\).
After choosing \(M_1<1\), take successively increasing \(e_n\)
so that \(M_n q_n^{e_n}\) beats all \(M_i q_i^{e_n}\) with
\(i<n\), and \(M_n^{1/e_n}>1-1/n\).
Choose \(M_{n+1}<\min(M_n/2,M_n q_n^{e_n})\), possible since
the distances force a nontrivial valuation on \(F\).
In \(\sum f_n\) the coefficient of index \(e_n\) therefore has
norm exactly \(M_n q_n^{e_n}\), proving the assertion.
\end{example}
\section{Exterior distances and Cartier discrepancy}\label{fr:exterior}

For a valued field extension \(K/k\) in characteristic \(p>0\)
use the K\"ahler seminorm of Temkin \cite[\S4.1.1]{eqMet}.
The projective exterior seminorm is the infimum over finite
presentations by sums of \(a\,du_1\wedge\cdots\wedge du_r\)
of the largest \(|a|\prod|u_i|\). For one differential compare
Brezner and Temkin \cite[Theorem 3.1.4]{frBT} for a parameter
on a one-dimensional analytic field, and for completed
base change in degree one see van der Put
\cite[Proposition 7.1]{glvdP} over the field of \(p\)-th powers.

\begin{theorem}\ResultNode{Theorem}\label{fr:wedge}
Set \(F=kK^p\). For any finite tuple in \(K\),
\[
 \|dh_1\wedge\cdots\wedge dh_r\|
 =\prod_{i=1}^r \operatorname{dist}(h_i,F(h_1,\ldots,h_{i-1})).
\]
For \(F\subseteq G\subseteq K\) the algebraic injection
\[
 K\otimes_G\bigwedge\nolimits^r\Omega_{G/F}
 \longrightarrow \bigwedge\nolimits^r\Omega_{K/F}
\]
is isometric even for degenerate seminorms. The constants
on the two sides matter, as in Example~\ref{gl:wrongbase}.
\end{theorem}
\begin{proof}
Derivations over \(k\) kill \(F\), with no change of cost.
Extend \(p\)-bases over \(F\) to see injectivity
\cite[Tag \stacks{07P2}]{Stacks}. Subtraction from each \(h_i\)
of an element of its preceding field leaves the wedge unchanged.
This gives the upper bound, settling also every zero distance.

First suppose \(K/F\) finite. Inside \(\widehat K\) one has
\(\widehat G=\widehat F G,\ \widehat K=\widehat F K\) by
density and closedness of finite-dimensional subspaces over
the complete field \(\widehat F\)
\cite[Theorem 5.5, p.~9]{glAbs}. Choose a \(p\)-basis of
\(\widehat G/\widehat F\) in \(G\) and extend it inside \(K\)
to one of \(\widehat K/\widehat F\). Distances to the preceding
fields are positive and unchanged on replacing \(\widehat F\)
by \(F\), by density. For \(c>1\), subtract near-best
approximants over \(F\) in triangular order, obtaining a list
\(b\) with \(\prod_i(|b_i|/d_i)^{p-1}\le c\), where \(d_i\)
are the successive distances.

Theorem~\ref{gl:jac} on the completed fields bounds each term
of the monomial expansion of \(a\) by \(c|a|\). Differentiation
bounds the \(db_i\)-coefficient of \(da\) by \(c|a|/|b_i|\).
Taking minors in each presentation gives
\[
 \max_I |a_I|\prod_{i\in I}|b_i|
  \le c^r\left\|\sum_{|I|=r}a_I\,db_I\right\| ,
 \qquad db_I=\bigwedge_{i\in I}db_i .
\]
For \(G=F(h)\) and positive distances one can start with \(h\)
itself as first block. Its wedge persists under triangular
change and passage to completions cannot increase cost. Letting
\(c\downarrow1\) gives the lower bound.

For general \(G\), wedges on the first block with coefficients
in \(K\) span a dense subspace of the source. Indeed the first
block generates a dense subfield of \(G\) over \(F\), and
\(\|dg-dg'\|\le |g-g'|\). On this span the left side of the
display bounds the source cost from above and the right side
is at most \(c^r\) times the target seminorm before completion.
Pass to the closure and let \(c\downarrow1\). The reverse
inequality holds on every presentation.

For arbitrary fields take the finite subextensions over \(F\)
generated by the data in one source expression in \(G\) and
then by all entries of both that expression and any proposed
target presentation in \(K\). Equality in the smaller target
follows by the algebraic injection. The finite result bounds
the original source seminorm by that cost. The same reduction
for \(h\) leaves the preceding fields unchanged.
\end{proof}

\subsection{The infimum on a chart}

Let \(K/k\) now be finitely generated over a perfect trivially
valued field. Recall the ordinary coordinates of
\cite[Definition 12.4]{V}. The residues of \(W\) separate the
residue field of the centre precisely when they form its
absolute \(p\)-basis (Proposition~\ref{gl:pfnormal}).
For regular coordinates \(t=(x,y,W)\), the parameter and residue
monomials with exponents below \(p\) form a ring \(p\)-basis
in the sense that they freely span over the powers. Indeed
the ring is finite over its powers. Modulo \(\mathfrak m^{[p]}\)
successive expansion in residue monomials terminates by
nilpotence of the parameter ideal. Apply Nakayama and count
after passage to the field, as in Lemma~\ref{fr:finite}.
This needs no independence of the parameter values.
For a monomial chart the equality of the residue transcendence
degrees means exactly that the valued residue field is algebraic
over that of the centre, equivalently the monic residue test by
lifting coefficients. The dimensions, affine models and
denominator tests thus agree in the ordinary and absolute
conventions over \(k\).

\begin{proposition}\ResultNode{Proposition}\label{fr:chartnorm}
Assume local monomialization. With \(C\) an ordinary monomial
chart write \(\beta_C=(d\log x,dy,dW)^{\rm t}\),
\(q_C=\prod|y_i|\prod|W_j|\), and
\(\epsilon_C=\inf_{C'}|\det A|\) for
\(\beta_C=A\beta_{C'}\) on dominating charts. Then
\[
 \|\textstyle\bigwedge\beta_C\|=\epsilon_C,\qquad
 \Delta_t=q_C/\epsilon_C,\qquad C_t=(q_C/\epsilon_C)^{p-1}.
\]
Thickness means \(\epsilon_C>0\) for one, equivalently every,
chart. The infimum is attained exactly at corank zero, when
it is one.
\end{proposition}
\begin{proof}
Express a tuple \(d\log h\) of full length by \(L_C(h)\beta_C\).
The determinant defining \(\Delta_t\) has norm
\(q_C|\det L_C(h)|\). Adapt the \(h_i\) on one dominating chart
by including the old boundary among the requests over the old
affine model. Then \(L_{C'}(h)=L_C(h)A\) is integral by the
Laurent monomial formulas and the ring basis. Conversely at
every \(C'\), take \(h=t'\). Then
\(|\det L_C(t')|=1/(q_{C'}|\det A|)\ge1/|\det A|\).
This proves the middle identity, allowing infinity.
Theorems~\ref{gl:jac} and \ref{fr:wedge} give the other two,
and Proposition~\ref{eq:thick} gives the thickness test.

Attainment forces \(q_{C'}=1\) by the last lower bound, hence
no \(y'\). Conversely in corank zero the basis monomials are
orthogonal by the expansion in Lemma~\ref{fr:tight}. Thus
\(C_t=q_C=1\) and the identity chart realizes the infimum.
\end{proof}

Orthogonality here does not imply finite Frobenius on the
valuation ring. For instance monomial weights \(1,\sqrt2\)
on the rational plane give residue \(k\) and arbitrarily
small positive values. Thus \(\mathfrak m=\mathfrak m^{[p]}\),
so a finite free module over the powers would have rank one
by reduction, whereas its field rank is \(p^2\). A finite
torsion-free module over a valuation ring is free by dividing
a relation by a largest coefficient. See Datta and Smith's
correction \cite[Theorems 0.1 and 1.1]{eqDS}. The factor \(p\)
in Lemma~2.2(b) there requires a nonzero principal maximal ideal,
as the trivial valuation already shows.

\subsection{A discrepancy from one rational volume form}

For an additive field map satisfying
\(\psi(a^Q b)=a\psi(b)\), \(Q=p^e>1\), use Canton's discrepancy
\cite[Definition 3.2]{frCanton}, with \(v=-\log|\cdot|\),
\[
 A(v;\psi)=\sup_{m\ge1,\ \psi^m(f)\ne0}
      \frac{v(f)-Q^m v(\psi^m(f))}{Q^m-1}.
\]
Every fixed \(m\) gives the same supremum. Each quotient is
a weighted average of the one-step quotients with weights
\(Q^j\), \(0\le j<m\). Conversely normalize \(\psi(f)=1\)
by dividing by the \(Q\)-th power of the output. Then
\(\psi^m(f^{S_m})=1\) for \(S_m=(Q^m-1)/(Q-1)\).
For an integral witness with nonzero output \(u\) on a compatible
prime quotient, use \(u^{2Q^m}(u^{-Q}f)^{S_m}\). It is integral,
maps to \(u^2\) and preserves the quotient. This supplies the
clearing step in \cite[Proposition 3.11]{frCanton}. Right
multiplication \((\psi\cdot h)(f)=\psi(hf)\) therefore subtracts
\(v(h)/(Q-1)\), even at infinity.

\begin{theorem}\ResultNode{Theorem}\label{fr:discrepancy}
Let \(X\) be a normal \(k\)-variety, \(v\) centred on \(X\)
and trivial on \(k\). Fix a rational volume form \(\omega\ne0\)
and an effective rational divisor \(\Gamma\) with
\((Q-1)(\operatorname{div}\omega+\Gamma)\) Cartier. Take its
local equation \(d\) at the centre. In an absolute \(p\)-basis
\(t\) write \(\omega=w\bigwedge dt_i\) and let \(P_t^e\)
extract the \(Q\)-th root of the top box coefficient. Then
\(\psi=P_t^e\cdot(d w^{1-Q})\) is independent of \(t\), and
\[
 A(v;\psi)=-\log\|\omega\|-\frac{v(d)}{Q-1}.
\]
With local monomialization this equals
\(\sup_C(v(a_C)-v(d)/(Q-1))\) over ordinary charts dominating
the local ring, where \(\omega=a_C\bigwedge\beta_C\).
One may restrict to refinements of any one such chart.
Attainment is equivalent to corank zero.
\end{theorem}
\begin{proof}
Under change to a basis \(h\) of Jacobian \(J\), \(w\) becomes
\(w/J\) and \(P_t^e=J P_h^e J^{-1}\) by
Corollary~\ref{eq:fpow}. Moving \(J\) inside as \(J^Q\)
proves independence. The same corollary gives
\(A(v;P_t^e)=\log\Delta_t+\sum v(t_i)\), which is
\(-\log\|\bigwedge dt_i\|\) by Theorems~\ref{fr:wedge}
and \ref{gl:jac}. Apply the twist rule. Changing \(\omega\)
by \(f\) changes \(d\) by \(f^{Q-1}\) up to a local unit,
leaving the value unchanged. Under refinement
\(a_{C'}=a_C\det A\). Apply Proposition~\ref{fr:chartnorm},
using \(-\log0=+\infty\). The same calculation with twist
\((\prod x_i)^{p-1}\) gives \(-\log\epsilon_C\), and with
\((\prod t_i)^{p-1}\) gives \(\log\Delta_t\).
\end{proof}

\paragraph{Comparison with the log smooth formula.}
Over algebraically closed \(k\) assume log resolutions for Weil
divisors on varieties birational to \(X\), as in Canton
\cite[Theorem 4.7]{frCanton}. For a dominating smooth model
\(\pi:Y\to X\) let \(D\) contain the exceptional divisors and
the strict transform of the boundary, with simple normal
crossings. In Definition~4.3 there take the union of supports
of \(K_Y,D\) before cancellation. Otherwise on
\(\mathbb A^1\) with \(\omega=dt/t,\ \Gamma=0\), every \(D\)
through the origin would be excluded, and the order there
would retract to zero despite discrepancy one.

Choose the least permitted \(e>0\). The field operator in
Theorem~\ref{fr:discrepancy} generates the local Cartier algebra
in the degrees divisible by \(e\), as in
\cite[Definition 2.18, Lemma 2.19]{frCanton}. Indeed in a regular
local ring include the residue basis lifts in the parameter
box. Complementary monomials and right multiplication by \(Q\)-th
powers then give every inverse Frobenius functional from the top
projection. In codimension one the multiplier has order
\((Q-1)\operatorname{ord}\Gamma\), exactly the divisor twist.
Normality tests both image regularity and regularity of a
right multiplier in codimension one. Iteration raises the
multiplier to \(S_m\), and further regular multipliers can only
decrease the discrepancy. This comparison uses the same field
operator on both models. Agreement up to a unit on a smaller
open alone would not control an exceptional centre.

At the centre upstairs complete the component equations \(f_i\)
through it to parameters \(f_i,g_j\) and include residue lifts
\(W\). The multiplier \(h=d w^{1-Q}\) in this basis is a unit
times \(\prod f_i^{c_i}\), since its divisor is
\((Q-1)(\pi^*(K_X+\Gamma)-K_Y)\). For the monomial retraction
\(v_D\), at the generic point of its stratum the parameter
monomials are distinguished by exponents modulo \(Q\) and
the residue products by their independence over \(Q\)-th powers.
Thus in a parameter and residue basis there
\[
 Qv_D(P^e z)+(Q-1)\sum_i v(f_i)\ge v_D(z)
\]
with equality on the top monomial. Indeed initial forms of
distinct monomials stay independent even at equal weight.
Clear a \(Q\)-th power for fractions. Changing the volume
generator there changes the multiplier only by a unit.
This proves the monomial formula of
\cite[Propositions 3.8--3.9 and Lemma 4.4]{frCanton},
\[
 A(v_D;\psi)=\sum_i v(f_i)\left(1-\frac{c_i}{Q-1}\right).
\]
One cannot infer individual orders from a projected value one,
as \(1+(\prod f_i)^{p-1}\) over a perfect residue field shows.

The test \(h^{-1}(\prod f_i\prod g_j\prod W_l)^{Q-1}\) maps
to one and gives \(A(v;\psi)\ge A(v_D;\psi)+\sum_j v(g_j)\).
Conversely for any witness resolve also the supports of the
zeros and poles of the argument and its image. Retraction
preserves both values, since they now come from monomials
times units. This gives Canton's equality with the supremum
over all such retractions, including infinite discrepancy.
For instance over \(k=\overline{\mathbb F}_p\) take \(x=t\)
and \(y=b(t)\in t k[[t]]\) transcendental over \(k(t)\), possible
by countability. For polynomial truncations \(b_N\) the top
projection sends \(x^{p-1}(y-b_N(x))^{p-1}\) to one while
the input values are unbounded. The valuation is discrete,
yet its residue field \(k\) precludes a geometric prime divisor
on a surface.
\sectionbreakifneeded
\section{What a chart ball determines}\label{eq:ballsec}

To descend stability we will be able to test an implicit value
on a whole ball. A bound there must yield divisibility in one
chart, simultaneously for infinitely many coefficients. There
are two separate finiteness arguments. Varying a transverse
coordinate detects an ideal generated by finitely many boundary
monomials. Noetherianity then reduces the tests on a flow to
finitely many such ideals. At the end of the section we return
to the original field, where even the ground of the chart
may have moved.

\subsection{Points on a ring with absolute coordinates}

Let \(\Omega\) be a complete real-valued nonarchimedean field
of characteristic \(p>0\), with valuation ring \(\Omega^\circ\).
Points in this section are unital ring maps into \(\Omega^\circ\).
Thus they fix the prime field. For a point \(P\) of a ring with
specified boundary \(x\), all \(P(x_i)\ne0\), write
\(\mathcal B(P)\) for the points \(\pi\) with
\[
 \sup_f|\pi(f)-P(f)|<1,\qquad
 |\pi(x_i)-P(x_i)|<|P(x_i)|\quad\text{for every }i.
\]
We omit \(P\) at the inclusion. Such a point preserves the norm of
every ring element of the form \(u x^\alpha\) with
\(|P(u)|=1\), even with negative exponents. Clear negative powers
before evaluation and cancel the resulting nonzero factors.

\begin{lemma}[Interpolation]\ResultNode{Interpolation}\label{eq:ballring}
Suppose \(t\) is a finite ring \(p\)-basis of \(R\), with
unique root coefficients. The assignment \(\pi\mapsto\pi(t)\)
identifies the points uniformly within distance \(<1\) of \(P\)
with the open polydisc at \(P(t)\), isometrically for the
supremum distances. For the distance assertion alone it suffices
that the box monomials span over \(R^p\).
\end{lemma}
\begin{proof}
For two such maps with distance \(\theta<1\) and coordinate
distance \(\epsilon\), expand any \(f\) in the box
\(t^I,\ I<q=p^h\), over \(q\)-th powers. Iterated spanning
suffices. The difference on the monomials is bounded by
\(\epsilon\), that on the powers by \(\theta^q\). Let \(h\)
increase to obtain the distance assertion.

For existence use the absolute Taylor expansion of
Lemma~\ref{fr:finite}. The argument works for any ring basis.
Explicitly, if \(f=\sum_{I<q} t^I a_{I,q}^q\), set
\[
           \mathcal T f\equiv
             \sum_{I<q}(t+X)^I a_{I,q}^q\pmod{(X_i^q:i)}.
\]
The box is free by grouping successive base \(p\) digits.
These substitutions respect the relations \(t_i^q\in R^q\)
and thus give ring maps. They are compatible and forced at
every precision since a map with identity constant term fixes
\(q\)-th powers to that precision. This gives a unique formal
map with \(\mathcal Tt=t+X\). Apply \(P\) to the coefficients
and substitute the desired displacement. All coefficients are
bounded by one, so the resulting series converge and the
distance on the whole ring is at most the size of that tuple.
\end{proof}

Use valuation charts as in \S\ref{fr:sc}, over an \(F\)-finite
ground \(\kappa\) in a function field \(K\), writing
\(R=B_v\) for the centre localization of the affine model \(B\),
\(\mathfrak m=(x,y)\) and \(t=(x,y,W)\).
In particular \(\widetilde K\) is algebraic over the chart
residue field \(\ell\). Equivalently every bounded \(b\in K\)
has \(|G(b)|<1\) for some monic \(G\in R[T]\), by lifting
a monic residue relation. We need no equality of these fields.

\begin{lemma}[Boundaries in the completion]\ResultNode{Boundaries in the completion}\label{eq:ballcompletion}
For such a chart \(t\) is a ring \(p\)-basis. For \(K\) thick
the metric closure \(S\) of \(R\) in \(\Omega\) is the adic
completion, with the same ring basis and residues. Its maximal
ideal is \(\mathfrak m S=S\cap\mathfrak m_\Omega\).
In either ring the ideal of any subset of \(x,y\) is prime
and contains no other parameter.
\end{lemma}
\begin{proof}
For the first assertion it suffices that \(R\) be a local
domain essentially of finite type over \(\kappa\), \(x,y\)
generate \(\mathfrak m\), \(\bar W\) span in the \(p\)-basis
sense, and \(t\) be \(p\)-independent in the fraction field.
Indeed the argument of Lemma~\ref{fr:finite} applies. In the
finite Frobenius module \(F_*R\) it suffices by Nakayama
\cite[Tag \stacks{00DV}]{Stacks} to span modulo the ideal of
\(p\)-th powers of the \(d\) displayed generators. This ideal
contains \(\mathfrak m^{d(p-1)+1}\), so iterative expansion of
residues suffices. Field independence gives uniqueness.

More generally let \(R\subset\Omega^\circ\) be Noetherian
local at its norm centre with finite ring \(p\)-basis \(t\). Suppose
the estimate of Proposition~\ref{eq:thick} holds just on \(R\)
with \(0<c\le1\). For \(q=p^h\), iteration gives
\[
 c^{(q-1)/(p-1)}\max_{I<q}|a_{I,q}|^q\le |f|.
\]
Each step adds \(p^h\) to the previous exponent of \(c\).
Strict smallness below this factor puts all roots in
\(\mathfrak m\), hence \(f\) in \(\mathfrak m^q\).
In reverse \(|\mathfrak m^N|\le\rho^N\) for a common
\(\rho<1\) bounding finite generators. Thus the two completions
agree as in Lemma~\ref{eq:small}. The completion is Noetherian
and has the old quotients modulo every \(\mathfrak m^N\)
\cite[Tags \stacks{0316}, \stacks{031C}]{Stacks}. In particular
the ideal of small elements is \(\mathfrak m S\) by reduction,
and lifts of residue units are invertible by geometric inversion.
The coefficient estimate makes the roots of a Cauchy sequence
Cauchy. It passes to the limit for all coefficients in \(S\),
giving both spanning and independence there.

Finally in any Noetherian local ring with maximal ideal generated
by a subtuple \(z\) of a ring basis \(t\), reduce \(\mathcal T\)
coefficientwise to the residue field and set the increments
for \(z_j,\ j\in J\), to zero. The kernel is exactly
\(I=(z_j:j\in J)\). Indeed modulo \(I\) a kernel element
of order at least \(N\) is a sum in degree \(N\) monomials
in the remaining parameters. Their images are distinct pure
monomials, so all the coefficients vanish modulo the maximal
ideal. Induction from \(N=0\) and Krull intersection on \(R/I\)
\cite[Tag \stacks{00IP}]{Stacks} prove the claim. The target
is a domain and the omitted generators survive. The chain
of these primes gives dimension at least \(\#z\), hence
regularity by the height bound \cite[Tag \stacks{0BBZ}]{Stacks}.
\end{proof}

\subsection{Detecting a denominator by transverse variation}

\begin{proposition}[Finite monomial bound]\ResultNode{Finite monomial bound}\label{eq:ballhull}
Let \(R\) be Noetherian local with ring basis \((x,y,W)\)
and maximal ideal \((x,y)\). Let \(P\) be a point sending
these parameters into the open unit ball, with
\(|P(x_i)|\) nonzero and multiplicatively independent.
Assume the values available in \(\Omega\) are dense in
\((0,1)\). For \(g\in R\) there is a finite
\(E\subset\mathbb N^{\#x}\), nonempty if \(g\ne0\), with
\[
 g\in (x^\alpha:\alpha\in E),\qquad
 \max_{\alpha\in E}|P(x^\alpha)|
   =\sup_{\substack{\pi\in\mathcal B(P)\\
                     \pi(x,W)=P(x,W)}}|\pi(g)|.
\]
Use zero for the empty maximum. At the inclusion any overring
containing all \(x^\alpha/\mu\), \(\alpha\in E\), contains
\(g/\mu\), for \(\mu\ne0\).
\end{proposition}
\begin{proof}
Expand \(g\) modulo \((x,y)^N\) successively, keeping the
terms of smaller degree. At each degree collect equal monomials
and retain just those with unit coefficients, since the rest
contribute only at the next order. Fix any retained index
\((\alpha,\beta)\) and \(0<\lambda<1\). Choose
\(0<\theta<\delta<1\) with \(\theta^{|\beta|}>\lambda\)
and \(\delta\) larger than the parameter norms. Continue to
an order \(M\) with
\[
               \delta^M<|P(x^\alpha)|\,\theta^{|\beta|}.
\]
Choose the \(y\)-norms in \((\theta,\delta)\) to make the
monomial norms through this order distinct. At each coordinate
separate the distinct prefixes of the exponent vectors. Equal
last exponents are handled already, and unequal ones forbid
only one radius per pair. With all real values available
one may even separate all degrees by avoiding countably many
values at each step. The finite prescription works also for
a countable dense value group.

Lemma~\ref{eq:ballring} realizes these norms while fixing
\(x,W\). Units evaluate to norm one, and the remainder has
norm at most \(\delta^M\). The largest term cannot cancel,
so \(|\pi(g)|>\lambda|P(x^\alpha)|\). Thus the supremum
bounds the value of every retained \(x\)-part. Modulo the
ideal of all those parts, \(g\) belongs to all powers of
the maximal ideal and vanishes by Krull intersection.
A finite ideal expression now gives \(E\), the reverse
bound by evaluation, and the assertion about division.
\end{proof}

\begin{proposition}[One toric refinement]\ResultNode{One toric refinement}\label{eq:balltoric}
Take the chart above with the same density of values in
\(\Omega\). Impose finitely many tests of the forms
\[
 |\pi(g)|\le |g|\quad(0\ne g\in R),\qquad
 |\pi(f)|\le |x^\beta|\quad(f\in R,\ \beta\in\mathbb Z^{\#x})
\]
holding on its ball. There is one dominating chart
\(R^*=(R[x^*])_v\) with \(x^*\) Laurent monomials in \(x\),
keeping \(y,W\), in which every \(g\) is adapted and every
\(f/x^\beta\) integral. One may simultaneously adapt any finite
list of old monomials and their pairwise quotients.
Every point sending small elements to small elements and
preserving the boundary norms extends uniquely with these
properties, and ball points extend to ball points.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{eq:ballhull} and for each \(g\)
choose a largest hull monomial \(m_g\), necessarily of norm
\(|g|\). Add to the list all hull monomials, the \(x^\beta\)
and the old parameters \(x_i\). Use the basis construction
in Lemma~\ref{eq:adapt} for every exponent of positive weight
on this list and its quotients. Its argument uses no
uniformization once the chart is given.

One may realize the basis by elementary transvections.
For weights \(w_i=-\log|x_i|\), if \(w_i>w_j\) subtract
\(w_j\) from \(w_i\) and replace exponent \(a_j\) by
\(a_j+a_i\). This preserves weight and never decreases a
nonnegative vector. For a vector of positive weight and mixed
signs select a largest positive and a most negative entry,
using the permitted direction between them. The sum of
\[
      (r+1)\max v+\#\{i:v_i=\max v\},\quad r=\#x,
\]
for the positive and negative parts \(v\) strictly decreases.
Indeed one extremal magnitude decreases and any new entry
on the other side is below its old maximum. Once nonnegative,
spread a positive entry \(a_i\) to each zero \(a_j\).
While \(w_j>w_i\) subtract \(w_i\), leaving the exponents
unchanged. Equality cannot occur by independence. Then
subtract \(w_j\) from \(w_i\), filling that zero. Process
the vectors in succession. The final coordinates are strictly
positive for all requested positive weights and identically
zero for weight zero by independence.

Use the inverse basis change for the branches,
as in \cite[Prop.~2.12(a),(b)]{LU}.
Unimodularity preserves field generation over powers and
the rank. Reduction of a polynomial in \(x^*\) retains only
its constant coefficient. Hence the residues are unchanged
and \((x^*,y)\) is the centre, since the old \(x_i\) are
positive products of new branches. The affine model acquires
just \(x^*\), and clearing Laurent powers in a fraction gives
a monomial denominator over \(R\) as in Lemma~\ref{eq:adapt}.
Thus all chart conditions persist. The quotients of the hull
monomials by the indicated denominators are integral. In
particular \(g/m_g\) is a unit and \(m_g\) is adapted.

For any such toric refinement extend the point first by
inverting the old \(x_i\), whose images are nonzero. The
new boundary has its prescribed norms. The constant-coefficient
test consequently preserves smallness and every norm-one
denominator, giving the unique extension. At a ball point
a common relative error \(\epsilon<1\) on the old branches
bounds that on every Laurent product, by the unit inverse
formula. Its maximum with the original uniform bound works
on \(R[x^*]\) by telescoping products and on \(R^*\) by
inverting units. An empty boundary needs no change.
\end{proof}

\subsection{Integral coefficients and the unit witness}

Take a formal ring map \(\tau:K\to K[[T]]\) with identity
constant term, writing \(\tau_e\) for its coefficients. Write
\[
       F(f)=\tau(f)(zT),\qquad U_d=F(d)/d\quad (d\ne0).
\]
The two chart tests for \(z\in R\) are
\begin{align*}
 & F(R)\subset R[[T]],\qquad U_{x_i}\in R[[T]]\quad(\text{all }i),\\
 & \text{some }F(f),\ f\in R,\ \text{or some }U_{x_i}
     \text{ has a unit coefficient in positive degree}.
\end{align*}
Call these integrality and visibility respectively. They include
the logarithmic tests even when all ordinary positive coefficients
are small.

For the converse from points assume \(\Omega\) algebraically
closed, \(z\) a nonzero small monomial in \(R\) and
\(A\subset S_g\subset R\), where \(A\) is an affine
\(\kappa\)-model over which \(R\) has monomial denominators and
\(S_g\) is stable under all \(\tau_e\). A translate of \(\pi\)
at \(|c|\le1\) is a ball point \(\pi'\) agreeing with \(\pi\)
on a prescribed set of \(\tau\)-constants and satisfying
\[
            \pi'(b)=\sum_{e\ge0}\pi(\tau_e b)(\pi(z)c)^e
                  \qquad (b\in S_g).
\]

\begin{theorem}[Interior and boundary tests]\ResultNode{Interior and boundary tests}\label{eq:ballflow}
Integrality gives translates of every ball point at every
\(|c|<1\). Conversely their existence gives integrality after
one toric refinement. On an integral chart visibility is
equivalent to failure of translation for \emph{every} ball
point at all \(|c|=1\) outside finitely many residue classes.
Both integrality and, in its presence, visibility persist on
further toric refinements.
\end{theorem}
\begin{proof}
Under integrality evaluate \(\pi F\) coefficientwise at \(c\)
in the open disc. Geometric convergence justifies the product
identity. The resulting point differs from \(\pi\) by at most
\(|c|\) on the ring and \(|x_i||c|\) on each branch by the
normalized series. It fixes all constants relative to \(\pi\),
and gives the stated formula wherever the unscaled coefficients
belong to the ring. This argument works in any bounded subring
with nonzero marked elements satisfying the two integrality
requirements, for any \(z\) in the ring, also for maps over
a fixed scalar field. It needs neither a group law nor
algebraic closure.

Conversely fix \(f\in R\) and a monomial \(\mu\in R\)
with \(|\pi'(f)|\le|\mu|\) throughout the ball. Choose a
monomial \(d\in A\) with \(fd\in A\). At every \(\pi\) the
coefficients of \(F(fd),F(d)\) evaluate to elements of norm
at most \(|z|^e\) in degree \(e\). By the translate hypothesis
their values on the open disc are bounded respectively by
\(|d\mu|,|d|\). These bounds hold for every coefficient. On scaling the variable by an element of norm \(s<1\), the
closed-disc maximum is the Gauss norm by Heuer
\cite[Prop.~38]{eqHeuer}. Indeed the series are restricted,
and the residue field is infinite since roots of monic
integral polynomials are bounded and give roots after reduction.
Let \(s\) increase to one through the norms of roots of \(z\).
The same argument applies to any series bounded in degree \(e\)
by \(Mq^e,\ 0<q<1\).

In \(R\) each of the two coefficient ideals is generated by
finitely many of its terms. Apply Proposition~\ref{eq:balltoric}
to these terms to divide the two series by \(d\mu,d\),
respectively, in \(R^*[[T]]\). The required density of radii
follows from rational powers of \(|z|\). Thus
\[
             F(f)/\mu=\frac{F(fd)}{d\mu}\,U_d^{-1}
                         \in R^*[[T]]
\]
since \(U_d(0)=1\). Do this simultaneously for affine generators
of a model with centre \(R\), taking \(\mu=1\), and for
\(f=\mu=x_i\). On \(\kappa\subset S_g\) integrality holds
already. The identities \(U_{ab}=U_aU_b\) and
\(U_{b^{-1}}=U_b^{-1}\) handle every new branch. Inversion
of series with unit constant handles centre localization.
Thus \(R^*\) is integral.

For a visibility witness put \(H=F(f)/\mu\), with \(\mu=1\)
or \(f=\mu=x_i\), and \(h_0=H(0)\). With \(d\) as before,
\[
                D=U_d,\qquad N=HD=F(fd)/(d\mu)
\]
are integral, since \(U_d\) is a product of powers of normalized
branch and unit series. They are restricted after every \(\pi\)
by the same geometric estimates divided by \(|d|\) and
\(|d\mu|\). Their reductions are fixed polynomials.
The polynomial
\(\bar N-\bar h_0\bar D\) is nonzero, since
\(\bar D(0)=1\) and \(\bar H\) is nonconstant. A translate
at a unit would give
\[
    N_\pi(c)-\pi(h_0)D_\pi(c)
       =\frac{\pi'(d)}{\pi(d)}
                      \frac{\pi'(f)-\pi(f)}{\pi(\mu)} .
\]
The right side is small by the ball inequalities, so only
roots of that one polynomial are possible residues. This uses
no convergence of \(H\) on the boundary.

If visibility fails, \(\bar U_d=1\) for every monomial.
At the inclusion the positive part of \(D\) now has Gauss norm
strictly below one by restrictedness. Hence \(D^{-1}\) belongs to the Tate
algebra by summing powers of \(1-D\)
\cite[Ex.~1.1.3(1), p.~3]{glAWS}. Thus \(F(f)=F(fd)D^{-1}/d\)
is restricted for every \(f\), and so is every \(U_{x_i}\).
Evaluation at any unit gives a translate of the inclusion. There is a common bound \(<1\) on all differences, since
\(|z|\) works on \(\kappa\) and each of finitely many affine
generators has restricted positive part of norm \(<1\).
Products and inverses of norm-one denominators preserve this
bound. The branch test follows from the normalized series.
Infinitely many residue units preclude the asserted obstruction.

Finally the argument with \(U\) and unit denominators
proves persistence of integrality. Failure of visibility
upstairs would force \(\bar U_{x_i}=1\) also for the old
branches by domination, while an ordinary witness survives
unchanged. These last two arguments are purely formal and
allow even \(z=0\).
\end{proof}

\subsection{A stable chart already contains the coefficients}

The converse in Theorem~\ref{eq:ballflow} changes the chart.
If stability is known at a generic translate, we can keep
the chart. The essential distinction is that the bound on a
coefficient becomes membership in a specified ideal.

Let \(R\) be a Noetherian local chart at its norm centre,
\(a\) a unit Gauss tuple over its field and \(B=(R[a])_v\).
Write \(\mathfrak m\) for the maximal ideal of \(R\).
Use for \(H\) either the ordinary henselization \(B^h\)
embedded in the ambient field, or a subring of the adic
completion \(\widehat B\) containing \(B\), whenever this
completion is so embedded. In the first case normal chart
products give the embedding as explained before
Lemma~\ref{mx:gaussremove}.

\begin{lemma}[Recovering a divisor]\ResultNode{Recovering a divisor}\label{gl:extractpole}
For every ideal \(I\subset R\), if \(P\in R[T]\) and
\(P(a)\in IH\), each coefficient belongs to \(I\).
In particular let \(z\in\mathfrak m,\ d_n\in R\),
\(0\ne\mu\in R\), and suppose
\[
   s/\mu\in H,\qquad
   s-\sum_{n<N} d_n(za_j)^n\in z^N H\qquad(N>0).
\]
Then \(z^n d_n\in\mu R\) for all \(n\).
\end{lemma}
\begin{proof}
In either case membership implies \(P(a)\in IB\).
Indeed the Noetherian local ring \(B\) has faithfully flat
completion and its henselization has the same completion
\cite[Tags \stacks{00MC}, \stacks{06LJ}]{Stacks}.
Every inverted polynomial has nonzero reduction over
\(R/\mathfrak m\), by the Gauss rule. Modulo any proper
\(I\), multiplication by it is injective. On each graded
piece for the maximal ideal of \(R/I\) this is polynomial
multiplication by that nonzero reduction on a vector space
of coefficients. A nonzero polynomial has a first nonzero
piece by Krull intersection on \(R/I\)
\cite[Tag \stacks{00IP}]{Stacks}. This proves contraction,
including for an empty tuple. For \(I=R\) there is nothing
to check.

Apply contraction to the partial polynomial with
\(I=\mu R+z^N R\). For fixed \(n\), take all \(N>n\)
and use the same intersection theorem on \(R/\mu R\)
with the proper ideal \((z)\). The congruence formulation
includes \(z=0\).
\end{proof}

\begin{lemma}[Ordinary henselian remainders]\ResultNode{Ordinary henselian remainders}\label{gl:flowtails}
Suppose \(\tau\) preserves the centred model
\(S_g=(k[t,\alpha])_v\subset R\) coefficientwise and fixes
\(k\). Assume \(\tau(t)\) is polynomial and \(\alpha\)
satisfies a monic equation \(G(t,\alpha)=0\) over \(k[t]\)
with derivative a unit. Let \(g(f)\) be evaluation of
\(\tau(f)\) at \(za_j\) on \(S_g\). Then for every \(f\in S_g\)
the value belongs to \(B^h\) and satisfies the congruences
of Lemma~\ref{gl:extractpole} there with \(d_n=\tau_n(f)\).
\end{lemma}
\begin{proof}
The claim for \(t\) is polynomial, and at \(z=0\) evaluation
is inclusion. Otherwise write \(v=za_j\), \(t(V)=\tau(t)(V)\)
and \(b_N(V)=\sum_{n<N}\tau_n(\alpha)V^n\). For \(N>0\) use
\[
       Q_N(Y)=z^{-N}G(t(v),b_N(v)+z^NY).
\]
The constant numerator is divisible by \(V^N\) before
evaluation by the formal relation. All other terms contain
\(z^N\), so \(Q_N\in B[Y]\). The next coefficient
\(Y_0=\tau_N(\alpha)a_j^N\) gives error in \(zB\)
by the relation one order further. The derivative reduces
to the original unit. Thus this simple residue root lifts
in \(B^h\), even though \(Q_N\) need not be monic, by taking
the pointed étale neighbourhood where its derivative is
invertible \cite[Tags \stacks{00UE}, \stacks{04GN}]{Stacks}.
The normalized remainder \((g(\alpha)-b_N(v))/z^N\) is
a root within \(|z|\) of \(Y_0\), hence the same root.
This gives membership already for \(N=1\).
The congruences extend by polynomial substitution and
inversion, since denominators with unit residue remain units.
\end{proof}

\begin{theorem}[Coefficients in the original chart]\ResultNode{Coefficients in the original chart}\label{gl:stableflow}
Let \(S_g\subset R\) be coefficientwise stable and contain
an affine model over which \(R\) has monomial denominators.
Let \(z\in\mathfrak m\). Suppose the isometry \(g\) acts
on \(S_g\) by this series evaluation, preserves \(H\) and
satisfies \(g(x_i)/x_i\in H\) for every boundary coordinate.
Either take the ordinary case of Lemma~\ref{gl:flowtails}
or take \(K\) thick and \(H\) the local sharp ring of \(B\)
over an \(F\)-finite ground in \(R\). Then integrality
holds on \(R\) itself.
\end{theorem}
\begin{proof}
In the latter case \((t,a)\) is a ring basis in the
\(p\)-sense for \(B\) when \(t\) is one for \(R\). Group
polynomial exponents modulo \(p\) and clear denominators
to \(p\)-th powers. The field \(K(a)\) is thick by
Proposition~\ref{eq:thick}. Thus Lemma~\ref{eq:small}
identifies \(\widehat B\) with its metric closure. It
contains the sharp ring by \S\ref{fr:sharp}. For \(f\in S_g\)
the series for \(g(f)\) converges adically, with its actual
value as limit. Apply Lemma~\ref{gl:extractpole} with
\(\widehat B\) in this case and with \(B^h\) using
Lemma~\ref{gl:flowtails} in the other. In both cases
\[
     g(f)/\mu\in H\quad\Longrightarrow\quad
               F(f)/\mu\in R[[T]]
                    \qquad (0\ne\mu\in R).
\]
For every chart monomial \(b\in R\), the ratio \(g(b)/b\)
is a unit in \(H\), by multiplication and inversion of the
unit and boundary ratios, all of norm one. Given \(f\in R\),
choose such a \(b\) with \(b,bf\in S_g\). Divide both
outputs by \(b\). The resulting series for \(b\) has
constant one, so division in \(R[[T]]\) gives \(F(f)\).
For \(f=x_i\), divide the second output by \(bx_i\)
instead. The same quotient gives \(U_{x_i}\).
\end{proof}

\subsection{Implicit values over a moving ground}

Write \(H_\kappa(R)\) for the local sharp ring of
\S\ref{fr:sharp}, as in \cite[Def.~7.4]{F}. In particular
the determinant is computed \emph{after} inserting the series
in the equations. The residue Jacobian therefore includes
the linear parts of the series even when their arguments
reduce to zero.

The next statement separates a divisibility calculation from
the comparison of the adic and metric topologies. This matters
when the divisor is an element of the ambient field and may
not even belong to the chart.

\begin{lemma}[Substitution and division]\ResultNode{Substitution and division}\label{gl:valueideal}
Let \(R\subset\Omega^\circ\) contain an \(F\)-finite field
\(\kappa\) and the inverses of its norm-one elements.
Write \(H=H_\kappa(R)\). This is a bounded local ring with
the same residue field as \(R\), with units precisely the
elements of norm one.

In a presentation as in Lemma~\ref{gl:hensseries}, without
external variables, let \(\pi:A\to H\) carry \(I\) into
small elements. For the formal series case require a ground
isomorphism \(\iota:g\to\kappa\) with
\(\sup_{c\in g}|\pi(c)-\iota(c)|<1\).
Then the solution and every output \(f\) have values in \(H\).
For any ideal \(M\subset H\) containing \(\pi(I)\), an
output of residue \(b\) satisfies
\[
                       f(\pi)-\pi(b)\in M.
\]
In particular if \(\lambda\in\Omega^\times\) and
\(\pi(I)/\lambda\subset H\), then
\((f(\pi)-\pi(b))/\lambda\in H\).
\end{lemma}
\begin{proof}
A value reduces to the output at the initial tuple with
series replaced by their constants, by Lemma~\ref{gl:hensseries}.
Take disjoint systems to add and multiply values. For inversion
of a norm-one output \(z\) append \(zY-1=0\), starting with
the inverse in \(R\) of its residual representative. The
Jacobian gains a unit on the diagonal. These operations give
the local ring assertion.

Choose an absolute \(p\)-basis \(s\) of \(g\). In every
series \(\sum c_\nu Z^\nu\) replace the coefficients by their
absolute Taylor series at \(s\), transported to \(\kappa\).
This gives the single series
\[
                 \sum_{\nu,J}\iota(\theta_J(c_\nu)) Z^\nu U^J,
                 \qquad U=\pi(s)-\iota(s).
\]
Lemma~\ref{eq:ballring} applied to \(g\) gives the required
coefficient values. All arguments are small, so regrouping
is valid by the bound in total degree. Give the polynomial
coefficients, initial entries and \(U\) disjoint systems over
\(R\), naming each output by an equation. Use representatives
in \(R\) for the initial residues, zero for \(U\) and for the
selected entries. Append the transformed system. Its last
diagonal block reduces to the original residual matrix since
\(U\) reduces to zero. Thus the block triangular system has
invertible residual Jacobian. Uniqueness identifies the
outer coordinates and the output. With polynomial equations
alone omit the Taylor step. In particular evaluating any
ground series at a finite tuple of small elements of \(H\)
with this coefficient action gives an element of \(H\),
by prescribing the arguments as unknowns. It gives a ring
map since the sums and Cauchy products converge.

Let \(D\) be generated in \(H\) by the differences of the
solution from the transported initial tuple. Each series
argument lies in \(M+D\). Group the terms of degree at least
two by a choice of two factors. Each remaining sum is a
ground series of the kind just treated, so the remainder
lies in \((M+D)^2\), even for a nonclosed ideal.
The equations modulo \(M+D^2\) now give the residual
Jacobian times the vector of differences equal to zero.
Its determinant is a unit in \(H\). Thus \(D\subset M+D^2\).
The module \((M+D)/M\) is finite and \(D\) lies in the
maximal ideal. Nakayama gives \(D\subset M\), proving the
assertion also for the output. For division take
\(M=\{h\in H:h/\lambda\in H\}\).
\end{proof}

For \(R=\mathbf F_5[t]_{(t)}\subset\mathbf F_5((t))\),
\(A=\mathbf F_5[X]\), \(I=(X)\), take \(\pi(X)=t\).
The output \(X\) has residue zero but fails division by
\(t^2\). Smallness of the ideal cannot replace divisibility.
On allowing \(X^{-1}\) in the source with zero ideal, its
value \(t^{-1}\) already violates the coefficient hypothesis
and the membership conclusion. Finally in
\(\mathbf F_5(s)((t))\) the substitution \(s\mapsto s+1\)
makes perfect sense on the rational field, but the Taylor
series for \(1/s\) at displacement one has terms of norm one.
This tests exactly the convergence used above.

\begin{lemma}[Extension and change of ground]\ResultNode{Extension and change of ground}\label{eq:ballimplicit}
Suppose \(R\) is local at its norm centre and essentially
of finite type over \(\kappa\), and its adic completion
embeds in \(\Omega\) as its metric closure. Every admissible
point of \(R\) extends uniquely to an admissible point of
\(H_\kappa(R)\). It evaluates each presentation at the
selected solution of the transported equations.
If an isomorphism \(\lambda:\kappa\to\kappa'\subset\Omega\)
satisfies \(\sup_{b\in\kappa}|\lambda b-b|<1\), then
\[
    \kappa'\subset R'\subset H_\kappa(R)
          \quad\Longrightarrow\quad
    H_{\kappa'}(R')\subset H_\kappa(R)
\]
for any such bounded subring \(R'\), taking its centre
localization first. Mutual containment of the two base
rings in the opposite sharp rings thus gives equality.
\end{lemma}
\begin{proof}
Write \(\mathfrak m\) for the small ideal of \(R\).
Newton iteration in the completion gives the unique root
congruent to the specified initial tuple. The residual and
the difference of any two possible roots gain from order
\(j\) to \(2j\) by the invertible linear part. All series
tails have at least their stated adic order because their
arguments are in the extended ideal. An admissible point
sends generators of \(\mathfrak m\) to elements bounded by
one \(\theta<1\), so extends to the completion and commutes
with the series and Newton limits. Uniqueness on the residue
ball follows as in \S\ref{fr:sharp}. Lemma~\ref{fr:congruent}
gives \(H_\kappa(R)=R+\mathfrak m^NH_\kappa(R)\).
Its proof with the empty Gauss tuple works here. Indeed
the finite representing algebra uses
essential finite type and the completion embedding, with no
regularity required. Thus two admissible extensions agree
to within \(\theta^N\) for every \(N\). The same proof
gives division of sharp values whenever the quotient by a
nonzero divisor lies in the completion.

For the change of ground apply Lemma~\ref{gl:valueideal}
with the inclusion of the centre localization of \(R'\).
Its denominators are units in the target and the required
ground identification is \(\lambda^{-1}\), with exactly
the same uniform bound. Apply the inclusion in both directions
to obtain the equality.
\end{proof}

\begin{theorem}[A common refinement for a finite family]\ResultNode{A common refinement for a finite family}\label{eq:ballstable}
Let \(K\) be thick, the ambient values dense, \(a\) a unit
Gauss tuple over \(K\), \(R_a=(R[a])_v\), \(H=H_\kappa(R_a)\).
Take \(A\subset R\) over which the chart has monomial
denominators. Let finitely many ambient isometries fix \(a\)
and move \(\kappa\) uniformly by less than one. For each
isometry and its inverse \(h\) assume \(h(A)\subset H\)
and, for every ball point of \(H\),
\[
   |\pi(h(m))|\le|\mu|
   \quad\text{if }m,\mu\in A,\quad \mu\text{ monomial},
                          \quad m/\mu\in R .
\]
There is a toric refinement \(R^*\) such that the family
is stable there and at every further toric refinement. Thus
each isometry preserves \(H_\kappa((R^*[a])_v)\) and multiplies
each new branch by a unit of that ring.
\end{theorem}
\begin{proof}
The Gauss test on polynomials identifies the centre as
\(\mathfrak m R[a]\). Normalizing a rational function by
a largest denominator coefficient shows that the value group
is unchanged and the residue fields of chart and valuation
are \(\ell(\bar a)\) and \(\widetilde K(\bar a)\), respectively.
The new residues are algebraically independent even over
\(\widetilde K\) by lifting any relation. Hence \(R_a\)
is a chart with the new residue coordinates \(a\) appended.
Indeed grouping polynomial exponents modulo \(p\) and
expanding coefficients in \(t\) gives the box basis
\((t,a)\), and the same argument applies to residues. For
each new root coefficient of a polynomial \(P\) the Gauss
bound on its \(p\)-th power is \(c^{-1}|P|\) by the old
coefficient estimate. Expanding \(PQ^{p-1}\) and dividing
the roots by \(Q\) gives the same bound on \(P/Q\), proving
thickness by Proposition~\ref{eq:thick}.

For \(w\in H\) apply Proposition~\ref{eq:ballhull} in
\(\widehat{R_a}\), justified by Lemma~\ref{eq:ballcompletion}.
Its test points restrict to ball points on \(H\). If
\(0\ne\mu\in R\) and a dominating chart \(R'\) contains the
quotients of the hull monomials by \(\mu\), then \(w/\mu\)
lies in the closure of \(R'_a\) by the finite ideal expression.
Both \(w\) and \(\mu\) are sharp there by inclusion. Division
in Lemma~\ref{fr:congruent} gives \(w/\mu\in H_\kappa(R'_a)\).

Take as tests \(f\) the affine generators for \(R\), a
\(p\)-basis of \(\kappa\), and the \(x_i\). With a monomial
\(d\in A\) such that \(fd\in A\), use the pairs
\[
         (fd,d),\quad(d,d),\quad
         (fd,fd)\ \text{when }f=x_i.
\]
For every \(h\) the resulting hulls of \(h(m)\) have
monomials of norm at most \(|\mu|\). The monomial part of
Proposition~\ref{eq:balltoric} gives one refinement on which
all these monomials are divisible by the corresponding \(\mu\).
The sharp quotients \(h(d)/d\) are units by isometry.
Cancelling them leaves \(h(f)\) and \(h(x_i)/x_i\) in the
new sharp ring. In particular no equality was needed in
the ball test.

The finite ground test captures all of \(h(\kappa)\) by
the Taylor formula of Lemma~\ref{eq:ballimplicit}. Indeed
sharp rings admit any ground series on finitely many small
outputs, by naming the outputs in an earlier block.
Thus \(h(R)\) is captured by the affine tests and unit
inversion. These conclusions persist on every further
refinement simply by inclusion. The ratios on every new
branch are products of integer powers of the original ratios,
all units. Hence the whole new chart with \(a\) adjoined
maps into its sharp ring. Transport of a presentation by
isometry commutes with its convergent series, and
Lemma~\ref{eq:ballimplicit} absorbs the changed ground.
The inverse satisfies the identical uniform ground bound
by isometry, so the resulting inclusion is equality.
\end{proof}

\subsection{Back from the moved valuation}

The following return retains the entire local sharp ring.
Approximating in the norm alone would lose the prescribed
denominators. The device is to approximate numerator and
denominator modulo a power of the product of the new branches
\emph{before} passing to the finite centre.

\begin{theorem}[Descent with the same implicit values]\ResultNode{Descent with the same implicit values}\label{eq:balldescent}
Let \(A_1,A_2\) be affine models of \(K/\kappa\), let
\(R_2=(A_2)_v\) be a chart, and let \(R'\) be a chart of
\(K'=\vartheta K\) over \(\kappa'=\vartheta\kappa\) for a
field embedding \(\vartheta:K\hookrightarrow\Omega\).
Both fields are thick. Suppose the ground displacement is
uniformly below one, \(x'\) is nonempty and \(R'\) has
monomial denominators over \(\vartheta A_1\). Put
\(\mu=\prod_i x'_i\), \(H'=H_{\kappa'}(R')\). Assume
\[
 \vartheta A_1\subset H_\kappa(R_2),\qquad
 A_2\subset H',\qquad
 \mathfrak m_{R_2}\subset\mu H',\qquad
 (x_2)_j\in (H')^\times (x')^{\mathbb Z^{\#x'}} .
\]
There is a chart \(R_0\) over \(\kappa\) dominating \(R_2\)
with monomial denominators over \(A_2\), the same coordinate
lengths as \(R'\), and
\[
          H_\kappa(R_0)=H',\qquad
                 x'_i/(x_0)_i\in (H')^\times .
\]
\end{theorem}
\begin{proof}
Write \(S=\widehat R'\subset\widehat K'\) using
Lemma~\ref{eq:ballcompletion}. Localizing gives
\(R_2\subset H'\subset S\), so \(K\subset\widehat K'\)
and \(\widehat R_2\subset S\). In fact
\[
               \widehat R_2\subset R_2+\mu^j S
                         \qquad(j\ge1)
\]
by approximation modulo \(\mathfrak m_{R_2}^j\).
For \(f\in R'\) write \(f=a/b\) with \(a,b\in\vartheta A_1\)
and \(b\) monomial. Take \(N\) large enough for
\(n=\mu^N/b\in R'\). By the first inclusion in the hypotheses
we may write \(a=a_0+\mu^{N+p}s,\ b=b_0+\mu^{N+p}t\)
with \(a_0,b_0\in R_2,\ s,t\in S\). Then
\[
 b_0=b(1-\mu^p nt),\qquad
 f-\frac{a_0}{b_0}=\mu^p\frac{n(s-ft)}{1-\mu^p nt}.
\]
Thus \(b_0\) is monomial in \(S\) and the approximant
lies in \(S\cap K\).

Apply Proposition~\ref{mx:finiteground}, proved in
\S\ref{mx:productsec}. For clarity, its localization \(D(A_0)\)
inverts the members of \(A_0\) that are monomial in \(S\)
for \(x'\). Use
\[
       A_0=A_2[t_2],\quad t_2=(x_2,y_2,W_2),\qquad
       B=A_0[\,a_0/b_0\,]
\]
with the finite list of approximants to \(t'=(x',y',W')\)
and to affine generators for \(R'\) over \(\kappa'\).
We have \(R_2=(A_0)_v\subset D(A_0)\), and an element
of this localization monomial in \(S\) is invertible there
since its numerator is monomial. Thus \(B\subset S\cap D(A_0)\).
The expansions of \(A_0\) in \(t_2\) have roots in \(R_2\).
The tuples \(t_2,t'\) have the same length since the fields
are abstractly isomorphic. The latter is a ring basis in
\(S\), independent over powers in \(\widehat K'\) by thickness,
and the ideals \(x'_iS\) are prime. The approximated tuple
\(t_0\in B\) agrees with \(t'\) modulo \(\mu^pS\).
These are precisely the inputs to the finite centre argument.

It gives \(B\subset R_0\subset S\cap D(A_0)\), a centre
of an affine model over \(\kappa\) with ring and field basis
\(t_0\), small ideal generated by \(x_0,y_0\), and with
every monomial of \(S\) in \(R_0\) monomial there. The
new \(x_0\) differ from \(x'\) by unit factors of \(S\).
Their independent values give the full rational rank since
\(K\subset\widehat K'\) and completion adds no values.
As \(R_0\supset R_2\), the residue algebraicity persists.
Moreover \(R_0\) has all the residues of \(S\). The
approximated generators and the unchanged ground residues
suffice before localization and unit inverses suffice after it.
Hence \(\bar W_0=\bar W'\) gives the residue basis. This
verifies the chart conditions. In particular the old branches
are monomial by the last hypothesis. The denominators over
\(A_0\) from \(D(A_0)\) are monomial in \(R_0\), and clearing
the unit denominators in \(R_2\) gives such denominators
over \(A_2\).

The parameters agree modulo \(\mathfrak m_S^2\) since
\(\mu\) is small and \(p\ge2\). In general a subring
surjecting on residues and containing such first-order
lifts is dense. The lifts generate \(\mathfrak m_S\) by
Nakayama and their degree \(j\) monomials with lifted
coefficients correct any error of order \(j\) to order
\(j+1\). Thus \(S=\widehat R_0\), using thickness once more.
Every element of \(R_0\) is a quotient of elements of
\(R_2\subset H'\) lying in \(S\), so belongs to \(H'\)
by sharp division. In the opposite direction \(R'\) is
made of quotients of elements of
\(\vartheta A_1\subset H_\kappa(R_2)\subset H_\kappa(R_0)\)
lying in the same completion. Sharp division again applies.
Lemma~\ref{eq:ballimplicit} now gives equality. A final
division in \(S\) puts each ratio \(x'_i/(x_0)_i\) in the
common sharp ring, where it has norm one.
\end{proof}
\sectionbreakifneeded
\section{Evaluating a moved chart at~every~nearby~point}
\label{gl:specialize}

We prove the two image assertions of
Proposition~\ref{fr:actball}. The point of the construction
is that the specialization can have arbitrarily large
degree. We can ask it to preserve finitely many norms.
We cannot require it to be isometric on the function field,
or to preserve the norm of a denominator chosen afterwards.

\subsection{One estimate for all implicit outputs}

Work in a complete nonarchimedean field \(\Omega\) of
characteristic \(p\). For a bounded subring \(A\subseteq
\Omega^\circ\) write \(I_A=A\cap\mathfrak m_\Omega\)
and use admissible points as in \S\ref{fr:act}. Use also
implicit presentations over a field \(\kappa\subset A\).
In the polynomial equations and outputs allow finitely
many series over \(\kappa\) in selected coordinates of
the unknown tuple. Those coordinates are zero modulo
\(I_A\) in the approximate solution. Use the full Jacobian
modulo \(I_A\), including the linear terms of the series.

\begin{lemma}\ResultNode{Lemma}\label{gl:adicvalue}
Let \(A\) be Noetherian and have a finite ring \(p\)-basis
which is a field \(p\)-basis of a thick field \(E\) containing
it. Every admissible point extends continuously to the
closure of \(A\). The inclusion value of an implicit
presentation lies in that closure, and determines its value
at every admissible point by this extension.
\end{lemma}
\begin{proof}
Use Lemma~\ref{eq:small}. Explicitly, if \(M\) is the
reciprocal of the lower bound in Proposition~\ref{eq:thick}
and \(q=p^e\), then the \(q\)-expansion of \(f\in A\)
has root coefficients in \(A\) with
\[
              \max_J|a_J|^q\le M^{(q-1)/(p-1)} |f|.
\]
Indeed each new expansion changes the exponent \(b\)
to \(1+pb\). If the right hand side is less than one
then \(f\in I_A^q\). Conversely the images of a finite
list of generators of \(I_A\) under any admissible point
are bounded by some \(\rho<1\), giving the bound \(\rho^n\)
on \(I_A^n\). Thus the closure is the adic completion and
all the points extend.

In the completion each series tail of order \(n\) at the
selected arguments belongs to the \(n\)-th power of the
completed ideal. The Jacobian determinant is invertible
by a geometric series. Newton iteration squares the
residual ideal at each correction and preserves the
approximate solution modulo that ideal of definition.
The limit gives the claimed value. Extension to each
point commutes with all these limits. The selected solution
is unique by the same strict remainder estimate as in
\S\ref{fr:act}, since the small arguments in any two
solutions have a common bound below one.
\end{proof}

Only finitely many elements of \(A\) are needed to retain
any one such presentation over a bounded \(\kappa\)-subalgebra.
Keep the polynomial coefficients, approximate solution,
an inverse witness for the residual determinant and the
residual output \(z_0\). All residual tests are finite
expressions in these data, and all series coefficients are
already in \(\kappa\). In particular the inclusion value
differs from \(z_0\) by less than one. The same argument
applies to a presentation made in a centre localization,
with these elements taken in that localization.

\begin{lemma}\ResultNode{Lemma}\label{gl:adiclipschitz}
For any bounded \(A\), two admissible points \(\chi,\psi\)
within \(\eta<1\) on the entire ring have values within
\(\eta\) on every implicit output. The same bound persists
after inverting all elements sent to units of norm one
by \(\psi\).
\end{lemma}
\begin{proof}
The solution at \(\psi\) is within distance less than
one of the new approximate solution. Its residual under
\(\chi\) has norm at most \(\eta\), by the difference of
products and passage to the converging series tails.
The derivative has inverse norm at most one at that tuple.
Newton corrections for \(\chi\) therefore have norm at most
\(\eta\), and uniqueness identifies the limit. The same
product estimate gives the output bound, independently of
the system and its degree. A denominator of image norm one
has original norm one by admissibility and has norm one
also at \(\chi\). Subtract fractions to get the assertion.
Under the hypotheses of Lemma~\ref{gl:adicvalue} its
conclusion persists on this localization. Noetherianity
persists, and writing \(b/v=bv^{p-1}/v^p\) preserves
the ring basis, with independence in the field.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{gl:represent}
Let \(g\) be a field automorphism of \(\Omega\) and suppose
each \(g(h)\), for \(h\) in a set containing \(\kappa\),
is presented over \(A\) with the identity property of
Lemma~\ref{gl:adicvalue}. Evaluation at \(\chi\) defines
a unique ring map \(\Gamma_\chi\) on the ring generated
by this set. For \(F\)-finite \(\kappa\), if
\(\sup_{c\in\kappa}|g(c)-c|<1\), then
\[
              \sup_{c\in\kappa}
               |\Gamma_\chi(c)-\chi(c)|<1.
\]
\end{proposition}
\begin{proof}
Join systems in disjoint blocks and use polynomial outputs.
All relations at inclusion then hold at \(\chi\), giving
the map and uniqueness. For a finite \(p\)-basis \(s\)
of \(\kappa\) each \(v_i=\Gamma_\chi(s_i)-\chi(s_i)\)
is small by comparing the two residues at inclusion.
The Taylor calculation in Lemma~\ref{fr:transport} gives,
with \(\theta_J\) the coefficients for this basis,
\[
       g(c)=\sum_J\theta_J(c)(g(s)-s)^J,\qquad
       \Gamma_\chi(c)=\sum_J\chi(\theta_J(c))v^J .
\]
The first formula uses the uniform ground bound. It gives
a presentation by adjoining the small differences as
unknowns, hence the second formula by the identity property.
The nonconstant terms are uniformly bounded by \(\max_i|v_i|\),
taken as zero for an empty basis.
\end{proof}

\paragraph{Application to a ball.}\label{gl:ballestimate}
For a chart \(R=B_v\) (localization of a bounded ring at
all norm-one elements) use the ball defined by one absolute
bound below one on \(R\) and strict relative inequalities
on the boundary \(x_i\). Suppose the represented ring
contains \(B\), the point \(\Gamma_\psi\) carries each
norm-one denominator to norm one, and
\[
           x_i\in A,\qquad g(x_i)=x_i w_i
\]
with the \(w_i\) presented with invertible residue.
Then points as in Lemma~\ref{gl:adiclipschitz} satisfying
\(|\chi x_i-\psi x_i|<|\psi x_i|\) give points of the same
ball on \(R\). Indeed subtract fractions for absolute
control on \(R\). The represented identity at the two
points factors the image of \(x_i\) as its evaluation
times the evaluated \(w_i\), of norm one and varying
by at most \(\eta\). This proves relative control too.
For finitely many other denominators it suffices to
preserve the norms of their unit residues. Any map
agreeing on the coefficients and variables in polynomial
expressions for these denominators then has the same
unit values in norm.

\subsection{A common domain for the two evaluations}

Write \(R(d)_v\) for \(R[d]\) localized at its norm centre
when \(d\) is unit Gauss over a field containing \(R\).
A change by at most \(\eta<1\) on \(R\) and on the tuple
changes every element of \(R(d)_v\) by at most \(\eta\).
Indeed algebraic independence permits substitution, the
monomial estimates are independent of degree and every
denominator keeps norm one. The nearest application takes
\(d'=d+e\) with \(|e|\le1\) in the coefficient field.
It is still Gauss since translation and its inverse do
not increase the coefficient norm. The Gauss calculation
also holds over the closure of that field, by approximating
finitely many coefficients within less than their maximum.

\begin{lemma}\ResultNode{Lemma}\label{gl:pullring}
Let \(\sigma:L\to L'\) be a field isomorphism carrying a
bounded \(B\subset L\) to a bounded ring and taking \(I_B\)
into the small elements. Suppose \(R'=(\sigma B)_v\) is
a finite type chart localized at its centre, with a finite
ring and field \(p\)-basis. Extend \(\sigma\) to
\(\tau:L(d)\to L'(d_0)\) by matching unit Gauss tuples.
If \(L(d)\) is thick, then
\[
       B\subset A=\tau^{-1}(R'(d_0)_v)\subset B(d)_v
\]
satisfies Lemma~\ref{gl:adicvalue}. The point
\(\psi=\tau|_A\) is admissible and every element of
\(\psi\)-norm one is invertible in \(A\).
A point \(\pi\) uniformly close to inclusion on \(R'\)
and a tuple \(d'\) uniformly close to \(d_0\), with both
bounds below one, induce a point \(\chi\) uniformly close
to \(\psi\), with
\[
       \chi(d)=d',\qquad
       \chi(f)=\pi(\sigma f)\quad(f\in A\cap L).
\]
\end{lemma}
\begin{proof}
Clear all coefficient denominators in the target, of
norm one there. This writes each element as
\(\sigma(P)(d_0)/\sigma(Q)(d_0)\), with \(P,Q\) over \(B\)
and denominator of norm one. If \(Q(d)\) were small
all coefficients would be small and stay so, impossible.
The same implication for \(P\) proves admissibility.
Conversely preserving both sets of coefficient norms for
a specified fraction of \(B(d)_v\) ensures membership in
\(A\) and unchanged norm. Noetherianity and both basis
conditions hold on adjoining a Gauss tuple and localizing,
by the powers of the variables below \(p\) and the fraction
calculation in Lemma~\ref{gl:adiclipschitz}. Transport them
algebraically by \(\tau\) and use thickness in the source.
Apply the preceding point estimate on \(R'(d_0)_v\)
and compose with \(\tau\). If \(f\in A\cap L\), compare
coefficients in the equality of numerator with \(\sigma(f)\)
times denominator. A unit coefficient of the latter
polynomial denominator shows \(\sigma(f)\in R'\), as required.
\end{proof}

For a finitely generated algebra \(B\) over a field, with
image bounded by one under two embeddings, the smallness
condition needs only finitely many tests. Preserve norms
on generators of the first small ideal, finite by
Noetherianity. Every linear combination with bounded
coefficients is still small. Adjoin the coefficients of
both parts of every fraction required in the proof.

\begin{proposition}\ResultNode{Proposition}\label{gl:controls}
Take \(B=\kappa[H_0]\) of fraction field \(F\), with \(H_0\)
finite and \(\kappa\) an \(F\)-finite field. Suppose \(Q\)
embeds \(F\) with thick image and \(R=(Q B)_v\) is a chart.
For a unit Gauss tuple \(d\) over \(Q(F)\) and a prescribed
finite subset \(U\) of \(R(d)_v\) one finite list of norm
tests on \(F\) suffices for all the following comparisons.
Take any embedding \(\vartheta\) with \(R'=(\vartheta B)_v\)
a chart, passing the tests, and \(d_0\) unit Gauss over
\(\vartheta F\). Then the ring in Lemma~\ref{gl:pullring}
for \(\sigma=\vartheta Q^{-1}\) contains \(U,QB,d\),
and \(\psi\) preserves the norms on \(U\). All point lifts
in that lemma are available with no more tests.
\end{proposition}
\begin{proof}
Take \(H_0\), preimages of generators for the small ideal
of \(QB\), and the preimages of the coefficients in
representations of \(U\) by fractions over \(QB\), clearing
the norm-one denominators in \(R\) first. Use
Lemma~\ref{gl:pullring}. The source really is thick after
adjoining the variables. For arbitrary positive radii
\(r\) the old basis \(t\) together with \(d\) gives a
field \(p\)-basis by grouping powers modulo \(p\).
On polynomial root coefficients the Gauss maximum and
Proposition~\ref{eq:thick} give a lower constant equal
to the old constant times \(\min_{J<p}r^J\).
For rational root coefficients clear a common denominator.
This proves the assertion including the unit case.
\end{proof}

\subsection{The ground and the parameter may both move}

\begin{lemma}\ResultNode{Lemma}\label{gl:composeletters}
Suppose each coefficient of a presented system over
\((B,I,\kappa')\) is to be evaluated by a map \(T_\chi\)
depending on an admissible point of \((A,J,\kappa)\).
Assume every \(T_\chi(b)\) is presented over the latter
data with residue \(\tau(b)\) for a map
\(\tau:B/I\to A/J\). Suppose a ground isomorphism
\(\iota:\kappa'\to\kappa\) induces this residue on the
ground and
\[
  \sup_{c\in\kappa'}|T_\chi(c)-\chi(\iota c)|<1
\]
for each \(\chi\), with \(F\)-finite ground. Then \(T_\chi\)
is admissible and composition is presented, with the
transported residue.
\end{lemma}
\begin{proof}
Residues give admissibility. Use the construction of
Lemma~\ref{gl:valueideal} simultaneously over \(A\).
Choose a \(p\)-basis \(s\) of \(\kappa'\), present
\(T_\chi(s)-\chi(\iota s)\) with residue zero and use
the combined Taylor series of that proof. The other inner
systems are needed only for the finite polynomial data,
approximate root and inverse witness. Their residues modulo
\(J\) are specified by \(\tau\), so the last diagonal
block is the transported invertible matrix over \(A/J\).
The resulting single system specializes correctly at every
\(\chi\), since the two bounds needed for Taylor summation
are strict at each such point.
\end{proof}

In particular let \(S=\mathcal H_{\kappa'}(R')\) be the
sharp ring of a thick chart. A map \(\alpha:A\to S\)
taking \(J\) into small elements and uniformly within
distance less than one on the ground of an isomorphism
\(\lambda:\kappa\to\kappa'\) gives
\[
       F(\alpha)\in S,\qquad
       F(\pi\alpha)=\pi F(\alpha)                      \tag{*}
\]
for any admissible point \(\pi\) of \(S\). Indeed first
use the series conversion at inclusion with
\(U=\alpha(s)-\lambda(s)\), presenting the finitely many
inner values in \(S\). Evaluation of every such presentation
agrees with \(\pi\) by the congruences of
Lemma~\ref{fr:congruent}. The images of the generators of
the chart maximal ideal are bounded by some \(\rho<1\),
so changing a representative by its \(n\)-th power ideal
costs at most \(\rho^n\). Apply this also to each ground
Taylor presentation. This justifies the coefficient
substitution under \(\pi\) without assuming continuity
on arbitrary series in the ambient field.

\begin{lemma}\ResultNode{Lemma}\label{gl:gaussfaith}
For a coefficient ring \(R\) as in Lemma~\ref{gl:adicvalue}
put \(J=I_R R[Z]\). An equality of presentations over
\((R[Z],J)\) at one isometric coefficient point with
Gauss variables of radii \(0<r_i\le1\) holds at every
admissible coefficient point and all bounded tuples.
\end{lemma}
\begin{proof}
The \(J\)-adic completion is the ring of series whose
coefficients in \(\widehat R\) tend to zero adically.
Indeed reduction at each level gives a polynomial by
\cite[Tags \stacks{031C}, \stacks{05GG}]{Stacks} applied
to the Noetherian ring and its finitely generated ideal.
Conversely compatible polynomials give precisely these
coefficients. The Newton argument of Lemma~\ref{gl:adicvalue}
works here, and evaluation at a bounded tuple converges
because the coefficient point sends \(I_R^n\) into a ball
of radius \(\rho^n\) for some \(\rho<1\).
At the given Gauss point the norm of any nonzero series
is \(\max |c_J|r^J>0\). For a finite sum extend the formula
to the coefficient closure by approximation, then retain
a partial sum with tail of strictly smaller norm. Positivity
of every radius is essential.
\end{proof}

\subsection{The four charts used in specialization}

Use the signed actions of \S\ref{fr:act} over the large
field of \S\ref{fr:hahn}. Write \(R_1\subset R_2\subset
R_3\subset R_4\) for the successive valuation charts
of \(K/\kappa\), with monomial denominators. At each step
the two actions are represented on the preceding ring
by \(T_i^\pm(P,P(\nu_i)s)\), with residue the original
element and with a presented multiplier of residue one
for a monomial. The ground maps have the uniform estimate
of Lemma~\ref{gl:composeletters}. We use nonzero monomial
scales with \(\nu_i/\nu_{i+1}\in R_{i+1}\) and
\(\rho|\nu_i|\le1\), where \(\rho |u|>1\).
Write \(T_4=T_4^+\). A centred point on \(R_2(a)_v\)
restricts to level six on \(R_1(a)_v\). Here \(a\) is
the family tuple, fixed by each move at level one.
We use the inverse law at level two.

\begin{lemma}\ResultNode{Lemma}\label{gl:letterinverse}
For an admissible \(\chi:R_4\to\Omega\) and
\(|\chi(\nu_4)s|\le1\) put
\(\lambda=T_4(\chi,\chi(\nu_4)s)\). Then
\[
 T_3^-(\lambda,\lambda(\nu_3)s)|_{R_2}=\chi|_{R_2},
 \qquad T_2^+(\chi|_{R_2},\chi(\nu_2)s)=\lambda|_{R_1}.
\]
\end{lemma}
\begin{proof}
First verify the inverse on fields for \(|s|\le1\).
For the isometry \(P\) and its image under the positive
move take one unit Gauss tuple over their compositum and
use that tuple as the image of \(a\) under both extensions
by Proposition~\ref{fr:gaussweights} and Lemma~\ref{fr:large}.
The two restrictions are at level six. The moved first
point and second point agree on \(R_1\) by the field
action and on \(a\) by invariance, hence on the localization.
Apply the inverse law and pass to the fraction field.

To extend this identity put \(Z=\chi(\nu_4)s\).
The unit multiplier \(U\) of \(\nu_3\) for \(T_4\) gives
the normalized inverse parameter as
\[
                  \chi(\nu_3/\nu_4)U(\chi,Z) Z .
\]
Thus the composite is presented over \(R_4[Z]\) by
Lemma~\ref{gl:composeletters}. The second equality also
compares two presentations there, using \((\nu_2/\nu_4)Z\)
for the lower one. Both identities hold at inclusion
with \(Z=\nu_4 s_0\) for a unit Gauss tuple \(s_0\)
over \(K\), by the field calculation. Apply
Lemma~\ref{gl:gaussfaith} with radii \(|\nu_4|>0\).
Substitution uses multiplication by the scale ratios,
so is valid even if \(\chi(\nu_4)=0\).
\end{proof}

\paragraph{Data to be compared.}
Use \(F=K(u,b)\), \(w=(u,b)\), \(0<r=|u|=|b_j|<1\)
as in Proposition~\ref{fr:actball}. Write \(s_*\) for
the unit Gauss tuple there, \(\beta=s_*/u\). Let \(Q\)
denote the embedding of the chart pushed by that action,
extended by fixing \(b\), with \(Q(u)=u\). Write
\(R=(Q(\kappa[H_0]))_v\), with boundary \(x\).
We use that \(Q(F)\) is thick, \(Q(R_3)\subset R\),
and \(Q(\nu_3)/u\) is an integral monomial in \(R\).
These are the conditions on the extension of the chart
by the Gauss variables. For the shift take \(v\) so that
\((u,s_*,v)\) is jointly Gauss over \(K(a)\) of radii
\((r,1,1)\), and \(b\) Gauss over the resulting field
and the pushed coefficients, with positive radii below one.
Use \((a,v)\) unit Gauss over \(Q(F)\).

Put \(e_i=c_i(b_j/u)\) for polynomials over the prime
field. The specialized embedding \(\vartheta:F\to\Omega\)
fixes \(u,b\) and on \(R_1\) is evaluation of \(T_2^+\)
at inclusion with argument \(\nu_2 e/u\). Compare
\(R'=(\vartheta(\kappa[H_0]))_v\), with boundary
\(x'=\vartheta Q^{-1}x\), and
\(S=\mathcal H_{\vartheta(\kappa)}(R')\).

\subsection{Choosing a polynomial move}\label{gl:polyshift}

The equal radii of \(u,b_j\) have two uses. The quotient
\(\omega=b_j/u\) gives infinitely many possible residues even
over the prime field \(k\). Also, a power of \(\omega\)
has total Laurent degree zero in this pair. This is what
protects the kernel when the coefficients of a polynomial
are moved by an action depending on its variables.

\begin{theorem}\leavevmode\ResultNode{Theorem}\label{gl:polymove}\ignorespaces
For every tuple \(c\) over \(k[W]\) of the action dimension
there is a unique \(k\)-embedding \(\vartheta_c:F\to\Omega\)
fixing \(w\) with
\[
     \vartheta_c(f)=T_2^+(\mathrm{id},(\nu_2/u)c(\omega))(f)
                  \qquad (f\in R_1).
\]
Given any finite \(H\subset F\) one can choose a single \(c\)
with \(|\vartheta_c h|=|Qh|\) throughout \(H\).
Neither assertion uses the dynamics on balls or genericity
of \(a\).
\end{theorem}
\begin{proof}
By the completion argument in Lemma~\ref{gl:gaussfaith}
write \(T_2^+(\mathrm{id},Z)(f)=F_f(Z)\) as a restricted
series over the metric closure of \(K\), with coefficients
bounded by one. At zero the constant term is \(\psi(f)\)
for the field action \(\psi\) at zero. Its injectivity is
all we need. The homomorphism on \(R_1\) is defined because
\(|\nu_2/u|<1\) and every nonzero \(g\in k[W]\) has
\(|g(\omega)|=1\) by homogenizing in the Gauss pair.

Consider a nonzero polynomial \(\sum_d f_d w^d\) over
\(R_1\), omitting zero coefficients. Write
\[
             F_{f_d}(T c(W))=\sum_{n,l}\gamma_{dnl}T^nW^l .
\]
For fixed \(n\) only the homogeneous degree \(n\) part
contributes, with \(W\)-degree at most \(n\max_i\deg c_i\)
using zero for the bound in the constant or empty case.
The maximum coefficient tends to zero with \(n\).
Thus substitution at \((\nu_2/u,\omega)\) gives a convergent
Laurent sum. Its exponents in the pair are
\[
                 (d_0-n-l,\ d_j+l).
\]
Choose \(d^*\) maximizing \(d_0+d_j\). The full exponent
\(d^*\) can occur only for \(n=0\), hence \(l=0\) and
\(d=d^*\). Its term is \(\psi(f_{d^*}) w^{d^*}\ne0\).
A finite sum containing this term has norm at least its
norm, by grouping equal powers, clearing one monomial and
using Gauss over the closure of \(K\). Take all remaining
terms strictly smaller, say at most half this norm.
The sum stays nonzero. This gives injectivity on \(R_1[w]\)
and the unique extension to its fraction field \(F\).

For the norm assertion write the nonzero requests as ratios
in \(R_1[w]\). In each numerator and denominator \(y\)
replace each coefficient \(f\) by \(F_f((\nu_2/u)S)\),
leaving \(w\) fixed. The result \(G_y\) is restricted over
the closure of \(F\), with
\[
 G_y(c(\omega))=\vartheta_c y,\qquad G_y(s_*)=Qy .
\]
Indeed Lemma~\ref{gl:letterinverse} compares the positive
evaluations on \(R_1\) at \(s_*/u\), since
\(|\nu_4|/r<1\). The unit Gauss property of \(s_*\) over
\(F\) makes \(|Qy|\) the maximum coefficient norm.
Divide by a maximizing coefficient, then reduce. The result
is a nonzero polynomial since the series is restricted.
The product of these finitely many reductions cannot vanish
on the full grid of residues of \(k[\omega]\), by successive
univariate root bounds on this infinite set. Lift a point
off its zero set by one polynomial tuple \(c\). All
normalized values then have norm one, which proves the
assertion on taking ratios.
\end{proof}

\subsection{The centre can change}

We construct the specialized chart used above. Retain the
unit Gauss hypothesis on \(a\) in the tower, and suppose
\(Q\) takes the boundary \(z\) of \(R_3\) and the coordinates
of \(w\) to monomials of \(R\). As usual in this construction
a monomial in the field allows integer exponents and a ring
unit. Choose \(H_0\) by pulling back affine generators of
\(R\) over \(Q(\kappa)\), and set \(A=\kappa[H_0]\).
If one starts with monomial denominators over a finite type
model, Corollary~\ref{mx:grounded} supplies these generators
since \(Q(\kappa)\) is \(F\)-finite. Then
\(\operatorname{Frac} A=F\).

\begin{proposition}\ResultNode{Proposition}\label{gl:newcentre}
Finitely many tests \(|\vartheta h|=|Qh|\), independent
of \(c\), make \(R'=(\vartheta A)_v\) a chart of the
thick field \(F'=\vartheta F\) with boundary
\(x'=\vartheta Q^{-1}x\) of the original norms.
The residue field of \(F'\) is algebraic over that of
\(R'\), and \(\sup_{\kappa}|\vartheta-\mathrm{id}|<1\).
Any prescribed finite list of elements of \(R\), units,
monomials and multiples of \(\prod_i x_i\) can be transported
with these properties by the same procedure.
\end{proposition}
\begin{proof}
Write \(\vartheta=\vartheta_c\). By Lemma~\ref{gl:letterinverse}
its action is \(T_4\) at \(\nu_4 e/u\) on \(R_1\), hence on
\(R_3\) by cancellation in the field. It preserves residues
there and changes each monomial by a principal unit, including
for negative exponents. On the ground the uniform bound
follows by the finite basis estimate of
Proposition~\ref{gl:represent} applied to this action, or
directly from its ground hypothesis. The inverse \(T_3^-\)
at \(\vartheta|_{R_3},\vartheta(\nu_3)e/u\) recovers \(R_2\).
Here \(\vartheta|_{R_3}\) is admissible and
\(|\vartheta(\nu_3)|/r<1\).

In either evaluation the solution belongs to the metric
closure of the field of its input values. After subtracting
the approximate solution, the equations have integral
series coefficients, small residuals and invertible linear
matrix \(J\). For a radius \(q<1\) bounding the residuals
and small parameters, iteration of \(Y-J^{-1}\Phi(Y)\)
for the translated equations contracts the closed \(q\)-ball
by at least the factor \(q\), since each remaining nonlinear
difference has one other small factor. Limits, outputs and
nonzero quotients stay in the closed field. Consequently
\[
                 \overline{F'}=\overline F .
\]
Indeed the forward input is in \(F\), the inverse input
in \(F'\), and \(w\) is fixed. The two fields have identical
values and embedded residue fields by approximation within
strictly less than the norm of any nonzero element.
The calculation in Proposition~\ref{gl:controls} gives
thickness of \(F=K(w)\). Since \(F'\simeq F\), the two
absolute \(p\)-degrees agree. Their completions are the
same, so Proposition~\ref{eq:thick} gives thickness of
\(F'\) as well.

\paragraph{Transferring finite data.}
Test \(H_0\) to bound the new affine algebra. For
\(Q(h)=Q(n)/Q(d)\in R\), \(n,d\in A\), \(|Q(d)|=1\),
test \(d\). Then \(\vartheta h\in R'\). For a unit test
\(h\) too. With the norms of the boundary preimages fixed,
apply this rule to the unit coefficient of a monomial or
to the quotient by the boundary product. In particular for
any finite list of monomials every norm-one Laurent product
of the transported list is in \(R'^\times\). The independent
values of \(x'\) force its total exponent vector to vanish.

\paragraph{The residue and the rank.}
Transfer affine generators of \(R_3\) in this way.
The residue identity preserves every unit denominator of
that model. Hence \(\vartheta R_3\subset R'\), and
\(\widetilde K\) is algebraic over the residue of \(R_3\),
which embeds in \(\widetilde{R'}\). Transfer also the
monomials \(Qz,w\). Every norm-one Laurent product in
\(z,w\) now has residue in \(\widetilde{R'}\), by the
principal-unit estimates. For \(|h w^b|=1\), \(h\in K\),
choose \(n>0\) with \(|h|^n=|z^l|\) using the rational
basis of values on \(R_3\). In
\[
            (h w^b)^n=(h^n/z^l)(z^l w^{nb})
\]
both factors have algebraic residue over \(\widetilde{R'}\).
For any bounded rational function divide both polynomials
by one largest term of the denominator. Gauss makes each
term bounded and the denominator a unit. Reduction proves
the residue assertion for \(F\), hence for \(F'\).
Lifting a monic equation gives the equivalent integrality
test on every bounded element.

The values of \(z,w\) span the rational value space of \(F\)
by Gauss. They occur in \(Q(F)\), since \(T_4\) at
\(\nu_4 s_*/u\) also changes \(z\) by principal units.
Thus the rational rank of \(F'\) is at most the length
of \(x\). The independent values of \(x'\) give equality.

\paragraph{Repairing the remaining coordinates.}
Pull the ring \(p\)-basis of \(R\) back to \(F\). It is
a ring basis on one \(A[1/d]\) with \(|Q(d)|=1\).
Indeed \(A\) is finite over \(A^p\), generated by products
of ground basis elements with powers of the affine
generators below \(p\). Clear denominators for the tuple
and for the root coefficients of those finitely many
products. Localization preserves the expansions by
\(b/v=bv^{p-1}/v^p\), and independence holds in the field.
Test this one \(d\). We obtain a basis \((x',t)\) on \(R'\).

Select a maximal residue \(p\)-independent subtuple \(W'\)
of \(t\). The residues of \(t\) generate over powers since
\(x'\) is small. From each omitted entry subtract a lift
of its residue expansion in \(W'\) with \(p\)-power
coefficients. Call the differences \(y'\). This preserves
spanning and the field degree gives independence. In a
small element the terms free of \(x',y'\) have small root
coefficients by independence of the residues. Thus
\(\mathfrak m_{R'}=(x',y')+\mathfrak m_{R'}^p\), and
Nakayama \cite[Tag \stacks{00DV}]{Stacks} applies because
\(R'\) is essentially of finite type. This gives all chart
coordinates while keeping the prescribed boundary.
\end{proof}

For the shift the target tuple for Proposition~\ref{gl:controls}
is \((a,s_*-e)\). Reorder the joint Gauss tuple by taking successive finite
maxima and clearing a common polynomial denominator.
Then \((a,s_*)\) is unit Gauss over \(F\).
Translation by \(-e\) and passage to the closure preserve
this, as proved above Lemma~\ref{gl:pullring}.
Hence one list for \(U\) works for every polynomial tuple.

\begin{proposition}\ResultNode{Proposition}\label{gl:eventual}
Finitely many further norm tests chosen before \(c\)
give
\[
     R_2,\ \vartheta(R_2)\subset S,\qquad \nu_2/u\in S,
     \qquad |\vartheta(f)-f|<1\quad(f\in R_2).
\]
The image of each second-chart parameter has its original
norm and is a Laurent monomial in \(x'\) times a unit of \(S\).
\end{proposition}
\begin{proof}
Proposition~\ref{gl:newcentre} gives
\(\vartheta R_3\subset R'\) and the residue estimate on
\(R_3\). Transfer also \(\nu_3/u,\nu_2/u,b_j/u\). The second uses
\(\nu_2/\nu_3\in R_3\), the last the equal-norm Gauss
monomials. Indeed rational independence of the boundary
norms forces equal exponent vectors. Evaluate \(T_3^-\)
with coefficient point \(\vartheta\) on \(R_3\) and
parameters \(\vartheta(\nu_3)e/u\). These are sharp
values over \(R'\), since the coefficients are in \(R'\)
and the ground is now exactly \(\vartheta(\kappa)\).
By Lemma~\ref{gl:letterinverse} they recover every
\(f\in R_2\). In particular
\(\nu_2=\vartheta(\nu_2)V\) for a unit \(V\in S\),
giving the claimed quotient.

For each parameter \(y\) of the second boundary take
preimages under \(Q\) of the factors in the monomial
expression for \(Qy\) and preserve the norm of the unit
coefficient as well as transferring it. This gives the
claimed expression. Its norm is \(|y|\) because \(y\)
is monomial on \(R_3\) and the \(T_4\) multiplier has
residue one. Pointwise absolute closeness alone would
not prove this.
\end{proof}

\subsection{Division by the whole boundary}\label{gl:fulldiv}

A monomial may omit an entire branch. For descent by
Theorem~\ref{eq:balldescent} one needs every small element
of the product chart to be divisible by the \emph{product}
of the new branches. We prove this directly for the
construction of \cite[\S\S7.3, 7.6, 8.2]{F}.

\begin{lemma}\ResultNode{Lemma}\label{gl:errordiv}
In the substitution \((*)\) following
Lemma~\ref{gl:composeletters}, let \(h\) have prescribed
residue \(h_0\). For \(0\ne\lambda\in\Omega\) suppose
\(\alpha(J)/\lambda\subset S\). Then
\[
                     (h(\alpha)-\alpha(h_0))/\lambda\in S .
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{gl:valueideal} to the map \(\alpha\)
in \((*)\). Its ground comparison and small-ideal hypothesis
are precisely those imposed there. In particular no adic
closure of the ideal defined by \(\lambda\) is needed.
\end{proof}

Let \(B\subset F\) be an affine \(\kappa\)-model over
whose \(Q\)-image \(R\) has monomial denominators. Write
\(A_2^0\) for an affine model of \(R_2\) and \(y\) for
its boundary. Use a product chart of \(F\) of the form
\[
 R_*=(A_2^0[w,\xi,Z])_v,\qquad
       \xi_i=d_i y^{a_i} w^{b_i},\qquad d_i\in R_2^\times ,
\]
with boundary \(\xi\) and \(Z\) a finite list of norm-one
Laurent monomials in \(y,w\). Put \(\mu_0=\prod x_i\)
and \(\mu=\prod x'_i\).

\begin{theorem}\ResultNode{Theorem}\label{gl:productreturn}
Suppose \(Qy,w\) are monomials in the pushed chart and
\[
              Q(\mathfrak m_3),\ w,\ Q\xi
                         \ \subset\ \mu_0 R ,
\]
where \(\mathfrak m_3\) is the maximal ideal of \(R_3\).
There is a finite list as in Proposition~\ref{gl:newcentre}
giving, for every specialization passing it,
\[
 R_*\subset S,\qquad \mathfrak m_*\subset\mu S,\qquad
 \xi_i\in S^\times(x')^{\mathbb Z^{\#x'}},\qquad
            (f-\vartheta f)/\mu\in S\quad(f\in R_2).
\]
Moreover \(R'\) has monomial denominators over
\(\vartheta B\).
\end{theorem}
\begin{proof}
Transfer the indicated monomials and quotients, using
only generators of \(\mathfrak m_3\) since
\(\vartheta R_3\subset R'\). In the inverse evaluation of
Proposition~\ref{gl:eventual} the parameter lies in \(R'\)
because \(\vartheta(\nu_3/u)\in R'\) and \(\omega\) is
a unit there. The residual ideal in \(R_3[T]\) is
\(\mathfrak m_3 R_3[T]\). It has no additional parameter
generators. Its image is divisible by \(\mu\) and the
ground map has image exactly \(\vartheta\kappa\).
Lemma~\ref{gl:errordiv} now gives the asserted difference
quotient since the inverse output for \(f\) is \(f\) with
residue represented by \(f\). This gives
\(\mathfrak m_2\subset\mu S\) by adding the transported
small term. The same inverse presents a unit of \(S\)
multiplying \(\vartheta f\) for every monomial \(f\).
Consequently each \(\xi_i/\vartheta\xi_i\) is a unit in
\(S\), using the ratio of \(d_i\) and \(\vartheta d_i\)
and the fixed tuple \(w\). This puts \(\xi_i\) in
\(\mu S\) and gives its expression in \(x'\).

Any norm-one Laurent product of \(y,w\) is a unit of \(S\)
by cancelling its exponent vector in \(x'\), so \(Z\subset S\).
Inverting unit denominators gives \(R_*\subset S\).
For a small numerator choose a polynomial expression and
discard terms involving \(w,\xi\) outside the generators
\(Z\). The discarded terms belong to \(\mu S\) and are
small. The remaining sum \(\sum_q a_q q\), \(a_q\in A_2^0\),
uses distinct norm-one Laurent monomials in \(y,w\).
Their \(w\)-exponents differ by independence of the values
of \(y\). Clearing one monomial and applying Gauss therefore
gives norm \(\max_q|a_q|<1\). Each coefficient belongs to
\(\mu S\) by the result for \(R_2\), as required. This
argument uses one expression and works in the presence of
relations among the generators.

Finally transfer the generators of \(B\) and, for each
\(h\in H_0\), one denominator \(b_h\in B\) with \(hb_h\in B\)
and \(Qb_h\) monomial. For \(P=\prod_h b_h\), any pair
\(n,d\in A\) has \(nP^m,dP^m\in B\) for a common large
\(m\), by total degree. If \(|\vartheta d|=1\), then
\(\vartheta(dP^m)\) is a monomial denominator of
\(\vartheta n/\vartheta d\). This includes arbitrary unit
denominators chosen after specialization.
\end{proof}

Thus when \(B\) is the lower model and
\(\vartheta B\subset\mathcal H_\kappa(R_*)\), the nonempty
boundary case of Theorem~\ref{eq:balldescent} returns a
chart over the original ground with sharp ring \(S\) and
the same branches up to sharp units. The product model,
the lists here and the tests for the two ball images can
all be fixed before the one use of Theorem~\ref{gl:polymove}.
\subsection{The second chart at the specialized point}

\begin{lemma}\ResultNode{Lemma}\label{gl:speccommute}
Suppose \(\pi\) is in the unit ball of \(S\). For
\(f\in R_1\) the specialized value \(\pi(\vartheta f)\)
equals the value of the positive move on \(\pi|_{R_2}\)
at
\[
         s_i(\pi)=c_i(\pi(b_j)/\pi(u))/\pi(u),\qquad
                      |s(\pi)|\le1/r<\rho .
\]
\end{lemma}
\begin{proof}
A monomial with unit coefficient keeps its norm at \(\pi\):
clear negative powers and cancel the nonzero boundary images.
Equal norms imply equal exponents by rational independence.
More generally a monomial on another chart with matched
boundary norms transports to an integral monomial if it was
integral there. Its original exponents are nonnegative
since each boundary parameter is prime and divides none of
the others. This also gives the quotient test for
\(\nu_2/u\) by comparison with \(Q(\nu_2/\nu_3)Q(\nu_3)/u\).

Apply \((*)\) to the positive presentation over \(R_2[T]\)
at \(T_i=(\nu_2/u)c_i(b_j/u)\). These entries belong to
\(S\) and are small. The ground link is uniform. Since
\(\pi(u)\ne0\), multiplying the formula for \(T_i\) by
\(u\) before applying \(\pi\) identifies the resulting
argument with \(\pi(\nu_2)s_i(\pi)\). This is the actual
normalized parameter, proving the equality.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{gl:thetaball}
For a point \(P\) over \(\pi\) agreeing on \(R_1\) with
it, with tuple \(\pi(w)\), \(|P(a)-a|<1\) and a centred
extension to \(R_2(a)_v\), the moved point at \(s(\pi)\)
again admits a centred extension there.
\end{proposition}
\begin{proof}
The given extension agrees with \(\pi\) on \(R_2\).
Indeed clear a monomial denominator from \(R_1\) for
each element of \(R_2\) and cancel its nonzero image.
Use the new coefficient point \(f\mapsto\pi(\vartheta f)\)
and keep \(P(a)\). This coefficient point differs from
inclusion by less than one on each element by
Proposition~\ref{gl:eventual}. Its boundary norms are exact
by the monomial test. For a fixed polynomial only finitely
many coefficient errors occur, so every unit denominator
in \(R_2[a]\) survives. This gives a centred extension.
Its restriction agrees with the actual move on \(R_1\)
by Lemma~\ref{gl:speccommute} and on \(a\) by the fixed
parameter law at level one, available since the original
point was at level six. Hence the two restrictions agree
on the localization as well.
\end{proof}

\subsection{The point before and after translation}

Write \(A_i=R_i(a)_v\). A point consists of a map on \(A_1\)
and an auxiliary tuple of values for \(w\). In the following
two assertions a witness \(\pi:S\to\Omega\) is in the chart
ball of inclusion. Require in each case
\[
             |P(a)-a|<1,\qquad w(P)=\pi(w).
\]
For the original set \(\mathcal U\) require agreement
of \(P\) with \(\pi\) on \(A_1\cap S\). For a lifted
point require agreement on \(R_1\) with \(\pi\vartheta\).

\begin{lemma}\ResultNode{Lemma}\label{gl:originalball}
We have \(A_1\cap S=R_1\). Every point of \(\mathcal U\)
extends to a centred point on \(A_2\) agreeing with \(\pi\)
on \(R_2\), and its tuple has the prescribed norms.
\end{lemma}
\begin{proof}
The closure argument before Proposition~\ref{gl:eventual}
applies a second time to all the sharp values over \(R'\).
Hence \(S\subset\overline F\). For any centre-localized
ring \(D\subset F\), if \(P(a)/Q_0(a)=z\in\overline F\)
with coefficients in \(D\) and denominator of norm one,
the Gauss equality over \(\overline F\) gives \(P_J=zQ_{0,J}\)
for every \(J\). Some coefficient \(Q_{0,J}\) is a unit in
\(D\), giving \(z\in D\). Apply this to \(R_1\) and use
\(R_1\subset S\). Extend \(\pi|_{R_2}\) by the prescribed
values of \(a\) using the estimate before
Lemma~\ref{gl:pullring}. Its second boundary and tuple
norms are exact by Lemma~\ref{gl:speccommute}.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{gl:actualinverse}
For any lifted point \(P\), the point
\(\Psi_{\lambda(P)}P\) belongs to \(\mathcal U\) with
the same witness. Here \(\lambda\) is the point-dependent
tuple of Proposition~\ref{fr:actball}.
\end{proposition}
\begin{proof}
Independently of any extension of \(P\), form \(D\) by
taking \(\pi|_{R_2}\) with values \(P(a)\) and tuple
\(w(P)\) as in Lemma~\ref{gl:originalball}. Its restriction
belongs to \(\mathcal U\) and is in \(L_6\). By
Lemma~\ref{gl:speccommute} its positive move agrees
with \(P\) on \(R_1\). The move fixes \(a\) and \(w\),
so equality extends across the unit denominators of \(A_1\).
The parameter at either point is the same and has norm
at most \(1/r<\rho\). Apply the inverse law at \(D\),
which is in \(L_2\).
\end{proof}

\subsection{The shifted image}

Put
\[
       \delta=e/u,\qquad t=\beta-\delta,\qquad
       \mathcal R=R(a)_v,\quad T=R(a,v)_v,\quad
       E=\mathcal H_{Q(\kappa)}(T).
\]
Use affine models \(R_i=(B_i)_v,\ B_i=\kappa[G_i]\)
for \(i=1,2\). Recall the data needed from the pushed
action. The ring \(R\) has monomial denominators over
\(Q(B_1[u,b])\). A centred lift \(L\) on \(\mathcal R\)
over a point \(D\) has
\(L(Qf)=D(f)\) on \(R_1\), \(L(a)=D(a)\) and
\(L(w)=w(D)\). At the generic translate of inclusion
such a lift comes from the ambient isometry. Membership
in the same ball means equality or a pair of lifts in
one chart ball as in the paragraph following
Proposition~\ref{gl:represent}.

The compatible isometry \(g\) fixes \(a,v,u,b\), is
uniformly close to identity on \(Q(\kappa)\), and satisfies
\[
     g(R),g^{-1}(R)\subset E,\qquad g(x_i)/x_i\in E .
\]
For either sign the presentation of \(g^{\pm1}(Qf)\) on
\(R_1\) is obtained from \(T_2^\pm(f)\) by
\[
             h\mapsto Qh\quad(h\in R_2),\qquad
             Z_i\mapsto (Q(\nu_2)/u)v_i.             \tag{**}
\]
Here \(Q\) preserves strict smallness on \(R_2\) by its
\(T_4\) formula at \(\nu_4s_*/u\) and takes each second
boundary to a monomial of the same norm by the unit
multiplier in that formula. Also \(Q(\nu_2)/u\in R\).
We will use the inclusion for the inverse only in the
surjectivity argument.

\begin{lemma}\ResultNode{Lemma}\label{gl:shiftidentify}
Every centred lift on \(\mathcal R\) induces a centred
point on \(A_2\) by \(Q\) on coefficients and the same
values of \(a\). For either sign, evaluate \((**)\) at
an admissible map \(\chi\) of a ring containing
\(Q(R_2),Q(\nu_2)/u,u,v\). If \(\chi Q\) agrees on
\(R_1\) with a point \(P\) having a centred extension
\(P_2\) on \(A_2\), and \(\chi(v)=t\chi(u)\) with
\(\chi(u)\ne0\), the value is the coordinate of the
actual signed move at \(t\).
\end{lemma}
\begin{proof}
A unit denominator in \(R_2[a]\) has a unit coefficient,
which remains a unit under \(Q\). Gauss evaluation before
applying the lift therefore gives a unit in \(\mathcal R\).
A small polynomial has only small coefficients, which
remain small. The monomial test gives the exact boundary
norms. This proves the first assertion.

The substitution \((**)\) carries the small coefficient
ideal into the small ideal and transports the ground
exactly. It thus gives a presentation. As in
Proposition~\ref{gl:thetaball}, cancel the monomial
denominators to get \(\chi Q=P_2\) on \(R_2\).
Multiply the normalized variable by \(u\), evaluate,
then cancel \(\chi(u)\). The argument is \(P_2(\nu_2)t_i\),
giving precisely the claimed move, since \(|t|\le1/r\).
\end{proof}

Let \(P_0\) be lifted from inclusion, fixing \(a\), with
centred second-chart extension. It equals \(\Theta_\delta I\)
by the definition on \(R_1\), then on \(a,w\) and the
localization. Hence \(\Theta_tP_0\approx\Theta_\beta I\)
by the law on \(L_3\). Since \(\beta\) is generic,
absorption in Proposition~\ref{fr:actdisc} gives a centred
lift \(L_0\) of \(\Theta_tP_0\). Indeed this point lies
in the ball of a point with an isometric lift. A lift
in its chart ball is centred by the absolute and relative
inequalities. This gives existence before any use of
the image formula.

\begin{theorem}\ResultNode{Theorem}\label{gl:shiftforward}
One finite set of norm tests, fixed before the polynomials,
specialization and points, puts \(\Theta_tP\) in the ball
of \(\Theta_tP_0\) whenever \(P\) is lifted from \(\pi\)
and has a centred second-chart extension.
\end{theorem}
\begin{proof}
In Proposition~\ref{gl:controls} prescribe the finite
presentation data, including residues, for
\[
 g(QH_0),\qquad g(x_i),\qquad g(x_i)/x_i .
\]
Add \(QG_2,w,Q(\nu_2)/u,x_i\) and the tests of
Proposition~\ref{gl:eventual}. Preserve also the norm and
a unit denominator of the unit factor of \(u\) on the
pushed chart. Then \(u\) has the transported monomial
expression and \(|\pi(u)-u|<r\). Use the resulting ring
\(A\) with \(\psi(a,v)=(a,s_*-e)\). It contains all
of \(Q(R_2)\). Indeed \(\vartheta\) agrees with the
centred extension of \(P_0\) on \(R_2\) by monomial
cancellation from \(R_1\), so each unit denominator in
\(B_2\) has norm one under \(\vartheta\). Its image under
\(Q\) is consequently invertible in \(A\) by
Lemma~\ref{gl:pullring}.

Use the second evaluation in that lemma with the tuple
\((P(a),t\pi(u))\). The second block differs from
\(s_*-e\) by at most \(r^{-1}|\pi(u)-u|<1\), and the
first is close by hypothesis. We obtain \(\chi\) within
one \(\eta<1\) of \(\psi\) on \(A\), with
\(\chi(Qf)=\pi(\vartheta f)\) whenever \(Qf\in A\).
Represent \(g\) on the ring generated by
\(Q(B_1),w,a,v,QH_0,x\), using \((**)\) and the constant
presentations of the fixed variables. Proposition~\ref{gl:represent}
gives evaluations \(\Gamma_0,\Gamma_1\) at \(\psi,\chi\)
within \(\eta\) on this whole ring by
Lemma~\ref{gl:adiclipschitz}.

By Lemma~\ref{gl:shiftidentify}, \(\Gamma_0\) agrees
with \(L_0\) on \(Q(B_1)\). Both fix \(w\), so cancellation
of the monomial denominators over \(Q(B_1[u,b])\) gives
agreement throughout the intersection with \(R\). They
agree on \(a\) too. In particular \(L_0\) extends the
reference evaluation on
\(B_*=Q(\kappa)[QH_0,a,x]\), whose centre localization
is \(\mathcal R\) by clearing unit denominators.
The residues of the presented factors \(g(x_i)/x_i\)
have norm one by isometry, hence are invertible in \(A\)
by the tests. At \(x_i\) the two evaluations of \(A\)
are \(x'_i,\pi(x'_i)\). The relative estimate of
the paragraph after Proposition~\ref{gl:represent} now extends \(\Gamma_1|_{B_*}\)
to \(L_1\) in the chart ball of \(L_0\).

On the intersection of the represented ring with
\(\mathcal R\) this extension agrees with \(\Gamma_1\):
write a centre fraction and cancel the denominator in
the represented ring. Thus Lemma~\ref{gl:shiftidentify}
identifies \(L_1(Qf)\) with the actual positive move on
\(B_1\), hence on \(R_1\) by cancellation. The constant
presentations give \(P(a)\) and \(\pi(w)\), unchanged
by that move. Therefore \(L_1\) lifts \(\Theta_tP\).
\end{proof}

\subsection{The denominators of the inverse}

\begin{lemma}\ResultNode{Lemma}\label{gl:inversedens}
For any finite \(Z_0\subset E\), finitely many norm tests
give the following assertion at \emph{every} centred lift
\(L_0\) of \(\Theta_t P_0\). On \(B=R[a,v]\) put
\[
        \sigma_0|_R=L_0|_R,\qquad
        \sigma_0(a)=a,\qquad \sigma_0(v)=s_*-e .
\]
Localize \(B\) by inverting all \(q\) with
\(|\sigma_0(q)|=1\). Each member of \(Z_0\) then has a
presentation over this ring, with invertible residue
representative if the member has norm one.
\end{lemma}
\begin{proof}
Choose finite presentation data in \(T\) for \(Z_0\).
Write them as fractions over \(B\) with norm-one
denominators. For each residue of norm one keep its
numerator as well. This gives a finite list \(D\) of
norm-one elements of \(B\), independent of the specialization.

To keep \(D\) invertible we use the forward map again,
now on a different list. Take \(g(q)\) for all \(q\in D\)
and \(g(h)\) for every coefficient \(h\in R\) appearing
in their polynomials in \(a,v\). These belong to \(E\).
Use Proposition~\ref{gl:controls} on the finite presentation
data for this list, including residues and the data needed
for \((**)\) as in Theorem~\ref{gl:shiftforward}.
The forward evaluation at \(\psi\) agrees with \(L_0\)
on \(Q(B_1[u,b])\) by Lemma~\ref{gl:shiftidentify},
hence on the chosen coefficients by monomial cancellation.
It sends \((a,v)\) to \((a,s_*-e)\). Its value on each
\(q\in D\) is therefore exactly \(\sigma_0(q)\).
Since \(g(q)\) has norm one, its residual representative
does too and the tests preserve this norm. Thus every
element of \(D\) is inverted. No choice of \(L_0\) entered
the list.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{gl:shiftsurj}
After one further finite choice before specialization, every
point \(D'\) in the ball of \(\Theta_t P_0\) is
\(\Theta_t P\) for a lifted point \(P\) admitting a centred
second-chart extension.
\end{theorem}
\begin{proof}
First \(g(E)=E\). Indeed both signs send \(R\) into \(E\)
and fix \(a,v\). By isometry they send every denominator
of \(T\) to a unit of \(E\), using the implicit unit
equation. The uniform ground estimate holds also for
\(g^{-1}\) since
\(|g^{-1}(c)-c|=|c-g(c)|\). Transport the presentations
by each isometry and apply the series conversion in
Lemma~\ref{gl:composeletters}. This proves both inclusions.
Thus
\[
              g^{-1}(x_i)/x_i=g^{-1}(g(x_i)/x_i)^{-1}
\]
is a unit of \(E\). The same holds for any pushed
monomial \(y\), using integer powers of units and the
unit coefficient.

\paragraph{The list.}
Write \(y_2\) for the boundary tuple of \(R_2\).
For the finite list
\[
           H_f=(QG_2,QH_0,w,x,Qy_2)
\]
apply Lemma~\ref{gl:inversedens} to \(g^{-1}(H_f)\)
and the multipliers \(g^{-1}(y)/y\) for \(y\) in
\(x,Qy_2\). Add tests for the denominators representing
\(QG_1,w\) over \(Q(\kappa[H_0])\).
These put \(\vartheta(B_1),w\) in \(R'\).
Since the centred extension \(P_{20}\) of \(P_0\) agrees
with \(\vartheta\) on \(R_2\), unit denominators of \(B_1\)
stay units and \(\vartheta(R_1)\subset R'\).
All tests have now been chosen.

\paragraph{Two evaluations.}
For \(D'=\Theta_tP_0\) take \(P=P_0\). Otherwise take
lifts \(L_0,L_1\) of this centre and \(D'\) in one chart
ball. Both are centred. Thus \(L_0(a)=a,\ L_0(w)=w\),
\(L_1(u)\ne0\), and \(|L_1(u)-u|<r\) by the monomial
expression. On \(B\) define \(\sigma_1\) by \(L_1\) on
\(R[a]\) and \(v\mapsto tL_1(u)\). Both evaluations
are admissible since small polynomials have only small
coefficients by the joint Gauss property. The uniform
bound for \(L_1-L_0\) and the bound
\(r^{-1}|L_1(u)-u|<1\) give a common \(\eta<1\)
on all of \(B\) by polynomial telescoping.
Lemma~\ref{gl:adiclipschitz} gives the same bound after
the localization of Lemma~\ref{gl:inversedens}, with its
identity property since \(B\) has the joint ring and
field basis in the thick extension of
Proposition~\ref{gl:controls}.

On \(\mathcal D=Q(\kappa)[H_f,Q(R_1)]\) represent \(g^{-1}\)
by the chosen list and \((**)\) for the negative sign.
Let \(\Gamma_0,\Gamma_1\) be its evaluations at the two
extended points. They differ by at most \(\eta\) on
\(\mathcal D\). By Lemma~\ref{gl:shiftidentify} both
underlying points extend to the second chart and are
in \(L_6\). The inverse formula there and the inverse
law at \(P_0\) give
\[
       \Gamma_0(Qf)=\vartheta(f),\qquad
       \Gamma_1(Qf)=(\Psi_tD')(f)\qquad(f\in R_1).
\]
They also send \(w\) to \(w,w(D')\), respectively.
The subring \(Q(B_1[u,b])\) has fraction field \(Q(F)\),
and \(\vartheta Q^{-1}\) is injective. Clearing any
denominator in this subring consequently gives
\(\Gamma_0=\vartheta Q^{-1}\) on all of \(\mathcal D\).

For each \(y\) in \(x,Qy_2\), the two evaluations on
the localization already have strict relative error
on \(y\), by its monomial expression. The presented
inverse multiplier has invertible residue, so applying
the product estimate of the paragraph following
Proposition~\ref{gl:represent} gives
\[
                 |\Gamma_1(y)-\Gamma_0(y)|<|\Gamma_0(y)|.
\]
Both boundary lists are needed in this inequality.

\paragraph{Two extensions.}
Transport \(\Gamma_1\) on \(Q(\kappa[H_0])\) by
\(\vartheta Q^{-1}\). It is within \(\eta\) of inclusion
on the transported ring, hence extends with this bound
to \(R'\) by unit denominators. The extension agrees with
\(\Gamma_1(h)\) on every \(\vartheta Q^{-1}h\in R'\)
with \(h\in\mathcal D\), by pulling a fraction back and
cancelling. In particular the estimate for \(x\) gives
the strict relative bound on \(x'\).
Lemma~\ref{gl:adicvalue} extends this point to \(S\) and
Lemma~\ref{gl:adiclipschitz} retains \(\eta\) there.
Call the resulting point \(\pi\). We have
\[
        \pi(\vartheta f)=\Gamma_1(Qf)\quad(f\in R_1),
                   \qquad \pi(w)=w(D').
\]
Thus \(P=\Psi_tD'\) is lifted from \(\pi\), since the
inverse fixes \(a\) and \(|L_1(a)-a|\le\eta\).

Finally \(\Gamma_1 Q\) on \(B_2\) is within \(\eta\)
of \(P_{20}\), so it extends to \(R_2\) with the same
bound. By fraction cancellation its values on \(y_2\)
are those of \(\Gamma_1\) on \(Qy_2\), hence have the
required norms. Adjoin \(a\mapsto L_1(a)\) and compare
with \(P_{20}\) on polynomials and then on the unit
denominators. This gives a centred extension on \(A_2\)
agreeing with \(P\) on \(R_1\) and \(a\), hence on
\(A_1\). The inverse law at \(D'\in L_6\) gives
\(\Theta_tP=D'\), including the unchanged tuple.
\end{proof}
\subsection{Returning from a shifted ball}

In the notation of Proposition~\ref{fr:actball} we now have
\(d=t\). Use the two point conditions just before
Lemma~\ref{gl:originalball}, including the entire intersection
with the sharp ring \(S\).

\begin{corollary}\ResultNode{Corollary}\label{eq:pointreturn}
For these data a single finite list of norm tests suffices
for the level and both image assertions of
Proposition~\ref{fr:actball}. In particular
\(\mathcal U=\mathcal D(I)\).
\end{corollary}
\begin{proof}
Take the union of the tests in \ref{gl:eventual},
\ref{gl:originalball}, \ref{gl:thetaball},
\ref{gl:speccommute}, \ref{gl:shiftforward},
\ref{gl:actualinverse} and \ref{gl:shiftsurj}, and of
Lemma~\ref{fr:actcontrol}, before varying the specialization
or \(c\). We have \(\vartheta R_1\subset\vartheta R_2\subset S\)
by \ref{gl:eventual}. For \(Q\in\mathcal U\) represented by
\(\pi\), \ref{gl:originalball} gives a centred extension to
\(A_2\) agreeing with \(\pi\) on \(R_2\) and the exact tuple
norms. This puts \(Q\) in \(L_6\) by restriction and gives
\(|\lambda(Q)|\le1/r<\rho\). By \ref{gl:thetaball},
\(P=F(Q)\) also restricts from a centred point of \(A_2\),
so belongs to \(L_6\) since the tuple is unchanged. By
\ref{gl:speccommute} it is lifted from \(\pi\).
In particular \(P_0=F(I)\) is lifted from inclusion and
fixes \(a\) exactly by the move law on \(L_1\).
Now \ref{gl:shiftforward} gives \(\Theta_d P\in B(\Theta_d P_0)\).

Conversely \ref{gl:shiftsurj} presents any point of this
last ball as \(\Theta_d P\) with \(P\) lifted and restricting
from a centred second-chart point. By \ref{gl:actualinverse}
we have \(Q=\Psi_{\lambda(P)}P\in\mathcal U\). Use
\ref{gl:originalball} for any witness for this membership.
The tuple of \(Q\) has the exact norms, hence so does
that of \(P\) by tuple invariance even for the total point
maps. Thus \(P\in L_6\subset L_2\) and
\(\lambda(Q)=\lambda(P)\) is defined with nonzero denominator
and allowed norm. The inverse law now gives \(F(Q)=P\).
\end{proof}

\subsection{Field points from logarithmic coordinates}

For the use of small balls in a density argument we need a
bound for every rational function at once. Use the charts of
\S\ref{eq:lu} for \(K/k\), now with \(k\) perfect, in any
characteristic. Complete the coordinates to
\(z=(x,y,W)\) by lifts of a separating transcendence basis
of \(\kappa(R)\) over \(k\). Equivalently, require that
\(x,y\) generate the centre ideal, have the indicated lengths,
and the \(W\) have independent residues of cardinality \(s\),
with each residue of an element of \(R\) a simple zero of a
polynomial over \(k[\overline W]\). Indeed the residue field
is finitely generated, so this gives a finite separable
extension of \(k(\overline W)\), and the dimension formula
then gives regularity with the displayed parameters.

\begin{lemma}\ResultNode{Lemma}\label{eq:liftchart}
There is a monic irreducible polynomial \(G\in k[z][T]\)
with root \(\theta\) in \(R\), unit derivative there and
\(R\) the centre localization of \(k[z,\theta]\).
Given a bounded \(k\)-point \(P:R\to F\) in an algebraically
closed valued field, every change of the tuple \(Pz\) of
norm \(\delta<1\) gives a unique point pointwise within
distance \(<1\) of \(P\). Its change on \(R\) is bounded
by \(\delta\).
\end{lemma}
\begin{proof}
A polynomial relation would give a nonzero relation in
\(\kappa(R)[X,Y]=\operatorname{gr}_{\mathfrak m}R\)
from the terms of least total \(x,y\)-degree. Thus the
local map from \(A=k[z]_{(x,y)}\) is dominant. It is
essentially unramified by the residue and maximal ideal
conditions, hence essentially \'etale by normality of \(A\)
\cite[Lemma 37.37.1]{Stacks}. Use the standard presentation
\cite[Theorem 41.12.1]{Stacks}. The monic minimal factor
\(h\) for its generator belongs to \(A[T]\) by normality,
and still has unit derivative by the product rule.
Multiply the generator by a common denominator \(b\) outside
\((x,y)\), taking \(G(T)=b^{\deg h}h(T/b)\).
This keeps the localization and the unit derivative.

After changing \(Pz\), factor the new monic polynomial in
\(F\). Its roots are integral, exactly one reduces to
\(\overline{P\theta}\), and its distance from \(P\theta\)
is the norm of the new polynomial there, at most \(\delta\).
Polynomial evaluation on the unit ball and inversion of
units are \(1\)-Lipschitz. This proves the assertion on the
whole localization, with no completeness assumption.
\end{proof}

For a chart \(C\) write \(n_i=x_i\) on branches, \(n_i=1\)
elsewhere, and \(\partial_i^C\) for the derivations dual to
\(dz_i/n_i\). These are unique even with values allowed in
an overfield, by separability. Differentiating \(G\) shows
that they preserve \(R_C\), and the product rule gives
\(\partial_i^C(f)/f\in R_C\) for every Laurent monomial
times a unit. Write \(C\le D\) if \(R_C\subset R_D\),
each old branch becomes monomial and every element of \(R_D\)
has a denominator in \(R_C\) monomial on \(D\), with
numerator in \(R_C\). Put
\[
 j(C,D)=\left|\det\left(
       \partial_j^D(z_i^C)/n_i^C\right)\right|,\qquad
 \epsilon(C)=\inf_{D\ge C}j(C,D).
\]

\begin{lemma}\ResultNode{Lemma}\label{eq:epsilon}
Under local monomialization with adaptation as in
Lemma~\ref{eq:adapt}, for \(D\ge C\) one has
\[
 \epsilon(C)=j(C,D)\epsilon(D)\le\epsilon(D)\le1.
\]
If \(\epsilon\) is positive anywhere, it is positive everywhere
and gets arbitrarily close to one above each chart.
\end{lemma}
\begin{proof}
These are absolute determinants of changes of basis,
independent of order, positive and multiplicative. Under
domination all entries are integral by logarithmic
differentiation. Common refinements exist by the argument
before Theorem~\ref{fr:actextend}, with any additional finite
prescriptions for adaptation. Thus one can take the infimum
over charts above \(D\), giving equality even at zero.
Compare any two charts on a common refinement, then take
\(j(C,D)\) arbitrarily close to the positive infimum.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{eq:jacpoint}
Assume the same local monomialization. Let \(P:K\hookrightarrow F\)
be an isometric \(k\)-embedding, with \(F\) as in
Lemma~\ref{eq:liftchart}. If a \(k\)-algebra map
\(Q:R_C\to F\) is pointwise within distance \(<1\) of
\(P\) and
\[
 |Q(z_i)-P(z_i)|\le\delta |n_i|,\qquad
 0\le\delta<\epsilon(C)^2 ,
\]
it extends to a field point with
\(
 \epsilon(C)|Q(f)-P(f)|\le\delta |f|
\)
for every \(f\in K\).
\end{proposition}
\begin{proof}
First, an integral square polynomial system \(E\) with
\(|E(0)|\le\delta<j^2\), \(j=|h|\), \(h=\det A\),
\(A=E'(0)\), has a zero of norm at most \(\delta/j\).
Indeed \(h^{-2}\operatorname{adj}(A)E(hU)\) is integral,
with linear part \(U\) and constant of norm at most
\(\delta/j^2<1\). It has a zero of norm below one by
henselianity and the \'etale lifting criterion
\cite[Lemma 10.153.3(8)]{Stacks}. Henselianity follows by
factoring monic polynomials as above. The linear term
dominates the higher terms there, giving the claimed bound
after rescaling.

Fix \(D\ge C\). Perturb \(Pz^D\) by \(P(n_i^D)t_i\)
and \(P\theta_D\) additively by one further variable.
Use the resulting \(G_D\) divided by its original \(T\)-derivative
as last equation. Write \(p(t),q(t)\) for polynomial
evaluations at this tuple. For a nonbranch \(z_i^C=p/q\)
with unit denominator, take
\((p(t)-Q(z_i^C)q(t))/q(0)\). For a branch
\(z_i^C=(p/q)(x^D)^{a-b}\), \(p,q\) units and \(a,b\ge0\),
take
\[
 \frac{p(t)}{p(0)}(1+t_x)^a
 -\frac{Q(z_i^C)}{P(z_i^C)}
       \frac{q(t)}{q(0)}(1+t_x)^b .
\]
All coefficients are integral, all constants bounded by
\(\delta\). With \(P\) in place of \(Q\), elimination by
the last row, whose final entry is one, differentiates
through the implicit root. The remaining matrix is exactly
the image under \(P\) of the logarithmic change of basis.
Changing back alters entries by at most \(\delta<j(C,D)^2\),
so the determinant retains norm \(j(C,D)\). The zero just
constructed gives a point on \(R_D\), because all unit
denominators stay units. Its absolute error is bounded by
\(\delta/j(C,D)\) on the ring and its relative error by the
same number on monomials there, by the unit and branch
bounds. Its restriction equals \(Q\) by Lemma~\ref{eq:liftchart}.

Apply this argument separately for each nonzero member of
\(R_C\), prescribing it as a monomial on \(D\). The resulting
relative error is uniformly at most \(\delta/\epsilon(C)<1\).
This excludes a kernel and gives the same estimate on
quotients.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{gl:densegap}
Suppose \(K/k\) with \(k\) perfect has local monomialization,
positive corank and \(\epsilon(C)>0\) on some chart.
Then its value group is dense in \(\mathbb R_{>0}\).
\end{corollary}
\begin{proof}
A gap \((a,b)\) with \(0\le a<b\le1\) would make
every value \(q<1\) at most \(a/b\). Indeed take the first
power \(q^n<b\), so \(qb\le q^n\le a\).
Take \(D\) with \(\epsilon(D)^2>a/b\) by
Lemma~\ref{eq:epsilon}. There is an ordinary small parameter
\(y_j\), since the number of these parameters is the
transcendence degree less the rational rank and the residue
transcendence degree. In particular \(0<|y_j|\le a/b\).
Apply Lemma~\ref{eq:liftchart} to inclusion in a valued
algebraic closure, changing just \(y_j\) to zero. The
normalizer here is one, so Proposition~\ref{eq:jacpoint}
with \(\delta=|y_j|\) extends this map to the field.
This is impossible since it kills a nonzero parameter.
Inversion gives density also above one.
\end{proof}

\subsection{Product centres and simple roots}

We spell out the two changes of field needed to obtain
simultaneous henselian functions on high charts.
Write \(A_w\) for localization of a bounded algebra at
the centre, and use the domination of Lemma~\ref{eq:epsilon}.
For local monomialization it suffices to treat a single
bounded affine model \(B\) with arbitrary finite adaptation
requests. Indeed add generators of a desired model \(A\)
and denominators in \(A\) for the generators of \(B\)
to the request, omitting zeros. Then \(A\) lies in the
chart and each fraction over \(B\) with monomial denominator
can be cleared into \(A\) by a product of the chosen
monomial denominators.

\begin{lemma}\ResultNode{Lemma}\label{eq:prodcentre}
Local monomialization passes from \(K\) to \(F=K(a)\) for
any unit Gauss tuple \(a\). The rings \(P_C=(R_C[a])_w\),
with the original branches and original indexing by charts
of \(K\), meet the hypotheses of Theorem~\ref{fr:actextend}
on the system of rings. They suffice even for adaptation.
\end{lemma}
\begin{proof}
The norm of a polynomial is that of a largest coefficient.
Dividing by this coefficient leaves a polynomial with
nonzero reduction, since the residues are independent over
the full valuation residue field. Thus the value group stays
fixed, and adjoining \(\bar a\) to the full residue field
and to \(\kappa(R_C)\) gives respectively the full residue
field of \(F\) and the residue field of \(P_C\). The centre
ideal extends since a polynomial is small precisely when all
coefficients are small. Hence \(P_C\) is a regular chart with
parameters \(x,y\) and residue tuple \(W,a\). For
\(R_C=B_w\) we have \(P_C=(B[a])_w\) by clearing finitely
many unit denominators. Likewise monomial denominators over
any earlier ring persist after adjoining \(a\) and localizing.
Clear the coefficients of both polynomials, observing that
the evaluated unit denominator times this common multiplier
is still monomial.

Write each prescribed rational function as a quotient of two
polynomials. Request, on a dominating chart of \(K\), the
bounded nonzero coefficients after the two normalizations,
and the ratio of the two chosen largest coefficients.
On the product chart both normalized polynomials are units,
so the adaptation of the ratio is precisely what is needed.
Apply the single-model argument with \(B[a]\).
\end{proof}

For any real-valued field \(F\) write \(F^{\rm h}\) for
the elements of an algebraically closed valued overfield
separable algebraic over \(F\) and approximable arbitrarily
closely by \(F\). For a bounded algebra \(A\subset F\) a
selected root over \(A\) is a root \(\theta\) of a monic
\(G\in A[T]\) with \(|G'(\theta)|=1\) and
\(|\theta-\theta_0|<1\) for some \(\theta_0\in A\).

\begin{lemma}\ResultNode{Lemma}\label{eq:unitden}
A finite bounded subset of \(F^{\rm h}\) lies in
\((F^\circ[\theta])_w\) for one selected root over
\(F^\circ\). For \(F=K(a)\) as in Lemma~\ref{eq:prodcentre},
above any initial chart one can take a chart \(C\) with
the same conclusion over \(P_D\) for every \(D\ge C\),
using the same root.
\end{lemma}
\begin{proof}
Use the valuative generator and localization results of
Kuhlmann and van den Dries in
\cite[Theorems 1.2--1.3, pp.~2--3 and 11--12]{eqKN}.
Here is the choice of generator in the present rank.
The field generated by the family has a primitive element
\(c\) still approximable, by continuity of field operations.
If \(c\notin F\), choose \(t\in F\) closer to \(c\) than
any other conjugate and \(t'\in F\) closer still. Then
\(\theta=(t-t')/(t-c)\) has residue one and all other
conjugates have norm below one. Thus it generates, its
minimal polynomial is integral and it is selected by
\(\theta_0=1\). Otherwise use \(\theta=1\).

For clarity, the localization proof works for any prescribed
integral separable generator with unit derivative of its
monic minimal polynomial \(G\). By
\cite[Lemma 2.4]{eqKN} multiplication by \(G'(\theta)\)
sends the integral closure of \(F^\circ\) into
\(F^\circ[\theta]\). Localization at the chosen valuation
gives the valuation ring of \(F(\theta)\), since that
derivative is a unit there. Thus just finitely many bounded
coefficients occur in numerator and denominator expressions,
the equation and the initial lift. Include them in one
product chart by Lemma~\ref{eq:prodcentre}. Unit denominators
remain units on every later chart. This argument also
captures an entire chart ring of \(F\) in such a product
ring by treating affine generators first.
\end{proof}

In particular the assertion concerns the local henselization
formed by a monic simple root as in the proof of
Corollary~\ref{fr:ordinary}. For \(k=\mathbf F_3\),
\(K=k(t)\), \(0<|t|<1\), and a single Gauss variable \(a\),
the root near zero of \(T^2-T-ta\) gives even
\(\theta/t=a/(\theta-1)\) over \(k[t,a]_{(t)}\).
Neither \(t^{-1}\) nor \(t^{1/3}\) can occur in these
henselizations, by boundedness and separability respectively.
The Gauss condition enters already in normalizing \(a-1\),
which for \(a=1+t\) would have small value.

\begin{proposition}\ResultNode{Proposition}\label{eq:rootchange}
Let \(\theta\) be selected over a bounded \(k\)-algebra
\(A\subset K\). Local monomialization ascends to \(K(\theta)\).
Conversely suppose the selecting equation is minimal over
\(K\), and a chart \(R'\) above, with branches \(x'_i\),
has monomial denominators over \(A[\theta]\) and satisfies
\(G(\theta_0)\in(\prod x'_i)R'\).
Then \(R=K\cap R'\) is a chart with monomial denominators
over \(A\), and \(R'=(R[\theta])_w\).
Branches match up to units. Monomiality and divisibility by
the full boundary product on \(K\) are reflected.
\end{proposition}
\begin{proof}
In ascent retain only the finite equation data in a bounded
affine model \(B\) of \(K\). On a chart \(R\) over \(B\)
the minimal factor still has coefficients in \(R\) by
normality and unit derivative by the product rule.
Localizing its free monic algebra gives a faithfully flat
local extension with maximal ideal extended and residue
unchanged, by the simple residue root. The Newton iterates
\(t_i\in R\) satisfy
\(
 t_i-\theta\in(\theta_0-\theta)^{2^i}(R[\theta])_w
\)
by Taylor expansion, with all derivative denominators units.
Thus \(K\) is dense upstairs and the full valuation invariants
also agree. This gives an upper chart with unchanged
coordinates and monomial denominators over \(B[\theta]\)
by clearing coefficients.

Write the finite requests as ratios of nonvanishing values
of polynomials \(P\) over \(B\). Fix one Newton iterate \(t\)
with \(|t-\theta|<|P(\theta)|\) for all of them. In choosing
\(R\), adapt all the ratios at \(t\) and include the bounded
\(G(t)/P(t)\). The divided difference of \(G\) at \(t,\theta\)
is a unit, so \(P(\theta)/P(t)\) is one plus a small member
of the upper ring. This proves adaptation and hence ascent
by the single-model argument.

For descent we use the Newton construction in the proof of
Lemma~\ref{eq:rootcentre}. There the small ground divisor
serves to make \(\delta^n/b\in\delta^mR'\) for every fixed
monomial \(b\) and \(m\), for large \(n\), where
\(\delta=G(\theta_0)\). Here each branch divides \(\delta\),
which proves the same assertion. If \(\delta=0\) then
\(\theta=\theta_0\) and descent is immediate. In the notation
of that construction, one can also take \(n\) large enough
that \(G(t_i)/b_j^2\) lies in \(R'\), since \(G(t_i)\in
\delta^nR'\) and \(b_j/Q_j(\theta)\) is a unit. This ratio
has a monomial denominator over \(A\), by clearing Newton
denominators and inverting the monomial \(b_j\).

No hypothesis \(\operatorname{Frac} A=K\) is necessary.
Indeed denominators force the upper field to be
\((\operatorname{Frac} A)(\theta)\), and minimality gives
degree \(\deg G\) both over \(\operatorname{Frac} A\) and
over \(K\), hence equality of the two lower fields.
The construction thus produces the finite lower algebra and
faithfully flat centre with the asserted intersection. Every
upper element is congruent modulo \(\delta^2R'\) to a lower
one by substituting the first Newton iterate in its localized
expression. Lift all \(x'_i,y',W'\) this way. Each branch
changes by a unit since \(\delta\in x'_iR'\) and is small.
All parameter classes are preserved modulo the square of
the maximal ideal, so generation descends by faithful flatness.
Products and Laurent monomials now compare by the branch units
and intersection. In particular each upper monomial has a
lower representative of the same norm up to an upper unit.
\end{proof}

Both root hypotheses have consequences already in one
variable. Adjoining \(t^{1/p}\) at \(t=0\) in characteristic
\(p\) replaces the original parameter by its \(p\)-th root.
For the degree condition take \(K=\mathbf F_3(\theta)\)
at \(\theta=1\), \(A=\mathbf F_3[\theta^2]\) and
\(G=T^2-\theta^2\), \(\theta_0=1\). The chart at \(\theta-1\)
has all the required divisibilities, yet denominators
over \(A\) would force its fraction field into
\(\mathbf F_3(\theta^2)\).
\sectionbreakifneeded
\section{Specializing the central word}\label{eq:specword}

The generic comparison in \S\ref{fr:genericsec} avoids choosing
constants for the slots of a word. Over a fixed perfect ground,
when the families are defined on ordinary henselizations,
one can obtain actual inverse actions with slots in a rational
function field. Two issues are that a specialization may have a
kernel and that a denominator allowed to depend on the flow
parameter would give an action on only part of the parameter
line.

\subsection{Evaluating an inverse pair}

Use the henselian functions of \S\ref{fr:act} on a pair
\((A,I)\) in any complete nonarchimedean field. A system
with finitely many such coefficients and a specified simple
residual solution again gives henselian functions. Combine
the systems for the coefficients with the new equations,
using the resulting block triangular Jacobian. The underlying
estimate for any integral polynomial is that moving all variables
and coefficients by at most \(r\le1\) changes its value by at
most \(r\) on the unit ball. For variable changes the error
after linearization is at most \(r^2\), since each remaining
term contains at least two increments. The adjugate bounds
the inverse of an integral matrix of unit determinant by one.
Every closed subring containing the input also contains the
values. Indeed the approximate inverse \(u\) of each Jacobian
determinant \(d\) gives \(d^{-1}=u\sum_{i\ge0}(1-ud)^i\)
inside the ring, so Newton iteration stays there. Consequently
contractive maps on this ring commute with the construction
by uniqueness. If two admissible inputs differ by at most
\(\eta<1\) on all of \(A\), then the root at one input is a
solution up to error \(\eta\) at the other and has the correct
reduction. The roots and outputs therefore differ by at most
\(\eta\), since the integral linear part with unit determinant
is isometric and all higher differences have norm at most the
square of the displacement.
For systems over \(O[T]\) modulo \(\mathfrak m_O O[T]\),
with \(O\) a valuation ring, approximate roots can already
be chosen in \(O[T]\) to arbitrary Gauss accuracy by the
polynomial iteration in Proposition~\ref{fr:actscale}.
The initial determinant reduction remains fixed. For a
trivial valuation the prescribed root is exact to start with.

Let \(O=K^\circ\). A henselian point letter on \(K\) means
a map \((P,s)\mapsto\ell(P,s)\) of field points over \(k\)
such that at an isometric \(P\) and a bounded tuple \(s\),
for each \(f\ne0\) the multiplier
\[
             \ell(P,s)(f)/P(f)
\]
is a henselian function on \((O[T],\mathfrak m_O O[T])\)
with constant nonzero residue. The maps may be defined
arbitrarily off these inputs. Call a letter strict if it
preserves leading terms on the stated inputs. Nearness means
that the relative distance is bounded by some \(\eta<1\)
on all nonzero field elements.

\begin{lemma}\ResultNode{Lemma}\label{eq:pointletters}
These letters preserve norms and are equivariant for ambient
isometries. A common bound \(\eta<1\) on relative changes of
the point and absolute changes of parameters bounds the
relative change of the result. A letter following a strict
one again has a henselian presentation, allowing arbitrary
coordinate selections. Products of strict inverse pairs in
opposite orders are strict inverse pairs.
\end{lemma}
\begin{proof}
The estimates follow from the preceding root estimate and
the polynomial difference formula on \(O[T]\). Suppose an
isometric point exists, since otherwise the presentation
requirement is vacuous. The multiplier of a strict letter
has residue one, by testing at this point and zero parameters.
Thus the transported value of each \(a\in O\) is represented
by a function with residue \(\bar a\). Substitute these
functions separately for the finitely many coefficients
in the next system, including the residual solution and
inverse determinant witness. The residue data are unchanged
after the coordinate selection. At isometric points this
system computes exactly the second multiplier by uniqueness.
Multiply by the first multiplier. The argument needs no
coefficient homomorphism at other inputs. For strict letters
both factors reduce to one. Cancel adjacent inverse pairs
at the same parameters using norm preservation at each step,
with the identity for the empty product.
\end{proof}

Let \(P_0:K\to F\) be isometric, \(F\) complete, and \(c_0\)
a finite unit Gauss tuple over \(P_0(K)\). Fix a polynomial
\(U\in O[X]\) of Gauss norm one and put
\[
 C=\overline{P_0(K)[c_0,U(P_0,c_0)^{-1}]}\subset F .
\]
For isometric \(Q\) and bounded \(c\) require
\(|U(Q,c)|=1\). Then evaluation at \(Q,c\) extends uniquely
to a contraction \(E_{Q,c}:C\to F\). Indeed a fraction with
denominator a power of \(U\) has norm the Gauss norm of its
numerator. For two pairs whose relative coefficient and
absolute tuple differences are bounded by \(\eta\ge0\), the
difference on \(z\in C\) is bounded by \(\eta|z|\).
This follows on fractions by the product and unit inverse
rules and then by density.

\begin{lemma}\ResultNode{Lemma}\label{eq:endpoints}
Let \(W:K\to F\) agree with \(P_0\) in leading terms,
with each field element a fraction of elements whose images
under \(W\) belong to \(C\). Then
\[
             T_W(Q,c)=E_{Q,c} W
\]
is defined, agrees in leading terms with \(Q\), and obeys
the preceding uniform estimate and ambient covariance.
The input \(T_W(Q,c),c\) is again allowed. Inverse endpoint
identities at \(P_0,c_0\) for a pair \(W,W'\) give inverse
transports at every allowed input.
\end{lemma}
\begin{proof}
If \(W(b)\in C\) is nonzero, then \(W(b)/P_0(b)\) is
within distance \(<1\) of one and so invertible in \(C\).
Thus \(W(K)\subset C\). Applying the contraction to
\(W(f)-P_0(f)\) proves the leading-term assertion, hence
also the denominator test. The map \(E_{W,c_0}\) preserves
\(C\), by the same geometric inversion applied to
\(U(W,c_0)/U(P_0,c_0)\). Now
\[
 E_{T_W(Q,c),c}=E_{Q,c} E_{W,c_0}
\]
on the generators and hence throughout \(C\). This proves
the inverse claim. Covariance follows by the same density
argument.
\end{proof}

One way to verify the endpoint identities works in every
spherically complete algebraically closed \(F\). On
\(P_0(K)(c_0)\) the substitution \(P_0\mapsto W\) fixing
\(c_0\) is strict on leading terms. Indeed for each nonzero
polynomial the change of each term has norm strictly below
the original Gauss maximum. Pass to quotients and use
Proposition~\ref{fr:lead} to extend to a strict automorphism
\(\gamma\) of \(F\). If \(W'=\gamma^{-1}P_0\) meets the
same fraction condition then the two endpoint evaluations
on \(C\) are the restrictions of \(\gamma^{\pm1}\),
by continuity. The next argument arranges that condition.

\subsection{One denominator independent of the flow}

Use the fixed-ground Hahn setting of
\cite[Def.~12.4(1),(2),(5)]{V}, as in \S\ref{fr:hahn}, with
\(\operatorname{trdeg}_k\kappa\) infinite and \(K/k\)
finitely generated, nontrivially valued. Take the moves of
Lemma~\ref{fr:moves} defined by isometries of \(K(a)^{\rm h}\)
fixing the unit Gauss tuple \(a\). Equivalently for these
moves use ambient isometries fixing \(a\) and preserving this
field. The lift at a legal tuple agrees on the dense rational
field by Lemma~\ref{fr:lifts}, and the matching ambient
isometry exists by Proposition~\ref{gl:liftres} and extension
of the residue isomorphism. For the distinguished additive
move assume the two signs are represented on points by strict
inverse henselian letters in one coordinate. Require addition up to uniform nearness,
non-nearness of the positive move to the inclusion at the
reference Gauss parameter, and the group laws of
Lemma~\ref{fr:moves} for the families. In fact, given exact
inverses, strictness for the forward letter suffices for both. Apply the forward letter to the inverse image.

These data supply the additive family used in
Theorem~\ref{fr:word}. For \(s\in\kappa\) act on a class by
the distinguished letter at any bounded lift of \(s\).
Lemma~\ref{eq:pointletters} gives independence both of the
lift and of the representative, inverse permutations and
covariance under the residue action. The permutations preserve
leading-term fibres, and addition gives the identity at zero
by cancellation. Taking the lift from a legal tuple gives
the actual move by the prescribed agreement. Non-nearness
at the reference tuple therefore gives nontriviality on
classes. The conjugate and word arguments of
Lemma~\ref{fr:conjugates} and Theorem~\ref{fr:word} use
exactly these properties of the distinguished action.
The endpoint construction itself needs only a legal balanced
expression returning to its starting leading-term fibre, with
the indicated realizations of both signs. It works for any
isometric family on a field \(E\supset K(a)\) given with
such realizations, provided every bounded element of \(E\)
admits a selected-root expression as in Lemma~\ref{eq:unitden}.

\begin{proposition}\ResultNode{Proposition}\label{eq:oneU}
Write \(X\) for the ordinary slots, \(T\) for the flow
coordinate. At a reference embedding \(P_0\) take constant
parameters \(\alpha_0,t_0\) jointly generic over its residue
field \(L\). There are inverse endpoints \(W,W'\) as in
Lemma~\ref{eq:endpoints}, the first realizing the word, and
one \(U\in O[X]\) of Gauss norm one, such that on a common
finite bounded field-generating set the values of both are
henselian over
\[
               (O[X,T,Z],(\mathfrak m_O,ZU-1))
\]
at the reference point with \(Z=U(P_0,\alpha_0)^{-1}\).
Every \(f\) multiplied by a scalar depending only on index
and slot under each ordinary move and fixed by the
distinguished move is fixed by both transports.
\end{proposition}
\begin{proof}
Allow \(U\) to vary and write \(V\) for the set of resulting
henselian values. Reduction at the reference point has kernel
exactly the displayed ideal because it embeds the quotient
\(L[X,T,1/\bar U]\) into \(\kappa\). Finitely many presentations
can be put over the product denominator, replacing each old
\(Z\) by the new one times the complementary product.
Consequently \(V\) is a ring. A simple system with coefficients,
initial point and inverse determinant witness in \(V\), whose
tests hold after evaluation, again gives values in \(V\).
Indeed over one common denominator the residue tests hold
in the abstract quotient by the injection just proved, so
one can combine the systems. This includes systems over an
arbitrary admissible coefficient pair with image in \(V\).

Let \(V_0\subset V\) consist of elements with residue in
\(L(\alpha_0)\). Units of norm one in the ambient valuation
ring belonging to \(V_0\) have inverse in \(V_0\). Write the
inverse residue as a rational function of \(\alpha_0\),
enlarge \(U\) by a lift of its denominator and apply the
simple equation for inversion. Thus simple roots with given
initial lift over \(V_0\) stay there, because the inverse
derivative at the initial lift is available. This distinction
keeps \(T\) out of the denominator.

The arguments for \(V,V_0\) require only the specified
generic tuple, even for an infinitely generated \(K\).
At every step the current point \(Q\) sends \(O\) into
\(V_0\). For an ordinary step the prescribed Gauss block is
in \(\alpha_0\). Each bounded rational value in this block
is a quotient over \(O\) by a norm-one denominator, by
dividing through by a largest denominator coefficient.
The selected-root presentation over that rational field then
gives the assertion for either sign. The distinguished
letter preserves the condition \(Q(O)\subset V\) by
implicit substitution of coefficients into its multipliers,
and retains its residue image by strictness. One can complete
\(t_0\) to a full tuple generic over \(L(\alpha_0)\), legal
at every such step. This proves the induction starting
from \(P_0\).

At the end \(W\) preserves leading terms relative to \(P_0\).
Take \(\gamma\) as after Lemma~\ref{eq:endpoints}, fixing
the entire generic tuple. Reverse the chain,
inverting each letter, and apply \(\gamma^{-1}\) to it.
Indeed for an ordinary realization \(j\Phi|_K\), the extension
\(j\Phi\) realizes its reverse using \(\Phi^{-1}\). The
parameters are fixed by \(\gamma\), so the same induction
gives \(W'=\gamma^{-1}P_0\) with \(W'(O)\subset V_0\).
Choose bounded generators, taking inverses if necessary, and
one product denominator for both finite lists. Their values
are in \(C\) by closed-ring evaluation. Lemma~\ref{eq:endpoints} now gives the inverse
identities. Finally the scalar factors cancel exactly with
their reciprocals by the multiplicity condition of
Theorem~\ref{fr:word}, for each index and slot separately.
The resulting equality passes through every \(E_{Q,c}\).
\end{proof}

\subsection{Specialization of a word with relations}

For a leading-term fibre of \(y=[P]\) put \(L=L_y\) and
\(u_y(X)=\overline{P(U)}(X)\). It is nonzero and independent
of the representative and of the class within this fibre.
The transports of Proposition~\ref{eq:oneU} define maps on
classes for \(u_y(\alpha)\ne0\) by using arbitrary bounded
lifts of \((\alpha,s)\in\kappa^{q+1}\), where \(q\) is the
number of ordinary coordinates. The uniform bound in
Lemma~\ref{eq:endpoints} gives independence of the lifts
and of the representative. These maps are covariant under
ambient isometries, since such isometries also carry the
denominator condition to its transform by residue. In
particular they commute with the subgroup \(N\) fixing
leading terms.

\begin{lemma}\ResultNode{Lemma}\label{eq:relmove}
For two finite words of transports as above, allow the
parameters to be integral polynomial expressions in a finite
tuple \(z\) of constants. An equality of the two outputs
at \(y\) persists when \(z\) is specialized to \(z'\)
preserving all polynomial relations over \(L\), provided
the reduced denominators are nonzero at both tuples.
Here equality means equality of point classes. Only finite
transcendence degree of \(K/k\) is needed given the transports,
covariance and the stabilizer action of \S\ref{gl:actual}.
\end{lemma}
\begin{proof}
For a subring \(R\subset\kappa\) the Hahn series with
coefficients in \(R\) form a closed ring and any map
\(R\to\kappa\) gives a coefficientwise contraction \(\Phi\).
Indeed at each exponent the product is a finite sum and
norm limits stabilize the individual coefficients. A nonzero
series with invertible leading coefficient in \(R\) has
inverse in this ring by removing the initial monomial and
using geometric inversion. Its norm is preserved by \(\Phi\).

Suppose \(Q(K),c,U(Q,c)^{-1}\) have coefficients in \(R\).
Then so does the whole image of \(E_{Q,c}\) by closedness,
and
\[
                \Phi E_{Q,c}= E_{\Phi Q,\Phi c}
\]
by agreement on fractions. The right pair is allowed since
leading coefficients for \(Q(K)^\times\) have inverses by
evaluating reciprocals, and the denominator has the same
property. In particular we apply \(\Phi\) only after evaluation,
leaving the reference \(W\) unchanged. If \(R\) contains
the initial coefficients, the parameters and the inverses
of all reduced denominators, induction applies this argument
to every letter. Each output has the same leading coefficients
as its input, and the leading coefficients of subsequent
denominators are exactly their specified reductions.
Thus specialization fixing the initial coefficients sends
the entire word to the specialized word and retains any
uniform bound on the difference of two outputs.

By the normalization in Corollary~\ref{gl:resbound} we may
first move \(P\) by a strict automorphism so that its
coefficients lie in a field \(L_0\supset L\) of finite
transcendence degree over \(k\). Covariance transports the
equality and later transports it back with the same parameter
residues, which suffice on classes.
In \(L_0[X]\) take the prime of \(z'\). By flat going down
from \(L[X]\), since scalar extension is free,
there is a prime inside it contracting to the
prime of \(z\) over \(L\) \cite[Lemma 10.39.19]{Stacks}.
Realize the smaller prime by a tuple \(z_1\) in \(\kappa\)
using infinite transcendence degree over \(L_0\).
It is conjugate to \(z\) over \(L\). Indeed an isomorphism
over \(L\) between the two generated subfields extends by
matching complementary transcendence bases and passing to
algebraic closures. This argument gives conjugacy for any
two embeddings of an \(L\)-domain of finite transcendence
degree in an algebraically closed field, by taking fractions.
The complementary ranks agree also in finite ambient rank
by subtraction. Lift the conjugating automorphism by
\S\ref{gl:actual} to the stabilizer of \([P]\). By covariance
the equality holds at \(z_1\). Now evaluation \(z_1\mapsto z'\)
defines a map on \(L_0[z_1]\) by the prime inclusion and
extends after adjoining the inverses of the reduced
denominators. The coefficient argument applies with this
ring, proving the assertion.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{eq:eqword}
For any balanced shape legal, fibre-preserving and additive
in \(s\) at generic ordinary slots, in particular that of
Theorem~\ref{fr:word}, the corresponding transports
give permutations \(h_y(\alpha,s)\) of the fibre on
\(u_y(\alpha)\ne0\). They are additive in \(s\), have finite
support in the sense of Corollary~\ref{gl:resbound}, and for
generic \(\alpha\) agree with the given word at every \(s\).
Every identity between finite signed products persists under
the specializations of Lemma~\ref{eq:relmove}.
\end{theorem}
\begin{proof}
Jointly generic parameters agree with the original action
by ambient transitivity and the residue action of the class
stabilizer, matching the generic tuple in
Proposition~\ref{eq:oneU}. Specialize the generic equality
at \(\alpha,s,t\) comparing the composition with the single
value at \(\alpha,s+t\). Invertibility follows already from
the inverse transport. Hence the value at zero is identity
and negative parameters give inverses. At generic \(\alpha\)
write an arbitrary scalar as a sum of two separately generic
ones over \(L(\alpha)\), proving agreement for all scalars.
The permutation is the same on the whole fibre by its defining
formula. Covariance gives support on the entries of
\(\alpha,s\) and commutation with \(N\). Use negative scalars
for negative powers and apply Lemma~\ref{eq:relmove} at
every point. One may assign identity off the open.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{eq:specialletters}
Suppose \(\omega\) has the scalar transformation and fixation
properties of Proposition~\ref{eq:oneU}. For
\(b\in k(\omega)^q\cap O^q\) with \(|U(b)|=1\),
the specializations
\[
        (P,t)\longmapsto T_W(P,(Pb,t)),\quad
        (P,t)\longmapsto T_{W'}(P,(Pb,t))
\]
give strict inverse henselian point letters inducing the
permutation at \(\overline{Pb},\bar t\) and its inverse.
\end{corollary}
\begin{proof}
The test \(|U(b)|=1\) is exactly nonvanishing of the reduced
denominator at \(\overline{Pb}\) for every isometric \(P\).
Substitute \(X=b\), \(Z=U(b)^{-1}\) in the presentations
of the finite generating set. The resulting functions on
\(O[T]\) compute the transported values by closed-ring
evaluation. So do sums and products for the algebra generated
by the set over \(k\). For a nonzero \(f\) in this algebra
the difference from \(P(f)\) has norm \(<|f|\) even at the
reference point with just the last Gauss coordinate, by
Lemma~\ref{eq:endpoints}. Apply Proposition~\ref{fr:actscale}
with \(\nu=1,\ R=O,\ \varpi=f\). This gives the multiplier
as one plus a henselian function of residue zero. The argument
uses only the fixed substitution \(b\), so requires no
invariance of \(b\) for the individual multiplier assertion.
Pass to fractions by unit inversion. This proves the single
letter assertion for arbitrary \(b\in O^q\) passing the
test and any endpoint of Lemma~\ref{eq:endpoints} with the
prescribed henselian generator values. The same finite
division system works in all complete target fields, since
the coefficient construction of Proposition~\ref{fr:actscale}
takes place over \(O\). Since both transports
fix \(\omega\) they also fix \(k(\omega)\). The tuple in
the second transport is therefore unchanged and the two
maps cancel exactly. Assign identity at other inputs.
\end{proof}

\subsection{A frame over the residue ground}

Work now in characteristic \(p>0\), with \(\kappa\)
algebraically closed of infinite transcendence degree over
\(L\). The algebraic part uses
only a group \(G\) with the bounded support calculus of
\S\ref{gl:fibregroup} over \(L\), with bound \(n\), and a
family \(h_\alpha(s)\) on a principal open \(U\subset\kappa^q\)
over \(L\). Assume covariance under
\(\operatorname{Aut}_L\kappa\), nontriviality and additivity
at generic \(\alpha\), commutation of the values for separately
generic arrays, and specialization of identities of signed
products on the open, as in Theorem~\ref{eq:eqword}.
Specialize additivity and commutation from independent
parameters to obtain both throughout the open. For each list
\(a\) on this open put \(T_a(z)=\prod h_{a_i}(z_i)\).
Its image is connected of dimension at most the length by
the generic-vector argument of Lemma~\ref{fr:length}.
Use \(\partial\) for the Frobenius degree above
Lemma~\ref{fr:vectors}. We call a field closed here if it is
algebraically closed in \(\kappa\), and rank is taken over \(L\).

\begin{theorem}[Additive cover]\ResultNode{Additive cover}\label{eq:addcover}
Suppose \(k_0\subset L\) is infinite. One can take a list
\(a\) of \(1\le e\le n\) slots in \(U\cap k_0^q\) such that
\(\Theta=T_a\) is equivariant over \(L\), has kernel with
coordinates algebraic over \(L\), and has image the subgroup
generated by the generic family values. Moreover let \(B\)
be closed of finite rank containing \(L\), \(\chi\ne0\)
an additive character of \(\kappa^e\) over \(B\),
\(\alpha\) generic over \(B\) and \(B'=\operatorname{acl}(B,\alpha)\).
For every \(s\notin B'\) and \(\Theta z=h_\alpha(s)\), additive
polynomials \(A,D\) over \(B'\), \(D\ne0\), satisfy
\[
 A(s)+D(\chi(z))\in B'
 \quad\Longrightarrow\quad
 A\ne0,\qquad \partial A=\partial D+\partial\chi .
\]
\end{theorem}
\begin{proof}
Take the maximal generic length of Lemma~\ref{fr:length}.
For two jointly generic lists \(b,c\) of this length use
\eqref{fr:polyline} and Lemma~\ref{fr:degree} to obtain
\[
 h_{b_i}(P_i(t))=T_c(Q_i(t)),\quad
 P_i\ne0,\quad \partial Q_i\le d_i=\partial P_i .
\]
All coefficients are in the perfect closure of \(L(b,c)\).
The rows of degree \(d_i\) coefficients of \(Q_i\) form an
invertible matrix by the identity case of Theorem~\ref{fr:graph}
and the observation after its proof. Those arguments for
generic arrays require only the support, covariance and
additive hypotheses above.

Specialize \(c\) over \(M=\operatorname{acl}(L,b)\), retaining
the finite list of coefficients, inverses of the leading
coefficients of the \(P_i\), the leading determinant and its
inverse, and inverses of the defining open polynomial at the
slots of \(c\). For some power \(r\) of \(p\) their \(r\)-th
powers belong to \(M[c,1/g]\) for one nonzero polynomial \(g\).
Choose \(a\) in \(k_0\) coordinatewise avoiding \(g=0\)
by infinitude. The ring of elements with \(r\)-th power in
this localization specializes by
\(x\mapsto (x^r|_{c=a})^{1/r}\), a homomorphism by unique
roots. The specialized rows keep their bounds and leading
determinant. To retain the identities, first evaluate the
original rows at a common parameter transcendental over the
fraction field of this ring. All polynomial relations on
the slots and evaluated entries are then identities in its
polynomial ring. Extend the specialization by sending this
parameter to any \(t\in\kappa\) and apply signed-product
specialization.

Each specialized \(P_i\) is onto. Thus the image of \(T_a\)
contains the image of \(T_b\), of dimension \(e\), and is equal
to it by Proposition~\ref{gl:generic}. The kernel argument
of Lemma~\ref{fr:length} applies over \(\operatorname{acl}(L)\)
since the slots are over \(L\). In particular the kernel
contains no nonzero polynomial line.

For \(h_\alpha(P(t))=\Theta(Q(t))\), \(P\ne0\), we claim
\[
                       \partial(\chi Q)=\partial\chi+\partial P .
\]
Indeed move the list \(b\) of the specialized identities
to a jointly generic list over \(B\) by an automorphism over
\(L\), moving the polynomials but keeping the test character
fixed. Some row attains this bound since the leading matrix
remains invertible after entrywise \(p^{\partial\chi}\)-th
powers. Transport this row over \(B\) to \(\alpha\). The
conclusion holds for all parametrizations by the common
right multiple argument of Lemma~\ref{fr:degree}.
In particular it holds for one over the perfect closure of
\(L(\alpha)\), by \eqref{fr:polyline}. Write \(P(t)=s\).
Then \(t\notin B'\), while \(z-Q(t)\) has coordinates in
\(B'\). The hypothesis forces the additive polynomial
\(A\circ P+D\circ\chi\circ Q\) to vanish identically,
since its value at \(t\) belongs to \(B'\).
Comparison of degrees proves the assertion.
\end{proof}

\begin{proposition}[Graph of two covers]\ResultNode{Graph of two covers}\label{eq:covergraph}
Let \(\Theta,\Theta'\) be any two equivariant additive maps
on \(\kappa^e\) having the image, kernel and degree properties
of Theorem~\ref{eq:addcover} for the same generic family.
Here the family need only be additive and equivariant on
generic slots. The target may be any group with an
\(\operatorname{Aut}_L\kappa\)-action by automorphisms.
The connected part of
\[
                S=\{(x,z):\Theta'(x)=\Theta(z)\}
\]
is cut out by \(e\) additive equations over \(L\) of one
common degree, with the right leading matrix identity and
left leading matrix invertible.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{fr:vectors} over \(L\), using only the
ambient infinite transcendence degree over that field.
In \(S\) every coordinate of \(x\) is algebraic over \(L(z)\).
Otherwise an automorphism over \(\operatorname{acl}(L,z)\)
could replace it by an independent element, whereas its
change must belong to an algebraic kernel coordinate.
Thus the connected part \(C\) has dimension at most \(e\).
For an additive relation \(\chi'(x)+\chi(z)\) on \(C\)
with coefficients in a finite-rank closed \(B\), its values
on \(S\) belong to \(B\) by the coset assertion of that lemma.

For \(\alpha\) generic over \(B\), let
\(B'=\operatorname{acl}(B,\alpha)\). For any \(s\), even
in \(B'\), and \(\Theta z=h_\alpha(s)\), there exist
\(A,D\) over \(B'\), \(D\ne0\), satisfying
\(A(s)+D(\chi(z))\in B'\). Indeed use \eqref{fr:polyline}
for \(h_\alpha,\Theta\) over \(B'\), writing the line as
\(P,Q\). If \(P(t)=s\) then \(z-Q(t)\) is algebraic
over \(L\) coordinatewise, so it suffices to kill the
composition with \(P,\ V=\chi Q\).
If \(V=0\) use \(A=0,D(T)=T\). Otherwise solve
\(A\circ P+D\circ V=0\) with outer degrees at most
\(\partial V,\partial P\) respectively. The coefficient
system is linear with one more unknown than equations,
and a nonzero solution has both entries nonzero.

Now choose \(s\notin B'\) and \(x,z\) above \(h_\alpha(s)\).
A relation with just one nonzero half violates the degree
test with \(A=0,D(T)=T\). For two nonzero halves apply
that test with the pair just constructed for \(\chi(z)\)
and with the same pair for \(-\chi'(x)\), since the
difference of the arguments lies in \(B'\). The two
degrees therefore agree.

This gives exactly the balanced degree condition used in
the final row construction of Theorem~\ref{fr:graph}, with
the same dimension bound and surjective projections of
\(S\). For the equivalent minimal-degree choice, minimize
the sum of row degrees among systems with independent
normalized left leading rows over the perfect closure of
\(L\). In expressing a normalized leading row of degree
\(d\) in this basis no higher-degree row has nonzero
coefficient, since replacing it would lower the sum.
Raise the used rows to degree \(d\) and the combining scalars
to \(p^d\). Subtraction drops both degrees, proving the
same generation assertion. As in that theorem, after
equalizing degrees no nonzero combination can cancel only
one top half. Normalize the right matrix and apply a common
Frobenius power for descent. The case \(e=0\) has empty
equations.
\end{proof}

\subsection{Global action and integral equations}

Return to the nonempty system of fibres of Theorem~\ref{fr:word}.
The next argument is also abstract. It requires a transitive
ambient action, \(N\) transitive on each fibre and trivial
on residues, and the stabilizer and residue-field properties
of \S\ref{gl:actual}. The moves must be covariant
\(N\)-equivariant fibre bijections with
\(L_{my}\subset L_y(b)\). Use the support bound and the
generic conclusions of Theorem~\ref{fr:word}, including
commutation with all vertical moves. Use a covariant extension
as in Theorem~\ref{eq:eqword} on principal opens constant on
fibres. Thus the maps are finitely supported \(N\)-equivariant
permutations there, agreeing with the word at generic slots
for all scalars. Signed-product identities specialize with
all polynomial relations over \(L_y\). Assume an infinite field \(k_0\) embedded in each \(L_y\)
covariantly and constantly on a fibre. Only the extension
for the shape furnished by Theorem~\ref{fr:word} is used.
Assuming instead an extension for each balanced legal shape
additive on generic slots and preserving the fibre there gives
the same conclusion with any additional property imposed on
the supplied extension, since that particular pair of open
and maps will be used unchanged.

\begin{theorem}\ResultNode{Theorem}\label{eq:globalwords}
One list of slots in the abstract \(k_0\) gives covers
\(\overline\Theta_y\) on all fibres. Acting by these
permutations defines a covariant additive action, moving
every point for some parameter and commuting with the
vertical moves. For every legal move \(m=M_i(b)\) the
equations of Proposition~\ref{eq:covergraph} over \(L_y(b)\)
cut out the connected part of the relation
\[
 \overline\Theta_{my}(x)m=m\overline\Theta_y(z)
\]
as maps on the whole starting fibre.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{eq:addcover} on one fibre, using
Corollary~\ref{gl:resbound} for the support bound. The action
of residue automorphisms over \(L_y\) on the supported group
is well defined since lifts differ by a stabilizer element
fixing every finite support. For another base point in the
same fibre, transport by \(N\). Covariance leaves the slots
unchanged, and the permutations commute with \(N\), giving
identical maps. Ambient transitivity now transports the
cover to every fibre, preserving the common list by covariance
of the embeddings of \(k_0\). All cover properties transport
by the residue automorphism and conjugation. More generally
an injective homomorphism intertwining the two maps and
their generating families after a field automorphism suffices,
since kernel equality and the character test pull back by
that automorphism. The action follows by fibre consistency.
Evaluation at each point is injective by \(N\)-transitivity,
so nontrivial image implies motion there. Vertical moves
commute with the generic generators by centrality in
Theorem~\ref{fr:word}, hence with the full image.

Enlarging the base field by finite rank leaves the generic
image unchanged for any equivariant cover, without a support
bound on the whole target. Indeed for \(v\)
generic over the enlargement, write its image as a word of
generic family values. Move the finite data of this word
over \(\operatorname{acl}(L_y,v)\) independently of the
enlargement by the free placement of \S\ref{gl:fibregroup}.
Since \(v\) is independent of it, each new slot is generic
over the enlargement, and equivariance fixes the result.
Every vector is a difference of two such \(v\). The kernel
and degree properties persist by restriction of the tests.
This last observation also applies to a cover without
equivariance if equality of the two images is given.

Put \(L_*=L_y(b)\supset L_{my}\). The conjugated map
\(m^{-1}\overline\Theta_{my}m\) is equivariant over \(L_*\)
by lifting automorphisms to the stabilizer of \(y\), hence
also of \(my\). Conjugation transports finite supports by
including \(b\) and the defining fields. Its image is the
source generic image by the preceding paragraph and both
directions of the matching assertion in Theorem~\ref{fr:word}.
Its kernel is unchanged.

To transport the degree test, take \(B\supset L_*\),
\(\alpha,s,B'\) as there, and match the source array
\(\alpha\) with a target array \(\gamma\) generic over \(B\)
for all scalars. By free placement over \(B'\) and covariance
we may take \(s\notin\operatorname{acl}(B',\gamma)\) while
retaining the match. Choose a maximal subtuple \(\beta\)
of \(\alpha\) independent over \(B(\gamma)\). Then \(\gamma\)
is independent over \(B(\beta)\), and
\[
 B'\subset\operatorname{acl}(B,\beta,\gamma)
             \subset\operatorname{acl}(B',\gamma).
\]
Apply the target test with closed base
\(\operatorname{acl}(B,\beta)\) and array \(\gamma\).
It admits all coefficients and the specified relation value,
while \(s\) remains transcendental. This proves the required
test. Proposition~\ref{eq:covergraph} applies to the two covers.
\end{proof}

\begin{corollary}[The henselian flow]\ResultNode{The henselian flow}\label{eq:wordflow}
For the Hahn families of Proposition~\ref{eq:oneU}, suppose
\(\omega\in K\) satisfies \(|P(\omega)|=1\) for every
nonzero \(P\in k[T]\), each ordinary family multiplies
\(\omega\) by a member of \(k(a)\), and the distinguished
family fixes it. Then the global action is realized by strict
inverse henselian letters \(\Theta,\Theta^-\) in \(e\ge1\)
parameters. They fix simultaneously all elements with these
transformation and fixation properties. For the finitely many
original moves at the inclusion and \(a\), one may take
integral lifted graph equations over \(K(a)\) with common
degree, right leading matrix identity and left leading
determinant of norm one.
\end{corollary}
\begin{proof}
The hypothesis embeds \(k(T)\) in each \(L_y\) by
\(T\mapsto\overline{P\omega}\), covariantly and constantly
on the fibre, with actual lifts in \(k(\omega)\) of norm
one on nonzero entries. The multiplier for a positive
realized move is the same rational expression at the moved
tuple since its realization fixes \(k\). The distinguished
point letter fixes such an element also at every bounded
parameter. Indeed at a Gauss parameter it does so by
realization, and the multiplier identity extends to all
inputs by Lemma~\ref{fr:actid} over \(O[T]\). The inverse
then fixes it as well. The same inverse law propagates
strictness from the forward letter. Thus
Proposition~\ref{eq:oneU} and Theorem~\ref{eq:eqword}
supply the required extension, also for any shape with the
stated generic legality, return and additivity properties.

Lift the common list of Theorem~\ref{eq:globalwords} and use
Corollary~\ref{eq:specialletters} for each slot. Compose them
in the product order and their inverses in reverse order.
Lemma~\ref{eq:pointletters} gives actual inverse letters,
covariance and uniform continuity. Since each factor preserves
the leading-term fibre, the same list and residue action apply
at every intermediate class. The class of the product is
therefore \(\overline\Theta_y(\bar s)y\) at \(y=[P]\).
Addition and commutation with vertical moves hold up to
uniform nearness. Nontriviality at each point is witnessed
by lifting a residue parameter moving its class.

For a leading-term preserving family, every legal move is
vertical by applying its realizing isometry to the strict
inequalities at inclusion. Thus the commutation just obtained
holds at any pair of moves at a common legal tuple.

For each family the equations are over
\(L_y(\bar a)=\widetilde{K(a)}\) at the inclusion.
For rows over any subfield of that residue field,
with two invertible normalized leading matrices,
raise each row of degree \(d\) to \(p^{D-d}\) for a common
upper bound \(D\). The leading matrices become entrywise
\(p^D\)-th powers of the normalized ones, invertible and
defined over this residue field even if the normalized entries
were outside it. Multiply by the inverse right matrix and
lift coefficients, lifting zero and one literally. Reduction
preserves the determinant, so the left determinant is a unit.
If all lifted rows at bounded \(s,s'\) have norm below one,
their reductions vanish. Thus for a move from inclusion to
\(Q_1\) and from \(\Theta(P_0,s')\) to \(Q_2\) at this same
tuple, \(\Theta(Q_1,s)\) is near \(Q_2\), by the graph
identity and independence of lifts.
\end{proof}
\begin{corollary}[One radius for the actual word]\ResultNode{One radius for the actual word}\label{eq:radiusword}
Assume the hypotheses of Corollary~\ref{eq:wordflow},
with \(k\) perfect and \(K/k\) of positive corank admitting
local monomialization. Assume thickness, or equivalently
\(\epsilon(C)>0\) on some chart. Allow any finite set of
extra letters as in Proposition~\ref{mx:fieldletters}.
Given an affine model \(A\), a finite \(S_1\subset K^\times\),
\(r_0>1\) and a finite \(D\subset K^\times\) with
\(r_0|d|<1\) for \(d\in D\), the actual pair can be used in
Theorem~\ref{mx:fourcharts} with a common first chart \(C_1\)
and scale \(\nu_A\) for \emph{every} finite \(S_2\subset K^\times\).
One has monomial denominators over \(A\) and adaptation
of \(S_1\) on \(C_1\),
\[
                1<r_A=|\nu_A|^{-1}\le r_0,
\]
and adaptation of \(S_2\cup(D/\nu_A)\) on \(C_2\).
Both signs retain all the simultaneous fixed elements.
The fourth extension gives the decrease of corank of
Theorem~\ref{gl:pushdrop}.
\end{corollary}
\begin{proof}
The equivalence follows from \eqref{mx:inf} and
Proposition~\ref{eq:thick}, since the coordinate derivations
span. For the original families on \(K(a)^{\rm h}\) the
selected-root condition follows from Lemma~\ref{eq:unitden}
applied to singletons. The group laws apply to the
realized moves. Corollary~\ref{eq:wordflow} gives all the
point assertions preceding Proposition~\ref{mx:fieldletters},
including \eqref{mx:liftrows} with the successive moves in
the indicated order. Thus Corollaries~\ref{mx:letterexist}
and~\ref{mx:fourbase} give the entire tower with these choices.
In particular the later conditions on the coefficients in
the group laws do not change the pair.

Take \(R=R_{C_3}\) and use the inclusion of the coefficients of
\(C_4\). Expand the fourth extension by
Lemma~\ref{gl:hensseries} to get
\(\Psi:R\to\widehat K\langle S\rangle\).
The ring identities hold as series since evaluation on one
unit Gauss tuple is injective by Lemma~\ref{gl:gausseval}.
At an arbitrary admissible map \(\pi\) the scalar rule in
Theorem~\ref{fr:actextend} is \(T_4(\pi)(c)=\pi(c)\)
for \(c\in k\). It gives \(c\) on our tests.
The branches of \(C_3\) have independent values of full
rational rank, and one can lift a residue transcendence
basis to units since the valuation residue extension over
the chart is algebraic. Reduction fixes these units
and each branch multiplier reduces to one, hence differs
from one in Gauss norm by less than one.
At \(S=\nu_4 s\) with \(|s|\le1\) this is the actual
positive letter. Its value at zero is near inclusion, while
some such \(s\) moves inclusion outside its near class.
Uniform nearness on \(R\) would extend to fractions by
cross multiplication. This proves both constant and
displacement hypotheses, so Theorem~\ref{gl:pushdrop}
applies with \(\nu=\nu_4\) and the flow radius \(\rho\).
\end{proof}
\sectionbreakifneeded
\section{Finite models for the~changed~valuation}\label{mx:productsec}

An absolute coordinate basis can come from a chart over
a field different from the original ground. We first show
how to recover an affine model over the required ground,
even when the basis itself is obtained by approximation.
We then keep track of logarithmic volume through a change
of valuation. In particular the lower bound will be independent
of the chosen chart upstairs.

\subsection{Recovering the ground}

Let \(S\) be a bounded subring of a valued field \(H\) of
characteristic \(p>0\), with all norm-one elements invertible.
For fixed nonzero \(x_i\in S\) write \(\mathcal M=S^\times x^{\mathbb Z^r}\).
For any subring \(A\subset H\) the localization
\begin{equation}\label{mx:denring}
           D(A)=(A\cap\mathcal M)^{-1}A
\end{equation}
is closed under inverting its own monomials, since their
numerators are also monomials. Thus \(B\subset D(A)\)
implies \(D(B)\subset D(A)\). When the \(x_iS\) are prime,
both factors in \(S\) of any monomial belong to \(\mathcal M\).
Clear negative exponents on the left and assign each positive
factor on the right to one of the factors on the left by
primality. After cancellation both remaining factors are units.

Write \(I<p\) for the componentwise bound. For a ring
\(p\)-basis \(t\) of \(S\), call the \(b_I\) in
\(f=\sum_{I<p} t^I b_I^p\) the root coefficients of \(f\).
Throughout the construction take \(t\) also \(p\)-independent
in \(H\). For a chart one can use its own fraction field as
\(H\).

\begin{lemma}\ResultNode{Lemma}\label{mx:prootfinite}
Let \(A\subset S\) be a finitely generated algebra over a
field, containing \(t\). If \(0\ne j\in A\) satisfies
\(j b_I\in A\) for every root coefficient of every \(f\in A\),
there is a finitely generated algebra
\(A\subset A'\subset S\cap A[1/j]\) with ring \(p\)-basis \(t\).
\end{lemma}
\begin{proof}
The \(A\)-module \(S\cap j^{-2}A\) is finite, being contained
in a cyclic module over a noetherian ring. For an element \(f\)
of this module expand \(j^p f\in A\). Its root coefficients
are \(j b_I\), so \(j^2 b_I\in A\). Since \(b_I\in S\) this
module is closed under root coefficients. Take the algebra
it generates. Products preserve the property by multiplying
expansions and carrying \(p\)-th powers of \(t_i\) into the
coefficients. This proof needs no valuation.
\end{proof}

In particular, given a finitely generated \(A\) over an
\(F\)-finite field with \(\operatorname{Frac}(A)=H\),
adjoin \(t\) first. If the intermediate ring \(S\) is closed
under the field root coefficients, the lemma applies.
For the enlarged \(A\) simply clear denominators for the
expansions of a finite list generating \(A\) over \(A^p\).
In this assertion \(S\) can be any such ring, with no
valuation specified.

\begin{example}[The second power is necessary]\ResultNode{The second power is necessary}\label{gl:coeffsquare}
For independent \(u,w\), take the \(w\)-adic valuation and
\[
 S=\mathbf F_p[u,w]_{(w)},\quad
 A=\mathbf F_p[u^2,u^3,w],\quad
 t=(u^{p+1},w),\quad j=u^{p+1}w .
\]
The change from \(u\) to \(u^{p+1}\) multiplies a root
coefficient of first index \(i\) by \(u^{-i}\).
The usual coefficients preserve \(S\) by clearing denominators
to \(p\)-th powers, and \(u\) is a unit there. On polynomials
the new coefficients are cleared into \(A\) by \(j\), since
\(p+1-i\ge2\). But \(u^{-1}\in S\cap j^{-1}A\) has
coefficient \(u^{-p}\) at \((p-1,0)\), and \(ju^{-p}=uw\)
is outside \(A\). Even \(A\) itself misses the constant
component \(u\) of \(u^p\). Thus the exponent in the
module argument is sharp for a fixed clearing element,
in every prime characteristic.
\end{example}

\begin{lemma}\ResultNode{Lemma}\label{mx:conductorfinite}
If \(A\) is of finite type over an \(F\)-finite field and
every element has an expansion in \(t\) with root coefficients
in \(D(A)\), then \(j\) as above exists in \(A\cap\mathcal M\).
For this assertion one needs only existence of expansions.
Suppose now that the ideals \(x_iS\) are prime,
\(A_0\subset A\subset S\cap D(A_0)\), and one has expansions
of elements of \(A_0\) in a tuple \(\tau\) in \(A_0\) of
the same length as \(t\), with root coefficients in \(D(A_0)\).
Then all root coefficients relative to \(t\) of elements
of \(A\) lie in \(D(A)\).
\end{lemma}
\begin{proof}
For the first assertion clear the coefficients on a finite
generating list of \(A\) over \(A^p\), using one product of
allowed denominators. For the second, expand \(a/b\) by expanding
\(ab^{p-1}\) and dividing the root coefficients by \(b\).
This gives expansions on \(A\) in \(\tau\). For the changes
\[
     (t^I)=E^{(p)}(\tau^I),\qquad
     (\tau^I)=C^{(p)}(t^I)
\]
use columns and entrywise powers. Here \(E\) is over \(D(A)\)
and \(C\) over \(S\). Independence in \(H\) gives \(EC=1\).
Take \(b\in A\cap\mathcal M\) with \(G=bE\) over \(A\).
As \(\det G\det C=b^{p^{\#t}}\), the factor property
makes \(\det G\) an allowed denominator. Thus
\(C=b\operatorname{adj}(G)/\det G\) is over \(D(A)\).
Substituting this second expansion proves the assertion.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{mx:pdivide}
Suppose \(R\subset S\) is noetherian local at the valuation
centre, with the same ring \(p\)-basis \(t\).
For a small coordinate \(z=t_i\) one has \(R\cap zS=zR\).
If the residues outside a set \(U\) of small coordinates
are \(p\)-independent in \(\kappa(S)\), the coordinates
in \(U\) generate the maximal ideal of \(R\).
\end{lemma}
\begin{proof}
Write \(\mathfrak q=R\cap zS\). In the expansion of an
element of \(\mathfrak q\) the root coefficients indexed by
\(I_i=0\) are in \(\mathfrak q\). Indeed expand the quotient
in \(S\) and multiply by \(z\). A zero exponent results from
carrying \(z^p\). Hence
\(\mathfrak q\subset zR+\mathfrak q^2\) and Nakayama applies
since \(\mathfrak q\) is small. For the second assertion
expand any small element. Terms involving \(U\) are in
\((t_i:i\in U)\) and the remaining root coefficients are
small by the assumed independence. Again Nakayama applies.
\end{proof}

Here is the uniform version before localization. For a
finitely generated bounded \(A'\subset S\) with the same
ring basis, and \(J=A'\cap zS\), a single norm-one element
\(s\in A'\) satisfies \(sJ\subset zA'\). Indeed apply
Lemma~\ref{mx:pdivide} after localizing both rings at their
centres. The basis survives by multiplying the numerator
by the denominator to power \(p-1\). Clear the resulting
unit denominators on finitely many generators of \(J\).
In particular if \(zy\) lies in the localized \(A'\)
and \(y\in S\), so does \(y\).

\begin{corollary}\ResultNode{Corollary}\label{mx:grounded}
A chart \(S\) with monomial denominators over an affine
\(\gamma\)-model \(A_0\) is itself the centre of an affine
\(\gamma\)-model containing \(A_0\), if \(\gamma\) is
\(F\)-finite. Thus domination preserves this ground.
\end{corollary}
\begin{proof}
Use the parameters and residue lifts \(t=(x,y,W)\) as in
Lemma~\ref{fr:finite}. Equivalently one may assume small
generators \(x,y\), a residue \(p\)-basis \(\bar W\) and the
field \(p\)-basis condition. The dimension formula in that
lemma then gives regularity, including primality of the ideal
of any subset of the parameters and nonmembership of each
remaining parameter in it, and the same Nakayama argument gives
the ring basis. In particular an integral Laurent monomial in
the \(x_i\) has nonnegative exponents by these prime tests.

Take \(A=A_0[t]\). The root coefficients of its elements
are in \(S\subset D(A_0)\), so Lemmas~\ref{mx:conductorfinite}
and~\ref{mx:prootfinite} give \(A'\). Its centre \(R=A'_v\)
still has the ring basis by the fraction formula. For \(f\in S\)
take \(b,bf\in A_0\) with \(b=u x^a\in\mathcal M\).
By Lemma~\ref{mx:pdivide} repeated division of \(b\) puts \(u\)
in \(R^\times\), and division of \(bf\) puts \(f\) in \(R\).
Thus \(S=R\). If the denominator condition starts over the
centre of \(A_0\), its unit denominators are monomial in \(S\),
so \eqref{mx:denring} applies.
\end{proof}

For an approximate basis one has the following more flexible
form. Suppose \(t'\) is a ring \(p\)-basis of \(S\) independent
over powers in \(H\). For \(\mu\in S,\ |\mu|<1\), any tuple
\begin{equation}\label{mx:movepbasis}
                       t\equiv t'\pmod{\mu^p S}
\end{equation}
has both properties. In fact the matrix of root coefficients
of \(t^I\) in \(t'\) is the identity modulo \(\mu S\), hence
invertible. For \(\mu\) the product of a nonempty list of small
coordinates \(x\) of \(t'\), possibly with repetitions,
each corresponding new coordinate differs by a unit multiplier
in \(1+\mathfrak m_S\), since \(\mu^p/x_i\) is small in \(S\).

\begin{proposition}\ResultNode{Proposition}\label{mx:finiteground}
In this product case suppose each \(x_iS\) prime. Let
\(A_0\subset B\subset S\cap D(A_0)\) be finite type algebras
over the same \(F\)-finite field. Assume the expansions of
\(A_0\) in \(\tau\) of Lemma~\ref{mx:conductorfinite}, and
that \(t\) in \eqref{mx:movepbasis} can be chosen in \(B_v\).
There is a finite type algebra \(A'\supset B\) with
\(R=A'_v\subset S\cap D(A_0)\), fraction field \(\operatorname{Frac}(A_0)\)
and ring \(p\)-basis \(t\) in \(A'\) and \(R\).
Every element of \(R\cap\mathcal M\) is monomial in \(R\)
for the corresponding new coordinates. Any set of small
coordinates of \(t'\) with complementary residues
\(p\)-independent in \(\kappa(S)\) gives generators of
\(\mathfrak m_R\) after this replacement.
\end{proposition}
\begin{proof}
Adjoin to \(B\) inverses of its finitely many unit denominators
for \(t\), obtaining \(A\) as in Lemma~\ref{mx:conductorfinite}.
Apply that lemma and Lemma~\ref{mx:prootfinite}. Localization
at the centre preserves the basis and stays in \(D(A_0)\)
by \eqref{mx:denring}, also proving the fraction field assertion.
For an old monomial in \(R\), first express it using the new
coordinates and clear negative exponents. Divide by the
positive factors inside \(R\) by Lemma~\ref{mx:pdivide}, leaving
a norm-one element and therefore a unit there. The same lemma
gives the assertion on generators since residues are unchanged.
\end{proof}

\subsection{Cofinal products}

Use the grounded charts just considered. The conventions for
valuation charts, monomials and adaptation are those of
\S\ref{gl:directions}, using an absolute residue \(p\)-basis
also over an imperfect ground. Domination requires monomial
denominators over the earlier ring and monomiality of its
boundary coordinates.

\begin{proposition}\ResultNode{Proposition}\label{mx:cofinal}
Under local monomialization, finitely many charts over the
given ground admit a common dominating chart adapting any
further finite list of nonzero elements. At that chart one
may impose finitely many conditions each known to hold on
all charts dominating a specified chart.

In the setting of Theorem~\ref{fr:actextend} with leading
terms preserved and values dense near one, this applies to
finitely many action extensions from one prescribed chart
at a common scale \(\nu\), with \(a<|\nu|<1\) for any \(a<1\).
The further finite list and further eventual conditions may
depend on \(\nu\), and \(\nu\) itself may be required adapted.
\end{proposition}
\begin{proof}
Domination is reflexive and transitive by \eqref{mx:denring}
since old units remain units and old monomials remain
monomial. Include the specified charts for all the conditions.
By Corollary~\ref{mx:grounded} we stay over the same ground.
Take the algebra generated by all their affine models.
For each model include among the requests a nonzero element
of that model clearing its finite list of new generators.
Also include all old boundary entries. Apply monomialization
to this algebra. The resulting chart contains every old
ring since the norm-one denominators are units. For each
model multiply numerator and monomial denominator by the
same sufficiently large power of its chosen clearing element
to return both to that model. This proves domination.
For the actions first take \(|\nu|\) above \(a\) and all
the finitely many thresholds in Theorem~\ref{fr:actextend}.
The scaled identities, including the residue identity,
agreement on the ground and residue-one multipliers, now
hold eventually for each action by that theorem. Include
\(\nu\) in the list. Adaptation puts it in the ring.
\end{proof}

\begin{proposition}[Unit logarithmic volume]\ResultNode{Unit logarithmic volume}\label{mx:prod}
Let \(z\) be Gauss over \(K\) with arbitrary positive radius,
and \(C=(R;x,y,W)\) a chart of \(K\). There is a chart
\(C'\) of \(K(z)\) containing \(R\), with \(y\) unchanged,
in which \(z,x\) are monomial and any prescribed finite list
of their Laurent monomials is adapted. It preserves every
ground of \(C\), has monomial denominators over \(A[z]\)
whenever \(C\) has them over \(A\), and the determinant of
\[
          d\log z,\ d\log x,\ dy,\ dW
\]
in its logarithmic differential basis has norm one. The
denominator assertion means existence of denominators even
when \(|z|>1\).

Under local monomialization of \(K\), these products, allowing
\(C\) to dominate a prescribed chart, solve monomialization
for every affine model of \(K(z)\). The assertion iterates
for a finite Gauss tuple.
\end{proposition}
\begin{proof}
Use the construction in Lemma~\ref{fr:torusLM}, extending
\cite[Proposition 2.14(c)]{LU}. In the lattice of \(z,x\)
split off the kernel of \(-\log|\cdot|\) and take the positive
basis there described on the quotient, including all positive
weights on the requested finite list. Denote the positive
monomials by \(Z\) and the kernel basis by \(\zeta\), empty
or a singleton. The basis change is integral unimodular.
In logarithmic differentials this change has determinant
\(\pm1\), and passing from \(d\log\zeta\) to \(d\zeta\)
changes it by a unit. The determinant assertion is thus
independent of ordering or dual representatives.

For clarity, in the construction of the centre
\(R[Z,\zeta]_v\) the valuation residue assertion works for
every bounded local overring containing \(R,\zeta\). For a
finite Gauss tuple over \(K\), each nonzero fraction has
norm given by the ratio of two maximal terms. Residues of
norm-one fractions are generated by residues of norm-one
terms \(h z^\alpha\), \(h\in K^\times\), by dividing both
polynomials by the same maximal denominator term. In the
one-variable construction take \(n>0\) with
\(|h|^n=|x^\beta|\). The residue of \((h z^\alpha)^n\) is
a product of an old residue and a Laurent monomial in
\(\bar\zeta\). This proves algebraicity over the centre
residue field and gives the monic approximation by lifting
a monic equation. The positive coordinates span the new
rational value space by the same maximal-term calculation.
The \(p\)-basis assertion follows by adjoining \(z\) to the
field basis, grouping degrees modulo \(p\), and changing
monomials by the lattice basis.

More generally for a unit Gauss tuple \(\zeta\) over \(K\)
and finite bounded list \(S\), the centre \(R[\zeta,S]_v\)
has a specified list of small parameters as soon as their
ideal contains \(S,x,y\), provided the field basis condition
with these parameters and \(W,\zeta\) holds. Indeed modulo
this ideal only \(\kappa(R)[\bar\zeta]\) and its fractions
remain, with no additional relations by Gauss, so we obtain
the field \(\kappa(R)(\bar\zeta)\). Its residue basis and
the dimension argument of Corollary~\ref{mx:grounded} apply.
Independent boundary values of full rational rank and residue
algebraicity then give a chart. All these centre constructions
can equally start with any affine model for \(R\), since old
unit denominators can be cleared before localizing.

Finally the localization \(D(A[z])\) for the new chart
contains \(R\), the Laurent generators and the unit inverses,
even for unbounded \(z\). For an affine model upstairs first
choose a model \(B\) for the prescribed chart downstairs,
and request also adapting the old branches when taking \(C\)
over \(B\). Include above all nonzero affine generators of
the given model and denominators in that model for the
generators of \(B\) and \(z\). Adapt all coefficients below
and all pairwise differences of term exponents above as in
Lemma~\ref{fr:torusLM}. This works also for ties since division
by a maximal term leaves a unit by Gauss. Thus the target
model is in the new ring, and its monomial localization
contains \(B[z]\), which suffices by \eqref{mx:denring}.
An initial affine model upstairs always exists by adjoining
the bounded choice of \(z,z^{-1}\). For iteration, grouping
terms and clearing denominators makes joint Gauss equivalent
to successive Gauss. The argument includes the empty tuple.
\end{proof}

\subsection{A quantitative determinant under specialization}

For a chart \(C\) write \(z_i\) for its coordinates and set
\(n_i=z_i\) on the boundary, \(n_i=1\) elsewhere. The dual
derivations \(d_i\) to \(dz_i/n_i\) are absolute and unique,
even allowing values in an overfield. By the ring \(p\)-basis
expansion \(d_i(R_C)\subset n_i R_C\). Thus logarithmic
derivatives of monomials are integral, including for negative
exponents. For two charts write
\[
 j(C,D)=\left|\det\left(d_j^D(z_i^C)/n_i^C\right)\right|,
 \qquad \epsilon(C)=\inf_{D\ge C}j(C,D).
\]
Lemma~\ref{eq:epsilon} extends to an \(F\)-finite ground
with this definition of the infimum.
The dual chain rule gives the multiplicative identity for
\(j\), with \(j(C,C)=1\), independently of ordering. The
entries for \(D\ge C\) are integral. By
Proposition~\ref{mx:cofinal} one can take the infimum over
charts above \(D\). Thus
\begin{equation}\label{mx:inf}
       \epsilon(C)=j(C,D)\epsilon(D),\qquad
       \epsilon(C)|d_i^C f|\le |f|\quad(f\in K).
\end{equation}
For the bound take \(D\) making \(f\ne0\) monomial, so
\(|d_j^D f|\le |f|\), then apply the cofactor formula
as in \S\ref{fr:push}. In a thick field the infimum is
positive. Indeed the inverse matrix has entries bounded by
a common bound for the \(d_i^C\), by Proposition~\ref{eq:thick}
and \(|z_j^D|\le|n_j^D|\). Taking \(j(C,D)\) arbitrarily
close to its infimum gives \(\epsilon(D)\) arbitrarily
close to one.

Here is a quantitative version of
Proposition~\ref{gl:pushthick}. It permits an initial map
that moves the coefficients. In a complete valued overfield
\(F\), take \((u,s')\) jointly Gauss over \(K\), with \(s'\)
a unit tuple. Let \(v\in K,\ 0<|v|<|u|\), and put
\(\sigma=vs'/u\).
For a chart \(C_3\ge C\) suppose we have henselian functions
on the closed unit polydisc over a later chart giving the
images of \(f\in R_{C_3}\), with residue \(f\), multiplying
each integral monomial by a function of residue one. Assume
the zero specialization gives \(P:K\to F\) with
\[
          |P(f)-f|\le\theta |f|\quad(f\in K),\qquad
                                  0\le\theta<1 ,
\]
and specialization at \(\sigma\) gives the restriction of
\(Q:K(u)\to F\) fixing \(u\). This is the case of the scaled
point extensions of Theorem~\ref{fr:actextend} whenever the
zero action satisfies this uniform estimate. It suffices
that these presentations and the two identities be given
at the prescribed valuations. Adjoin \(b\) Gauss of positive
radii over the compositum of \(K(u)\) and \(Q(K(u))\).
Write \(Q_b\) for the extension fixing \(b\) and
\(E=Q(K(u))(b)\).

\begin{theorem}\ResultNode{Theorem}\label{mx:pushedvol}
Assume local monomialization and thickness of \(K\).
Let \(R\) be any chart of \(E\) containing \(Q(R_{C_3})\),
on which the old monomials remain monomial under \(Q\),
as do \(u,b\). Suppose it has monomial denominators over
\(Q_b(A[u,b])\) for some affine model \(A\) with centre \(C\).
Let \(J\) be the determinant of the forms
\[
       dQ(z_i^C)/Q(n_i^C),\quad du/u,\quad db_j/b_j
\]
in the logarithmic differential basis of \(R\). Then \(J\)
is an integral monomial in \(R\) and
\[
                            |J|\ge\epsilon(C).
\]
In fact for each \(D\ge C\) with \(e=\epsilon(D)>\theta\)
there are derivations of the whole field \(E\) to \(F\)
of bound \(1/e\) on which the displayed forms have determinant
of norm at least \(j(C,D)\).
\end{theorem}
\begin{proof}
The forms constitute a basis since adjoining \(u,b\) appends
these coordinates to a \(p\)-basis and \(Q_b\) identifies
that field with \(E\). Integrality of their matrix follows
from the chart assumptions. Its inverse is computed with the
duals to the displayed forms, transported by \(Q_b\) from
the old duals and the logarithmic derivatives on \(u,b\).
These preserve \(Q_b(R_C[u,b])\subset R\). For each chart
coordinate \(t_l\) of \(R\) with normalizer \(m_l\), take a
monomial \(\beta_l\) with \(\beta_l,t_l\beta_l\) in
\(Q_b(A[u,b])\). Thus
\(\beta_l\Delta t_l=\Delta(\beta_l t_l)-t_l\Delta\beta_l\)
belongs to \(R\) for every transported dual \(\Delta\).
Multiplying the inverse determinant by
\(\prod_l\beta_l m_l\) puts it in \(R\), so \(J\) is a
factor of an integral monomial. Use \eqref{mx:denring}
and primality. No assumption on the thickness of \(E\)
was needed.

Put \(L=\widehat{K(u,s')}\subset F\). The tuple \(\sigma\)
is Gauss over \(K(u)\) with radius \(|v/u|<1\) by rescaling.
By Lemma~\ref{gl:hensseries} each presentation for \(f\)
gives a single restricted series \(\sum c_I S^I\) valid for
all bounded arguments, with \(|c_I|\le1\) and \(c_I\in\widehat K\).
Its constant is \(P(f)\), its value at \(\sigma\) is \(Q(f)\).
Thus \(P(K)\subset\widehat K,\ Q(K(u))\subset L\) by taking
fractions. We have \(|Q(f)|=|f|\) on integral monomials by
the residue-one multipliers.

A derivation on a field with bound \(M\) extends over any
Gauss tuple with prescribed logarithmic derivatives of norm
at most \(M\), keeping that bound. Indeed apply the product
rule on monomials, Gauss on sums and the quotient rule on
fractions. It extends also to the completion by continuity.
Use this to extend \(d_i^D\) to \(\partial_i\) on \(L\)
killing \(u,s'\), of bound \(1/e\) by \eqref{mx:inf}.
On the coordinates of \(D\) we have
\[
 \left|\frac{\partial_i P(z_j^D)}{P(n_j^D)}-\delta_{ij}\right|
                      \le\theta/e<1 .
\]
Indeed differentiate \(P(z_j^D)-z_j^D\) and use
\(|P(n_j^D)-n_j^D|\le\theta|n_j^D|\). The determinant
has norm one. Expanding in the basis of \(D\) and killing
the images of \(p\)-th powers gives the chain rule along \(P\).
Consequently the determinant on \(P(z_j^C)\) normalized by
\(P(n_j^C)\) has norm \(j(C,D)\).

For any bounded derivation \(\partial\) on \(L\) preserving
\(K\) and killing \(u,s'\), the differentiated value of
the series for \(f\) is
\[
       \partial Q(f)=\sum_I
      \left(\partial c_I+|I|_{\rm deg}\,c_I\,\partial v/v\right)
                       \sigma^I ,
       \qquad |I|_{\rm deg}=\sum_l I_l .
\]
Indeed \(\partial\) preserves \(\widehat K\) by continuity
and the bounds imply cofinite decay for both terms, so
we may pass to the limit over finite sets. The constant
is \(\partial P(f)\). A determinant of any such series
is again restricted, with the determinant of constants
as constant coefficient. Lemma~\ref{gl:gausseval} gives
the lower bound by its norm. Apply this before dividing
the columns by \(Q(n_j^C)\), whose norms equal those of
\(P(n_j^C)\).

Restrict the \(\partial_i\) to \(Q(K(u))\) and adjoin the
restriction of the logarithmic derivative in \(u\) fixing
\(K,s'\). Extend all fixing \(b\) and append its logarithmic
derivatives. The same Gauss argument works even for any
prescribed logarithmic derivatives on \(b\) within a larger
bound, by using that larger bound in the last extension.
Here the resulting determinant is block triangular with
identity on the new block. This proves the asserted test
for each \(D\).

For any \(N\) derivations of bound \(1/e\), their matrix
on the chart forms has entries bounded by \(1/e\) because
\(|t_l|\le|m_l|\). Thus on any list of \(N\) forms, for
\(N\) the basis length, their determinant norm is at most
\(e^{-N}\) times the chart determinant norm by matrix
multiplication. This also covers a zero form in the list.
We obtain \(|J|\ge e^N j(C,D)\ge e^N\epsilon(C)\).
Let \(e\) tend to one in this inequality, using
\eqref{mx:inf}. Empty determinants and products are one.
\end{proof}

\subsection{Lifting with extra monomial coordinates}

Here is the ring calculation that turns the determinant
estimate into a statement about a whole ball. The source
of the chart map can have fewer coordinates than the
target. In the remaining rows we may prescribe arbitrary
nearby values of monomials in the target.

\begin{theorem}\ResultNode{Theorem}\label{gl:loglift}
Let \(\phi:R_0\to R_1\) be a map of characteristic \(p\)
rings. Take a finite tuple \(t\) spanning \(R_0\) over
powers in the sense of Lemma~\ref{eq:ballring}, and a
finite ring \(p\)-basis \(t'\) of \(R_1\). Give \(t'\)
arbitrary normalizers \(n'_j\in R_1\). Call a product
of a unit with nonnegative powers of the \(t'_j\) for
which \(n'_j=t'_j\) a monomial. Form a list
\(f=(\phi t,z)\) of the length of \(t'\), adjoining
monomials \(z\). Normalize an old row by \(b_i=1\)
or, for a monomial row, by \(b_i=f_i\). Normalize every
added row by itself. Assume
\[
              b_i A_{ij}=n'_j\partial'_j f_i ,
              \qquad A_{ij}\in R_1 ,
\]
where \(\partial'_j\) are dual to \(t'\).

Let \(P:R_1\to\Omega^\circ,\ Q:R_0\to\Omega^\circ\)
be points in a complete nonarchimedean field of
characteristic \(p\), with \(\sup|Q-P\phi|<1\).
Suppose \(P(b_i)\ne0\), and let \(h=(Q(t),\zeta)\)
satisfy
\[
 |h_i-P(f_i)|\le\delta|P(b_i)|,\qquad
           0\le\delta<j^2,\quad j=|P(\det A)|.
\]
Then \(P\) can be changed to a point \(P'\) with
\(P'\phi=Q,\ P'(z)=\zeta\) and
\[
   \sup|P'-P|\le\delta/j,\qquad
   |P'(t'_l)-P(t'_l)|\le(\delta/j)|P(n'_l)|.
\]
\end{theorem}
\begin{proof}
In the Taylor homomorphism of Lemma~\ref{eq:ballring}
apply \(P\) to the coefficients and use increments
\(P(n'_l)X_l\). Subtract the constant values on \(f_i\)
and divide row \(i\) by \(P(b_i)\). All coefficients
remain integral. Indeed a normalized monomial has relative
series equal to the series of its unit divided by its
unit value, times a product of powers of \(1+X_l\).
Only nonzero evaluated factors occur. The resulting system
is \(P(A)X+G(X)\) with \(G\) of order at least two,
by the prescribed derivative identities.

Put \(d_i=(h_i-P(f_i))/P(b_i)\). By the adjugate estimate
\(X\mapsto P(A)^{-1}(d-G(X))\) preserves the closed
\(\delta/j\)-ball and contracts there with bound
\(\delta/j^2<1\). Substitution at its fixed point has
the asserted bounds and values. Its composite with \(\phi\)
is uniformly close to \(Q\) and agrees on \(t\), hence
everywhere by the spanning part of Lemma~\ref{eq:ballring}.
Neither cancellation in \(R_1\) nor injectivity of either
point occurs in this proof.
\end{proof}

For a chart, regularity and the ring basis follow from
Lemma~\ref{fr:finite} and Corollary~\ref{mx:grounded}.
In particular a Laurent monomial belonging to the chart
has nonnegative branch exponents, by testing the prime
coordinate ideals. The ordinary dual derivations are the
linear terms of Taylor expansion and extend uniquely to
fractions. The logarithmic ones are their multiples by
the normalizers, so their logarithmic derivatives on
monomials belong to the ring by the product rule.
Thus for any homomorphism of charts preserving monomials
one may take \(A\) to be the logarithmic matrix of the
old coordinates and extra monomials, in any ordering.
A centred \(P\) evaluates all normalizers to nonzero
elements. The theorem applies even when \(Q\) is given
only as a nearby point. In particular for
\(\phi=Q_b|_{R_0}\) and \(z=(u,b)\) it prescribes the
target tuple independently of the images \(Q_b(u,b)\).
The identity \(P'\phi=Q\) holds for every representative
of an element of the source ring. There is no condition
on a tower index in this assertion.

\begin{example}\ResultNode{Example}\label{gl:liftfailures}
Both losses in Theorem~\ref{gl:loglift} are visible over
\(\mathbf F_5((s))\). Map \(\mathbf F_5[c,x]\) into
\(\mathbf F_5[c,t]\) by \(x\mapsto ct+t^2\), fixing \(c\).
At \(P(c,t)=(s,0)\) and with ordinary normalizers,
\(j=|s|\). Keep \(c\) fixed. The target \(x=s^3\)
gives \(t=s^2-t^2/s\) with solution of order two,
attaining the displacement bound. The target \(x=3s^2\)
still gives uniform nearness by polynomial evaluation.
It has \(\delta=j^2\), but a lift would give a root of
\(U^2+U-3\) by setting \(U=t/s\). The root would be
integral, whereas the discriminant reduces to the
nonsquare \(3\). Thus strictness is essential.

For \(y\mapsto x^e\), \(1\le e<5\), and normalizers
\(y,x\), the logarithmic derivative is the unit \(e\).
The change \(s\mapsto s+s^3\) has absolute size
\(|s|^3\) and gives relative change \(|s|^2\) on \(y\),
realizing the normalizer factor. Finally on trivially
valued \(\mathbf F_{25}\) the identity and Frobenius
agree on the empty basis and differ by one in supremum
norm. Thus coordinate agreement alone cannot give the
last equality in the proof.
\end{example}

\begin{corollary}[Lifting a close move]\ResultNode{Lifting a close move}\label{mx:closelift}
In Theorem~\ref{mx:pushedvol} take \(a\) unit Gauss over
\(K\) and \(E\). Put \(B_0=(R_C[a])_v\), \(B_1=(R[a])_v\).
Suppose \(\pi:B_1\to F\) is centred and \(Q_0,Q_1:B_0\to F\)
are points over the same perfect constants with
\[
 Q_0|_{R_C}=\pi Q_b,\qquad Q_0(a)=\pi(a)=Q_1(a).
\]
Assume \(|Q_1-Q_0|\) uniformly below one on \(B_0\) and
\[
       |Q_1(z_i^C)-Q_0(z_i^C)|\le\delta |n_i^C|,
             \qquad 0\le\delta<\epsilon(C)^2 .
\]
Then \(Q_1\) lifts to a centred \(\pi':B_1\to F\) uniformly
within distance less than one of \(\pi\), changing every
branch by strictly less than its norm and retaining the
values of \(u,b,a\).
\end{corollary}
\begin{proof}
The Gauss assumption over \(E\) holds in particular when
\((a,c)\) is unit Gauss over \(Q(K(u))\) and \(b\) is Gauss
also over \(Q(K(u))(a,c)\), by the regrouping in
Proposition~\ref{mx:prod}. The images of \(u,b\) are in \(R\)
by the affine denominator condition. For any chart ring \(R\)
the product centre satisfies \((R[a])_v\cap\operatorname{Frac}(R)=R\).
Indeed a norm-one polynomial denominator has a unit coefficient
and comparison of the corresponding coefficients recovers
the fraction in \(R\). A bounded point of this centre can
be changed on \(R\) by any map within a uniform distance
\(h<1\), keeping the tuple fixed. Polynomial values change by
at most \(h\), and denominators, being units with bounded
inverses, keep norm one. This gives the same bound on all
fractions.

Now apply Theorem~\ref{gl:loglift} to \(Q_b|_{R_C}\)
with the added monomials \(u,b\) and their unchanged values
under \(\pi\). Its evaluated determinant norm is
\(j=|\pi(J)|=|J|\ge\epsilon(C)\) by
Theorem~\ref{mx:pushedvol} and centredness on monomials.
Likewise \(|\pi Q_b(n_i^C)|=|n_i^C|\), so every required
normalized change is at most \(\delta<j^2\).
The resulting point differs by at most \(\delta/j<1\)
absolutely on the ring and relatively on every branch,
hence is centred. Extend to \(B_1\) keeping \(a\) fixed
by the product-centre calculation above. Agreement on
\(R_C\) and the tuple gives agreement on \(B_0\) by unit
denominators. In particular
the stricter threshold \(\epsilon(C)^4\) works without any
additional estimate.
\end{proof}
\sectionbreakifneeded
\section{Relations after specializing the parameters}\label{mx:relations}

The letter extensions in Theorem~\ref{fr:actextend} may use
different scales. Even if these agree, the second letter in a
word can move the scale chosen for the first. There is a second
difficulty with the equations of Corollary~\ref{eq:wordflow}.
The parameter on the far side of a move is a root of a system
that may have zero differential. We carry all its roots at once
by taking a characteristic polynomial, and we rescale only
after the coefficients have been bounded. This gives a single
radius for the words and their equations, valid also at points
with a kernel.

\subsection{Descent with multiplicities}

Take a complete algebraically closed valued field \(\Omega\)
and use admissible maps and henselian functions in the sense of
\S\ref{fr:act}.

\begin{lemma}\ResultNode{Lemma}\label{mx:ffvalue}
Let \(E\) be a commutative algebra free of rank \(n<\infty\)
over \(A\), \(I\subset A\) an ideal, and \(h\) henselian on
\((E,IE)\). Over \((A,I)\) there is a monic polynomial of
degree \(n\) with henselian coefficients given by one system.
At every admissible \(\pi\) its roots are precisely the
\(h(\chi)\) for all extensions \(\chi:E\to\Omega\) of \(\pi\).

In particular for \(q\ge1\) this applies to the values of an
implicit function on all solutions of
\[
          Y_i^q+L_i(Y)=0\quad (1\le i\le m),
          \qquad L_i\in A[Y],\quad\deg L_i<q ,
\]
with \(n=q^m\).
\end{lemma}
\begin{proof}
Expand every equation, unknown and approximate solution in a
basis of \(E\) over \(A\). The Jacobian of the expanded system
is the block matrix for the old Jacobian acting on coefficient
vectors. Its residual inverse comes from the old residual
inverse, since \(IE\) is given by coefficient membership in
\(I\). Apply the expanded system at \(\pi\) and evaluate the
old output on this solution in \(E_\pi=E\otimes_{A,\pi}\Omega\).
The characteristic polynomial of multiplication by this output
\(H\) has the required implicit coefficients. Every extension
is bounded by integrality and small on \(IE\). Thus it takes
the coefficientwise nearby solution to the selected solution
and \(H\) to \(h(\chi)\). Finally \(H-z\) has singular
multiplication exactly when it is in some maximal ideal,
whose residue field is \(\Omega\). This also gives the
polynomial \(1\) in rank zero.

For the last assertion pull the presentation on
\((A[Y],IA[Y])\) to the quotient. Replacing \(Y_i^q\)
by \(-L_i\) strictly lowers total degree. If two indices
apply, reducing both indicated factors gives the same product
\(L_i L_j\) times the remaining monomial in either order.
Induct on degree to obtain a unique linear remainder.
It kills every monomial multiple of a relation and changes
a polynomial only by a sum of such multiples. Thus the
monomials with each exponent less than \(q\) form a basis,
even with nilpotents.
\end{proof}

Let \(K\) be nontrivially valued, \(V=K^\circ\). Suppose
\(c_j\) for \(j<n\) are henselian on
\((V[Z],\mathfrak m_V[Z])\), and every root of
\(T^n+\sum_{j<n}c_jT^j\) at one isometry \(P_0\) and unit
Gauss tuple \(z_0\) has norm at most \(b<|\varpi|\le1\),
\(\varpi\in K\). The coefficient bounds are \(b^{n-j}\)
by elementary symmetric functions with multiplicities.
Proposition~\ref{fr:actscale} with divisor \(\varpi^{n-j}\)
therefore gives one threshold less than one and for each
scale \(\nu\) of larger norm at most one a finite set of
bounded coefficients. On every subring \(R\subset V\)
containing that set one has residue-zero henselian functions
\(f_j\) such that for every isometric \(P\) and bounded \(z\)
\begin{equation}\label{mx:normalff}
 c_j(P,z)=P(\varpi)^{n-j}f_j(P|_R,P(\nu)z).
\end{equation}
Indeed take the maximum of the thresholds and the union of
the finite sets, with zero and the empty set for \(n=0\).

\subsection{Keeping the scales in the ring}

Use the local rings and boundaries before
Theorem~\ref{fr:actextend}, indexed by a preorder. Require
monomial denominators over each earlier ring. For refinement
we need only that from any index a finite set in \(K^\times\)
can be made monomial at a later index, with bounded entries
in the ring. In fact the proof of Theorem~\ref{fr:actextend}
uses just this property for its one list. Suppose the values
of \(K\) are dense, and an isometric \(k\)-point and unit
Gauss tuples over each such point in \(\Omega\) are available
in every finite arity. Fix finitely many henselian point
letters of arity \(e\) as in \S\ref{eq:specword}. Along a
chain write \(R_l\) for the \(l\)-th ring, starting at
\(R_0\), and \(E_l\) for the restrictions to \(R_0\) of
centred points on \(R_l\). A centred lift is unique. Each
fraction over an earlier ring has a denominator with exact
nonzero norm at the lift.

\begin{lemma}\ResultNode{Lemma}\label{mx:pivot}
Starting at any chart, one can construct any finite number
of steps as follows. At step \(l\), with all preceding scales
of norm at most \(r<1\), choose a scale \(\nu_{l,a}\) for
each letter \(a\) and a pivot \(\mu_l\) with
\[
 r<|\nu_{l,a}|<|\mu_l|<1,\qquad r<|\mu_l|.
\]
There are extensions \(T_{l,a}\) as in
Theorem~\ref{fr:actextend} from \(R_l\) to \(R_{l+1}\).
All new scales, their ratios to the pivot and every ratio of
a preceding scale to a new one belong to \(R_{l+1}\) with
exact norms at centred points. For each preceding scale \(x\)
and every admissible evaluation \(\alpha\) on
\(R_{l+1}[Z]\) we have
\begin{equation}\label{mx:tracked}
 T_{l,a}(\alpha)(x)=\alpha(x)u_{l,a,x}(\alpha)
\end{equation}
with \(u\) henselian of constant unit residue. Finite
monomial requests can depend on the starting chart of each
step and on its pivot.

One set of maps \(m_{a,s}\) on points of \(R_0\) works
for every \(\rho\) with \(\rho|\nu_{l,a}|\le1\) for all
steps and letters. For \(|s|\le\rho\), every centred \(\pi\)
on \(R_{l+1}\) and every extension at this scale,
\[
 m_{a,s}(\pi|_{R_0})=
 T_{l,a}(\pi,\pi(\nu_{l,a})s)|_{R_0}.
\]
In particular these maps take \(E_{l+1}\) into \(E_l\).
\end{lemma}
\begin{proof}
At the next step treat the letters successively. Starting
at the latest temporary chart, take the extension threshold
there and also the thresholds of
Proposition~\ref{fr:actscale} for the multipliers of all
preceding scales minus their constant unit residues, with
divisor one. Choose \(|\nu_{l,a}|\) above all these and \(r\)
but below one, and take the new temporary chart beyond the
extension threshold chart. Restrict the source of its
extension to \(R_l\), which retains centredness by the old
monomial expressions. Now choose the pivot above all new
letter scales and \(r\), below one. Refine once for all listed
elements, ratios, finite requests and multiplier coefficients,
including the residue units. This uses a chain of temporary
charts even when the preorder has no common upper bounds
for unrelated charts.

The multiplier functions thus obtained give
\eqref{mx:tracked} at the isometric point and
\(Z=P_0(\nu_{l,a})z_0\), with \(z_0\) unit Gauss. This
point is injective by the nonzero scale. The polynomial
ring is normal and the coefficient small ideal prime,
so Lemma~\ref{fr:actid} proves the identity everywhere
admissible.

More generally pull two extensions with common letter to a
common later ring, restricting their outputs to a common
earlier ring. If their scales are \(v,w\), \(w\ne0\),
\(|v|\le |w|\) and \(v/w\) belongs to the later ring, then
\begin{equation}\label{mx:twoscale}
                 T_v((v/w)Z)=T_w(Z)
\end{equation}
as functions there. Indeed the substitution preserves the
small ideal and the same injective test at \(Z=P_0(w)z_0\)
proves this on each element. This comparison still works
if \(v=0\) and the first extension has the field identity
at scale zero. It also works after selecting coordinates
of \(Z\) on one side when the field actions agree under
that selection. Define \(m\) using the unique first lift
and the first extension when available with bounded scaled
parameter, and by the identity elsewhere. Formula
\eqref{mx:twoscale} with \(v=\nu_{0,a}\), \(w=\nu_{l,a}\)
gives every asserted equality, including \(l=0\). Finite
length allows a common \(\rho>1\) also satisfying
\(\rho|\mu_l|\le1\) for all \(l\).
\end{proof}

\subsection{One generic test for all the relations}

A word applies letters successively, with parameters integer
linear in the entries of the indicated tuple. Assume a finite
list of exact word identities in \(Z\), valid at every isometric
point for bounded parameters. Also take finitely many pairs
of words in \(Z,Y\), with their own constraints
\begin{equation}\label{mx:powerrows}
      Y_i^q+L_i(Z,Y)=0\quad(1\le i\le m),
      \qquad \deg_Y L_i<q,\quad\deg L_i\le q ,
\end{equation}
with coefficients in \(V\). Suppose at one isometric point
\(P_0\) and unit Gauss tuple \(z_0\), for every solution \(y\)
the two word values differ by at most \(\eta|b|\) on every
\(b\in K\), with \(0\le\eta<1\).

\begin{theorem}\ResultNode{Theorem}\label{mx:relationtower}
Let \(D\) bound the word lengths. For any \(\eta'>\eta\)
and finite \(T\subset R_0\) one can choose the chain of
Lemma~\ref{mx:pivot} of any length at least \(D+1\), with
any finite requests at each source chart, and one radius
\(\rho>1\), with the following effects for parameters of
norm at most \(\rho\).
Exact identities hold on \(E_D\). The constraint coefficients
belong to \(R_{D+1}\). At every centred \(\pi\) there, for
every solution of the specialized constraints in the given
bounds, the two word outputs \(Q,Q'\) on the base point
\(\pi|_{R_0}\) satisfy
\[
\begin{aligned}
 |Q'b-Qb|&<1 &&(b\in R_0),\\
 |Q'b-Qb|&\le\eta' &&(b\in T),\\
 |Q'x-Qx|&\le\eta'|x| &&(x\text{ a base branch}).
\end{aligned}
\]
\end{theorem}
\begin{proof}
Choose \(\eta<|\varpi|<\min(1,\eta')\). Include \(\varpi\),
its products with the base branches and all constraint
coefficients in the first refinement, omitting zeros.
For \(D=0\) all words are empty and this suffices. Otherwise
construct \(D\) steps and write \(\mu=\mu_{D-1}\).

We first represent each word by a homomorphism on \(R_0\)
whose individual values are henselian over \(R_D[U]\), with
\(U\) of the same length as the whole parameter list.
Start with inclusion of \(R_D\), and apply the letters from
the top down, one per step. At each stage keep for every
scale \(x\) needed below a function \(u_x\) of constant
unit residue such that its current image is \(x u_x\),
initially with \(u_x=1\). For the next letter \(a\), at
level \(l\) with scale \(v=\nu_{l,a}\) and parameter rule
\(\lambda\), use its extension with current coefficients
and parameter
\[
                         (v/\mu)\,u_v\,\lambda(U).
\]
The ratio belongs to \(R_D\). The coefficient map sends small
elements to small elements and its residue homomorphism has
constant image. These properties persist since the next
residues are constant in the parameters. Implicit composition
is legitimate by the block Jacobian argument of
\S\ref{eq:specword}, applying the residue map also to the
approximate root and inverse witnesses. Multiply the remaining
\(u_x\) by the substituted factors in \eqref{mx:tracked}.
Restrict to \(R_0\) after the last letter. At
\(U=P(\mu)z\) over a field point with bounded \(z\) each
input is precisely the current image of \(v\) times
\(\lambda(z)\). Hence this represents the field word.
Likewise at \(U=\pi(\mu)z\) over a centred lift, it represents
the word in the \(m\)'s for every compatible common radius
bounding \(z\), since each intermediate point is centred
and sees the next scale. This includes shorter words and
survives further refinement. The exact identities follow
by Lemma~\ref{fr:actid}, testing at the scaled Gauss tuple.

Fix a constrained pair and \(b\in R_0\). Form the difference
of its representations over \(R_D[U,U']\). Apply
Lemma~\ref{mx:ffvalue} to this difference, replacing \(L_i\)
by
\[
    \sum_{\alpha,\beta} l_{i,\alpha,\beta}
           \mu^{q-|\alpha|-|\beta|}U^\alpha(U')^\beta ,
\]
where \(l_{i,\alpha,\beta}\) are its coefficients. This is
integral by the total degree bound. Write \(a_j\), \(j<n=q^m\),
for the resulting henselian coefficients over \(R_D[U]\).
Pull back to \(V[Z]\) by \(U=\mu Z\), obtaining \(c_j\).
At any isometry and bounded \(Z\) all original solutions
are bounded, since a largest coordinate of norm \(>1\)
would have its \(q\)-th power dominate every lower term.
Scaling the solutions by the image of \(\mu\) is a bijection
onto all solutions of the new equations, by homogeneity.
Thus the pulled-back polynomial has precisely the differences
of the field words as roots, including at the given Gauss
test where they are bounded by \(\eta|b|\). Consequently
\eqref{mx:normalff} holds for these coefficients for any
\(\varpi_b\) with \(\eta|b|<|\varpi_b|\le1\).

Use this conclusion for \(b\in T\) and finite affine
generators of the base model with \(\varpi_b=\varpi\),
and for every branch \(x\) with \(\varpi_x=\varpi x\).
Choose the next pivot \(\nu=\mu_D\) above all these
thresholds, including the finitely many sets required at
\(\nu\) in that refinement. Finish the requested length,
then fix \(\rho>1\) compatible with all pivots and scales.
On \(R_{D+1}[\Sigma]\) we have identically
\[
 a_j((\mu/\nu)\Sigma)=\varpi_b^{\,n-j}f_j(\Sigma).
\]
Indeed the ratio belongs to this ring and
\eqref{mx:normalff} proves equality at an injective scaled
Gauss point, so Lemma~\ref{fr:actid} applies. Now put
\(\Sigma=\pi(\nu)z\). The coefficient norms are bounded by
\(|\varpi_b|^{n-j}\) since \(\pi\) sees \(\varpi_b\).
The scaled solution \(\pi(\mu)(z,y)\) is bounded and solves
the homogeneous rescaling. Its difference is a root, hence
has norm at most \(|\varpi_b|\) by leading-term dominance.
This proves both finite bounds. On affine generators the
differences are strictly small, so they are strictly small
on the entire ring by the product rule for differences and
inversion of norm-one denominators.
\end{proof}

\subsection{Two henselizations under a change of point}

For a subfield \(F\) use \(F^{\rm h}\) as in
Lemma~\ref{eq:unitden}. It is a field inside the ambient
valued field, as the intersection of the separable algebraic
closure there with the metric closure. If \(M\subset F^{\rm h}\)
then \(M^{\rm h}\subset F^{\rm h}\). Indeed separability
persists over \(F^{\rm h}\) and is transitive, while successive
approximations of any prescribed accuracy give an approximation
in \(F\). Thus this operation is idempotent, preserves distances
to the field by density, is immediate by approximation to
relative error below one and commutes with ambient isometries.

For a bounded \(k\)-algebra \(B\) in an algebraically closed
valued field let \(H(B)\) be the image of the henselization
of \(B_w\) in the ambient valuation ring. This ring is henselian
as a target since monic polynomials split with integral roots.
The following facts explain precisely how the two operations
interact.

\begin{lemma}\ResultNode{Lemma}\label{mx:hensimage}
The ring \(H(B)\) consists of the elements of
\((B[\beta])_w\) for all selected roots \(\beta\) over \(B_w\)
as in Lemma~\ref{eq:unitden}. It contains the inverses of
its norm-one elements. If \(D\subset H(B)\) then
\(H(D)\subset H(B)\).

In a complete ambient field, a finite square implicit
presentation with evaluated data over \(F\) has its selected
solution in \(F^{\rm h}\). Conversely every unit of
\(F^{\rm h}\) of norm one is represented by a henselian
function over \(F^\circ\) with constant unit residue, also
after adjoining any number of unused parameters. At every
isometry of the coefficients it takes the uniquely determined
continuous image of that unit.
\end{lemma}
\begin{proof}
For the first assertion use the pointed \'etale
neighbourhoods with unchanged residue field defining the
henselization and their standard presentations near the
point \cite[Tags \stacks{04GN}, \stacks{00UE}]{Stacks}.
The monic equation has a simple root in the residue field
of \(B_w\), hence an approximate root in \(B_w\), and all
denominators used at that point have norm one. Conversely
the selected root arises in this way by inverting the
derivative and localizing at its prescribed residue.
The map into the valuation ring is local. Its image is
a henselian local ring, since a simple residual root for
a monic equation lifts by lifting the equation first to
the source. Hence \(D_w\) maps locally into this image
and the same description by simple roots proves the
inclusion. No injectivity of the henselization map is used.

Newton iteration over \(F\) puts the solution in its closure.
The differential of the system kills the coordinate
differentials by invertibility, so the field they generate
is finite separable by \cite[Tag \stacks{090W}]{Stacks},
which applies to finitely generated extensions. Conversely
use Lemma~\ref{eq:unitden} over \(F^\circ\), adjoining an
equation for the inverse denominator. That denominator is
a unit already at the approximate solution and its inverse
there supplies the extra initial coordinate. The resulting
Jacobian is block triangular with unit determinant.
The output at the approximate solution gives a norm-one
representative of the residue. Uniqueness of the root and
metric continuity give the transport formula.
\end{proof}

More generally for \(b\in H(B)\) this procedure gives an
implicit function over \(B_w\) which evaluates to \(\pi(b)\)
at the restriction of any bounded map \(\pi\) on \(H(B)\)
taking small elements to small elements. Indeed the images
of the root and inverse denominator solve the system with
the required reductions. This evaluation works even at
noninjective maps.

\subsection{The geometric words}

Henceforth \(k\) is perfect of characteristic \(p>0\),
\(K/k\) a nontrivially valued function field in \(\Omega\),
the valuation trivial on \(k\). Assume that over every
subfield of finite transcendence degree over \(k\) there
are finite Gauss tuples of arbitrary positive radii and
that isometric embeddings over \(k\) of such subfields
extend to ambient isometric automorphisms over \(k\).
Use a unit Gauss tuple \(a\), \(L=K(a)\), and
\(P_C=(R_C[a])_w\). Take finitely many isometries \(g_t\)
of \(\Omega\) over \(k\) fixing \(a\) and preserving
\(L^{\rm h}\) in both directions. A move at a tuple \(b\)
from a point \(P\) of \(K\) has output \(j g_t|_K\),
where \(j\) extends \(P\) and \(j(a)=b\). Use \(g_t^{-1}\)
for the reverse move. An extra letter \(A_l\) is a strict
one-parameter henselian point letter which realizes all
positive moves of one leading-term preserving family at
one specified coordinate of its tuple.

Write \(P\sim Q\) for nearness on field points, a common
relative bound below one on all nonzero elements. Suppose
given the following data, as supplied by
Corollary~\ref{eq:wordflow} in its setting.
\begin{enumerate}
\item The strict henselian letters \(\Theta_s,\Theta^-_s\)
of arity \(e\ge1\) are exact inverses on field points at
bounded parameters. They preserve nearness under parameter
changes of norm \(<1\), satisfy the additive law up to
nearness and move each point out of its near class at some
bounded parameter. The positive letter commutes up to
nearness with each leading-term preserving family, comparing
moves at a common legal tuple.
\item For each \(t\) the system
\begin{equation}\label{mx:liftrows}
 \psi_t(s,s')=\sum_{i=0}^d
      (B_{ti}s^{[p^i]}+D_{ti}(s')^{[p^i]})
\end{equation}
uses entrywise powers, integral matrices over \(L\),
\(D_{td}=1_e\), \(|\det B_{td}|=1\). At bounded \(s,s'\)
with \(|\psi_t(s,s')|<1\), applying \(\Theta_s\) after the
move from inclusion at \(a\) is near the move at \(a\)
from \(\Theta_{s'}\) of inclusion.
\end{enumerate}

\begin{proposition}\ResultNode{Proposition}\label{mx:fieldletters}
Extend the strict letters to \(L\) fixing \(a\) and write
\(\Phi_t^{\pm}\) for the letters induced there by \(g_t^{\pm1}\).
These are henselian point letters. The two inverse laws for
each pair hold in both orders, and the following pairs,
written in composition order, satisfy the hypotheses of
Theorem~\ref{mx:relationtower} with \(D=4,\ q=p^d\).
\begin{equation}\label{mx:fourwords}
\begin{array}{lll}
 \Theta_c\Theta_s & \Theta_{s+c} & (s')^{[q]}=0\\
 \Theta_s\Phi_t^+ & \Phi_t^+\Theta_{s'} & \psi_t(s,s')=0\\
 \Theta^-_{s'}\Phi_t^-\Theta_s\Phi_t^+ & 1 & \psi_t(s,s')=0\\
 \Theta_s A_l(c_1) & A_l(c_1)\Theta_s & (s')^{[q]}=0 .
\end{array}
\end{equation}
Here \(s,c\) are the two main blocks. Use parameter zero
for the families and pad the extra letters to arity \(e\)
by selecting the first coordinate.
\end{proposition}
\begin{proof}
For a strict letter write \(G_b\) for its residual-one
multiplier on \(b\). For \(f=\sum b_Ia^I\ne0\) use
\(\sum_{b_I\ne0}(b_Ia^I/f)G_{b_I}\).
The coefficients are bounded by Gauss equality and sum
to one. The new value is the polynomial on the moved
coefficients and unchanged tuple, with the original leading
term. This gives an injection and, by dividing multipliers,
the required letter on \(L\). Moreover any relative bound
\(<1\) for two input points on \(K\) persists on \(L\)
if they agree on \(a\), first on polynomials by the same
maximum formula, then on fractions.

For every isometric \(P:L\to\Omega\) put
\(\Phi_t^\pm(P)=P^{\rm h}g_t^{\pm1}|_L\), independently of
all parameters. The continuous extension \(P^{\rm h}\)
agrees with any ambient extension on \(L^{\rm h}\).
Apply Lemma~\ref{mx:hensimage} to \(g_t^{\pm1}(f)/f\).
This construction for a family requires no Gauss property.
The resulting letters preserve relative bounds by density
and isometry, and are inverses by uniqueness of continuous
extension. The strict inverse pairs cancel on both \(K\)
and \(a\).

Take \(s,c\) jointly unit Gauss over \(L\). The last
degree term on the right in \eqref{mx:liftrows} gives
exactly the pure powers of \eqref{mx:powerrows}. All
auxiliary solutions are bounded. Addition gives the first
comparison on \(K\), and the hypothesis at \(a\) gives
the second since \(\Theta_{s'}\) fixes \(a\) and extends
to an ambient isometry. Both comparisons extend to \(L\).
Apply the negative family and then the inverse strict
letter to obtain the third by preservation of nearness.

For the last comparison \(c_1\) is Gauss over \(L(s)^{\rm h}\).
Indeed clear denominators first, then approximate polynomial
coefficients by elements of \(L(s)\) to error below the
largest coefficient norm. By Lemma~\ref{mx:hensimage}
this field contains the image of \(L\) under \(\Theta_s\)
at inclusion. Complete \(c_1\), in the specified slot, to
a unit Gauss tuple over the compositum of \(L\) with this
image, of finite transcendence degree. The two field
points of \(K\) therefore admit realizations of the same
family at this tuple, by extending the two Gauss embeddings
to ambient isometries. The commutation hypothesis gives
the last comparison on \(K\), hence on \(L\). For each row
there are at most \(q^e\) solutions by the free basis in
Lemma~\ref{mx:ffvalue} and the Chinese remainder theorem.
The maximum of the finitely many bounds, including zero,
is the required single \(\eta<1\).
\end{proof}

\subsection{The six domains of the specialized maps}

At \(C_1\) write \(z=(x,y,W)\), \(n_i=x_i\) on the
branches and \(n_i=1\) elsewhere. Say \(Q\approx Q'\)
on \(P_{C_1}\) if they agree on \(a\), differ strictly
by less than one on every element of the ring and satisfy
\[
                    |Q'z_i-Qz_i|\le\theta |n_i|.
\]

\begin{theorem}\ResultNode{Theorem}\label{mx:lettertower}
Assume local monomialization and dense values for \(K\).
Fix \(C_1\) and \(\eta<\theta<1\), with \(\eta\) as in
Proposition~\ref{mx:fieldletters}. There are a top chart
\(C_*\ge C_1\), a radius \(R>1\), decreasing sets of
centred points \(L_0,\ldots,L_6\) on \(P_{C_1}\), and
maps on these points denoted by the same letters. Every
centred point of \(P_C\) for \(C\ge C_*\) restricts into
\(L_6\). For parameter norms at most \(R\) each letter
takes \(L_{i+1}\) into \(L_i\), fixes \(a\) on \(L_1\),
and the inverse laws hold on \(L_2\).

There is a condition \(\mathcal P_t(Q,s,s')\) with the
following properties.
\begin{enumerate}
\item The comparisons \eqref{mx:fourwords} hold for
\(\approx\) on \(L_3\), except that the commutator in the
third row is required on \(L_5\). The two family rows use
\(\mathcal P_t(Q,s,s')\) and the other two are unconditional.
\item For \(C\ge C_*\) and centred \(\pi\) on \(H(P_C)\),
put \(Q=\pi|_{P_{C_1}}\). Then
\[
         (\Phi_t^\pm Q)(f)=\pi(g_t^{\pm1}f)
                                   \qquad(f\in P_{C_1}).
\]
Every element evaluated here belongs to \(H(P_C)\).
The coefficients of \(\psi_t\) belong to \(P_C\) and their
images under \(g_t^{-1}\) belong to \(H(P_C)\). For arbitrary
parameters, vanishing of \(\pi(\psi_t)\) implies
\(\mathcal P_t(Q,s,s')\), and vanishing with each coefficient
first acted on by \(g_t^{-1}\) implies
\(\mathcal P_t(\Phi_t^- Q,s,s')\).
\item For every \(\nu\in K,\ |\nu|<1\), on every sufficiently
late \(C\ge C_*\), all monomial extensions of the original
strict letters from \(C_1\) at scale \(\nu\) agree on
\(R_{C_1}\) with the corresponding maps at every centred
point of \(P_C\), whenever \(|s|\le R,\ |\nu||s|\le1\).
The extension is evaluated at the point's value of \(\nu\)
times the parameter.
\end{enumerate}
\end{theorem}
\begin{proof}
Take the system \(P_C\) of Lemma~\ref{eq:prodcentre}.
Products have monomial denominators over earlier products,
and old boundaries remain monomial. All Gauss tests exist
by finite transcendence degree, and \(L\) contains the
dense values of \(K\). Apply Theorem~\ref{mx:relationtower}
with the comparisons \eqref{mx:fourwords}, length \(31\),
\(\eta'=\theta\), tests \(y,W\) and the nonzero coefficients
of the equations as requests at every step. Write \(B_i\)
for the resulting product rings, \(B_0=P_{C_1}\).
This construction works in any order-preserving relabelling
with the same rings and boundaries. We have compatible
extensions at all \(31\) steps, exact relations on \(E_4\)
and the near comparisons with equations over \(B_5\).

Take \(L_i=E_{5i}\). The level and inverse assertions follow
since a letter costs one step. On the first extension the
value function for each \(a_i\) equals \(a_i\) at a scaled
Gauss tuple and so identically by Lemma~\ref{fr:actid}.
If given an extension of scale zero satisfying the same
field agreement, specialize first at zero and test on the
coefficient ring alone. Thus \(a_i\) is fixed throughout the
relevant words. Define \(\mathcal P_t\) by existence of a
centred lift to \(B_5\) where the specialized system vanishes.
The equations on that ring are the original equations,
since the coefficient inclusions are injective. Apply the
near comparison using this lift for the two family rows.
For the other rows restrict a lift to \(B_5\) and put
\(s'=0\). All intermediate points remain in the domains
needed to fix \(a\), proving the stated \(\approx\) bounds.

Above the last ring use Lemma~\ref{eq:unitden} simultaneously
on the images under \(g_t^{\pm1}\) of finite affine
generators for \(R_{C_1}\) and on the inverse images of all
equation coefficients. These are bounded in \(L^{\rm h}\).
This gives \(C_*\) by Proposition~\ref{mx:cofinal}. All
later products restrict into \(E_{30}\), and
Lemma~\ref{mx:hensimage} supplies the same memberships
there. The images of the entire \(P_{C_1}\) belong to the
local henselization since \(a\) is fixed and all norm-one
denominators remain invertible. For \(f\in P_{C_1}\) compare
the first family extension at zero with the implicit function
of \(g_t^{\pm1}f\) over \(P_C\). They agree at inclusion,
hence everywhere by Lemma~\ref{fr:actid}. The evaluation
after Lemma~\ref{mx:hensimage} gives the formula of part 2.

Restriction of \(\pi\) to \(B_5\) gives the first
implication there. For the second, restrict to \(B_6\)
and apply the negative family extension at step five with
parameter zero. This gives a centred lift of \(\Phi_t^-Q\)
to \(B_5\). For every coefficient \(b\) of \(\psi_t\) its
value at that lift is \(\pi(g_t^{-1}b)\), by the identical
comparison of implicit functions at this step. This proves
the transformed implication.

Finally for fixed \(\nu\) and each first scale \(v\) arrange
in \(P_C\) the bounded ratio of these two scales, dividing
by the one of larger norm. If \(\nu=0\) there is no
monomial extension at that scale. Otherwise apply
\eqref{mx:twoscale} over the product, comparing on
\(R_{C_1}\) and selecting the first coordinate for the
extra letters. The field test works since the extended
actions restrict to the old ones. The larger scale has
its exact norm at every centred point, by the extension's
monomial condition for \(\nu\) or the first-level scale
condition for \(v\). Its product with the parameter is
bounded by the two radius inequalities. Substitution proves
part 3, simultaneously for all extensions, including when
a first scale is zero.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{mx:letterexist}
For a thick \(K\) of positive corank with local
monomialization, given an affine model \(A\), a finite
\(S_1\subset K^\times\) and \(0\le\theta_0<1\), one can
obtain Theorem~\ref{mx:lettertower} with monomial denominators
over \(A\) and \(S_1\) adapted on \(C_1\), and
\[
                     \theta_0<\theta<\epsilon(C_1)^4.
\]
This holds in particular in the real Hahn field with
algebraically closed residue field of infinite transcendence
degree over \(k\).
\end{corollary}
\begin{proof}
Discreteness would force corank zero by the argument after
Theorem~\ref{eq:zero}. Thus logarithmic values contain
arbitrarily small positive steps and are dense. First
obtain denominators over \(A\), then by \eqref{mx:inf}
dominate so that \(\epsilon(C_1)^4>\max(\theta_0,\eta)\),
then impose the finite adaptations by
Proposition~\ref{mx:cofinal}. Neither the inequality nor
the denominators are lost. Choose \(\theta\) strictly
between the two bounds. Equivalently one may assume
positivity of \(\epsilon\) somewhere, by the derivation
bound in \eqref{mx:inf} and Proposition~\ref{eq:thick}.

The Hahn field is complete and algebraically closed by
\S\ref{fr:hahn}. Finite transcendence degree leaves enough
independent residues for the Gauss tuples of
Proposition~\ref{fr:gaussweights}. It also leaves equal
infinite transcendence degrees on both sides of any given
residue isomorphism between the two subfields. Extend that
isomorphism by bases and algebraic closure, then apply
Proposition~\ref{gl:liftres}.
\end{proof}

\subsection{One radius before the second finite set}

Assume the following group law for each family. There is a
bounded tuple \(c\in K^N\), \(N=\#a\), such that at two
jointly unit Gauss tuples \(a',a''\) over \(K\), moving
inclusion successively at \(a',a''\) gives a point near the
single move at
\[
                         b=a'+a''+ca'a''
\]
with coordinatewise operations. Write \(Q_1,Q_2\) for the
successive points and \(Q_3\) for the single move.

\begin{lemma}\ResultNode{Lemma}\label{mx:lawpoint}
One can choose all three moves with realizing isometries
\(j',j'',j_b\), the first and third fixing \(K\), the
second extending \(Q_1\), and
\[
  Q_2(K),Q_3(K)\subset K(a',a'')^{\rm h},\qquad
       |Q_2 f-Q_3 f|\le\eta_t |f|\quad(f\in K)
\]
for some \(0\le\eta_t<1\).
\end{lemma}
\begin{proof}
The tuple \(b\) is unit Gauss. Substitution into any polynomial
of norm one has norm at most one and specializes at \(a''=0\)
to that same polynomial in the first block. Gauss equality
for the joint tuple therefore gives norm one. Extend the two
Gauss embeddings sending \(a\) to \(a'\) and \(b\) to
obtain \(j',j_b\). In particular
\(Q_1(K)\subset K(a')^{\rm h}\). The second tuple remains
Gauss over this latter field by denominator clearing and
approximation as in Proposition~\ref{mx:fieldletters}.
Thus \(Q_1\) together with \(a\mapsto a''\) extends to
\(j''\). Each image is contained in the henselization of
its starting field image with the prescribed tuple adjoined.
Idempotence gives both inclusions. Apply the group law
to these actual moves and use isometry for the right hand
side. The argument allows empty tuples and only needs finite
transcendence degree for the ambient extensions.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{mx:fourcharts}
Keep the data of Theorem~\ref{mx:lettertower}, assuming
\(\theta<\epsilon(C_1)^4\), and choose witnesses of
Lemma~\ref{mx:lawpoint} for the families with all \(c_i\)
in \(R_{C_1}\). Let \(\varpi,\nu_A\in K^\times\) satisfy
\(\eta_t\le|\varpi|\le\theta\) for every family,
\(|\nu_A|<1\). Fix \(0\le r_A\le R\), \(r_A|\nu_A|\le1\),
such that each extra letter has a monomial extension at
\(\nu_A\) on every sufficiently late chart adapted to it.

For every finite \(S_2\subset K^\times\) there exist
\[
 C_1\le C_2\le C_3\le C_4,\qquad
 0<|\nu_2|<|\nu_3|<|\nu_4|<1,\qquad 1<\rho\le R
\]
with the following properties.
\begin{enumerate}
\item On \(C_2\) adapt \(S_2,\nu_A,\varpi\). At
\(C_i\), \(i=2,3,4\), the scale \(\nu_i\) is adapted,
\(\rho|\nu_i|\le1\), and \(\nu_{i-1}/\nu_i\in R_{C_i}\)
for \(i=3,4\). From \(C_{i-1}\) to \(C_i\) there are
monomial extensions \(T_i^\pm\) of the two flow letters
at \(\nu_i\), with only the positive one needed at \(i=4\).
There are extensions \(T_A^l\) from \(C_1\) to \(C_2\)
at \(\nu_A\). All have the strict multiplier conclusions
of Theorem~\ref{fr:actextend}.
\item All conclusions on levels, comparisons, equations
and family evaluations of Theorem~\ref{mx:lettertower}
hold with top \(C_2\), flow radius \(\rho\) and extra
radius \(r_A\). The maps on \(R_{C_1}\) agree with
\(T_2^\pm,T_A^l\) at each centred point of \(P_{C_2}\)
after the indicated rescalings. On field points
\(\Theta_0 P\sim P\), and some bounded parameter moves
inclusion out of its near class.
\item There is \(C_1\le C\le C_2\) with
\[
\begin{aligned}
 g_t(R_{C_1})&\subset H(P_C),&
 g_t(R_C)&\subset H(P_{C_2}),\\
 g_t(x)/x&\in H(P_{C_2})&& (x\text{ a branch of } C).
\end{aligned}
\]
For each family's witnesses the two outputs \(Q_2,Q_3\)
differ strictly by less than one throughout \(R_{C_1}\),
and on its coordinates
\begin{equation}\label{mx:lawratio}
   \frac{Q_2(z_i)-Q_3(z_i)}{\varpi n_i}
           \in H\big((R_{C_2}[a',a''])_w\big).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Take \(C=C_*\). For the second whole-ring inclusion request
the images of affine generators of \(C\), in addition to
all branch quotients. They are bounded in \(L^{\rm h}\).
Theorem~\ref{mx:lettertower} already gives the first
inclusion. Each quotient in \eqref{mx:lawratio} belongs
to \(K(a',a'')^{\rm h}\) by Lemma~\ref{mx:lawpoint} and
has norm at most one since \(|z_i|\le|n_i|\).
Lemma~\ref{eq:unitden} makes all these finite memberships
eventual. Invert norm-one images in \(H(P_{C_2})\) to
obtain the entire second ring. The strict difference
on \(R_{C_1}\) follows from \(\eta_t<1\).

Include these conditions, the eventual extra extensions
and the comparison threshold of part 3 of
Theorem~\ref{mx:lettertower} for \(\nu_A\).
Apply Proposition~\ref{mx:cofinal} from \(C_1\) for
both flow letters, adjoining also the comparison threshold
for the chosen \(\nu_2\) and requiring \(S_2,\nu_A,\varpi\)
adapted. This gives \(C_2\). Repeat from \(C_2\), then
from \(C_3\), with lower bounds \(|\nu_2|,|\nu_3|\)
respectively and the requested ratios. Set
\(\rho=\min(R,|\nu_4|^{-1})\). The comparisons with all
extensions now apply at the two respective radii.
Restriction of the parameter domains retains every word
comparison, using \(c\) in the last row only for the extra
letter. Centred points restrict through the top chart, so
all level and coefficient conclusions persist. On field
points apply the inverse at zero to
\(\Theta_0\Theta_0P\sim\Theta_0P\). Nontriviality at
inclusion is one of the given flow properties.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{mx:fourbase}
Under Corollary~\ref{mx:letterexist} and the group laws,
fix \(A,S_1\), a number \(r_0>1\) and a finite
\(D\subset K^\times\) with \(|d|r_0<1\) for every \(d\in D\).
One can choose \(C_1,\nu_A\) and
\(1<r_A=|\nu_A|^{-1}\le r_0\) before \(S_2\), obtaining
Theorem~\ref{mx:fourcharts} for every \(S_2\), with
\(D/\nu_A\) also adapted on \(C_2\). The first chart retains
the denominators over \(A\) and adaptation of \(S_1\).
Any prescribed property of the original flow pair persists.
In particular for Corollary~\ref{eq:wordflow} both letters
fix all its common semi-invariants simultaneously.
\end{corollary}
\begin{proof}
Choose the group-law witnesses first. Add all nonzero
\(c_i\) to \(S_1\) and take \(\theta_0\) to be the maximum
of zero and the \(\eta_t\). Corollary~\ref{mx:letterexist}
puts \(c_i\) in the base ring and gives \(\theta>\theta_0\).
Choose \(\theta_0<|\varpi|<\theta\), then take \(|\nu_A|\)
strictly between one and the maximum of \(R^{-1},r_0^{-1}\)
and the extra extension thresholds at this base chart.
These choices use density only. Now \(|d/\nu_A|<1\)
and all requirements on \(\nu_A,r_A\) hold, independently
of \(S_2\). Apply the theorem to \(S_2\cup(D/\nu_A)\).
The flow pair has not changed at any step.
\end{proof}
\sectionbreakifneeded
\section{Descent of the translated disc}\label{mx:discsection}

A point on the translated chart carries a generic parameter.
The proposed centre on the original field cannot use that
parameter. We first remove it from the stability test.
Then we compute an entire ball at one translate. The freedom
to change the generic translate in Proposition~\ref{fr:actdisc}
will supply the corrections for all the other families.

\subsection{Removing parameters from a local test}

Use either \(H\) of Lemma~\ref{mx:hensimage}, or the local
sharp ring \(\mathcal H_\gamma\) of \S\ref{fr:sharp} over an
\(F\)-finite ground \(\gamma\) of characteristic \(p>0\).
Write \(H_\gamma\) for the chosen operation, using the
indicated ground for coefficients of formal series only in
the second case. The ambient field is complete for the
following lemma. We use ordinary implicit functions for
the first case, so it suffices there to have an ambient
henselian valuation ring. For a normal local domain \(R\)
at the valuation centre the map of the ordinary henselization
into the ambient field is injective. Indeed the source is
a normal domain by \cite[Tag \stacks{06DI}]{Stacks}, with
generic fibre algebraic by \cite[Tags \stacks{04GN},
\stacks{00U3}]{Stacks} applied to its \'etale stages. That
fibre is therefore a field. Thus a polynomial identity over
\(\operatorname{Frac}R\) on such a value, after clearing
denominators, already holds in a finite pointed \'etale stage
by filteredness. The chart rings of Lemma~\ref{eq:liftchart}
and their Gauss products are normal Noetherian local domains
by regularity and Lemma~\ref{eq:prodcentre}.

\begin{lemma}\ResultNode{Lemma}\label{mx:gaussremove}
Suppose \(R\subset L\) is a bounded subring of a valued field,
contains the inverses of its norm-one elements, and has
infinitely many distinct residues. Let \(c\) be unit Gauss
over \(L\). A local implicit value over \((R[c])_w\) which
lies in the metric closure of \(L\) belongs to \(H_\gamma(R)\).
In the series case assume \(\gamma\subset R\). It suffices
to have a presentation over any subring of \((R[c])_w\),
using its small ideal, with a residual inverse Jacobian
witness.
\end{lemma}
\begin{proof}
Choose expressions for the finitely many coefficients, initial
coordinates and inverse determinant witness as fractions
with norm-one denominators in \(R[c]\). Each reduced
denominator is a nonzero polynomial, so one \(c_0\in R\)
keeps them all of norm one. On the algebra over \(L\)
generated by \(c\) and these inverse denominators evaluation
at \(c_0\) is contractive, by the Gauss maximum. Thus it
extends continuously to the closure and fixes every element
of the closure of \(L\). All implicit values in question
lie in this closed algebra. Indeed the initial data lie
there, limits of series at small arguments stay there and
the Jacobian determinant is invertible there by geometric
inversion using the supplied witness, also at each successive
Newton approximation. The evaluation preserves all residual
tests, commutes with the iterations and takes the output to
the selected output over \(R\). Since it fixes that output,
the assertion follows. In the polynomial case this last
system gives ordinary henselization membership by the
pointed \'etale description in Lemma~\ref{mx:hensimage}.
\end{proof}

For a chart \(R\) over \(\gamma\) and a unit Gauss tuple
\(a\) over \(K=\operatorname{Frac}R\), put
\(S=H_\gamma((R[a])_w)\). Consider the condition
\begin{equation}\label{mx:M}
     g(R),\,g^{-1}(R)\subset S,\qquad
              g(x_i)/x_i\in S \quad\text{for all branches}.
\end{equation}

\begin{proposition}\ResultNode{Proposition}\label{mx:presring}
Suppose \(g\) is an ambient isometric automorphism fixing
\(a\), with \(\sup_{d\in\gamma}|g(d)-d|<1\) in the
series case. Then \eqref{mx:M} is equivalent to
\(g(S)=S\) together with the same branch ratios, and
passes to every toric refinement. If \(a\) is nonempty
and \(g^{\pm1}(K)\subset\overline{K(a)}\), the test
\eqref{mx:M} is equivalent to the test after adjoining
any further joint unit Gauss tuple \(c\), even using an
arbitrary automorphism on that side agreeing in both signs
on \(K\). No thickness is required.
\end{proposition}
\begin{proof}
In the ordinary case the two signs carry \((R[a])_w\)
into \(S\) by norm-one inversion. Lemma~\ref{mx:hensimage}
applied to each image proves equality. The same argument
works in the series case with an extra substitution.
Both signs \(h\) satisfy the same bound on the ground.
For a \(p\)-basis \(v\) there put \(U=h(v)-v\in S\).
In every transported series replace \(h(d)\) on coefficients
by \(T_v(d)(U)\), the Taylor expansion of
Lemma~\ref{fr:transport}. This gives a single ground
series in the original small arguments and \(U\).
Compose with presentations for \(U\), the finitely many
other coefficients and the initial and inverse data.
The block Jacobian has the original transported diagonal
block modulo small elements and invertible auxiliary
blocks. This gives membership in \(S\), which is closed
under norm-one inversion by adjoining the equation for
the inverse. Conversely \(R\subset S\).

For the inverse ratio use \(g^{-1}((g(x_i)/x_i)^{-1})\).
Both signs on new branches thus have ratios given by
Laurent products of units. The refined ring is generated
by the new branches over the old ring up to norm-one
localization. This proves persistence, since the new
implicit ring contains \(S\). Such refinements may in
particular adapt a finite set of monomials and all their
pairwise ratios by Lemma~\ref{gl:adapt}, retaining \(y,W\)
and all earlier denominators.

Finally all the tested elements are in
\(\overline{K(a)}\). Remove the extra variables one at a
time by Lemma~\ref{mx:gaussremove}. Powers of a single original
Gauss parameter have distinct residues and remain available
throughout. The reverse inclusion uses the old presentations
unchanged. This last argument uses only the specified
equalities on \(K\).
\end{proof}

\subsection{Genericity through inseparable equations}

\begin{lemma}\ResultNode{Lemma}\label{mx:tiny}
Write \(P_A(x)=\sum_{i=0}^d A_i x^{[p^i]}\), \(q=p^d\),
for square matrices of size \(e\). Over an algebraically
closed field this map is surjective if \(A_d\) is invertible,
even for an integer \(p\ge2\) unrelated to the characteristic.
In characteristic \(p>0\) suppose \(A\) integral with
\(|\det A_d|=1\). Given
\[
        P_{A^0}(z_0)+P_{B^0}(x)=0,\qquad
                      |x|,|z_0|\le r^{-1},\quad 0<r<1,
\]
and coefficient changes from \(A^0,B^0\) to \(A,B\)
strictly below one, one can correct \(z_0\) by less than
\(r^{-1}\) to solve the new equation at the same \(x\).

If \(B\) too is integral with unit top determinant, the
solutions satisfy, for \(|u|=r\) and any coefficient field
\(F\) containing the system and \(u\),
\[
   uz\ \text{unit Gauss over }F
     \quad\Longleftrightarrow\quad
   ux\ \text{unit Gauss over }F.
\]
\end{lemma}
\begin{proof}
Multiply by \(A_d^{-1}\). Each fibre algebra of the map
has dimension \(q^e>0\) by Lemma~\ref{mx:ffvalue}, hence
a rational point. In the normed setting the adjugate gives
\(|A_d v|=|v|\). Consequently \(|P_A(v)|=|v|^q\) for
\(|v|>1\). The new error has norm strictly below \(r^{-q}\).
Solve for its negative under \(P_A\). Every solution has
norm \(<r^{-1}\), and addition makes the correction.
For the last assertion if either tuple is bounded by
\(r^{-1}\) then so is the other. Multiply by \(u^q\)
and reduce. Only the two invertible top matrices remain.
Thus the reduced tuples of \(q\)-th powers are related by
an invertible linear transformation. Algebraic independence
is unchanged in both directions by taking these powers.
It characterizes unit Gauss by reduction after division
by a largest coefficient.
\end{proof}

\subsection{The two sets of centres}

We give the return with moving ground and sharp rings.
Use the four charts, evaluations and signed maps of
\S\ref{gl:specialize}, with the level laws, equations and
comparisons of Theorem~\ref{mx:fourcharts}. Thus use the
same point assertions with \(\mathcal H_\kappa\) for
\(H\), allowing ground series as in \S\ref{gl:specialize}.
Here \(\kappa\) denotes the \(F\)-finite trivially valued
ground of that section. The ambient field is the large
Hahn field of \S\ref{fr:sharp} over the prime field.
The starting field \(K/\kappa\) is small, finitely
generated and thick. Use the notation
\[
 \begin{gathered}
  R_i=(B_i)_v,\qquad A_i=(R_i[a])_v,\qquad
  H_i=\mathcal H_\kappa(A_i),\\
  w=(u,b),\quad F=K(w),\quad
  r=|u|,\quad \rho^{-1}<r<1,\quad \beta=s_*/u,\\
  \eta=Q(\kappa),\quad
  \mathcal R=(R[a])_v,\quad
  E=\mathcal H_\eta((R[a,v])_v).
 \end{gathered}
\]
In \(R_1,\ldots,R_4\) the subscript enumerates charts.
The separate ring \(R\) is the chart of the moved field
\(Q(F)\). The subscript on a localization denotes the
valuation centre, and \(v\) inside a parameter list denotes
the fresh unit tuple. Recall the data that enter the proof.

\begin{enumerate}
\item The tuple \(a\) is unit Gauss over \(K\),
\((u,s_*,v)\) jointly Gauss over \(K(a)\) of radii
\((r,1,1)\), \(Q\) fixes \(w\) and on \(R_3\) is the
fourth evaluation at \(\nu_4\beta\). The field \(Q(K(u))\)
is thick, \((a,v)\) is unit Gauss over it, and \(b\) is
Gauss of positive radii below one over the compositum of
that field with \(K(a,u,s_*,v)\). Both \(F,Q(F)\) are
thick by Proposition~\ref{eq:thick} and the coefficient
maximum, grouping exponents modulo \(p\) as in the proof
of Theorem~\ref{eq:ballstable}.
\item The chart \(R\) has monomial denominators over
\(Q(B_1[w])\). It contains \(Q(R_3)\) with branches
monomial there, and \(w,Q(\nu_3)/u\) are integral
monomials. In particular \(Q(\nu_2)/u\in R\) by the
ratio of scales. Every \(Q(f)\) for \(f\in\mathfrak m_3\)
is divisible by the product of the branches of \(R\),
where \(\mathfrak m_3\) is the maximal ideal of \(R_3\).
\item The transition isometry \(g\) of
\S\ref{gl:specialize} fixes \(a,v,w\), is uniformly
close to identity on \(\eta\), satisfies \eqref{mx:M}
on \(R\) with parameters \((a,v)\), and on \(Q(R_1)\)
has the two presentations \((**)\) there. It suffices
that it agree on \(Q(K(u))(a,v)\) with such transition
values and fix \(b\), with stability on the enlarged chart.
Indeed the inverse values belong to the closure of this
field by their presentations, and agreement on a field
continues to its metric closure.
\end{enumerate}

A point \(P\) consists of a map on \(A_1\) and an external
tuple \(w(P)\). The levels impose the corresponding levels
on the map and the exact norms on the tuple. The moves
leave the tuple unchanged, and \(\approx\) requires its
equality. Let \(I\) be inclusion with tuple \(w\), \(I'\)
the point given by \(Q\) on \(R_1\), fixing \(a,w\).
Take \(E_0,E_1\) to consist of the respective translates
of \(I,I'\) by ambient isometries fixing \(a\).
At either kind of point write \(F_P\) for the field
generated by its map values and external tuple, and
\(u(P)\) for its first tuple entry. Call \(s\) generic
there if \(u(P)s\) is unit Gauss over \(F_P\). This is
equivalent to testing polynomials over the point algebra by
clearing denominators. Congruence means \(r|s-t|<1\).

A lift to \(\mathcal R\) is a centred point there with
values on \(Q(R_1),a,w\) prescribed by \(P\), as in
Lemma~\ref{gl:shiftidentify}. Take \(B(P)\) to consist
of \(P\) and all points with lifts in a common relative
ball with a lift of \(P\), using the uniform absolute and
strict relative branch bounds of \S\ref{gl:specialize}.
Assume close moves lift, meaning that from any such lift
and any \(\approx\)-neighbour one can find a lift of
the neighbour in the same relative ball. This is exactly
the use of Corollary~\ref{mx:closelift} when its determinant
and coordinate hypotheses hold. Keeping the lifting
hypothesis explicit allows arbitrary charts \(R\) with
this property.

\begin{proposition}\ResultNode{Proposition}\label{mx:dynamic}
The preceding points, balls and moves satisfy the hypotheses
of Proposition~\ref{fr:actdisc}, with
\(G_0=\{s:|s|\le\rho\}\) and \(G_1=\{s:r|s|<1\}\).
In particular for \(P\in E_1\), \(s\) generic there,
\(s'\equiv s\), one has
\[
                      \Theta_{s'}B(P)=B(\Theta_sP).
\]
The common generic parameter condition and this last equality
do not require the lifting hypothesis.
\end{proposition}
\begin{proof}
A centred lift is unique by the monomial denominators over
\(Q(B_1[w])\), followed by adjoining \(a\) and inverting
norm-one denominators. Thus two meeting relative balls give
the same class by the ultrametric inequalities. Equality
accounts for points without lifts. Every point with a lift
lies in \(L_6\) by Lemma~\ref{gl:shiftidentify}, the
monomial tuple and the top chart condition. The same holds
for \(E_0\) directly. The assumed lifting gives absorption
of the comparisons. Both subgroups, congruence invariance
of genericity by residue, and the level and composition rules
follow from the bounds and the four charts.

At \(I\) the parameter \(\beta\) is generic and
\(\Theta_\beta I=I'\) by Lemma~\ref{gl:letterinverse}.
At any \(P=jI\) and generic \(s\), extend the Gauss
identification over \(F_I\) sending \(s_*\) to \(u(P)s\)
and the coefficients by \(j\). Lemma~\ref{fr:large}
applies since \(K\) is small and only finitely many entries
are adjoined. Evaluation of the finite presentations commutes
with this isometry, giving \(\Theta_sP\in E_1\).
For two generic \(s,s'\) there, take \(y\) unit Gauss over
the compositum of the fields of \(P,\Theta_sP,\Theta_{s'}P\)
with \(s,s'\). All are small by the same cardinal bound.
Put \(t=y/u(P)\). Then \(t,t-s,t-s'\) have the required
genericities by bounded translations in this larger field.
For the reverse difference,
\(F_{\Theta_tP}\subset\overline{F_P(y)}\) by the second
presentation evaluated at \(j(\nu_2)t\). Newton iteration
and the series limits occur inside that closed field.
The joint Gauss tuple \((u(P)s,y)\) over \(F_P\) therefore
makes \(u(P)s-y\) unit Gauss over \(F_{\Theta_tP}\),
by clearing denominators, approximating coefficients and
translating over the larger closed field.

It remains to treat \(P\in E_1\). Its unique lift is the
restriction of some isometry \(j\). Choose this isometry
on \(Q(F)(a)\) with \(j(v)=u(P)s\), possible by genericity
since \(F_P=j(Q(F)(a))\). By Proposition~\ref{mx:presring},
\(g(E)=E\), with norm-one multipliers on branches for both
signs. For any centred \(\sigma\) on \(E\) over a point
\(D\), with \(\sigma(v)=u(D)t,\ |t|\le r^{-1}\), we have
\begin{equation}\label{mx:gtransport}
                   \sigma g\ \text{over }\Theta_t D.
\end{equation}
Indeed Lemma~\ref{gl:shiftidentify} evaluates the formula
\((**)\) for \(g(Qf)\), \(f\in R_1\), at precisely this
parameter. Its coefficients and variables belong to the
sharp ring by \(Q(\nu_2)/u\in R\). The ground is carried
onto \(\eta\), so the implicit evaluations agree, and the
remaining generators \(a,w\) are fixed. In particular
\(jg\) gives \(\Theta_sP\in E_1\).

For \(D\in B(P)\), extend its lift to \(E\) with
\(\sigma(v)=u(D)s'\). These prescribed entries differ
from \(j(v)\) by less than one, since \(u\) is monomial
and
\[
 |u(D)s'-u(P)s|\le
          \max\{r|s'-s|,\ |s|\,|u(D)-u(P)|\}<1 .
\]
Indeed extend by polynomial evaluation and unit inversion
on the Gauss product, then by Lemmas~\ref{gl:adicvalue}
and~\ref{gl:adiclipschitz}, after applying \(j^{-1}\).
A finite model for \(R\) over \(\eta\) is supplied by
Corollary~\ref{mx:grounded} and the product is thick.
The uniform bound below one persists on the whole ring.
Precomposition by \(g\) preserves that bound, and also
the relative inequalities since each branch goes to itself
times a unit. Thus \eqref{mx:gtransport} proves inclusion.

Conversely for \(D''\in B(\Theta_sP)\) extend its lift
near \(jg\) with values \(u(D'')s'\) on \(v\).
The same estimate applies since \(g\) fixes \(u,v\).
Precompose this extension by \(g^{-1}\) to obtain a
lift near \(j\) of some \(D\in B(P)\). The prescribed
values still equal \(u(D)s'\). Formula~\eqref{mx:gtransport}
gives \(\Theta_{s'}D=D''\) exactly.
\end{proof}

\subsection{A simultaneous return to the first chart}

In the following argument \(a\ne\varnothing\). For each
desired old family let \(h\) be an extension of \(g_t|_{K(a)}\)
to an isometry fixing \(w\). Such extensions exist by
the Gauss maximum, since \(g_t^{\pm1}K\subset
\overline{K(a)}\). We use the following symmetries upstairs.
\begin{itemize}
\item A matching isometry \(h_1\) fixes \(w,a,v\), is
uniformly close to identity on \(\eta\), and satisfies
\eqref{mx:M} on \(R\) for \((a,v)\). Both
\(h_1^{\pm1}(Qf)\), for \(f\in R_1\), are the evaluations
of \(g_t^{\pm1}f\in H_2\) at the point \(Q\) on \(R_2\)
fixing \(a\). The isometry downstairs is uniformly close
to identity on \(\kappa\).
\item There is an ambient isometry fixing \(Q(K),a,v\)
sending \(u\) to \(u(1+d)\) for some coordinate \(d\) of
\((a,v)\). For every isometry fixing \(Q(K),a\) and
multiplying each coordinate of \(w\) independently by
one of \(1,1+a_l\), assume \eqref{mx:M} on \(R\) with
parameters \(a\). Call the corresponding transformations
over \(K\) below the torus maps.
\end{itemize}
As for the transition, it suffices to have an extension
agreeing on \(Q(K(u))(a,v)\) with the matching isometry
before adjoining \(b\). The inverse images on \(Q(R_1)\)
already lie in the closure of this field by the given
evaluation formula. On the original side \(h^{-1}\)
agrees with \(g_t^{-1}\) on \(K(a)\) by the same argument,
using the two signs on \(R_1\) and taking fractions.

\begin{lemma}\ResultNode{Lemma}\label{mx:discball}
Suppose a chart \(C\) on \(F\) contains \(R_2\), takes
its branches to monomials and represents \(\mathcal D(I)\)
as follows. Put \(S_0=\mathcal H_\kappa(C)\). Membership
means \(|P(a)-a|<1\) and the existence of a ball point on
\(S_0\) giving \(P\) on the common elements of \(A_1\)
and the values of \(w(P)\) wherever the entries of \(w\)
belong to \(S_0\). Then \(w\subset S_0\). For every
\[
 \pi\in\mathcal B(\mathcal H_\kappa((C[a])_v)),
\]
each \(h\) as above or torus map, and each sign, there
is a single \(\pi''\in\mathcal B(S_0)\) such that
\[
        \pi(h^{\pm1}f)=h^{\pm1}(\pi''f)\qquad (f\in R_1[w]).
\]
In particular one point gives all the norm identities on
any prescribed subalgebra of \(R_1[w]\).
\end{lemma}
\begin{proof}
If an entry of \(w\) were missing from \(S_0\), replacing
its value at \(I\) by zero would satisfy the stated
description using inclusion, contradicting the prescribed
norms on \(L_5\) in Proposition~\ref{fr:actdisc}.
The common elements form just \(R_1\) by the coefficient
argument of Lemma~\ref{gl:originalball}, since
\(S_0\subset\overline F\).

\paragraph{Nearby evaluations.}
Postcomposition by any ambient isometry \(j\) fixing \(a\)
takes \(\mathcal D(I)\) onto \(\mathcal D(jI)\).
It transports generic parameters and relative balls by
definition. At the centre and the points of its translated
ball the maps have centred second-chart lifts by
Lemma~\ref{gl:shiftidentify} or by inclusion. Thus the
second presentations commute with postcomposition when
the parameters are also transported. Apply this to the
inverse description in Proposition~\ref{fr:actdisc} and
repeat with \(j^{-1}\). Every point of \(\mathcal D(jI)\)
now extends in its chart component to a centred point on
\(H_2\) uniformly near \(j\). Indeed return first to
\(I\), restrict a representing point to \(R_2\), adjoin
the prescribed images of \(a\), then extend by
Lemmas~\ref{gl:adicvalue} and~\ref{gl:adiclipschitz}.
The old branches are monomial, the extra entries change
by less than one, and \(K(a)\) is thick. Return by \(j\).

\paragraph{The family equations.}
On \(E_0\), \(\Phi_t^\pm(jI)=jh^{\pm1}I\) by the
evaluation property. The fields \(F_I\) and \(hF_I\)
have the same closure, by the two image inclusions just
proved and fixation of \(a,w\). Unit Gauss tests survive
passage to the closure. Consequently for any solution
of \(\psi_t(s,t_0)=0\), \(s\) is generic at \(hI\) if and
only if \(t_0\) is generic at \(I\), by Lemma~\ref{mx:tiny}
with \(F_I=K(a,w)\). This conclusion applies after
transporting all data by \(j\).

At \(P=jI\) choose \(s\) generic at \(\Phi_t^+P\)
and solve the transported system for \(t_0\), now generic
at \(P\). At every point of \(\mathcal D(P)\), evaluate
the coefficients at the nearby \(H_2\)-point just obtained.
They differ by less than one. Keeping \(s\) fixed,
Lemma~\ref{mx:tiny} changes \(t_0\) by less than \(1/r\)
to a solution, since the right leading matrix is identity.
This gives \(\mathcal P_t\) at the new point and hence the
first comparison of Corollary~\ref{fr:actcompat}.

For the inverse direction start with a generic \(t'\)
at \(\Phi_t^-P\), solve at \(P\) with coefficients first
acted on by \(g_t^{-1}\) and then by \(j\), and obtain
a generic \(s_0\) at \(P\). Indeed these are the original
coefficients evaluated at \(jh^{-1}\). All transformed
coefficients belong to \(H_2\), and the left leading
determinant and its inverse are units there. Thus at
nearby points one can keep \(t'\) fixed and correct
\(s_0\) by less than \(1/r\). The transformed implication
in Theorem~\ref{mx:lettertower} gives the constraint at
the negative family image. The second row of
\eqref{mx:fourwords} there, followed by cancellation of
the opposite signs in the first argument, gives precisely
the second comparison of Corollary~\ref{fr:actcompat}.
The initial points are in \(L_5\) or higher, so the needed
inverse and comparison domains are available.

\paragraph{The family on the translated ball.}
For both signs \(h_1\) preserves \(E\) with branch
multipliers units by Proposition~\ref{mx:presring}.
For a centred \(\sigma\) there lying over \(P'\),
\(\sigma h_1^{\pm1}\) lies over \(\Phi_t^\pm P'\).
Indeed the map \(A_2\to\mathcal R\) induced by \(Q\)
fixing \(a\) is local by Lemma~\ref{gl:shiftidentify}.
It gives a map \(H_2\to E\), by evaluation and transport
of the ground onto \(\eta\). To see this, use the unique
point extension of Lemma~\ref{eq:ballimplicit} at that
map and substitute the images of the finite coefficients,
including the initial and inverse data. Each resulting
presentation is over \(\mathcal R\) with the ground series
transported coefficientwise. Composing with \(\sigma\)
is the unique evaluation at its induced centred point.
The asserted identity follows on \(R_1\) by the matching
formula and on the other coordinates by fixation.

At \(jI'\) this proves preservation of \(E_1\). For the
other points of its ball extend their lifts to \(E\)
using \(j(v)\), just as for \eqref{mx:gtransport}.
Uniform and relative ball bounds survive precomposition
by either sign of \(h_1\). Thus Corollary~\ref{fr:actcompat}
applies. It puts \(\Phi_t^\pm P'\), for \(P'\in\mathcal D(I)\),
in \(h^{\pm1}\mathcal D(I)\) by the equivariance already
proved.

\paragraph{The tori.}
Write \(h(w_i)=w_i d_i\), \(d_i\in\{1,1+a_l\}\). On
points multiply the external entries by \(P'(d_i)\),
leaving the chart map unchanged. These factors and their
inverses have norm one. There is a corresponding isometry
upstairs. To obtain it on \(u\) use the identity if the
factor is one. Otherwise permute the designated Gauss
coordinate \(d\) with the desired \(a_l\) over \(Q(K(u))\),
extend the permutation by Lemma~\ref{fr:large} and conjugate
the given scaling by it. This fixes \(Q(K),a\) and acts
in both directions on \(Q(K(u))(a)\). Over this last
field \(b_i\mapsto b_i d_i\) preserves the Gauss norm.
Extend the combined embedding by the same lemma. This
argument needs no Gauss assumption on \(u\) over \(Q(K)\).

The assumed stability transports \(E_1\) and its balls in
both directions as for families, now over \(\mathcal R\).
The point operations commute with translations on their
domains because these fix the parameter coordinates and
leave the tuple untouched. At \(hI\) the same \(\beta\)
is generic, since the original field \(F_I\) is unchanged
and the normalized tuple is multiplied by a unit in that
field. Therefore the disc test and independence of the
parameter give membership of the transformed point in
\(h\mathcal D(I)\), and likewise for the inverse using
the inverse factors.

Finally restrict \(\pi\) to \(S_0\) and \(A_1\) and take
the tuple \(\pi(w)\), obtaining \(P'\in\mathcal D(I)\).
The transformed point just constructed is \(h^{\pm1}P''\)
for a point in this same disc. Take a representing point
\(\pi''\) on \(S_0\). On \(R_1\) the asserted equality
is the family evaluation formula or identity for a torus,
and on \(w\) it is fixation or the prescribed coordinate
multiplication. The evaluated elements belong to the
domain by \(R_2\subset C\), the family memberships in
\(H_2\), and \(w\subset S_0\). The two homomorphisms
therefore agree throughout \(R_1[w]\).
\end{proof}

\subsection{The chart and all the extra letters}

For an original chart \(C\supset R_2\) and an image chart
\(D\supset Q(R_2)\) containing \(w\), use \(\iota=1,Q\)
respectively. An \(A_l(d)\)-translate of a ball point
\(\pi\) in that chart means a point of the same ball
retaining its values on \(w\), with
\[
  \pi'(\iota f)=
        T_A^l(\pi_2,\pi_2(\nu_A)d)(f)
          \quad(f\in R_1),\qquad \pi_2=\pi\iota|_{R_2}.
\]
The agreement condition determines \(\pi_2\) on the entire
second chart.

\begin{theorem}\ResultNode{Theorem}\label{mx:totalreturn}
Use the data of Proposition~\ref{mx:dynamic} and the
symmetries above, and suppose \(|b_j|=r\) for some \(j\).
For any affine model \(B_2\) of \(R_2\) and finite list of
products of its chart monomials with Laurent monomials
in \(w\), there is a chart \(R_0\) of \(F\) over \(\kappa\)
with monomial denominators over \(B_2[w]\). The old branches
are monomial and the list and \(w\) are adapted. Every
specified family extension and every torus map satisfies
\eqref{mx:M} on \(R_0\) with parameters \(a\).

For every ball point \(\pi\) of \(R_0\) one can choose
one ball point \(\pi_1\) of \(R\) retaining the values on
\(w\), with
\[
      \pi_1(Q f)=T_2^+(\pi_2,\pi_2(\nu_2)\beta)(f)
                               \quad(f\in R_1).
\]
For this same pair, for every \(l\) and every
\(|d|\le r_A\), an \(A_l(d)\)-translate of \(\pi\)
exists if and only if one exists for \(\pi_1\).
\end{theorem}
\begin{proof}
First make the weighted product \(R_*\) of
Theorem~\ref{gl:productreturn} over \(B_2\), adapting
\(\nu_2/u\), whose norm is below one. For clarity, apply
the lattice construction of Proposition~\ref{mx:prod}
at once to the entire tuple \(w\). The kernel basis gives
a finite list \(Z\) of norm-one Laurent monomials in the
old branches and \(w\). These residues are independent
over the old valuation residue field, since distinct
kernel vectors have distinct projections on the \(w\)
exponents and the coefficient maximum applies. The
complementary positive basis gives branches \(\xi\).
The positive-chamber choice includes the old branches
and the individual \(w_i\), so the centre is
\[
                  R_*=(B_2[w,\xi,Z])_v .
\]
Its field and residue basis, dimension and denominator
conditions follow from the same lattice calculation.
For residue algebraicity, if \(|h w^a|=1,\ h\in K^\times\),
raise to a positive power expressing \(|h|^n\) as a
product of old branch values with integer exponents.
The residue of this power is the product of an old residue
and a Laurent product of residues from \(Z\). This proves
the assertion also for dependent radii.

All \(Q\xi\) are monomials of the original norms in \(R\),
since \(Q\) acts by a principal unit on the old branches
and fixes \(w\). Torically refine \(R\) to \(R^+\)
adapting \(Q\xi,w\) and every old branch, by
Lemma~\ref{gl:adapt}. The product of the old branches
is then divisible by the new product, since there is
at least one old branch by \(0<r<1\). All the required
divisibilities persist, as do the symmetries by
Proposition~\ref{mx:presring}. Centred points extend
uniquely through such a toric refinement. Evaluate the
new Laurent monomials at the old nonzero branch images.
They have their exact norms below one, and every norm-one
polynomial denominator has norm-one constant term in
these new variables, hence remains invertible. Relative
balls correspond in both directions, by the relative
inequalities on Laurent products and the finite new list.
Thus close moves still lift, without changing the values
of any of \(Q(R_1),a,w\).

Use Proposition~\ref{mx:dynamic} on \(R^+\). Take affine
generators over \(\eta\) by Corollary~\ref{mx:grounded}
and pull them back by \(Q\) for \(H_0\) of
Proposition~\ref{gl:newcentre}. Use that proposition,
Theorem~\ref{gl:productreturn} with \(B=B_1[w]\),
and Corollary~\ref{eq:pointreturn}. All their tests are
finite for this one \(H_0\), before choosing the
polynomials. Theorem~\ref{gl:polymove} supplies one tuple
of polynomials on \(\omega=b_j/u\) preserving the union
of the norm tests. Write \(\vartheta\) for the resulting
embedding, \(R'\) for the specialized chart,
\(S=\mathcal H_{\vartheta\kappa}(R')\).
Thus \(S\) represents \(\mathcal D(I)\), contains \(R_*\)
and takes its small ideal into \((\prod x'_i)S\), with
its branches monomial up to units there. The chart \(R'\)
has monomial denominators over \(\vartheta(B_1[w])\).

The other inclusion required to return the chart is
\begin{equation}\label{mx:returninclusion}
                \vartheta(B_1[w])\subset
                        \mathcal H_\kappa(R_*).
\end{equation}
Indeed \(\omega\) is a norm-one Laurent product in \(R_*\),
hence a unit by independence of its branch values.
All arguments \((\nu_2/u)c_i(\omega)\) are in \(R_*\).
The coefficient map from \(R_2\) is local and the entire
coefficient small ideal stays small on evaluation.
Substitute these arguments into the presentations \(T_2^+\)
to obtain the \(\vartheta\)-images of \(R_1\) in the
displayed sharp ring. The embedding fixes \(w\).

Now apply Theorem~\ref{eq:balldescent} with lower models
\(B_1[w]\) and \(B_2[w,\xi,Z]\), using the thickness
and ground bound of Proposition~\ref{gl:newcentre} and
the nonempty boundary forced by \(u\). The resulting
chart \(C\) dominates \(R_*\) and has
\(\mathcal H_\kappa(C)=S\), with corresponding branches
differing by units in \(S\). Hence the same uniform ball
represents the disc. Indeed a change of the unit by less
than one leaves the relative branch test equivalent in
both directions. Denominators compose down to \(B_2[w]\)
and then to \(R_1[w]\) by \eqref{mx:denring}. For the
second assertion every coefficient of \(B_2\subset R_2\)
has a denominator in \(R_1\) monomial on \(R_2\), hence
on \(C\). Products clear all coefficients in each polynomial.

Apply Lemma~\ref{mx:discball} with this \(C\). For
\(m,\mu\in R_1[w]\) with \(\mu\) monomial and
\(m/\mu\in C\), its point \(\pi''\) sees \(|\mu|\) and
is bounded on \(m/\mu\). This is the test of
Theorem~\ref{eq:ballstable} for both signs with
\(A=R_1[w]\). One representative for each family and
each tuple of torus multipliers suffices. There are
finitely many, and two choices agree in both directions
on \(F(a)\) by continuity on the closure as above.
Hence \eqref{mx:M} transfers to all choices. Refine
once more to adapt the requested monomials and \(w\),
giving \(R_0\). Stability and the monomial denominators
persist.

Finally restrict \(\pi\) to \(C\), extend it to \(S\)
by Lemma~\ref{eq:ballimplicit} with the uniform estimate
of Lemma~\ref{gl:adiclipschitz}, and use the actual values
of \(a\). This gives \(P\in\mathcal D(I)\) with
\(P(a)=a\). The disc test gives
\(\Theta_\beta P\in B(I')\). Take the ball lift near
inclusion on \((R^+[a])_v\), restrict to \(R^+\) and
then to \(R\) to get \(\pi_1\). The tuple is unchanged.
The values on \(Q(R_1)\) are the displayed second
evaluation by the second-chart lift of \(P\). The lifted
point over \(\Theta_\beta P\) gives its second-chart
values by \(Q\) by Lemma~\ref{gl:shiftidentify}.

For any extra letter \(A=A_l(d)\), \(P\in L_5\)
implies \(AP\in L_4\), and
\(\Theta_\beta AP\approx A\Theta_\beta P\). Thus
Proposition~\ref{fr:actdisc} gives
\[
             AP\in\mathcal D(I)
          \quad\Longleftrightarrow\quad
             A\Theta_\beta P\in B(I').
\]
On the left a representing ball point on \(S\) restricts
to the desired translate on \(C\) and extends torically
to \(R_0\). Conversely restrict such a translate to \(C\),
extend to \(S\) and adjoin \(a\) unchanged. This recovers
\(AP\) by its \(R_1\)-values, tuple and frozen coordinates.
On the right the identical test uses the lift near inclusion
on \(R^+\) with \(a\) adjoined. In reverse, first extend
the proposed translate on \(R\) torically to \(R^+\)
and then adjoin the same \(a\), possible by Gauss over
\(Q(F)\). In both tests the second-chart coefficient
point is forced by agreement on every element of that
chart, so the formulas hold for every allowed representative.
The lift defining \(\pi_1\) preceded all choices of \(l,d\).
\end{proof}
\subsection{The ball test for ordinary henselizations}

Over a perfect ground \(k\) the analogous finite test
for ordinary henselizations needs no thickness. Here
\(\Omega\) is complete and algebraically closed of
characteristic \(p>0\) with dense values, and \(C\) is
a chart over \(k\) as in \S\ref{eq:lu}. Let \(a\) be a
unit Gauss tuple over its fraction field. Put
\(B=(R[a])_v\), \(S=H(B)\), with \(H\) as in
Lemma~\ref{mx:hensimage}. Use ball points on either
\(R\) or \(S\) fixing \(k\), changing each element by
strictly less than one and changing each \(x_i\) by
strictly less than its norm. The first bound may be
pointwise.

\begin{lemma}\ResultNode{Lemma}\label{mx:ordinaryexpansion}
For \(D=R,B,S\), the completion is
\(\ell_D[[x,y]]\), using its own residue field
\(\ell_D\) with lifts fixing \(W\) and also \(a\)
when present. The inclusion of \(D\) in \(\Omega\)
is convergent evaluation, with an embedding of the
coefficient field having trivial norm. Every small
tuple \(y'\) can replace \(y\), giving a ball point
\(\pi\) fixing \(x\) and the coefficients, with
\[
             |\pi f-f|\le |y'-y|\qquad(f\in D).
\]
For each \(f\in D\) there is a finite set
\(E_f\subset\mathbb N^{\#x}\) with
\[
    f\in(x^\alpha:\alpha\in E_f)D,\qquad
    \sup_{\pi}|\pi f|=\max_{\alpha\in E_f}|x^\alpha|.
\]
Either all ball points or just the displayed substitutions
give this supremum. The maximum for \(f=0\) may be empty,
with value zero.
\end{lemma}
\begin{proof}
The product calculation of Lemma~\ref{eq:prodcentre}
gives the chart \(B\) with unchanged parameters. The
ordinary henselization embeds as observed before
Lemma~\ref{mx:gaussremove}. Thus \(S=B^{\rm h}\)
is Noetherian local with the same residue, same maximal
ideal generators and same completion as \(B\) by
\cite[Tag \stacks{07QL}, Lemmas 15.46.1 and 15.46.3]{Stacks}.
In each case lift the residue field with its prescribed
\(p\)-basis by Lemma~\ref{eq:basis}. This fixes the
perfect ground by uniqueness. The regular power series
description follows as in \S\ref{eq:lu}, by generation
and dimension. The original map extends to the completion
by convergence, since the images of the finitely many
ideal generators have a common bound below one. This
map sends every nonzero coefficient to a unit and hence
embeds the coefficient field. It need not embed the
whole completion. Substitution of \(y'\) converges as
well, and factoring monomial differences proves the
estimate, also on the empty tuple.

For the finite ideal, retain the boundary exponents of
all nonzero terms in the expansion of \(f\). The argument
in Proposition~\ref{eq:ballhull} applies to these terms
directly. For a given term of exponent \((\alpha,\beta)\),
choose \(\theta<1\) arbitrarily close to one, and
\(\delta\) strictly between \(\max(\theta,|x|)\) and one.
Truncate at degree \(N\) with
\(\delta^N<|x^\alpha|\theta^{|\beta|}\).
Choose all new transverse norms in \((\theta,\delta)\)
avoiding the finitely many equalities of distinct term
norms, possible by independence on the boundary and
density for each remaining variable. Thus the chosen
term forces a lower bound \(|x^\alpha|\theta^{|\beta|}\)
for the supremum. On the other hand \(f\) belongs to
the ideal of all retained boundary monomials modulo
every power of the maximal ideal. Apply Krull intersection
to the quotient by this ideal
\cite[Tag \stacks{00IP}]{Stacks}. A finite expression in
the ideal gives the finite set, necessarily nonempty if
\(f\ne0\), and evaluation gives the reverse bound.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{mx:ordinaryball}
A finite list of tests on \(R\)
\[
   |\pi g|=|g|\quad(0\ne g\in R),\qquad
   |\pi f|\le |x^\beta|\quad(f\in R,\ \beta\in\mathbb Z^{\#x})
\]
valid on its ball gives one toric refinement adapting
the indicated \(g\)'s and containing the indicated
\(f/x^\beta\). On \(S\) take finitely many pairs
\(F,G\in S,\ G\ne0\) with
\[
             |\pi G|=|G|,\qquad |\pi F|\le |G|
\]
throughout its ball. On one toric refinement with
 \(S'=H((R'[a])_v)\), each pair
admits an old boundary monomial \(\mu\) of norm \(|G|\)
and nonnegative exponents with
\(G/\mu\in(S')^\times,\ F/\mu\in S'\).

Let \(A\subset R\) be a \(k\)-algebra over which \(R\)
has monomial denominators. For finitely many ambient
isometries over \(k\) fixing \(a\), suppose both signs
\(h\) take \(A\) into \(S\) and for each \(m,d\in A\)
with \(d\) monomial and \(m/d\in R\) satisfy
\[
                 |\pi(hm)|\le |d|=|\pi(hd)|
\]
throughout that ball. On one toric refinement and every
further toric refinement they preserve the corresponding
ordinary henselization and have unit ratios on every
new boundary entry.
\end{theorem}
\begin{proof}
Choose for \(g,G\) a largest monomial in their respective
finite expressions of Lemma~\ref{mx:ordinaryexpansion}.
Its norm is the required norm by the ball test. Refine
as in Proposition~\ref{eq:balltoric} to adapt the quotients
of all the finitely many monomials involved, including
the \(x^\beta\). This keeps \(y,W\), retaining precisely
the localization of the ring generated by the Laurent
branches over \(R\). Each monomial of an expression
divided by its designated denominator has norm at most
one, so is integral there. Use \(S\subset S'\) to divide
the expressions from \(S\). The normalized denominators
are units by their norms. In particular \(F/G\in S'\)
and is a unit if the two original norms agree.

For the last conclusion take \(f\) running over affine
generators for \(R\) and the old branches. Write \(f=m/d\)
as in the hypothesis. Apply the pair result to \(hm,hd\)
for both signs. For a branch \(f\), the resulting
\(h(f)\) must be divisible by \(f\) as well. Indeed
\(m=df\) is monomial, hence the test with identical
numerator and denominator \(m\) gives
\(|\pi(hm)|=|m|\). Normalize \(hm\) and \(hd\) separately.
Their chosen monomials have ratio exactly \(f\) by
independence of the boundary values. Thus the branch
ratios are units. Affine generation and norm-one inversion
give \(h(R)\subset S'\). On every further toric refinement
the new ratios are Laurent products of these units.
The argument of Proposition~\ref{mx:presring} now gives
the asserted preservation in both directions.
\end{proof}
\sectionbreakifneeded
\section{Finite changes of the coefficient ring}
\label{mx:groundedletters}

There are two useful changes of coefficients for the
preceding point constructions. For the sharp operation
we need scalar restriction even for a formal series and
a nonreduced algebra. For ordinary henselization one can
go further in the other direction and prescribe the
finite intermediate field itself.

\subsection{Finite free algebras and series coefficients}

Use the presentations of Lemma~\ref{gl:hensseries}.
For a designated subring \(g\), allow series over it
when it is an \(F\)-finite field of positive characteristic,
and otherwise use polynomial systems. Admissible points
are bounded and take the designated ideal into elements
of norm below one.

\begin{theorem}\ResultNode{Theorem}\label{mx:ffsharp}
Let \(A\) be a ring with ideal \(I\), and \(E\) a
commutative \(A\)-algebra free of finite rank \(n\)
as a module. For a function \(f\) presented over
\(E,IE\) with ground the image of \(g\subset A\), there
is a monic polynomial of degree \(n\) with coefficients
presented over \(A,I,g\). At each admissible
\(\pi:A\to\Omega\) into a complete algebraically closed
nonarchimedean field, its roots are precisely
\[
       \{f(\chi):\chi:E\to\Omega,\ \chi|_A=\pi\}.
\]
\end{theorem}
\begin{proof}
For rank zero use \(1\), and there is nothing to check
over the zero ring. Otherwise \(A\to E\) is injective
by freeness, so the same parameter convention applies
to \(g\) and its image. For polynomial systems use
Lemma~\ref{mx:ffvalue}. To extend its calculation to
a formal series \(\phi\) in \(l\) variables, work in
\[
   g[[U_{ij}]][T_1,\ldots,T_l]/
       \left(T_i^n+\sum_{0\le j<n}U_{ij}T_i^j\right)_{i=1}^l .
\]
This is a finite free module on the box \(T^J,\ J<n\),
complete for \((U)\). The order in \((U)\) of \(T^I\)
is at least \(\sum_i\lfloor I_i/n\rfloor\).
Consequently
\[
                \phi(T)=\sum_{J<n} V_J(U)T^J,
                         \qquad V_J\in g[[U]] .
\]
The identity specializes whenever the \(U_{ij}\)
and the commuting \(T_i\) are strictly small and
satisfy the displayed equations in a complete normed
algebra with bounded ground. Indeed both sides for
polynomial truncations converge by these bounds and
the increasing order. It also holds with nilpotent
\(U,T\) by finite truncation.

Choose an \(A\)-basis of \(E\), and expand the unknowns
and initial point into their scalar coordinates. For each
series argument \(b\) use the coefficients below degree
\(n\) of the characteristic polynomial of multiplication
by \(b\) as the corresponding \(U_{ij}\). These are
polynomials in the scalar unknowns and vanish initially
modulo \(I\), since \(b\in IE\) there. Adjoin their
defining equations with these initial values.
Cayley--Hamilton supplies the relations for \(T_i=b_i\).
Replace each series by its finite box expression,
including in outputs. Expand the original equations in
the chosen basis. This gives a finite square system
with all new series over \(g\) at small arguments.
Modulo \(I\) the block prescribing \(U\) has identity
derivative in \(U\). Eliminating this block gives the
original residual Jacobian acting on coefficient vectors
over \(A/I\). Indeed in the dual numbers over the
residual algebra the arguments and new coefficients
are multiples of the square-zero element, so the box
identity retains exactly the first differentials after
substitution. Thus the system has invertible residual
Jacobian.

Over \(\pi\) the coefficient maximum norm on
\(E\otimes_{A,\pi}\Omega\) is submultiplicative by the
integral multiplication table. The nearby scalar
solution gives elements with the required small
arguments, so the box formulas give the original
system and its output \(H\) in this algebra.
All characters are bounded in that norm, since the
basis elements are integral and have bounded images.
They therefore carry the solution to the prescribed
residue class and \(H\) to the selected value.
The characteristic polynomial of multiplication by
\(H\) has presented coefficients, and the maximal-ideal
test of Lemma~\ref{mx:ffvalue} gives exactly the asserted
root set.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{mx:capture}
Let \(K\) admit local monomialization over its trivially
valued ground \(\gamma\), and let \(a\) be a finite
unit Gauss tuple. In a complete valued ambient field
take any bounded \(z\in K(a)^\sharp_\gamma\).
Above any given chart grounded over \(\gamma\), there
is a chart \(C_0\) such that on every \(C\ge C_0\)
\[
                      z\in\mathcal H_\gamma((R_C[a])_v).
\]
For this assertion the sharp operation may use formal
series over the fixed field \(\gamma\) in any
characteristic. Auxiliary bounded ground scalars already
in the chart rings may be included.
\end{proposition}
\begin{proof}
Use the integral presentation of Lemma~\ref{fr:integral}.
Its argument of scaling the system and grouping the
tails only uses completeness, the trivial ground norm
and a nonvanishing total determinant. In particular
it needs no algebraic closedness or Frobenius hypothesis.
There are only finitely many bounded scalars besides
the series coefficients. Write each as \(P(a)/Q(a)\)
and divide both polynomials by a largest coefficient
of \(Q\). The coefficients are now bounded in \(K\)
and the denominator has norm one. Adjoin all these
coefficients to an affine model \(B\) of the prescribed
chart. In applying monomialization to the enlarged model,
request also all old branches and nonzero denominators
in \(B\) of the adjoined coefficients.
This gives domination, since a common power of the product
of those denominators clears a numerator and its monomial
denominator together back into \(B\). On every later
chart all the normalized fractions therefore lie in
the displayed product centre. The one presentation
with its residual inverse is unchanged and evaluates
to \(z\). The same calculation works with no parameters.
\end{proof}

\subsection{Composition on the entire valuation ring}

Use a valued field \(K\) over \(k\), \(V=K^\circ\),
\(\mathfrak m=K^{\circ\circ}\), and a complete
algebraically closed \(\Omega\) over \(k\).
For a point letter \(A\) write
\[
          A(P,s)(f)=P(f)g_f(P,s)\qquad(f\ne0)
\]
on isometric \(k\)-points and bounded parameter tuples.
Here \(g_f\) is presented over
\(V[Z],\mathfrak m[Z]\), with a constant residue of
norm one, using a bounded \(F\)-finite ground
\(\gamma\subset K\). The action takes values in
field points and changes \(P\) on \(\gamma\) by
one bound below one at each input. Call the letter
strict when it keeps every nonzero leading term.

\begin{theorem}\ResultNode{Theorem}\label{mx:groundword}
Such letters commute with isometric automorphisms over
\(k\) acting on point values and parameters. If
\[
 |Qf-Pf|\le h|Pf|\quad(f\in K),\qquad
             |s'-s|\le h<1,
\]
then \(|A(Q,s')f-A(P,s)f|\le h|Pf|\).
For a finite list of strict one-parameter letters
with strict inverses over the same \(\gamma\), the
composite in the listed order, using one parameter
slot for each letter, is represented by a strict letter
over \(\gamma\). Its inverse uses the inverse letters
in reverse order and the same slots. No Gauss tuple
over \(K\) in \(\Omega\) is required.
\end{theorem}
\begin{proof}
The first assertion is uniqueness of the transported
selected solution. In the second, \(Q\) is isometric
and \(s'\) bounded. On \(V[Z]\) the evaluations differ
by at most \(h\) by telescoping. Apply
Lemma~\ref{gl:adiclipschitz} to the multipliers and
subtract the two products, using that the multipliers
have norm one.

For the word assertion assume first there is an isometric
\(k\)-point \(P_*\). For a strict letter each multiplier
has residue one, as is seen by evaluating at \(P_*,0\).
The Gauss algebra construction of Lemma~\ref{gl:hensseries}
over \(\widehat K\) gives a restricted series \(U_f\)
with \(\|U_f-1\|<1\) representing this multiplier.
Put \(T_f=fU_f,\ T_0=0\). These give a homomorphism
\[
                       K\longrightarrow\widehat K\langle Z\rangle .
\]
Indeed all its identities hold after applying \(P_*\)
to coefficients and evaluating at every bounded tuple.
A nonzero restricted series, divided by a largest
coefficient, reduces to a nonzero polynomial. It cannot
vanish on all residues since the residue field of
\(\Omega\) is infinite.

For a \(p\)-basis \(b\) of \(\gamma\), put \(D_i=T_{b_i}-b_i\).
At each tuple the given uniform ground bound and the
\(p^n\)-box expansion of Lemma~\ref{fr:transport}
identify the image of \(c\in\gamma\) with its Taylor
series \(\mathcal T_b c\) evaluated on these differences.
Both sides are restricted series since \(\|D\|<1\).
The same identity test thus gives
\[
             T_c=(\mathcal T_b c)(D),\qquad
              \sup_{c\in\gamma}\|T_c-c\|\le\|D\|<1 ,
\]
including the empty basis with bound zero.

For composition the coefficient evaluation must work
at every admissible \(\pi:V[Z]\to\Omega\).
If \(\pi\) kills a nonzero \(c\in V\), it kills
\(\mathfrak m\) since for every small \(x\) some
\(x^N/c\) belongs to \(V\). All approximate solutions
then solve the equations and all multipliers evaluate
to one. Use \(\pi|_V\) for the new coefficient map.
Otherwise \(\pi|_V\) extends to a field embedding,
inducing the norm \(|\cdot|^t\) for some \(t>0\).
In fact the two norms have the same ordering by
admissibility and unit inversion. Comparing integral
multiples of logarithms with multiples of any one
nonzero logarithm proves proportionality by rational
approximation. In the trivial case take \(t=1\).
Extend continuously and evaluate \(T_f\) at \(\pi Z\).
These evaluations give a ring map on \(V\), with
uniform ground bound \(\|D\|^t\). They agree with
\(\pi(f)g_f(\pi)\) for \(f\ne0\) by the chosen-root
description. Hence in either case every coefficient
is presented with its original residue.

Use this coefficient action on the outer parameter
ring with the assigned parameter slots. Its reduction
is the identity on coefficient residues and the
indicated variable substitution. Apply
Lemma~\ref{gl:composeletters} with the identity ground
isomorphism. In particular the finitely many ground
differences \(D_i\) are treated as new unknowns, so
the formal series after substitution are still over
\(\gamma\). Multiply the resulting multiplier by
the inner one. The composite ground bound is at most
the maximum of the two bounds at the successive inputs.
Iteration proves the claim, since each intermediate
field point is isometric and the inverse pairs cancel.
On unrestricted points one may use the composite of
the given maps. For the empty list or in the absence
of any isometric \(k\)-point, the identity pair
satisfies all required assertions.
\end{proof}

\subsection{The exact intermediate field in an ordinary henselization}

Return to the ordinary charts over a perfect field \(k\),
in a complete algebraically closed ambient field trivial
on \(k\). Write \(w\) for localization at the elements
of norm one. A selected root has the meaning used in
Lemma~\ref{eq:unitden}.

\begin{lemma}\ResultNode{Lemma}\label{mx:primitive}
Let \(R\) be a chart of \(K\) and \(H=H(R)\) its
ordinary henselization in the ambient field.
For every finite intermediate extension
\(K\subset E\subset\operatorname{Frac}H\), there is a
selected root \(\theta\) over \(R\), with monic
selecting equation its minimal polynomial over \(K\),
such that
\[
        E=K(\theta),\qquad E\cap H=(R[\theta])_w .
\]
This intersection is a normal local domain essentially
\'etale over \(R\), with the same residue and with
henselization \(H\). In particular one can take the
field generated by any finite subset of \(H\) itself.
\end{lemma}
\begin{proof}
The generic fibre of the pointed \'etale construction
is separable algebraic by \cite[Tags \stacks{04GN},
\stacks{00U3}]{Stacks}. Thus the normalization \(D\)
of \(R\) in \(E\) is finite by the trace argument
of \cite[Tag \stacks{032L}]{Stacks}. Indeed a \(K\)-basis
of integral elements has trace-dual lattice containing
\(D\), since traces of integral products lie in the
normal ring \(R\). This lattice is finite free by
separability and \(R\) is Noetherian. Also \(D\subset H\)
by normality of \(H\) as in \S\ref{mx:discsection}.

The finite \(H\)-algebra \(D\otimes_R H\) is a product
of local rings by \cite[Tag \stacks{04GH}]{Stacks},
and each local factor is normal. Indeed localize the
filtered \'etale stages over \(D\) at the contractions
of the point. These are normal domains by
\cite[Tag \stacks{025P}]{Stacks}. Their local flat
transitions are injective, and an integral equation
for a fraction occurs at a finite stage.
Multiplication onto \(H\) selects one factor. It
identifies that factor with \(H\), since a nonzero
element in a kernel in this integral domain would
give a nonzero element of the kernel in \(H\) by
a monic equation of least degree.

Let \(\mathfrak p=D\cap\mathfrak m_H\).
Then \(D_{\mathfrak p}\to H\) is faithfully flat,
being local and obtained by base change and localization
from the flat map \(R\to H\). Thus if \(a/b\in E\cap H\)
with \(a,b\in D_{\mathfrak p}\), contraction of
\(bH\) gives \(a/b\in D_{\mathfrak p}\). The reverse
inclusion follows by unit inversion. This local ring
has residue that of \(R\) since it lies between \(R\)
and \(H\). The map \(R\to D\) is \'etale at
\(\mathfrak p\) by \cite[Tag \stacks{00U2}(5)]{Stacks},
since it is finitely presented and its flat base
change is an isomorphism on the selected factor.
The henselization is \(H\) by the pointed universal
property.

Use the standard \'etale presentation at this prime
\cite[Tag \stacks{00UE}]{Stacks}. It gives
\(D_{\mathfrak p}=(R[\theta])_w\) with a monic
equation \(P\) having derivative a unit at \(\theta\).
Lift the residue of \(\theta\) to \(\theta_0\in R\).
The monic minimal polynomial \(G\) belongs to \(R[Y]\)
by normality, and \(P=GJ\) there by monic division.
Thus \(P'(\theta)=G'(\theta)J(\theta)\) makes
\(G'(\theta)\) a unit. Taking fractions gives
\(K(\theta)=E\). For \(E=K\) one may take \(\theta=0\)
and \(G=Y\).
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{mx:ordinaryreturn}
Let \(B_1,B_2\) be bounded affine models of \(K\),
\(R_2=(B_2)_w\) a chart, \(\vartheta\) a \(k\)-embedding
of \(K\), and \(R'\) a chart of \(F=\vartheta(K)\)
with monomial denominators over \(T=\vartheta(B_1)\).
Write \(H_2=H(R_2),\ H'=H(R')\), and let \(x'\)
be the branches of \(R'\). Suppose
\[
       T\subset H_2,\qquad B_2\subset H',\qquad
       \mathfrak m_{R_2}\subset (\textstyle\prod_i x'_i)H',
\]
and suppose each branch of \(R_2\) is a Laurent
monomial in \(x'\) times a unit of \(H'\).
Then some chart \(R_0\) of \(K\) dominates \(R_2\)
with monomial denominators over \(B_2\), has
\(H(R_0)=H'\) and has branches differing from
\(x'\) by units of this common ring.
\end{theorem}
\begin{proof}
By unit inversion and Lemma~\ref{mx:hensimage},
\(R_2\subset H'\) and \(H_2\subset H'\).
Apply Lemma~\ref{mx:primitive} on \(R_2\) to finite
generators of \(T\), and independently on \(R'\)
to generators of \(B_2\). Both give exactly \(E=KF\).
Thus
\[
     E\cap H_2=(R_2[\theta])_w,\qquad
     E\cap H'=(R'[\gamma])_w=:D .
\]
The first root may be taken over \(B_2\). Indeed for
any selected \(G,\theta_0,\theta\) over \(A_w\)
choose \(u\in A\) of norm one clearing the coefficients
and \(\theta_0\). Replace the data by
\[
               u^{\deg G}G(Y/u),\quad u\theta_0,\quad u\theta .
\]
The derivative is multiplied by \(u^{\deg G-1}\), all
residual tests persist, and the localized ring and
field degree are unchanged. Keep the notation \(G,\theta_0,\theta\)
after this change. In particular
\(B=(B_2[\theta])_w=E\cap H_2\) is normal and contains \(T\).

By the simple-root ascent in the proof of
Proposition~\ref{eq:rootchange}, \(D\) is a chart of
\(E\) with branches \(x'\), retaining the monomials
of \(R'\) and having monomial denominators over
\(T[\gamma]\). We verify the change of denominators
more generally. Let \(A\subset D\) with \(A_w\) normal
of fraction field \(E\) and \(T\subset A_w\).
Localize \(A\) at its \(D\)-monomials. This gives a
normal ring \(J\), since all the norm-one elements
are inverted and hence this is a localization of
\(A_w\). By \eqref{mx:denring} all \(D\)-monomials
in \(J\) are invertible there. Thus \(R'\subset J\)
by the denominators over \(T\), and \(\gamma\in J\)
by integrality over \(R'\) and normality. The denominators
over \(T[\gamma]\) now give \(D\subset J\), as required.
Apply this to \(A=B_2[\theta]\subset D\).

The element \(G(\theta_0)\) is small in \(R_2\).
Its quotient by the full branch product belongs to
\(H'\) by hypothesis and to \(E\), hence to \(D\).
Proposition~\ref{eq:rootchange} applies with the
minimal equation. It gives \(R_0=K\cap D\) with
monomial denominators over \(B_2\), reflecting the
monomials of \(D\), matching its branches up to units
and satisfying \(D=(R_0[\theta])_w\).
In particular \(R_2\subset R_0\). The branch ratios
from the hypothesis belong to \(E\cap H'=D\) and
are units. Thus the original branches are monomial
in \(R_0\), proving domination. The two descriptions
of \(D\) by selected roots give
\(H(R_0)=H(D)=H'\) by Lemma~\ref{mx:hensimage}.
This includes empty boundaries with product one.
\end{proof}
\sectionbreakifneeded
\section{Families on the field with the~changed~valuation}
\label{mx:pushfamilies}

We construct the group actions needed above the translated
disc. Two estimates are useful at different stages. At
first we can perturb a point of the original field where
we have local monomialization. To do the same on the image
field we first have to recover its coordinate tori. The
argument for these tori will use only the first estimate.

\subsection{The image and its coefficient fields}

Work in the large Hahn field \(\Omega\) of \S\ref{fr:sharp}.
Use a trivially valued \(F\)-finite ground \(\kappa\), a
small finitely generated extension \(K_0/\kappa\), and a
thick field \(K=K_0(T)\) for independent variables \(T_i\).
Suppose \(K_0\) admits local monomialization at every thick
embedding, over the corresponding image of \(\kappa\).
Use the four grounded charts and point actions of
\S\ref{gl:specialize} with the conclusions of
Theorem~\ref{mx:fourcharts}, allowing the local sharp rings
there in place of ordinary henselizations. In particular
write
\[
  R_i=(B_i)_v,\qquad A_i=(R_i[a])_v,\qquad
  H_i=\mathcal H_\kappa(A_i),\qquad
  0\le\theta<\epsilon(C_1)^4.
\]
Here \(a\) is unit Gauss over \(K\), and \(\approx\) includes
one absolute bound below one on all of \(A_1\), besides
agreement on \(a\) and the coordinate inequalities.
Allow equal successive scales when the scale ratios are
integral and the same evaluations are available.
The arity \(e\) of \(\Theta\) is positive. The old
families \(g_t\) fix \(a\), are isometries of \(\Omega\),
preserve \(K(a)^\sharp\) over \(\kappa\), and satisfy
\(\sup_{c\in\kappa}|g_t(c)-c|<1\).
Include a coordinate torus for each \(T_i\).
Use the compatible triples of Theorem~\ref{mx:fourcharts}
with their intermediate chart and \eqref{mx:lawratio}.
All field maps here fix the prime field.

By Proposition~\ref{eq:thick}, \(K_0\) itself is thick,
so Lemma~\ref{fr:torusLM} gives local monomialization of
\(K\). Given any additional small subfield \(M\), take
\[
 \begin{gathered} \rho^{-1}<r<1,\qquad r^m\notin |K^\times|\ (m>0),\\
 (u,s_*,v)\ \text{Gauss over }MK(a)
                    \text{ of radii }(r,1,1)\end{gathered}
\]
with \(s_*,v\) both of length \(e\).
There are only countably many excluded values in the
interval by finite rational rank. The compositum is small
since adjoining finitely many small fields and finite
tuples takes the maximum of their cardinals and \(\aleph_0\)
as an upper bound. Apply Proposition~\ref{fr:gaussweights}.
Write \(I\) for inclusion, \(\beta=s_*/u,\ R=r^{-1}\).
For further use put
\[
 D(x)=T_4^+(I,\nu_4 x/u),\qquad
 T^\pm(P,u,x)=T_2^\pm(P|_{R_2},P(\nu_2)x/u).
\]
The domains of these maps are \(R_3,R_1\) respectively.
We write \(T(P,x)\) for \(T^+(P,u,x)\) when \(u\) is fixed.

\begin{proposition}\ResultNode{Proposition}\label{mx:actualpush}
There is a unique embedding \(Q:K(u)\to\Omega\) fixing
\(u\) and agreeing with \(D(s_*)\) on \(R_3\).
Write \(P_0=Q|_K,\ L=Q(K(u)),\ \eta=Q(\kappa)\).
Then \(L/\eta\) is a small thick function field with
rational rank one above that of \(K\) and strictly smaller
corank. The map \(Q\) changes all of \(R_3\) by one
absolute bound below one and preserves the norms of its
monomials. Moreover
\[
 \begin{gathered}
   P_0(K)\subset\overline{K(\beta)},\qquad
   L\subset\overline{K(u,s_*)},\\
   \beta\ \text{is Gauss of radius }R\text{ over }K(a),\\
   (a,v,u)\ \text{is Gauss over }P_0(K)
                   \text{ of radii }(1,1,r).
 \end{gathered}
\]
In particular \((a,v)\) is unit Gauss over \(L\).
All the conclusions apply equally to any given choice
having the stated parameter and evaluation properties.
\end{proposition}
\begin{proof}
Apply Corollary~\ref{gl:allpush}. The fourth letter gives
presentations of residue \(h\) and multipliers of residue
one on monomials. The ground comparison holds uniformly
at the chosen evaluation, and the two tests on the old
field are the zero and nontriviality assumptions on the
action. By the Laurent change of exponents \((u,\beta)\)
is jointly Gauss of radii \((r,R)\) over \(K(a,v)\).
Clearing polynomial denominators allows regrouping, and
Lemma~\ref{gl:gausseval} allows closure of the coefficient
field. In particular \((a,v,u)\) is Gauss over
\(\overline{K(\beta)}\), which contains \(P_0(K)\)
by Proposition~\ref{gl:pushpoint}. This proves both closure
inclusions and the additional Gauss assertions. The map
is forced on the fraction field by its given values.

Finally on \(R_1\)
\[
              D(x)|_{R_1}=T(I,x)\qquad(|x|\le1)
\]
by Lemma~\ref{gl:letterinverse}. In fact equality on
the Gauss tuple compares every coefficient after the scale
substitutions, so equality holds wherever both scaled
arguments are bounded.
\end{proof}

For any isometric \(P\) on \(K\) and any \((u,s'')\)
Gauss of the same radii over \(P(K)\), we can use the
transport of Corollary~\ref{gl:pointtransport}. By
Lemma~\ref{fr:large} the matching isometry on \(K(u,s_*)\)
extends to an ambient isometry \(j\), and the transported
map is \(jQ\), with the same relative bound when \(s''=s_*\).

There is a unique centred point
\(\pi:H_2\to\Omega\) agreeing with \(P_0\) on \(R_2\)
and fixing \(a\). On \(A_2\) use the field embedding
\[
 Q_a:K(a)\longrightarrow\Omega,\qquad
                \sum f_Ia^I\longmapsto\sum P_0(f_I)a^I .
\]
By the two Gauss rules, small polynomials remain small
and a unit coefficient keeps a denominator of norm one
invertible. The branches keep their norms by domination.
The product field is thick by the Gauss estimate on a
\(p\)-box. Apply Lemmas~\ref{eq:small}
and~\ref{eq:ballimplicit} at this product centre. We have
\begin{equation}\label{mx:pushpoint}
  \pi(H_2)\subset (P_0(K)(a))^\sharp_\eta
                \subset\overline{P_0(K)(a)},\qquad
             \sup_{h\in H_2,\ |h|<1}|\pi h|<1 .
\end{equation}
Indeed the selected solution after evaluation is the Newton
limit in this closure, with series over \(\eta\).
The uniform assertion holds at every centred point of
any such sharp ring. Its small ideal is generated by the
finite generators of the centre ideal by
Lemma~\ref{fr:congruent}, so take the largest norm of their
images, or zero. Norm-one inversion, composition and the
field operations used here follow from
Lemmas~\ref{fr:integral} and~\ref{fr:transport}. In particular
for any coefficient field \(F\) over the given ground,
\(F^\sharp\cap\Omega^\circ=\mathcal H(F^\circ)\) and
\(F^\sharp=\operatorname{Frac}\mathcal H(F^\circ)\)
by taking reciprocals. These operations are monotone in
the coefficient field with the ground fixed.

\subsection{The two signs before monomialization of the image}

\begin{lemma}\ResultNode{Lemma}\label{mx:firstnear}
Suppose \(P:K(a)\to\Omega\) is isometric, and
\(W\approx P|_{A_1}\). The point \(W\) extends uniquely
to a field embedding within relative distance
\(\theta/\epsilon(C_1)\) of \(P\).
\end{lemma}
\begin{proof}
For \(0\ne f\in R_1\) take a chart \(C'\ge C_1\)
making \(f\) monomial by Proposition~\ref{mx:cofinal}.
Apply Theorem~\ref{gl:loglift} to this inclusion, with
\(P|_{R_{C'}}\) and \(W|_{R_1}\). There are no extra
rows, and \(j=j(C_1,C')\ge\epsilon(C_1)\).
Thus the change on the entire later ring, and the relative
change on each branch, is at most \(\theta/j<1\).
This gives the same relative change on \(f\) by multiplying
the unit and branch factors. The original map on \(R_1\)
is therefore injective. Cross multiplication gives the
bound on fractions. Keeping \(P(a)\) and changing the
coefficients perturbs each polynomial by at most this
factor times its coefficient maximum. This proves Gauss,
the extension, and its bound also on \(K(a)\). The values
on the localization are forced.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{mx:bothnorm}
For every old family \(g_t\) and both signs,
\[
               |\pi(g_t^{\pm1}f)|=|\pi(f)|\qquad(f\in A_1).
\]
In particular the right side for \(f=\sum f_Ia^I\)
over \(R_1\) is \(\left|\sum P_0(f_I)a^I\right|\).
\end{proposition}
\begin{proof}
Write \(G,G^-\) for the two point moves. We have
\(\Theta_\beta I=\pi|_{A_1}\) by
Proposition~\ref{mx:actualpush} and agreement on \(a\).
If \(P\) in Lemma~\ref{mx:firstnear} fixes \(a\), and
\(y\) is Gauss of radius \(R\) over \(P(K(a))\), then
\begin{equation}\label{mx:conjpi}
                        \Theta_y W=j\pi|_{A_1}
\end{equation}
for an ambient isometry \(j\) fixing \(a\).
In fact \(y\) is still Gauss over the extended image of
\(W\) by the relative bound on coefficients. Extend that
field embedding with \(\beta\mapsto y\) by
Lemma~\ref{fr:large}. The new field point restricts from
the second chart at level six, and naturality of the
second transition gives \eqref{mx:conjpi}.

Solve
\[
       \psi_t(y,\beta)=0,\qquad
               (g_t^{-1}\psi_t)(\beta,z)=0
\]
where the inverse acts only on coefficients.
Lemma~\ref{mx:tiny} gives solutions, all of norm at most
\(R\), since an argument of norm \(>1\) has output norm
its top power for either block. For the first equation
\(u\beta\) is unit Gauss over \(K(a,u)\), so \(uy\)
is also. For the second use \(g_t^{-1}(K(a))(u)\).
Indeed \(g_t^{\pm1}(K(a))\) and \(K(a)\) have the same
closure by preservation of the sharp field. Regrouping
shows that \(y,z\) are Gauss of radius \(R\) over
\(g_t(K(a)),g_t^{-1}(K(a))\), respectively.
This uses only invertibility of the top blocks after
reduction. Directly, multiplying each equation by
\(u^{p^d}\) leaves the two invertible linear combinations
of the top powers on reduction.

The third comparison of \eqref{mx:fourwords} gives
\[
              W=\Theta^-_\beta G^-\Theta_y GI\approx I .
\]
The successive levels are five, four, three and two.
Cancelling first at level three and then at level four
gives \(G\Theta_\beta W=\Theta_y GI\).
By \eqref{mx:conjpi} the two arguments
\(\Theta_\beta W,\Theta_y GI\) are \(j_1\pi,j_2\pi\)
on \(A_1\). Family evaluation at the centred \(j_1\pi\)
therefore gives \(j_1\pi(g_t f)=j_2\pi(f)\).
For the other sign start at \(G^-I\) of level five.
The transformed row gives
\[
      W=\Theta^-_z G^-\Theta_\beta G(G^-I)\approx G^-I .
\]
Now \(G\) cancels at inclusion and \(\Theta_z\)
cancels on the level-four point \(G^-\Theta_\beta I\).
By \eqref{mx:conjpi}, \(j\pi|_{A_1}=\Theta_z W
=G^-(\pi|_{A_1})\). Thus \(j\pi(f)=\pi(g_t^{-1}f)\).
Taking norms proves both equalities.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{mx:match}
Put \(b=(a,v)\). Each family \(g_t\) admits a matching
family \(g\) on \(L\) with parameters \(b\). That is,
\(g\) is an ambient isometry fixing \(u,b\), preserving
\(L(b)^\sharp_\eta\), with uniform displacement below
one on \(\eta\), and
\[
       g^{\pm1}(P_0 f)=\pi(g_t^{\pm1}f)\quad(f\in R_1).
\]
The positive identity alone forces the negative one for
an ambient isometry fixing \(a\). Whenever \(f\in K\)
and \(g_t f\in K(u)(a)\), every extension \(Q'_a\) of
\(Q\) fixing \(a\) satisfies \(g(Qf)=Q'_a(g_t f)\).
There is also a family fixing \(P_0(K),b\) and taking
\(u\) to \(u(1+v_1)\). Both \(P_0(K_0)\) and \(L\)
admit local monomialization over \(\eta\).
\end{theorem}
\begin{proof}
By Proposition~\ref{mx:bothnorm}, the prescription
\(Q_a(f)\mapsto\pi(g_t f)\) on \(A_1\) extends to an
isometry on \(P_0(K)(a)\). Its image is in the closure
of that field by \eqref{mx:pushpoint}. Thus fix \(u,v\)
by Gauss, then extend globally by Lemma~\ref{fr:large}.
For any such isometry the positive prescription on \(R_1\)
extends to \(A_1\) by fixing \(a\) and inverting units.
It identifies \(G(\pi|_{A_1})\) with \(g\pi|_{A_1}\).
Cancel by \(G^-\) at the original level-six point.
Evaluation using the centred \(g\pi\) gives the inverse
identity. Both signs send the field generators into
\(L(b)^\sharp_\eta\) by \eqref{mx:pushpoint}.
The differences \(g_t(c)-c,\ c\in\kappa\), lie in the
small ideal of \(H_2\), giving the required uniform
bound on \(\eta\) by that same formula. It holds for
\(g^{-1}\) by isometry. Apply Lemma~\ref{fr:transport}
in both directions.

For the rational assertion put \(M'=K(a)\). A fraction
in \(M'(u)\) lying in \(\overline{M'}\) belongs to \(M'\),
since a polynomial identity after multiplication by the
denominator holds coefficient by coefficient by Gauss
over \(\overline{M'}\). Thus \(g_t f\in M'\).
Write \(f=h/l\) over \(R_1\) and \(g_t f=A/B\) over
\(R_2[a]\). Apply \(\pi\) to \(Bg_t h=Ag_t l\) in
\(H_2\). Both \(\pi(B)=Q_a(B)\) and
\(\pi(g_t l)=g(Ql)\) are nonzero. Division proves the
claim without assuming that \(\pi\) is injective.

The extra scaling on \(u\) is isometric by Gauss over
\(P_0(K)(b)\). It extends globally and preserves the sharp
field by the same transport lemma, now fixing \(\eta\).
The matching tori fix \(P_0(K_0)\) and scale the respective
\(P_0(T_i)\) by the old factors \(1+a_l\) by the rational
assertion. We have
\[
          L=P_0(K_0)(P_0(T),u)
\]
with independent generators by injectivity. Thus
\(P_0(K_0)\) is thick by Proposition~\ref{eq:thick}.
It is small, finitely generated over exactly
\(\eta=P_0(\kappa)\), and admits a bounded affine model
by inverting unbounded field generators. Apply the
hypothesis on \(K_0\), then Lemma~\ref{fr:torusLM}.
This gives adaptation of arbitrary finite lists with
monomial denominators over any prescribed affine model.
No group law for a matched torus was needed.
\end{proof}

\subsection{A metric on the lifted field points}

For \(C_1\) with coordinates \(t_i\) and normalizers \(n_i\)
put
\[
    \tau=(Q(t),u),\quad \nu=(Q(n),u),\quad
    \epsilon=\epsilon(C_1).
\]
Let \(\partial_i\) be the absolute derivation of \(L\)
taking \(\tau_j\) to \(\delta_{ij}\nu_j\), using transport
and rational adjunction of a \(p\)-basis. For isometric
embeddings \(P,S:L\to\Omega\) define
\[
\begin{aligned}
 d(P,S)&=\sup_{f\in L^\times}|Pf-Sf|/|f|,&
 \Lambda&=\max_i\sup_{f\in L^\times}|\partial_i f/f|,\\
 N_P(h)&=\sup_{f\in L^\times}
          \left|\sum_i h_i P(\partial_i f/f)\right|.
\end{aligned}
\]

\begin{theorem}\ResultNode{Theorem}\label{mx:liftmetric}
We have \(1\le\Lambda\le1/\epsilon\) and
\(|h|\le N_P(h)\le\Lambda |h|\), with the maximum norm
on finite tuples. The normalized coordinate changes
\[
              S\longmapsto ((S\tau_i-P\tau_i)/P\nu_i)_i
\]
give an isometry from \(d(S,P)<1/\Lambda\) onto
\(N_P(h)<1/\Lambda\).

In particular, let \(Q':K(u)\to\Omega\) induce the norm
of \(Q\), put \(P=Q'Q^{-1}\), and let \(W:R_1\to\Omega\)
differ from \(Q'\) by one absolute bound below one,
with \(|Wt_i-Q't_i|\le\delta |n_i|\).
If \(0\le\delta<1/\Lambda^2\), append zero to these
normalized coordinate changes to form \(h\). Then
\[
         \sup_{0\ne f\in R_1}\frac{|Wf-Q'f|}{|Q'f|}
                        =N_P(h)\le\Lambda\delta .
\]
There is no restriction on \(Q'u\).
\end{theorem}
\begin{proof}
Take grounded charts \(D\) of \(L\) with monomial
denominators over \(Q(B_1[u])\), containing \(Q(R_3)\)
with all old monomials still monomial, and with \(u\)
monomial. One can make any further finite list monomial.
Indeed apply Theorem~\ref{mx:match} to this precise
affine model, adjoining the nonzero images of the generators
of \(B_3\), of its chart branches, and \(u\) to the
requests. Bounded adapted elements are in \(R_D\), and
norm-one denominators from \(B_3\) remain invertible.
The same applies for any choice of affine model for
\(R_1\). By \eqref{mx:inf} one can further impose
\(\epsilon(D)>q_0\) for any \(q_0<1\) by domination.
The denominators are retained by \eqref{mx:denring}.

Use the logarithmic duals \(d_j^D\) at such a chart and
put \(A_D=(d_j^D\tau_i/\nu_i)_{ij}\). Its entries are
integral by monomiality on the normalized rows.
Theorem~\ref{mx:pushedvol}, with no further Gauss
variables, gives \(|\det A_D|\ge\epsilon\). Its
hypotheses on the fourth evaluation and the constant
term were checked in Proposition~\ref{mx:actualpush}.
With \(t^D,n^D\) the coordinates and normalizers, we have
\[
 (A_D^{-1})_{ji}=\partial_i(t^D_j)/n^D_j,\qquad
          N_P(h)=\sup_D |P(A_D^{-1})h| .
\]
For the inequality from right to left test on \(t^D_j\),
since \(|t^D_j|\le|n^D_j|\). For the reverse inequality
make \(f\) monomial so \(d_j^D f/f\) is integral.
The cofactor bound gives the upper estimates. Testing
on \(\tau_j\) gives the lower estimates. Thus \(N_P\)
is an ultrametric norm.

Use the Taylor map of Lemma~\ref{eq:ballring} on \(R_D\)
with increments \(n^D_j Z_j\). On a monomial the ratio
of its image to itself belongs to \(1+(Z)R_D[[Z]]\)
by the unit and the factors \((1+Z_j)^m\), for integer
\(m\) of either sign. Apply \(P\) to coefficients.
The normalized change of \(\tau\) has the form
\[
               G_D(Z)=P(A_D)Z+H_D(Z)
\]
with \(H_D\) integral and of order at least two.
On \(|Z|\le c<1/\Lambda\), the nonlinear part is
\(c\)-Lipschitz by factoring monomial differences.
Thus for \(N_P(h)\le c\) the self-map of that ball
\[
           z\longmapsto P(A_D^{-1})(h-H_D(z))
\]
contracts by at most \(\Lambda c\).
Its fixed point \(z_D(h)\) satisfies
\[
        |z_D(h)-z_D(h')|=|P(A_D^{-1})(h-h')|
\]
by subtraction and the strict inequality.

These evaluations agree on \(Q(R_1)\), since they agree
on its transported coordinates and change the entire
ring by at most \(c\), so Lemma~\ref{eq:ballring} applies.
They also agree on \(u\). For each nonzero element of
\(Q(R_1)[u]\) choose a chart making it monomial.
The ratio formula gives relative change at most \(c\).
Hence the common map extends to an isometry \(S_h\)
on fractions. Clearing denominators from this algebra
identifies it with each chart evaluation. Conversely
an isometry at distance at most \(c\) has normalized
changes on each chart of norm at most \(c\), and is its
Taylor evaluation by the same coordinate uniqueness.
Substituting these changes in \(G_D\) gives
\(|P(A_D^{-1})h|\le c\) for every \(D\), so the changes
are the fixed points above. The distance between two
embeddings is exactly the supremum of the distances
between their chart changes. Test on coordinates for
one bound, and use the integral monomial ratio series
on a chart adapted to a test element for the other.
Taking the supremum proves the isometry.

For the last assertion the \(\nu_i\) have their original
norms on the old rows, so \(N_P(h)\le\Lambda\delta\).
The resulting \(S_h Q\) agrees with \(W\) by
Lemma~\ref{eq:ballring} and the uniform absolute bound.
The best relative bound on \(R_1\) passes unchanged
to \(K\) by division and then to \(K(u)\) by Gauss over
\(P_0(K)\), since \(S_h\) and \(P\) agree on \(u\).
Indeed compare each polynomial coefficient before taking
the weighted maximum, then subtract fractions with
denominators of equal norm. This proves the equality.
\end{proof}

\subsection{Addition and the exact locus of the norm}

Write \(q=\Lambda\theta<1\).
For any field point \(P\) with the norm of \(P_0\)
and any bounded \(x\), \(T^\pm(P,u,x)\) is defined on
\(R_1\). Its values are in \(M'^\sharp_{P(\kappa)}\)
for every subfield \(M'\) containing \(P(K),u,x\).
Indeed \(P\) is centred on \(R_2\) and the scale
\(P(\nu_2)/u\) is small. Evaluate the finite implicit
system in the closure of \(M'\) by Newton iteration,
using series over \(P(\kappa)\). In particular for every
ambient isometry \(j\)
\[
                 jT^\pm(P,u,x)=T^\pm(jP,j(u),j(x)).
\]

\begin{proposition}\ResultNode{Proposition}\label{mx:arbitraryaddition}
For bounded \(x\) we have \(T(P_0,x)\approx D(s_*+x)\)
on \(R_1\), using here the absolute and coordinate
conditions of \(\approx\). If \(Q'\) has the norm of
\(Q\) and agrees with \(D(s_*+x)\) on \(R_3\), then
\[
             |T(P_0,x)f-Q'f|\le q|Q'f|\qquad(f\in R_1).
\]
There is a unique embedding \(\varphi_v:K\to\Omega\)
extending \(T(P_0,v)\). It has the norm of \(P_0\)
and \((a,v,u)\) is Gauss over its image of radii
\((1,1,r)\).

For every pair \(x,y\) jointly unit Gauss over \(L\),
\(T(P_0,x)\) extends to a unique embedding \(\varphi_x\)
of norm \(|P_0|\), and
\[
   |T(\varphi_x,y)f-T(P_0,x+y)f|
                         \le q |T(P_0,x+y)f|\qquad(f\in R_1).
\]
\end{proposition}
\begin{proof}
Apply the first row of \eqref{mx:fourwords} with
\(\beta,x/u\) at inclusion and use
Proposition~\ref{mx:actualpush}. The point after the
first move is precisely \(\pi|_{A_1}\), so the next
evaluation uses \(P_0\). Theorem~\ref{mx:liftmetric}
at \(\delta=\theta\) proves the relative inequality.
For \(x=v\) extend \(s_*\mapsto s_*+v\) fixing
\(K(a,v,u)\) by Lemma~\ref{fr:large}, using the
integral linear substitution and its integral inverse.
The transported \(Q'=jQ\) serves with these same
\(a,v,u\). The relative inequality proves injectivity
and passes to \(K\) by fractions. Thus \(\varphi_v\)
is within \(q\) of \(jP_0\) relatively on \(K\).
This proves the Gauss assertion by comparing the
coefficients of each polynomial at the fixed tuple.

Both \(\varphi_v\) and \(P_0\) extend fixing \(a\)
to points restricting from level six. Hence for every
bounded \(d\) the addition comparison starting at
\(\pi|_{A_1}\) gives
\[
                     T(\varphi_v,d)\approx T(P_0,v+d)
                             \quad\text{on }R_1 .
\]
Here the first move at \(v/u\) is the restriction
of \(\varphi_v\) with \(a\) fixed, by equality on
\(R_1[a]\) and the unit denominators.
Take \(d\) unit Gauss over \(K(a,u,s_*,v)L\).
Then \(v+d\) is also generic in place of \(v\), by
the invertible substitution on \(v,d\). Thus
\(T(P_0,v+d)\) extends to the restriction of a point
of norm \(|Q|\), fixing \(u\), by the preceding
argument. Apply Theorem~\ref{mx:liftmetric} once more.

Now \((v,d)\) is unit Gauss over \(L\). Extend the
substitution \((v,d)\mapsto(x,y)\) over just \(L\)
by Lemma~\ref{fr:large}. The fields in these extensions
are small by the same cardinal bound as before.
Naturality gives all assertions, including the norm
of any embedding agreeing with the first map, by
uniqueness on fractions. This substitution can move
\(a\).
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{mx:normlocus}
In two blocks \(Z,W\) put
\[
 B(Z)=T(P_0,Z),\qquad
 \Pi(Z)=T_3^+(P_0|_{R_3},P_0(\nu_3)Z/u).
\]
These are ring maps to \(\widehat L\langle Z\rangle\),
\(\Pi(Z)|_{R_1}=B(Z)\), and every bounded specialization
of \(\Pi\) is centred with the specified branch norms.
In the unit Gauss norms over the indicated coefficient
fields or their compositum, for \(f\in R_1\) we have
\[
\begin{aligned}
 \|B(Z)f\|&=|P_0 f|,\\
 \|B(Z)f-D(s_*+Z)f\|&\le q|P_0 f|,\\
 \|T(\Pi(Z),W)f-B(Z+W)f\|&\le q|P_0 f|.
\end{aligned}
\]
For \(f\ne0\) there is a nonzero homogeneous polynomial
\(H_f\) over \(\widetilde K\) with
\[
        \widetilde{B(Z)f/P_0 f}
             = H_f(\widetilde{s_*}+Z)/H_f(\widetilde{s_*}).
\]
Thus for \(|x|\le1\), extension of \(B(x)\) to a field
embedding of norm \(|P_0|\) is equivalent to
\(H_f(\widetilde{s_*}+\tilde x)\ne0\) for every
\(0\ne f\in R_1\). This holds on all nonzero scalar
multiples of \(\widetilde{s_*}\) as translated residues
and fails at zero. The relative addition inequality
holds whenever \(B(x)\) is injective and \(x+y\) lies
in this locus, for bounded \(x,y\).
\end{theorem}
\begin{proof}
Apply Lemmas~\ref{gl:hensseries} and~\ref{gl:adicvalue}
at the second and third coefficient rings. Before
division by powers of \(u\), the two scaled series at
inclusion on \(R_1\) agree coefficientwise in the
completion of \(R_3\) by the common field letter on a
unit Gauss tuple. Apply the continuous extension of
\(P_0\) there. Division by the indicated powers gives
restricted series since \(|P_0(\nu_i)/u|<1\).
The ring identities can be tested at a unit Gauss
tuple over \(L\). The reduction and monomial multiplier
clauses of the third transition prove the centred and
branch assertions even in the series norm. Hence \(\Pi\)
extends continuously to the completion of \(R_2\),
since the finitely many ideal generators have norms
bounded strictly below one. Apply this extension to
the second transition coefficients, then substitute
\(\Pi(Z)(\nu_2)W/u\) of norm below one. This gives
the stated bivariate series with the correct point
evaluations by convergence and the selected-root
description.

Evaluate the first two estimates at \(v\), which is
unit Gauss even over \(\overline{K(u,s_*)}\), containing
all coefficients of both series. Use
Proposition~\ref{mx:arbitraryaddition} with the translated
fourth evaluation. For the third use \((v,d)\) in the
proof there. The map \(\Pi(v)\) agrees with \(\varphi_v\)
on \(R_2\) by clearing denominators in \(R_1\).
The joint Gauss formula over \(L\) gives the entire
coefficient estimate.

Write \(D(Z)f=\sum c_I u^{-|I|} Z^I\) with
\(c_I\in\widehat K\), including the fourth scale.
Its norm is \(|P_0 f|\) by evaluation at \(s_*\).
All maximizing terms have one degree by independence
of \(r\), since completion preserves values of nonzero
elements and residues. Divide by one maximizing
coefficient and reduce to get \(H_f\).
Translation by \(s_*\) and the second estimate prove
the reduction formula. Preservation of every norm
on \(R_1\) gives the extension to fractions, and
homogeneity proves the assertion on the punctured
line. If all degrees were zero, at every bounded
parameter before scaling every nonconstant term
would be bounded by \(r\) times the constant norm
on all of \(R_1\). Together with nearness at zero
and passage to fractions this contradicts nontriviality
of the flow. Finally, when \(B(x)\) is injective,
its extension agrees with \(\Pi(x)\) by fractions.
Specialize the third inequality and use the reference
norm at \(x+y\).
\end{proof}

\subsection{One point for the three moves}

For a family \(\phi\) with parameters \(b=(a,v)\)
a move at \(b'\) from a field point \(P\) means
\(j\phi|_L\) with \(j\) an ambient isometry extending
\(P\) and taking \(b\) to \(b'\).
For a bounded tuple \(d\) over \(L\) compare the two
successive moves from inclusion at \(b',b''\) with
the single move at \(b'+b''+db'b''\), coordinatewise.
The law requires a uniform relative bound below one
on all of \(L\), for every pair jointly unit Gauss
over \(L\) and every choice of the three moves.

\begin{theorem}\ResultNode{Theorem}\label{mx:alllaws}
Every matching family in Theorem~\ref{mx:match} has
the law with \(d=(P_0(d_0),0)\) for the old law
coefficient \(d_0\). The extra torus has the law
exactly, with coefficient one at the scaling index
and zero elsewhere. There is a further family \(\sigma\)
fixing \(u\) with
\[
             \sigma^{\pm1}(P_0 f)=T^\pm(P_0,u,v)f
                                  \qquad(f\in R_1).
\]
Every such family satisfying even just the positive
identity has the law with \(d=0\).
Thus all these families are obtained together for
the given \(u,s_*,v,Q\), including the choice made
over any additional small subfield.
\end{theorem}
\begin{proof}
Take an arbitrary matching family \(g\) for \(g_t\).
Write \(Q_1,Q_2,Q_3\) for the three new outputs with
realizing isometries \(j_1,j_2,j_3\). They all fix \(u\)
since \(g\) does. Write \(P_1,P_2,P_3\) for the old
compatible outputs with isometries \(i_1,i_2,i_3\)
at the old witness pair \(a_1,a_2\) and its combined
parameter. The entries of \(d_0\) belong to \(R_1\),
so \(d\) is bounded. Denote by \(a',a''\) the heads
of \(b',b''\). They are jointly Gauss over \(P_0(K)\).
As in \eqref{mx:pushpoint}, there is one centred
\[
  P_*:H_*=\mathcal H_\kappa((R_2[a_1,a_2])_v)
                                  \longrightarrow\Omega
\]
agreeing with \(P_0\) on \(R_2\) and sending
\((a_1,a_2)\) to \((a',a'')\).

For the intermediate chart \(C\) of the compatible
triple put \(H_C=\mathcal H_\kappa((R_C[a])_v)\).
We claim
\[
 \begin{aligned}
  i_1(H_2),\,i_3(H_2),\,i_2(H_C)&\subset H_*,\\
  j_1\pi=P_*i_1,\quad j_3\pi=P_*i_3&\quad\text{on }H_2,\\
                            j_2\pi=P_*i_2&\quad\text{on }H_C .
 \end{aligned}
\]
Indeed \(i_1,i_3\) fix \(K\) and carry the parameters
to the prescribed polynomials in \(H_*\).
They carry units to units and the entire coefficient
rings into \(H_*\). Composition of presentations gives
the first two inclusions, then uniqueness in
Lemma~\ref{eq:ballimplicit} gives the first two identities
by checking on \(R_2,a\). For \(h\in R_C\),
\(i_2 h=i_1g_t h\in H_*\) as \(g_t(R_C)\subset H_2\).
The map \(i_2\) has the uniform ground bound of \(g_t\)
since \(i_1\) fixes \(\kappa\). Thus the changed-ground
assertion of the same lemma gives \(i_2(H_C)\subset H_*\).
To extend matching to \(h=l/m\) over \(R_1\), apply
\(\pi\) to \(g_t h\,g_t m=g_t l\) in \(H_2\) and divide
by \(g(P_0m)\ne0\). Now on \(R_C\)
\[
            j_2 P_0=Q_1 P_0=j_1 gP_0
                     =j_1\pi g_t=P_* i_1g_t=P_*i_2 .
\]
On \(a\) the two values are \(a''\). Uniqueness gives
the third identity. Since \(g_t(R_1)\subset H_C\),
we obtain simultaneously
\[
                  Q_i(P_0 f)=P_*(P_i f)
                        \qquad(i=2,3,\ f\in R_1).
\]

The differences inside \(H_*\) are small by compatibility.
The uniform estimate of \eqref{mx:pushpoint} therefore
applies. For a coordinate \(t_i\) apply \(P_*\) to
the identity from \eqref{mx:lawratio} after clearing
the negative powers of the monomial \(\varpi\) by a
product of second branches. Their \(P_0\)-images are
nonzero and keep their norms, so division gives
\[
        |Q_2P_0 t_i-Q_3P_0 t_i|
              \le |\varpi|\,|P_0 n_i|\le\theta |n_i|.
\]
Use Theorem~\ref{mx:liftmetric} with \(Q'=Q_2 Q\).
The relative estimate extends to \(L\) by agreement
on \(u\) and Gauss, with denominator \(|Q_2 f|\).
This proves the assertion for every matching family.

For the torus the two products of the scaling factors
give exactly the asserted combined factor. For
\(\sigma\), extend \(P_0 f\mapsto\varphi_v f\) fixing
\(a,v,u\) by the two Gauss assertions of
Propositions~\ref{mx:actualpush} and~\ref{mx:arbitraryaddition},
then use Lemma~\ref{fr:large}. On \(A_1\) the forward
move at \(v/u\) from \(\pi\) agrees with the restriction
of \(\varphi_v\) fixing \(a\). Cancel at level six to get
\(T^-(\varphi_v,u,v)=P_0\) on \(R_1\).
Apply \(\sigma^{-1}\) and naturality for the required
negative sign. Both signs take the generators of \(L(b)\)
into \(L(b)^\sharp_\eta\) by the presented evaluations.
The changes on \(\eta\) are uniformly small. Indeed
the unscaled second letter reduces to inclusion and all
its small coefficients at inclusion lie in the extended
maximal ideal of the completion of \(R_2\). Under the
continuous extension of \(P_0\) these are uniformly
bounded by the largest norm of an image of an ideal
generator, and the parameter scale has norm strictly
below one. Apply this to the differences on \(\kappa\).
Lemma~\ref{fr:transport} in both directions proves sharp
preservation.

For any family with the positive prescription and fixing
\(u\), all three moves in the additive law fix \(u\).
Writing \(x,y\) for the tails of the two parameter tuples,
naturality identifies \(Q_1P_0,Q_2P_0,Q_3P_0\) on
\(R_1\) with \(T(P_0,x),T(Q_1P_0,y),T(P_0,x+y)\),
respectively. Here the second isometry extends \(Q_1\).
Use Proposition~\ref{mx:arbitraryaddition} and extend
the bound by fractions and Gauss as above. The two
denominator norms coincide by isometry.
\end{proof}

\subsection{Two tests with explicit valuations}

In the following examples use additive values with \(v(t)=1\)
and independent residue constants in the Hahn field.

\begin{proposition}\ResultNode{Proposition}\label{mx:primetest}
Take \(k=\mathbf F_p\),
\(x=t,\ y=\sum_{j\ge1}t^{q_j}\), where \(q_j=1-1/\ell_j\)
for strictly increasing primes \(\ell_j\ne p\), and put
\(q_0=0\). Translation in \(y\) on \(K=k(x,y)\) has
radius \(|x|\). For \(a\) unit Gauss over \(K\),
take \(u\) Gauss over \(K(a)\) with
\(q_m<\lambda=v(u)<q_{m+1}\).
There is a chart of \(K(u)\) with monomial denominators
over \(k[x,y,u]\) adapting \(x,u\), stable under
\(u\mapsto u(1+a)\), in which \(y\mapsto y+uX\)
is integral on the ring and logarithmically integral
on the boundary, with a unit linear coefficient.
The radii of these charts approach \(|x|\) from above.
\end{proposition}
\begin{proof}
Write \(L_i=\prod_{j=1}^i\ell_j\),
\(s_i=\sum_{j=1}^i x^{q_j}\), and \(P_i(x,Y)\)
for the product of \(Y-s_i'\) over the conjugate
truncations obtained by independently multiplying
each summand by an \(\ell_j\)-th root of unity.
The product belongs to \(k[x,Y]\) by the action of
all \(L_i\)-th roots on \(x^{1/L_i}\) and invariance
under Frobenius of the constants. The closest root
is uniquely \(s_i\), with distance of value \(q_{i+1}\),
all others having smaller contact \(q_j,\ j\le i\).
Thus \(v(P_i/\partial_Y P_i)=q_{i+1}\) at \(y\).
No \(b\) algebraic over \(k(x)\) has \(v(y-b)\ge1\).
Otherwise \(v(b-s_i)=q_{i+1}\) forces value index
at least \(L_i\ell_{i+1}\) after adjoining \(b,x^{1/L_i}\)
to \(k(x)\), exceeding the degree for large \(i\).
Indeed distinct value cosets give linearly independent
elements. This proves transcendence, and factoring
rational functions over the algebraic closure of \(k(x)\)
gives contractivity at radius \(|x|\) on every linear
factor and its inverse. The displayed derivatives
exclude a larger radius.

Let \(m>0,\ L=L_m,\ b_j=Lq_j,\ b=b_m\) and
\(S(Z)=\sum_{j\le m}Z^{b_j}\).
For \(0\le i<m\) put \(n_i=L v(P_i(x,y))\).
These integers together with \(L\) generate \(\mathbb Z\),
since the closest factor adds \(q_{i+1}\) modulo
\(L_i^{-1}\mathbb Z\), and \(P_0=Y\).
Choose a Laurent monomial \(P\) in \(x,P_i(x,y)\)
of value \(1/L\), scaling it to leading coefficient one.
Fix \(M>\max(b,n_i)\). For arbitrarily large
\(Q=p^h\equiv1\bmod L\) put
\[
\begin{gathered} N=(Q-1)/L,\quad Z=P^Q/x^N,\quad V=u/Z^b,\\
 w=(y-S(Z))/u,\quad J=(x/Z^L-1)/Z^M.\end{gathered}
\]
The relative error of \(Z\) from \(t^{1/L}\) has
arbitrarily large value by Frobenius. Thus \(J,w,V\)
are small, with \(v(w)=q_{m+1}-\lambda\),
\(v(V)=\lambda-q_m\). Impose also \(Q>M+1\) and
\((Q-1)v(V)>M v(Z)\).

Express \(Z,V\) as monomials in new toric coordinates
with \(V^{Q-1}/Z^M\) integral and small. In the
irrational case use the two-dimensional cone argument
of Lemma~\ref{gl:adapt} with this strict inequality.
In the rational case write \(v(Z):v(V)=c:d\) in lowest
terms, \(ce+df=1\), and take
\(Z=h^c\zeta^{-f},\ V=h^d\zeta^e\).
Here \(h\) is small and \(\zeta=V^c/Z^d\) has
transcendental residue by Gauss. Start with the polynomial
ring in the two toric variables and \(w,J\), localized at
the ideal generated by all the small variables. For now
these are indeterminates.

Substitute \(x=Z^L(1+Z^M J),\, y=S(Z)+Z^b Vw\).
Each \(P_i/Z^{n_i}\) for \(i<m\) has nonzero constant
in \(k\) and remainder in \((Z,V)\). At \(J=0\) this
follows by factoring the truncation distances, all
of \(Z\)-order at most \(b\) before adding \(Z^b Vw\).
Every change owing to \(J\) has a factor \(Z^{L+M}\)
before division. Thus \(P/Z=1+B\) with \(B\in(Z,V)\).
The defining equation of \(Z\) becomes
\[
                 \frac{(1+Z^M J)^N-1-B^Q}{Z^M}=0 .
\]
Its left side is integral with linear part \(NJ\)
since \(V^Q/Z^M=V(V^{Q-1}/Z^M)\) and \(p\nmid N\).
The quotient is regular with parameters the small
toric coordinates and \(w\). Its map to \(K(u)\)
is injective since the image generates the field
of transcendence degree three and the original polynomial
ring has four variables. The residue of \(K\) is \(k\)
and its value group lies in \(\mathbb Q\). In the
irrational case adjoining \(u\) adds one value rank
and leaves the residue unchanged by the unique largest
term. In the rational case the residue transcendence
degree is one since independent residues would lift
to independent elements over \(K\) by reduction of
a relation after normalizing its largest coefficient.
Thus the chart has the required dimensions and residue
condition. The denominators in the formulas are products
of \(x,u,P_i\) for \(i<m\), all monomial. Clear them
together before dividing by any unit of the local ring.

The torus fixes \(Z,J\), scales \(V\) by \(1+a\)
and divides \(w\) by it. Thus both signs preserve the
localized Gauss product and its implicit ring. Gauss
also gives the ambient isometry by Lemma~\ref{fr:large}.
For the translation use \(w+X\) in the calculation of
\(P_i/Z^{n_i}\), holding \(Z,J,V\) fixed there.
The changed ratios \(P_i'/P_i\) lie in \(1+VX R[[X]]\)
for this chart ring \(R\). Hence
\(Z'/Z\in1+V^Q X^Q R[[X]]\).
The toric ratios are integral units. In \(J\) the
extra division costs at most \(Z^M\), and
\(w'-(w+X)\in X^Q R[[X]]\) since \(V^{Q-1}/Z^b\)
is integral. Unit denominators remain invertible.
For \(m=0\) use \(Z=x,V=u,w=y/u\) with the same
toric change, omitting the extra inequality and \(J\).
Then \(w'=w+X\) exactly.
\end{proof}

\begin{example}\ResultNode{Example}\label{mx:losstuples}
The tuple \(a\) need not be Gauss over \(\varphi_x(K)\)
in Proposition~\ref{mx:arbitraryaddition}.
Take two disjoint increasing sequences of primes
\(\ell_{ij}\ne p\), set
\[
     x_0=t,\qquad y_i=\sum_{j\ge1}t^{2-1/\ell_{ij}},
       \qquad K_0=K=\mathbf F_p(x_0,y_1,y_2).
\]
Use the origin chart on these three coordinates with
sole boundary \(x_0\) at all four stages. Take no old
families or extra letters. For the other index \(l\ne i\)
no element algebraic over \(\mathbf F_p(x_0,y_l)\)
has contact at least two with \(y_i\).
The value denominators of this base use only primes of
sequence \(l\), by the Hahn realization. The index
argument of Proposition~\ref{mx:primetest} applied
to sequence \(i\) therefore still gives the lower
bound \(L_m\ell_{i,m+1}\) for the relative value
index, with \(L_m=\prod_{j\le m}\ell_{ij}\).
It also works over \(\mathbf F_p(x_0)\). This proves
independence, and the valuation has rank one and
residue \(\mathbf F_p\).

For every nonzero polynomial \(f\) the substitution
\(y_i\mapsto y_i+x_0^2 S_i\) divided by \(f\) has
constant one and strictly small other coefficients.
For one variable factor over the algebraic closure of
the other coefficient field and use the strict contact
bound. Then expand each nonzero coefficient in the other
variable. In particular \(\partial_{y_i}\) has bound
\(|x_0|^{-2}\). For \(\partial_{x_0}\) preserve the
norms of \(f\) and its nonzero partials by truncating
first \(y_1\) and then \(y_2\) far enough. The first
truncation uses the contact bound over
\(\mathbf F_p(x_0,y_2)\), the second the bound over
the algebraic closure of \(\mathbf F_p(x_0)\).
On the resulting fractional polynomials \(x_0\,d/dx_0\)
is contractive as all denominators are prime to \(p\).
The derivatives under this operator of the two truncated
series have norms at most \(|x_0|^{b_0}\) with
\(b_0=\min_i(2-1/\ell_{i1})\). The chain rule yields
\[
             |x_0\partial_{x_0}f|
                   \le\max(1,|x_0|^{b_0-2})|f|.
\]
The quotient rule and Proposition~\ref{eq:thick} give
thickness. The assumption of monomialization at all
thick embeddings here follows from
Corollary~\ref{gl:fullLU} over the prime field.
At a trivial valuation take the field itself as centre.

Take \(u=t^\alpha\) for irrational
\(\max_i 1/\ell_{i1}<\alpha<1\), and \(a,s_*,v\)
pairs of constants with all six residues independent.
Use \(\nu_i=x_0,\ |u|^{-1}<\rho<|x_0|^{-1}\).
At every level use all centred points preserving the
branch norm. The two signed moves add
\(\pm x_0^2 S_i\) to \(y_i\) in point values and
fix \(x_0,a\). All denominators retain unit residue.
The scaled transitions add \(\pm x_0 Z_i\).
They act by residual-one multipliers on monomials.
The polynomial test above gives the original field
letters at bounded parameters also for fractions, using
a simple reciprocal equation for the normalized denominator.
Addition and inversion are exact, so one can take
\(\theta=0\). At parameter \((1,0)\) the orbit
polynomial of the \(m\)-th truncation of \(y_1\)
has relative change of norm
\(|x_0|^{1/\ell_{1,m+1}}\) by the unique closest
factor. Thus the action is nontrivial up to nearness.

The push fixes \(x_0,u\), with
\(Qy_i=y_i+x_0^2 s_{*,i}/u\).
The elements \(uQy_i/x_0^2\) have residues those of
\(s_{*,i}\) by the lower bound on \(\alpha\), giving
a Gauss basis with \(x_0,u\). The pair \(a-s_*,v\)
is jointly unit Gauss over \(L\) by translation over
\(\overline{K(u,s_*)}\).
At the first move the field map sends \(y_i\) to
\(y_i+x_0^2a_i/u\). The norm is unchanged from
\(P_0\), but the image of \(y_1/y_2\) has residue
\(\tilde a_1/\tilde a_2\), precluding Gauss for \(a\).
Also the first parameter \(-s_*\) gives inclusion,
injective with the wrong norm, while the second
parameter \(s_*\) returns the sum to the norm locus.
\end{example}

\paragraph{Where the estimates can fail.}
In \(\mathbf F_3((t))(X)\) take \(X\) Gauss of radius
\(|t|^N,\ N>2\). Send \(t\) to \(t+t^N\) and
\(X\) to \(X+t^N\). This is isometric by the leading
term on coefficients and the two contractive translations.
It fixes \(V=X-t\), and the relative change on
\(\mathbf F_3(t)\) is at most \(|t|^{N-1}\), but that
on \(V+t\) is one. Thus fixing a transcendental
variable alone does not propagate a relative bound.
On \(\mathbf F_p[t]_{(t)}\) the substitution \(t\mapsto t^2\)
changes every element by at most \(|t|\) and changes
\(t\) by exactly its norm, isolating the coordinate
hypothesis. A centred map on
\(\mathbf F_p[t,tz]_{(t,tz)}\), \(z\) a transcendental
residue constant, can even kill \(tz-t\) by sending
both generators to \(t\). Also the small ideal of the
valuation ring of \(\mathbf F_p(t^\mathbb Q)\) has
no uniform norm bound below one by the elements
\(t^{1/n}\).

For the completion hypothesis take a transcendental
\(h\in t\mathbf F_p[[t]]\) over \(\mathbf F_p(t)\),
which exists by countability. Put \(s=h^p\).
For successive truncations \(h_n\), the elements
\(s-h_n^p\) tend to zero in norm and stay nonzero
modulo \((s,t)^2\) in \(\mathbf F_p[t,s]_{(t,s)}\).
The independent family \(1,s\) over the field of
\(p\)-th powers loses its lower bound. Over
\(\mathbf F_p(t)\) itself every \(h(t)\) is sharp,
by adjoining equations \(W=t,\ Y=h(W)\) with unit
total determinant. This distinguishes the analytic
operation from algebraic henselization.
\sectionbreakifneeded
\section{Formal flows with prescribed coordinates}\label{fr:axis-sec}

There is a useful extra freedom in Theorem~\ref{fr:sharpfull}.
The axes to be stabilized need not come from coordinates, even
though one coordinate translation is essential to the proof. We
explain this distinction, and give finer information on the
orders detectable on a chart.

Use a homomorphism \(\tau\) as in Lemma~\ref{fr:tight}, with
law \(X+Y+qXY,\ \tau(q)=q,\ |q|\le1\). For a \emph{flow} assume
the centred model \(S\) over \(k\) has a finite absolute ring
\(p\)-basis whose images are polynomial. Write \(d\) for the
cap, \(s\) for the endpoint. An axis at \(z\) uses the series
\(\sigma_U(f)=\tau(f)(zU)\). Call it integral on a chart \(R\)
if it preserves \(R\) coefficientwise and
\(L_i(U)=\sigma_U(x_i)/x_i\in R[[U]]\) for each branch.
A witness will mean a unit in a positive degree on a ring
element or in such a normalized branch series.

\begin{proposition}[Simultaneous coefficient bounds]\ResultNode{Simultaneous coefficient bounds}\label{fr:axisbound}
Extend a flow to any finite Gauss extension fixing the variables.
For \(T=\sum c_j\tau_j\) with coefficients in the ambient field
and finite support the supremum of \(|Tf|/|f|\) and its attainment
are unchanged. At an admissible \(0<t<1\) with all positive
inequalities strict on every nonzero input, the same holds if
\(\sup |c_j|t^{-j}<\infty\). In particular this tests the
difference of evaluations at any two parameters of norm at most
\(t\).
\end{proposition}

\begin{proof}
On a polynomial in the new variables, some coefficient has at
least the quotient in question, by the Gauss maximum. For a
fraction \(f=P/G\), compare
\[
              \tau(f),\qquad G^{-m}\tau(PG^{m-1}),
                           \qquad m=p^a .
\]
Their ratio in the order second over first is
\((\tau(G)/G)^m\), equal to one modulo degree \(m\). This
settles the finite test. In the infinite test, on each nonzero
element of \(S\) the series is restricted at \(t\), with strictly
dominant constant by coefficient boundedness and strictness.
These properties pass to the polynomial ring and then to fractions
by geometric inversion. For \(\delta=\|\tau(G)/G-1\|_t<1\)
the difference in the tested values is bounded by
\((\sup |c_j|t^{-j})\delta^m|f|\). Thus each nonzero value
has exactly the norm obtained in the polynomial comparison
for sufficiently large \(m\). Zero values give no obstruction
to either assertion. Take \(c_j=v^j-w^j\) for the last test.
\end{proof}

\begin{theorem}[Orders of logarithmic coefficients]\ResultNode{Orders of logarithmic coefficients}\label{fr:axisideal}
Suppose \(z\in R,\ |z|<1\) and \(\sigma\) is integral. Put
\(D_j=[U^j]\sigma\), and let \(J_n\) be the ideal generated
by \(D_jR,[U^j]L_i\) for \(1\le j\le n\) and all \(i\).
Every toric refinement \(R'\) preserves integrality and has
\(J_n'=J_nR'\). The ideal is generated by the finite list
\[
  D_{p^a}y_l,\quad D_{p^a}W_b,\quad [U^{p^a}]L_i
                          \qquad(p^a\le n).
\]
Consequently the maximum coefficient norm through any positive
order is unchanged, and the first order of a witness, if any,
is a power of \(p\). If the action is nontrivial then
\(qz\in R\) and \(\sigma_U(z)/z\in R[[U]]\).
\end{theorem}

\begin{proof}
A new branch is a Laurent monomial in old ones. Take products
and formal inverses of the \(L_i\) to see the assertion about
integrality, extending first to the algebra adjoining the
branches, then to the centre since norm-one denominators have
unit constant. Modulo \(J_n R'\) and \(U^{n+1}\) this calculation
gives the identity and normalized branch series one. Conversely
an old branch is a monomial times a unit in the new chart. The
reverse calculation modulo \(J_n'\) gives equality of ideals.

For the assertion about the orders we use the binomial argument
of Hoffmann and Kowalski \cite[Lemmas 3.13 and 3.16]{eqHK}.
Here even the scale may move. Exclude the identity action, so
\(z\ne0\). Formally, with the outer map acting on coefficients,
\[
 \begin{gathered}
 \sigma_U\sigma_V=\sigma_{U+M(U)V},\qquad
 M(U)=\frac{\sigma_U(z)}z(1+qzU),\\
 \sigma_U(D_jf)=M(U)^j\sum_{n\ge j}\binom nj D_n f\,U^{n-j}.
 \end{gathered}
\]
At any height-one prime of \(R\) use its discrete valuation \(v\).
The minimum coefficient valuation on series bounded below is
additive on products, by reduction after extracting a power of
a uniformizer. Both factors of \(M\) are bounded below and have
constant one. Minimize \(v(D_j f)\) for \(j>0,\ f\in R\).
The minimum is finite since \(K=\operatorname{Frac}R\).
For a minimizing pair both the left side and the sum on the
right have precisely this minimum by their constant terms and
\(D_j f\in R\). Hence the minimum on \(M\) is zero, and likewise
on each factor. Intersect the height-one rings of the regular
domain \cite[Tag \stacks{031T}(2)]{Stacks}.

For \(n\) not a power of \(p\), choose \(0<j<n\) with
\(\binom nj\) nonzero modulo \(p\), by the base-\(p\)
expansion of \((1+X)^n\). In degree \(n-j\) the last identity
modulo \(J_{n-1}\) leaves just \(\binom njD_n f=0\).
Taking the coefficient of \(U^{n-j}V^j\) in
\[
                  L_i(U)\sigma_U(L_i(V))=L_i(U+M(U)V)
\]
gives the same conclusion for the normalized coefficients.
Thus \(J_n=J_{n-1}\) at such \(n\).
At a power of \(p\), reduce further by the indicated coordinate
generators at that order. The action becomes constant through
order \(n\) on all coordinates, hence on \(R\), since
\(R=R^{p^a}[x,y,W]\) for \(p^a>n\) by Lemma~\ref{fr:finite}.
This proves the formula inductively. The norm of any combination
over a bounded ring is at most the maximum on the generators,
giving the norm assertion, with zero for an empty list.
\end{proof}

\begin{example}[Prescribing all jumps]\ResultNode{Prescribing all jumps}\label{fr:axisorders}
On the discrete valuation chart
\(R=\mathbb F_p[x,W]_{(x)}\) let \(b_0\ge\cdots\ge b_h=0\)
be integers. Write \(N=p^h,\ t=x^NW\). On the original
model \(\mathbb F_p[x,t]_{(x,t)}\) fix \(x\) and add
\(\sum_{j=0}^h x^{N-p^j+b_j}X^{p^j}\) to \(t\).
This is additive by Frobenius, with nonnegative exponents and
polynomial images of the ring basis, and extends at the centre
by formal inversion. Scaling by \(x\) adds
\(\sum x^{b_j}U^{p^j}\) to \(W\). Thus the whole valuation
ring is preserved, and division by powers of the fixed
uniformizer gives the field bound. With any cap above \(|x|\)
this is exactly the endpoint by the last term on \(W\).
Here \(J_n=(x^{b_j})\) for \(p^j\le n<p^{j+1},\ j<h\),
and \(J_n=R\) from order \(N\) on.
\end{example}

\subsection{The chart with marked axes}

\begin{lemma}[Realization at a fixed tight scale]\ResultNode{Realization at a fixed tight scale}\label{fr:axistight}
On \(K(v)\), for a fixed Gauss extension, let a chart adapt
\(z\in K,\ |z|=s,\ \tau(z)=z\) and a tight witness \(f\)
for the endpoint. Suppose it has monomial denominators over
\(B[v]\), where \(B\) presents \(S\). If a stable family fixing
\(v\) realizes the flow on \(S\) at \(za_j\), then scaling by
this same \(z\) gives integrality and a witness on the chart
for every extension of the flow fixing \(v\).
\end{lemma}
\begin{proof}
All such extensions agree on the field by formal division.
Lemma~\ref{fr:fixed} gives the evaluation formula on the
enlarged centred model. Apply the proof of
Corollary~\ref{fr:preserve} to monomial denominators in
\(B[v]\). In Lemma~\ref{fr:divide} use \(Q=1\) and the
truncation before degree \(l\) as \(P\), since \(z\in\mathfrak
m_R\) and the remaining terms belong to \(z^l R[[U]]\).
This gives integrality without requiring \(z\in S\).
If all positive coefficients in the assertion reduced to zero,
the normalized series of the monomial \(f\) would reduce to
one by multiplication and inversion, contradicting tightness
on \(f\).
\end{proof}

\begin{theorem}[Arbitrary flows and retained indices]\ResultNode{Arbitrary flows and retained indices}\label{fr:axisall}
In Problem~\ref{fr:scproblem} the translations may be any
finite list of flows with individual caps \(d_i\). The output
scales \(u_{b(i)}\) may be taken of norms \(<\gamma s_i\).
Alternatively, for any indicated tight axes with given families
as in Lemma~\ref{fr:axistight} and old scales in a designated
subset of \(\chi\), keep exactly those scales. One chart
has monomial denominators over \(B[u]\) for every affine
presentation \(B\) of every old \(S\). All new variables can be
taken jointly Gauss over any prescribed small overfield of
\(K(a)\). Every old family extends with agreement on the full
old sharp field, and every coordinate torus on the new variables
is stable.
\end{theorem}

\begin{proof}
First join one affine model for each \(S\) to \(A\) and add
the finite denominator requests in Proposition~\ref{fr:scales}.
Also add the prescribed old scales and their tight witnesses.
Clearing inside the centred models as in that proposition gives
the assertion about every \(B\), also with polynomial variables
adjoined. This choice is made before any subsequent refinement.

We give the changes to the induction of
Theorems~\ref{fr:close} and~\ref{fr:sharpfull}. In corank
zero the proof of Theorem~\ref{fr:successor} already applies
by Proposition~\ref{fr:scales}. In positive corank retain the
ordinary separating translation used in
Proposition~\ref{fr:motion}. In the list of moves for an
unmarked axis use \(\tau(z_iY)\) at the new Gauss variable
of norm \(s_i\). This move has the required field bound by
Lemma~\ref{fr:fixed}, generic automorphism and exact law
with coefficient \(q_i z_i\) by Proposition~\ref{fr:formal}.
The approximations needed in Theorem~\ref{fr:generic} are
truncations on the centred ring, with constant denominator.
On fractions, cross multiply the two approximations, normalizing
the denominator by its constant. Its coefficients are bounded
by the field inequality. In particular all generic comparisons
use actual automorphisms. No additive law on an unmarked axis
is needed. A strict axis is vertical by its strict inequalities
on each field element and inversion on fractions, so the
commutator calculation in Proposition~\ref{fr:motion} still
applies. Only the separate distinguished motion uses scalar
addition on an entire fibre.

For the analytic estimates, the proof of Lemma~\ref{fr:strictwords}
uses on each inner letter only coefficient preservation of a
centred affine model containing the ground, strictness on
nonzero fractions and a radius below one. Use \(S\) for that
model. In the choice of the raised point of
Theorem~\ref{fr:analytic} keep also \(|q_i|\) when nonzero.
The model remains centred by the finite tests there, and the
basis and polynomial identities are algebraic. Thus the axes
at the new point are again flows with the same caps. Adjoining
the push variable and later variables preserves these assertions
by Lemma~\ref{fr:fixed}. The estimates on the returned
coefficients and witnesses in Theorem~\ref{fr:successor}
and its several-variable form use only the scaled field bound,
the finite upper tests of Lemma~\ref{fr:tight}, and for the
strict axes below cap the commutator bound just verified.
The two losses there can be taken with product \(<\gamma\),
since every endpoint is positive. The descent of the sharp
automorphisms is unchanged. This verifies the induction for
all the unmarked axes. Use Lemma~\ref{fr:axistight} for the
marked ones, leaving their old indices unchanged.

Finally realize the weights over the specified overfield by
Proposition~\ref{fr:gaussweights}. A family agreeing on \(K\)
and fixing \(a\) agrees on the entire closure of \(K(a)\) by
continuity. For the last assertion one stable torus for each
coordinate suffices. Permute the unit Gauss parameters, which
preserves the local sharp ring, to use any required slot.
Compose the resulting tori. The branch ratios multiply after
applying the outer automorphism to the inner ratio. Any other
isometry with the same prescriptions agrees on the rational
field and therefore on its closure, as does its inverse by the
explicit reciprocal factors. This last argument requires only
the existence of the separate tori.
\end{proof}

\subsection{Auxiliary variables on the two sides of a push}

\begin{lemma}[Adding and returning variables]\ResultNode{Adding and returning variables}\label{fr:axisfold}
One may first adjoin any finite tuple of prescribed small
positive Gauss radii to the torus coordinates of
Theorem~\ref{fr:axisall}, include these coordinates in the
affine model and adaptation requests, and subsequently count
them in the output tuple. One may also lengthen the parameter
tuple by any jointly unit Gauss tuple when extending families.
\end{lemma}
\begin{proof}
The Gauss maximum allows interchanging the tuples. Apply
Lemma~\ref{fr:complete} to both signs, fixing the new coordinates
or slots. This preserves the uniform law estimate using zero
law coefficients in unused slots. Even without a law the
extension and inverse construction works, and strict displacement
persists if present, by the polynomial maximum and the quotient
rule. Include one new coordinate torus per variable using an
original slot. All old scales keep their old indices. The
flows fix the new tuple, with unchanged endpoints by
Lemma~\ref{fr:fixed}. The enlarged tuple of designated scales
may include the new variables, which are semi-invariant under
all these maps. Thickness follows by grouping exponents modulo
\(p\) after clearing a common \(p\)-th power denominator.
For old basis constant \(C>0\) in a lower estimate, the new
one can be taken as \(C\min_{I<p}r^I\) at weights \(r\).
The increase in rational rank is the rank of the weights
modulo the old divisible value group. Each remaining variable,
raised to a suitable power and normalized by an old scalar and
a Laurent monomial in the independent variables, gives a unit
with independent residue, by Gauss. Thus corank is unchanged
by the dimension inequality.

On return concatenate the two tuples in order. The fields
and models agree, since \((B[v])_v=(S[v])_v\) for a presentation
of \(S\), where the subscripts denote localization at the
valuation. A scale in the first new block becomes an output
scale, all old marked scales stay fixed, and all tori are
stable by the last argument of Theorem~\ref{fr:axisall}.
The order of choosing the tuples can start over any small
overfield and continue over each successive compositum.

In positive corank, take first \(v_1,v_2\) of equal radius.
Then \(\omega=v_1/v_2\) is unit Gauss over \(K(v_1)\),
by clearing \(v_2\)-powers in a polynomial. Its multipliers
are quotients of the two multipliers. Choose the strict
additive translation of Theorem~\ref{fr:start} on the
original field and extend it fixing both variables and the
old torus coordinates. For the latter requirement one can
start on \(K_0\), which is thick with the same positive
corank by Lemma~\ref{fr:torusLM} and the preceding dimension
calculation. Use a third Gauss variable \(v_0\) of its
endpoint norm as the multiplier. By Propositions~\ref{fr:formal}
and~\ref{fr:axisbound} this gives an additive family with
strict displacement of supremum one, fixing \(\omega\) and
every torus coordinate. It evaluates at every bounded scalar
by Lemma~\ref{fr:letters}, with the additive law on points
by restricted substitution. Its displacement on generic
parameters is the coefficient maximum. Insert this family
alongside the last torus. The two earlier enlargements
may include an identity family. Thus the extra semi-invariant
and distinguished family can be prepared before any further
choice of discs.
\end{proof}

\begin{lemma}[Moving the centre of a flow]\ResultNode{Moving the centre of a flow}\label{fr:axismove}
Let \(Q\) be a field embedding bounded on \(S\), with
\(|Qq|\le1\). Conjugating all coefficients gives a flow
of the same cap over \(Qk\), on \((QS)_v=(QB)_v\) for
every presentation \(B\). Suppose \(g\) realizes the old
flow at \(za_j\), \(g'\) fixes \(Qz\), and a bounded
specialization \(\pi\) fixing \(a\), agreeing with \(Q\) on
the represented field elements and preserving strict smallness
takes \(g f\) to \(g'(Q f)\) for \(f\in S\). Assume its
domain contains \(S,z,a_i,g f\) and, for \(z\ne0\), every
normalized tail
\[
         z^{-E}\left(g f-\sum_{e<E}\tau_e(f)(za_j)^e\right).
\]
Then \(g'\) realizes the moved flow at \((Qz)a_j\) on the
entire new model.
\end{lemma}
\begin{proof}
Boundedness on \(S\) preserves its units and the trivial
norm on \(k\), since inverses are present. Thus localization
in stages gives the assertion for \(B\). Formal inversion
and clearing denominators by \(p\)-th powers preserve the
coefficient and basis conditions. The new truncation error
is bounded by \(|Qz|^E\) by applying \(\pi\) to the normalized
tail, and \(z=0\) uses only the constant term. This proves
the assertion on \(QS\). Bounded coefficients and \(|Qz|<1\)
permit inversion of every denominator of norm one.
\end{proof}

\begin{proposition}[One finite choice at a lower point]\ResultNode{One finite choice at a lower point}\label{fr:axislower}
In the situation of \S\ref{mx:pushfamilies}, write
\(F=Q(K(u))=(QK_0)(Q\chi,u)\), \(Qu=u\),
\(\eta=Qk,\ \alpha=(a,c)\). Use a push with its given
families, the extra family of the motion and the \(u\)-torus.
Let \(R_1,R_2,R_3\) denote the first three successive chart
rings. Suppose \(S_i\subset R_1,\ q_i\in R_2\), and for
each selected \(s_i<d_i\) suppose two monomials of \(R_2\)
give
\[
    |f|<|\tau_e(f)|t^e,\qquad 0\le t<\gamma s_i.
\]
Then any list of selected indices, with repetitions allowed,
gives a lower problem over \(\eta\), with one new coordinate
\(b_i\) and one axis per occurrence, no marked axis required,
on \(F(b)\). The endpoint of this axis equals
\(|b_i|<\gamma s_i\) and the model is
\((Q S_i[u,b])_v\). All these axes fix \(u,b\). The only
designated coordinates needed are the \(b_i\).

The model and adaptation requests for this problem can be
chosen so that \emph{any} subsequent solution with additional
variables \(w\) has monomial denominators over
\(Q(B_1)[u,b,w]\), for a chosen presentation \(B_1\) of
\(R_1\). It contains \(QR_3\), carries its monomials to
monomials, and every element of \(Q\mathfrak m_{R_3}\), as
well as \(Q\nu_3/u\), is divisible by the entire new boundary.
The stable families include the pushed families and motion
on \(F(\alpha)\), fixing \(b,w\), and all tori of
\(u,b,w\) over \(QK\) at the original parameters.
\end{proposition}
\begin{proof}
The old tori on \(Q\chi\) use their original slots by the
agreement of the push on \(K(a)\) and fix \(u\). Conjugate
the \(u\)-torus by a permutation of \(\alpha\) if needed
to use an original slot. The permutation is isometric and
transports the law. The field identity, independence, smallness
and finite generation follow by injectivity and transport.
An embedding of \(QK_0\) composes with \(Q\) to give the
required local monomialization on every thick image.
Thickness of \(F\) restricts to \(QK_0\) by rational independence
and the basis estimate, so Lemma~\ref{fr:torusLM} applies.

The push preserves residues on \(R_3\) and norms of its
monomials by its branch and unit formulas. In particular
Lemma~\ref{fr:axismove} applies, also with \(u\) adjoined
since a norm-one polynomial in the small \(u\) has norm-one
constant. The law coefficient is bounded. The displayed strict
inequality forces \(e>0,\ t>0\) and persists at the push.
Lemma~\ref{fr:tight} gives positivity and the resulting upper
bound, which follows directly from the cap if \(s_i=d_i\).
Choose \(b\) of the endpoint norms over the compositum of \(F\),
the original field, all push parameters and any specified small
field. Apply Lemmas~\ref{fr:fixed} and~\ref{fr:axisfold}.
Adjoin to the list of families one realization per scale \(b_i\)
by Proposition~\ref{fr:formal}, using one original parameter
slot throughout. All old entries and these flow entries fix the
\(b_i\), and the separate tori act by multiplication. The corank
is still the strictly smaller one of \(F\).

Choose a presentation \(B_3\) of \(R_3\) containing \(B_1\).
By monomial denominators over \(B_1\), clear its finitely many
generators by one monomial \(D\in B_1\). Use
\(Q(B_3)[u,b]\), requesting \(u,b,QD\), images of the
parameters of \(R_3\) and \(Q\nu_3/u\). The last has norm
less than one by the push inequality. Choose a small overfield
containing all data thus far before \(w\). Successive Gauss
extensions now give the embedding extending \(Q\) and fixing
\(b,w\), with image \(F(b,w)\), and the old Gauss conditions
by permutation. Any monomial denominator over the larger
model and its numerator clear simultaneously by a power of
\(QD\) into \(Q(B_1)[u,b,w]\). Images of norm-one denominators
remain units. Each image of a parameter is divisible by the
whole boundary, giving the assertion on the maximal ideal by
generation. Stable extensions agree on \(F(\alpha)\), hence
on its closure with inverse agreement there. Compose the
coordinate tori as in Theorem~\ref{fr:axisall}. To discard
\(c\), extend a torus at \(a\) fixing \(c\) by Gauss, and use
Proposition~\ref{mx:presring} with the explicit reciprocal
inverse on the rational field. This argument uses no other
property of the later solution.
\end{proof}

\subsection{Reading the same axis on two balls}

\begin{lemma}[The parameter on a chart]\ResultNode{The parameter on a chart}\label{fr:axisletter}
Suppose a strict letter acts on \(S\subset R_1\) by evaluating
the flow at \(P(z)s\) over each isometric point \(P\).
Let its implicit extension from \(R_1\) to \(R_2\) use the
nonzero monomial \(\nu\), and \(z/\nu\in\mathfrak m_{R_2}\).
For every admissible coefficient point \(\pi_2\) on \(R_2\)
and \(|\sigma|\le1\), its value on \(f\in S\) is
\[
          \sum_e\pi_2(\tau_e f)(\pi_2(z/\nu)\sigma)^e .
\]
\end{lemma}
\begin{proof}
The implicit function over \(R_2[U]\) lies in the restricted
series ring over \(\widehat R_2\) for the maximal ideal
topology. Indeed Newton iteration from its prescribed residue
solution, using a polynomial inverse Jacobian modulo that
ideal, converges there and every admissible point evaluates
the limit. Every small generator has strictly small image,
so convergence holds uniformly in the bounded parameter for
each fixed point. The displayed series has the same property.
The completion embeds in the ambient field by the small-element
criterion of Lemma~\ref{eq:small}. At inclusion take \(U\)
Gauss of radius \(|\nu|\) over the field and \(s=U/\nu\).
The two series agree by the extension identity. Gauss remains
valid over the metric closure, so even one such value
distinguishes all restricted series. Evaluate the resulting
identity at \(\pi_2,\sigma\).
\end{proof}

\begin{proposition}[The uniform boundary obstruction]\ResultNode{The uniform boundary obstruction}\label{fr:axisball}
Assume the two-ball comparison of Theorem~\ref{mx:totalreturn}.
Let \(z\) be the original monomial scale and \(v\) a new
auxiliary coordinate with \(|v|\le |z|\rho_A\), where
\(\rho_A=|\nu|^{-1}\) and \(|z|\rho_A<1\).
Assume \(Qz\) monomial of unchanged norm. On the two sides
use the flows with centres obtained from \(S\) and \(QS\)
by adjoining the fixed auxiliary tuple and localizing at the
centre. Use monomial denominators over affine submodels as in
Theorem~\ref{eq:ballflow}, also from \(R_1\) over a presentation
of \(S\). If the pushed flow is integral at \(v\), every old
ball point has all open-unit translates at \(v\). If there is
a pushed witness, one finite set of residues excludes all
other unit translates at every old point. For finitely many
such axes one toric chain gives integrality and the corresponding
witnesses on the old side, retaining all previous chart and
stability conclusions.
\end{proposition}
\begin{proof}
On either side let \(\iota\) be the embedding of the original
field. For two ball points agreeing on the fixed tuple,
a flow translate with parameter \(d\) is equivalent to a
letter translate at \(c\) when
\(\pi(v)d=\pi(\iota z)c,\ |c|\le\rho_A\).
Indeed take \(\sigma=\pi(\iota\nu)c\) in
Lemma~\ref{fr:axisletter}. The identity on \(S\) extends
to \(R_1\) by testing a denominator and its product with
the element, since monomial denominators have nonzero image.
In reverse, the same identity extends to the fixed variables,
then through every norm-one denominator by the strict bound
on \(\pi(\iota z)c\). Thus neither direction uses analytic
continuation outside the given parameter range.

For \(\pi_0\) and its corresponding \(\pi_1\), take
\[
    c=\frac{\pi_0(v)}{\pi_0(z)}d,\qquad
    d_1=\frac{\pi_1(Qz)}{\pi_0(z)}d .
\]
Then \(|d_1|=|d|\) and the parameter identities hold on
both sides. Apply the assumed equivalence and
Theorem~\ref{eq:ballflow}. The factor multiplying \(d\) has
the same residue as \(Qz/z\), independently of the points,
by the branch and unit estimates. Pull the finite exceptional
set back by this single residue multiplier.

Now apply the converse of Theorem~\ref{eq:ballflow} to each
axis successively. A ball point restricts along a toric
refinement and extends uniquely back by the Laurent formulas
and unit localization. This transports the translate test
unchanged, since the prescribed centre and fixed elements
are already in the old ring. Theorem~\ref{fr:axisideal}
retains all former coefficients and witnesses, even at
nonmonomial old scales. Adaptation persists by domination,
since each new boundary prime receives a positive order from
some old branch. Monomial denominators compose by clearing
both terms, and stability persists by
Proposition~\ref{mx:presring}.
\end{proof}

\begin{corollary}[Returning from one lower corank]\ResultNode{Returning from one lower corank}\label{fr:axisreturn}
A push and return satisfying the preceding comparisons for
all strict axes also suffice for the inductive step of
Theorem~\ref{fr:axisall} with prescribed original tight scales.
\end{corollary}
\begin{proof}
Use the finite join there for the first chart. Once
\(\rho_A>1\) with \(s_i\rho_A<1\) is fixed, choose
\(1<\lambda^2<\min(\gamma,\rho_A)\). In the later requests
include all old scales, nonzero law coefficients, tight
witness pairs, and the finite upper tests of Lemma~\ref{fr:tight}
with loss \(\lambda\), as well as the quotients \(z_i/\nu\)
on the strict axes. Apply Proposition~\ref{fr:axislower}
with loss \(\lambda\) only to those strict axes. After its
finite choices adjoin one variable of norm \(|u|\) by
Lemma~\ref{fr:axisfold} and use the lower assertion over
the actual image ground, again with loss \(\lambda\).
Thus a coordinate of the required norm occurs among the
auxiliaries for Theorem~\ref{mx:totalreturn}. The strict
axes use only \(b\) or later coordinates, of norms at most
the cap and strictly below \(s_i\lambda^2\).

Request the original adaptation list and the old scales and
tight pairs on return. Denominators over the model of \(R_2\)
give the original ones by domination and clearing both terms.
The two signs and branch condition give stability by
Proposition~\ref{mx:presring}. Use Lemma~\ref{fr:axistight}
at every old tight index and Proposition~\ref{fr:axisball}
at every returned strict index, requiring a witness below cap.
The auxiliary list begins with \(u\), followed by \(b\) and
the later coordinates. Thus no tight index moves. The same
argument includes either empty sublist and closes by strong
induction from corank zero.
\end{proof}
\sectionbreakifneeded
\section{Specializing both signs over a moving ground}\label{fr:pairsec}

The generic motion in Theorem~\ref{fr:axisall} gave stable
charts without requiring special values of the ordinary slots.
For applications to individual points one needs more. The
following version of the argument in \S\ref{eq:specword}
constructs actual inverse actions on the entire parameter disc,
allowing ground coefficients which are formal series. It also
explains how to obtain the hypotheses on points used in
\S\ref{mx:pushfamilies}.

Take \(K/k\) small of finite type in the large Hahn field,
\(k\) trivially valued and \(F\)-finite, and write \(V=K^\circ\),
\(\mathfrak n=K^{\circ\circ}\), \(L=K(a)\) for a unit Gauss
tuple \(a\). Isometries of the ambient field need fix only
prime scalars. In the residue argument use the moving-ground
convention of \S\ref{gl:actual}. One can first carry the ground
to its residue copy by Lemma~\ref{fr:large}. Letters and
presentations have the meaning of \S\ref{mx:groundedletters}
with series over \(k\).

\subsection{One open set, independent of the scalar}

\begin{lemma}[Dividing a presented value]\ResultNode{Dividing a presented value}\label{fr:pairdivide}
For a finite list of bounded elements of \(L^\sharp\) there
is one polynomial \(U\in V[Z]\) of Gauss norm one giving
presentations over
\[
            B=V[Z,1/U],\qquad I=\mathfrak n B .
\]
At every isometric embedding into a complete field these
evaluate to the embedded elements on the embedded tuple.
Equivalently one may use \(V[Z,T]\) and the ideal
\((\mathfrak n,TU-1)\).
If a presented function over \(B\) has norm \(\le|b|\) at one
unit Gauss test over an isometric coefficient embedding,
\(0\ne b\in V\), it is \(b\) times a presented function, of
zero residue under strict inequality. Equality at the test
implies equality at every admissible argument.
\end{lemma}

\begin{proof}
Use Lemma~\ref{fr:integral} and normalize each bounded rational
coefficient, initial lift and inverse determinant witness by a
largest coefficient of its denominator. Take the product of
these denominators for \(U\). Reduction of \(B\) injects into
\(\widetilde K(\bar a)\), so the residue conditions are identities
there and over \(B/I\). All solution coordinates are themselves
sharp values. Transport of the selected solution follows by
continuity and uniqueness, including when the target is a Hahn
field with arbitrary coefficients.

For division first suppose \(\mathfrak n\ne0\). Choose
\(0\ne d\in\mathfrak n\) dividing the finitely many small
initial congruences including the small arguments and Jacobian
witness error. This is possible since a numerator of norm
at most \(|d|\) is divisible in \(B\) by \(d\). By induction
lift the solution to \(y_m\) over \(B\) modulo \(d^m\).
Truncate the formal series at degree \(m\) to work modulo
\(d^{m+1}\) and subtract the residual times the initial inverse
Jacobian. The linear term corrects the next power. Substitute
\(y_m+d^m Y\) in the equations and divide by \(d^m\), \(m>1\).
This gives permitted expressions. Indeed each tail in degrees
at least \(m\) groups into finitely many products of \(m\)
small arguments times series, by the first \(m\) factors of
each monomial. Each argument is divisible by \(d\), and
after extracting \(d\) is independent of \(Y\) modulo \(d\).
For the remaining polynomial extract its constant value at
\(y_m\) and use the ordinary difference formula. The divided
system thus has affine reduction with the original invertible
matrix. Its solution restores the original root by uniqueness,
also at maps killing \(d\). The same calculation on the output
gives \(F=c_m+d^m F_m\) with \(c_m\in B\) and \(F_m\) presented.
Choose \(|d|^m<|b|\). At the test, \(|c_m|\le |b|\). Thus
\(c_m/b+(d^m/b)F_m\) works, with the claimed residue. If the
test value is zero then \(c_m\in d^m B\) for every \(m\), so
the output vanishes at every admissible evaluation. When
\(\mathfrak n=0\) the prescribed solution already solves the
system, and all assertions reduce to the Gauss identity.
\end{proof}

\begin{corollary}[Length on the fibre]\ResultNode{Length on the fibre}\label{fr:pairlength}
For the stabilizer acting over \(L_y\) in \S\ref{gl:actual},
finite supports of points and of the equivariant permutations
can be chosen of rank at most
\(m=\operatorname{trdeg}_k K+\log_p[k:k^p]\).
A connected permutation subgroup \(J\) of dimension \(e\)
has \(e\le m\). Put \(W_0=J\) and
\(W_{i+1}=W_i^p[W_i,J]\). Then \(\dim W_i\le\max(e-i,0)\)
and \(W_e=1\). The class is at most \(e\), the exponent
divides \(p^e\), and a nontrivial \(W_{e-1}\) for \(e>0\)
is central elementary abelian of dimension one.
\end{corollary}
\begin{proof}
A finite support implies fixation by the kernel of the residue
action. Use Corollary~\ref{gl:resbound}, including the lifting
of all residue automorphisms over \(L_y\), and
Proposition~\ref{gl:generic}. Each \(W_i\) is characteristic,
and its successor is the join of the connected groups
\(\Phi_p(W_i)\) and \([W_i,J]\), by
Proposition~\ref{gl:connected}. If they generate \(W_i\),
the quotient by \([W_i,J]\) equals its \(p\)-th powers and
has bounded \(p\)-power exponent by Theorem~\ref{gl:hnil}.
Hence \(W_i=[W_i,J]\), forcing \(W_i=1\) by nilpotence.
Every other step lowers dimension, proving the bound. The
last assertions follow from the defining recursion.
\end{proof}

\begin{proposition}[A word and its reverse]\ResultNode{A word and its reverse}\label{fr:pairopen}
Take finitely many sharp families with laws, one distinguished
additive family represented by inverse strict letters at all
bounded scalar arguments, additive on classes and nontrivial
there. A signed word in ordinary tuple slots and one distinguished
scalar, legal and returning to the initial leading-term fibre
for generic slots, has inverse point actions on one domain
\[
                    |Z|,|s|\le1,\qquad |P(U)(Z)|=1 ,
\]
where \(U\in V[Z]\) has Gauss norm one. On every nonzero
field element both multipliers are presented with residue one
over \(V[Z,s,1/U]\). Both actions fix any element fixed by
the distinguished family and multiplied by rational characters
over the prime field by the ordinary families. No equality of
the two counts of each sign is needed. At generic slots these
are the original word and reverse for every scalar.
\end{proposition}
\begin{proof}
At a joint Gauss test, each ordinary move changes a leading
term by a rational multiplier in the slot residues over the
current residue image. Indeed the ratio is a bounded sharp
value of norm one, so approximate it within distance less
than one by a rational expression and use Gauss. A distinguished
move does not change leading terms. The successive residue
images consequently lie in \(\widetilde K(\bar Z)\) and
are independent of the scalar. Legality depends only on
these images. The opposite signed word retraces these grades
since the ordinary families fix their tuple and their inverse
is legal at the target.

At each prefix the ratios on any finite list of nonzero elements
are presented over such a localization, with invertible residues,
on generic inputs. For an ordinary step use
Lemma~\ref{fr:pairdivide} on the finitely many required ratios
\(g^{\pm1} f/f\). For a distinguished step use its own
presentations. Include among the preceding finite requests the
coefficients, all lifts, inverse witnesses and a ground
\(p\)-basis. Ground images are expressed by Taylor expansion
at the basis differences as in Lemma~\ref{fr:transport},
since a finite word retains the strict uniform ground bound.
Apply this substitution also to every formal series coefficient.
The resulting series is a formal series in the old arguments
and the extra small differences, by grouping terms of each
total degree. Append these equations as a triangular system.
The nonzero residue numerators needed for inversion are rational
in \(\bar Z\) alone by the preceding calculation. Invert lifts
of their numerators and denominators. All required congruences
hold in the localized residue polynomial ring by injection at
the Gauss test. This proves the finite assertion without defining
any ordinary move at a nonlegal prefix.

Use one product \(U\) for both endpoint lists on a finite
bounded generating tuple \(t\) of \(K/k\) and the ground basis.
Their multipliers have residue one. Evaluate \(k[t]\) using
Taylor substitution on \(k\). Every relation holds throughout
the open set by the identity in Lemma~\ref{fr:pairdivide}.
For nonzero \(b\in k[t]\) the difference from \(b\) at the
Gauss test has norm \(<|b|\), so that lemma gives the
residue-one multiplier on the same open set. Quotients give
all field multipliers. The identities now define isometric
embeddings with uniform ground link by the finite basis formula.
This construction uses only inverses of units for the ratios.

Compose the two endpoint systems with the external tuple fixed.
The second denominator remains a unit by preservation of leading
terms. Substitution of the bounded inputs and the ground Taylor
formula again give presentations. Generic tuples remain generic
at the first endpoint. Thus both composites are identity by
the Gauss test. Each indicated semi-invariant is fixed at that
test, since the total multiplier lies in the trivially valued
rational field of the slots and has residue one. The same
identity lemma propagates fixedness. Finally the finite prefix
calculation at generic slots works at every bounded scalar,
since all reduced denominators are independent of it and each
distinguished move is defined there.
\end{proof}

\begin{theorem}[The two strict letters]\ResultNode{The two strict letters}\label{fr:pairinverse}
Under the hypotheses of Corollary~\ref{eq:wordflow}, allowing
sharp families over \(k\) as in Proposition~\ref{fr:pairopen}
and using prime-field characters, the conclusions hold with
ground series over \(k\). In particular the two strict letters
are exact inverses at equal parameters throughout the closed
unit polydisc. Their positive action on classes is additive,
moves each point for some parameter and commutes with all
leading-term preserving family moves. Equations
\eqref{mx:liftrows} apply with their common degree and both
leading matrix conditions.
\end{theorem}

\begin{proof}
At the class of an embedding \(P\) use the nonvanishing locus
of \(\overline{P(U)}\). Estimates on this localization for
two near points and parameter lifts agreeing in residue are
unchanged by unit inversion. Lemma~\ref{gl:adiclipschitz}
on the presented ratios gives the same uniform relative
estimate on the outputs. Thus these permutations are well
defined, covariant, and commute with the group fixing leading
terms. Extend by identity off the open set. Their entries
support them in the sense of Corollary~\ref{fr:pairlength}.

Every signed product identity specializes as in
Lemma~\ref{eq:relmove}. To check its coefficient argument
here, work after the prime inclusion there, in the ring
generated over the coefficient field of the initial point by
the parameters and the inverses of the reduced denominators.
Hahn series over this ring specialize coefficientwise by
a contraction, and the denominator units remain invertible
by their leading coefficients. Each output commutes with
specialization by the approximants \(c_m\) of
Lemma~\ref{fr:pairdivide}, with errors bounded by \(|d|^m\)
at both points. Leading terms do not change at intermediate
endpoints, so induction handles the full signed product.
A single strict relative bound witnessing equality on classes
therefore persists. Commutation and transitivity on the fibre
give equality everywhere on it.

The sharp moves satisfy the move hypotheses of
Theorem~\ref{eq:globalwords} by Lemmas~\ref{fr:lifts},
\ref{fr:moves}, \ref{fr:complete} and the preceding support
and specialization results. In particular the inverse
cancels on the same sharp field, since both signs preserve
it. For an additive shape its extension is additive by
specializing the addition identity as in Theorem~\ref{eq:eqword}.
Use the infinite field \(\mathbb F_p(T)\) in every residue
image by \(T\mapsto\overline{P(\omega)}\), and lift the
common list furnished by Theorem~\ref{eq:globalwords} in
\(\mathbb F_p(\omega)\). The denominators are units and
the slots fixed at the endpoint, so substituting the current
point values retains both inverse identities. Compose by
Theorem~\ref{mx:groundword}. At each intermediate point the
grade and hence the slot residues stay fixed. This gives the
required action on classes. The row normalization at the end
of Corollary~\ref{eq:wordflow} only raises rows to powers
of Frobenius and inverts the right matrix after raising,
so works also over an imperfect residue image. Transport
from the inclusion to an arbitrary isometric point uses
Lemma~\ref{fr:large} and covariance of the actual letters.
\end{proof}

\subsection{The common radius on charts}

We now assume thickness and local monomialization over \(k\).
The following calculations apply to any strict inverse pair
with the properties of Theorem~\ref{fr:pairinverse}. They
give the moving-ground form of the four charts in
Theorem~\ref{mx:fourcharts}.

\begin{lemma}[Scale for a strict letter]\ResultNode{Scale for a strict letter}\label{fr:pairscale}
For a strict point letter with any finite parameter tuple
and a chart \(C\), the monomial extensions of
Theorem~\ref{fr:actextend} exist over \(k\) with the uniform
ground link, for every \(\nu\) of norm sufficiently close to
one from below and every sufficiently late dominating chart
adapting it.
\end{lemma}
\begin{proof}
If there is no such succession of norms the assertion is
vacuous. For each of finitely many multipliers, write the
system at a polynomial lift of the residue solution plus
increments \(Z\). We may use separate coordinates for series
arguments, lifted by zero. Multiply by a polynomial lift of
the inverse residual matrix. The system and output become
\[
 \begin{aligned}
  0&=d(s)+(1+J(s))Z+\sum Z_iZ_jH_{ij}(s,Z),\\
  G&=1+d'(s)+\sum Z_i F_i(s,Z).
 \end{aligned}
\]
The coefficients of \(d,J,d'\) are small. The remaining
expressions are polynomials with bounded coefficients in
\(s,Z\) and finitely many ground series in \(Z\), by grouping
the higher terms by their first factors. Choose
\(\delta\) of norm strictly between the largest small
coefficient norm and one. Substitute \(Z=\delta Y\) and
divide the equations by \(\delta\). After \(s=U/\nu\),
for \(|\nu|\) sufficiently close to one, every correction
to the identity matrix, the zero residual solution and the
output one has strictly small coefficients, since only
finitely many powers of \(s\) occur outside the series.
This gives a simple system. At \(U=P(\nu)s\) with bounded
\(s\) the matrix used originally is invertible, so uniqueness
gives precisely the old values. Inversion of this matrix on
a larger disc is unnecessary.

Use the affine generators, boundary and ground basis for
the finite list. Put all the new bounded coefficients on
one later chart by local monomialization, preserving the
old denominators as in Proposition~\ref{fr:scales}.
Define the ground action by Taylor expansion in the finitely
many small basis differences. The largest of their norms
bounds the whole change at each point. This agrees at field
points by the given ground link. All algebra relations hold
by Lemma~\ref{gl:gaussfaith}, testing at \(\nu\) times
a unit Gauss tuple. Invert the norm-one denominators.
For each monomial multiply the branch multipliers with
the quotient of the two images of its unit. The same test
proves the factorization even when a boundary value vanishes.
\end{proof}

\begin{lemma}[One error on all specialized roots]\ResultNode{One error on all specialized roots}\label{fr:pairroot}
Assume the value group dense. Write \(B_C=(R_C[a])_v\).
Let \(F\) be presented over \(B_C[U]\), with \(U=\mu(s,s')\)
at the test, \(0<|\mu|<1\) a chart monomial in \(R_C\).
Constrain \(s'\) by monic equations as in \eqref{mx:liftrows},
or take no constraint. Suppose
\(|F|\le uh\) at inclusion and one unit Gauss tuple \(s\)
over \(L\), at every solution, where
\(0\le u<\theta<1,\ 0<h\le1\). After one common refinement
there is \(r>1,\ r|\mu|\le1\), such that the bound \(\theta h\)
holds at all later centred points \(\pi\), with
\(U=\pi(\mu)(s,s')\) and specialized solutions bounded by \(r\).
\end{lemma}
\begin{proof}
Place the constraint coefficients in the product centre by
normalizing fractions in \(a\). Adapt the nonzero generators
\(x,y\) of the small ideal of \(B_C\), so their images at
all later centred points are bounded by a fixed \(\xi<1\).
Choose \(u<\beta<\theta\) and \(\xi^m<\beta h\).
By Lemma~\ref{gl:adicvalue} there is a polynomial \(P(U)\)
over \(B_C\) representing \(F\) modulo that ideal to power
\(m\), thus with error \(<\beta h\) for all bounded arguments.

In the monic quotient over \(L[s]\) take the characteristic
polynomial of multiplication by \(P(\mu(s,s'))\).
The quotient is free on the box of side \(q=p^D\) in \(s'\)
by Lemma~\ref{mx:ffvalue}, or of rank one with no constraints.
Write \(c_j(s)\) for the coefficient \(j\) places below the
leading term. At the chosen tuple every eigenvalue comes
from a solution, since a noninvertible multiplication operator
gives a nonunit in the finite algebra and thus a maximal
ideal. All solutions are bounded by one by the leading
powers. Thus \(|c_j|\le(\beta h)^j\) coefficientwise by
Gauss, even with multiple roots. Choose
\((\beta h)^j<|\delta_j|<(\theta h)^j\) in \(K\).
Adapt the \(\delta_j\) and put every coefficient of
\(c_j/\delta_j\) in the product centre. The multiplication
matrix specializes there by the same monic reductions.
Choose \(r\) close enough to one that
\(|\delta_j|r^{\deg c_j}\le(\theta h)^j\) for all nonzero
\(c_j\). By Cayley--Hamilton, every specialized value is a
root and hence bounded by \(\theta h\), since otherwise
the leading term dominates. Include the approximation error.
\end{proof}

\begin{theorem}[Simultaneous extensions on the product charts]\ResultNode{Simultaneous extensions on the product charts}\label{fr:pairlevels}
For positive corank the conclusions of
Theorem~\ref{mx:lettertower} and Corollary~\ref{mx:letterexist}
hold with the sharp rings over \(k\), the pair of
Theorem~\ref{fr:pairinverse}, and any finite list of strict
one-parameter letters realizing leading-term preserving
families. The first chart and a common radius \(\rho_A>1\)
for these extra letters can be fixed before any later finite
requests. Given \(\rho_0>1\) take \(\rho_A\le\rho_0\), with
\(\rho_A|\nu_A|=1\). For any finite list \(D_*\) with
\(\rho_0|d|<1\) for \(d\in D_*\subset K^\times\), one can
include every \(d/\nu_A\) on the second chart of
Theorem~\ref{mx:fourcharts}, whose conclusions also hold
with the same replacement of local rings.
\end{theorem}

\begin{proof}
We specify the extensions and estimates needed for the change
of ground. First the four comparisons \eqref{mx:fourwords}
hold with a common strict relative error at one unit Gauss
test per row and every solution. The two signs cancel exactly.
Addition is given, and for commutation complete the extra
scalar to a legal tuple, still legal after a strict move by
the polynomial maximum. For the graph comparison use that all
solutions are bounded. Applying the inverse family and then
the inverse letter to this comparison gives the comparison
to the identity. Nearness passes through each operation by
the isometric comparison on the rational field fixing \(a\),
then by continuity on its closure, and by
Theorem~\ref{mx:groundword}. All bounds pass from \(K\) to
\(L\) by the same Gauss calculation. There are finitely many
solutions at each test by the monic basis. Take the maximum
of these finitely many strict bounds and the prescribed lower
threshold for \(\theta\).

Choose \(\theta\) above that maximum and below one. As in
Corollary~\ref{mx:letterexist} use density in positive corank
and \eqref{mx:inf} to choose a first chart \(C\) with
\(\epsilon(C)^4>\theta\), the required affine denominators
and first adaptations. The determinant comparison there
applies to absolute bases, with old logarithmic rows integral
by monomiality. Each step \(D\le D'\) is chosen as follows.

\begin{enumerate}
\item Use Lemma~\ref{fr:pairscale} for the strict letters
with a common scale \(\sigma\). Choose successive norms
strictly increasing to the extent needed, always below one.
Adapt the scales and every ratio of an earlier to a later
scale on the later chart. Extend from \(R_D\) to \(B_D\)
fixing \(a\). The norm-one denominators remain units by
preservation of residues.
\item For each family use Proposition~\ref{mx:capture}
for both signs on affine generators of \(R_D\), a ground
basis and normalized branch images. These are bounded
sharp values. Ground Taylor substitution and unit inversion
therefore give the image of all \(B_D\) in
\(\mathcal H_k(B_{D'})\), with the uniform link at each
admissible evaluation. These values are forced even for
a separately given extension to the local sharp ring.
Indeed for an approximate root correct modulo \(I^m\),
\(I=\mathfrak m_{B_{D'}}\), the difference from the selected
root lies in \(I^m\mathcal H_k(B_{D'})\). Factor the
equation differences by changing one argument at a time.
The resulting matrix reduces to the invertible total
Jacobian, and the converging series of divided differences
belong to the sharp ring. Now \(I\) has finitely many
generators with strictly small images. This proves the
forced evaluation by passing to the limit.
\end{enumerate}

Every step preserves centredness, with presented unit
multipliers for monomials. A centred lift to a later product
is unique by monomial denominators. At external parameter
\(s\) use \(\pi(\sigma)s\). On \(B_C\) different steps agree
by comparing at the larger scale with the ratio of the smaller
to the larger in the other expression. Lemma~\ref{gl:gaussfaith}
applies at the larger scale times a unit Gauss tuple. This
also proves eventual agreement with \emph{every} extension
at any fixed nonzero scale, once the corresponding bounded
ratio is included, on the common parameter range.

Construct four steps and let \(\mu\) be the fourth scale.
Every word in the comparisons now gives a presentation
in the common scaled parameters. In fact each remaining
scale \(\sigma\) has current image \(\pi(\sigma)\) times
a presented unit. Thus the next argument uses the integral
ratio \(\sigma/\mu\), this unit and the common variables.
Apply the ground substitution of Proposition~\ref{fr:pairopen}
at each step. Lemma~\ref{gl:gaussfaith} gives exact inverse
identities. Use Lemma~\ref{fr:pairroot} for the differences
on \(x,y,W\) with \(h=|x_i|\) on the corresponding branch
and \(h=1\) elsewhere. Include affine generators and ground
basis entries with \(h=1\). On the whole first ring,
telescoping and unit inversion give the bound obtained
by taking the maximum of \(\theta\) and the two strict
uniform ground bounds.

Take a fifth step satisfying all these finite requirements
and including the equation coefficients, and a sixth capturing
their inverse family images. Continue through step thirty.
Use a common radius \(R>1\) at most all transferred radii and
all reciprocal scale norms. As in Theorem~\ref{mx:lettertower}
level \(j\), \(0\le j\le6\), consists of restrictions from
step \(5j\). Each operation costs one step, so the comparison
levels there suffice. Define the relation by existence of a
centred lift to step five satisfying the specialized equations.
The inverse-coefficient implication follows by applying the
negative family from step six to step five. Its coefficient
values are the forced ones just proved.

Finally include the nonzero law coefficients among the first
requests. For the joint Gauss pair \(a',a''\) in
Lemma~\ref{mx:lawpoint}, the combined tuple remains Gauss
over \(K(a')\) by the affine formula with unit linear
coefficients. The intermediate image lies in \(K(a')^\sharp\),
hence \(a''\) is still Gauss there. Both outputs lie in
\(K(a',a'')^\sharp\) by the substitution proof of
Lemma~\ref{fr:transport}. Include their law error among the
initial strict bounds. Choose \(\varpi\) strictly between
this bound and \(\theta\) in norm. Proposition~\ref{mx:capture}
on the joint tuple puts the normalized differences
\eqref{mx:lawratio} on a common later product, since their
norms are at most one. The last chart of the thirty steps
is the intermediate chart for the two successive family
inclusions. Use one further family step above it.

Choose \(|\nu_A|<1\) above all extra extension thresholds,
\(1/R\) and \(1/\rho_0\), before any second requests.
Now include those requests and the small \(d/\nu_A\),
and carry out the last three choices of
Theorem~\ref{mx:fourcharts} with Lemma~\ref{fr:pairscale},
increasing the shift scale norms and decreasing the common
shift radius if necessary. The positive action at zero is
near identity since its square is near itself and the inverse
preserves nearness. This completes the comparison.
\end{proof}

For the successor in \S\ref{fr:axis-sec} use the first finite
join there, with the strict-axis scales as \(D_*\), taking
\(\rho_0\) small enough above one. Their extra letters are
those of Lemma~\ref{fr:letters}. The push of
\S\ref{mx:pushfamilies} now uses the same first chart and
\(\rho_A\) for every second request, including the upper
tests in Corollary~\ref{fr:axisreturn}. The later charts and
the push may depend on that request. This proves the asserted
order of the choices.
\clearpage
\routegroup{The marked projective problem}
\section{Algebraization with prescribed horizontal~divisors}\label{eq:sec}

The methods are the absolute Jacobian construction of
\cite[\S6]{Q}, Newton approximation in the sense of
Elkik \cite[I, Lemmes 1 and 2]{eqElkik}, and extension of a centre
by closure. Fix a field \(k\) of characteristic \(p>0\) with
\([k:k^p]<\infty\). The obstruction is already present for
\(z^p=s+xy\) over \(k[[x,y]]\) with \(s\notin k^p\).
No choice of the relative coordinate \(z\) makes this morphism
smooth. The direction moving \(s\) has derivative \(-1\).
Using it costs us compatibility with the given map from the base.
We recover a centre on the original scheme because an ideal supported
on a principal divisor can be read on a finite thickening of that
divisor.

\subsection{The precise field input}\label{eq:inputs}
Write \(\mathcal L(k)\) for the conjunction of the following two
conclusions on separated schemes of finite type over \(k\).
Their geometric premises are those in
\ref{fr:variety} and \ref{fr:reduced}
(cf.\ \cite[Theorems 1.1 and 1.2]{F}).
\begin{enumerate}
\item A reduced scheme admits a regular blowup supported on its
singular locus.
\item On a regular integral scheme with a proper closed subset \(B\),
one blowup, isomorphic over the strict normal crossings locus of \(B\),
makes its inverse image a strict normal crossings divisor on a regular scheme.
\end{enumerate}
Here and below support of a blowup refers to the vanishing set of its
specified ideal. We prove the implication from these field conclusions,
including exactly where each is used. The algebraization itself uses neither.

\begin{theorem}[Preserving a given open]\ResultNode{Preserving a given open}\label{eq:protected}
Let \(A\) be a complete Noetherian local ring with residue field \(k\).
Let \(X\) be integral and of finite type over \(A\), with
\(p\mathcal O_X=0\). Let \(E\) be an invertible ideal containing
\(\mathfrak m_A\mathcal O_X\), \(Z=V(E)\). Take finitely many
closed sets \(D_i=\overline{D_i\setminus Z}\) forming a strict
normal crossings family off \(Z\). Fix an open \(P\) on which, locally,
\(Z\) is a union of divisors forming such a family together with
the \(D_i\). Then \(\mathcal L(k)\) implies the existence of a blowup
supported on \(Z\), isomorphic over \(P\), on which the components of
the reduced preimage of \(Z\) and the strict transforms of the \(D_i\)
form a strict normal crossings family.
\end{theorem}

There is no separateness requirement on \(X\). The only appeal to
the field assertions will be on a projective scheme over an affine
\(k\)-scheme of finite type. The point of allowing \(p\ne 0\) in \(A\)
is that a component appearing in the mixed characteristic induction
can lie in characteristic \(p\).

\subsection{Which modifications have to be resolved?}\label{eq:which}

For an ideal \(E\) and a list of ideals \(d=(d_i)\) on a Noetherian
scheme call \((E,d)\) \emph{monomial with marks} at a point if the
local ring is regular and, for a regular system of parameters
\((z_1,\ldots,z_n)\),
\[
 E=(z^b),\qquad d_i=(z^{a_i}),\qquad b,a_i\in\mathbb N^n .
\]
On the indices \(j\) with \(b_j=0\) each \(a_i\) is zero or a single
standard basis vector, different marks using different such vectors.
These indices are horizontal. This condition persists under generization.
Indeed, the parameters still in the prime are part of a parameter system
there, as one sees by localizing both the regular ring and its regular
quotient by those parameters
\cite[Lemmas 10.106.3--4 and Lemma 10.110.6]{Stacks}.
The surviving sequence remains regular, so its length equals the
codimension and its members give a minimal generating set of the ideal.

\begin{lemma}[Recovering the labels]\ResultNode{Recovering the labels}\label{eq:labels}
Suppose that \(E\) is invertible, the \(d_i\) are locally principal
and the marked condition holds off \(Z=V(E)\). At any point the
marked condition is equivalent to strict normal crossings of
\(Z\cup\bigcup_i V(d_i)\). If it holds everywhere, the irreducible
components of \(Z\) and the separate sets
\(\overline{V(d_i)\setminus Z}\) form a strict normal crossings family.
\end{lemma}

\begin{proof}
In one direction take the product of the different parameters occurring.
Conversely, in the regular local ring strict crossings of the union
force all generators to be nonzero monomials up to units by factoriality
\cite[Tag 0AG0]{Stacks}. At the prime of each horizontal factor the
marked condition gives exponent one for exactly one of the marks
using that factor. If a mark used two such factors, localize at the
prime they generate. This prime misses \(E\) since the quotient
is regular local with each vertical parameter still nonzero.
The marked generator there belongs to the square of the maximal ideal,
a contradiction. Finally, the minimal primes of \(E\) through a point
are precisely the vertical coordinate primes, and saturating \(d_i\)
by \(E\) removes exactly its vertical factors. This identifies the
local ideals of all the stated closures, even for disconnected marks.
\end{proof}

A \emph{resolution along \(E\)} is a blowup supported on \(Z\) whose
ideal is invertible wherever the marked condition already holds and
whose total transforms satisfy it over \(Z\). In extending the second
member of an open cover we must resolve the blowup introduced by the
first member. Accordingly call the data \emph{stable} if after
\emph{each} blowup supported on \(Z\) the total transforms admit a
resolution along the pulled back \(E\). This is the stronger induction
assertion of \cite[Definition 6.3]{Q}.

\begin{lemma}[Extension across an overlap]\ResultNode{Extension across an overlap}\label{eq:glue}
If the data are stable on a neighbourhood of each point of \(Z\), a
resolution along \(E\) exists.
\end{lemma}
\begin{proof}
Choose finitely many such opens covering \(Z\), and start with the
identity. Suppose the current blowup \(b\colon W\to Y\) is supported
on \(Z\), unchanged at every initially marked monomial point, and the
total transforms have the required form over the part of \(Z\) already
treated. Stability on the next open \(U\) applies to
\(b^{-1}U\to U\). Extend the resulting centre ideal on \(b^{-1}U\)
by schematic closure to \(W\). Its support remains over \(Z\).
At any point of \(W\) with the marked form, all generizations lying
in \(b^{-1}U\) have that form. The local ring is regular, so
Lemma~\ref{gl:extension} makes the extended ideal invertible at the point.
Thus the new blowup preserves both the previously treated part and
the original marked monomial locus, and resolves over \(U\cap Z\).
Use Lemma~\ref{gl:calculus} to represent the composite by a single ideal
supported on \(Z\). Its invertibility on the preserved open follows
by pulling it to its own blowup. The number of remaining opens
decreases.
\end{proof}

\paragraph{Allowing torsion.}\label{eq:torsion}
For an affine triple \((B;\pi;g_1,\ldots,g_c)\) use the same definition
of stability for \(((\pi),((g_i)))\), testing first blowups at ideals
\(I\) with \(V(I)=V(\pi)\). On these blowups \(\pi\) is a
nonzerodivisor. Indeed \(I^N\subseteq(\pi)\) for some \(N\), and
a generator of the transformed \(I^N\) is a nonzerodivisor divisible
by \(\pi\). When \(\pi\) is regular in \(B\), multiplying any ideal
supported on \(V(\pi)\) by \(\pi\) leaves the blowup unchanged, so
both tests agree. Equality of supports is sufficient here. The
necessity suggested in \cite[Remark 6.4]{Q} fails for
\(B=k[t]\times k\), \(\pi=(t,0)\) and \(I=((1,0))\). The blowup
keeps the first factor alone, where \(t\) is regular, although
\(V(I)\) misses its origin.

For a surjection \(B\to B'\) with kernel killed by \(\pi^r\) and
\(\pi\) regular in \(B'\), affine stability passes to \(B'\).
Given a test ideal \(I'\) there, let \(I\) be its inverse image.
The ideal \(\pi I\) has vanishing set \(V(\pi)\) because the rings
agree after inverting \(\pi\). Every morphism making \(\pi I\)
invertible makes \(\pi\) regular, hence kills the kernel.
The universal property identifies this blowup with the blowup of
\(\pi I'\), thus of \(I'\), over \(B'\).

\begin{proposition}[The two field applications]\ResultNode{The two field applications}\label{eq:finite}
Let \(B\) be of finite type over \(k\) and let each local ring
off \(V(\pi)\) be regular with the nonunit \(g_i\) distinct members of a
common parameter system. Then
\(\mathcal L(k)\) implies affine stability of \((B;\pi;g)\).
\end{proposition}
\begin{proof}
After any first test blowup \(Y\), multiplication by \(\pi\) is
injective. Since \(Y[1/\pi]\) is regular, \(Y\) is reduced.
It is separated of finite type. Use the reduced assertion in
\ref{eq:inputs} to obtain a regular blowup \(Y'\to Y\) supported
over \(V(\pi)\). It preserves every point of \(Y\) with the marked
form. On \(Y'\) the inverse image \(B_1\) of
\(V(\pi)\cup\bigcup_i V(g_i)\) contains no generic point, since
\(\pi\) remains regular and the marks have the required form
off \(V(\pi)\). Apply the integral assertion to \(B_1\) on each
of the disjoint open and closed irreducible components of \(Y'\).
By Lemma~\ref{eq:labels} the resulting blowup preserves every marked
monomial point and in particular the complement of \(V(\pi)\).

The ideal \(\mathfrak a_0\) obtained on \(Y'\) can still vanish off
\(V(\pi)\). Its restriction there is invertible. The closure ideal
\(\mathfrak l\) of that restriction is invertible on the regular
scheme \(Y'\) by Lemma~\ref{gl:extension}, and contains \(\mathfrak a_0\).
Replace \(\mathfrak a_0\) by \(\mathfrak l^{-1}\mathfrak a_0\).
The blowup is unchanged and the new ideal is the unit ideal off
\(V(\pi)\). Combine the two blowups by Lemma~\ref{gl:calculus}.
Lemma~\ref{eq:labels} on the result recovers the marks.
\end{proof}

\begin{proposition}[Invariance under completion]\ResultNode{Invariance under completion}\label{eq:flat}
Let \(B\to C\) be flat between Noetherian rings, inducing
isomorphisms modulo every positive power of \(\pi\).
Affine stability is equivalent on the two sides. This applies to
\(\pi\)-adic completion by \cite[Lemmas 10.97.2, 10.97.4 and 10.97.6]{Stacks}.
\end{proposition}

\begin{proof}
Centres are visible on thickenings. For a flat comparison of Noetherian
schemes which is an isomorphism on every such thickening, the ideals
supported on \(V(\pi)\) correspond, since each contains \(\pi^N\) for
some \(N\) by quasi-compactness. The test for equality of supports
also corresponds. Flat base change commutes with the blowup and the
new comparison still has these properties. This treats the first
blowup and then the resolution ideal on it. It remains to descend
the local tests on both models.

At corresponding points over \(\pi=0\) write \(O\to O'\) for the
flat local map. It is faithfully flat and has identical quotients
modulo \(\pi^N\). The maximal ideal extends to the maximal ideal,
and the dimensions agree by the flat dimension formula
\cite[Tag 00ON]{Stacks}. Invertibility of an ideal is equivalent on
the two sides. Indeed the minimal number of generators is unchanged
and regularity of a generator descends by faithful flatness.
A marked parameter system ascends at once. To descend one, lift every
vertical parameter \(z\) modulo \(\pi^2\). Its lift maps to an
associate, since \(z\mid\pi\). For a horizontal factor occurring
in \(g_i\), divide \(g_i\) in \(O\) by the already lifted vertical
product with the indicated multiplicities. The division is possible
by contraction of ideals, and the quotient maps to an associate of
the required parameter. For the unused parameters any lifts modulo
\(\pi^2\) suffice. The resulting list generates the maximal ideal
upstairs by Nakayama's lemma, hence downstairs by contraction. The
dimension count proves regularity, and contraction gives the same
monomial ideals. This proves both preservation of the old good points
and descent of the resolved form at all points over \(\pi=0\).
\end{proof}

\subsection{Absolute Newton approximation}\label{eq:absolute}

For smooth real germs Tougeron
\cite[Ch.~II, \S1, corollary to Proposition~1, pp.~207--208]{eqTougeron}
uses an ideal \(J\) annihilating the Jacobian cokernel.
An error in \(J'J^2\) permits a correction in \(J'J\)
when \(J'\) lies in the maximal ideal. With \(J=I^m\) and
\(J'=I^{n-2m}\) these orders are \(n\) and \(n-m\).
For the analytic form with a chosen maximal minor see
Hauser and Rond \cite[Theorem~2.4, pp.~17--18]{mxHR},
ordering the variables so that the chosen columns come first.
Elkik \cite[I, Lemme 1, pp.~555--557, and Lemme 2, pp.~561--563]{eqElkik}
uses Jacobian minors to correct polynomial values by moving variables.
The absolute correction of \cite[Proposition 6.14]{Q} also moves
coefficients. Two refinements of that correction are useful. The loss
of precision is bounded by the annihilator of the cokernel, and one
can test the limiting case by two finite jets.

A \(p\)-basis of a reduced ring \(R\) in characteristic \(p\)
is a family \(v\) whose monomials with exponents below \(p\) form a
basis over \(R^p\). Thus
\[
 R=R^p[T_i]/(T_i^p-v_i^p)_i .
\]
Indeed the indicated monomials are a basis on both sides.
Every field of characteristic \(p\) has such a basis by
\cite[Tag \stacks{07P2}]{Stacks} over the prime field.
For our \(k\) this family \(s\) is finite, and
\(s,t,X\) is a \(p\)-basis of
\[
 R=k[[t_1,\ldots,t_r]][X_1,\ldots,X_N].
\]
Group the exponents of \(t,X\) modulo \(p\) and expand each coefficient
in the \(s\)-monomials. Finiteness allows these expansions to be
grouped into finitely many series. Localization preserves this basis
by inverting the \(p\)-th powers of the denominators.

\begin{lemma}[Prescribing the lifts]\ResultNode{Prescribing the lifts}\label{eq:basis}
A map from a reduced ring with \(p\)-basis \(v\) to \(C/J\), where
\(pC=0\) and \(C\) is \(J\)-adically complete and separated, lifts
uniquely to \(C\) once lifts of all the \(v_i\) are specified.
\end{lemma}
\begin{proof}
At the step from \(J^a\) to \(J^{a+1}\), \(a\ge1\), send \(c^p\)
to the \(p\)-th power of any lift of the current value of \(c\).
The root \(c\) in the source is unique, and the kernel in the
target is square-zero. This defines the only possible map on
\(R^p\). The displayed presentation extends it by the chosen basis
values. Pass to the inverse limit.
\end{proof}

In particular the formal \'etaleness here is over the polynomial
ring \(\mathbb F_p[T_i]\) mapping \(T_i\) to \(v_i\).
The assertion over \(R^p\) in the explanation following
\cite[Proposition 6.14]{Q} fails. The maps from
\(\mathbb F_p[X]\) sending \(X\) to \(0\) and to \(\epsilon\) in
\(\mathbb F_p[\epsilon]/(\epsilon^2)\) have the same reduction and
agree on the \(p\)-th powers.

\begin{proposition}[Loss in terms of the cokernel]\ResultNode{Loss in terms of the cokernel}\label{eq:newton}
Let \(\phi:R\to C\) be a ring map with \(R\) reduced of characteristic
\(p\) with a finite \(p\)-basis, and \(C\) complete and separated
for an ideal \(I\). Choose \(F=(F_i)_{1\le i\le l}\) in \(R\) and
absolute derivations \(D_1,\ldots,D_h\) of \(R\) annihilating a fixed
sublist of the basis. Set \(M_\phi=(\phi(D_j F_i))_{i,j}\).
Suppose
\[
 I^m C^l\subseteq M_\phi C^h,\qquad \phi(F)\in I^n C^l,\qquad n>2m\ge0 .
\]
There is a map \(\psi:R\to C\) killing \(F\) and unchanged on that
sublist, with
\[
 \psi\equiv\phi\pmod {I^{n-m}},\qquad M_\psi C^h=M_\phi C^h .
\]
\end{proposition}

\begin{proof}
One needs to keep the cokernel bound through every change of map.
Write \(a=n-m\). For any map congruent to \(\phi\) modulo \(I^a\),
the column differences lie in \(I^a C^l\subseteq M_\phi I^{a-m}C^h\).
Thus its matrix is \(M_\phi(1+H)\) with entries of \(H\) in \(I\).
The geometric series inverts \(1+H\), proving image equality.

Multiplying the bound by \(I^a\) gives
\(y\in I^a C^h\) with \(M_\phi y=-\phi(F)\). The formula
\[
 f\longmapsto\phi(f)+\sum_j y_j\phi(D_j f)\pmod {I^{2a}}
\]
is multiplicative by the product rule and kills \(F\). Lift it
by Lemma~\ref{eq:basis} with \(J=I^{2a}\), retaining the specified
values. The new error has order at least \(2a\), the image is
unchanged and the excess \(n-2m\) has doubled. Iteration therefore
converges on every element to a ring map with the stated congruence.
The initial column argument applies also to the limit.
\end{proof}

For a square matrix whose determinant divides \(\pi^m\) and \(I=(\pi)\),
the adjugate gives the image bound. In the other direction a matrix
\(t^m1_l\) over \(k[[t]]\) loses only \(m\) orders in this argument,
whereas its determinant has order \(lm\).

\begin{proposition}[Two precisions at the threshold]\ResultNode{Two precisions at the threshold}\label{eq:jets}
Retain the image bound with \(m\ge1\), dropping the error bound.
There exists an exact solution preserving the prescribed values
and the image of \(M_\phi\), congruent to \(\phi\) modulo \(I^m\),
if and only if these requirements can be met in \(C/I^{2m+1}\)
with equality of the column spans tested in \((C/I^{m+1})^l\).
Neither exponent can be lowered in general.
\end{proposition}
\begin{proof}
An exact solution reduces as required. Conversely lift the jet to
\(\phi_1:R\to C\) by Lemma~\ref{eq:basis}, keeping the prescribed
values. Write \(M=M_\phi\), \(M_1=M_{\phi_1}\). Since the changes
of columns belong to \(I^m C^l\), the new image lies in the old one.
The finite image test gives \(M=M_1B+L\), with columns of \(L\) in
\(I^{m+1} C^l\subseteq M I C^h\). Hence \(M(1-H)=M_1B\) for
\(H\) with entries in \(I\), proving the reverse inclusion.
Proposition~\ref{eq:newton} with \(n=2m+1\) now supplies the solution.

Use \(\mathbb F_p[T,X]\to\mathbb F_p[[t]]\), \(T\mapsto t\),
\(X\mapsto0\), fixing \(T\), with \(I=(t)\) and derivation
\(\partial_X\). In characteristic two the polynomial
\(X^2+T^m X+T^{2m}\) has initial derivative \(t^m\) and vanishes
modulo \(I^{2m}\). An exact root \(X=t^m u\) would give
\(u^2+u+1=0\), impossible modulo \(t\). In fact every root
would have order \(m\), since otherwise the term of smallest
order is unique. After adjoining a residue root the obstruction
disappears, since the residual equation has derivative one.
For odd \(p\) use
\((X+T^m/2)^2\). The unique root \(-t^m/2\) has derivative zero
in place of \(t^m\), a change invisible modulo \(I^m\).
\end{proof}

\subsection{Returning from a finite type model}\label{eq:model}

\begin{theorem}[Algebraization fixing the horizontal coordinates]\ResultNode{Algebraization fixing the horizontal coordinates}\label{eq:algebraization}
Let \(R=k[[t_1,\ldots,t_r]][X_1,\ldots,X_N]\) as above.
Let \(F=(F_1,\ldots,F_l)\) and \(\pi\) lie in \(R\).
Choose \(l\) absolute derivations of \(R\) killing a specified
sublist \(X_S\), and write \(\Delta=\det(D_j F_i)\). Suppose that
in \(A_1=R/(F)\),
\[
                 t_i\in(\pi)\quad(1\le i\le r),\qquad
                 \Delta\mid\pi^M .
\]
There is a finite type \(k\)-algebra \(D\) with elements \(\pi_0,\xi_S\)
and an isomorphism
\[
 \widehat{A_1}_{(\pi)}\ \simeq\ \widehat D_{(\pi_0)}
\]
carrying \(\pi\) to an associate of \(\pi_0\) and \(X_S\) to
\(\xi_S\). Off \(V(\pi_0)\) the scheme \(\operatorname{Spec}D\)
is regular with the nonunit \(\xi_s\) part of a parameter system at
each point. No linearity over \(k\) is asserted for the isomorphism.
\end{theorem}

The idea of \cite[Proposition 6.15]{Q} is to approximate the
equations and directions at once and correct comparison maps in both
directions. We need no uniqueness of Newton solutions. The composite
in each direction differs additively from the identity by an operator
raising the filtration.

\begin{proof}
Put \(P_0=k[t,X]\), \(\mathfrak t=(t_1,\ldots,t_r)\) and \(n=2M+2\).
Truncate \(\pi\) and the values of the \(D_j\) on \(s,t,X\) modulo
\(\mathfrak t^n\), producing \(\pi_0\) and derivations \(D^0_j\)
preserving \(P_0\) and killing the same marked variables. Values
on the basis specify a derivation since the relations in the
\(p\)-basis presentation have zero derivative over \(R^p\).
Truncate \(F\) to \(F^0\) modulo \(\mathfrak t^{n+1}\).
The extra order pays for differentiating. Thus
\(\Delta^0=\det(D^0_j F^0_i)\equiv\Delta\bmod\mathfrak t^n\).
Since \(P_0/\mathfrak t^n=R/\mathfrak t^n\), in
\(A_0=P_0/(F^0)\) we have
\[
 \mathfrak t\subseteq(\pi_0)+\mathfrak t^n,\qquad
 \pi_0^M\in(\Delta^0)+\mathfrak t^n .
\]
In \(A_0/(\pi_0)\) the finite module generated by the \(t_i\)
equals its product with \(\mathfrak t\). Writing its generators in
terms of themselves with coefficients in \(\mathfrak t\) and taking
the determinant of identity minus this matrix gives an annihilator
\(e_1\in1+\mathfrak t\). Invert \(e_1\) in \(A_0\). Now
\(\mathfrak t\subseteq(\pi_0)\) and
\(\pi_0^M(1-c\pi_0^{n-M})\in(\Delta^0)\) for some \(c\).
Invert the parenthesized factor as well, obtaining \(D\). Both
localizations will be allowed in the reverse comparison.

Away from \(\pi_0=0\) the determinant is a unit. Append the marked
variables vanishing at the point to \(F^0\), and their coordinate
derivations to the \(D_j^0\). The enlarged determinant is still
\(\Delta^0\). Derivations send the square of a prime in its local
ring into the prime, so the listed elements are independent in the
cotangent space. The ambient polynomial algebra is regular
\cite[Tag 00OQ]{Stacks}. Quotienting by the first part of a
parameter system proves the assertion on \(D\)
\cite[Tag 00NQ]{Stacks}.

Consider the substitution \(R\to\widehat D_{(\pi_0)}\) induced
by the polynomial generators. Series converge since
\(\mathfrak t\subseteq(\pi_0)\). The equations vanish modulo
\(\pi_0^{n+1}\) and the determinant differs from \(\Delta^0\)
by \(\pi_0^n b\). Multiplying by a witness for
\(\Delta^0\mid\pi_0^M\) gives \(\pi_0^M\) times a unit, so the
new determinant also divides \(\pi_0^M\).
Conversely \(P_0\to\widehat{A_1}_{(\pi)}\) has the same estimates
for \(F^0,\Delta^0\), with \(\pi\) in place of \(\pi_0\).
Proposition~\ref{eq:newton} corrects each substitution to a solution
without changing \(X_S\), and changes values only in the square of
the respective ideal of definition. The reverse correction therefore
inverts \(e_1\) and then \(1-c\pi_0^{n-M}\), as their residues are
one. Each map takes the parameter of completion to the other
modulo its square, hence to an associate. Both maps extend continuously.

In each completion, say with parameter \(u\), their composite \(\sigma\)
induces the identity modulo \(u\). Indeed \(P_0\) surjects onto
both special quotients, since the \(t_i\) vanish and the inverted
elements reduce to one. Also \(\sigma(u)\equiv u\bmod u^2\).
Consequently \(1-\sigma\) takes \((u^a)\) into \((u^{a+1})\)
for all \(a\ge0\). The series \(\sum_{j\ge0}(1-\sigma)^j\)
is an inverse on the additive group. Both composites are bijections,
so the corrected maps are isomorphisms. This argument allows
\(u\)-torsion.
\end{proof}

It follows from Propositions~\ref{eq:finite} and~\ref{eq:flat} that
\(\mathcal L(k)\) gives affine stability of
\((A_1;\pi;X_S)\). Apply the field result on \(D\) with its original
\(k\)-structure. The transport uses only ideals, blowups and local
rings.

\clearpage
\subsection{One minor on each chart}\label{eq:minor}

A product of ideals forces the selection of a usable minor even at a
point where some originally horizontal marks have become vertical.
The multiplier \(h\) below is Elkik's device for retaining a subsystem
of equations \cite[I, pp.~554--557]{eqElkik}. The simultaneous use
of all subsets of the marks and of absolute derivations is the
construction of \cite[Definition 6.10 and Proposition 6.13]{Q}.

Let \(R=k[[t]][X]\twoheadrightarrow B\) have kernel \(K\) and lift
the \(g_i\) to distinct variables \(x_i\) among the \(X\)'s. We may
always add variables and relations for this purpose. For a subset
\(S\) of the marks use the ideal \(H_S\) in \(B\) generated by
the \(g_i\), \(i\in S\), and all images of
\[
 h\Delta,\qquad \Delta=\det(D_jF_i)_{1\le i,j\le l},\qquad
 F_i\in K,\quad hK\subseteq(F),\quad D_j(x_i)=0\quad(i\in S).
\]
Here the \(D_j\) are absolute derivations of \(R\) and the empty
determinant is one. Set \(H=\prod_S H_S\).

\begin{lemma}[The locus unchanged by the product]\ResultNode{The locus unchanged by the product}\label{eq:unit}
At a prime \(Q\) of \(B\) where the local ring is regular and the
nonunit \(g_i\) are part of a parameter system, \(H_Q=B_Q\).
\end{lemma}
\begin{proof}
Fix \(S\). If any of its marks is a unit the assertion is immediate.
Otherwise localize \(R\) at the preimage of \(Q\), obtaining
\((L,\mathfrak n,\kappa)\). This ring is regular. Indeed the power
series base is regular local, its localizations are regular, and
the polynomial extension is flat with regular fibres. Parameters in
the base and lifts of fibre parameters generate the maximal ideal,
with the correct count by the flat dimension formula
\cite[Remark 10.160.9, Lemma 10.110.6 and Tags 00OQ, 00ON]{Stacks}.
Since \(B_Q\) is regular, choose elements \(F_i\in K\) generating
\(KL\) as part of a parameter system
\cite[Tag 00NR]{Stacks}, clearing denominators. They and \(x_i\)
for \(i\in S\) are independent modulo \(\mathfrak n^2\).

Since \(\mathbb F_p\) is perfect, \(\kappa/\mathbb F_p\) is
formally smooth. The conormal sequence for \(L\twoheadrightarrow\kappa\)
over \(\mathbb F_p\) is therefore split exact
\cite[Tags \stacks{0322}, \stacks{06A6}]{Stacks}. Thus the listed
differentials are independent in
\(\Omega_{L/\mathbb F_p}\otimes_L\kappa\). The module of
differentials is free of finite rank on the \(p\)-basis
differentials by the presentation in \S\ref{eq:absolute}. A unit
minor extends the list to a basis. Its dual gives derivations
separating the \(F_i\) and annihilating all \(x_i\) for \(i\in S\).
Clear denominators on the finite basis to get derivations of \(R\)
with determinant a unit in \(L\). Their values on the specified
variables remain zero because \(R\hookrightarrow L\).
Finally \(K/(F)\) is finite and zero in \(L\), so a single
\(h\) outside the prime kills it. This gives a unit of \(H_S\)
at \(Q\).
\end{proof}

\begin{proposition}[A square system on the blowup]\ResultNode{A square system on the blowup}\label{eq:chart}
Suppose \(\pi\) is regular in \(B\), \(t_i\in\pi B\), and
\(\mathfrak b=HJ'\) contains \(\pi^M\) for some ideal \(J'\).
On the blowup of \(\mathfrak b\), each point above \(V(\pi)\)
has an affine neighbourhood on which \(\mathcal L(k)\) implies
stability of the pulled back data \((\pi,g)\).
\end{proposition}

We give the presentation explicitly. An extra equation forces the
whole denominator to divide a power of \(\pi\) even before passage
to the actual chart. This allows the kernel to be controlled just
by inverting \(\pi\).

\begin{proof}
Write \(\mathfrak b=(b_1,\ldots,b_u)\). At the point choose one
generator \(\lambda=b_j\) generating the transformed ideal, and
work on \(B_1=B[\mathfrak b/\lambda]\subseteq B[1/\lambda]\).
Here \(\lambda\mid\pi^M\), and both are nonzerodivisors. Each
factor \(H_S\) becomes invertible. Start with all marks. In the
local ring one of the specified generators of \(H_S\) generates
it, since after division by a regular generator their coefficients
generate the unit ideal. If it is \(g_i\), then \(g_i\mid\pi^M\).
Delete \(i\) and repeat. At the latest for \(S=\varnothing\) we
obtain a generator \(h\Delta\). Thus after inverting one element
\(a\) of \(B_1\) nonvanishing at the point, the ring \(B_2=B_1[1/a]\)
satisfies
\[
 h\Delta\mid\pi^M,\qquad g_i\mid\pi^M\quad(i\notin S).
\]
The deleted marks require no further control. Wherever \(\pi\) is
monomial on a regular modification, these divisibilities express
each deleted mark as a vertical monomial by factoriality. Hence the
old good points and the required conclusion are unchanged.

Write \(a=v/\lambda^d\) with \(v\in B\). Present \(B_2\) using
fractions \(\eta_j=u_j/c_j\) consisting of the \(b_i/\lambda\)
and \(\lambda^d/v\). Each \(c_j\) divides a power of \(\pi\) in
\(B_2\), since \(v=a\lambda^d\) there. Put \(C=\prod_j c_j\),
and choose \(w\in B_2\) and \(N\) with
\(h\Delta C w=\pi^N\). Lift \(\pi,c_j,u_j\) to \(R\), retaining
their notation. Adjoin variables \(T_j,L_i,U\) to \(R\), one per
fraction, one per base parameter and one final variable. In order,
take the equations
\[
 F,\qquad c_j T_j-u_j,\qquad \pi L_i-t_i,\qquad
 h\Delta C U-\pi^N .
\]
Denote the quotient by \(B_3\). It maps onto \(B_2\), by the
fractions, the quotients \(t_i/\pi\) and \(w\).

In \(B_3[1/\pi]\) the final equation inverts \(h,\Delta,C\).
Consequently \(hK\subseteq(F)\) kills \(K\) there and all new
variables are uniquely determined. We obtain
\[
 B_3[1/\pi]\ \simeq\ B[1/(\pi h\Delta C)]\
                 \simeq\ B_2[1/\pi].
\]
For the second identification, \(B_2\) embeds into
\(B[1/(\lambda v)]\) by localization of the chart inclusion,
and all the displayed denominators are units in \(B_2[1/\pi]\).
The kernel of \(B_3\to B_2\) is finitely generated, hence killed
by a single power of \(\pi\).

Extend the old derivations by zero on the new variables, and
append the coordinate derivations of \(T,L,U\). They still kill
the retained marks. The block triangular determinant is
\[
 \Delta\, C\,\pi^r\, h\Delta C .
\]
Its product with \(h U^2\) equals \(\pi^{2N+r}\) in \(B_3\).
There also \(t_i\in(\pi)\). Theorem~\ref{eq:algebraization} and
its consequence therefore apply to \(B_3\), and the torsion
argument in \S\ref{eq:which} gives affine stability on \(B_2\).
Since \(\pi\) is regular there, all first blowups supported on
\(V(\pi)\) are allowed.
\end{proof}

\begin{theorem}[Marked ideals over a power series ring]\ResultNode{Marked ideals over a power series ring}\label{eq:marked}
Let \(Y\) be Noetherian and locally of finite type over \(k[[t]]\).
Let \(E,d_1,\ldots,d_c\) be invertible ideals with \(t_i\in E\)
locally for all \(i\). Suppose the marked condition holds off
\(Z=V(E)\) and on an open \(P\), where in addition
\((\mathcal O_Y,d)\) has the marked form. Then \(\mathcal L(k)\)
implies the existence of one blowup supported on \(Z\), isomorphic
over \(P\), making the total transforms monomial with marks.
\end{theorem}
\begin{proof}
Choose finitely many affine presentations as above, trivializing the
ideals with \(E=(\pi)\) and \(d_i=(g_i)\). Lemma~\ref{eq:unit}
shows that each product ideal \(H\) is supported on the closed set
\(Z\setminus P\). The extra condition on \(P\) is used precisely
here. Extend the ideals by closure to \(Y\) and blow up their
product. It is the unit ideal off \(Z\setminus P\). On each chart
of the original cover the product has the form \(HJ'\) and contains
a power of \(\pi\) by the support inclusion. Proposition~\ref{eq:chart}
now gives stability near every point above \(Z\). Apply
Lemma~\ref{eq:glue} on this first blowup. Over \(P\) the first map
was an isomorphism and the marked form holds, so the second map is
also an isomorphism there. Off \(Z\) neither changes the scheme.
Composition as in Lemma~\ref{gl:calculus} proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{eq:protected}]\SeparateProof{eq:protected}
Factor the map through \(A/pA\), complete local with the same residue
field. Cohen's structure theorem gives a surjection
\(k[[t_1,\ldots,t_r]]\to A/pA\) taking the \(t_i\) into the maximal
ideal \cite[Lemma 10.160.2 and Theorem 10.160.8]{Stacks}. Their
images belong to \(E\). Give the \(D_i\) their reduced ideals \(d_i\).
Off \(Z\) these are units or distinct parameters. On \(P\), the
support of \(E\) and the \(D_i\) use disjoint parameter lists, so
factoriality makes \(E\) a monomial in the first list and the two
marked conditions of Theorem~\ref{eq:marked} hold. Thus
\(\prod_i d_i\) is invertible off \(Z\setminus P\) and is nonzero
on the integral scheme. By Lemma~\ref{gl:extension} principalize that
product with a blowup supported on \(Z\setminus P\). Each factor
becomes invertible. The pullback of \(E\) remains invertible and
the prescribed open is unchanged. Theorem~\ref{eq:marked} applies
to this model. Compose and use Lemma~\ref{eq:labels}. The horizontal
closures are exactly the strict transforms because the maps were
isomorphisms off \(Z\). This proves the protected assertion.
\end{proof}

\begin{corollary}[Simultaneous ideals in characteristic \(p\)]\ResultNode{Simultaneous ideals in characteristic p}\label{eq:projective}
For \(A,k\) as in Theorem~\ref{eq:protected}, \(\mathcal L(k)\)
implies the projective assertion of \ref{gl:component} whenever
\(p\mathcal O_X=0\). In this case integrality suffices in place
of normality and finite type in place of projectivity.
\end{corollary}
\begin{proof}
Let \(Z\) be the nowhere dense closed fibre. Blow up
\(\mathfrak m_A\mathcal O_X\prod_j I_j\), which is nonzero since
the \(I_j\) are units off \(Z\). The result is integral. All factors
become invertible, and \(E=\mathfrak m_A\mathcal O\) has vanishing
set the full inverse image of \(Z\). Take the strict transforms
of the original marks and apply Theorem~\ref{eq:protected} with
\(P=\varnothing\). The ideals \(I_j\) stay invertible, and the
strict transforms are still taken from the same complement.
By Lemma~\ref{gl:calculus} the composite is one ordinary blowup with
ideal the unit ideal off the original closed fibre.
\end{proof}

\subsection{Two inseparable surfaces}\label{eq:surfaces}

Consider the examples of \cite[Example 6.23]{Q} over
\(k=\mathbb F_p(s)\), \(p\) odd. For
\(z^p=s+xy\) over \(k[[x,y]]\) the generic fibre is purely
inseparable of degree \(p\), since the derivative of \(s+xy\)
in the direction of \(s\) is one. All geometric fibres are
nonreduced at their unique point. Yet the absolute derivative
of the equation in that direction proves regularity everywhere.
On the chart \(y=xw\) of the blowup of \((x,y)\) use
\(y-xw,\ z^p-s-x^2w\) and mark \(w\).
The directions \(\partial_y,\partial_s\) fix the mark and give
determinant \(-1\). The polynomial model is
\(k[x,w,z]/(z^p-s-x^2w)\), with the same \(x\)-adic completion
by substitution. At \(x=w=0\) the quotient by \(x,w\) is the field
\(k(s^{1/p})\), and \(x,w\) are parameters since the two defining
equations together with \(x,w\) have independent differentials.

Change the equation to \(z^p=sxy\). The origin is singular and
the derivatives in \(x,y\) prove regularity elsewhere. After the
same blowup the equations are \(y-xw,\ z^p-sx^2 w\). These equations
present the chart without extra torsion. Indeed \(x,y-xw,z^p-sx^2w\)
is a regular sequence at primes containing all three, by reduction
modulo \(x\) and then \(y\). Equivalently one can check injectivity
of \(x\) first modulo \(y-xw\) by reducing a relation modulo \(x\),
and then use monicity in \(z\). The same reasoning applies to the
previous equation. Along \(x=z=0\) the second equation has order
at least two after imposing the first, so a singular curve remains.
The two-row absolute minors give \(H=(x^2,xw)\). Indeed
\(\partial_y\) paired with \(\partial_w\) or \(\partial_x\) gives
these generators up to units, and all derivatives of the second
equation lie in the displayed ideal. Any subsystem with \(h\)
nonzero in the chart has to generate both equations at the generic
point, hence has at least two rows. Larger minors vanish on the
quotient and two-row minors are combinations of the stated ones.
At the origin neither generator divides the other, by reduction
modulo \(x\) or \(w\) after cancelling the common \(x\).

The product blowup here is the blowup of \((x,w)\).
On \(w=xu\) the first minor divides \(x^2\), and on \(x=wv\)
the second does. Substitution gives the two polynomial models
\[
 \begin{array}{ll}
 z^p=s x^3u, & \pi=x,\\
 z^p=s w^3v^2,& \pi=wv.
 \end{array}
\]
Indeed the new equation \(xu-w\) or \(wv-x\) can first be
adjoined without saturation. Inverting \(x\) gives the true chart,
so the kernel is killed by a power of \(x\). Modulo \(x^n\)
the series in \(x,y\) can be replaced by polynomials as \(y=xw\).
Eliminating the two linear equations gives the displayed models
modulo \(\pi^n\) for every \(n\).

\begin{example}[An ordinary centre on both polynomial models]\ResultNode{An ordinary centre on both polynomial models}\label{eq:toric}
One can exhibit a single supported blowup on each of these models
for every odd \(p\). We use the semigroup charts of
Gonz\'alez P\'erez and Teissier \cite[\S5, Proposition 5.1]{eqGT}.
We choose generators so the chart rings themselves are polynomial
rings, even when the original semigroup is unsaturated.

In the first case take \(a=x,\ b=su,\ d=1\), and in the second
\(a=sw,\ b=v/s,\ d=2\). Then \(z^p=a^3 b^d\).
For \(d=1,p=3\) blow up \((a,z)\). The charts are
\(k[a,z/a]\) with \(b=(z/a)^3\), and
\(k[z,(a/z)^{\pm1}]\) with \(b=(a/z)^{-3}\).
In both the inverse image of \(a=0\) is a coordinate divisor.

In all other cases use the lattice and semigroup
\[
 M=\mathbb Z^2+\mathbb Z q,\qquad
 S=\mathbb N^2+\mathbb N q,\qquad q=(3/p,d/p).
\]
The coordinate ring is \(k[S]\) by sending \(a,b,z\) to the
monomials for \(e_1,e_2,q\). Indeed the \(p\) powers of \(z\)
of degrees below \(p\) occupy distinct cosets of \(\mathbb Z^2\).
In the dual lattice subdivide the positive quadrant into regular
cones. To do this, for a primitive pair of index greater than one
choose a nonzero lattice point of the half-open fundamental
parallelogram. Both coefficients are strictly between zero and
one by primitivity. Inserting its primitive ray reduces both indices
strictly. This terminates by induction on the index.

Order the primitive rays \(v_0,\ldots,v_r\) from the positive
second axis to the positive first axis. Set \(m_0=0\), and for
\(0<i<r\) take \(m_i-m_{i-1}\) to be the primitive element of
\(M\) annihilating \(v_i\) and positive on \(v_{i-1}\). With
\(t=e_1\) for \(d=1\) and \(t=e_1+e_2\) for \(d=2\), use
the ideal generated by the monomials of exponents
\(Nt+m_i\) for \(0\le i<r\). These lie in \(S\) for \(N\)
large. For \(d=2\), write each \(m_i\) as an integer vector
plus \(j q\), \(0\le j<p\), and shift both coordinates. For
\(d=1\) every step has positive second coordinate, so already
the integer part of the second coordinate is nonnegative.
The ideal contains \(\pi^N\).

On chart \(i\) the exponent semigroup is generated by \(S\)
and all \(m_j-m_i\). All pair nonnegatively with
\(v_i,v_{i+1}\) by the signs of the consecutive differences.
The two adjacent differences \(m_{i-1}-m_i,m_{i+1}-m_i\)
where present give the primitive generators of the two dual
edges. At the first or last end the missing generator is
\(e_1\) or \(e_2\), respectively, already in \(S\) if \(p>3\).
For \(p=3,d=2\) the last one is \(e_2/3\).
In this case include also \(Nt+m_{r-1}+e_2/3\) among the
generators, increasing \(N\) if necessary. Its cube is the last
vertex generator cubed times \(b\), so the vertex charts still
cover, and every chart retains the nonnegative pairings.
Consecutive rays form a lattice basis. Thus every chart is the
full free semigroup algebra on the two dual edges, and \(\pi\)
is a monomial in those coordinates. The centre is supported on
the permitted boundary. Every original point of that boundary
was singular, since the hypersurface equation belongs to the
square of its ambient maximal ideal there.
\end{example}

\clearpage
\section{Recovering the prescribed divisors in mixed characteristic}
\label{mx:section}
\noindent
The methods are Cohen's finite subring construction, logarithmic
subdivision, and the anonymous proof's induction on the number of
labels \cite[\S\S16--17]{M}.

Suppose the horizontal divisor \(H\) has been omitted in obtaining
a regular model. Even on a surface, a third smooth curve through
a transverse intersection can spoil the answer. Resolving \(H\)
itself tells us what to do on a quotient ring. It leaves two
questions. How much of the ambient ring must be changed to make the
quotient computation control transversality? How can a subsequent
modification away from \(H\) respect that computation? The answers
are a uniform exponent in Proposition~\ref{mx:lift} and an inequality
between two ideal norms in Lemma~\ref{mx:ratio}. The inequality
explains why an absolute existence assertion with no divisors
would be too weak for this argument.

\subsection{A relative assertion with the base allowed to vary}

Fix an \(F\)-finite field \(k\) of characteristic \(p>0\). Write
\(\Lambda=O[[t_1,\ldots,t_d]]\) for a power series ring over a
Cohen ring of \(k\), with maximal ideal \(\mathfrak m=(p,t_1,\ldots,t_d)\).
Let \(X\) be normal, integral and quasi-projective over \(\Lambda\),
with \(\Lambda\hookrightarrow K(X)\). Fix a nonzero coherent ideal
\(\pi\supseteq\mathfrak m\mathcal O_X\) and put \(Z=V(\pi)\).
The complement \(X^\circ=X\setminus Z\) is regular. A label is
the closure of a reduced divisor on \(X^\circ\), possibly empty.
The \(m\) labels there form a strict normal crossings family,
so two branches of the same label are disjoint. An admissible
ideal is coherent and the unit ideal on \(X^\circ\).
A model is a normalized blowup of an admissible ideal.
All normalizations here are finite by excellence. On a model we take
the strict transforms of the labels and the individual irreducible
components of the reduced inverse image of \(Z\) as the vertical
divisors. We call an open \emph{resolved} when \(\pi\) is invertible
there and these vertical divisors and the labels form a strict
normal crossings family there.

A point \(w\) of the norm sphere \(\mathcal S\) consists of a point
\(\eta\in X^\circ\), called its support, and a real nonarchimedean
absolute value of \(\kappa(\eta)\) centred on \(X\), normalized by
\(|\pi|_w=\exp(-1)\). Thus the valuation ring maps to \(X\) with
generic image \(\eta\). Its closed image, the centre, lifts uniquely
to every model by properness. Compute the norm of an ideal as
the largest value of a local generator from any finite generating
list at the centre. The definition is intrinsic since coefficients
have norm at most one. Admissible norms are positive since the
ideals contain powers of \(\pi\). Use the topology generated by
these norms. The tube of an open of a model consists of sphere
points centred in the open. We say that an open covers a region
when its tube contains a neighbourhood of the entire region.

\begin{definition}[The extension problem \(P_m\)]\ResultNode{The extension problem P(m)}\label{mx:relative}
Prescribe admissible ideals \(a,b,I_1,\ldots,I_l\), rational numbers
\(0\le q<q'\), and a resolved open \(U\) of a model \(Y\) on which
all these ideals are invertible. Require \(U\) to cover \(S(q)\), where
\[
 S(t)=\{w\in\mathcal S: |a|_w\le\exp(-t)|b|_w\}.
\]
The desired model is resolved everywhere and makes all \(I_j\)
invertible. It must have in common with a log blowup of \(U\) an
open covering \(S(q')\). The identification is over \(X\).
Log blowups here use the full indicated family and centres
cosupported on the vertical part. The assertion \(P_m\) asks for
this extension simultaneously for every \(O\) and \(d\) as above.
\end{definition}

\begin{theorem}[Divisor induction]\ResultNode{Divisor induction}\label{mx:induct}
The protected equal-characteristic assertion~\ref{eq:protected}
gives the implication \(P_m\Rightarrow P_{m+1}\) for every \(m\).
In consequence, that assertion and \(P_0\) together imply the case
\(p\ne0\) in \(K(X)\) of the projective problem~\ref{gl:component}.
For \(P_0\) it suffices to prove the assertion with all the ideals
\(a,b,\pi,I_j\) already invertible on the input scheme.
\end{theorem}

The issue left by this theorem is existence in
Definition~\ref{mx:relative} with no labels, including its common
open. We first prepare the change of base and the local algebra.
The proof of Theorem~\ref{mx:induct} resumes in
\S\ref{mx:successor}.

\begin{lemma}[Changing a nonfaithful base]\ResultNode{Changing a nonfaithful base}\label{mx:scalar}
For a complete Noetherian local ring \(A\) with residue field \(k\)
mapping to a field \(K\) in which \(p\ne0\), the image \(B\)
contains some \(\Lambda\) as a finite local extension
\(\Lambda\subset B\) inducing the identity on \(k\).
When \(A\) itself is a Cohen power series ring, its Cohen ring
may be retained and the new variables lifted to its maximal ideal.
Consequently \(P_m\) applies also with the injectivity assumption
replaced by \(p\ne0\) in \(K(X)\).
\end{lemma}
\begin{proof}
Apply Cohen's construction to the complete Noetherian local domain
\(B\) of mixed characteristic
(\cite{Stacks}, Theorem 10.160.8 and \stacks{032D}, Case II).
It gives a finite injection from the power series ring over any
coefficient ring \(O\), using lifts of parameters of \(B/pB\).
A given \(O\) embeds since a nonzero ideal of \(O\) contains
a power of \(p\), and the parameters lift to the maximal ideal of \(A\).

The scheme factors through \(B\) because its regular functions
inject into \(K(X)\). It stays quasi-projective after restriction
of scalars along the finite map, and projective if projective
initially. The radical of \(\mathfrak m B\) is the maximal ideal of
\(B\), and the new parameters still belong to the prescribed
boundary ideal. Local rings and all modifications and ideal
extensions are unchanged. Boundedness on \(\Lambda\) implies
boundedness on \(B\) by the monic equation, also after passing
to the residue field of a support. Thus the same sphere,
inequalities and common opens work over either base.
\end{proof}

\paragraph{Models specified by their local rings.}\label{mx:realize}
The scalar argument also works with a tower \(A'\to A\to K\)
in which \(A'\) embeds in \(K\) and \(B=\operatorname{im}(A\to K)\)
is finite over \(A'\). A normal chart with fraction field \(K\)
over \(A'\) contains \(B\) by integral closedness. Finite type in
one description is therefore equivalent to finite type in the
other. Divisorial orders, integral equations, the characteristic
monoids and the topologies induced by the norms of ideal stalks
use the same rings. In the ambient set of local seminorms one
gets the induced topology on those whose rings contain \(B\).
All supports on the frame already satisfy that condition.

A finite family of normal affine charts in
\(K\) specified by their local rings gives the same scheme
description, provided each valuation ring of \(K\) dominates
at most one of these local rings. If \(A_{\mathfrak p}=C_{\mathfrak q}\),
finite generation gives \(C\subseteq A_a\), \(A\subseteq C_c\)
for \(a\notin\mathfrak p,c\notin\mathfrak q\). The common
neighbourhood is \(A_a[1/c]=C_c[1/a]\), and all identifications
agree in \(K\). Ideals specified by identical stalks glue.
The closure of the generic diagonal on two charts is
\(\operatorname{Spec}A[C]\). For any point of it dominate its
local ring by a valuation ring of \(K\) (\cite{Stacks},
\stacks{00IA}). The two contracted local rings must coincide,
and both residue maps come from their common inclusion. This
puts the point on the diagonal, proving separatedness since
the diagonal is locally an immersion. Conversely separatedness
forces a unique centre. The charts of the normalized blowup are
the integral closures of \(A[I/f]\) in \(K\). For a height-one
local ring \(R\) in the family, on each chart meeting its
closure the latter has coordinate ring the image of \(A\) in
\(\kappa(R)\). Taking integral closure there realizes the
normalized branch. These descriptions localize, so the ideal
and centre operations are the same in both conventions.

\paragraph{Frobenius on each new base.}\label{mx:frob}
For the coefficient choice of \cite[Lemma 3.2]{M} use Bhatt's
vanishing \cite[Definition 3.6 and Corollary 3.8]{mxBhatt}.
If \(R\) is \(p\)-torsion free and \(R/p\) reduced with finite
absolute \(p\)-basis lifted to \(b=(b_i)\), put
\(A_n=(\mathbb Z/p^n)[U_i]\to R/p^n\), \(U_i\mapsto b_i\).
Both sides are flat over \(\mathbb Z/p^n\) by torsion freeness
before reduction. Modulo \(p\), Frobenius on the polynomial base
is free and relative Frobenius is invertible by reducedness and
the basis property. Thus the derived relative Frobenius is
invertible and \(L_{(R/p^n)/A_n}=0\). This gives formal
\'etaleness by \cite{Stacks}, \stacks{08SP}(2)--(3).
Indeed a square-zero extension pulled back to the source of a
lifting problem is uniquely isomorphic to the split extension.

Consequently a map \(R\to T/J\), \(p\in J\), lifts uniquely to
the \(J\)-adically complete separated ring \(T\) once lifts \(u_i\)
of the images of \(b_i\) have been fixed. Use \(A_{n+1}\) at
the step from \(J^n\) to \(J^{n+1}\). The successive maps satisfy
\[
 x=\sum_{0\le\alpha_i<p} x_\alpha^p b^\alpha+pz,\qquad
 \phi_{n+1}(x)=\sum_\alpha
 \widetilde{\phi_n(x_\alpha)}^{\,p}u^\alpha+
 p\widetilde{\phi_n(z)}\pmod {J^{n+1}} .
\]
Evaluate the decomposition by the lift just obtained.
The tildes can be arbitrary representatives, since changing one
by \(J^n\) has no effect by the binomial formula.

For \(R=\Lambda\), lifts in \(O\) of a residue \(p\)-basis together
with the \(t_j\) work, by grouping exponents modulo \(p\). Arbitrary
lifts \(s_i\) of the same residue basis work too. Reduce the change of
basis over \(k^p[[t_1^p,\ldots,t_d^p]]\) modulo the \(t_j^p\).
In increasing total degree its diagonal blocks are invertible
residue basis changes. Apply the formula with \(T=R\), \(J=(p)\)
and the prescribed \(p\)-th powers to obtain the Frobenius lift.
Applying it instead to \(O\to k=\Lambda/\mathfrak m\), with images
\(s_i\), puts these particular lifts into a Cohen subring.
Indeed adjoining the \(t_j\) then gives an isomorphism by the
associated graded rings and completeness. No substitution of
parameters in Lemma~\ref{mx:scalar} must commute with Frobenius.

\subsection{What a logarithmic comparison preserves}

Use the Zariski divisorial log structure of the reduced union.
At a point its characteristic monoid \(P\) consists of the local
sections invertible off the union, modulo units, written additively.
Log regularity means that the quotient local ring by the nonunit
monomials is regular and the dimension drops by the rank of
\(P^{\rm gp}\). We use fine saturated charts. For strict crossings
\(P\) is a free orthant. The converse holds for a log regular chart
with free \(P\), since the generators and parameters of the quotient
lift to the right number of generators of the maximal ideal. The
rays of the dual cone correspond to the individual prime divisors
\cite[Lemma 2.7 and Lemma 5.2]{frN}. A monomial ideal is locally
generated by lifts of elements of \(P\).

\begin{lemma}[Modifications with vertical support]\ResultNode{Modifications with vertical support}\label{mx:log}
On a Noetherian log regular Zariski scheme with invertible vertical
ideal \(\pi\), assume the union is strict normal crossings off
\(V(\pi)\). Finitely many admissible monomial ideals can be made
invertible on a strict normal crossings model by one admissible
log blowup. It can preserve the strict normal crossings locus where
all the ideals are already invertible. Admissible log blowups
compose, and one given over an open extends to the whole scheme.
On an initial strict normal crossings open a log blowup for a
subfamily containing the vertical part preserves the omitted
coordinates wherever the retained family is again strict normal
crossings.
\end{lemma}

\begin{proof}
The point is to retain zero support functions on the horizontal
faces. We use Nizio{\l}'s description
\cite[Propositions 3.7, 3.14, 4.3, 4.5 and Theorem 4.7]{frN}.
The normalized ordinary blowup of a monomial ideal is its saturated
log blowup. The charts are again Zariski log regular. On
\(\sigma=\operatorname{Hom}(P,\mathbb R_{\ge0})\) the minimum
of the exponents of its generators, viewed as linear forms, cuts
out the subdivision by its domains of linearity. Indeed at a
minimizing exponent \(a\) one adjoins differences \(b-a\) and
saturates. Dualizing gives exactly these inequalities. Compatible
nonnegative integral piecewise linear concave functions give
coherent log ideals by taking all lattice majorants, and zero
on a face means the unit ideal there. We have finitely many cones,
since there is a finite chart cover with finitely many strata
components.

For a composite, let \(h\) give the first subdivision, \(g\)
the second on the subdivided complex. Then \(Nh+g\) gives the
composite for \(N\) large. At each surviving old wall the strict
bend of \(Nh\) dominates any adverse bend of \(g\). At each new
wall the bend is that of \(g\) alone. There are only finitely
many comparisons \cite[Corollary 4.11, proof]{frN}. The sum still
vanishes on the cones off the vertical part.

For extension, retain the prescribed functions on the subcomplex
from the open and prescribe zero off the vertical part. They
agree on overlaps. On each remaining cone take all nonnegative
integral linear forms majorizing the prescribed functions on its
prescribed faces. This is a nonempty monoid ideal, finitely
generated since the monoid is finitely generated. Its restriction
to any face is exactly the ideal obtained by the same rule there.
Indeed lift a form from the face to the lattice of the cone
(the face lattice is primitive), then add a sufficiently large
multiple of an integral nonnegative form vanishing precisely
on that face. Only finitely many rays of the prescribed pieces
and the cone must be tested. On the face itself all inequalities
hold by compatibility. This also proves that the minima recover
each prescribed function. The extension therefore induces exactly
the old modification where required.

Blow up the product and apply Nizio{\l}'s regular subdivision
\cite[Theorem 5.8 and the construction on pp.~21--22]{frN}
to the resulting Zariski log regular scheme. We specify the stars
for the support condition and later use. In descending dimension
star the nonsimplicial cones at interior rays. The resulting
cones are spanned by a flag of inserted rays over a simplicial
face. In a cone of maximal index \(>1\)
star at the primitive ray through a nonzero lattice point in the
half-open fundamental parallelepiped. Its support face is singular.
Every affected maximal determinant decreases by the corresponding
positive coefficient \(<1\) as a factor. Thus the maximum or its
number of occurrences drops, with all regular cones intact.
For each insertion at \(v\) the function
\[
 x\longmapsto \max\{s\ge0:x-sv\in\sigma\}
\]
on cones containing \(v\), zero elsewhere, is compatible on
faces. It is the minimum of the facet forms positive at \(v\)
divided by their values there. Its pieces give the cones spanned
by \(v\) and the opposite facets. Clear denominators, then compose
as above. Its value is zero on each unchanged face, in particular
off \(V(\pi)\). A locus of strict crossings and principal ideals
was unchanged also at the product blowup.

Finally write the original monoid as
\(\mathbb N^s\oplus\mathbb N^b\), reserving the last factor for
omitted branches. Differences for a retained blowup lie in the
first factor. Saturation preserves this direct sum, and sharpening
at a point removes precisely the omitted coordinates that are
units there. Thus the other omitted coordinates are free parameters
whenever the retained characteristic is free. They have no vertical
factor, since the vertical equation belongs to the first summand.
They cut out the strict transforms. Disjoint branches cannot acquire
an intersection over disjoint closed sets.
\end{proof}

\begin{example}[Why a common integer is needed]\ResultNode{Why a common integer is needed}\label{mx:noncompact}
The local Noetherian hypothesis standing alone in
\cite[Corollary 4.11]{frN} does not suffice for composition.
Glue
\(U_n=\operatorname{Spec} k[x,y,r,t_n^{\pm1}]\), \(n\ge1\),
along \(D(r)\) by \(s=r^nt_n\). The resulting smooth integral scheme
is separated since two distinct chart rings generate the overlap
ring, using \(t_n/t_m=r^{m-n}\) and its inverse. It is not
quasi-compact since each chart has its own fibre at \(r=0\).
Use the divisor \(xyr=0\). After blowing up \((x,y)\), take
the ideal \(((x/y)^{d_n},r)\) in the \(x/y\)-chart for positive
integers \(d_n\), and the unit ideal in the other chart. These glue
since \(r\) or \(x/y\) is invertible on the relevant overlaps.

In weights \(u,v,w\) of \(x,y,r\), the successive cones have
inequalities
\[
 u\le v,\qquad 0\le d_n(u-v)\le w,\qquad w\le d_n(u-v).
\]
A single coherent log ideal would give integral slopes \(C,B,A\)
on these three cones. Strict concavity across their walls gives
\(C-B=l_n(u-v)\) and \(B-A=k_n(d_n(u-v)-w)\) for positive
integers \(l_n,k_n\), since the wall equations are primitive.
At \(w=0\) the jump \(l_n+k_nd_n\) is independent of \(n\), by
restriction to the common generic stratum \(x=y=0\) in \(D(r)\).
This excludes unbounded \(d_n\). Conversely for an integer
\(M>\sup d_n\) use all \(x^a y^{M-a}\) with \(d_n\le a\le M\)
and all \(r x^a y^{M-a}\) with \(0\le a<d_n\).
These give the same log ideal on \(D(r)\). Their minimum is
\(\min(Mu,d_nu+(M-d_n)v,Mv+w)\), as required.
\end{example}

\begin{lemma}[Descending a centre]\ResultNode{Descending a centre}\label{mx:descent}
In an excellent regular local domain \(R\) with strict crossings,
let \(M\) be a nonzero integrally closed ideal cosupported on the
divisor. If it becomes invertible on the normalized blowup \(Y\)
of a monomial ideal, then \(M\) is monomial.
\end{lemma}

\begin{proof}
We may assume \(M\) proper, hence \(\dim R>0\).
It suffices to test the orders \(v\) of the prime divisors of
\(M\mathcal O_Y\). Indeed \(v(f)\ge v(M)\) for these orders puts
\(f\) in that invertible ideal by normality, using the height-one
test for a locally free module (\cite{Stacks}, \stacks{0AVB}).
By Swanson and Huneke \cite[Proposition 6.8.4]{frHS}, in a
positive-dimensional Noetherian domain the rank-one discrete
valuation rings of its fraction field centred at maximal ideals
test integral dependence over an ideal. They all have centres
on \(Y\) by properness, so \(f\in\overline M=M\).

For one of these discrete orders write \(P\) for its centre prime
and \(x_1,\ldots,x_s\) for the crossing parameters in \(P\).
There is at least one. The underlying blowup chart adjoins only
monomial ratios. Those of positive order disappear in the residue
field, the others have residues generated over \(\kappa(P)\) by
a lattice basis of
\(\ker(\mathbb Z^s\to\mathbb Z,\ a\mapsto\sum a_i v(x_i))\),
evaluated as Laurent monomials. Normalization adds at most an
algebraic extension. The dimension formula for this finite type
birational chart over the universally catenary domain \(R\)
\cite[Lemma 10.113.1]{Stacks} gives
\[
 s-1\le\operatorname{ht}P-1
   =\operatorname{trdeg}_{\kappa(P)}\kappa(v)\le s-1.
\]
Thus \(P=(x_1,\ldots,x_s)\), since this ideal is prime of height
\(s\), and the indicated residues are algebraically independent.

Expand \(f\) modulo \(P^b\) in the \(x_i\), with fixed representatives
of \(R/P\), by successive reduction. Terms of least weight \(<b\)
cannot cancel. After division by one such monomial they have
distinct Laurent characters with nonzero residue coefficients.
Thus \(v(f)\ge b\) cuts out the monomial ideal generated by the
\(x^a\) with \(\sum a_i v(x_i)\ge b\). Intersect the finitely many
such ideals by taking their common monomials. Indeed expansions
modulo each power of the maximal ideal in a full parameter system,
with fixed residue representatives, are unique by the polynomial
associated graded ring. In expanding a multiple of a monomial,
carrying coefficients to higher order preserves divisibility by
that monomial. Krull intersection on the quotient by the ideal
of common monomials finishes the argument
\cite[Lemmas 10.106.1 and 10.51.4]{Stacks}.
\end{proof}

Integral closure matters. At \((p,t)\) in \(\mathbb Z_p[t]\) take
the log divisor \(pt=0\) and \(I=(p^2+t^2,pt)\).
It contains \(p^3\) and becomes \((p,t)^2\) on the blowup of
\((p,t)\), since \(1+z^2,z\) generate the unit ideal in either
ratio coordinate \(z\). Yet \(p^2\) is integral over \(I\) by
the polynomial \(X^2-(p^2+t^2)X+(pt)^2\) and lies outside it by
comparison in degree two of the associated graded ring. The same
comparison precludes monomiality.

\subsection{How large a power lifts transversality?}

Let \(W\) be regular, with \(\pi\) invertible and the vertical
components and the retained labels in strict normal crossings.
Let \(D\) be the reduced union of a disjoint family of prime
divisors \(H\) forming one further label, transverse to the others
off \(V(\pi)\). Write \(I_D\) for its ideal. On each \(H\) suppose
\(L_H\) has the radical of \(\pi\mathcal O_H\) and that its ordinary
blowup is regular with strict crossings of the vertical divisors
and the labels obtained by closing the transverse traces from
\(H\setminus V(\pi)\). Write \(J\) for the inverse image in
\(\mathcal O_W\) of the combined ideal \(L\) on \(D\).

\begin{proposition}[Uniform lifting]\ResultNode{Uniform lifting}\label{mx:lift}
For all sufficiently large \(e\) either centre
\[
             I_e=J^e+I_D,\qquad J I_e
\]
gives strict crossings of all labels with the vertical components
along the strict transform of \(D\). The ordinary blowups coincide
there on neighbourhoods, which normalization leaves unchanged.
On a resolved open where each \(L_H\) is monomial for the traces,
both centres are admissible and monomial. A sufficient lower bound
for \(e\) is the maximum of \(1\) and the integers \(k+\ell\) in
the charts below.
\end{proposition}

\begin{proof}
In the lifting argument of \cite[Lemma 16.4]{M} the exponent
must pay for two different errors. Saturation measures the kernel
of restriction. Orders on the resolved divisor then suffice to
absorb the remaining error into each required monomial. We use
the following refinement with a bound for each denominator.

On a finite affine cover along \(D\) meet just one branch at a time,
say \(H=(f)\) in \(\operatorname{Spec}A\). This is possible by
regularity and disjointness. Write \(J=(f,S)\) with \(S\) finite
and all its entries nonzero modulo \(f\). Take equations \(t\) of
\(\pi\) and \(h_j\) of the retained divisors, discarding units.
For \(g\in S\) let
\[
 A_1=A[S/g],\quad
 B=(A/(f))[\bar S/\bar g],\quad
 P=\ker(A_1\to B),\quad u=f/g^e.
\]
Bars denote restriction to \(H\). At every point of the strict
transform on the blowup of \(I_e\), some \(g^e\) generates the
extended ideal. Indeed \(f\) cannot generate at the generic point
of \(H\), so a product of \(e\) entries generates at the given
point. Raise this product to the \(e\)-th power, divide by the
\(e\)-th power of a local generator, and use that every factor of
a unit is a unit. Its chart is \(A_e=A_1[u]\), since the ratios
include \(g^{e-1}s/g^e\). For \(JI_e\) the two factors become
invertible, \(g\) can be chosen to generate \(J\), and \(g^e\)
then generates \(I_e\) as \(f\) still cannot. The same charts
result, with \(f/g=g^{e-1}u\). The identifications over \(W\)
glue by separatedness.

Clearing denominators gives \(P=(f)A_1:g^\infty\).
Fix \(k\) with \(g^kP\subset f A_1\) by Noetherianity. For \(e\ge k\)
\[
      P A_e\subset u g^{e-k}A_e,\qquad A_e/(u)=B.
\]
Indeed restriction to \(K(H)\) kills \(u\), and any polynomial
in \(u\) in its kernel has constant term in \(P\). This identifies
the strict transform. In each local ring \(R\) on it, \(u\) is a
nonzerodivisor with regular quotient. Thus \(R\) is regular, with
parameters \(u\) and lifts of parameters of the quotient.

For the orders \(v\) of the finitely many prime divisors of
\(\bar t\) in \(B\), put
\[
 \ell=\max_v
 \left\lceil
 \frac{\max\bigl(\{v(\bar t)\}\cup\{v(\bar h_j)\}_j\bigr)}
 {v(\bar g)}
 \right\rceil ,
\]
with empty maximum zero. All denominators are positive by the
radical condition since \(\bar g\) generates \(L_H B\).
In the regular local quotient let \(x_i\) be vertical parameters.
Up to units \(\bar t\) is a monomial in the \(x_i\). Each
\(\bar h_j\) is a monomial in them times a unit or a trace
parameter \(y_j\). Indeed away from the vertical part each
nonempty trace is reduced with its own label. Factoriality gives
the factorization by recording all vertical orders and then
taking the closure from that complement.

For each of those vertical monomials choose a monomial lift
\(Z_0\) in the localization of \(A_1\), using the same lifts
of \(x_i\) throughout. Since \(\bar Z_0\) divides \(\bar g^\ell\),
\[
 g^\ell\in Z_0R+u g^{e-k}R .
\]
For \(e-k\ge\ell\) moving the second term to the left multiplies
\(g^\ell\) by a unit. Consequently \(PR\subset u Z_0 R\).
The lifted expression for \(t\) is therefore still a unit times
its monomial. After division by its monomial each \(h_j\)
has residue a unit or a unit times \(y_j\) modulo \(u\).
The nonunit quotients, the \(x_i\)-lifts and \(u\) belong to one
regular system of parameters. Removing the vertical factors
is exactly strict transformation, since the map is unchanged off
\(V(\pi)\). This proves the claim simultaneously on the finite
cover, and regularity shows that normalization changes nothing
near these points.

Finally \(J\) is the unit ideal off the boundary. On the given
resolved open it is generated by \(f\) and monomial lifts of the
trace generators. The two centres are therefore monomial there.
\end{proof}

\begin{example}[Both terms of the bound can matter]\ResultNode{Both terms of the bound can matter}\label{mx:sharp}
Work on \(\operatorname{Spec}\mathbb Z_p[h]\) with \(\pi=(p)\).
For \(f=h-p^A\), \(A\ge1\), retain \(h=0\) and use
\(L_H=(p^s)\), \(s\ge2\). The bound is \(k=0\),
\(\ell=\lceil A/s\rceil\). If \(se<A\) the chart with
\(u=f/p^{se}\) has three distinct branches
\(p,u,u+p^{A-se}\) through \((p,u)\) on a regular surface.
For \(se\ge A\) the third misses the point on the strict branch.

Now take \(f=h^a-p^{an+1}\), \(a>1,n\ge1\), no other label and
\(L_H=(p^n,h)\). Substitution \(h=p^nz\) gives \(z^a-p\),
Eisenstein over \(\mathbb Z_p\). The branch blowup is the discrete
valuation ring \(\mathbb Z_p[z]/(z^a-p)\), since its other chart
inverts \(z\). On the ambient \(p^n\)-chart,
\(P=(z^a-p)\), \(f=p^{an}(z^a-p)\), so \(k=a\) is minimal and
\(\ell=1\). On the \(h\)-chart, \(v=p^n/h\) gives
\(P=(1-pv^a)\), since the quotient inverts \(p\).
Thus \(k=a\) suffices and \(\ell=0\) there. For \(e\le a\),
adjoining \(f/p^{ne}\) does nothing in the first chart, where
\(z^a-p\) is tangent to \(p=0\). Hence \(a+1\) is sharp.

To keep a nonempty protected region in both tests first blow up
\((p,h-1)\), away from all the branches. Its two ratio charts have
regular vertical crossings. Omit only \((p,h)\) from the given
open. With \(a_0=(p,h-1)\) pulled back and \(b_0=(1)\), the levels
\(1/2,1\) are covered since \(|a_0|<1\) forces the centre over
\((p,h-1)\). The exceptional valuation belongs to both regions.

The neighbourhood qualification is necessary. For \(f=h\),
\(J=(p,h)\) and \(e=2\), the \(h\)-chart of \(I_e\) is
\(\mathbb Z_p[h,z]/(hz-p^2)\). This is the intersection of the
two normal Laurent rings in \(h\) and in \(z=p^2/h\) over
\(\mathbb Z_p\) inside \(\mathbb Q_p(h)\), by coefficient
comparison. At \((p,h,z)\) the cotangent classes of \(p,h\) are
independent, so \(J\) is not principal. It is invertible on the
product blowup, even after normalization.
\end{example}

\begin{proposition}[Integral closure before lifting]\ResultNode{Integral closure before lifting}\label{mx:closure}
Let \(W\) be excellent Noetherian integral, \(D\) a disjoint
finite union of integral effective Cartier divisors, and \(L\)
nonzero on each. Write \(J(M)\) for inverse image from \(D\), so
\(J=J(L)\). For all sufficiently large \(e\),
\[
 \overline{I_e}=J(\overline{L^e}).
\]
Every intermediate inverse image \(J(M)\) with
\(L^e\subseteq M\subseteq\overline{L^e}\) gives the same
normalized blowup. If \(D\) is normal off \(V(L)\), the ordinary
blowups for the two extreme choices agree on neighbourhoods of
the strict transforms for all large \(e\) exactly when
\(\operatorname{Bl}_L D\) is normal. In that case all intermediate
choices agree there too.
\end{proposition}

\begin{proof}
Integral equations descend to quotients. To lift them, the
denominator estimate in Proposition~\ref{mx:lift} replaces
normality of the ambient blowup. Use its charts, valid since
only the Cartier equation and integrality are needed for the
calculation of \(P\). For \(D_0=A/(f)\) bound by \(c\) the degrees
of homogeneous module generators of the integral closure of
\(D_0[Lz]\) inside \(D_0[z]\), with \(z\) indeterminate.
Finiteness follows from excellence. Then
\(\overline{L^e}\subset L^{e-c}\) for \(e\ge c\) by taking degree
\(e\). For \(h\) lifting \(\bar h\in\overline{L^e}\), on each
denominator chart one can write
\[
                   h=g^{e-c}R+fd,\quad R\in A_1,\quad d\in A.
\]
Indeed lift the coefficients in an expression using products of
\(e-c\) generators. The element \(\bar h/\bar g^e\) is integral
over \(B\). Multiplication on a finite generating set of the
normalization of \(B\) gives a monic equation of degree bounded
independently of \(h,e\). Enlarge the degree to a common \(m\)
on the finite cover. Lifting the coefficients \(b_i\) gives
\[
 R^m+\sum_{i=1}^m b_i g^{ci} R^{m-i}\in P .
\]
Multiply by \(g^{(e-c)m}\). The right side is contained in
\(f g^{(e-c)m-k} A_1\subset I_e^m A_1\) if \(e\ge cm+k\).
This proves integrality of \(h-fd\), hence of \(h\), over \(I_eA_1\).
Every valuation ring of the fraction field containing \(A\)
contains such an \(A_1\), by taking a least-value \(g\) among
\(S\). Thus \(h\) is integral over \(I_e\) by the valuation test
in Lemma~\ref{mx:descent}. The intermediate Rees algebras have
the same normalization.

If the branch blowup is normal, lift \(\bar h/\bar g^e\) to
\(T\in A_1\). Then \(R-g^cT\in P\), so
\(h\in g^e A_1+f A_1\) for \(e\ge c+k\). Every intermediate
\(g^e\)-chart is exactly \(A_1[f/g^e]\). To check coverage,
take a generator \(h\) of the extended ideal at a point of the
strict transform. Its restriction is nonzero. The equation
of \(\bar h\) over \(L^e\) divided by its leading power shows
that the ratios \(L^e/\bar h\) generate the unit ideal there.
Some product ratio is a unit and then some pure power ratio is
a unit as in Proposition~\ref{mx:lift}. This lifts to a unit
in the ambient local ring.

Conversely \(D_0\) is normal off \(V(L)\), so
Lemma~\ref{gl:normal} applies with the conductor exponent
for \(L\) on this branch. Take \(e\ge\max(1,a+b)\) there.
Thus the largest choice restricts on the strict transform to
the normalized branch blowup. The smallest gives the ordinary
blowup of \(L^e\), namely that of \(L\), by restricting the
fraction charts to the generic point of each branch. Agreement
therefore forces normality.
\end{proof}

\subsection{The two applications to the shorter list}\label{mx:successor}

We prove Theorem~\ref{mx:induct}. Denote the extra label by
\(D_0\) and call \(D_1,\ldots,D_m\) the tail. First we separate
the branches of \(D_0\) while resolving the tail. After lifting
from each branch, we use the tail a second time. The two
applications have different comparison ideals.

\paragraph{Changing the initial model.}\label{mx:model}
Replace \(X\) by the normalized blowup of \(ab\pi\prod I_j\).
Each factor becomes invertible by \ref{gl:calculus}.
The common normalized blowup dominating this model and \(Y\)
is obtained by multiplying the two centres, by the universal
property. It is unchanged over \(U\) by normality and the given
invertibility. We will repeatedly use the following fact. If
\(f:W\to X\) is a model presented as the blowup of \(P\) and
\(C\) is admissible on \(W\), then for \(d\) large
\[
 Q=f_*((P\mathcal O_W)^dC)\subseteq\mathcal O_X,\qquad
 Q\mathcal O_W=(P\mathcal O_W)^d C .
\]
Over each member of a finite affine cover \(f\) is proper over
a Noetherian ring, with \(P\mathcal O_W\) ample and generated.
By \cite{Stacks}, \stacks{0B5T}(2)--(3), \(C\) is a quotient
of a finite sum of powers of this line bundle, and
\(f_*\mathcal O_W\) is finite, hence \(\mathcal O_X\) by
birationality and normality. Thus a large twist gives the equality
for a whole finite list. Off \(Z\), \(Q\) is the unit ideal.
Hence every admissible norm on \(W\) is a
quotient of positive continuous norms from \(X\), by taking
\(|Q|/|P|^d\). Supports and lifted centres have already identified
the point sets. This proves equality of the topologies, so the
change of model is legitimate even for a tube neighbourhood.
Compositions return to \(X\) by \ref{gl:calculus} and
\ref{gl:normal}. This also proves the last assertion of
Theorem~\ref{mx:induct} for the empty list of labels.

\paragraph{The first use of \(P_m\).}\label{mx:first}
Clear denominators with a sufficiently large multiple \(r\) so
that there are integers
\[
         rq=n_0<n_1<n_2<n_3<n'=rq',\qquad C_i=S(n_i/r).
\]
On \(U\), principalize \(a^r+b^r\pi^{n_2}\) by
Lemma~\ref{mx:log}, using all labels. Here every invertible
admissible ideal has a monomial generator by factoriality. Call
the resulting resolved open \(U_0\). It is open in a model
\(W_0=\operatorname{Bl}_P X\). Indeed the centre extends from
\(U\) by contracting its ideal sheaf and the contraction contains
a power of \(\pi\). Blow up, normalize and use \ref{gl:normal}.
Properness over \(U\) preserves coverage of \(C_0\).

On \(W_0\), take the sum of the two reduced ideals for each
distinct pair of branches in the strict transform of \(D_0\).
Each sum is the unit ideal on \(U_0\) and off the boundary.
Push down after twisting as above. Add \(P\) and all these
pushforwards to the prescribed list. They are invertible on
\(U_0\), so apply \(P_m\) with the tail, the enlarged list and
levels \(n_0/r,n_1/r\). The result \(W_a\) maps to \(W_0\)
since it principalizes \(P\). Cancelling the twist shows that
each sum becomes invertible. This separates each pair. On a
chart blowing up the sum, a denominator from the first summand
vanishes at the generic point of the first branch, so that
chart misses its strict transform. Denominators from the other
summand miss the second. The same separation holds on every
dominating model.

A tail log blowup \(U_1\to U_0\) and \(W_a\) have a common
open \(V\) covering \(C_1\). The maps there to \(W_0\) agree
by separatedness. Lemma~\ref{mx:log} restores the extra label
on \(V\), and the level ideal is principal there. In particular
\[
 N=\{x\in V:a^r\mathcal O_x\subseteq b^r\pi^{n_2}\mathcal O_x\}
\]
is open and covers \(C_3\). Indeed the strict inequality
\(|a|^r<|b|^r|\pi|^{n_2}\) holds on a neighbourhood of \(C_3\).
Where the sum is principal, one summand generates it and this
inequality excludes the first.

\paragraph{Restriction to a branch.}\label{mx:trace}
Let \(H\) be a strict branch of \(D_0\) on \(W_a\). On its
finite normalization \(\nu:\widetilde H\to H\) the extended
ideal \(\pi_H\) is nonzero. Take as labels the closures of
the traces of the tail off \(V(\pi_H)\). On this complement
\(H\) is regular. Restricting a regular parameter system
modulo the parameter of \(H\) gives the required transverse
traces, including the condition on labels. The same argument
applies over \(V\cap H\), where normalization is the identity.
The conductor \(\mathfrak c\) of \(H\) is a common ideal and is
the unit ideal on both opens. The scheme \(\widetilde H\)
is normal integral quasi-projective over \(\Lambda\), since
normalization is finite. Every sphere point on it gives one
on \(W_a\) by restriction to the support and composition of the
valuation-ring morphism. Norms of extended ideals agree, so
the map of spheres is continuous. Consequently the preimage
of \(V\cap H\) covers the component region at \(n_1/r\).

If \(p=0\) on \(H\), first blow up the product of \(\pi_H\),
the conductor and the pairwise separating sums within each
trace label on \(\widetilde H\). The products are nonzero and
the blowup is integral, unchanged over the prescribed open
and off the boundary. The resulting \(\pi_H\) is invertible and
still contains \(\mathfrak m\mathcal O\). All strict transforms
are closures from the complement, and on the prescribed open
the distinct vertical components and labels use separate
parameters. Apply \ref{eq:protected} over \(\Lambda\), retaining
that open. The composite is regular, and is a single blowup
over \(\widetilde H\) by \ref{gl:calculus}. In particular it
is its own normalization.

If \(p\ne0\) on \(H\), use Lemma~\ref{mx:scalar} and \(P_m\)
with the identity model of \(\widetilde H\), the above open, the
conductor, and levels \(n_1/r,n_2/r\). The resulting model agrees
over the whole preimage of \(N\cap H\) with a log blowup. Here
is why agreement on a tube suffices. A boundary point on either
modification lying above this preimage is the centre of a
rank-one valuation of the component field. Blow up the maximal
ideal in its local ring and normalize. The fibre is nonempty
by properness and dominance, and the extended maximal ideal
cuts out an effective Cartier divisor. A generic point of the
fibre thus supplies a discrete valuation, positive and finite
on the nonzero vertical ideal. Scale it to the sphere. The
defining inclusion of \(N\) places it at level \(n_2/r\).
Uniqueness of its centre puts the original point in the common
open. Off the boundary both modifications are identities, so
the identification extends over that entire level open.

In either case present the resulting normalized blowup of \(j\)
as the ordinary blowup of \(M=\overline{j^d}\) by
\ref{gl:normal}. On \(N\cap H\) this ideal is monomial by
Lemma~\ref{mx:descent}, also in the identity case. Form on \(H\)
\[
                 L_H=\nu_*(\pi_H\mathfrak c M)\subset\mathcal O_H .
\]
The conductor here is pulled from \(H\). Its factor ensures
inclusion in \(\pi\mathcal O_H\), and all factors are units off
the boundary. This gives the required radical. The blowup of
\(L_H\) is the resolved component by \ref{gl:conductor} applied
with conductor multiple \(\pi\mathfrak c\), invertible on the
resolved model. On \(N\cap H\) the conductor is a unit, so \(L_H\)
has the required monomial generators there.

In this restriction argument the map on local rings of supports
is the quotient by the branch equation, since the support is
off the boundary. This gives the unique seminorm on the ambient
support with the prescribed residue norm. For an incidence
convention allowing one prime under several labels, perform the
calculation once for each distinct prime and carry its full set
of labels. On \(H\) discard the equation of \(H\) itself before
taking traces, including any repeated occurrence. No two
different branches of a single label may meet on the given
open. In the induction, a prime of the omitted label that
already belongs to the tail is retained there. It is separated
from the other primes of its label by the first application of
\(P_m\). It need not be lifted a second time. This broader
convention concerns incidence of branches only. The projective
problem uses distinct parameters for distinct marks.

Recomputing the conductor on \(\widetilde H\) would lose a factor.
For example, let \(h^2=p^3\), \(u=h/p\) and
\(T=\mathbb Z_p[u]\) with \(u^2=p\). The branch ring
\(S=\mathbb Z_p+p\mathbb Z_pu\) has normalization the discrete
valuation ring \(T\). For \(s=a+pbu\) the condition \(su\in S\)
is exactly \(p\mid a\). Hence the conductor is \(pT\).
With \(\pi_H=(p)\), \(M=T\), one obtains \(p^2T\), whereas
using the conductor of \(T\) in itself gives \(pT\).

\paragraph{The last comparison.}
Apply Proposition~\ref{mx:lift} to all branches together,
normalizing the blowup to obtain \(W_b\). Let \(V_b\) be the
union of its resolved open and the full preimage of \(N\).
This is a Zariski log regular open for the full family,
since the modification over \(N\) is a log blowup, and it
contains the strict transform of every first branch. Let
\(D\) now denote the reduced first label on \(W_a\).

\begin{lemma}[A single enlarged region]\ResultNode{A single enlarged region}\label{mx:ratio}
There are admissible \(a',b'\) on \(X\) and a resolved log
blowup of \(V_b\) principalizing them which covers
\(\{|a'|\le |b'|\}\). Its smaller region
\(\{|a'|\le \exp(-1)|b'|\}\) contains both \(S(q')\) and
every sphere point supported on \(D_0\).
\end{lemma}
\begin{proof}
Take \(I_D\) on \(W_a\). Outside the strict transform of \(D\)
on \(W_b\), the zero set of its pullback lies over the boundary,
by the isomorphism away from it. Quasi-compactness gives a single
\(l\) with \(\pi^l\subseteq I_D\mathcal O_{W_b}\) on this complement.
Choose \(\nu\ge l+2\). On \(W_a\) set
\[
 c=I_D+\pi^{\nu+1},\qquad
 A=a^r c^r,\qquad B=a^r\pi^{r\nu}+c^r b^r\pi^{n_3}.
\]
Push \(A,B\) down after a common twist to give \(a',b'\).
Products multiply norms and sums take their maximum. Hence
\[
 \frac{|a'|}{|b'|}=
 \min\left\{\frac{|a|}{\exp(-n_3/r)|b|},
                  \frac{|c|}{\exp(-\nu)}\right\}^{r}.
\]
The unit sublevel is the union of \(C_3\) and
\(\{|c|\le\exp(-\nu)\}\). The first is covered over \(N\).
For the second use the open neighbourhood
\(\{|c|<\exp(1-\nu)\}\). No centre outside \(V_b\) satisfies
this inequality, since there \(|c|\ge|I_D|\ge\exp(-l)\).
On \(S(q')\) the quotient is at most \(\exp(-(n'-n_3))\).
At every support on \(D_0\), including a nongeneric support,
\(|I_D|=0\) and the quotient is at most \(\exp(-r)\).
This proves the assertion even with inner threshold
\(\exp(-s)\) for any rational \(0<s\le\min(n'-n_3,r)\).

On \(V_b\) the local generators of the invertible ideals
\(I_D,a,b,\pi\) have zeros only in the total divisor. Thus
they are log sections, by the divisorial description of the
log structure \cite[Proposition 2.6]{frN}. Apply
Lemma~\ref{mx:log} to \(AB\). The common twist is invertible,
so both new ideals become invertible on the resulting resolved
open \(V''\). As for \(U_0\), this is open in a model and its
tube still contains the required neighbourhood.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{mx:induct}]\SeparateProof{mx:induct}
Apply \(P_m\) again to the tail with the original \(I_j\),
now using \(V''\), \(a',b'\) and levels \(0,1\). On the
result \(W_f\), each boundary point through which a first
branch passes is the centre of a sphere point supported at
the generic point of that branch. Use the normalized maximal
ideal blowup just described, this time on the branch local
ring at the given point. Lemma~\ref{mx:ratio} puts this sphere
point in the smaller region. Consequently the boundary point
lies in the common open of \(W_f\) and a tail log blowup of
\(V''\). Lemma~\ref{mx:log} restores the first label there.
Elsewhere the tail suffices.

Over \(N\subseteq U_1\), the successive modifications
from \(W_b,V'',\) and the last tail log blowup are log blowups
for the full family. The whole inverse image of \(N\) lies in
\(V_b\). Compose over \(N\), extend the resulting log blowup
to \(U_1\), and compose with \(U_1\to U_0\to U\) by
Lemma~\ref{mx:log}. Its common open with \(W_f\) covers
\(S(q')\). Indeed intersect the sphere neighbourhood supplied
by the last tail application with the one for \(N\). Centres
agree on \(W_a\) by separatedness. This proves \(P_{m+1}\).

For the absolute assertion use \(a=b=\mathcal O\), \(q=1\),
\(q'=2\) and the empty initial open. Both regions are empty.
For the given projective scheme over \(A\), apply
Lemma~\ref{mx:scalar} with \(K=K(X)\) and take for \(\pi\)
the reduced ideal of the closed fibre. The fibre as a closed
set is unchanged and \(\pi\) contains the new parameters,
including \(p\ne0\). Thus all original ideals and labels are
allowed. Finally \ref{gl:normal} realizes the model by a
single ordinary blowup with the same cosupport. This returns
to \ref{gl:component}.
\end{proof}

\begin{example}[Agreement after modification]\ResultNode{Agreement after modification}\label{mx:protection}
The phrase about leaving the model unchanged in
\cite[\S16.5]{M} needs qualification. On
\(\operatorname{Spec}\mathbb Z_p[h]\), take \(\pi=(p)\), first
label \(h=0\), empty tail and \(a=b=(1)\). With \(r=1\) and
levels \(0,1,2,3,4\) the identity suffices for the first
application. Take \(L_H=(p)\). The strict branch on \(W_b\)
has chart \(h=p^e u\) with regular ring \(\mathbb Z_p[u]\).
For \(\nu>e\) the new numerator at \((p,u)\) is, up to an
invertible factor,
\[
                 (h,p^{\nu+1})=p^e(u,p^{\nu+1-e}).
\]
It is nonprincipal, since the two factors in parentheses have
no common prime divisor but generate a proper ideal. The
normalized \(p\)-adic point supported on \(h=0\) has this
centre and belongs to the smaller region. There the last
common open makes the numerator principal, so its local ring
cannot be this unchanged local ring over \(X\).
\end{example}

\sectionbreakifneeded
\section{Joining mixed models over regular bases}\label{mx:patching}
\noindent
We use the monomial hull, the two-centre construction of
\cite[Proposition 11.10]{M} and an extension argument on regular
opens. We now work on the missing case \(P_0\) of
Definition~\ref{mx:relative}. The vertical ideal \(\pi\) is
invertible. Write \(X_s\) for the normalized blowup of \(s\).

There are two geometric problems.
\begin{enumerate}
\item[\(\mathrm R\)] Prove \(P_0\) for a faithful quasi-projective
input which is already regular with strict normal crossings
vertical boundary. The other ideals may be arbitrary.
\item[\(\mathrm L\)] For every sphere point of a faithful
quasi-projective input, find a model with a resolved open whose
tube contains a neighbourhood of that point.
\end{enumerate}
To reduce \(P_0\) to these problems, add a new open only across
an inequality whose \emph{entire} upper region that open covers. Thus, on
the old open, the improved upper model can be used on all of
that sublevel. This eliminates any need to extend a model
given merely above a compact piece of a level set. We give the
construction in Theorem~\ref{mx:regularreduction}.

\subsection{When two model centres can be made identical}

Write \(s\triangleright_w I\) if the centre of \(w\) on \(X_s\)
belongs to a log regular open for the vertical divisor and in
its local ring \(I\) is contained in a monomial ideal whose
generators all have norm at most \(|I|_w\). Write \(s\sim_w t\)
for the two inequalities of control with \(I=t,s\) respectively.
For the construction below it suffices to replace the given
opens by regular log subdivisions and then work with the
resulting strict normal crossings opens. Bounds pull back to
these subdivisions since log sections pull back, with unchanged
norms.

\begin{lemma}[Uniform principalization at controlled centres]\ResultNode{Uniform principalization at controlled centres}
\label{mx:hull}
On a strict normal crossings open a coherent ideal has a
smallest coherent monomial overideal. Given a finite list
of admissible ideals, a single regular log modification of
the open makes each ideal principal at every lifted centre
where it was controlled. Conversely, principality after a log
blowup at the lifted centre implies control at the original
strict normal crossings centre.
\end{lemma}
\begin{proof}
Koll\'ar's toroidal hull \cite[Definition--Theorem 17]{mxK}
is stated over a field. Here is the local argument needed in
unequal characteristics. Expand in a full regular parameter
system as in Lemma~\ref{mx:descent}. Project the exponents
onto the boundary parameters \(x_1,\ldots,x_s\) and take the
upward closure of those occurring in expansions of generators.
Its finitely many minimal elements generate the required ideal
by the membership test in that lemma. Each generator admits
a finite expression
\(\sum_{a\in E} x^a h_a\), using its own minimal exponents,
with all \(h_a\) nonzero modulo \((x_1,\ldots,x_s)\).
Indeed a coefficient in that ideal would allow replacing its
exponent by the strictly larger immediate successors.

Shrink about the point so these expressions hold and all
nonempty intersections of the parameter divisors are integral.
This is possible since their local rings there are regular,
and only finitely many intersections occur. An ideal of
monomials at any nearby point is an intersection of ideals
\((x_i^{b_i}:i\in T)\), with each \(b_i>0\), in the parameters
vanishing there. Indeed, to fail divisibility by all generators
choose one deficient exponent per generator, then take the
union of the corresponding boxes. Such power ideals are primary
to the stratum prime. The quotient has a filtration with
factors free over the stratum ring, using monomials of exponents
below the indicated bounds. Membership can thus be tested at
the generic point of the stratum closure. Since that point
generalizes the original one too, every such ideal containing
the given generators at a nearby point contains the chosen
monomials there. This proves coherence and compatibility on
overlaps.

Principalize the product of the individual hulls by
Lemma~\ref{mx:log}. If a bound existed, the hull had exactly
the original norm. A generator attaining it divided by the new
hull generator is therefore a unit at the lifted centre.
This argument works for each ideal independently.

For the converse pass to a further regular log subdivision.
At the lifted centre the pullback of each displayed expression
still has every one of its monomials in any monomial ideal
containing the expression. To see this, group terms whose
monomials differ by units and retain their minimal classes
under divisibility. On the new stratum the coefficient of a
minimal class, after division by one of its monomials, is a
sum of distinct Laurent monomials with nonzero coefficients
over the old stratum. Indeed the saturated chart of
\cite[Theorem 4.7]{frN} adjoins monomial ratios. Killing the
nonunit characters gives a localization of
\[
        (R/(x_1,\ldots,x_s))[G],
\]
where \(R\) is the original local ring and \(G\) the group of
unit exponents of the localized chart. Every old \(x_i\) is
still a nonunit at a point above this centre. The exponent
differences are distinct in \(G\), so no minimal class
vanishes identically on the stratum. The parameter membership
test upstairs proves the assertion. In particular if the
extended ideal is principal, its generator is a log section
by cosupport. All the original monomials have norms bounded
by its norm. This is precisely control.
\end{proof}

\begin{remark}[The scope of mutual control]\ResultNode{The scope of mutual control}\label{mx:seeing}
Suppose \(U\) is a strict normal crossings open on \(X_s\)
and a normalized blowup \(U'\to U\) of an admissible ideal
is realized as an open of \(X_t\) by the twist construction
in \S\ref{mx:successor}. At \(w\) centred in \(U\),
\(s\triangleright_w t\) holds exactly when some log blowup of
\(U\) maps to \(U'\) over \(U\) near the lifted centre.
In fact Lemma~\ref{mx:hull} makes \(t\) principal, producing
the map by normality and uniqueness of centres. Conversely
that map makes \(t\) principal. The other direction
\(t\triangleright_w s\) needs exactly log regularity at the
lifted centre, as \(s\) is already invertible there.

Thus the mutual control in \cite[Lemma 10.1(b)]{M} holds for
log blowups. For an arbitrary admissible blowup even strict
crossings on both sides do not suffice. Take the identity on
\(\operatorname{Spec}\mathbb Z_p[h]\) with boundary \((p)\),
and blow up \((p,h)\). Evaluate at \(h=0\) with
\(|p|=\exp(-1)\). The centre below is \((p,h)\). Every log
blowup is the identity near this prime boundary, since the
monomials there are powers of \(p\) up to units. A map back
to the blowup over a neighbourhood would make \((p,h)\)
invertible there, which is impossible. In the construction
that follows we use arbitrary extensions only to realize
opens. Every inference of mutual control uses log modifications
or an actual common open.
\end{remark}

\begin{lemma}[Common open for a set of centres]\ResultNode{Common open for a set of centres}\label{mx:common}
Suppose all points of a set have centres on specified log regular
opens of two models and the two control each other there.
There are regular log modifications of these opens sharing an
open containing all their specified centres. A prescribed log
blowup of the common open can be dominated on both sides.
\end{lemma}
\begin{proof}
Pass first to strict normal crossings opens by log modification.
The original opposing ideals still have bounds. Apply
Lemma~\ref{mx:hull} to them to obtain regular modifications
\(T_s,T_t\). On the open of \(T_s\) where \(t\) becomes
invertible there is a morphism to \(X_t\), by normality. Restrict
it to the preimage of the specified open there. The same applies
with the roles reversed. Both domains contain the respective
centres by separatedness.

Take the normalization of the closure of the common generic
point in \(T_s\times_X T_t\). Over the first domain this is
the normalized blowup of the pulled-back log centre defining
\(T_t\) over its original open. This follows on each fraction
chart by adjoining the same ratios and taking integral closure
in the common field. All these pullbacks are monomial since
they are units off the vertical divisor term by term. Extend
that log modification to \(T_s\) by Lemma~\ref{mx:log}, and
use the other projection for \(T_t\). The intersection of the
two inverse images of the domains in the normalized graph is
an open of both results. It contains every prescribed centre,
by the valuative criterion over the two domains. Glue along it,
include any prescribed log modification there by extension, and
apply Lemma~\ref{mx:log} once more. The glued space is still
Noetherian, and the finite cone argument did not require
separatedness.
\end{proof}

\begin{lemma}[One ideal for two matching models]\ResultNode{One ideal for two matching models}\label{mx:glue}
Write \(\psi=(\log|a|-\log|b|)/d\), \(d\) a positive integer.
Let \(K\subseteq\mathcal S\) be compact and \(x<y\).
Suppose that strict normal crossings opens of \(X_s,X_t\),
with \(a,b\) invertible, cover respectively
\(K\cap\{\psi\le y\}\) and \(K\cap\{\psi\ge x\}\).
Suppose that after log blowups they have a common open covering
the intervening closed band. One model then has a resolved
open covering \(K\), agreeing after log blowups with the first
and second models on their respective regions.
\end{lemma}
\begin{proof}
Choose an integral power and two powers of \(\pi\) so as to
obtain ideals \(\alpha,\beta\) from \(a,b\), respectively,
with
\(\log|\alpha|-\log|\beta|=n(\psi-c)\)
for a rational \(c\in(x,y)\), \(n\) divisible by \(d\) and the
denominator of \(c\), with \(n(c-x),n(y-c)>1\).
Glue the given modifications over their common open and
regularly principalize
\((\alpha+\pi\beta)(\beta+\pi\alpha)\) there and on the
two remaining parts by Lemma~\ref{mx:log}. Realize the two
refined opens in global models with ideals \(B_1,B_2\).
For \(M\) such that \(\pi^M\subseteq B_1,B_2\), use the
centre of \cite[Proposition 11.10]{M}
\[
                         r=B_1\beta^M+B_2\alpha^M .
\]
Where \(\psi\le x\), the first refined centre has
\(\alpha\subseteq\pi\beta\), since the norm inequality is
strict and the sum is principal. Hence \(r=B_1\beta^M\) there.
Conversely a product of generators attaining that norm
generates \(r\) at its centre on \(X_r\). Dividing the other
products with the same \(\beta\)-factor by it supplies all
\(B_1\)-ratios, and normality supplies the map to the first
model. The maps between neighbourhoods are inverse by
separatedness. The other side works with the factors exchanged.

On the common open both terms are principal monomial ideals.
Blow up their sum there and normalize. At every lifted centre
choose a norm-attaining product from either summand, including
in a tie. On its \(r\)-chart the same ratio argument recovers
the corresponding \(B_i\)-centre, hence the common open.
This identifies a neighbourhood with the normalized monomial
blowup. These identifications glue, since they agree generically.
All assertions hold on sphere neighbourhoods by the strict
margins and the assumed coverage. Resolve the resulting log
regular open by Lemma~\ref{mx:log} and extend its centre to
the model. The comparisons on each side are log blowups over
the relevant opens, extended by that same lemma. More explicitly,
on the first side use the union of the common open and the
open of strict divisibility where
\(\alpha\subseteq\pi\beta\). The normalized blowup of \(r\)
on this union is monomial and agrees near the indicated centres
with \(X_r\) by the ratio argument. Extend it to the first
refined open, then extend the final log resolution from the
common part. Do the same on the second side.
\end{proof}

\subsection{A reduction to extension on a regular scheme}

\begin{theorem}[Relative extension from regular inputs and local models]\ResultNode{Relative extension from regular inputs and local models}
\label{mx:regularreduction}
Over all faithful bases in Definition~\ref{mx:relative}, \(P_0\)
is equivalent to \(\mathrm R\) and \(\mathrm L\) together.
For the implication to \(P_0\) it suffices in \(\mathrm L\)
to take the identity ideal as the only prescribed ideal.
\end{theorem}

The forward direction uses the absolute case. For the converse
we first build a resolved model without prescribing an open.
Overlaps can then be treated twice on regular schemes. One
application to the new open makes its model dominate the old
one, while another application to the old open preserves this
new model near the overlap. In a last application we preserve
both ends of a band. This is a variant of the passage from
strict crossings bases to arbitrary inputs in \cite[\S15]{M}.

\begin{proof}
The sphere is compact Hausdorff. On each affine chart
\(\operatorname{Spec}A\) bounded multiplicative seminorms form
a closed subset of \([0,1]^A\), as does the normalization
\(|\pi|=\exp(-1)\). The sets for a finite affine cover map
continuously onto a cover of the sphere. Ideal norms separate
centres, by testing the radical ideals of their closures.
These are admissible and the norm is \(<1\) precisely at
centres lying on the corresponding closed subset. For points
with the same centre recover the norm of a local function
by extending its principal ideal by closure and adding
\(\pi^N\), then taking \(N\to\infty\). This recovers also the
support via the kernel. If \(U\) is an open of a model,
its sphere therefore embeds homeomorphically onto its tube.
Indeed restriction gives a continuous injection from a compact
space, since the complement of the vertical boundary is unchanged
by the model map. The image consists of just the specified
centres, by the valuative criterion and stability of opens under
generization. Consequently an open neighbourhood in this smaller
sphere gives a neighbourhood in the original sphere at points
interior to the tube.

A level function \((\log|a|-\log|b|)/d\) as in
Lemma~\ref{mx:glue} can be translated by any rational constant
using powers of \(\pi\). These functions are closed under negation,
addition, maximum and minimum, using common denominators,
products and sums of ideals. Thus every point of a given open
neighbourhood belongs to \(\{\psi>0\}\) with
\(\{\psi\ge0\}\) inside that neighbourhood. Take the minimum
of the signed gaps from the rational endpoints of a finite
box in the coordinates \(\log|I|\). By \(\mathrm L\) and
compactness we can therefore choose finitely many levels
\(\psi_i\) and rational \(\epsilon_i>0\) such that
\[
 C_i=\{\psi_i\ge\epsilon_i\}\ \text{cover }\mathcal S,
 \qquad
 \{\psi_i\ge0\}\ \text{is covered by a resolved open }V_i .
\]
If the sphere is empty the boundary is empty, by the valuation
construction in \S\ref{mx:successor}.

\emph{Adding one member of the cover.}
Suppose \(U\subset X_s\) is resolved and covers the union \(K_0\)
of the members already taken. The first member requires no
construction. For the next one write
\(\psi=(\log|a|-\log|b|)/d,\ \epsilon=\epsilon_i,\ V=V_i\)
and \(K=K_0\cup C_i\). On \(U\) apply the absolute case of
\(\mathrm R\) to make \(a,b\) invertible, still with a resolved
model. Realize this model as an open of a global modification
by the closure and twist construction above, and use \(U,s\)
for the new data. Its tube has not changed by properness.
On \(V\) apply the absolute case of \(\mathrm R\) to
\(a,b,s\). Again realize the result as a resolved open \(T\)
of a global model \(X_t\). We have a map \(T\to X_s\)
since \(s\) is invertible there and \(T\) normal. Both
applications have faithful input, since a nonempty open of
a model is quasi-projective with the same function field,
and the extended \(\pi\) contains all base parameters.

Over \(U\) let \(Y\) be the normalized blowup of \(t\mathcal O_U\).
It agrees with \(T\) over the part of \(T\) mapping into \(U\).
Indeed \(Y\) is the normalized graph over \(U\) of the two
model maps, by the ratio charts. Above this part of \(T\) the
graph is the graph of an actual morphism from a normal scheme.
This gives a resolved open of \(Y\) covering
\(\{\psi\ge0\}\) in the sphere of \(U\). To check coverage,
the full ambient region \(\{\psi\ge0\}\) has a neighbourhood
in the tube of \(T\), and the \(X_s\)-centre of each of the
points under consideration is already in \(U\). This is why
we chose the regions before passing to \(K\).

Use \(\mathrm R\) on \(U\) with this initial open, comparison
ideals \(b,a\) and levels \(0,d\delta\), where
\(0<\delta<\epsilon\) is rational. We obtain a resolved model
over all \(U\), agreeing with \(T\) after a log blowup near
\(\{\psi\ge\delta\}\) in this smaller sphere. Realize it again
as a model open over \(X\). For
\(\delta<x<y<\epsilon\), every point of \(K\) with
\(\psi\le y\) lies in \(K_0\), and \(T\) covers the whole
upper region \(\psi\ge x\). On the intervening band the
agreement holds on an ambient neighbourhood, by the interior
property of the tube of \(U\) on \(K_0\). The log blowup
defined on the overlap extends to \(T\) by Lemma~\ref{mx:log}.
Thus Lemma~\ref{mx:glue} gives a resolved open covering \(K\).
This finishes the finite induction. Every boundary point of
the resulting model is a sphere centre, so the model is resolved
everywhere. Applying the absolute case of \(\mathrm R\) to it
now principalizes any further finite list.

\emph{Keeping the original lower end.}
Take the prescribed \(U\subset X_s\) and assume as in
Theorem~\ref{mx:induct} that \(a,b,\pi,I_j\) are already
invertible on \(X\). Write \(\psi=\log|a|-\log|b|\).
Take a globally resolved model \(X_t\) principalizing \(s\)
by the preceding construction. Choose rational levels
\[
 -q'<l_0<l_1<c<h_1<h_0<x<y<-q.
\]
Make ideals \(A,B\) with
\(\log|A|-\log|B|=n(\psi-c)\) by powers of \(a,b,\pi\)
with \(n\) large enough to give values \(<-1\) on
\(\psi\le l_1\) and \(>1\) on \(\psi\ge h_1\).
By a regular log modification on \(U\), make
\(A+\pi B,B+\pi A\) invertible. Realize this modification
as a new \(U\subset X_s\). If \(s\) has changed, principalize
the new \(s\) on \(X_t\) by \(\mathrm R\), updating \(t\).

Choose \(M\) with \(\pi^M\subseteq t\). On \(U\) take the
normalized blowup of
\[
                         t A^M+B^M.
\]
On the low end \(A\subseteq\pi B\), so it is the identity.
On the high end \(B\subseteq\pi A\), so it equals the
normalized blowup of \(t\), which over \(U\) is the preimage
of \(U\) on \(X_t\), by dominance of \(X_s\).
These descriptions hold on open neighbourhoods of the respective
centres. To keep both ends with a single comparison, set
\[
              \theta=\min(\psi-l_1,h_1-\psi).
\]
Its nonpositive region is covered by the two resolved opens just
described. After clearing denominators write
\(D\theta=\log|a'|-\log|b'|\), with \(D\) a positive integer.
The ideals so obtained from sums and products are monomial
there, since \(a,b,\pi\) are invertible and cosupported on the
vertical divisor. Regularly principalize \(a',b'\) on this union
by a log blowup and extend its centre to the intermediate model.
Apply \(\mathrm R\) over \(U\) at levels
\(0,D\min(l_1-l_0,h_0-h_1)\). The result agrees after log
blowups with the original \(U\) at \(\psi\le l_0\), and with
\(X_t\) at \(\psi\ge h_0\), in the sphere of \(U\).

Realize the result over \(X\). Lemma~\ref{mx:glue} now applies
with \(K=\mathcal S\) across \([x,y]\), since \(U\) covers
\(\{\psi\le -q\}\) and \(X_t\) is globally resolved. The lower
comparison survives on a neighbourhood of \(\{\psi\le -q'\}\).
To compose the comparisons, restrict the last log blowup to
the common open, extend it to the preceding log modification
and compose by Lemma~\ref{mx:log}. All \(I_j\) remain invertible.
This proves \(P_0\).
\end{proof}

In the abstract patching argument of \ref{gl:patch} and
\ref{gl:basejoin}, for \(\mathrm R\) the local hypothesis is automatic on the
identity. In the patching approach, a global model log regular
at all sphere centres and mutually controlling the prescribed
model on a neighbourhood of the smaller level suffices.
Indeed log regularity then holds everywhere by the sphere
centre test, and Lemma~\ref{mx:common} gives the claimed
agreement on a regular log refinement of the entire model.
As before one must first principalize the input ideals if one
uses a patching theorem that requires them invertible. For
\(\mathrm R\) alone such a replacement need not stay regular.
Instead apply the patching conclusion with target
\(\pi ab\prod_j I_j\), keeping the original regular base,
and use Lemma~\ref{mx:hull} on a regular log subdivision for
all the factors. On the prescribed open apply the same
construction after the common comparison, where the factors
are already principal. Further modifications of a common
open can be extended on both sides by Lemma~\ref{mx:log}.

\subsection{The ambient model for a point of the sphere}\label{mx:ambient}

For \(\mathrm L\), even the first ambient modification must
respect the prescribed \(\pi\). A blowup over the closed fibre
could otherwise change points of \(X^\circ\) on that fibre.
Here is the construction of \cite[Theorem 14.9]{M} with the
change of support made explicit.

\begin{lemma}[A coordinate with positive norm]\ResultNode{A coordinate with positive norm}\label{mx:coordinate}
Assume the absolute part of \(\mathrm R\). For \(w\in\mathcal S\)
there is a closed embedding of \(X\) in a projective open
\(Y\subseteq\mathbb P^N_\Lambda\) such that, for the inverse
image ideal \(\pi_Y\) under \(\mathcal O_Y\to\mathcal O_X\),
the image point of \(w\) has a resolved neighbourhood on an
admissible model of \((Y,\pi_Y)\).
\end{lemma}
\begin{proof}
Extend \(\pi\) to a projective closure by schematic closure.
Twist sufficiently high for global generation and take a section
with nonzero value at the support, which exists since the support
is outside the boundary. Append it as one new coordinate to
the Veronese coordinates of the same degree. Projection omitting
the new coordinate realizes this immersion as a graph over the
old image. It is closed in an appropriate projective open \(Y\).
Let \(\mathfrak n\) be generated by the base maximal ideal and
the ideal of the new coordinate hyperplane. Then
\(\mathfrak n\subseteq\pi_Y\) and
\(|\mathfrak n|_w>0\).

The ideal \(\mathfrak n\) is locally generated, where proper,
by part of a regular parameter system. Its blowup is regular
with smooth exceptional divisor over the regular centre, by
the projective bundle description or the ordinary ratio charts.
The extended \(\mathfrak n\) thus gives a faithful strict
crossings input for \(\mathrm R\). Choose \(q\) with
\(|\pi_Y|^q<|\mathfrak n|\) on a neighbourhood of the image
point. Here every coherent ideal norm is continuous as the
uniform limit of its maxima with \(\exp(-h)\), by adjoining
\(\pi_Y^h\). Apply the absolute assertion with this new boundary
\(\mathfrak n\) to \(\pi_Y\) and
\(\pi_Y^q+\mathfrak n\), both containing \(\mathfrak n\).
Write the composite as one blowup of \(J\) with
\(\mathfrak n^d\subseteq J\) for some \(d\).

The specified centres now lie in the open where
\(\pi_Y^q\subseteq\mathfrak n\) after extension, since the
second ideal is principal and only a generator from
\(\mathfrak n\) can attain its norm. There the two boundary
ideals have equal radical. Replace \(J\) by
\(J+\pi_Y^{qd}\). On this open the extra summand is already
contained in the old transformed ideal. On a denominator
chart for \(J\), all new ratios are regular near these
centres, hence the normalized chart for the enlarged ideal
contains the same open. This last blowup is admissible for
\(\pi_Y\), with precisely the required local crossings.
\end{proof}

Let \(\eta\) be the support. The local ring of \(X\) there is
a regular quotient of the regular ambient local ring, so the
kernel is generated by part of a parameter system
\cite[Lemma 10.106.4]{Stacks}. Its length is
\(c=N-\operatorname{trdeg}_{\operatorname{Frac}\Lambda}K(X)\),
by computing the height of the defining prime after inverting
the nonzero base elements. Clear denominators at \(\eta\)
and homogenize in a chart containing it, multiplying by powers
of its chart coordinate to reach one degree. This gives forms
\(G_1,\ldots,G_c\) vanishing identically on \(X\), since they
vanish at its generic point. Their dehomogenizations are
independent in the ambient cotangent space at \(\eta\) in every
chart containing it, since changing charts only multiplies
them by units. We must control these equations simultaneously
even at points with different support.

\begin{proposition}[Ordinary and Frobenius minors]\ResultNode{Ordinary and Frobenius minors}\label{mx:minors}
In the standard affine charts let
\(A=\Lambda[x_1,\ldots,x_N]\), \(z=(s,t,x)\) with \(s\)
lifting an absolute \(p\)-basis of \(k\) inside \(O\). Extend
the Frobenius lift by \(x_i\mapsto x_i^p\). Write
\(\delta G=(\varphi(G)-G^p)/p\). At a prime \(Q\) containing
the equations, their cotangent rank is the rank modulo \(Q\)
of the matrix with columns
\[
 \begin{cases}
 (\partial_{t_i}G,\partial_{x_j}G)_{i,j}^{\,t},
       &p\notin Q,\\[2pt]
 \bigl(\delta G,((\partial_{z_i}G)^p)_i\bigr)^{t},
       &p\in Q .
 \end{cases}
\]
In the first line the two lists are concatenated.
There are \(0<\eta_0<1\) and a neighbourhood of \(w\)
on which, in every standard chart containing the centre,
one minor of size \(c\) has norm \(>\eta_0\). Use the
row convention of the original support throughout.
For a support of characteristic \(p\) one can also impose
\(|p|<\eta_0^p\) there.
\end{proposition}

\begin{proof}
The ranks are Hochster and Jeffries
\cite[Lemmas 4.6--4.7, pp.~15--16]{mxHJ}.
In their notation the ideal and prime lie in the ambient
ring \(T\) used in both proofs. Here \(T=A\) is polynomial
over a power series ring over the complete discrete valuation
ring \(O\) with uniformizer \(p\). The first lemma uses the
ordinary variables over \(O\). In the second, \(\delta\)
is a \(p\)-derivation modulo \(p^2\) coming from a Frobenius
lift. The ideal is generated by the dehomogenizations, so
its image in the cotangent space is exactly the span of the
classes in question.

For integral representatives of the derivative rows use the
coordinate lifting formula following Lemma~\ref{mx:scalar} on \(\Lambda\)
with target \(\Lambda[\epsilon]/(\epsilon^2)\), ideal
\((p,\epsilon)\) and each chosen coordinate sent to itself
plus the specified dual increment. Reduction at \(\epsilon=0\)
is the identity by uniqueness. The linear terms give the
derivations, extended to \(A\) by the polynomial rule.
For any \(p\)-adically separated \(A\)-module a derivation
\(D\) into it satisfies \(DG=\sum_i(\partial_{z_i}G)Dz_i\).
Indeed a derivation killing \(z\) with values in \(p^h\)
times the module has image in \(p^{h+1}\) times the module,
by writing elements modulo \(p\) as sums of \(p\)-th powers
times basis monomials and differentiating the remainder too.

Finally the locus of centres in each standard chart is closed
on the sphere. It is where the ideal of that coordinate
hyperplane has norm one. Exclude the finitely many charts
missing the original centre. On each remaining chart a
nonzero minor exists at the support by the rank assertion.
Homogenize it with the corresponding coordinate and take
the image ideal of the section. Its norm is continuous as
in Lemma~\ref{mx:coordinate}. Take a common strict positive
lower bound and intersect these finitely many neighbourhoods.
In the second case the original value of \(p\) is zero,
so continuity also gives the additional inequality.
\end{proof}

For \(x^p-p\) at \((p,x)\), \(\partial_x G\) vanishes
modulo the prime and \(\delta G\equiv-1\). The class of
\(xy-p\) survives at the origin in the same row, whereas
\(xy-p^2\) is in the square of the maximal ideal.
Over a Cohen ring of \(\mathbb F_p(s)\), the equation
\(x^p-\widehat s\) at \((p,x^p-\widehat s)\) instead has
coefficient derivative \(-1\). Omitting the coefficient row
can lose the required minor. The equations \(x,x^2\)
define a regular quotient at \((p,x)\) but their classes
are dependent. Regularity alone gives no full minor for a
redundant list.

\begin{lemma}[The extra row in an evaluation]\ResultNode{The extra row in an evaluation}\label{mx:wedge}
Let \(W\) be a \(p\)-torsion free \(p\)-adically complete ring
with Frobenius lift \(F\), \(V=W/(\xi)\) a valuation ring
with real absolute value and \(\xi\) regular in \(W\).
Let \(\beta:A\to W\) lift a point in the preceding neighbourhood
in the sense that its reduction to \(V\) realizes that
evaluation. Suppose \(F\beta(z_i)=\beta(z_i)^p\), as with
Teichm\"uller coordinates in a Witt ring. Write
\(\beta(G_k)=q_k\xi\). In \(V\), let \(v_k\) be the column
with entries \(q_k\) and the \(\beta(\partial_{z_i}G_k)\).
For the maximum norm on minors,
\[
                     \|v_1\wedge\cdots\wedge v_c\|>\eta_0.
\]
\end{lemma}
\begin{proof}
The ordinary minor already occurs. For the mixed minor,
\(F\beta=\beta\varphi\) by coordinate lifting uniqueness
modulo powers of \(p\). Thus
\[
 \beta(\delta G_k)\equiv
 q_k^p\,\frac{F(\xi)-\xi^p}{p}\pmod{(p,\xi)} .
\]
The other rows are \(p\)-th powers. Reducing determinants
in \(V/pV\), every mixed minor is bounded by
\(\max(|p|,\|v_1\wedge\cdots\wedge v_c\|^p)\).
Now \(|p|<\eta_0^p\le\eta_0\), giving the assertion.
\end{proof}

The estimate is uniform in the lift. Here is exactly how much
survives after \(j<c\) equations have been imposed. Pad the
columns by zeros. Suppose an integral matrix
\(\Theta:V^{n+j}\to V^n\) kills the first \(j\) columns and
\(\Theta\Psi=u\,1_n\) with integral \(\Psi\) and \(u\ne0\).
The kernel over the fraction field is precisely their span by
Lemma~\ref{mx:wedge}. Hence \(uv_{j+1}-\Psi\Theta v_{j+1}\)
wedges to zero with those columns. Since all entries are integral,
\[
 \|\Theta v_{j+1}\|
 \ \ge |u|\,\|v_1\wedge\cdots\wedge v_{j+1}\|
 \ \ge |u|\,\|v_1\wedge\cdots\wedge v_c\|>|u|\eta_0 .
\]
This argument requires a right inverse up to a scalar with
controlled norm on every chart. A rank calculation over the
fraction field by itself supplies no uniform bound.

\subsection{One exponent on all the ambient charts}

The right inverse comes from clearing a differential cokernel.
We need a presentation before imposing one mixed characteristic
equation, on a whole affine neighbourhood. The completion at
a single point would not justify taking a finite maximum in
this argument.

\begin{lemma}[Presentation along a monomial]\ResultNode{Presentation along a monomial}\label{mx:adic}
In a Noetherian ring \(B\) suppose that at \(\mathfrak q\)
the maximal ideal of the local ring is generated by the
nonconstant monomials \(x^v\) of a chart of a sharp saturated
affine monoid \(Q\) and elements \(y_1,\ldots,y_h\).
Assume
\(\dim B_{\mathfrak q}=\operatorname{rank} Q^{\rm gp}+h\).
Let \(\mu=x^\alpha\) be regular and a nonunit there,
\(p\in(\mu)\) and \(C=B/(\mu)\) of finite type over
an \(F\)-finite field of characteristic \(p\).
Adjoin lifts \(z'\) of a \(p\)-basis of \(\kappa(\mathfrak q)\),
shrinking around \(\mathfrak q\) as necessary. Put
\[
 R=\mathbb Z[Q][Y,Z'],\qquad t=\chi^\alpha,\qquad
 J=(p,t),\qquad R_i=R/J^i .
\]
After further shrinking, \(R_1\to C\) is flat with invertible
relative Frobenius. There is a Noetherian \(J\)-adically complete
\(R\)-algebra \(S\) with
\[
 S/J=C,\qquad
 \operatorname{gr}_J S=C[P,T],\qquad
 S/(E)\simeq\widehat B_{(\mu)},\qquad E=p-tg,\quad g\in S.
\]
Here \(P,T\) are the initial forms of \(p,t\). The reductions
\(S/J^i\) are flat over \(R_i\) and formally \'etale over
\(R_i\). For \(Q\) free the coordinate list of \(R\) maps
to a \(p\)-basis of \(S/p\).
\end{lemma}

\begin{proof}
Give monomials a strictly positive integral weight on
\(Q\setminus\{0\}\), and the \(y_i\) weight one. In the local
ring take as filtration ideals the spans of terms of at least
the indicated weight. With \(l=\kappa(\mathfrak q)\) the
graded map from \(l[Q][Y]\) is surjective, since multiplication
by the maximal ideal raises weight. It is injective by the
Hilbert--Samuel dimension theorem (\cite{Stacks},
\stacks{00KQ}). Indeed for \(M\) bounding the generator weights,
the \(n\)-th ideal lies between the \(n\)-th and the
\(\lceil n/M\rceil\)-th maximal ideal powers. Thus the
length below degree \(n\) grows of degree
\(D=\operatorname{rank} Q^{\rm gp}+h\).
A homogeneous relation of degree \(b\) would bound it by the
number of lattice points of weight in \([n-b,n)\), since the
source is a domain. This is \(O(n^{D-1})\) by bounding all
coordinates by a multiple of \(n\), then fixing all but one
with nonzero weight.

In particular the initial form of \(\mu\) is regular. Quotienting
gives the graded ring of \(C_{\mathfrak q}\) and yields
\[
        \widehat{C_{\mathfrak q}}\simeq l[[Q,Y]]/(t).
\]
Indeed Lemma~\ref{eq:basis} lifts the identity of \(l\) to
the complete local ring of characteristic \(p\) with the chosen
\(z'\) as basis lifts. Substitution is then an isomorphism by
the graded calculation and completeness.

For \(\mathbb F_p[Z']\to l\), relative Frobenius is invertible
by the basis property. This persists by base change to
\(R_1\), then by completion at the monomial and \(Y\) ideal.
Indeed relative Frobenius compares two finite modules over
the source algebra of the absolute Frobenius, and the
completion on the target uses the cofinal filtration by
Frobenius powers. Finiteness here and on \(C\) follows by
the finite polynomial basis calculation over the ground
field and passage to quotients and localizations.
Consequently the kernel and cokernel over \(C\) vanish near
\(\mathfrak q\) by faithful flatness of local completion.
Shrink to a principal open there. Relative Frobenius now gives
formal \'etaleness. For a square-zero extension in characteristic
\(p\), the \(p\)-th powers of lifts of a given map are well
defined and give a homomorphism. Tensor with the structural
map on \(R_1\) and invert relative Frobenius to obtain the
unique lift. Thus the local maps of Noetherian rings are
formally smooth in the maximal ideal topology, hence flat
by \cite{Stacks}, \stacks{07NQ}.

The Frobenius square for \(R_1\to C\) is a derived pushout
by flatness, so \(L_{C/R_1}=0\) by Bhatt
\cite[Corollary 3.8]{mxBhatt}. Use \cite{Stacks}, \stacks{08QQ}
and \stacks{08SP}. Suppose a flat lift \(C_i\) over
\(R_i\) has been obtained. Then \(L_{C_i/R_i}=0\) by base
change to \(C\), since a highest nonzero cohomology module
would survive reduction by a nilpotent ideal. This also gives
formal \'etaleness by the square-zero lifting criterion.
With \(D_i=J^i/J^{i+1}\), prescribe the kernel
\(D_i\otimes_{R_i} C_i\) in the next square-zero lifting
problem, with structural map \(v\mapsto v\otimes1\).
The obstruction in \(\operatorname{Ext}^2\) from the vanishing
cotangent complex is zero. The resulting ring \(C_{i+1}\)
is Noetherian since the kernel is finite. The specified kernel
gives injectivity of multiplication from
\(D_i\otimes_{R_{i+1}} C_{i+1}\), hence zero first Tor
against \(R_i\). The local criterion \cite{Stacks},
\stacks{00ML}, gives flatness.

For \(S=\varprojlim C_i\) the limit filtration has graded
ring \(C[P,T]\) by flatness and the regular sequence \(p,t\)
in \(R\). It equals the \(J\)-adic filtration. Indeed to express
an element of filtration \(i\), subtract multiples of the
degree \(i\) monomials in \(p,t\) successively with coefficients
of filtration \(0,1,\ldots\), then sum by completeness.
The same successive approximation with lifts of the finitely
many generators of any initial ideal proves Noetherianity.
The graded ring gives regularity of \(p\) and of \(t\) modulo
\(p\). The maps \(C_i\to B/(\mu^i)\) lifting the residue map
over \(R\) exist compatibly by formal \'etaleness since
\(p\in(\mu)\). Their limit is onto by successive approximation
in \(t\). Lift \(p/\mu\) to \(g\). The induced surjection
from \(S/(p-tg)\) is injective modulo \(t\) and its target
has \(\mu\) regular. Hence each kernel element belongs to
\(t\) times the kernel. Separatedness proves injectivity.

Finally for \(Q\) free, set \(R'=R/p,\ S'=S/p\).
Relative Frobenius \(S'\otimes_{R',F}R'\to S'\) is an
isomorphism modulo the second \(t\), by the result for \(C\).
Both sides are regular for that element since its \(p\)-th
power is the first \(t\) and Frobenius on \(R'\) is free.
Both are complete, the source being finite over the first
\(S'\). The isomorphism follows by successive reduction.
The coordinate monomials of exponents \(<p\) give the desired
basis. Frobenius on \(S'\) is injective by the same decomposition.
\end{proof}

Let \(H\) be a regular integral scheme of finite type over
\(\Lambda\) with strict crossings boundary given by the
invertible pullback of \(\pi_Y\) under
\(H\to Y\times\mathbb A^j\). Denote the extra variables by
\(T_l\). Suppose \(\Lambda\hookrightarrow K(H)\),
\(\operatorname{trdeg}_{\operatorname{Frac}\Lambda}K(H)=N\),
and off the boundary the local rings are localizations of
the image of the affine ambient coordinates over \(\Lambda\),
including the \(T_l\). This holds for an immersion there.
The intended step has the first \(j<c\) equations identically
zero on \(H\).

In the inverse image of each standard chart take a finite
affine cover of the boundary by the charts of
Lemma~\ref{mx:adic}, with the free monoid of the branches
through the respective centres and \(\mu\) the product of
their equations to the multiplicities in \(\pi_Y\). Every
log coordinate divides this product. The ideal contains the
base parameters, as required for \(C\). Put
\(n=1+d+N+\log_p[k:k^p]\).
The coordinate count in the lemma is \(n\) by the dimension
formula \cite{Stacks}, \stacks{02II} over the universally
catenary base. Indeed if the boundary point has residue
transcendence degree \(b\), its height is \(1+d+N-b\)
and its residue \(p\)-basis has size \(b+\log_p[k:k^p]\).
For the latter equality adjoining \(b\) independent variables
adds \(b\), and any finite field extension leaves the size
unchanged by comparing its degree with that of the extension
of \(p\)-th power fields.

\begin{proposition}[Clearing denominators before evaluation]\ResultNode{Clearing denominators before evaluation}\label{mx:clear}
Write \(D=S/(E)\). In chart coordinates take the column
of derivatives on \(S\), multiplying each branch entry by
its coordinate and reducing the column modulo \(E\).
Denote this operator by \(\partial\). For arbitrary lifts
to \(S\) indicated by tildes, there is one integer \(a\)
valid in the entire finite cover with
\[
       \mu^aD^n\subset
       L=\langle\partial E,\ \partial\widetilde z_i,\
                      \partial\widetilde T_l\rangle .
\]
\end{proposition}
\begin{proof}
The dual-number construction of Proposition~\ref{mx:minors}
applies since \(S\) is complete also for \(p\) (its powers
are closed in the \(J\)-adic topology), and \(S/p\) has the
indicated basis. Modulo \(L\) the operator induces a derivation
on \(D\) by the product rule. Its target is \(\mu\)-adically
separated by Krull intersection at every maximal ideal
(\cite{Stacks}, \stacks{00IP}), hence also \(p\)-adically
separated. The chain rule in Proposition~\ref{mx:minors}
shows this derivation kills the image \(B_0\subset B\) of
\(A[T_1,\ldots,T_j]\), using the map \(B\to D\).

For each of finitely many algebra generators \(h\) of \(B\)
over \(B_0\), the ideal
\[
                 (v\in B_0:vh\in B_0)B
\]
kills the derivative of \(h\). It is unit off the boundary,
since the localizations there supply such denominators, with
equality in the fraction field of \(B\). Thus one power
\(\mu^b\) kills the derivative of \(B\), and hence that of
\(D\) by continuity, as \(\partial\mu\) is divisible by
\(\mu\). The coordinate vectors obtained by differentiating
the chart coordinates are the standard basis vectors times
divisors of \(\mu\). Thus \(b+1\) works. Take a finite maximum.
\end{proof}

Consider any evaluation on \(H\) centred on such a chart,
projecting to the neighbourhood of Proposition~\ref{mx:minors}
on the sphere of \(X\). Use the notation of
Lemma~\ref{mx:wedge}, and suppose in addition that \(V\)
is complete for the absolute value, \(W\) complete and
separated for \((p,\xi)\), and that a lift
\(j_0:S\to W\) of the evaluation has \(j_0(E)=\xi\).
We assume the coordinate values of \(A\) have lifts \(b_i\)
with \(F(b_i)=b_i^p\). These hypotheses already give the
\(\beta\) of that lemma. Use the lifting formula following
Lemma~\ref{mx:scalar} with target \(W\) modulo \((p,\xi)\)
and coordinates \(b_i\). Its reduction to \(V\) agrees by
uniqueness, since \(V\) is \(p\)-adically complete, including
when \(p=0\) there. Likewise the ambient map lifts to a map
\(\iota:A\to S\) through \(S/(E)\), by lifting modulo \(J\)
with chosen coordinate lifts and using uniqueness on \(D\).

\begin{proposition}[Detecting the first remaining equation]\ResultNode{Detecting the first remaining equation}\label{mx:linear}
For \(h\in S\) let \(K_h\in V^n\) denote the evaluation of
\(\partial h\), and for \(j_0(h)\in(\xi)\) write
\[
        \ell(h)=K_h-\overline{j_0(h)/\xi}\,K_E .
\]
Bars denote images in \(V\). This column depends only on
the image of \(h\) in \(D\). If \(G_1,\ldots,G_j\) vanish
on \(H\), there is an integer \(M'\) independent of all
these evaluations for which
\[
             \|\ell(\iota G_{j+1})\|>|\mu|^{M'} .
\]
\end{proposition}
\begin{proof}
Replacing \(h\) by \(h+vE\) adds \(\overline{j_0(v)}K_E\)
to both terms. On \(A\) the function
\(
 d_h=\overline{(j_0(\iota h)-\beta(h))/\xi}
\)
is a derivation at the given evaluation. Use the matrix
\[
 \Theta=\bigl[-K_E,\ (K_{\iota z_i}-d_{z_i}K_E)_i,\
                           (K_{\widetilde T_l})_l\bigr].
\]
Its columns span the evaluation of \(L\), so it has the
right inverse of Lemma~\ref{mx:wedge} up to multiplication
by \(u=\mu(P)^a\), where \(P\) is the evaluating point.
The two chain rules for \(K_{\iota h}\) and \(d_h\) give
\[
             \Theta v_k=K_{\iota G_k}-
                  (\overline{q_k}+d_{G_k})K_E=\ell(\iota G_k)
\]
with \(j\) zeros appended to \(v_k\). The first \(j\)
outputs vanish because the equations lie in \((E)\).
The matrix has \(n+j\) columns. The wedge estimate gives
\(\|\ell(\iota G_{j+1})\|>|\mu|^a\eta_0\).
Take \(M'=a+m_0\) with \(\exp(-m_0)<\eta_0\), since
\(|\mu|=\exp(-1)\).
\end{proof}

The column really is a first coefficient. Send each branch
coordinate \(x\) to \(j_0(x)(1+U_i)\) and each ordinary
coordinate \(y\) to \(j_0(y)+U_i\). The same lifting formula
in \(W[[U]]\) for \((p,U)\) gives an expansion \(J_0\)
with constant map \(j_0\). Its linear coefficients modulo
\(\xi\) agree with \(K\) by the chain rule in the chart
basis. For \(h\) vanishing at \(P\), subtract
\((j_0(h)/\xi)J_0(E)\) to annihilate the constant term
exactly. Its new linear column modulo \(\xi\) is \(\ell(h)\).

\subsection{How many improvements of the equation suffice?}

At a vanishing point the linear coefficient has to compete
with every term of higher degree. In particular its lower
bound alone gives neither an equation of order one nor a
transverse equation. We separate the precise ball estimates
needed for this competition from the construction of the balls.

\begin{lemma}[A finite sequence of improvements]\ResultNode{A finite sequence of improvements}\label{mx:quant}
Fix \(r\ge1\). Suppose \(\pi=(T^r)\) on a regular model with
strict crossings boundary, and put
\(\tau=|T|_P\in(0,1)\) at a point \(P\) of its sphere.
Let \(b=rM'\), \(b\le L\), \(b+L\le rM\) for nonnegative
integers \(M',M,L\). Consider \(L\) successive admissible
normalized blowups, retaining regular opens with strict
crossings containing the lifted centres. Let \(f\) be a
locally principal nonzero ideal vanishing at the support.
Use its total transform throughout. Suppose there are open
and closed balls centred at \(P\), of radii \(0<\rho\le1\),
on these models with the following properties.
\begin{enumerate}
\item On open unit balls the centre on that model and the
norms of boundary monomials there are fixed. The same holds
on closed balls of smaller radius. Closed balls contain
their own centres. Write \(s_i(\rho)\), \(\bar s_i(\rho)\)
for the suprema of \(f\) on these two balls at step \(i\),
and set
\[
 s_i=s_i(1),\qquad l_i=\inf_{0<\rho\le1}s_i(\rho)/\rho .
\]
Assume \(l_0\ge\tau^b\), and for \(0<\rho<1\) assume
\(\bar s_i(\rho)\le\max(\rho l_i,\rho^2s_i)\).
On the last model, for a function vanishing at \(P\), the
analogous \(l_L\) is the norm of its corrected linear column
in the sense of Proposition~\ref{mx:linear} in a chart for
that model.
\item The open \(\tau\rho\)-ball on step \(i\) maps into the
open \(\rho\)-ball at step \(i+1\), for \(0<\rho\le1\),
by lifting evaluations.
\item On step \(i+1\) an ideal \(J_i\) becomes principal at
the lifted centre, generated by a divisor of a boundary
power. Its norm to the power \(1/D_i\), \(D_i>0\) integral,
is the closed radius-\(|T|\) supremum of \(f+\pi^M\) on
step \(i\), with the ball taken about the projected
evaluation. Require this identity on the new open unit ball
and also at divisorial evaluations of the boundary primes
through the new centre.
\end{enumerate}
Then the final ideal at the centre is generated by \(mu\)
with \(m\) monomial in the boundary and \(u\) a parameter
transverse to all its branches, vanishing at the support.
\end{lemma}
\begin{proof}
By the ball inclusion \(l_{i+1}\ge\tau l_i\).
A generator of \(J_i\) is monomial up to a unit, hence has
constant norm on the new open unit ball. Each point of this
ball has \(f\)-value bounded by the old supremum at its own
projection. Evaluate the constant bound instead at \(P\).
Thus
\[
 s_{i+1}\le\max(\bar s_i(\tau),\tau^{rM})
       \le\max(\tau l_i,\tau^2s_i,\tau^{rM}).
\]
We have \(l_i\ge\tau^{b+i}\) and \(l_i\le s_i\le1\). Hence
\[
 1\le s_{i+1}/l_{i+1}
 \le\max(1,\tau s_i/l_i)\le\max(1,\tau^{i+1-b})
\]
by induction. Therefore \(s_L=l_L\) and for \(L>0\),
\(\bar s_{L-1}(\tau)\le\tau l_{L-1}\le s_L\).

For \(L>0\), write \(J_{L-1}=(h)\), \(D=D_{L-1}\),
\(f=(g)\) at the last centre. The divisorial evaluations give
\(|g|^D\le|h|\) along every boundary prime through it. Since
\(h\) divides a boundary power, factoriality gives \(h\mid m^D\)
for the entire monomial part \(m\) of \(g\). Thus
\[
      s_L\le |m|_P\le |h|_P^{1/D}
          =\max(\bar s_{L-1}(\tau),\tau^{rM})\le s_L .
\]
The first inequality uses constancy of \(|m|\) on the open
unit ball. For \(L=0\) we have \(b=0\), and take \(m=1\).
In either case \(u=g/m\) vanishes at the support and has
linear norm one by division on every open ball.

In the last chart let \(\mathfrak p\) denote the maximal
ideal at the centre, and \(x_i\) the vanishing branches.
In an expression from \((x_i)_i+\mathfrak p^2\) every
uncorrected linear term has norm less than one. For the
branches this uses the logarithmic derivative, and for the
products one constant factor comes from \(\mathfrak p\).
All the derivatives used here are integral since denominators
invertible at the centre have norm one. The correction term
also has norm less than one since \(K_E\) has every entry
divisible by \(\mu(P)\), by \(E=p-tg\) and the logarithmic
rule. This excludes such an expression for \(u\), proving
transversality.
\end{proof}

\begin{example}\ResultNode{Example}
In odd residue characteristic let \(p=vT^r\), with \(v\)
a unit. At \(x=T^a\), \(a\ge2\), the equation
\(x^2-T^{2a}\) has linear norm \(\tau^a\) in the ordinary
\(x\) and logarithmic \(T\) variables. After \(i\) substitutions
\(x=T^ix_i\), \(i\le a\), its transform is
\(T^{2i}(x_i^2-T^{2a-2i})\). On varying \(x_i\) by an
ordinary increment of norm less than one, the open unit
supremum is \(\tau^{2i}\), taking norms approaching one
in an extended valued field. This is also an upper bound
when \(T\) varies by a factor of norm one. The linear norm
is \(\tau^{a+i}\), attained by the \(x_i\)-coefficient.
Thus the ratio in Lemma~\ref{mx:quant} can decrease by
exactly the factor \(\tau\) at each step before reaching one.
In the opening of the proof of \cite[Theorem 14.7, p.~126]{M}
the factor is inverted. The later inequality there correctly
multiplies by \(\tau\). At
\(i=a\) the factor \(x_a+1\) is a unit at the centre.
\end{example}

\clearpage
\section{Removing a radius variable}\label{mx:remove}
We use graded fraction charts, torification in the sense of
Abramovich and Temkin, and strict local descent. For each of
the \(c\) equations we shall introduce an independent radius
variable before cutting out its strict transform. The resulting
model lives over a field with \(c\) extra variables. The aim
here is to descend a resolved open all the way back to the
original field. Taking degree zero on a regular chart can
give a singular ring even when the boundary is smooth.

\subsection{The quotient of a normalized model}
Let \(C\) be an affine chart of a normal excellent integral
scheme \(V\), with field \(K\), invertible boundary ideal
\(\pi\) and regular boundary complement. Let \(h\in C\)
generate a nonzero invertible ideal trivial off the boundary.
It may also be a local ratio of generators of two invertible
ideals, with the numerator ideal contained in the denominator
ideal. For \(r>0\) take
\[
 B=\text{normalization of } C[T,u,u^{-1}]
        \text{ in } K(T),\qquad u=T^r/h .
\]
The coordinate \(T\) is independent, with weight one, and
\(u\) is an invertible section of weight \(r\). The charts
give a scheme \(V^+\) over \(V\) since \(u\) changes by a
unit. This is the normalized radius torsor. The last torus
scales \(T\), and any earlier split torus acts by its given
action on the base with \(T\) of earlier weight zero. Use
homogeneous ideals and charts for those actions when present.

\begin{lemma}[Restriction of points and models]\ResultNode{Restriction of points and models}\label{mx:torsor}
Off the boundary this is the Laurent product. Points over a
centred evaluation downstairs are the extensions on that
product satisfying \(|T|^r=|h|\). Every centred evaluation
has one. If the boundary downstairs is log regular and \(h\)
is monomial then the same boundary pulled back is log regular.

Let \(J\) be a homogeneous admissible ideal on \(V^+\).
The ideal \(H=(J^r)_0\) of last weight zero on \(V\) is
coherent and admissible. The normalized blowup of \(J\) maps
onto the normalized blowup of \(H\), with
\[
        |H|=|J|^r,\qquad
        \mathcal O_{V^+_J,x}\cap K=\mathcal O_{V_H,q(x)}
\]
for the map \(q\). Invariant opens are full inverse images
of opens. Principality of ideals pulled up from downstairs
at \(x\) implies principality at \(q(x)\).
\end{lemma}

\begin{proof}
For points with the stated equality both \(u,u^{-1}\) are
bounded, and integral elements remain bounded. They are all
defined at the support on the normal Laurent product.
The converse follows from the unit \(u\). A lift is given by
the unit Gauss norm on \(T/h^{1/r}\) after extending the
support valuation to a field with that root
\cite[Theorem 5.3, (5.4)]{frK}. Restrict to the Laurent line.
For the log assertion take the affine line with the additional
boundary \(T=0\). The desired chart is the intersection of the
two charts of the normalized monomial blowup of \((T^r,h)\).
On it the old boundary already contains \(V(T)\).
The log blowup calculation of Lemma~\ref{mx:log} applies.

Normalization here and on homogeneous ratio charts takes
place inside the normal graded ring \(K[T^{\pm1}]\), so is
graded by Swanson and Huneke \cite[Theorem 2.3.2]{frHS}.
Since \(B\) is integral over
\(C[u,u^{-1}]\), taking the constant term of a monic equation
shows \(B_0=C\).
For nonzero homogeneous generators \(g_i\) of \(J\) of
last weights \(d_i\) put \(b_i=g_i^r u^{-d_i}\). Then
\(H_0=(b_i)\subseteq H\). The latter ideal commutes with
base localization and contains a boundary power. Its
generators can be taken to be \(z\prod_{l=1}^r g_{i_l}\)
of weight zero. Raising these generators to the \(r\)-th
power gives elements of \(H_0^r\), since the coefficient
\(z^r u^{\sum_l d_{i_l}}\) belongs to \(C\).
Consequently the two ideals give the same normalized blowup.
The norm assertion follows from \(H_0\subseteq H\) and
\(HB\subseteq J^r\).

On the chart with denominator \(g_j\), the normalization
\(E\) of \(B[g_i/g_j]\) is integral over
\(C[b_i/b_j][u,u^{-1}]\) by
\((g_i/g_j)^ru^{d_j-d_i}=b_i/b_j\).
Its degree-zero ring is the normalization of \(C[b_i/b_j]\)
in \(K\), by the same constant term argument. Lying over
gives surjectivity and the overlaps agree by the ratio identity.
For \(f\in K\) regular at \(x\), the denominator ideal
\((E:f)\) is graded, so it contains a homogeneous \(z\) of
some weight \(a\) nonvanishing at \(x\). Then \(z^ru^{-a}\)
is an invariant denominator nonvanishing there. This gives
the local ring assertion. The same power realizes every
homogeneous basic open as a full inverse image, and such opens
cover each invariant open. For principality choose one original
generator generating at \(x\) and contract all the ratios.
\end{proof}

\subsection{Which characters have to be blown up?}
On an invariant open of such a model, let \(W_l\) be generated
in each stalk by regular rational eigenfunctions of weight \(l\)
for the last torus. On an invariant affine with the unit \(u\)
this is just the ideal generated by the affine weight-\(l\)
sections. In fact a homogeneous denominator \(z\) of weight
\(a\) regularizing a given eigenfunction can be replaced by
\(z^ru^{-a}\) as above. This proves coherence, and also
homogeneity for the earlier torus. Put \(W=\prod_{l=0}^{r-1}W_l\).
These ideals are admissible by using powers of \(T\) and \(u\).

\begin{proposition}[The exact power]\ResultNode{The exact power}\label{mx:power}
For a finite multiset \(S\) of weights let \(J=\prod_{l\in S}W_l\),
\(d=\sum_{l\in S}l\). At a point \(x\) let the scheme stabilizer
of a geometric lift be \(\mu_e\). Then \(e\mid r\) and
\[
             (J^m)_0\,\mathcal O_x=J^m\mathcal O_x
             \quad\Longleftrightarrow\quad e\mid md .
\]
The same test gives equality of norms at any evaluation with
that centre. For \(J=W\) the least positive power valid
everywhere is one if \(r\) is odd. For even \(r\) it is two
if some \(r/e\) is odd, and one otherwise.
\end{proposition}
\begin{proof}
The degrees of nonvanishing homogeneous elements form a
subgroup containing \(r\mathbb Z\), since for a degree \(a\)
one also has \(-a=(r-1)a-ra\). These degrees give precisely
the stabilizer equations, hence this subgroup is \(e\mathbb Z\).
Generators of \(J^m\) can be taken in weight \(md\). Projecting
the coefficients of their combinations to weight \(-md\)
gives
\((J^m)_0\,\mathcal O=J^m W_{-md}\).
Use Nakayama's lemma on this nonzero ideal, or use positivity
and multiplicativity for the norm test. Finally substitute
\(d=r(r-1)/2\).
\end{proof}

\begin{proposition}[Contraction of an invariant resolved open]\ResultNode{Contraction of an invariant resolved open}\label{mx:torify}
Let \(U\) be invariant with strict crossings on a homogeneous
model of \(V^+\). Blow up \(W\) on \(U\) and normalize.
This is log regular, and its quotient is a log regular open
on an admissible model of \(V\). Both boundaries are defined
by the given ideal \(\pi\). The construction is equivariant
for any earlier torus preserving the data.
\end{proposition}
\begin{proof}
Extend \(W\) by closure with a boundary power added, and write
the composite as a homogeneous normalized blowup. Indeed the
relative tautological ideal carries its natural linearization.
In the twist construction of \S\ref{mx:successor} one can take
the direct image of the twisted ideal, which is generated after
pullback for high twist. This ideal is invariant, and the old
centre factor securing dominance is invariant as well. It is
admissible since the same holds off the boundary for every factor.
Lemma~\ref{mx:torsor} supplies the quotient model and openness.

Apply Abramovich and Temkin \cite[Corollary 4.4.7 and
Theorem 4.5.1, pp.~36--39]{mxAT} on the invariant affines
of \(U\). The action is relatively affine there, and simple
because the connected split torus fixes each irreducible
branch. The character multiset \(0,\ldots,r-1\) gives a
coherent multiset by restriction to stabilizers
\cite[\S4.2]{mxAT}. It contains every nonzero weight of the
transverse action at each stabilizer by Proposition~\ref{mx:power},
even if the stabilizer is nonreduced. Its torific ideal is
\(W\), since multiplication by a homogeneous unit does not
affect a character ideal. The cited corollary applied to the
identity makes the torific blowup the normalized blowup.
The theorem yields log regularity and toroidal action. Its
proof uses the strictly local chart with extra variables for
the nonzero transverse characters. Dividing each such variable
by the generator of its character ideal gives weight zero on
the ratio chart. The general case follows by restriction to
stabilizers and localization as in \cite[\S4.5.6]{mxAT}.
No extra boundary away from \(\pi\) occurs here.

For the quotient we only need the strictly local case of
\cite[Theorem 3.3.12(i), p.~22]{mxAT}. On an invariant affine
of the result write \(B'\) for its ring and \(A'=B'_0\).
At a geometric point over \(\mathfrak p\) let the nonvanishing
degrees be \(e\mathbb Z\). Make a nonvanishing element \(v\)
of degree \(e\) a unit by inverting \(v^ru^{-e}\). Scale the
point to have \(v=1\) over the same prime. Then
\[
             (B')^{\mu_e}=A'[v,v^{-1}].
\]
This follows by dividing homogeneous elements by powers of
\(v\). The extension is integral by taking \(e\)-th powers.
Over \((\mathfrak p,v-1)\) every element of degree outside
\(e\mathbb Z\) which is homogeneous vanishes, since its
\(e\)-th power vanishes there. Thus there is one prime above
it and the residue fields agree. Localizing over this prime
gives a strictly local \(\mu_e\)-action. It is toroidal at
the closed point by the stabilizer assertion just proved.
The strict local quotient theorem, proved by the sharp
equivariant chart and its degree-zero monoid, gives log
regularity for the image boundary on
\[
          C'=R[v,v^{-1}]_{(\mathfrak m_R,v-1)},
                        \qquad R=A'_{\mathfrak p}.
\]
Here the character grading is on the source characteristic
monoid in the formula of \cite[Theorem 3.3.12(i)]{mxAT}.

To descend this last Laurent variable, use a local boundary
generator \(h_0\) from downstairs. If \(fg=h_0^n\) in \(C'\),
then at each height-one prime \(P\) over \(h_0\) in \(R\),
\(\operatorname{ord}_P f(1)\ge\operatorname{ord}_{PC'} f\),
by taking the minimum order of numerator coefficients with
a denominator evaluating to a unit. Applying this also to
\(g\) forces equality. The \(PC'\) exhaust the height-one
primes over \(h_0\) by polynomial extension. Normality thus
makes \(f/f(1)\) a unit. Consequently the sharp divisorial
monoids agree, and the quotient by the nonunits of the
monoid is the same localized Laurent extension of the stratum
ring. Its dimension and embedding dimension both increase
by one, as \(v-1\) adds an independent parameter. The ambient
dimension also increases by one. Regularity of the stratum
and the dimension equality descend. The argument includes
the empty boundary.
\end{proof}

\begin{example}[A free action and the choice of topology]\ResultNode{A free action and the choice of topology}\label{mx:free}
For a torsor under a finite constant group, with the source
regular Noetherian and carrying an invariant reduced strict
crossings divisor, log regularity of the image in the Zariski
topology has an exact test. At a point above the given point
no two distinct branches through it may be in the same orbit.

Indeed the quotient is regular by \'etale descent
(\cite{Stacks}, \stacks{025N}), hence locally factorial
(\stacks{0AG0}). The pullback of a prime equation of a
component of the reduced image is reduced by \'etaleness.
Its prime factors upstairs are exactly the branches in the
corresponding orbit through the point, by transitivity over
the generic point and finiteness. Each image component through
the given point meets every fibre point in its pullback.
The downstairs sharp monoid is free on these prime equations.
The cotangent spaces identify by scalar extension since the
local maps are flat and the maximal ideals extend. Thus the
prime equations have independent classes exactly when each
product has a single factor. In that case one has strict
crossings. Otherwise, with \(k\) equations the stratum has
embedding dimension greater than the ambient dimension minus
\(k\), violating log regularity.

In particular the free-action step on p.~23 of
\cite[Theorem 3.3.12(i)]{mxAT} needs care for the Zariski
convention of \cite[\S2.2.1]{mxAT}. On
\(\mathbb A^2_\mathbb C\times\mathbb G_m\) take the involution
\((x,y,t)\mapsto(y,x,-t)\) and divisor \(xy=0\). This action
is toroidal by the stabilizer definition of
\cite[\S3.1.7]{mxAT}. An individual axis is not invariant.
The quotient has coordinates \(a=x+y,\ b=t(x-y),\ s=t^2\)
with \(s\) invertible, since adjoining the square root \(t\)
recovers the original ring with basis \(1,t\). Its image
divisor \(sa^2-b^2=0\) is irreducible by nonsquareness of
\(s\) in \(\mathbb C(s)\), and singular at \(a=b=0,\ s=1\).
This is why Proposition~\ref{mx:torify} descended the free
Laurent coordinate explicitly.
\end{example}

\begin{example}[A nonreduced stabilizer]\ResultNode{A nonreduced stabilizer}\label{mx:two}
Over \(\mathbb Z_2\) take \(C=\mathbb Z_2[b,c]/(b^2-2c)\),
\(h=2\), \(r=2\). In the torsor set \(x=T,\ u=x^2/2\),
\(y=bx/2\). Its ring is
\[
 E=\mathbb Z_2[x,y,u^{\pm1}]/(x^2-2u),
       \qquad \deg x=\deg y=1,\quad\deg u=2.
\]
It is a domain by Eisenstein and regular since its special
fibre has reduced support cut out by the parameter \(x\)
with regular quotient. The degree-zero part is generated by
\(b=xy/u,\ c=y^2/u\), as seen by reducing in \(x\), giving
precisely \(C\) by independence of \(1,b\) over \(\mathbb Z_2[c]\).
Thus \(C\) is normal. The identities \(x^2=2u,\ y^2=cu\)
give integrality over \(C[u^{\pm1}]\), proving the torsor claim.

The point \(x=y=0,\ u=1\) has stabilizer \(\mu_2\). Its
contraction at \((2,b,c)\) has dimension two and embedding
dimension three. There is just one height-one boundary prime
\((2,b)\), so by normality the sharp monoid embeds by its
order in \(\mathbb N\), with nonzero rank. If log regular,
it would be saturated of rank one, and the local ring would
be regular. Thus modification is essential. Here \(W_1=(x,y)\).
On the charts adjoining \(z=y/x\) and \(q=x/y\) one obtains
respectively \(x^2=2u\) and \(q^2y^2=2u\), regular by the
linear term in \(2\) over the special fibre. Their degree-zero
rings are
\[
                \mathbb Z_2[z],\qquad
                \mathbb Z_2[q,c]/(q^2c-2),
\]
with \(b=2z\) and \(b=qc\), respectively. These have strict
crossings. Both \((W_1)_0\) and \((W_1^2)_0\) equal
\((2,b,c)\) by the displayed expressions. Thus the least
power for equality of extended ideals can exceed the power
needed to give the correct quotient model.
\end{example}

\subsection{One neighbourhood before introducing the variables}

We now give the geometric deduction for \(\mathrm L\).
Its remaining input concerns the existence of modifications
and balls satisfying Lemma~\ref{mx:quant}. In particular the
principal ideals for the closed suprema have to exist on one
scheme simultaneously at an entire family of evaluations.

\begin{question}[The radius step needed for local existence]\ResultNode{The radius step needed for local existence}\label{mx:window}
Let \(H\) have the properties used in
Proposition~\ref{mx:linear}, and be quasi-projective with
the action of a split torus of rank \(j\) scaling the \(T_l\)
independently and fixing the ambient coordinates on \(Y\).
Assume the boundary is generated by \(T_l^r\) for each
\(l\le j\), where \(r=4(n+1)+1\). Consider the invariant
principal ideal locally defined by the next equation \(G_{j+1}\).
Take all evaluations over the chosen neighbourhood of
Proposition~\ref{mx:minors} with support on the copy of
\(X^\circ\times\mathbb G_m^j\) in the ambient flag wherever
present. Introduce one further radius variable, with \(h\)
a local generator of the boundary, and resolve its monomial
charts by Lemma~\ref{mx:log}.

Can the evaluations below be represented as in
Proposition~\ref{mx:linear}, and all their radius lifts
on this subdivision be given balls with \(l_0\ge\tau^{rM'}\),
possibly increasing the common \(M'\)?
For \(L=rM'\), \(M=2M'\), construct \(L\) successive
invariant admissible normalized blowups with strict crossings
and the ball and ideal properties of Lemma~\ref{mx:quant}
simultaneously at all these lifts. The torus now also scales
the last variable. The models in this question may be
replaced by invariant opens retaining all indicated centres.
\end{question}

The initial case \(j=0\) requires no generator \(T_l^r\) on
\(H\). On adding the new variable, the dimension plus residue
\(p\)-basis size along the boundary increases from \(n\) to
\(n+1\) by the same dimension formula. Thus the chosen \(r\)
is strictly greater than four times this new count. The
condition on \(l_0\) includes transfer of variation to the
\emph{specified} lift. A lower bound on the supremum over
all possible extensions would lose this information.

\begin{theorem}[Returning through every radius variable]\ResultNode{Returning through every radius variable}\label{mx:tower}
The absolute case of \(\mathrm R\) together with an affirmative
answer to Problem~\ref{mx:window} implies \(\mathrm L\).
Consequently \(\mathrm R\) and that radius step suffice for
\(P_0\).
\end{theorem}

\begin{proof}
Take the ambient model of Lemma~\ref{mx:coordinate}.
Choose an open \(U\subseteq Y\setminus V(\pi_Y)\) at the
original support on which \(G_1,\ldots,G_j\) cut out regular
integral \(Z_j\) of codimension \(j\), for \(0\le j\le c\),
with \(Z_0=U,\ Z_c=X\cap U\). This follows by the parameter
test there, openness of regularity by excellence and removal
of the other components, using coherence for equality at
the last step. Restrict the sphere neighbourhood once so
all supports lie in \(U\). The ideal of the closed complement
on \(X\) has positive norm at the given point and continuous
norm everywhere by Lemma~\ref{mx:coordinate}. Intersect with
the neighbourhoods for the ambient resolution and the minors.
Call this neighbourhood \(C_0\). It will remain fixed.

Take \(X_0\) the normalized blowup of \(\pi\) on \(X\) and
\(X_{j+1}=X_j^+\) with \(h\) generating its pullback.
Let \(C_j\) at each level consist of all lifts of the original
set, using Lemma~\ref{mx:torsor}. At the initial level the
identification uses the same supports off the boundary.

We record how closures will be taken. If the generic point
of an integral closed subscheme in an ambient model is off
the boundary, its normalized closure on the next blowup is
the normalized blowup of its normalization in the restricted
ideal. Indeed if \(B\) is the image of an affine ambient ring
in the indicated residue field, on the chart with denominator
\(a_i\) the image before normalization is
\(B[\bar a_l/\bar a_i]\) for \(\bar a_i\ne0\), and for a zero
denominator the chart misses the closure. Normalization of
the ambient ring only adjoins integral elements to this image,
as does adjoining the normalization of \(B\). Final integral
closure in the specified residue field gives the same ring.
After introducing a radius variable use instead
\[
       B[T,T^r/\bar h,\bar h/T^r]\subset
                  \operatorname{Frac}(B)(T).
\]
This proves that normalized closure of the Laurent product
is the corresponding radius torsor. On an open of a model
the torsor itself is open on a model of the original torsor.
Indeed adjoining the blowup ratios and the two inverse radius
ratios in either order then normalizing gives identical
rings. These calculations localize.

We construct regular integral strict crossings schemes \(H_j\)
as in Problem~\ref{mx:window}. Over \(U\) they are open in
\(Z_j\times\mathbb G_m^j\), and the normalized closure of
the generic product with \(X\cap U\) is open on a homogeneous
model of \(X_j\), containing the centres of \(C_j\).
For the latter assertion, at every retained support one has
its original residue field, since the product with \(X\cap U\)
is normal off the boundary. A valuation ring map factors
through the reduced closure as soon as its generic point
does, and lifts by properness of normalization with the given
generic map. Its centre on the ambient model is fixed by
separatedness. Thus these computations apply equally to
nongeneric supports.

Take \(H_0\) the resolved ambient open. The closure calculation
proves the assertion at level zero. Its boundary is already
invertible, so adjoining the extra factor \(\pi\) to the
defining centre does not alter this open and gives the
required model over \(X_0\). At step \(j<c\), the next
equation gives a nonzero ideal on \(H_j\), since over \(U\)
it cuts out a proper divisor. Each evaluation in \(C_{j+1}\)
has a centre on the new ambient torsor, by the closure
calculation and the equality of radii. It lifts to the
monomial subdivision by properness. Apply the assumed
radius step, then Lemma~\ref{mx:quant}. At all the indicated
centres on the final model the equation has only one
nonboundary prime factor, a transverse parameter of exponent
one.

Take the reduced closure of the generic point of
\(Z_{j+1}\times\mathbb G_m^{j+1}\) there. This point occurs
since the retained open contains the designated supports,
all in this irreducible product. The closure contains their
centres by specialization. It is a codimension-one component
of the zero scheme of the next form, and it is not vertical.
Its equation at each such centre must therefore be the
transverse parameter just obtained. Retain its invariant
regular open with strict crossings where the old branches cut
transversally. Openness follows from the regularity and
codimension tests for the finite intersections, and this
retains every designated centre. This is \(H_{j+1}\).
Adding a Laurent variable and imposing one prime equation
leaves relative transcendence degree \(N\). The field remains
faithful because the cut contains the product with \(X\).
Off the boundary the map remains an immersion. All earlier
radius equations persist. The normalized closure of the
product with \(X\) is unchanged by first taking the indicated
prime component, so the closure calculation proves the
assertion for the new level.

At every step the schemes are quasi-projective. Torsors are
affine over the preceding level, and normalized blowups are
projective. Ample bundles with torus linearization persist
by pullback for the affine step and by twisting the
linearized relative ideal by a sufficiently high power from
below for the projective one. Restrictions to the indicated
opens and closed subschemes preserve ampleness. Invariant
affine covers can also be obtained by adjoining all weight
components to a finite list of sections defining an immersion.
Projection recovers the original immersion. On the projective
closure take homogeneous eigenvector equations for the
invariant complement. Their nonvanishing loci are affine and
cover the required open.

Now \(Z_c=X\cap U\). The normalized closure at level \(c\)
is \(H_c\) itself, since the indicated generic points
coincide and \(H_c\) is normal. For an invariant resolved
open at level \(i+1\) containing all the centres, apply
Proposition~\ref{mx:torify} and then Lemma~\ref{mx:log} on
the quotient. Each point of \(C_i\) has a successor by
Lemma~\ref{mx:torsor}. Its centre after the character blowup
maps to the centre of the original evaluation by restriction
of local rings. The latter lifts by properness through the
log subdivision. These operations preserve the remaining
torus action. In particular a connected split torus fixes
the branches, the strata components and their incidence
relations, hence the monomial subdivisions. Realize the
result as an invariant open of a homogeneous model by extension
and twisting as in Proposition~\ref{mx:torify}. Descending to
zero and composing with \(X_0\to X\) gives a single admissible
model whose resolved open covers the original neighbourhood.
This proves \(\mathrm L\). Apply Theorem~\ref{mx:regularreduction}.
\end{proof}

Both remaining inputs use the comparison with field frames
of \cite[\S\S9--14]{M}. For Problem~\ref{mx:window} we need
closed-ball supremum ideals and the modification in
Corollary~\ref{mx:last}. For relative extension \(\mathrm R\)
we need slicing, family extension and filling
(\S\ref{mx:cube}).

\clearpage
\section{Moving the equation in the Witt ring}\label{mx:witt}
The variation estimate in Problem~\ref{mx:window} must hold
at a \emph{given} lift through the radius torsor, even though
moving the point can change the characteristic of its valued
field. Tilting puts all evaluations in quotients of one ring,
where division by a Teichm\"uller scalar controls the ratios
on normalized blowup charts.

\subsection{One valuation ring in characteristic \(\boldsymbol p\)}

Take the Hahn field of \S\ref{fr:hahn} in characteristic
\(p\), with algebraically closed residue field of transcendence
degree larger than \(\max(|\Lambda|,\aleph_0)^{\aleph_0}\).
Write \(O^\flat\) for its valuation ring and \(W=W(O^\flat)\)
for the ring of \(p\)-typical Witt vectors. It is a strict
\(p\)-ring. Its elements have unique expansions
\(\sum_{i\ge0} p^i[a_i]\) in multiplicative representatives.
Call \(\xi=[a]+pw\) distinguished if \(|a|<1\) and \(w\)
is a unit. A unit of \(W\) is detected by reduction to the
residue field of \(O^\flat\).

We use the Fontaine map and the description of untilts by
Scholze and Weinstein \cite[Lemma 6.2.8 and Theorem 6.2.11]{mxSW}.
For a perfectoid field the Fontaine map from the Witt vectors
of the tilted integers to the original integers is onto with
kernel generated by a distinguished element. On multiplicative
representatives it is projection from compatible \(p\)-power
roots. Conversely the quotient \(V_\xi=W/(\xi)\) is the
integral part of the untilt with this kernel. This uses that
the Hahn field is perfect and complete with nondiscrete norm,
and that the two conditions on the digits are exactly primitivity
of degree one for this valuation ring.

For the norm use Kedlaya and Liu
\cite[Definition 3.3.4, Theorem 3.3.7(a) and Example 3.3.8]{mxKL}.
If \(a\ne0\), raise the norm to the positive power sending
\(|a|\) to \(p^{-1}\). The second digit is a unit and the ground
field perfect and complete, so \(V_\xi\) is a valuation ring,
with \(|[c]|_\xi=|c|\) on undoing this rescaling. We give the
digit calculation needed also for varying equations.
Write \(\xi\) up to a unit as \(p-[a]h\) with \(h\) a unit,
treating \(a=0\) by \(V_p=O^\flat\).
For \(0<|t|<1\) the ring \(W\) is complete and separated
for \([t]\). A difference belongs to \(([t]^n)\) precisely
when all its digits are divisible by \(t^n\). Thus for a
Cauchy sequence each digit converges, by continuity of the
finite Witt operations, and passing to limits preserves the
simultaneous bounds. In more detail the first digit converges
by the first bound. Inductively the next difference of digits
is the next digit of the difference up to a continuous
function of the preceding digits, zero on the diagonal.
The valuation ring is perfect, so the finitely many inverse
Frobenius operations here are continuous too.

For \(a\ne0\), multiplication by \(p\) modulo \([a]\)
is injective by the digit description. Thus
\(\xi z\in([a]^m)\) forces \(z\in([a]^m)\) by cancellation.
Hence \((\xi)\) is closed and \(V_\xi\) complete and separated
for the regular element \([a]\). After removing the greatest
power of \([a]\) from a nonzero class its first digit \(b\)
satisfies \(|b|>|a|\), since \(V_\xi/[a]=O^\flat/(a)\).
The class left is \([b]\) times a unit by \(p=[a]h\).
This recovers the valuation directly, since these factors
divide powers of \([a]\) and are ordered by divisibility
exactly as their first digits.

The tilt is the original algebraically
closed field, so the untilt is algebraically closed by
Scholze \cite[Proposition 3.8]{mxSch}. Choosing successive
\(p\)-th roots shows that each element of \(V_\xi\) has a
representative \([b]\). The Witt ring is also complete and
separated for \((p,\xi)\), by reducing modulo powers of
\(p\) and \([a]\) simultaneously. The rectangular truncations
are cofinal with the powers of the sum ideal, and each finite
list of digits is complete by the same argument.

\begin{lemma}[Representing every support]\ResultNode{Representing every support}\label{mx:represent}
Every sphere point used in Theorem~\ref{mx:tower} admits a
representation in some \(V_\xi\) over this fixed \(O^\flat\).
On the charts of Lemma~\ref{mx:adic} with free monoid it
admits a lift \(j:S\to W\) sending the coordinates to
Teichm\"uller representatives with \(j(E)\) generating
\((\xi)\).
\end{lemma}
\begin{proof}
Take the completed algebraic closure of the valued residue
field at the support. This is a complete algebraically closed
nontrivially valued field of residue characteristic \(p\),
hence perfectoid. Its tilt has the same absolute values
and residue field, by \cite[\S3]{mxSch}. Its cardinality
is at most \(\max(|\Lambda|,\aleph_0)^{\aleph_0}\), since
the supports lie on finite type schemes and completion and
tilting take at most countable sequences. Its residue field
therefore embeds in the chosen residue field. Embed the tilt
isometrically in our Hahn field by Poonen
\cite[Corollary 5]{frP}, with divisible group \(\mathbb R\).
Apply Witt vectors to this embedding and carry the Fontaine
kernel generator across. It is still distinguished. Passing
to the corresponding quotients is isometric, since units
stay units and the norms of multiplicative representatives
are unchanged. This gives the required evaluation. No
extension here needs to respect a previously chosen residue
coefficient section.

Since the boundary norm is strictly below one, the evaluation
extends to the boundary completion \(D\). Lift \(S\to V_\xi\)
through \(W\) by prescribing sharp representatives on
coordinates and lifting modulo \((p,\xi)\) as after
Lemma~\ref{mx:scalar}. The reduction is the given map by
uniqueness in \(V_\xi\). Now \(j(E)\) lies in \((\xi)\).
On passage to the Witt ring of the residue field of
\(O^\flat\), the monomial term in \(E\) vanishes and the
image is \(p\), while \(\xi\) maps to \(p\) times a unit.
Their quotient is therefore a unit in \(W\). These lifts
meet all the requirements of Proposition~\ref{mx:linear}.
\end{proof}

\subsection{The maximum principle with a moving equation}

For a tuple \(y\in(O^\flat)^n\) write
\(d(y)=\max_i|y_i|\), with empty maximum zero. On the
series ring \(A=W[[Y_1,\ldots,Y_n]]\) fix
\[
 G=p-[c]H(Y),\qquad |c|<1,\qquad
 D_G=A/(G).
\]
For \(d(y)<1\) take \(Y_i=[y_i]\) and evaluate in
\(V_{G([y])}\). This is well defined by completeness for
any \([t]\) with \(d(y)\le|t|<1\), \(t\ne0\).
The specialized equation is distinguished, since its image
in Witt vectors of the residue field is \(p\).
Write \(|f|_y\) for the resulting norm.

\begin{lemma}[Division on an open polydisc]\ResultNode{Division on an open polydisc}\label{mx:division}
On \(D_G\) the supremum norm over \(d(y)<1\) is multiplicative
and complete. For \(a\in O^\flat\setminus\{0\}\)
\[
          \|f\|\le |a|\quad\Longleftrightarrow\quad
          f\in[a]D_G.
\]
If also \(|f|_0=|a|\), the quotient is a unit.
\end{lemma}
\begin{proof}
For \(c\ne0\) the digit argument above applies coefficientwise.
In particular \(Gz\in[c]^m A\) implies \(z\in[c]^m A\),
so \(D_G\) is separated and complete for \([c]\), which
is regular. Completeness also follows by adjusting consecutive
representatives by multiples of \(G\) to have differences
divisible by successive powers of \([c]\).

First let \(|c|\le|a|<1\). For a representative of \(f\)
write \(\bar f\in O^\flat[[Y]]\) for its reduction modulo \(p\).
At \(y\) the difference from \([\bar f(y)]\) has norm at most
\(|c|\). If any coefficient of \(\bar f\) exceeds \(|a|\)
in norm, choose a radius \(\rho<1\) close enough to one
that it still does so after rescaling. At that radius only
finitely many terms can realize the maximum. Divide by a
coefficient of maximal weighted norm after rescaling and
reduce in the residue field. The resulting polynomial is
nonzero, so some residue tuple avoids its zero set. This
uses the infinite residue field, and yields a value of
norm \(>|a|\). Thus the asserted bound forces every
coefficient of \(\bar f\) into \((a)\). Then the original
series lies in \(([a],p)\), which becomes \(([a])\) in
\(D_G\). The reverse implication follows by evaluation.
For smaller \(|a|\), divide successively by \([c]\), which
scales every norm by \(|c|\). This proves the equivalence
and identifies the norm topology. For \(c=0\) the argument
works directly in \(O^\flat[[Y]]\) for every radius bound,
with completeness given coefficientwise and uniformly.

For finitely many nonzero functions, any strict lower bounds
below their suprema are exceeded simultaneously. Indeed first
rescale each by removing a power of \([c]\) until the
supremum exceeds \(|c|\), if \(c\ne0\). Raise the rescaled
lower bounds to at least \(|c|\). Use one common radius
close to one and avoid the zeros of the product of the
finitely many nonzero residue polynomials. This proves
multiplicativity. Finally a quotient of central norm one
has an invertible constant coefficient in any representative,
hence is a unit.
\end{proof}

\begin{corollary}[The linear and quadratic terms]\ResultNode{The linear and quadratic terms}\label{mx:schwarz}
Suppose \(|f|_0=0\). After subtracting \(f(0)G/G(0)\)
from a representative, let \(l\) be the largest norm in
\(V_{G(0)}\) of its linear coefficients, and put \(s=\|f\|\).
Then
\[
 |f|_y\le\max\{l\,d(y),s\,d(y)^2\},\qquad
 \inf_{0<\rho\le1}\rho^{-1}\sup_{d(y)<\rho}|f|_y=l .
\]
For arbitrary \(f\) the bound on \(d(y)<\rho\), with
supremum \(s_\rho\), is
\(\max\{|f|_0,s_\rho d(y)/\rho\}\).
\end{corollary}
\begin{proof}
Choose \(|b|=\rho\), \(|a|=s_\rho\) if positive. By
Lemma~\ref{mx:division}, in the rescaled ring
\[
       f([b]Y)=[a]g(Y)+G([b]Y)h(Y).
\]
At \(y=bz\) nonconstant terms of \(g\) contribute at most
\(d(z)\). A constant \(w\in W\) has norm at most
\(\max(|w|_0,|c|d(y))\) in the new quotient. Indeed replace
it by a Teichm\"uller representative of its central value.
The correction is a multiple of \(G(0)\), which costs at
most \(|c|d(y)\) in that quotient. This proves the bound
for arbitrary \(f\).
For the zero-constant representative we have
\(g(0)=G(0)k,\ h(0)=-[a]k\) by cancellation in the central
domain and in \(W\). Subtract \(kG([b]Y)\) from \(g\)
and add \(k[a]\) to \(h\). Both constants now vanish.
Comparing linear terms modulo \(G(0)\) gives \(\rho l\le s_\rho\).
For \(\rho=1\), apply the preceding estimate for constants
to each linear coefficient of \(g\) before multiplying by
\([a]\). All terms of degree at least two have norm bounded
by \(s\,d(y)^2\). This proves the displayed upper bound,
hence equality in the infimum by taking \(\rho\) to zero.
For a zero supremum use arbitrarily small positive upper
bounds throughout.
\end{proof}

\subsection{An intrinsic description of the ball}

Represent a point \(P\) by a map from its centre local ring
\(B\) to \(V_{\xi_P}\) with the specified absolute value.
The support is given by the kernel. Always use a centre on
the boundary, \(0<b=|\pi|_P<1\). For two representations
with the same centre and \(0<\delta<1\) consider the following
bounds, writing \(\widetilde f_P\in W\) for a representative
of \(f(P)\),
\[
 \begin{aligned}
 |\xi_P|_{\xi_Q}&\le b\delta,\\
 |f(Q)-\widetilde f_P|_{\xi_Q}&\le\delta
                             &&(f\in B),\\
 |x(Q)-\widetilde x_P|_{\xi_Q}&\le\delta |x|_P
                             &&(x\text{ a branch parameter}).
 \end{aligned}                                                    \tag{*}
\]
All norms on the left are taken after passing to the indicated
quotient. These conditions are independent of representatives
since every vanishing branch divides a boundary generator and
thus has norm at least \(b\). They are unchanged by multiplication
of a branch equation by a unit. In the closed ball of radius
\(\rho<1\) use \(\delta=\rho\), and in the open ball of
radius \(\rho\le1\) allow any \(\delta<\rho\).

For clarity these are symmetric conditions. If \(z\in W\),
its norms in the two quotients agree after taking the
maximum with \(b\delta\). To see this first write
\(\xi_P=[a]+p v\) with \(v\) a unit. Then
\(|a|=|p|_{\xi_P}\), and the first bound shows that the
two norms of \(p\) agree above the cutoff. In the ring
\(W/([d])\) with \(|d|=b\delta\), the inclusion
\((\xi_P)\subseteq(\xi_Q)\) follows from the bound and
the valuation description. More precisely
\(\xi_P=s\xi_Q+[d]z'\) in \(W\). The multiplier \(s\) is
a unit by reduction to the Witt vectors of the residue field.
This gives the reverse inclusion, hence identical clipped
norms. For the second and third bounds take the difference
of two representatives. The branch norms agree by choosing
multiplicative representatives and using \(\delta<1\).
The same reasoning proves the ultrametric inequality by
composing congruences at the larger cutoff. In particular
the centre and the norms of all monomials are constant on
an open unit ball.

\begin{lemma}[All displacements in a fixed chart]\ResultNode{All displacements in a fixed chart}\label{mx:balls}
Use a chart and a lift \(j\) of Lemma~\ref{mx:represent}.
Let \(J_0\) be the expansion at \(j\) from
Proposition~\ref{mx:linear}, with relative increments on
the branches. The evaluations \(J_0\) at \([y_i]\) modulo
\(G([y])\), for \(G=J_0(E)\), fill the ball \((*)\)
exactly when all \(d(y)\le\delta\) are used. Consequently
the supremum bounds and final linear identification in
Lemma~\ref{mx:quant} hold on these balls.
\end{lemma}
\begin{proof}
Here \(G=p-[c]H\) with \(|c|=b\), since the boundary
monomial expands as its Teichm\"uller constant times a unit.
All the expansions meet \((*)\) by the bounds on their
increments, as \(G(0)-G([y])\) has norm at most \(bd(y)\)
in the new quotient. Local denominators retain norm one,
elements of the centre maximal ideal retain norm less than
one and the boundary retains norm \(b\).
Conversely choose sharp representatives \([y_i]\) in the
second quotient for the coordinate differences, divided
in branch slots by the respective nonzero \(j(x_i)\).
These quotients have norm at most \(\delta\).

The second evaluation gives a map \(S\to V_{\xi_Q}\)
through \(D\). For each \(s\in S\) it differs from \(j(s)\)
there by at most \(\delta\). Indeed approximate the class
of \(s\) by affine elements modulo arbitrarily high powers of
\(\mu\). These errors in either evaluation are bounded by
\(b^k\) at order \(k\), and the error from a multiple of
\(E\) under \(j\) is at most \(b\delta\). Thus this map and
\(J_0\) evaluated at \([y]\) in the second quotient are
within \(\delta\) on all elements of \(S\), with equality
of their coordinate values. Reduce at any positive valuation
precision, so the ideal of differences and \(p\) together
generate a nilpotent ideal. The lifting formula following
Lemma~\ref{mx:scalar} gives equality, since the coordinates
give a \(p\)-basis modulo \(p\). Passing to all precisions
gives equality in \(V_{\xi_Q}\). Thus \(G([y])\) vanishes
there, and generates \((\xi_Q)\) by distinguishedness.
This proves the assertion. For the estimates apply
Corollary~\ref{mx:schwarz} to a local generator, in a chart
shrunk at the centre. Any further localization at an
element of norm one is harmless since its expansion is a unit.
\end{proof}

\begin{lemma}[Keeping a prescribed radius lift]\ResultNode{Keeping a prescribed radius lift}\label{mx:specified}
Let \(P'\) over \(P\) be a represented point on a regular
monomial subdivision of the torsor of a boundary generator.
The open ball about \(P'\) of any radius \(\rho\le1\)
induces every tuple of ideal norms occurring in the same
open ball about \(P\) on the lower chart.
\end{lemma}
\begin{proof}
Use one quotient for \(P'\) and its restriction \(P\).
Represent \(T(P')\) and the downstairs branch values \(x_i(P)\)
by \([z]\) and \([a_i]\). For \(Q\) meeting \((*)\) take
\([z]\) as the new \(T\)-value in \(V_{\xi_Q}\), retaining
the given evaluation on the base. The upper chart adjoins
monomials \(x^vT^l\) and localizes. Indeed the first chart
adjoins both signs of the exponent of \(T^r/\mu\), and
all subsequent monomial ratios and saturations remain
in the same lattice. These characters are defined at both
supports even for negative exponents. Their old representatives
\([a^v z^l]\) are integral by the old bounds. In the new
quotient each such character differs relatively from its
representative by at most \(\delta\), since products and
inverses of units in \(1+\{w:|w|\le\delta\}\) stay there.
The old regular functions on the base have absolute error
at most \(\delta\). Thus the new evaluation is bounded
on the upper chart, with the same reduction and hence
the same centre. This persists after all the localizations
since their denominators are units at this centre.
Every upper branch is a character times a unit by the
saturated chart description. The relative bound holds for
it, and changing representatives costs at most \(b\delta\).
This proves \((*)\) upstairs with the specified restriction.
Conversely upper closeness implies lower closeness by pulling
back functions and branch monomials.
\end{proof}

\subsection{A section through a normalized blowup}

The next deduction allows arbitrary radii for individual
coordinates. In the situation of Lemma~\ref{mx:balls} choose
\(b_i\in O^\flat\) with \(0<R_i=|b_i|\le1\).
Write \(J_b\) for the expansion with increments rescaled
by \([b_i]\), \(G_b=J_b(E)\) and \(D_b=W[[Y]]/(G_b)\).
Use the open polydisc parametrized by \(d(y)<1\) in these
rescaled variables. This is exactly the part of the open
unit ball satisfying the strict bounds \(R_i\) on the
individual normalized coordinate displacements in this lift,
by the proof of Lemma~\ref{mx:balls}. In talking about
individual bounds we keep the chosen representatives \(j\).

\begin{proposition}[A section on the entire polydisc]\ResultNode{A section on the entire polydisc}\label{mx:sectiondisc}
Let the norm of an admissible ideal \(I\) be constant on
this polydisc. Suppose its normalized blowup is regular with
strict crossings at the centre of the lifted \(P\).
All evaluations in this polydisc lift with that same centre.
There is a map to \(D_b\) from the completed local ring along
the boundary at that centre extending the lower expansion,
with the given specialization at zero. For each upper branch
parameter \(x'\) its image is a scalar of norm \(|x'|_P\)
times a unit. For common radius \(R\) this gives
\[
      B_{\rm lower}(P,R\rho)\subseteq B_{\rm upper}(P,\rho)
                                 \qquad(0<\rho\le1)
\]
under lifting evaluations.
\end{proposition}
\begin{proof}
Work on an affine chart \(B\) containing the lower centre,
with \(I=(f_0,\ldots,f_k)\), choosing \(f_0\) of maximal
norm \(d>0\) at \(P\). The expansion gives \(B\to D_b\).
By Lemma~\ref{mx:division}, \(f_0\) maps to \([a]\) times
a unit for \(|a|=d\). Every \(f_i\) maps to a multiple of
\([a]\), and the division is unique. In particular the whole
polydisc goes to the ordinary chart with denominator \(f_0\).

Here is a direct way to include the normalization. Its
coordinate ring \(C\) lies in \(B[1/f_0]\), by normality
of \(B\). Each \(v\in C\) thus has form \(f/f_0^m\)
with \(f\in B\). Since \(v\) is integral over the ordinary
ratio chart, at every point of the polydisc
\(|f|\le d^m\). All these evaluations are defined in
\(B[1/f_0]\) after taking fraction fields of the untilts.
By Lemma~\ref{mx:division}, the image of \(f\) in \(D_b\)
is divisible by \([a]^m\). Thus the homomorphism to
\(D_b[1/[a]]\) already maps \(C\) into \(D_b\).
This argument requires no assumption of normality of \(D_b\).
It also recovers exactly the values at every lifted
support by the same fractions.

A series with central value of norm one is a unit and an
element of smaller central norm has norm less than one
throughout the open polydisc by Corollary~\ref{mx:schwarz}.
Thus the centre remains fixed, and localization at it is
allowed. The boundary maps to a Teichm\"uller scalar of
norm \(|\pi|_P\) times a unit. Completeness gives the
extension to the boundary completion. Factor the boundary
in upper branch parameters. By multiplicativity of the
supremum, the product of their suprema with multiplicities
is the same as the product of their central norms. Each
supremum dominates its central norm, so equality holds for
every branch. The last part of Lemma~\ref{mx:division}
gives the required scalar times unit.

When the rescaling is common, an evaluation of radius
\(<R\rho\) is obtained with \(d(y)<\rho\). Any element
of the upper local ring now differs from its central
representative in the new untilt by at most \(d(y)\), by
taking a series representative in \(D_b\). Its constant
changes by at most \(|\pi|_P R d(y)\) if one changes the
chosen representative of its central value. For a branch
factor out its scalar first, obtaining the relative bound.
These are precisely \((*)\) upstairs, proving the inclusion.
\end{proof}

The same proof gives the determinant estimate in the presence
of a compatible map between free charts. More precisely,
suppose a map \(\Phi:S\to S'\) lifts the chart morphism,
takes \(E\) to a unit times \(E'\), and takes log variables
to monomials times units. Choose a central lift \(j'\) and
use \(j=j'\Phi\) downstairs. Its log values need only be
Teichm\"uller scalars times units, as is clear in the
proofs of Lemmas~\ref{mx:division} and \ref{mx:balls}. Put
\(d_i=x_i\) on log entries and \(1\) otherwise. In the
upper relative expansion write
\[
       J'_0(\Phi x_i)=j(x_i)+j(d_i)A_i(U),\qquad A_i(0)=0 .
\]
These series are integral by the monomial factorizations.
Let \(\Delta\) be their linear determinant, assuming the
charts of equal length. Then
\[
                         |\Delta|_{\xi_P}\ \ge\ \prod_i R_i .
\]
Indeed the section just constructed defines a map \(S'\to D_b\).
In any series representatives of its coordinate images,
arrange the exact prescribed Witt constants by subtracting
multiples of \(G_b\). In log entries divide out \(j'(x'_l)\)
first, possible by Proposition~\ref{mx:sectiondisc} and
the scalar-times-unit condition. This gives upper increments
\(U_l(Y)\) in the variable ideal. Upper Taylor substitution
agrees with the section modulo the square of that ideal in
\(D_b\), by the coordinate lifting uniqueness after reduction
also modulo arbitrarily high powers of the Teichm\"uller
boundary scalar. These reductions separate by the cancellation
argument of Lemma~\ref{mx:division}, which works also after
truncating the variables. Thus
\(A_i(U(Y))=[b_i]Y_i\) to first order modulo \(G_b\),
cancelling \(j(d_i)\) by that same regularity.
Their difference has zero constant term, so the linear
coefficients agree modulo \(G_b(0)\). Take determinants,
using integrality of the linear substitution matrix.

\begin{example}[Sharp representatives need a field hypothesis]\ResultNode{Sharp representatives need a field hypothesis}
\label{mx:split}
For the splitting and partner arguments of
\cite[Propositions 4.4 and 4.6]{M}, perfection, completeness,
all real values and infinite residue field alone would
not suffice. In the Hahn field with coefficient field
\(\mathbb F_2(s)^{\mathrm{perf}}\) and exponents \(\mathbb R\)
use the equation \(2-[t]\). If \(1+4[s]\) had a square
root in this untilt, it would be of form \(1+z\) with
\(|z|<1\) by reduction. The equation \(z^2+2z=4[s]\)
forces \(|z|=|2|\), and reducing \(z/2\) gives a solution
of \(Y^2+Y=s\). A separable root in the perfect closure
would belong to \(\mathbb F_2(s)\), impossible since the
right side has a simple pole at infinity. Every sharp
image is a square by perfection. Thus even an ordinary
coordinate equal to \(1+4[s]\) can lack a sharp representative.
\end{example}

\subsection{An ideal for the closed supremum without an auxiliary model}

A useful feature of the first assertion on windows in
\cite[\S9]{M} is that in the absence of extra moves it can
be proved directly. We apply the digit reduction and split
polynomial of \cite[Theorem 4.5 and Proposition 4.6]{M}
to truncated series with independent displacement variables.
No choice of a model approximating the chart in characteristic
\(p\) is needed for this assertion.

\begin{theorem}[The closed supremum ideal]\ResultNode{The closed supremum ideal}\label{mx:sup}
Let \(V\) be a faithful regular quasi-projective scheme over
\(\Lambda\) with strict crossings boundary \(\pi\) containing
the base parameters. Suppose locally \(\pi=(T^r)\) for
\(r>0\). At every represented point \(P\) with boundary norm
strictly between zero and one, put \(\tau=|\pi|_P^{1/r}\).
For a coherent admissible ideal \(I\), set
\[
                      S_I(P)=\sup_{Q\in\bar B(P,\tau)} |I|_Q .
\]
There are one positive integer \(D\) and an integrally closed
admissible ideal \(J\) with \(|J|_P=S_I(P)^D\) at every
such \(P\). Its norm is constant on these closed balls.
If \(I,\pi\) are invariant for a split torus action over
\(\Lambda\), \(J\) can be taken invariant.
\end{theorem}
\begin{proof}
Choose \(M\ge1\) with \(\pi^M\subset I\). On an affine
chart of Lemma~\ref{mx:adic} write \(\mu=s^r\) where
\(s\) is a monomial. This is possible since the exponents
of \(\pi\) are divisible by \(r\). Write \(b=|\mu|_P\).
The supremum is at least \(b^M\), which allows truncation.

Let \(R=S/p\) and \(\mathcal R=(R[Z_1,\ldots,Z_n])^{\rm perf}\),
the union obtained by adjoining all \(p\)-power roots. Let
\(j_*:S\to W(\mathcal R)\) be the lift of the reduction
map with Teichm\"uller coordinate values, by the formula
following Lemma~\ref{mx:scalar}. Perform the Taylor expansion
first in \(S\) itself with constant identity, additive and
multiplicative coordinates as before. Apply \(j_*\) to its
coefficients and substitute \([sZ_i]\) in the increment
variables, retaining terms of degree \(<rM\). For a lift
of a generator of \(I\) denote the resulting element by
\(z_0\). For \(E\) use the expression
\[
 p-[\mu]H,\qquad
 H=\text{truncated expansion of }
             g\prod_{\mathrm{log}\ i}(1+U_i)^{\alpha_i},
 \qquad \mu=x^\alpha ,
\]
with the same substitutions. Here the product multiplies
the expansion of \(g\) in the formal increments \(U_i\).

Choose a central Teichm\"uller lift at \(P\). Reduction modulo
\(p\) gives \(\sigma:R\to O^\flat\). For every specialization
by \(\sigma\) and arbitrary \(Z_i\in O^\flat\), the central
lift on coefficients is the specialization of \(j_*\)
by uniqueness. Every point of the closed ball occurs by
Lemma~\ref{mx:balls}, since the increments range over all
\(y_i=\sigma(s)Z_i\). In the actual varying quotient the
errors of both truncations have norm at most \(b^M\).
In particular replacing each occurrence of \(p\) as a
factor by \([\mu]H\) costs at most \(b^M\) on integral
elements.

Write \(z_i=[a_i]+p w_i\) in \(W(\mathcal R)\) and form
\(z_{i+1}=[a_i]+[\mu]H w_i\). After any specialization
let \(N(z)\) be the supremum of the norms of all its
Teichm\"uller digits. Divisibility by a Teichm\"uller scalar
is tested on the digits, so \(N\) is submultiplicative and
ultrametric, and \(N(w_i)\le N(z_i)\).
Then \(N(z_i)\le\max(|a_i|,b^i)\). To check induction,
if \(|a_i|>bN(z_i)\) the next first digit has the same
norm and bounds all digits. Otherwise \(N(z_i)\le b^i\)
and \(N(z_{i+1})\le b^{i+1}\). In the actual quotient
\(|p|\le b\), so the error between \(z_M\) and \([a_M]\)
is at most \(b\max(|a_M|,b^M)\). The resulting norm after
taking the maximum with \(b^M\) is therefore the norm of
\(a_M\) with the same cutoff.

Choose a common \(p\)-power \(q\) so that every \(a_M^q\)
in this finite list belongs to \(R[Z]\). The supremum
of a polynomial on the closed unit polydisc over \(O^\flat\)
is the maximum of its coefficient norms by reduction to
the infinite residue field. We have thus produced finitely
many \(c_\lambda\in R\) with
\[
 S_I(P)^q=\max\bigl(b^{Mq},\ \max_\lambda|\sigma(c_\lambda)|\bigr)
\]
for \emph{every} such central lift. The list and the exponent
precede the point.

We give the descent through these lifts, since forgetting
the quantifier would yield only a bound on a root of an
auxiliary equation. For \(c=c_\lambda\) put \(m=Mq\),
\(Q=p^m\). Write \(c=\sum_{0\le d_i<Q}\bar v_d^Q x^d\)
by iterating the coordinate basis decomposition, and lift
the coefficients to \(v_d\in S\). Form the characteristic
polynomial of multiplication by
\[
              \left(\sum_d v_d X^d\right)^Q
           \quad\text{in}\quad S[X_i]/(X_i^Q-x_i)_i .
\]
After evaluation at \(P\) its roots are the values on every
tuple of coordinate roots. Indeed over the algebraically
closed fraction field the finite algebra splits into local
Artin factors, and in each factor multiplication has the
single residual eigenvalue. This includes repeated roots
and zero coordinates. The tuples are integral. For a fixed
tuple choose Teichm\"uller representatives \([w_i]\) of its
entries. Prescribing \([w_i^Q]\) as central coordinates
gives another lift of \(P\) by Lemma~\ref{mx:represent}.
Using that lift, the sum before raising to \(Q\) has
first digit \(h\) satisfying \(h^Q=\sigma(c)\).
Its \(Q\)-th power differs from \([h^Q]\) by a multiple
of \(p^{m+1}\), since taking \(p\)-th powers improves a
congruence modulo \(p^l\) to one modulo \(p^{l+1}\) for
\(l\ge1\). Thus the root norm equals \(|\sigma(c)|\)
after the cutoff \(b^m\). Conversely every central lift
occurs by taking \(w_i=\sigma(x_i)^{1/Q}\).
This proves equality after taking the maximum over all
roots and all \(c_\lambda\).

For a monic polynomial the largest root norm is
\(\max_{j>0}|a_j|^{1/j}\) for coefficients indexed by
codegree, by elementary symmetric functions in one direction
and strict dominance of the leading term in the other.
Choose a common multiple \(e\) of all the positive codegrees.
The sections \(a_j^{e/j}\), mapped to the boundary completion
and approximated in the affine ring modulo \(\mu^{me}\),
together with \(\mu^{me}\), generate an ideal with norm
\(S_I^{qe}\). The splitting used above is supplied by the
algebraic closedness in Lemma~\ref{mx:represent}.

Take common powers over a finite cover, then integral
closures. To see they glue, on an affine overlap membership
of \(f\) in the integral closure of a nonzero admissible
ideal \(A\) is equivalent to \(|f|\le|A|\) on every
represented boundary evaluation. Necessity follows from
a monic integral equation with the graded coefficients.
Conversely the affine ring is a Noetherian domain. Any discrete
valuation detecting failure by \cite[Proposition 6.8.4]{frHS}
has positive order on \(A\), hence on the boundary ideal since
\(A\) is admissible. Thus Lemma~\ref{mx:represent} realizes it
after rescaling. Off the boundary use the
unit ideal. Constancy of the resulting norm on a closed
ball follows from the ultrametric inequality and constancy
of the radius.

Finally compare the action and projection on the product
with the torus. At a represented point choose Teichm\"uller
representatives of its torus units. Acting by the same
representatives in every varying quotient sends the closed
ball onto the closed ball at the translate. Indeed the
action pulls regular functions back to regular functions
near the pair of centres, and a branch equation to the
corresponding branch equation times a unit since the torus
fixes each component. The bounds \((*)\) persist under
polynomials, unit denominators and these products. Inverse
translation gives surjectivity. Invariance of \(I\) thus
gives equal norms of the two pullbacks of \(J\). Both
are integrally closed, since extension by Laurent variables
preserves integral closure of ideals by normalization of
the graded Rees algebra, and action differs from projection
by an automorphism of the product. The same valuation
test gives equality of the two ideals.
\end{proof}

\begin{corollary}[A single remaining modification problem for the radius step]\ResultNode{A single remaining modification problem for the radius step}
\label{mx:last}
In Problem~\ref{mx:window} it suffices at each stage to
show that the invariant ideal \(J\) of
Theorem~\ref{mx:sup}, formed with \(I=f+\pi^{2M'}\),
can be made invertible by a homogeneous admissible normalized
blowup with strict crossings, whose defining ideal has
constant norm on every open ball of radius \(|T|\).
\end{corollary}
\begin{proof}
Represent any prescribed lift by Lemma~\ref{mx:represent}
and restrict to the preceding level. Proposition~\ref{mx:linear}
and Corollary~\ref{mx:schwarz} give growth at least
\(|\pi|^{M'}\) there. Lemma~\ref{mx:specified} preserves
it at this particular radius lift. At every stage the
supremum ideal is admissible, so its principal generator
after modification divides a boundary power.
Proposition~\ref{mx:sectiondisc} gives the ball inclusions,
and Lemma~\ref{mx:balls} gives the remaining estimates.
These are all the hypotheses of Lemma~\ref{mx:quant}.
The case \(M'=0\) needs no modification.
\end{proof}

\clearpage
\section{From a resolved model in characteristic \texorpdfstring{\(p\)}{p} to a~mixed~model}
\label{mx:partner}
The methods are comparison of homogeneous Rees primes, the
rescaled section, and uniqueness over a completed local
domain. We address Corollary~\ref{mx:last} in the direction
required there. The resolved input will be in characteristic
\(p\), so the fraction field of the opposite completion will
have characteristic zero. We give the comparison in both
directions of \cite[Theorem B]{M}. It avoids a Newton
existence assertion by using the entire polydisc section.

\subsection{Why the radius condition matters}
The relevant stability is constancy of the norm of the
\emph{defining ideal} on open balls of radius \(\tau\).
Constancy of the norm of a principalized ideal does not
ensure the ball inclusion in Proposition~\ref{mx:sectiondisc}.
For example, on the regular scheme
\[
        \operatorname{Spec}\mathbb Z_p[T,u^{\pm1},x]/(p-uT^r)
\]
take the boundary \((T^r)\) and the unit target ideal.
Blow up \((x,T)\), then \((x/T,T)\) on the \(T\)-chart
of the first blowup, extending the second centre by the
unit ideal on the other chart. Both steps have regular
source and strict crossings, by the parameter description
of the centres. Near \(x=0\) the last chart has coordinate
\(x/T^2\). Take \(u=1\) and a valued point supported on
\(x=0\), with \(|T|=\tau<1\). Vary \(x\) by an element of
norm strictly between \(\tau^2\) and \(\tau\), keeping the
other data fixed in the same quotient. Such points lie in
the lower open \(\tau\)-ball and have different centres above.
They miss the \(x/T^2\)-chart. Thus even for this target
one cannot use an arbitrary resolving blowup in the proof.

\subsection{Paired rings and the order of their centres}

Take normal integral affine schemes with rings \(A\) over
\(\Lambda\) and \(A^\flat\) over \(k\), both of finite type,
regular with strict crossings, and with the mixed structure
faithful. Assume we are given a ring \(S\) as in the free
case of Lemma~\ref{mx:adic}, with coordinates \(x_i\), and
isomorphisms
\[
 \widehat A_{(\mu)}=S/(E),\qquad
 \widehat{A^\flat}_{(\mu)}=S/p,\qquad
 E=p-\mu g,\qquad \mu=x^\alpha .
\]
The monomial represents the boundary on both sides. Its
positive-exponent coordinates come from the respective
affine rings and give the branches where they vanish. We
allow some of these coordinates to be units. The common
boundary quotient is \(S/(p,\mu)\), and \(\mu\) contains
the base parameters in the sense of ideals on the mixed
side.

A point \(\sigma\) on the characteristic-\(p\) side is
represented by \(S/p\to O^\flat\) with
\(0<b=|\sigma(\mu)|<1\). Such representatives exist at
every valued support by Poonen \cite[Corollary 5]{frP}.
For a represented mixed point \(P\) with \(|\mu|_P=b\)
say the pair corresponds when the evaluations give the same
map on the common boundary quotient modulo elements of norm
\(\le b\), and
\[
           |x_i(P)-[\sigma(x_i)]|_{\xi_P}
                \le b|\sigma(x_i)|\qquad (\alpha_i>0).
\]
The two residue targets here identify by reduction to the
first Witt digit. Indeed \(|p|_{\xi_P}\le b\), so modulo
any Teichm\"uller scalar of norm \(b\) and \(\xi_P\) the
prime is zero and the first digit of \(\xi_P\) also vanishes.
Each mixed point has a partner by Lemma~\ref{mx:represent}.
Conversely lift \(\sigma\) into \(W\) using Teichm\"uller
coordinates and take the quotient by the evaluated \(E\).
Call this the canonical partner \(P_\sigma\). Its equation
is distinguished as in Lemma~\ref{mx:balls}.

We record the comparison of nearby points. Use on the
characteristic-\(p\) side the same absolute and relative
bounds as \((*)\) with values directly in \(O^\flat\).
If \(P,\sigma\) correspond then \(P\) and \(P_\sigma\)
are within \(b\) in \((*)\). Indeed on general elements of
\(S\) the difference in the quotient of \(P\) is at most
\(b\) by the common reduction, and on branches one has
the stronger stated inequalities. Applying these to
\(E=p-\mu g\) gives the bound \(b^2\) on the equation of
\(P_\sigma\) there. More generally for two such pairs at
the same boundary norm with the same branch norms, a distance
bound \(\delta\) in \([b,1)\) on either side is equivalent to
the same bound on the other. For absolute congruences this
is just equality of first digits up to \(\delta\).
For a branch divide by a Teichm\"uller scalar of its common
norm before comparing in the two quotients. One can use
the corresponding tilt representatives throughout, since
the relative errors are at most \(b\). In passing back to
the mixed side the equation bound follows again by applying
these estimates to \(E\) with the canonical lifts. This
also works with distinct slot bounds at least \(b\) on
the coordinates when checking displacements from a fixed
canonical lift. Congruences for all elements extend from an
affine ring to its completion by approximation, and to the
local ring at the centre by unit denominators.

Take admissible ideals \(I,I^\flat\) with equal norms at
all corresponding points. Equality up to two fixed positive
powers suffices, by replacing the ideals with those powers.
Assume on each side that the norm is constant on the open
balls of radius \(\tau=b^{1/r}\), \(r>1\).
We use the following consequence of the supremum construction
independently of regularity of either normalized blowup.

\begin{lemma}[Ordering centres]\ResultNode{Ordering centres}\label{mx:centres}
For any two corresponding pairs the first mixed centre on the
normalized blowup of \(I\) specializes to the second if and
only if the same holds on the normalized blowup of \(I^\flat\).
Every boundary centre occurs. Thus correspondence induces a
bijection of the two sets of boundary points preserving and
reflecting specialization.
\end{lemma}
\begin{proof}
The normalized Rees prime of a centre is given in degree
\(j\) by the tests
\[
             |h|<|I|^j,\qquad h\in\overline{I^j}.
\]
Indeed divide by the \(j\)-th power of a generating element
attaining the norm. The normalized graded piece is the
integral closure of the power by taking homogeneous equations.
The same applies on the other side. A constant norm on an
open radius-\(\tau\) ball gives constant centre there even
when its blowup is singular. The proof of
Proposition~\ref{mx:sectiondisc} through localization at the
centre used no regularity of the blowup. In characteristic
\(p\) use directly the same proof with \(G=p\).
In particular one may test mixed centres at canonical partners.

Take \(M\) with both ideals containing the \(M\)-th boundary
power. For a mixed test \(h\), lift to \(S\) and carry out
the digit recursion of Theorem~\ref{mx:sup} with no increments
and precision \(m=Mj+1\). One obtains \(c\in S/p\) and
a \(p\)-power \(q\) such that
\[
       \max(|h|_{P_\sigma},b^m)^q
                    =\max(|\sigma(c)|,b^{mq}).
\]
Approximate \(c\) modulo \(\mu^{mq}\) on the affine
characteristic-\(p\) chart. The cutoff lies strictly below
\(|I^\flat|^{jq}\), so the weak inequality everywhere gives
membership in \(\overline{(I^\flat)^{jq}}\) by the valuation
test of Theorem~\ref{mx:sup}, and the strict inequality
is exactly the original centre test at the canonical partner.
Conversely apply the splitting polynomial of that theorem to
an element of \(\overline{(I^\flat)^j}\) at the same precision.
Every tuple of roots gives a partner of the fixed mixed
point. All these partners have the same centre by the
radius bound, as does any specified partner. Thus every
root satisfies the weak bound \(|I|^j\), and strictness of
the tested inequality is equivalent to strictness for all
roots. Equivalently for each codegree \(l>0\) the coefficient
satisfies the bound \(|I|^{jl}\), with all strict precisely
in that case. Approximate those coefficients modulo
\(\mu^{ml}\) on the mixed affine chart. They belong to the
respective integral closures by the same test. This gives
a finite conjunction of mixed centre tests for each test
in characteristic \(p\). Hence the two inclusions of primes
are equivalent. Every boundary point occurs by a dominating
discrete valuation as in Theorem~\ref{mx:regularreduction},
followed by representation and choice of partner.
The order bijection is a homeomorphism since every closed
subset of either Noetherian boundary is a finite union
of closures of points.
\end{proof}

\subsection{Uniqueness in the opposite quotient}

The radius needed in this comparison can be made strictly
larger than the boundary norm by an arbitrarily small amount.
Indeed in Lemma~\ref{mx:centres} one may replace \(\tau\) by
radii \(R_i\) satisfying \(b<R_i\le1\), depending on the point.
It suffices that at each point some such open polydisc has
constant ideal norm on \emph{one} of the two sides. Take the
minimum of its radii for a common radius there. By the preceding
comparison this gives the same constancy at every partner.
This also permits the replacement by a canonical partner
in the proof of that lemma. We give the strict-radius argument
since retaining only the determinant bound would make the
dimension of the auxiliary scheme a serious restriction.

Write \(s\) for the side having a regular strict crossings
centre after normalized blowup, and \(o\) for the opposite
side. Thus on the lower chart \(E_s,E_o\) are \(E,p\)
in some order. The case used for Corollary~\ref{mx:last}
has \(E_s=p\).
Choose an upper affine neighbourhood \(H_s\) of the
resolved centre in the normalized chart with denominator
\(f_s\). Use the same notation for its ring. Choose the
chart of Lemma~\ref{mx:adic} on it, with lifted ring \(S'\),
boundary \(\mu'\), equation \(E'_s\) and coordinates \(x'_i\).
On the side of characteristic \(p\) take the cofactor zero.
The two coordinate lengths agree. In fact the number on a
faithful mixed scheme of generic relative transcendence degree
\(N\) is \(1+d+N+\log_p[k:k^p]\), as computed before
Proposition~\ref{mx:clear}. On a variety it is the absolute
\(p\)-degree of the function field, by the same dimension
formula. These counts agree already below by the common
reduction modulo \(\mu\), since quotienting by a regular
nonunit lowers local dimension by one. They remain unchanged
under the two modifications.

Factor each lower branch equation and \(f_s\) into upper
branch monomials times units. They divide powers of the
boundary, so this is possible after shrinking by factoriality.
Lift the coordinate map to \(\Phi:S\to S'\) with precisely
these factorizations on branch coordinates, using arbitrary
unit lifts and the coordinate formula modulo \((p,\mu')\).
Uniqueness on the completed quotient shows it induces the
prescribed map. Then \(\Phi(\mu)=v\mu'\) with \(v\) a unit,
and \(\Phi(E_s)\) is a unit multiple of \(E'_s\).
For the second assertion when \(E_s\ne p\), the multiplier
is one modulo \(\mu'\) since \(p\) is regular modulo \(\mu'\)
by the graded description in Lemma~\ref{mx:adic}.
Take \(E'_o=p\) if \(E_o=p\), otherwise
\(E'_o=p-v\mu'\Phi(g)\). We call \(D_o=S'/E'_o\) the
opposite ring. It has the same boundary quotient as \(H_s\).
It is regular with the indicated branch parameters there.
Indeed \(S'/p\) is regular with those parameters. In the
mixed construction this follows at boundary primes by reducing
\(S'\) first by \(E'_s\), a regular element by its initial
form \(P-\bar g'T\). The local ring of \(S'\) is therefore
regular with \(E'_s\) and the vanishing branches among its
parameters. Replacing \(E'_s\) by \(p\), or by the opposite
equation, changes its linear class by a combination of
branch classes, which preserves independence. In these
arguments the local dimensions and parameters on the
boundary completion agree with the original ones by further
completion at the point. The same argument with the roles
reversed starts from \(E'_s=p\).

\begin{lemma}[One possible evaluation]\ResultNode{One possible evaluation}\label{mx:unique}
Suppose two evaluations \(D_o\to V_\xi\) agree on
\(\Phi S\), have boundary norm strictly between zero and
one and are centred in the indicated chart. Then they agree
on \(D_o\).
\end{lemma}
\begin{proof}
Lift the evaluations to \(j_1,j_2:S'\to W\) with
Teichm\"uller coordinates, as in Lemma~\ref{mx:represent}.
Write \(U=V_\xi\), \(U_*=W/(j_1(E'_s))\), and let \(b\)
be the common norm of \(\mu'\), equal to that of \(\Phi\mu\).
Both quotients have \(|p|\le b\). All coordinate values
of branches on either lift, including images of old ones,
are Teichm\"uller factors times units. On side \(s\)
take the expansion at \(j'=j_2\) and its projection
\(j=j'\Phi\). Use a common radius \(R>b\) of constancy
for the lower ideal and a scalar \(|d|=R\).

\emph{The identity before evaluation.}
Write \(A_i(T)\) for the normalized upper increments of
the old coordinates as after Proposition~\ref{mx:sectiondisc}.
For clarity, \(T\) in this proof denotes a tuple of formal
increments. In the lower expansion rescale by \([d]Y\) and
denote the expanded equation on side \(s\) by
\(G=p-[c]H(Y)\) with \(|c|=b\), including \(H=0\).
The section of Proposition~\ref{mx:sectiondisc} gives
\(\Theta\in(Y)W[[Y]]^n\) with
\[
                 A(\Theta(Y))=[d]Y+G(Y)C(Y),
                    \qquad C(0)=0 .
\]
Indeed the substitution proof there works modulo every
\((Y)^N\) in place of \((Y)^2\). At fixed \(N\) remove
the scalar cutoff by separation. Multiplication by \(G\)
is injective modulo every \((Y)^N\), by the first nonzero
homogeneous term and \(G(0)\ne0\). Thus the quotients by
\(G\) obtained at all orders are compatible and give the
displayed identity with zero constant term in \(C\).

In \(U\), use a subscript \(U\) on series and scalars for
their images. The coefficients of \(G_U\) have norm at
most \(b\). Thus the formal map
\[
            Y+[d]_U^{-1}G_U(Y)C_U(Y)
\]
has an integral inverse \(\Psi\) with zero constant term.
For example, subtract the second term evaluated at the
current approximation from the prescribed input. This
iteration contracts in the complete coefficient supremum
norm by the factor \(b/R<1\), by the product difference
formula, since all tuples have zero constant terms. Put
\(L=\Theta_U\circ\Psi\). We have
\[
       A_U(L(Y))=[d]_U Y,\qquad
       L([d]_U^{-1}A_U(T))=T
\]
as formal identities over the fraction field. The second
follows by invertibility of the linear part of the first,
the matrices being square. In particular the linear part
of \(A_U\) is invertible. We shall justify evaluation of
the second identity separately.

\emph{Using the actual lifts.}
In \(U_*\) the normalized differences of \(j_1\Phi\)
from \(j_2\Phi\) have norms at most \(b\). Indeed all
differences vanish in \(U\), so their first digits are
bounded by \(b\). For log coordinates cancel a common
Teichm\"uller factor before making this comparison. There
is such a factor since the log norms agree in \(U\).
Choose \(y_i\in O^\flat\) so that in \(U_*\) the normalized
differences are \([d y_i]\). Then \(\|y\|\le b/R<1\).
The evaluation of the lower expansion there with \(Y_i=[y_i]\)
equals \(j_1\Phi\), by the coordinate uniqueness argument of
Lemma~\ref{mx:balls}. In particular the equation \(G\)
vanishes. The section evaluated there must therefore give
\(j_1\) in \(U_*\). In fact two lifts of this lower evaluation
on the resolved chart coincide on the denominator ratios,
since the denominator has positive norm. They coincide on
the normalization as it is contained in the localization
by that denominator, then on all the further localizations
and on the boundary completion by continuity.

Consequently all upper functions differ by at most \(b/R\)
in \(U_*\), with the same bound relatively on branches.
The actual normalized coordinate difference tuple \(t_*\)
is \(\Theta_*([y])\). In particular the branch norms of
the two lifts coincide. Cancel common Teichm\"uller factors
again to read the normalized difference tuple \(t\) in \(U\).
As \(b\le b/R\), the absolute and relative bounds pass to
\(U\). Moreover
\[
                     \|t-\Theta_U([y])\|\le b .
\]
Indeed truncate before degree \(N\) with \((b/R)^N\le b\).
The finite difference is a single Witt expression whose
norm is \(\le b\) in \(U_*\), hence also in \(U\), and both
tails have that bound. By uniform nearness the upper map
in \(U\) is the expansion at \(t\) by coordinate uniqueness,
so \(A_U(t)=0\).

It remains to exclude cancellation at a zero outside the
domain of convergence of the formal composite. In the
restricted series ring in one variable \(Z\) over \(U\),
whose coefficients tend to zero, use the Gauss norm and put
\[
       T(Z)=\Theta_U([y]Z)+(t-\Theta_U([y]))Z .
\]
The norm is at most \(b/R<1\), so the series \(A_U\)
converges on this tuple. The full identity gives
\(\|A_U(\Theta_U([y]Z))\|\le b\), since
\(R\|y\|\le b\). Integral series are nonexpanding on
tuples of norm less than one, so
\(\|[d]_U^{-1}A_U(T(Z))\|\le b/R<1\).
The second formal identity thus holds in the restricted
ring by convergence and the zero constant terms.
Evaluate at \(Z=1\). This gives \(t=L(0)=0\), proving
equality by uniform nearness and coordinate uniqueness.
\end{proof}

\begin{remark}[Information retained by the linear calculation]\ResultNode{Information retained by the linear calculation}
\label{mx:spectrum}
For any rectangular submatrix of the Witt linear matrix,
its elementary divisor norms, truncated from below at \(b\),
are the same in all quotients with \(|p|\le b\). To see
this, pivot on an entry of largest norm, clearing its row
and column by integral operations, and iterate. In decreasing
order the \(i\)-th diagonal norm is
\[
        \sup_{\dim L=i}\ \inf_{0\ne x\in L}
                    \|Dx\|/\|x\|
\]
for the matrix \(D\) over the fraction field. Indeed the
integral operations with integral inverses are isometries.
The first \(i\) coordinates give one bound in diagonal form,
and every \(i\)-space meets the kernel of projection to
the first \(i-1\) coordinates, giving the other. Perturbation
by a matrix of norm at most \(b\) therefore preserves the
truncated numbers. Diagonalize first in \(O^\flat\) and
lift the two transformations and the diagonal by
Teichm\"uller representatives. Their reductions give
invertible transformations in every quotient, with discrepancy
from the diagonal bounded by \(b\).

For any selection of rows, with respective radii in decreasing
order \(R_1,\ldots,R_h\), the section identity before
Proposition~\ref{mx:sectiondisc}'s determinant conclusion
provides an integral matrix multiplying these rows to the
diagonal of the corresponding scalars. Thus the \(i\)-th
elementary divisor norm is at least \(R_i\) in that
quotient, by applying the displayed formula to the image
of the first \(i\) coordinates under this multiplier.
If all \(R_i>b\) the product is consequently the same in
every quotient, even if \(\prod_i R_i\le b\). This product
of the elementary divisor norms is the largest norm of
an \(h\)-rowed minor, by diagonalization.
\end{remark}

\subsection{Comparison of the completed local rings}

\begin{theorem}[Transfer at every strict radius]\ResultNode{Transfer at every strict radius}\label{mx:transfer}
Under the paired chart hypotheses and the one-sided
constancy condition above, strict crossings at a boundary
centre of the normalized blowup on side \(s\) imply strict
crossings at its corresponding centre on side \(o\).
The branch parameters can be matched so that their norms
agree at every corresponding pair centred at generizations
of these points. For any further pair of admissible ideals
with norms agreeing up to fixed powers, principality at
these centres is equivalent. A second pair of represented
evaluations lies in the open unit ball about the first
on one blowup exactly when it does on the other.
\end{theorem}
\begin{proof}
We first make a local map to the opposite ring. Let \(z\)
be the resolved centre on the common boundary of \(H_s,D_o\)
and write \(B=(D_o)_z\), a regular local domain. We will
use all discrete valuations of its fraction field dominating
\(B\). They are represented in our fixed auxiliary field
as in Lemma~\ref{mx:represent}, since \(D_o\) has cardinality
at most \(\max(|\Lambda|,\aleph_0)^{\aleph_0}\) by its
complete filtration and finite type boundary reduction.
The same bound works for maximal ideal completions appearing
below. Such valuations exist by \cite{Stacks}, \stacks{00PH},
and test membership in any positive-dimensional Noetherian normal
local domain. For \(f/g\) apply Swanson and Huneke
\cite[Proposition 6.8.4]{frHS} to \((g)\), integrally closed
by normality. Locality forces the valuations to dominate.

Write \(m\) for the monomial part of \(f_s\) in the resolved
chart. For each valuation just selected use a Teichm\"uller
lift of the evaluation on \(D_o\), and evaluate the other
equation using that same Witt lift. This gives a point on
the resolved chart with the same norms of branch parameters.
The two projections correspond, since \(\Phi\) sends all
old branches to monomials times units, and agrees on the
common boundary quotient. Thus the norms of the images of
the generators of \(I_o\) under \(A_o\to B\) have maximum
\(|m|\) at every such valuation. It follows that each image
is divisible in \(B\) by \(m\), and one of them, say that
of \(f_o\), is \(m\) times a unit, by attaining the maximum
at a single dominating valuation.

The ratios in the \(f_o\)-chart therefore map to \(B\).
Its normalization \(H_o\) lies in \(A_o[1/f_o]\), and is
integral over the ratios. Its map to the fraction field
of \(B\) thus takes values in \(B\). No assertion of
injectivity on \(A_o\) was needed. By finite presentation
we may realize this map on a neighbourhood of \(z\) in
\(D_o\), by clearing the finitely many denominators and
relations. On the boundary this gives a finite type map
since \(H_s/(\mu')\) is finite type over the image of \(A_s\),
which agrees modulo the boundary with the image of \(A_o\).
At any boundary prime of this neighbourhood, use a dominating
valuation and its partner as above. Their centres on the
two blowups are the contractions through \(H_o\) and \(H_s\),
respectively, by uniqueness of centres. Hence this boundary
map induces the order correspondence of Lemma~\ref{mx:centres}
where defined. It is injective on primes since \(H_s\)
surjects onto the common boundary before localization.
The local boundary spectra correspond bijectively, as every
generization of the given resolved centre on the boundary
is retained in this neighbourhood.

Let \(R_o\) be the indicated local ring of \(H_o\).
The local map \(R_o\to B\) induces a finite injection
\[
                       C_o=\widehat R_o\longrightarrow
                       C'=\widehat B
\]
for maximal ideal completions. Indeed the fibres on the
boundary are zero-dimensional of finite type over fields,
with finite residue extensions. The closed fibre is Artinian,
so the maximal ideal of \(R_o\) generates a primary ideal
for the maximal ideal of \(B\). Lift a finite vector space
basis of that fibre. Successive approximation for the
extended ideal generates \(C'\) over \(C_o\) by these lifts.
The dimensions coincide since the local boundary spectra
have identical order and quotient by the respective regular
boundary elements drops dimension by one. Completion preserves
these dimensions. As \(C_o\) is a normal domain by excellence
(\cite{Stacks}, \stacks{0C23}), a nonzero kernel would
decrease dimension. This proves injectivity.

The fraction field extension is separable. For \(o\) mixed,
faithfulness gives characteristic zero. For \(o\) of
characteristic \(p\), the upper coordinates give a \(p\)-basis
of \(\operatorname{Frac}(C')\). The decomposition in the
\(p\)-box persists under localization by clearing denominators
by \(p\)-th powers, and under completion since Frobenius powers
of the maximal ideal give a cofinal filtration. The ordinary
differential matrix of \(\Phi x_i\) has nonzero determinant.
Indeed its determinant times the product of the upper
log parameters is the log determinant times the product of
the images of the lower log parameters, by the chain rule.
Test this identity at a dominating valuation of \(B\).
The log matrix there is the linear matrix of the series
\(A\) in Lemma~\ref{mx:unique}, invertible over the field
by that calculation. The log factors have nonzero value.
Modulo the \(ph\)-th power of the lower boundary generator,
the \(\Phi x_i\) are images of elements of \(A_o\), by
approximation below. Their differentials agree to that
same precision since the differential of a \(p\)-th power
is zero. For large \(h\) these approximations hence have
nonzero differential determinant by separation. Thus the
absolute differentials of the larger field are spanned by
those from the smaller field, proving separability.

Embed \(\operatorname{Frac}(C_o)\) into an algebraically
closed untilt field by a dominating discrete valuation and
representation. Every embedding of the larger field over it
is centred on \(C'\), by integrality and locality. Its
restriction to \(D_o\) is uniquely determined by
Lemma~\ref{mx:unique}. Indeed agreement on \(A_o\) gives
agreement on \(\Phi S\) by taking limits modulo boundary
powers. Equality on \(D_o\) gives equality on \(B\), then
on \(C'\) by continuity, since the finitely many maximal
ideal generators all have norm less than one. Separability
therefore forces degree one (\cite{Stacks}, \stacks{09HJ}).
Normality gives \(C_o=C'\) by \stacks{0AB1}.

Now \(R_o\) is regular. A prime factor of the boundary in
\(R_o\) stays radical in the completion by excellence of
its quotient. The primes above the boundary in codimension
one in \(C'\) are exactly the distinct coordinate primes
through the centre. They contract to distinct primes of
\(R_o\) by the boundary injection, since they are already
distinct in \(B\). Thus each prime factor of the boundary
in \(R_o\) is associated in the completion to a single
coordinate. This proves strict crossings by the cotangent
space test and identifies the same principal ideals in
\(B\) by faithful flatness. For another matched pair of
ideals with powers having equal norms, principality on
side \(s\) gives a monomial generator for that power.
Apply the valuation argument with \(m\) again. Principality
in \(B\) then descends to \(R_o\) by the isomorphism of
completions, and cancellation of the power is valid in the
local domain. Interchanging sides gives the converse.

We finish by identifying actual values. For a corresponding
pair centred at generizations on these charts, take a lift
\(j'\) of the resolved evaluation. Its projected coordinates
in the opposite quotient differ from those of the prescribed
opposite evaluation by normalized errors of norm at most
\(b\), with absolute errors at most \(b\) on all functions.
These bounds follow by reducing the same Witt lift and
using the partner inequalities. Here \(\mu'\) has norm
\(b\) because \(\Phi(\mu)\) is a unit times \(\mu'\).
Use the full series inverse of Lemma~\ref{mx:unique} at this
lift in the prescribed opposite quotient \(U\).
For the vector \(c\) of normalized errors the substitution
\(T=L([d]_U^{-1}c)\) converges and has norm at most
\(b/R<1\). The resulting upper expansion has the prescribed
lower images since \(A_U(T)=c\), and coordinate uniqueness
applies on all lower functions by uniform nearness.
The expansion kills \(E'_o\) since it kills \(\Phi(E_o)\).
It therefore realizes the prescribed point on the opposite
chart by the same fraction argument. Its branch norms agree
with those before correction. Local units in \(B\) remain
units at the generizations. This proves the branch assertion.

For the unit ball use the following equivalent test at the
same centre. The two evaluations must agree on the local
ring after first-digit reduction modulo elements of norm
\(\le c_0\) for some \(c_0<1\) at least the two boundary
norms, and each branch must have a common leading term.
The latter means that the values in the two quotients differ
from a common \([a]\) by strictly less than \(|a|\).
This relation is multiplicative and transitive, since two
witnesses at an intermediate value have ratio of residue
one, a property independent of the quotient. For a unit
it is just equality of residues. The test is equivalent to
membership in a common open unit ball by the coordinate
description in Lemma~\ref{mx:balls}. Indeed choose a common
strict bound also for the finitely many normalized branch
errors. Applying the test to the lifted \(g\) in \(E=p-\mu g\)
and to the branch monomial gives the first inequality in
\((*)\), enlarging the bound within \((0,1)\) if necessary.
Both rings with the same completion have the same test.
One may increase \(c_0\) to include the two norms of a
finite list of upper maximal ideal generators. Every upper
element then agrees up to this cutoff with a lower residue
lift. Coordinate parameters differ only by units. Equivalently
one tests all elements in \(S'\), as inversion of denominators
of norm one preserves congruence. At this level the two
sides use the same Witt lift followed by corrections of
uniform absolute and normalized size less than one.
Thus the first-digit test and the leading terms agree.
The order correspondence ensures equality of the centres
on one side exactly when they coincide on the other.
This proves the last assertion.
In particular on a compatible cover the ranges of the
norms of further matched ideals on these balls agree,
since every represented point on either side has a partner.
\end{proof}

\subsection{One auxiliary variety for a whole window}
We now construct the variety on which to apply
Corollary~\ref{fr:mixed}(3). We work over the whole prescribed
window, meaning here a faithful regular quasi-projective
\(V\) over \(\Lambda\) with split torus action, a linearized
ample bundle and an invariant invertible boundary
\(\pi\supseteq\mathfrak m\mathcal O_V\) with strict crossings.
Assume \(\pi=\mathcal T^r\) for a monomial ideal
\(\mathcal T\) and \(r\ge2\). No additional moves are
imposed yet. Call an invariant admissible ideal on \(V\)
\emph{stable at the radius} when its norm is constant on
every open ball of radius \(\tau=|\pi|^{1/r}\) in the
represented boundary tube.

\begin{theorem}[Principalization at the prescribed radius]\ResultNode{Principalization at the prescribed radius}\label{mx:wfour}
Assume \(\mathrm R_k\) of \S\ref{fr:R}. For any finite
list of ideals stable at the radius there is one ideal
stable at the radius whose normalized blowup has strict
crossings and makes them all invertible. Wherever their
norms are all constant on an open unit ball, the norm
of the chosen ideal is constant on that ball.
\end{theorem}
We prove the theorem through several geometric constructions.
The crucial uniformity is that the auxiliary variety and its
formal actions are fixed before taking the principalization.
The torus case of \cite[Proposition 8.3]{M} is sufficient.

\begin{lemma}[A common boundary thickening]\ResultNode{A common boundary thickening}\label{mx:enlarge}
If the boundary is nonempty and connected, there is an affine
enlargement \(\widetilde V=\operatorname{Spec} R\to V\)
by successive bundles locally given by polynomial and Laurent
polynomial extensions, and a regular affine variety
\(\operatorname{Spec} B\) over \(k\), with
\[
          R/(\mu)\simeq B/(\mu),\qquad
          \mu=\prod_i X_i^{r\gamma_i},\qquad
          t=\prod_i X_i^{\gamma_i}.
\]
The \(X_i\) cut out the prime branches on both schemes and
have independent weights for new torus factors. The
identification respects the enlarged grading. All pulled
back monomial invertible boundary ideals are generated by
monomials in the \(X_i\).
\end{lemma}
\begin{proof}
Use Hoyois's equivariant Jouanolou construction
\cite[Lemma 2.17, Definition 2.18 and Proposition 2.20]{mxHoy}.
The affine base has the equivariant resolution property by
homogeneous generation, and the linearization gives an equivariant
projective space immersion as in Theorem~\ref{mx:tower}.
Thus \(V\) admits an equivariant affine bundle with affine total
space. On each invariant affine the defining surjection of vector
bundles onto the trivial line splits in degree zero, since the
torus is split. There the bundle is equivariantly a vector bundle.
Take the product of the frame bundles of the prime boundary
divisors over this affine scheme. Thus for a local prime
equation \(x_i\) use the global function \(X_i=x_i\lambda_i\)
with \(\lambda_i\) an invertible fibre coordinate transforming
inversely to \(x_i\). Take \(x_i=1\) on a chart avoiding
that divisor. The new torus scales the \(\lambda_i\)
independently. All these operations preserve the integrality
of each branch, since the fibres are geometrically integral
and the maps locally products, and preserve connectedness
of the boundary. Orders along these divisors give the
asserted formulae and monomial generators by normality.

Write \(A\) for this last affine ring. Choose a graded
polynomial presentation \(P\to A\) over \(\Lambda\) with
kernel \(I\), using separate variables for all \(X_i\) and
for \(u_j=t_j/\mu\), \(0\le j\le d,\ t_0=p\).
The conormal \(I/I^2\) is projective by the regular quotient
criterion. The equations \(F_j=t_j-\mu u_j\) split off a
graded free summand. Off the boundary use derivatives in
\(u_j\). On it \(\mu\) lies in the square of the maximal
ideal because \(r\ge2\), so their independent linear classes
are those of the base parameters in the ambient polynomial
ring. Let \(M\) be the complementary projective quotient.

Choose a row \(n\) of homogeneous generators of \(I\).
Split the resulting shifted free presentation of \(M\)
and let \(e\) be the projector with kernel the kernel of
that presentation. The splittings can be chosen graded by
taking the degree-zero part. Lift \(e\) to \(E\) over \(P\)
with \(E^2-E\) in the matrix ideal of \(I^2\), by replacing
an arbitrary graded lift \(D\) by \(3D^2-2D^3\).
For a new row \(z\) of variables of the weights of \(n\)
take
\[
 I'=IP[z]+(z(1-E)),\qquad R=P[z]/I',\qquad
 f=nE+z(1-E).
\]
This adds a vector bundle, hence does not affect the preceding
conclusions. In the conormal of \(I'\) the entries of \(f\)
together with the \(F_j\) give a basis. Indeed projection
to the new linear equations gives the summand of \(1-e\),
while multiplication of \(f\) by \(E\) recovers the original
complement \(M\) modulo the \(F_j\), as
\(z(E-E^2)\) vanishes in the conormal. This supplies the
correct number of generators by local trivialization of
the bundle. Nakayama's determinant argument applied to
\(I'/(F_j,f)\) therefore gives a localization by
\(\delta\equiv1\bmod I'\) where \(I'=(F_j,f)\).
The degree-zero component of the annihilator works too.

Set \(B_0=(P[z]\otimes_\Lambda k)_{\bar\delta}/(\bar f)\).
Modulo \(\mu\) this gives exactly \(R/(\mu)\), since the
\(F_j\) then impose just reduction of the coefficients.
At a boundary prime the two lists \((F_j,f)\) and
\((t_j,f)\) have the same independent linear classes,
even after adjoining the vanishing \(X_i\). Thus \(B_0\)
is regular there with the required branches. Its closed
singular locus misses this boundary. Invert a degree-zero
element of its ideal congruent to one modulo \(\mu\),
obtained by taking that component after using comaximality.
The components are now disjoint. Take the single component
containing the connected boundary. This is an invariant
affine domain \(B\). Each quotient by \(X_i\) agrees on
the two sides by the formula for \(\mu\), proving primality.
\end{proof}

\begin{lemma}[The affine charts and one family of actions]\ResultNode{The affine charts and one family of actions}\label{mx:family}
After restricting \(\operatorname{Spec} B\) to an invariant
open \(Y\) containing the boundary there is a finite invariant
cover of that boundary by paired charts with bases
\((X,\theta,\omega)\). Here \(X\) is the entire set of global
coordinates of Lemma~\ref{mx:enlarge}. For a branch through
the base centre, \(\theta\) includes the matched unit
\(\lambda_i\) of \(X_i=x_i\lambda_i\), and also all the
ordinary coordinates of a chart on \(V\).
The \(\omega\) are remaining affine bundle coordinates.
These names on \(Y\) refer to lifts of the functions on the
common thickening. On \(Y\) use the enlarged torus and
the single formal family
\[
        X_i\mapsto X_i,\qquad
        \theta_j\mapsto\theta_j+t U_j,\qquad
        \omega_l\mapsto\omega_l+Z_l .
\]
This defines a frame over \(k\) in the sense of \S\ref{fr:R}.
\end{lemma}
\begin{proof}
On \(V\) the charts giving the free case of
Lemma~\ref{mx:adic} may be chosen with homogeneous coordinates
and homogeneous denominators. Indeed at a prime start at
the homogeneous prime generated by its homogeneous elements.
It is prime by the grading by a free lattice, using highest
degrees in a compatible order. It has the same incident
branches. Choose homogeneous generators of their ideals
which generate locally there, then complete their classes
to a basis of the maximal ideal modulo its square from
homogeneous generators. Choose a residue \(p\)-basis among
the residues of homogeneous algebra generators and a basis
of \(k\). These elements generate the residue field over
its \(p\)-th powers since this prime lies over the closed
base point. The good loci of the branch generation tests
and of relative Frobenius in Lemma~\ref{mx:adic} are invariant,
the latter by grading the Frobenius comparison with the
degree multiplied by \(p\) in the first factor. Thus a
homogeneous basic open containing the homogeneous prime
can be used, and it contains the original prime as well.

Over such an affine trivialize the Jouanolou bundle, then the
branch torsors by the chosen equations, then the final vector
bundle. For each vector bundle on its affine base use a graded
free presentation split in degree zero and nonzero principal
minors of the corresponding projector of size its rank. Their
sum is one by its characteristic polynomial and each has
weight zero. On the corresponding open the indicated
projected columns form a basis by projection back to those
rows. The resulting chart is a localized polynomial and
Laurent extension of the original affine. Extend the lifted
ring of Lemma~\ref{mx:adic} by the same variables, localize
at lifts of the denominators and complete in \((p,\mu)\).
The mixed quotient is the required boundary completion
by exactness of completion. The old boundary monomial and
\(\mu\) differ by a unit, absorbed into \(g\). The change
from \(x_i,\lambda_i\) to \(X_i,\lambda_i\) is invertible
with the Laurent coordinate a unit. It preserves the
absolute \(p\)-basis modulo \(p\), by reducing the powers
of \(\lambda_i\) modulo \(p\). For a nonincident branch
take \(X_i\) itself as the Laurent variable. Polynomial
extension, localization and completion preserve the
Frobenius decomposition, by cofinality of the Frobenius
and original filtrations.

On the other affine choose a basic open with the same
denominator on the thickening and lift the coordinates
homogeneously, taking the actual \(X_i\). The map on the
common quotient lifts from \(S/p\) with these coordinates
through every power of \(\mu\) by the coordinate formula.
It identifies \(S/p\) with the boundary completion there,
since \(\mu\) is regular on both sides and the map is an
isomorphism modulo \(\mu\). The lifted coordinates form a
\(p\)-basis already near the boundary. Indeed the comparison
by Frobenius monomials is an isomorphism on completion and
its kernel and cokernel are finite modules over the subring
of \(p\)-th powers. Shrink by homogeneous denominators.
Restrict \(Y\) to the union of the resulting affines.
All these local descriptions can be refined simultaneously
by lifting corresponding denominator classes on the two
sides of the common thickening.

The displayed maps exist by the absolute coordinate lifting
formula, with constant map the identity. They preserve the
boundary and compose by addition since \(t\) is fixed.
Modulo \(t\) the common thickening description still
applies, since \(\mu=t^r\). The substitution there fixes
the original window functions and the \(\lambda_i\), and
translates only the affine variables \(\omega_l\). Indeed
this is the ordinary substitution on the localized product
modulo \(t\). It agrees on the chosen coordinates and hence
on the ring by uniqueness applied at each order of the
increment variables. This proves the required congruence
on \(k\). It gives rationality modulo \(t\), the denominators
of localized expressions being normalized to constant one.
For rationality modulo \(t^m\) expand in a Frobenius box of
side \(p^a\ge m\). Use rationality modulo \(t\) on the
root coefficients and raise their images to \(p^a\).
The coordinate images are polynomials, so clearing the
finitely many resulting denominators proves the claim.

On overlaps the change of an old branch equation multiplies
it by a unit from the window and changes its matched unit
by the inverse factor. Hence the new \(\theta\)-coordinates
are fixed modulo \(t\) by the old substitution. This also
holds if incidence changes, since a now invertible branch
can be used as an ordinary coordinate and the corresponding
Laurent variable is recovered from \(X_i\). To express
one substitution by the other take the changes in the new
\(\theta\) divided by \(t\), and the plain changes in the
new \(\omega\). The reverse construction gives the inverse
by coordinate uniqueness and cancellation of \(t\).
The torus conjugation rescales each parameter by the
character of its coordinate divided by the character of its
scale. Where \(t\) is a unit, all \(X_i\) are units. Their
independent new torus weights give a full diagonal block
in the linear map, and the family gives the remaining unit
diagonal entries. The coordinate images are rational and
the coordinates generate over \(p\)-th powers there.
Every boundary section is associated to one on that open.
These verify the frame hypotheses, including the unit
radius condition.
\end{proof}

\subsection{Transport of ideals and descent from the affine bundles}

Use the enlarged windows of Lemmas~\ref{mx:enlarge}
and \ref{mx:family}. We write \(\widetilde P\) for a point
on the mixed enlargement, \(P\) for its image on \(V\),
and \(\sigma\) for a point of \(Y\). All points in the
comparison are represented. The partner relation defined
in \S\ref{mx:partner} is global, since its tests use the
common quotient modulo \(\mu\) and the global functions
\(X_i\). Every pair has matching boundary centres on the
common quotient. The comparison on any one chart therefore
applies also when the points are specified independently
of that chart.

\begin{lemma}[Transport at fixed precision]\ResultNode{Transport at fixed precision}\label{mx:norms}
An admissible ideal with constant norm on open balls of
radius \(\tau\), on either \(\widetilde V\) or \(Y\),
gives an integrally closed admissible ideal on the other
side with the corresponding norm raised to one positive
integer power. It too has constant norm on these balls.
Invariance under the enlarged torus passes across.
More generally, for two functions bounded below by
a common power of the boundary norm and at most one,
agreeing at all corresponding pairs, a power is an
admissible ideal norm on one side if and only if a power
is one on the other. This includes the equivariant version.
\end{lemma}
\begin{proof}
Since \(b<\tau\), two partners of one point have the
same ideal norm on the side of the given ideal. Moreover
any partners of points of one open \(\tau\)-ball are in a
single such ball. These are the congruences preceding
Lemma~\ref{mx:centres}. Thus the required norm before
taking powers is well defined on representations.

For the more general statement the required independence
is already in the hypothesis. Taking the same power on
both sides we start with an ideal on one side in either case.

On each chart use generators and a lower bound \(b^m\)
for their maximum, common on a finite cover, enlarging
\(m\) if needed. From the mixed side use the digit
construction in Lemma~\ref{mx:centres} at the canonical
partner of each \(\sigma\). With no increments, it gives
one element per generator and a common \(p\)-power \(q\)
such that their maximum norm with \(b^{mq}\) adjoined
is the \(q\)-th power of the required norm. Approximation
modulo \(\mu^{mq}\) gives affine generators, to which
we add \(\mu^{mq}\). From \(Y\) use instead the splitting
polynomial of Theorem~\ref{mx:sup} at precision \(m\).
All tuples of roots give partners. Taking the maximum
over the list of generators at each tuple gives the
same value after truncation. Thus with \(D\) a multiple
of every positive codegree \(l\), the powers \(D/l\) of
the respective coefficients, approximated modulo
\(\mu^{ml}\) before raising to these powers, together with
\(\mu^{mD}\), give exactly the \(D\)-th power required.
In each direction take a common power on the finite
cover and then integral closure. The ideals glue by
the valuation test of Theorem~\ref{mx:sup}, using the
unit ideal away from the boundary.

For a torus element over \(O^\flat\) act on mixed partners
using its Teichm\"uller units in each quotient. This
preserves the relation by equivariance of the common
thickening and homogeneity of \(X_i\). Every tuple of
mixed units lifts in this way. Comparing the integrally
closed ideals under action and projection on the product
as in Theorem~\ref{mx:sup} proves the last assertion.
\end{proof}

\begin{lemma}[Which displacements act on the enlarged chart?]\ResultNode{Which displacements act on the enlarged chart?}
\label{mx:moves}
For an enlarged invariant admissible ideal on \(Y\),
stability for the family of Lemma~\ref{mx:family} is
equivalent to constancy of its norm for all moves by
that family with all parameters of norm less than one.
Each stable ideal has constant norm on open \(\tau\)-balls.
Under the transport of Lemma~\ref{mx:norms} the following
hold.
\begin{enumerate}
\item An ideal stable at the radius on \(V\), pulled to
\(\widetilde V\), gives a stable ideal on \(Y\).
\item A stable ideal on \(Y\) gives an ideal on
\(\widetilde V\) whose norm agrees at any two points
of one open unit ball projecting to points of a common
open \(\tau\)-ball on \(V\).
\end{enumerate}
\end{lemma}
\begin{proof}
At any point of a family chart its power series converge
for the indicated parameters. This defines another point
with the same reduction and the same values on \(X_i\).
Coefficientwise preservation of integral closure bounds
the new norm by the old. Negating the parameters gives
the reverse bound, since \(t\) is fixed. Conversely on
each closed parameter polydisc of radius \(\rho<1\) in
the value group, the supremum of the specialized series
of any element of the integral closure equals its Gauss
norm there. Indeed after rescaling, the coefficients tend
to zero and the reduction of a normalized nonzero series
is a nonzero polynomial over an infinite field. Thus every
coefficient of degree \(h\) is bounded in norm times
\(\rho^h\) by the original ideal norm. Let \(\rho\) tend
to one and test integral closure by valuations. This proves
the equivalence. With the full absolute log expansion
in place of the family, the same argument shows that at
\(\sigma\)
\[
       \mathcal O\triangleright_\sigma K
       \quad\Longleftrightarrow\quad
       |K|\text{ is constant on its open unit ball}.
\]
Indeed the expansion fills that ball by the absolute
basis formula, using relative increments for the \(X_i\).
It gives the supremum \( |D(K)|_\sigma \).
When this is \(|K|_\sigma\), all positive-degree terms at
any given move have norm strictly smaller, and a generator
attaining the maximum keeps its norm. This argument works
on any strict crossings frame.

Two \(\tau\)-close points of \(Y\), meaning in a common
open \(\tau\)-ball, can first be matched on the \(X_i\)
by the new torus with entries
\(\sigma'(X_i)/\sigma(X_i)\). Each differs from one by
less than \(\tau\). The translated point is still
\(\tau\)-close to \(\sigma'\) by the algebraic action.
The differences in \(\theta\) divided by \(t\) evaluated
at the translated point, and the plain differences in
\(\omega\), now give parameters of norm less than one.
They give \(\sigma'\) on all functions. Indeed the two
outputs agree on the coordinates and are uniformly close
on all functions of the chart, with some bound \(c<1\),
since each displacement had such a bound. Expanding over
\(p^a\)-th powers of this ring improves the bound to
\(c^{p^a}\) for every \(a\). This proves the assertion
about open \(\tau\)-balls.

For (1), note first that projections respect the defining
bounds of a ball, as the branch equations pull back to
branch equations times units. For a family move
\(\sigma\mapsto\sigma'\) with parameter maximum \(c<1\)
take arbitrary mixed partners \(\widetilde P,\widetilde Q\).
Their projections are \(\tau\)-close. In fact modulo the
common precision \(b\) every local base function is computed
by a lift to the family chart. Its nonconstant coefficients
under the family are divisible by \(t\) since the base
functions are fixed modulo \(t\) in Lemma~\ref{mx:family}.
This gives the bound \(\max(b,c\tau)<\tau\). For a branch
through the centre use \(x_i=X_i/\lambda_i\) and the same
bound on \(\lambda_i\). The matched \(X_i\) give the
relative bound on \(x_i\) even when their norms are small.
For the equation bound use the enlarged paired chart,
applying the absolute bounds for the projection to a lift
of the base \(g\) in \(p-\mu_{\rm base} g\) and the relative
bounds to \(\mu_{\rm base}\). More explicitly the canonical
Witt representatives of the projected evaluations have
the same reductions up to this bound on the base ring
and their branch representatives have the relative bound.
Evaluating the first equation in the second quotient as
before Lemma~\ref{mx:centres} gives the extra factor \(b\).
Hence the pullback norm is constant at the two partners,
as required.

For (2) take any partners \(\sigma,\sigma'\) of the
two mixed points. They are in one open unit ball. Again
match \(X_i\) by the new torus, now with entries differing
from one by less than one. All ordinary base coordinates
are unchanged by this torus on the common quotient.
Their differences at the matched points thus have norm
less than \(\tau\), by the hypothesis on the projections.
For a matched unit \(\lambda_i\), divide the two common
values of \(X_i\) by the respective values of \(\lambda_i\).
Up to relative errors at most \(b\) these give the projected
branch values, which have relative difference less than
\(\tau\). Consequently the matched \(\lambda_i\) differ
by less than \(\tau\) as well. This uses the relative
comparison after division by a common Teichm\"uller scalar,
as in \S\ref{mx:partner}. The remaining coordinates differ
by less than one. Thus precisely the same family parameters
as above finish the matching. Torus invariance and stability
give the desired equality of norms.
\end{proof}

\begin{lemma}[Descent by polynomial coefficients]\ResultNode{Descent by polynomial coefficients}\label{mx:bundles}
An integrally closed invariant admissible ideal on the
enlargement with the norm property of
Lemma~\ref{mx:moves}(2) is the pullback of an integrally
closed ideal stable at the radius on \(V\). Open unit balls
on the enlargement project onto open unit balls below.
\end{lemma}
\begin{proof}
In a trivialization of any one of the bundles an evaluation
extends by choosing arbitrary integral affine coordinates
and unit Laurent coordinates. To lift an open unit ball
through one such lift, choose Teichm\"uller representatives
of the added coordinates there and keep them in every
quotient. The given chart is valid throughout as the centre
is fixed below, and evaluation in the localized polynomial
ring preserves the bounds by the unit denominator test.
Thus an open unit ball projects onto the entire open
unit ball below it. The same choices lift open \(\tau\)-balls.

Descend through the last bundle first. On a trivialization
write generators as polynomials after multiplication by
Laurent units and take the ideal of their coefficients
on the base of that bundle. Include a local generator of
a sufficiently large boundary power among the original
generators. For each fixed evaluation below, vary the
fibre coordinates of a lift by arbitrary increments of
norm less than one in the same quotient. By hypothesis
the norm stays constant. The supremum is the norm of the
coefficient ideal, since translation by an integral tuple
preserves the polynomial Gauss norm by translation back,
and closed polydiscs of radii tending to one exhaust these
increments. Laurent coordinates remain units. Thus the
original ideal is exactly the pullback of the integral
closure of the coefficient ideal by the valuation test,
since polynomial and Laurent polynomial extension commute
with that closure. This assertion glues by faithful flatness.
It also descends invariance for the torus acting on the
base, by comparing action and projection after this
faithfully flat pullback.

The descended ideal still satisfies the norm property
relative to \(V\) by the lifting of unit balls. Repeating
the argument proves descent through all bundles. At the
last step the norm property gives constancy on the open
\(\tau\)-balls of \(V\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mx:wfour}]\SeparateProof{mx:wfour}
Separate the finitely many connected components of the
boundary by working on the complement of all but one
at a time. These opens are invariant, as a split torus
preserves each prime component. On overlaps all ideals
are the unit ideal. With empty boundary take the identity.

For a connected boundary pull the given ideals up and
transport them by Lemmas~\ref{mx:norms} and \ref{mx:moves}
to stable ideals on \(Y\). Use Corollary~\ref{fr:mixed}(3)
on their product, stable by Lemma~\ref{fr:stability}.
Each factor becomes invertible by Lemma~\ref{gl:calculus}.
Let \(K\) be the stable
defining ideal obtained. Transport \(K\) back to the
mixed enlargement by the same two lemmas, and descend by
Lemma~\ref{mx:bundles} to \(J\) on \(V\).

The normalized blowup of the pulled back \(J\) has strict
crossings and principalizes every original pullback by
Theorem~\ref{mx:transfer} on the finite paired charts.
All boundary centres occur in the comparison. Off the
boundary everything was already regular. Normalized
blowups commute with these bundle extensions by normality
of polynomial and Laurent extensions and finiteness of
normalization. Each prime downstairs stays prime in a
trivialization, and the extension is smooth and surjective.
Thus Lemma~\ref{gl:snc} descends strict crossings with the
individual branches. Principality descends by faithful flatness.

Finally lift the prescribed open unit ball to an open
unit ball of the enlargement. On \(Y\) the corresponding
open unit ball has constant norms of all the transported
ideals by the partner congruences, so the product is
controlled by the identity by Lemma~\ref{mx:moves}.
Corollary~\ref{fr:mixed}(3) gives the same for \(K\).
Use Lemma~\ref{mx:norms} and projection of the entire ball
in Lemma~\ref{mx:bundles} to conclude constancy for \(J\).
\end{proof}

\begin{corollary}[Return to the ambient flag]\ResultNode{Return to the ambient flag}\label{mx:flag}
Assume the field assertion \(\mathrm R_k\) for the residue
fields in question. Then Problem~\ref{mx:window} has an
affirmative answer. The absolute case of \(\mathrm R\)
suffices for \(\mathrm L\), and the full mixed regular
case \(\mathrm R\) suffices for \(P_0\).
\end{corollary}
\begin{proof}
In Corollary~\ref{mx:last} the closed supremum ideal
has constant norm on closed balls of radius \(\tau\),
hence on the open balls as well. Theorem~\ref{mx:wfour}
principalizes it with the required constancy for the
defining ideal. The new model is again quasi-projective
with a linearized ample bundle. Indeed an invariant ideal
gives the linearized relative ample bundle of its blowup,
which remains relatively ample under finite normalization.
Combine with a sufficiently large pullback twist from
the base as in Theorem~\ref{mx:tower}. The boundary is
still the \(r\)-th power of the pulled back monomial
ideal. Thus the construction iterates with the same
\(r\) and the prescribed finite number of steps. Apply
Theorems~\ref{mx:tower} and \ref{mx:regularreduction}.
\end{proof}

\clearpage
\section{Principalization on a strict crossings scheme}
\label{mx:strict}
The methods are the absolute Taylor test on a stratum,
Schwarz contraction \cite[Lemma 12.2]{M}, and descent of a
common open under the radius action. In this section only,
we can take the exponent of the radius torsor to be two.
The strict inequality in Theorem~\ref{mx:transfer} is
important for this choice. We first treat a regular input
and arbitrary admissible ideals. Later the same calculation
will be needed for several models with specified agreements.

\begin{theorem}[Principalization preserving control]\ResultNode{Principalization preserving control}\label{mx:absolute}
Assume \(\mathrm R_k\). On a faithful regular quasi-projective
scheme \(V\) over \(\Lambda\) with invertible boundary
\(\pi\supseteq\mathfrak m\mathcal O_V\) having strict
crossings, let \(I\) be any admissible ideal. There exists
an admissible \(s\) such that \(V_s\) has strict crossings,
\(I\) becomes invertible there, and at every sphere point
\[
          \mathcal O\triangleright_w I
             \quad\Longrightarrow\quad
          \mathcal O\triangleright_w s .
\]
The result holds equivariantly for a split torus with a
linearized ample bundle and invariant data.
\end{theorem}

\subsection{Recovering the monomial bound from the unit ball}

\begin{lemma}[The unit supremum]\ResultNode{The unit supremum}\label{mx:unit}
At a represented boundary point \(P\) of \(V\) the
supremum of \(|I|\) on the open unit ball is the norm
of its monomial hull. Thus control at the centre by the
identity is equivalent to constancy on the open unit ball.
\end{lemma}
\begin{proof}
The upper bound is immediate from constancy of monomial
norms. Use Lemma~\ref{mx:hull} to write a nonzero generator
\[
                   f=\sum_{a\in E}x^a h_a
\]
with \(x\) the vanishing boundary parameters, \(E\)
its minimal exponents and all \(h_a\) nonzero on the
local stratum. In the strict chart of Lemma~\ref{mx:adic}
use the \(x\), a remaining regular parameter list \(y\)
and a lifted residue basis. At the chosen point take
Teichm\"uller coordinate values and let \(J\) denote
the expansion of Lemma~\ref{mx:balls}. Lift the displayed
expression term by term, and choose \(\sigma\) among
the products \(x^a\) of the first digits of the central
coordinates, of largest norm. The expanded value divided
by \([\sigma]\) has integral representative
\[
       \sum_{a\in E}[x^a/\sigma](1+Z)^a J(h_a),
\]
where \(x^a\) inside brackets again denotes the product
of first digits and \(Z\) the logarithmic increments.
Reduce the coefficients first modulo \(p\), then into
the residue field of \(O^\flat\). The equation of the
expanded chart reduces to zero. Each \(J(h_a)\) becomes
a nonzero series in the remaining increments only.
Indeed after killing the vanishing coordinates the
Taylor expansion on the stratum is determined by the
remaining basis, independently of \(Z\). Its constant
reduction embeds the residue field and the initial forms
of the \(y\) map to independent linear terms. The induced
map on the associated graded polynomial ring is injective,
hence so is the expansion on the separated local stratum
ring.

The distinct polynomials \((1+Z)^a\) are independent over
the series ring of the remaining variables by translation.
A maximal-norm term survives, so this reduction is nonzero.
If the supremum for \(f\) were smaller than \(|\sigma|\),
Lemma~\ref{mx:division} applied to the divided expression
with a scalar of norm strictly between that ratio and one
would force zero reduction. Taking the maximum over the
generators proves the supremum assertion. If it equals
\(|I|_P\), some generator attains it at \(P\). Its expansion
divided by the corresponding scalar has unit constant
and hence unit values throughout the ball. This proves
constancy, and the converse is immediate.
\end{proof}

This proof also gives a simultaneous test for finite
products. On a strict chart the supremum for a product
of ideals on the unit ball is the product of the suprema,
by Lemma~\ref{mx:division} applied to generators attaining
the separate suprema as suprema of their own expansions.
Thus control of the product is equivalent to control of
each factor. Furthermore, if \(I\) and a level
\(\psi=(\log|a|-\log|b|)/d\) are controlled and
\(|I|^u=|J|^v\) throughout the level set through \(P\)
on the sphere, then \(J\) is controlled there. For a
sphere representative the entire unit ball lies over that
level set, since the norms of \(a,b,\pi\) are constant on
it. Apply the lemma again.

\subsection{How many radius steps are required?}

\begin{proposition}[Finite contraction]\ResultNode{Finite contraction}\label{mx:finite}
On a strict window with \(\pi=\mathcal T^r,\ r\ge1\),
take admissible \(I\) with \(|I|\ge|\pi|^M,\ M\ge1\), on the boundary tube. Start at \(V_0\) and
successively take on \(V_j\) the closed supremum ideal
\(J_j\) of Theorem~\ref{mx:sup}, with exponent \(D_j\),
using the original \(I\) pulled back. Suppose \(V_{j+1}\)
is a strict crossings open of a modification on which
\(J_j\) becomes principal. Use the same \(\mathcal T\)
by pullback throughout. Then \(I\) is principal on
\(V_{rM}\). Moreover, if \(r\ge2\) and each step is the full blowup
chosen by Theorem~\ref{mx:wfour}, the open unit ball at
any represented point where the initial \(|I|\) is
constant on that ball lifts to the identical open unit
ball at every step.
\end{proposition}
\begin{proof}
Fix a point on the last window and project throughout.
Put \(\gamma=|I|_P,\ \tau=|\mathcal T|_P\), and let
\(u_j,b_j\) be the open unit and closed \(\tau\)-ball
suprema on \(V_j\). By Corollary~\ref{mx:schwarz} on
each generator,
\[
        b_j\le\max(\gamma,\tau u_j),\qquad
        u_{j+1}\le b_j .
\]
Indeed on the next unit ball \(|J_j|\) is constant
since it has a principal boundary generator. Its
\(D_j\)-th root bounds \(|I|\) everywhere on that
ball, by applying the defining supremum formula at
each projection to \(V_j\). Since \(u_0\le1\), induction
gives
\[
        b_j\le\max(\gamma,\tau^{j+1}).
\]
For \(L=rM\) this gives \(b_{L-1}=\gamma\) by the
assumed lower bound on \(I\). This removes the extra
step in the sufficient count of \cite[Lemma 12.2]{M}.

Write \(D=D_{L-1}\) and \(J_{L-1}=(m)\) at a boundary
centre on \(V_L\). Thus \(|I|^D=|m|\) for every point
with this centre. The discrete valuation test in
Theorem~\ref{mx:transfer} gives \(I^D\subseteq (m)\)
in this normal local ring. At any one such centred
discrete valuation some generator divided by \(m\)
has norm one, hence is a unit. Therefore \(I^D=(m)\)
and \(I\) is invertible.

If the initial norm is constant on the open unit ball,
every closed radius ball about one of its points is
contained in it. Hence the supremum ideal has constant
norm there, and so does the defining ideal from
Theorem~\ref{mx:wfour}. Proposition~\ref{mx:sectiondisc}
with \(R=\rho=1\) gives inclusion into the upper unit
ball. Conversely any upper unit displacement restricts
to one below because regular functions pull back and each
boundary section pulls back to a monomial times a unit.
The represented points project and lift uniquely off the
boundary. Thus the two balls agree, and induction applies.
\end{proof}

\subsection{Descent keeping the old monomial comparisons}

\begin{lemma}[Descent over monomial charts]\ResultNode{Descent over monomial charts}\label{mx:ends}
Over a log regular scheme take a normalized radius
torsor of Lemma~\ref{mx:torsor} with monomial \(h\).
On a monomial modification of this torsor the ideals
\(W_l\) of \S\ref{mx:remove} are monomial. The quotient
of such a modification, also after the normalized blowup
of \(W\), is a log blowup downstairs. If an invariant
open of another model of the same torsor is identified
equivariantly over the torsor with an open of this
monomial modification, the quotients after the \(W\)
operation have the same open there.
\end{lemma}
\begin{proof}
For a characteristic chart \(P\) and \(a\in P\)
representing \(h\), absorb the unit in \(u\). The chart
monoid is the saturation of the image of
\(P\oplus\mathbb N t\oplus\mathbb Z u\) in its group
modulo \(rt=a+u\). The last two weights are \(1,r\).
This is precisely the two-ratio chart in the proof of
Lemma~\ref{mx:torsor}. On any subsequent monomial chart
adjoin the monomial differences with a fixed denominator
and saturate. Thus the chart ring is generated over the
original weight-zero ring by monomials, by the saturated
chart formula used in Lemma~\ref{mx:log}. Each weight
piece is generated by the monomials of its degree.
These charts cover the modification, since its local
monomial ideals on this toroidal product are given
stratum by stratum. More explicitly, over an original
stratum the added invertible lattice has split Laurent
coordinates on each monomial stratum, with integral
fibres. The strata are obtained by killing nonunits
and retaining the unit exponents. There is no further
component choice over a connected original stratum.
Hence the local lists of exponents are valid after
shrinking the original chart and localizing by monomial
units. The same descriptions hold at points of arbitrary
invariant opens by the invariant denominators of
Lemma~\ref{mx:torsor}. This proves the assertion on
\(W_l\).

For a monomial \(g\) of weight \(d\) the descended
\(g^ru^{-d}\) is again monomial. Indeed its exponent
has degree zero in \(P^{\rm gp}\oplus\mathbb Z t\),
and a regular such exponent belongs to \(P\) by
saturation, since the torsor inequalities restrict to
the original cone via \(t=a/r\) on the dual coordinates.
Apply Lemma~\ref{mx:torsor} to the single composite
monomial modification, using Lemma~\ref{mx:log}. The
powered generators thus give a normalized monomial
blowup downstairs. Equivalently the degree-zero charts
are the saturations of the corresponding ratios.
Finally the intrinsic weight ideals agree on the identified
open of the two models. The quotients are open there by
Lemma~\ref{mx:torsor}, and their local rings agree by
contraction in the same function field.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mx:absolute}]\SeparateProof{mx:absolute}
Use \(h\) generating \(\pi\) locally, introduce the radius
torsor of any degree \(r\ge2\), and take an equivariant
regular log subdivision by Lemma~\ref{mx:log}. The torsor
is affine over \(V\), finite over the affine charts
adjoining \(T,T^r/h,h/T^r\), and the linearized ample
bundle pulls back to an ample bundle there. On the
subdivision and each subsequent model use the ample twists
as in Corollary~\ref{mx:flag}. Apply Proposition~\ref{mx:finite}
on this subdivision \(V_0\), using the full normalized
blowups of Theorem~\ref{mx:wfour}. All the ideals are
invariant for the enlarged torus. On the resulting
\(V_L\) the pullback of \(I\) is invertible.

Take all lifts to the torsor of the points where \(V\)
controls \(I\). Their centres on \(V_0\) still have the
monomial bounds by pullback. By Lemma~\ref{mx:unit}
and Proposition~\ref{mx:finite} the entire initial open
unit ball at each such lift is the final unit ball.
An ideal defining the composite \(V_L\) over the torsor
is principal monomial on \(V_L\), hence has constant norm
on that ball. Therefore \(V_0\) controls that ideal at
these lifts by Lemma~\ref{mx:unit}. Conversely \(V_L\)
dominates \(V_0\). Lemma~\ref{mx:common} gives regular
log blowups of the two schemes with a common open at
all these centres. All constructions are equivariant.
The hull is intrinsic, the log centres are given by
the cones, and the morphisms agree with the identity
on the graded function field.

Apply Proposition~\ref{mx:torify} to the refinement of
\(V_L\). Its quotient is everywhere log regular and
principalizes \(I\) by Lemma~\ref{mx:torsor}. On the
common open it agrees with a log blowup of \(V\) by
Lemma~\ref{mx:ends}. A final regular log subdivision
downstairs preserves this comparison, by restriction and
extension on the common open. The final model is one
normalized blowup by the composition calculation. Its
defining ideal \(s\) is principal at the specified centres
after a log blowup of \(V\), so Lemma~\ref{mx:hull}
gives exactly the required control.
\end{proof}

\subsection{The central family operation and the remaining join}

For the abstract patching rules we use the following
equivalent test on strict crossings opens, allowing also
nonfree log regular centres. Write \(s\vdash_w I\) if
\(X_s\) is log regular at the centre and \(I\) is controlled
at the lifted centre of a regular log subdivision of its
log regular open. This is independent of the subdivision,
since any two have a common regular log refinement and
Lemma~\ref{mx:hull} tests control in both directions on
strict inputs. A bound at the original centre suffices
by pullback. The use of the lifted test avoids requiring
a converse for a nonfree monoid. In particular the two
tests coincide at strict crossings centres.

\begin{proposition}[A family with just the central member]\ResultNode{A family with just the central member}
\label{mx:leafless}
Assume \(\mathrm R_k\). On any of the original inputs with
invertible boundary, for any \(s,I\) there is a single
model \(t\) such that wherever \(X_s\) has log regular
centre,
\[
       t\vdash_w I,\qquad t\vdash_w s,\qquad
       (s\vdash_w I\ \Longrightarrow\ s\vdash_w t).
\]
All rules and the gluing operation in degree zero in
\S\ref{gl:patchsection} hold for this test.
\end{proposition}
\begin{proof}
Take the regular subdivision \(V\) of the log regular
open of \(X_s\), with its extension to a model. If empty
there is nothing to prove. Use Theorem~\ref{mx:absolute}
on \(V\), and realize that modification as an open of
a model \(X_t\) by closure and twisting. All the stated
centres on the latter lie on this open by properness
over the original log regular open. Both \(I\) and \(s\)
are invertible there. At any specified centre where
\(s\vdash_w I\), the theorem gives control of the
relative defining ideal on \(V\). Since \(t\) pulls
back there to this ideal multiplied by an invertible
boundary ideal in the twist construction, \(s\vdash_w t\).

The sphere, functions and compactness are as in
Theorem~\ref{mx:regularreduction}. Products, powers and
the level rule hold on a regular subdivision by
Lemma~\ref{mx:unit} and its consequences, and sums of
ideals are handled by taking sums of bounds. The rule
for powers includes independence of a presentation by
rational ideal norms, using the constant level.
For transitivity, suppose \(t\vdash_w s\) and \(s\vdash_w I\).
On a regular subdivision for \(t\) make \(s\) principal at
the lifted centre by Lemma~\ref{mx:hull}. This gives
a morphism near it to the log regular open of \(X_s\).
The further log modification chosen there pulls back to
a monomial modification, since its boundary sections are
invertible off the boundary. Take a regular subdivision
dominating this modification. The bound for \(I\) pulls
back and gives \(t\vdash_w I\). The other elementary
rules follow from goodness and invertibility of the model
and boundary ideals.

For the finite rank bound no field of definition for the
valuation is required. In the local ring at the centre,
of dimension \(D\), take any \(m\) elements of positive
finite valuation whose values are rationally independent.
Products with exponents between zero and \(n\) give
\((n+1)^m\) distinct values at most \(Cn\) for fixed
\(C\). The valuation ideals give that many strict drops
in a filtration modulo the \((\lfloor Cn/c\rfloor+1)\)-st
power of the maximal ideal, where \(c>0\) is the least
finite value of its generators. Such a value exists by
the nonzero boundary norm. Hilbert--Samuel growth gives
\(m\le D\). Every ideal value is attained by a local
generator, so the bound applies to all level values
and is uniform by finite dimensionality.

Finally the hypothesis of equivalence on a band gives
a common open by Lemma~\ref{mx:common} on the regular
subdivisions. Indeed the extra ideals defining those
subdivisions can also be controlled on the opposite
models by transitivity, since a log subdivision gives
mutual control by construction. Apply
Lemma~\ref{mx:hull} to the two level ideals, including
on the common open by simultaneous log refinement.
Lemma~\ref{mx:glue} now gives the desired model.
The agreements imply mutual control by the same
principalization test. Taking interiors proves all
the neighbourhood assertions, including the central
family operation.
\end{proof}

\begin{corollary}[One join left in mixed characteristic]\ResultNode{One join left in mixed characteristic}
\label{mx:onejoin}
Assume \(\mathrm R_k\) for the indicated fields. Then
\(\mathrm L\) holds. If the restricted join of
Proposition~\ref{gl:basejoin} holds for the mixed regular
strict crossings inputs, then \(P_0\) holds.
\end{corollary}
\begin{proof}
Theorem~\ref{mx:absolute} gives the absolute regular case
for any finite list by taking its product. Thus apply
Corollary~\ref{mx:flag}. On strict crossings inputs the
identity is good everywhere. Proposition~\ref{mx:leafless}
and the restricted join therefore give the relative
patching conclusion of Proposition~\ref{gl:basejoin}.
Use the target \(\pi ab\prod_j I_j\) as explained after
Theorem~\ref{mx:regularreduction}. The lifted test gives
exactly the regular log subdivisions needed there.
This proves \(\mathrm R\) and hence \(P_0\).
\end{proof}

\subsection{The relative operation at a fixed radius}

We give the relative counterpart of Theorem~\ref{mx:wfour}.
For a strict window as there, put
\[
 \mathcal C(A,J;P)=
 \{\text{the centre on \(V_A\) has strict crossings and \(J\)
 is principal there}\}.
\]
This is a condition on one represented point. In particular
the relative output below does not require an open locus of
agreement in the premise.

\begin{proposition}[Pointwise relative principalization]\ResultNode{Pointwise relative principalization}
\label{mx:wthree}
Assume \(\mathrm R_k\). Let \(A,J\) be stable at the
radius, \(a,b'\) invertible monomial ideals and \(x'<x\)
real. There is an ideal \(B\) stable at the radius working
simultaneously at every represented sphere point \(P\)
satisfying
\[
          |a|_P\le x|b'|_P\ \Longrightarrow\
                     \mathcal C(A,J;P).
\]
At each such point \(\mathcal C(B,J;P)\) holds. Where
also \(|a|_P\le x'|b'|_P\), the norm of \(A\) is
constant on the open unit ball of \(V_B\) about that
point and the norm of \(B\) is constant on the analogous
ball of \(V_A\).
\end{proposition}
\begin{proof}
Work as in Theorem~\ref{mx:wfour}, with one connected
boundary at a time. The pulled back \(a,b'\) admit
monomial generators in the \(X_i\) on the affine
enlargement. Use these monomials on \(Y\) directly.
They are stable for the enlarged frame and have the
original norms at all partners. For \(A,J\) transport
their pullbacks, getting stable \(A',J'\) with possibly
different positive powers of the original norms. Apply
Corollary~\ref{fr:mixed}(2) with \(A'\) as the old model,
\(J'\) as target, and the two monomials as comparison
ideals. Transport the output \(B'\) to the enlargement
and descend as before, obtaining \(B\).

Choose a lift of \(P\) through local bundle sections
with constant zero and one coordinates, and choose a
partner \(\sigma\) in \(Y\). The norm ratio is unchanged.
If the first inequality holds, \(\mathcal C(A,J;P)\)
gives the same assertion for the pulled back data on
the enlargement by polynomial extension. It gives
\(\mathcal C(A',J';\sigma)\) by
Theorem~\ref{mx:transfer}. Thus \(A'\) controls the
target and the two comparison ideals at that point
since they are principal there. If the inequality
fails, no such control is required. The field result
gives \(\mathcal C(B',J';\sigma)\) in either case.
Use Theorem~\ref{mx:transfer} in reverse and descend
along the chosen sections on the base changes of
the blowups. In particular the cotangent comparison
in Theorem~\ref{mx:wfour} applies at the specified
section points.

On the smaller region both centres have strict crossings
and the field models mutually control one another. By
the unit-ball criterion in Lemma~\ref{mx:moves} the
corresponding norms are constant on the field unit
balls. Theorem~\ref{mx:transfer} identifies those norm
ranges up to powers with the ones on the mixed enlargement.
The unit balls project onto the original unit balls by
Lemma~\ref{mx:bundles} on the base changes to \(V_A\)
and \(V_B\). This proves both conclusions.
\end{proof}

The following general observation underlies the extension
of a defining ideal across the edge of a window. In the
absence of extra moves the majorant required in
\cite[Theorem 9.1, (W2)]{M} is supplied directly by
Theorem~\ref{mx:sup}. Indeed the supremum on an open ball
of radius \(\tau\) equals the one on its closure in the
sense of the weak inequalities defining a closed ball.
To check the endpoint, use the universal polynomials in
the proof of that theorem. For the open ball take all
\(|Z_i|<1\), retaining the same cutoff \(b^M\). The
polynomial supremum on that open polydisc still equals
the coefficient maximum by taking radii increasing to
one. Thus if the norm is constant along open ball moves
in a subset closed under them, its closed supremum equals
its original value on that subset.

\begin{lemma}[Extension along a common open]\ResultNode{Extension along a common open}\label{mx:overlap}
Suppose \(V_0,V_1\) are strict windows over one radius
torsor, of the same exponent and sharing an invariant
open \(U\) over the torsor. The target \(I\) is pulled
back from the common base. Let \(J_i\) be the respective
closed supremum ideals. Given \(A_0\) stable at the radius
on \(V_0\) such that \(J_0\) is principal on the part of
\((V_0)_{A_0}\) above \(U\), there is \(A_1^*\) stable
at the radius on \(V_1\) giving the same normalized blowup
above \(U\), with \(J_1\) principal on this part.
\end{lemma}
\begin{proof}
Extend \(A_0|_U\) by homogeneous closure to \(V_1\)
adding a boundary power already in it on \(U\). Every
open radius ball about a point centred in \(U\) stays
there, and both charts have the same such balls by
\((*)\). The preceding observation and
Theorem~\ref{mx:sup} supply \(A_1^*\) with norm equal to
a fixed power of the original norm above \(U\). Hence
their normalized blowups coincide there by integral
closure. The closed balls agree as well. With \(D_i\)
the two supremum exponents we have
\[
                   |J_0|^{D_1}=|J_1|^{D_0}
\]
above \(U\). The local power argument of
Proposition~\ref{mx:finite} proves principality of \(J_1\)
at every indicated centre.
\end{proof}

\clearpage
\section{Keeping one radius on the original base}\label{mx:base}
We use the Gauss valuation of \cite[\S13]{M}, an absolute
logarithmic differential module on the thickened boundary,
and the pair of formal actions of \cite[\S8]{M}. The issue
left by Corollary~\ref{mx:onejoin} is interpolation between
different resolved models. A centre on an arbitrarily deep
blowup can detect arbitrarily fine changes of the original
evaluation. To bound this effect we fix a radius on the
original scheme, before forming any new models. The
condition of preserving all moves at this radius must
then survive the entire construction.

Let \(X\) be the regular input of Theorem~\ref{mx:absolute}
with trivial torus and \(K=K(X)\). Fix a positive integer
\(N\). The original ambient schemes \(Z\) used here have
field \(K(v_1,\ldots,v_l)\) with independent torus weights
on the \(v_j\). We use the following ones.
\begin{itemize}
\item Start with \(X\). For a cube variable \(v\) adjoin
\(v,h/v\) and normalize, for \(h\) generating the base
boundary locally. Repeat for each variable. This gives
\(Z_i\) in degree \(i\), with \(Z_0=X\).
\item We also use the normalized radius torsor of the
boundary on any \(Z_i\), regarding \(T\) as the last
variable. For slicing, the wall of a ratio of two ideals
will first be treated as an open on a model of a cube.
\end{itemize}
All charts are saturated monomial charts over \(X\), with
\(\pi\) pulled back. The complement is a Laurent product
over \(X^\circ\). In the tube the cube coordinates have
norms in \([b,1]\), \(b=|\pi|\), and the radius coordinate
has norm \(b^{1/r}\). These conditions suffice to centre
any extension from \(X\) since adjoining the indicated
ratios preserves boundedness and the valuation ring is
integrally closed. Uniqueness follows from separatedness.
The schemes are affine over \(X\), with linearized ample
bundles and invariant affine covers, and log regular by
the chart construction. We work with homogeneous admissible
ideals on them.

\begin{definition}[Strict moves]\ResultNode{Strict moves}\label{mx:strictmove}
Two represented points of \(Z\) are related if on \(X\)
they lie in one open \(b^N\)-ball and their values of
each \(v_j\) have a common leading term as in the proof
of Theorem~\ref{mx:transfer}. Call this a strict move.
A closed move uses the closed \(b^N\)-ball and equality
of the norms of the \(v_j\). A homogeneous admissible
ideal is \emph{stable over the base} if its norm is
constant under all strict moves. An invariant open of
a model is \emph{equivariant for the moves} if every
strict move from a point centred there keeps that centre,
its residue evaluation, and all local boundary monomial
norms.
\end{definition}

Strict and closed moves give equivalence relations by
\((*)\) and the common leading term test. For a fixed
finite list of admissible ideals on \(X\), choosing
\(N\) so \(\pi^N\) is in each makes all their pullbacks
stable even for closed moves. Indeed on a common chart,
values of generators at the second point are bounded by
the maximum of their old norms and \(b^N\), using the
first two bounds in \((*)\) and symmetry. This explains
why a level may be chosen after the data of a join are
given.

\subsection{A valuation even at a nongeneric support}

\begin{proposition}[The move supremum]\ResultNode{The move supremum}\label{mx:gauss}
Each tube point \(w\) on \(Z\) has a valuation \(\eta(w)\)
of its entire function field. On the original centre ring
its norm is the supremum over strict moves from any
representation of \(w\). It restricts to the corresponding
valuation on any lower cube. For any homogeneous admissible
ideal \(I\) there is an integrally closed ideal \(I_*\)
stable over the base, and a positive integer \(D\), with
\[
           |I_*|_w=|I|_{\eta(w)}^D
                       \ge |I|_w^D .
\]
Here \(\eta(w)\) has a centre on \(Z\), and the middle norm
before powering is also the closed move supremum of \(I\).
\end{proposition}
The first point is that a nonzero function cannot vanish
identically on the smaller ball. The second is that a
single exponent works even when a Laurent monomial used
to clear denominators has norm greater than one.
\begin{proof}
On the base let \(h\) be a boundary monomial in a strict
chart. A nonzero local function has positive supremum on
the unit ball by Lemma~\ref{mx:unit}, whose generator
argument applies to an individual nonzero function.
Let \(F,G\) be its expansion and that of the equation.
If its supremum on the smaller open ball were zero, for
\(|d|=b^N\) we would have
\[
          F([d]Y)=G([d]Y)L(Y)
\]
with \(L\) integral by Lemma~\ref{mx:division}. Inductively
the coefficient \(L_\nu\) is divisible by \([d]^{|\nu|}\).
Indeed the coefficient identity gives the divisibility
first for \(G(0)L_\nu\). Cancel \(G(0)\) since \([d]\)
is regular modulo the distinguished element \(G(0)\)
and the Witt ring is a domain. Dividing out the degrees
now gives divisibility already on the full unit disc, a
contradiction. Multiplicativity of the supremum by
Lemma~\ref{mx:division} therefore gives a field valuation.

For any local \(f\), a power of
\[
        \max\left(b^m,\ \sup_{B(P,b^N)} |f|\right)
\]
is the norm of an admissible ideal on this chart, and
the same value results from the closed ball. To see this
apply the proof of Theorem~\ref{mx:sup} to
\((f,h^m)\), with displacement monomial \(h^N\), keeping
degrees below \(\lceil m/N\rceil\). All omitted terms
have norm at most \(b^m\), and the digit recursion,
powers and descent use exactly that cutoff. The open
and closed polynomial suprema agree as in
Lemma~\ref{mx:overlap}. Letting \(m\) grow proves
independence of the representation of the base valuation.

For \(Z\) take the weighted Laurent Gauss extension
\[
       \left|\sum_a f_a v^a\right|_{\eta(w)}
          =\max_a |f_a|_{\eta(w|_X)} \prod_j |v_j|_w^{a_j}.
\]
The leading Laurent polynomials multiply over a graded
domain, proving multiplicativity. At a given strict
base move, take the values of \(v_j\) to be fixed
Teichm\"uller representatives of their old values times
arbitrary units of residue one in the new quotient.
These choices are permitted independently. Translation
by one in the polynomial Gauss norm proves the same
maximum formula after taking the supremum over the units,
first clearing negative powers. Thus the displayed
formula gives the desired supremum on polynomials with
coefficients regular at the base centre. It also holds
for the saturated monomial charts, by clearing a common
boundary monomial from the coefficients, whose norm stays
fixed. Negative powers of the \(v_j\) cause no further
change. All the adjoined monomials are bounded, and
each strict move preserves the residue evaluation of
these monomials and of the base ring. Hence denominators
of norm one remain of norm one under strict moves.
This gives the assertion on the local ring. The Gauss
centre is a generization of the original centre since
unit denominators have norm one. The restriction assertion
follows from the formula.

On a finite cover by these monomial charts choose
homogeneous generators \(f_a v^a\) of \(I\) with
\(f_a\) in the base ring after inverting \(h\). Factor
them as \(g_a\chi_a\) for \(g_a\) in the base ring and
\(\chi_a=h^{-k_a}v^a\). Homogeneous denominators of norm
one, if used to localize a chart, retain norm one on all
closed moves since their relative torus terms have the
same character. Clear them first. Choose \(M\) with
\(\pi^M\subset I\), then \(m\) so large that
\[
                  |\chi_a|b^m\le b^M
\]
on the full tube, using \(|v_j|\ge b\) and \(|v_j|\le1\).
For \(g_a\) take the preceding truncated ideals with a
common exponent \(D\), multiply by \(\chi_a^D\), sum
and adjoin \(h^{MD}\). Their maximum norm is the desired
power on both the strict and closed domains. These rational
generators are regular off the boundary and have norm
at most one at every boundary valuation. Normality and
the height-one test give regularity everywhere.
Take common powers and glue by integral closure as in
Theorem~\ref{mx:sup}. The strict supremum is constant
on each strict equivalence class. This gives \(I_*\).
\end{proof}

\begin{lemma}[Stable charts]\ResultNode{Stable charts}\label{mx:stableopen}
For a model defined by an ideal stable over the base,
all strict moves have the same centre and residue evaluation
on the model and preserve the norms of its local boundary
sections. At a strict crossings centre the endpoints lie
in one open unit ball. These conclusions hold also after
a normalized blowup of an equivariant open along an ideal
of constant norm under strict moves there. Conversely
any equivariant invariant open of a model is an open
of a model defined by an ideal stable over the base.
\end{lemma}
\begin{proof}
Expand the base at radius \(b^N\) and put
\(v_i=[c_i](1+Z_i)\) with \([c_i]\) representatives of
the source values. The variables with norms less than
one parametrize exactly the moves by Lemma~\ref{mx:balls}
and common leading terms. The saturated monomial chart
maps into the resulting series quotient of
Lemma~\ref{mx:division}. Indeed each character becomes
a nonzero scalar of norm at most one times a unit, since
the base branch representatives may be chosen
Teichm\"uller. The relations hold after inverting scalars
and hence before, by regularity of these scalars.
The variables \(Z_i\) are extra slots independent of
the equation.

Apply the proof of Proposition~\ref{mx:sectiondisc}
through the localization of the normalized fraction
chart. It uses only the constant norm of the defining
ideal on this polydisc. The resulting map on the centre
ring gives identical reductions. If \(fg=h^j\), the product
of the two suprema equals \(b^j\), the product of the
point values everywhere. Thus each norm is constant and
each series is a scalar times a unit by
Lemma~\ref{mx:division}. This gives common leading terms,
and a uniform first-digit bound less than one on all
regular functions by taking the maximum of \(b\) and the
parameter norms. This is the unit ball test in
Theorem~\ref{mx:transfer}. The same calculation proves
the asserted supremum formula for \(\eta(w)\) also on
this upper local ring. In fact a denominator chosen in
the normalized blowup chart has constant positive norm
throughout the strict polydisc, so it can be cleared.
For a further modification on an equivariant open use
the composite ideal. Its norm is the product of the
relative norm and a power of the preceding principal
boundary norm there. The calculation only used constancy
on the specified move class.

For the converse apply Proposition~\ref{mx:gauss} to
the defining \(I\), even when it is stable only at the
classes in the given open \(U\). We have
\(I^D\subseteq I_*\) by integral closure and equality of
these ideals on \(U\) by the valuation test and
principality of \(I^D\) there. At any point of \(U\)
choose an original generator of \(I^D\) generating this
common ideal. The map to \(Z_{I_*}\) lands in its
denominator chart, which also contains all original
ratios of \(I^D\) with this denominator. Thus normality
supplies the reverse map locally, inverse by separatedness.
This proves the open assertion and also extends the
Gauss formula to these opens.
\end{proof}

\subsection{The partial action on the thickened boundary}
\label{mx:partial}

Let \(V\) be an invariant strict crossings open of a
model of \(Z\), equivariant for the moves. Suppose
\(\pi=\mathcal T^r,\ r\ge2\), on \(V\). In this subsection
we write \(\bar X,\bar V\) for the subschemes cut out by
\(\pi\), with all their multiplicities. Write \(E\) for
the product of the frame bundles of the individual
boundary components over \(\bar V\). Thus on \(E\)
the coordinates \(X_i=x_i\lambda_i\) are defined as in
Lemma~\ref{mx:enlarge}, and we have omitted all the
auxiliary affine bundle variables. The boundary equation
on \(X\) will be \(h\). Define a vector bundle on \(\bar X\)
by
\[
  \mathcal D=\operatorname{Hom}_{\mathcal O_{\bar X}}
       \left(\Omega^{\log}_{\bar X/\mathbb F_p},
                        \pi^N/\pi^{N+1}\right).
\]
Here logarithms are for the restriction of the boundary
log structure from \(X\). The module on the left represents
absolute derivations with a separate logarithmic derivative
of each branch \(y\), subject to
\(dy=y\,d\log y\) and the change by \(du/u\) for unit
multiples \(uy\). It is locally free. For a chart of
Lemma~\ref{mx:adic} its basis consists of the logarithmic
differentials of the boundary coordinates and ordinary
differentials of the others. Indeed \(S/p\) has the
given absolute \(p\)-basis, so ordinary differentials
are free there by the basis decomposition. Replace the
branch differentials by the indicated multiples. The
only further relation from \(h=0\) becomes
\(h\sum\alpha_i\,d\log y_i=0\), already zero. A branch
coordinate now invertible gives the same basis up to a
unit scale.

\begin{proposition}[Translation to boundary precision]\ResultNode{Translation to boundary precision}\label{mx:translate}
There is an equivariant morphism
\[
       \mathcal U\longrightarrow E,\qquad (s,c)\longmapsto s+c
\]
on an invariant open neighbourhood of the zero section
of \(E\times_{\bar X}\mathcal D\). It is over \(\bar X\),
fixes \(X_i\), is the identity at zero, and satisfies
\((s+c)+d=s+(c+d)\) wherever the expressions are
simultaneously defined on the chart domains below.
It realizes strict moves of the base with the relative
torus variables kept fixed in Witt representatives.
\end{proposition}

We specify this last assertion precisely. For \(b\le e<1\)
put \(L_e=O^\flat/\{a:|a|\le e\}\). A represented point \(P\)
on \(V\) induces \(\bar V\)-values in \(L_b\). Choose global
representatives \([a_i]\) of the prescribed norms of the
branches, and give the matched units the reductions of
\([a_i]/x_i(P)\). These are units and define a point
\(s\) of \(E\) in \(L_b\). For a branch missed on a chart
use \(x_i=1\). For any fixed \(a_i\), two such \(E\)-values
agree over \(L_e\) exactly when the underlying evaluations
satisfy \((*)\) at bound \(e\), provided their branch norms
agree. Indeed the units compare the branch values after
division by a common Teichm\"uller factor, and the remaining
absolute congruences give the equation bound as before
Lemma~\ref{mx:centres}. Taking the division before reducing
is essential when the branch image in \(L_e\) is zero.

\paragraph{The base parameter.}
Write \(y_i\) for all base coordinates and \(d_i=y_i\)
in logarithmic slots, \(1\) otherwise. For a strict move
\(P\to Q\), take the coordinate differences in the quotient
at \(Q\), relative to a multiplicative lift \(j\) of the
base evaluation at \(P\), and reduce
\[
 c_i(P,Q)=
 \frac{y_i(Q)-j(y_i)}{j(d_i)j(h)^N}
                         \pmod{\{z:|z|\le b\}}.
\]
The quotient before reduction is integral of norm less
than one. Components in \(L_b\) are the coordinates of
a vector in the fibre of \(\mathcal D\) using \(h^N\)
to trivialize the last factor. In fact, by
Lemma~\ref{mx:balls} we can realize \(Q\) on the base
by increments \(j(d_i)j(h)^N[\beta_i]\) with
\(|\beta_i|<1\). Existence uses the sharp representatives
of the displayed quotients and uniqueness of the map
with the prescribed coordinates and the near reduction.
Changes of lift cost at most \(b^{N+1}\) in ordinary
coordinates, and the same relatively in logarithmic
coordinates. For the latter factor both lifts by one
Teichm\"uller scalar of the common branch norm. The two
remaining units agree modulo the source equation since
that scalar is regular in the quotient. The equation
bound in \((*)\) now applies to their difference.
Moreover terms of degree at least two in these increments
have normalized norm at most \(b^{2N}\le b^{N+1}\),
after removing the branch scale in a log slot.
The resulting linear rule on any function is the absolute
derivative on \(\bar X\) by the basis formula. On a
log section expand after factoring its monomial and
unit, giving the logarithmic rule. This proves the
assertion about \(\mathcal D\), including independence
of charts and the change of scale \(h^N\).

These vectors add under composition. Use the very Witt
expressions obtained by expansion for the intermediate
lift. Their evaluations at the intermediate point are
exact. The next increments then use scales differing
from the initial ones by factors \(1+j(h)^N z\), with
\(z\) integral. Passing to the final quotient gives
the sum of the two displayed vectors modulo \(b\) after
division. The same argument, or subtraction followed by
Lemma~\ref{mx:balls}, shows that equality of the vectors
from one source is equivalent to the two base endpoints
having distance at most \(b^{N+1}\). In the reverse
direction the coordinate bound gives the equation bound
by expansion of \(p-hg\).

\paragraph{Precision on \(V\).}
If base endpoints have distance at most \(b^{N+1}\)
and their corresponding \(v_j\) have equal values to
relative precision \(b\), their evaluations on \(V\)
have distance at most \(b\). Relative precision uses
common scalar representatives, as for the branch test
above. To see this use a stable realization of \(V\)
from Lemma~\ref{mx:stableopen}. Expand from one endpoint
at base scale \(h^N\), with independent relative
variables for the torus. All the parameters giving
the other endpoint can be taken of norm at most \(b\).
Use sharp lifts after dividing by the scale in the
destination quotient, including the torus ratios.
The series map into the moving quotient constructed
in that lemma has integral images on the centre ring
and after removing a scalar from each boundary parameter.
Subtracting the central constants proves the required
absolute and relative bounds. The original equation
changes by at most \(b^{N+2}\). This proves the claim.
In particular keeping the torus representatives fixed
up to this precision, the new \(E\)-value in \(L_b\)
depends only on \(s\), the base vector, and the common
choices of \(a_i\), in the sense established next.

\begin{proof}[Proof of Proposition~\ref{mx:translate}]\SeparateProof{mx:translate}
First make a rational target near the zero section.
We prove regularity by varying the equation in a larger
regular local ring and testing at centred valuations.
Identity of the resulting maps will be tested separately
on all open parameter discs, to retain multiplicities.

Choose an affine chart of \(V\) over a strict chart of
\(X\). Write \(S_0,S\) for the two lifted rings and
\(E_0,E_V\) for their equations, and \(b_V\) for a
boundary monomial on \(V\). Shrink to factor the images
of the base branch coordinates and the \(v_j\) as monomials
times units. These factorizations hold by factoriality,
since the former divide a boundary power and the latter
do so on the original monomial charts. Lift the map
\(S_0\to S\) preserving these factorizations, as in
\S\ref{mx:partner}. In particular \(h\) becomes \(b_V\)
times a unit and \(E_0\) becomes \(E_V\) times a unit.

In the \((p,b_V)\)-adic completion of \(S[C_1,\dots,C_n]\)
replace the base coordinate images by
\[
                       y_i+d_i h^N C_i .
\]
This gives a second base homomorphism by the convergent
Taylor expansion. Quotient by the new image of \(E_0\).
At every prime on the boundary zero section the resulting
local ring \(A\) is a regular domain. Indeed modulo the
variables the equation is a unit times \(E_V\), and
these variables together with \(E_V\) have independent
classes in the ambient regular local ring. Regularity
there follows by reduction first by the variables, then
by \(E_V\), a regular sequence with regular quotient.
The variables form a regular sequence by polynomial
extension and flatness of completion.

Use the new base map and the old lifts of \(v_j\) as
rational target coordinates. They embed \(K(v_1,\ldots,v_l)\)
into the fraction field of \(A\). Clearing denominators
in any proposed relation and setting \(C=0\) would give
that relation in the original field, since localization
of the boundary completion at the given centre is
faithfully flat over the local ring there.
For every discrete valuation of \(\operatorname{Frac} A\)
dominating \(A\), represent its values in an untilt as
in Theorem~\ref{mx:transfer}. Lift the chart and the
\(C_i\) to Witt vectors with Teichm\"uller representatives.
The chart lifting formula applies by polynomial extension
and completion. Use the quotient by the old equation
at this lift as source. The given quotient is by the new
equation, whose value generates the distinguished kernel
by reduction to the residue Witt ring. The variables
have norm below one. Thus the two evaluations on \(Z\)
form a strict move, since the base values are as prescribed
and each \(v_j\) uses the same Witt expression, a
Teichm\"uller factor times a unit. They are actual
evaluations on the monomial charts by the construction
in Lemma~\ref{mx:stableopen}. Their source centre on \(V\)
is the given centre of the zero section, by equality of
residue evaluations there. Equivariance now bounds every
target chart function by one and gives norm one for the
ratio of target and source lifts of each branch coordinate.
For this ratio the source lift is read in the target
quotient, with unchanged norm by its factorization.
Apply the dominating valuation test in
Theorem~\ref{mx:transfer}. All the chart images are
regular in \(A\), and these ratios are units.

Clear denominators for the finite type generators and
ratios on a neighbourhood of the zero section. Modulo
\(b_V\), the new equation imposes simply \(p=0\). Thus
the target reduces to an algebraic map on a localization
of the polynomial ring over \(\bar V\), with denominator
having constant term one after shrinking the source and
normalizing by a unit. It fixes the base thickening, as
the displacement is divisible by \(h^N\). Extend the
map to \(E\) by dividing \(\lambda_i\) by the computed
target to source ratio for \(x_i\). This fixes \(X_i\)
exactly. The zero section gives the identity.

For clarity the resulting evaluation at any represented
source \(P\) and parameters \(\beta\) of norm less than
one is exactly the required \(E\)-value in \(L_b\).
Extend the Witt lift of the source by \(C_i=[\beta_i]\)
and use the new quotient. Denominators clear with unit
norm since the parameters reduce to zero in the residue
field. The target chart functions in the quotient agree
with the evaluation on \(V\) of the strict move, even at
nongeneric support. Indeed the ring map just constructed
gives a centred evaluation which agrees on the base and
torus, hence on the original complement, where the map
is an isomorphism. Alternatively every denominator in
a normalized blowup fraction chart can be taken to divide
a boundary power times a local unit. It stays nonzero at
all these supports. Although the base lift induced from
the chart may differ from a preferred one, the estimate
on \(c_i\) above gives the same reduced vector.
The old Witt expressions for \(v_j\) have relative
precision \(b\) with respect to any fixed sharp
representatives of their source values in the new
quotient. Indeed after dividing out a common scalar,
the two unit representatives differ by the old equation,
of new norm at most \(b^{N+1}\). The precision assertion
on \(V\) therefore identifies the result with that
of any prescribed move with this vector and these
relative torus values to precision \(b\). For the
\(\lambda_i\) the same statement holds because the
ratios were computed before reduction.

It remains to pass from these evaluations to identities
of maps. On a common chart compare two readings of the
target, using the bundle transition for \(c\), or compare
two successive translations with their sum. For open
parameters both readings agree in \(L_b\) by the base
vector, its additivity and the precision assertion on
\(V\). In the successive case each reading of \(v_j\)
may use the same prescribed sharp representative. The
branch value \(a_i\) is kept throughout. Thus the
comparison includes the Laurent units. The same test
with translated lifts proves equivariance under the
torus. Indeed the base is fixed by it and a homogeneous
torus variable is multiplied by the same Teichm\"uller
unit in both quotients. The component frame units
transform by the canonical linearization of their
Cartier divisors, which preserves the prescribed \(X_i\)
up to their characters.

Here is why open parameter tests suffice. Clear denominators
which are units at the zero section. For a difference of
two target readings on an affine at that section this
gives a polynomial in the parameters with coefficients
on the source \(E\). The open tests in \(L_b\) force
each coefficient to have norm at most \(b\), by the
polynomial Gauss computation at radii tending to one.
To test all source coefficients, lift them to the frame
bundles over \(V\) and use the divisorial valuations at
each prime over the boundary. Every such evaluation is
represented, and its unit coordinates are obtained by
the allowed choices of \(a_i\). The norm bound gives
divisibility by the full order of \(\pi\) at that prime.
Normality gives divisibility by \(\pi\), hence zero
on \(E\). The same test works after adjoining torus units
for equivariance. Near the zero section the comparisons
are consequently identities of morphisms.

These identities persist on the indicated common
domains. Locally over the source, an open containing
the zero section of a vector bundle is schematically
dense in any larger open of that bundle. Indeed a
polynomial with constant term a unit is regular even
over a nonreduced ring, by its lowest nonzero homogeneous
term. More generally an open meeting every fibre in a
dense open contains all associated points of the bundle,
by polynomial extension. Use this also for the two
parameter vectors and for intersections over common
source charts. Equality extends by the closed diagonal
of \(E\). Take the union of the local domains and their
torus translates, with the same comparison on those
intersections. This gives the claimed equivariant partial
action.
\end{proof}

\begin{corollary}[Transport of balls]\ResultNode{Transport of balls}\label{mx:ballmoves}
For \(b<\delta<1\) and \(P\to Q\) a strict move
on \(V\), each \(Q'\) in the open or closed \(\delta\)-ball
at \(Q\) is related by a strict move to some \(P'\) in
the corresponding ball at \(P\). Thus the closed radius
supremum of every ideal stable over the base is stable
over the base.
\end{corollary}
\begin{proof}
First twist \(Q,Q'\) by the same torus units so that
the \(v_j\) at \(Q\) are represented by exactly the
chosen representatives at \(P\). Such a twist has
residue one in each coordinate by the leading term
condition and surjectivity of the sharp map. It preserves
the ball inequalities by the action argument of
Theorem~\ref{mx:sup}. It may be undone on the target
of the desired strict move without changing the strict
move condition. Now choose common \(a_i\) explaining
the branch norms of all three points. Over \(L_b\)
we have \(s_Q=s_P+c\) for \(c=c(P,Q)\). Choose
parameters for \(c\) of norm less than one.
Over \(L_e\), with \(e=\delta\) in the closed case
and \(b\le e<\delta\) a common bound in the open case,
\(s_{Q'}=s_Q\). The point obtained by moving from \(Q'\)
with the negatives of the chosen parameters has
\(s_{P'}=s_{Q'}-c\) over \(L_e\), using the same
base chart. This translation is defined since the
parameters are nilpotent there. Its value is \(s_P\)
by Proposition~\ref{mx:translate}. The comparison preceding
its proof gives the required ball. Reverse the two
endpoints and take suprema to conclude.
\end{proof}

\subsection{Two families on one field variety}

Write \(Y\) for the field variety of Lemma~\ref{mx:family}
built with the underlying torus action of \(V\), first
assuming connected nonempty boundary. We construct an
invariant open \(Y'\) of a polynomial bundle
\(Y\times\mathbb A^q\), coordinates \(\beta\), containing
the zero section over the entire boundary. We relate
points of \(Y'\) to \(V\) by projecting to \(Y\),
choosing any partner on the mixed enlargement and then
projecting. At the level of the thickening the field
variety has a canonical source map to \(E\), forgetting
the affine bundle variables.

\begin{proposition}[The two Taylor actions]\ResultNode{The two Taylor actions}\label{mx:twofamilies}
The open \(Y'\) can be taken to be a frame with two
additive families after the torus, both fixing the
\(X_i\) and of radius \(t=\prod X_i^{\gamma_i}\).
The first induces the family in Lemma~\ref{mx:family}
with extra unscaled slots. Modulo \(t\) the first
fixes the source \(s\) and the second fixes a target
\(s+c\), for a parameter \(c\) whose coordinates form
part of the unscaled slots in both presentations.
\end{proposition}
The point of using both readings is that the unscaled
variables can act freely while one reading stays fixed.
The commutation rule requires a coefficient statement,
stronger than pointwise stability of the two readings.

\begin{proof}
On the affine common thickening of Lemma~\ref{mx:enlarge}
pull back \(\mathcal D\). Take finitely many homogeneous
generators, using a shifted free module of rank \(q\)
surjecting onto this locally free module. This gives a
universal parameter \(c\) linear in the \(\beta_j\),
of weight zero in each base trivialization by giving
the variables the opposite weights. It is surjective
on fibres. In each base chart select an invertible
maximal minor of the resulting matrix, refining the
charts to cover the whole thickening. Lift its entries
and the other entries homogeneously on the field charts.
Replacing the selected \(\beta_j\) by these entries
of \(c\) applied to \(\beta\) is an invertible linear
change there after shrinking. Write \(\beta'\) for the
unreplaced slots. Every occurrence of \(c\) as a
coordinate on a field chart uses this lift.

On the thickening of the polynomial bundle use the
source \(s\) and the target \(s+c\) of
Proposition~\ref{mx:translate}. Restrict so the two
maps land on the same frame chart of \(E\), the
translation and its inverse are defined, and the chosen
minor is invertible. All these conditions hold near
the boundary zero section. They are invariant under
the torus. Lift target readings of the matched
\(\lambda_i\) and ordinary variables to homogeneous
functions \(\theta_B\) on basic chart opens of the
polynomial bundle. Use the old \(\theta_A=\theta\)
for the source. Put \(w=(\omega,c,\beta')\). Both
\[
                  (X,\theta_A,w),\qquad
                  (X,\theta_B,w)
\]
are absolute \(p\)-bases after shrinking about that
section. Indeed along \(\beta=0,\ \mu=0\) the horizontal
differentials of the two lists agree, since their
values at \(\beta=0\) agree modulo \(\mu\) and
\(d\mu\) vanishes at every boundary point as \(r\ge2\).
The vertical block of the \(c,\beta'\) is invertible.
Independence of the differentials gives a basis at
the point for Frobenius monomials. Explicitly in the
fibre over \(p\)-th powers, after adjoining the residue
field, one has a truncated polynomial algebra in the
old coordinate differences with each \(p\)-th power
zero. An invertible linear change modulo the square
of its maximal ideal generates this algebra, so the
new box of the same size is a basis. The finite
Frobenius comparisons are therefore isomorphisms on
open neighbourhoods. Take \(Y'\) the union of a finite
invariant collection of these opens.

Define each Taylor family in its respective list by
fixing \(X\), adding \(tU\) to the indicated \(\theta\)
and adding \(Z\) to \(w\). In either list one can test
the corresponding \(E\)-map modulo \(t\) just on
\(X,\theta\) when comparing formal maps with the same
constant term. Indeed the incident \(x_i\) are recovered
from \(X_i\) by dividing by the matched units. With
the ordinary coordinates they form the absolute basis
of the lifted chart modulo \(p\) before imposing the
monomial equation, so uniqueness holds at every order
by the Frobenius box. The Laurent units in the missed
slots are \(X_i\). In particular the respective readings
are fixed modulo \(t\), including \(k\), since both
give the original structure on \(\bar X\). This proof
uses equality of maps to \(E\) on overlaps, so applies
to any of its coordinates that are defined there.
Hence two charts for the same family differ by an
invertible formal substitution, by the division argument
of Lemma~\ref{mx:family}.

Each substitution is rational modulo \(t\). For the
first, the source is fixed and only the free variables
change by translation. For the second, to recover the
source from the unchanged target, translate the target
by the negative of the new \(c\). This uses the rational
expressions of Proposition~\ref{mx:translate}. The
constant denominator is invertible since the reverse
translation was included in the domain conditions.
The remaining free variables translate, and the old
\(\beta\) are obtained by the inverse minor matrix
at the resulting source and affine variables. Thus all
algebra generators of the localized product modulo \(t\)
have rational expressions. As in Lemma~\ref{mx:family}
the Frobenius box gives rationality modulo \(t^m\)
for all \(m\). The additive laws, compatibility with
the torus and full rank where \(t\) is invertible
follow from the same checks there.

Finally let \(q_A,q_B\) denote the two substitutions,
possibly on different charts at the same point.
Modulo \(t\), \(q_A\) sends a target reading to the
target reading translated by the new increment \(Z_c\)
of \(c\). This is additivity of the partial action,
since the source is fixed. Each coefficient of this
series on an \(E\)-function is a target reading of a
local function of \(E\). For the calculation use
the base coordinates of the first chart. They are
defined at the target since the action is over
\(\bar X\). Any necessary localization at the target
is legitimate, since inverses of series with unit
constant term have coefficients in that localization.
The second substitution fixes those coefficients
modulo \(t\). Consequently for each \(\theta_B\)-slot
\(u\), in the local ring at the point,
\[
         q_B(q_A(u))-q_A(u)\ \in\ t\,R[[U,Z,U',Z']] .
\]
Here \(q_B\) acts on coefficients. Divide these
differences by \(t\), keeping plain differences in the
unscaled slots of the second chart. These are integral
substitutions for the second parameters, identity when
the first parameters vanish and zero when the second
vanish. They give the required reordering, since both
composites agree on the second basis, hence on the whole
field. This is the coefficient assertion in
\cite[formula (8.4)]{M}.
\end{proof}

\begin{lemma}[Stability on the product variety]\ResultNode{Stability on the product variety}\label{mx:strictdict}
With this frame, ideals on \(V\) stable over the base and
at the radius ascend up to a power of their norms to
stable ideals on \(Y'\). Stable ideals of \(Y'\) descend
up to powers to such ideals on \(V\). For these corresponding
ideals the comparison of strict crossings, principality
and open unit balls used in Proposition~\ref{mx:wthree}
is still valid.
\end{lemma}
\begin{proof}
First use only the torus and \(q_A\). This is the
calculation of Lemmas~\ref{mx:norms}--\ref{mx:bundles}
with one more open polynomial bundle. We detail the
open issue. At any represented field point centred in
a product chart, varying \(\beta\) by arbitrary increments
of norms less than one with the \(Y\)-point fixed is
a \(q_A\)-move. Indeed these changes in \(c,\beta'\)
are integral of norms below one, and the source coordinates
are unchanged. For a stable ideal take integral closure.
On a basic open of the polynomial bundle clear any unit
denominators and take coefficients in the fibre variables.
Precisely as in Lemma~\ref{mx:bundles}, constancy on
these residue discs identifies its norm with that
of the coefficient ideal. Over the projection of the
basic open every represented field point admits a lift
with that denominator a unit, by the infinite residue
field. For two basic opens admitting lifts at the same
base point, the two nonzero reduced denominator polynomials
have nonzero product, so one tuple works for both.
Hence the coefficient ideals glue after integral closure
near the boundary. Equivalently use the zero section
and the valuation test. This argument proves that the
integrally closed ideal itself is the pullback of the
descended ideal. The latter is stable for the family
on \(Y\) by lifting its moves with fixed \(\beta=0\).
Conversely the pullback of an ideal stable on \(Y\)
is stable for the first family, since the original
coordinates under \(q_A\) have exactly their old
substitution. The zero section exists over a neighbourhood
of the entire boundary. Thus all comparisons of centres,
principality and unit balls under transport are the
earlier ones, with polynomial extension and restriction
to this section. In a comparison at a single point
one can always use the lift through that section.

For the second family use the interpretation by parameters
of norms less than one from Lemma~\ref{mx:moves}. At a
pair of field points joined by a \(q_B\)-move the \(X_i\)
are fixed. In \(L_e\) for some \(b\le e<\tau\) the two
target readings agree. Indeed their \(\theta_B\)-values
change by at most \(\tau\) times the largest parameter
norm. All chart functions change by at most a common
number less than one, by evaluation of integral series.
Thus in \(L_e\) the two maps agree modulo a nilpotent
ideal, and agreement on the \(X_i,\theta_B\) gives
agreement on the whole target chart by the uniqueness
argument above. Taking partners on the mixed side,
choose the \(a_i\) to be the common \(X_i\)-values.
The corresponding \(E\)-reductions are the two sources.
Let the parameters at the endpoints be \(c_0,c_1\).
Their difference has norm below one in each slot.
Translate the first source by \(c_0-c_1\), realized by
a strict move on \(V\). The result agrees in \(L_e\)
with the second source, by translation back from the
common target. These identities hold for arbitrary
values of \(c_0,c_1\) on the chosen domain. The increment
\(c_0-c_1\) is nilpotent there, and the inverse translation
at \(c_1\) is defined. Hence the resulting mixed point
and the second projection lie in one open radius ball.
This proves stability of the ascended norm for \(q_B\).

Conversely, for a strict move \(P\to Q\) fix the torus
representatives by twisting as in
Corollary~\ref{mx:ballmoves}. Choose a lift of \(Q\)
on the mixed enlargement over a chart with chosen
global \(a_i\), a field partner, and \(\beta=0\).
Thus source and target both read \(s_Q\).
Make a \(q_B\)-move changing just the \(c\)-slots by
representatives of the parameter \(c(P,Q)\) of norm
less than one. The target remains fixed even in
\(L_b\), because \(X_i,\theta_B\) are fixed exactly
and all other changes have norm less than one. The
resulting source is \(s_Q-c(P,Q)=s_P\) there. Hence
any corresponding mixed projection is within \(b\)
of \(P\) by the branch comparison for \(E\).
The descended norm was already constant on open
\(\tau\)-balls by the first family. Constancy for
\(q_B\) and torus invariance therefore give its equality
at \(P,Q\). This proves both directions.
\end{proof}

\begin{theorem}[All four operations with a fixed base level]\ResultNode{All four operations with a fixed base level}
\label{mx:four}
Assume \(\mathrm R_k\) and the hypotheses on \(V\)
in \S\ref{mx:partial}. The following hold.
\begin{enumerate}
\item The closed supremum of an ideal stable over the
base is represented up to a power by an ideal stable
both over the base and at the radius.
\item For every homogeneous admissible \(I\), an ideal
\(H\) with both stabilities and an integer \(D>0\)
exist with \(|H|\ge|I|^D\). Equality holds on every
subset closed under strict moves and open radius balls
on which \(|I|\) is constant along those moves and balls.
\item Proposition~\ref{mx:wthree} holds requiring both
stabilities of the inputs and output.
\item Theorem~\ref{mx:wfour} holds with the same additional
requirement.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1) use Theorem~\ref{mx:sup} and
Corollary~\ref{mx:ballmoves}. For (3) and (4) use
Lemma~\ref{mx:strictdict} in place of the earlier
transport in the proofs of those results. The
comparison monomials in the \(X_i\) are fixed by
both families. The specified points lie over the
boundary so the extra bundle section is available.
There are no restrictions on the increased dimension
and torus rank in \(\mathrm R_k\).

For (2) first take the closed supremum ideal of \(I\),
without assuming base stability. It has the required
equality on the specified sets by the open supremum
calculation preceding Lemma~\ref{mx:overlap}. Transport
it by the first family, as in the first paragraph of
Lemma~\ref{mx:strictdict}, to a homogeneous ideal \(G\)
on \(Y'\). Enlarge \(G\) by the coefficients of both
families, iterating until it no longer changes.
On each affine chart this is an ascending chain of
ideals. The operation localizes by the product rule
and series inversion, and changes of the formal
variables give the same coefficient ideals. Thus the
terms glue and stabilization occurs on a finite cover.
They are homogeneous by torus conjugation, so the
last ideal is strictly stable in the sense of
\S\ref{fr:R}.

At every field point above the specified set the
original norm is unchanged by either family with
parameters of norms below one. Indeed the first
move changes the projection by an open radius ball,
and the second by a strict move and such a ball,
as proved above. All choices of partners remain
in the set by its closure property. Inductively the
coefficient enlargement leaves the norm unchanged
there. For a series at such a point the Gauss bound
on each smaller closed polydisc bounds each coefficient
after letting its radius increase to one. This
proves the induction and gives equality for the last
ideal. Descend it by Lemma~\ref{mx:strictdict}.
The inclusions give the asserted inequality after
multiplying the three exponents. In all four assertions
one treats disconnected boundary by the same finite
open restrictions and common powers as in
Theorem~\ref{mx:wfour}, since moves preserve the
centre on \(V\).
\end{proof}

\subsection{Why the weight modification preserves the level}
The monomial assertion of Lemma~\ref{mx:ends} applies on
the endpoint charts. An interior model can have a nontoroidal
action. We give a finite grading argument for the extra
control needed there, in the situation of
\cite[Proposition 11.6]{M}.

\begin{lemma}[A weight test before blowing up]\ResultNode{A weight test before blowing up}\label{mx:weights}
Let \(V\) be an equivariant strict crossings open of
a model of \(Z\). Suppose locally there is a homogeneous
unit of last weight \(d>0\). For the last torus factor
all weight ideals \(W_l\) have constant norm under
strict moves on \(V\). This includes \(d=1\), and no
root hypothesis on \(\pi\) is needed.
\end{lemma}
The weight is read modulo \(d\), retaining the
scheme-theoretic action even if \(p\mid d\). We work
in the displaced equation ring before reducing by the
boundary. This allows Nakayama's lemma to be applied once.

\begin{proof}
Take a strict move \(P\to Q\). Work on an invariant
affine with last-weight-\(d\) unit and choose the
homogeneous prime inside its centre as in
Lemma~\ref{mx:family}. The homogeneous parameters
\(x_1,\ldots,x_m\) there, starting with all incident
branches, may be taken to generate that homogeneous
prime on the chart by shrinking. Complete them by
homogeneous lifts of a residue basis to the coordinates
of Lemma~\ref{mx:adic}. Let \(H\) be the subgroup of
\(\mathbb Z/d\) given by degrees of homogeneous elements
outside that prime. It is a subgroup since it is a
submonoid of a finite group. We may choose homogeneous
units on the chart realizing all its members.

Give the lifted chart ring \(S\) this finite grading.
Explicitly lift the coaction to \(S[z]/(z^d-1)\) using
the coordinate images \(x_i z^{\deg x_i}\) and similarly
for the residue lifts, starting with the coaction on the
boundary modulo \((p,b_V)\), where \(b_V\) is the
boundary monomial. Existence and uniqueness are the
coordinate lifting formula at successive powers of
\((p,b_V)\). The target is complete since it is finite
free. The coaction identities and compatibility with
the actual chart quotient follow by uniqueness on
the twofold product and the quotient respectively.
Thus projection to each degree is available on \(S\),
also for this possibly nonreduced stabilizer. Lift
the base map and the \(v_j\) with their prescribed
degrees as in Proposition~\ref{mx:translate}, taking
homogeneous lifts of the units in the factorizations
by projection. The source base images have degree
zero, by uniqueness on the base coordinates. Use the
same moved equation with degree-zero variables \(C\)
and denote the quotient of the completed polynomial
ring by \(B\). The regularity and centred valuation
proof of that proposition apply without \(r\ge2\).
Indeed the old equation multiplier is a unit by
regularity of \(p\) modulo \(b_V\), and the proof
uses only the strict move on \(Z\) and its equivariance
on \(V\).

Let \(\mathfrak p\) be the actual source centre on
the zero section of \(B\) and invert the degree-zero
elements outside \(\mathfrak p\), obtaining \(B'\).
Every fully homogeneous chart function \(f\) of last
weight \(l\) has a target representative of degree
\(\bar l\) in \(B'\) agreeing in \(B_{\mathfrak p}\)
with its rational target. Indeed write \(f=f_0 v^a\)
in the rational field with \(f_0\in K\). The target
fraction thus has homogeneous numerator and denominator.
The denominator is nonzero in the regular local domain
by specialization. Since the fraction is in that
local ring, its denominator ideal in \(B\), that is
the colon of the denominator by the numerator, contains
an element outside \(\mathfrak p\). The colon is graded.
A homogeneous component outside \(\mathfrak p\) raised
to \(d\) gives an allowed denominator for \(B'\).
Project the cleared identity to the required degree,
proving the assertion.

Put \(\mathfrak a=(x_1,\ldots,x_m,C)\subset B'\).
The quotient by this ideal is the original homogeneous
prime quotient with degree-zero localizations, since
it kills the variables and \(b_V\). In particular all
its nonzero degrees belong to \(H\). Write \(M_l\)
for the ideal of \(B'\) generated by its degree-\(\bar l\)
piece. We claim this ideal is generated by products
of the \(x_i,C_j\) times one of the chosen units
with the required total degree. To prove this, expand
an element of this degree successively modulo
\(\mathfrak a\). In each step a nonzero remaining
coefficient in the quotient has degree in \(H\), so
is the corresponding unit times a degree-zero coefficient.
Lift that coefficient in degree zero and continue with
the remainder by homogeneous projection. After more
than \((d-1)(m+\# C)\) steps every remaining product
contains the \(d\)-th power of a generator. It thus
lies in
\[
         (\mathfrak a\cap B'_0)M_l .
\]
The ring \(B'\) is integral over its degree-zero subring,
which is local by construction. The indicated coefficient
ideal lies in the Jacobson radical after extension.
Nakayama applied to the quotient of the finite ideal
\(M_l\) proves the claim.

Lift \(P\) with Teichm\"uller chart coordinates and
use the parameters of the prescribed base move to \(Q\)
as \(C\), of norms below one. The moved homomorphism
on \(B\) is centred at \(\mathfrak p\), so every
element of \(B'\) is bounded. Its target gives the
prescribed base evaluation. Its torus values and the
ones at \(Q\) differ by units of residue one, so the
target is a torus translate of \(Q\) on the complement,
hence on the model by separatedness. In particular
every fully homogeneous \(f\) has norm \(|f|_Q\)
there. The \(x_i\) have their original norms in the
new quotient because of our Teichm\"uller choices.
The unit factors in the claim can be taken as lifts
by projection of the chosen original units, which
remain units at the zero section. Discarding the bounded
\(C\)-factors therefore bounds \(|f|_Q\) by
\(|W_l|_P\). In effect each remaining product at \(P\)
is the value of an original homogeneous section of
the required last weight modulo \(d\), and one can
adjust that weight by a power of the given unit.

The stalk ideal is generated by these affine sections
as in \S\ref{mx:remove}. Decompose any affine section
of the given last weight into full weights. The same
bound holds for the sum, hence for the ideal. Reverse
the move to finish.
\end{proof}

Consequently the \(W\)-modification on an equivariant
strict crossings open is equivariant by
Lemma~\ref{mx:stableopen}. Its quotient in
Proposition~\ref{mx:torify} is also equivariant over
the lower cube. In fact a strict move below lifts with
one common Teichm\"uller representative of \(T\) of the
required norm. For the boundary torsor this is immediate.
For a ratio torsor of degree \(d\) used as a wall in
the cube, both ideal norms specifying the ratio are
stable, so the same choice works. The source lies
in the prescribed open by the full inverse image
property in Lemma~\ref{mx:torsor}. In the wall case
one first reads the lifted evaluations on the ambient
cube. Equivariance applies there before the weight
modification, then applies on that modification by
the preceding lemma. The common centre, residue map
and norms of pulled back boundary sections give the
same conclusions below. Thus the quotient open is
realized on a single model stable over the base by
Lemma~\ref{mx:stableopen}.

\clearpage
\section{The cube of stable mixed models}\label{mx:cube}
The methods are the wall of a level ratio, simultaneous
log refinements, and a finite common sequence of radius
suprema. We now verify the gluing, slicing and family
operations of \S\ref{gl:patchsection}. Throughout we
fix \(X,N\) as in \S\ref{mx:base}. A stable model in
degree \(i\) will mean a homogeneous admissible ideal
on \(Z_i\) stable over the base. Use its log norm and
the positive rational multiples of such functions
for the log functions, and \(\vdash\) as defined before
Proposition~\ref{mx:leafless}. The coordinate functions
are the logarithms of the norms of the cube variables.

\subsection{Simultaneous openings and a wall}

In these categories one can replace each log regular
open by an equivariant regular log modification on
a stable model, making any finite list of pulled
ideals principal at the respective controlled centres.
Indeed take a regular subdivision and the monomial
hulls in Lemma~\ref{mx:hull}. The operations are
homogeneous since the torus preserves all branches.
They are equivariant for the moves by
Lemma~\ref{mx:stableopen}, since each monomial ideal
has constant norm along moves there. Apply the last
part of that lemma to realize the open on a stable
model. At the prescribed centres this replacement
gives equivalent models. The original ideal is principal
on the new open, and the new ideal is principal on
the log modification of the old one.

The same observation applies to the common opens of
Lemma~\ref{mx:common}. We often need one central
model \(C\) matching finitely many others \(L_j\)
on respective sets of centres. Apply the lemma first
to each pair. Dominate the finitely many resulting
central log modifications by the product of their
monomial centres and a regular subdivision. Over the
common part for each \(L_j\) this is a further log
modification. Extend it to that member by
Lemma~\ref{mx:log}, regularizing without changing the
already regular common part. All domains are homogeneous
and equivariant, and can again be taken on stable
models. We will use this simultaneous form also on
the boundary radius torsor.

\begin{proposition}[Cube operations except families and filling]\ResultNode{Cube operations except families and filling}
\label{mx:slice}
The compactness, rank and control rules and both
gluing and slicing of \S\ref{gl:patchsection} hold
for the stable models in every degree.
\end{proposition}
The key issue is slicing where the ratio is only
given by ideals. We first make its two entries
invertible on an auxiliary base so that the slice
is a radius torsor there.

\begin{proof}
Use the full norm spheres, with the topology of
\(\mathcal S\) in \S\ref{mx:section}. Stability of a
model is a restriction on the available functions. The topology
remains that of the full sphere. Compactness and the finite
rank bound follow as in Theorem~\ref{mx:regularreduction}
and Proposition~\ref{mx:leafless}. The projections
are continuous by pullback of ideals. Products, sums,
powers and pullbacks of stable ideals stay stable
by the norm formulae and the definition of moves.
The degree-zero control rules in the latter proposition
apply on each cube as well. In particular gluing uses
the simultaneous refinements above and the sum ideal
in Lemma~\ref{mx:glue}, now stable. Control pulls
back to the next cube. Indeed the normalized cube
of a model identifies with the normalized blowup
of the pulled ideal on the cube. The charts adjoin
the same blowup fractions and the cube ratios in
either order before integral closure. Over the log
regular locus the cube is log regular. For the lifted
test, take the cube of a regular subdivision, which
dominates the original cube there by a log blowup,
and regularly refine. Monomial bounds pull back.

For slicing write
\[
     m=(\log|A|-\log|B|)/d,\qquad \lambda=q\log|I|,
          \qquad d>0\text{ integral},\quad q>0 .
\]
Here \(A,B,I\) are stable on \(Z_i\). Use \(v\)
for the new variable and \(\Xi\) for the given model
on \(Z_{i+1}\). Work simultaneously at every eligible
\(w\) with \(-1<m(w)<0\) where \(\Xi\) controls
\(A,B,I\) at all lifts with \(\log|v|=m(w)\).
Such lifts exist by the Gauss extension. Allow either
or both side models \(s_j\) in the slicing assertion
where their respective hypotheses hold.

On a strict refinement of the good open for \(\Xi\)
make \(A,B,I,A+v^dB\) principal at the indicated
centres. On each downstairs side make \(A,B,A+B\)
and \(A+\pi^dB\) principal at the controlled centres,
then take its cube. Over the side lifts these cubes
are equivalent to \(\Xi\), by transitivity and pullback.
Include the log blowup of \(A+v^dB\) and regularize
on those cubes. Use the simultaneous common opens
just constructed for the central model and both sides.
In the central strict open take the further open \(U\)
where \(A,B,I\) are invertible and
\[
                              A=v^d B .
\]
Every indicated lift belongs to it. Indeed the sum
is principal and the two summands have equal norm,
so both generate it. This open is equivariant and
homogeneous.

Downstairs take the normalized blowup of
\(AB(A+B)(A+\pi^d B)\) and its open \(C\) where
\(\pi^d B\subseteq A\subseteq B\). The model is
stable. The open \(U\) maps into \(C\) by the two
divisibilities on the cube. For local homogeneous
generators of \(A,B\) let \(h\) be their ratio.
Adjoining \(v,v^d/h,h/v^d\) and normalizing gives
the torsor over \(C\), an open of a model of the cube.
Indeed \(h_0/v\), for \(h_0\) generating \(\pi\), is
integral there since its \(d\)-th power is
\((h_0^d/h)(h/v^d)\). Conversely one obtains exactly
this ring by adjoining the cube ratios then both ratios
of \(A,v^d B\) and normalizing. The map from \(U\)
to that torsor allows us to regard \(U\) as an open
of a model on it. Take the normalized graph as in
Lemma~\ref{mx:common}. Its projection is an isomorphism
over \(U\).

Apply Proposition~\ref{mx:torify} over \(C\), with
the same ratios of degree \(d\). The quotient is
log regular and \(I\) is principal there. Over the
indicated side lifts the common opens are also open
on monomial modifications of the radius torsors
of those sides. To see this restrict each side to
the analogous divisibility locus. Its two entries
are already principal monomial there. The cube,
the wall ideal and every further log refinement
then use just saturated monomial charts. Their
common refinement with the wall torsor is itself
a log blowup, by adjoining the two sets of monomial
ratios and normalizing. Thus Lemma~\ref{mx:ends}
keeps both side opens on a single quotient, identified
with opens in log blowups of their respective sides.
The preceding weight argument gives equivariance of
the quotient, since \(v^d/h\) is the required
homogeneous unit and the \(A,B\) norms are stable
under the original moves. Closure and composition,
then Lemma~\ref{mx:stableopen}, put this quotient open
on a stable model \(r\) downstairs. The indicated
\(w\) have centres there by the lift and quotient
calculation. We get \(r\vdash_w I\) and the required
equivalences by the common opens. This proves the
pointwise operation. The closed graph argument of
\S\ref{gl:patchsection} gives its interior form.
\end{proof}

\subsection{One sequence for a finite family}

\begin{theorem}[Weak family extension]\ResultNode{Weak family extension}\label{mx:familystep}
Assume \(\mathrm R_k\). The family operation of
\S\ref{gl:patchsection} holds at every degree with
stability over the fixed base.
\end{theorem}
In each step we solve the absolute problem for the
central member. The relative operation on each other
member uses as its old model the newly chosen central
model extended from the common open. This order of
choices is why one can ensure agreement for the
whole family while refining the central input.

\begin{proof}
Write \(\theta=(\log|A|-\log|B|)/d\) for the
comparison, \(s_0,\ldots,s_n\) for the given models,
\(I\) for the target and \(a'<a\) for the thresholds.
We first work with pointwise hypotheses on arbitrary
sets \(U_j\). Thus each \(s_j\) controls \(A,B\)
on \(U_j\), and for \(j>0\)
\[
       U_j\cap\{\theta\le a\}\subseteq U_0,\qquad
       s_j\sim s_0\quad\text{on that intersection}.
\]
Require every conclusion pointwise as well. Use the
strict refinements and simultaneous common opens
preceding Proposition~\ref{mx:slice}, making \(A,B\)
principal at all these centres, and \(I\) principal
on the central refinement wherever \(s_0\) controlled
it on \(U_0\). Restrict so \(A,B\) are invertible
everywhere. Empty members may be omitted. If the
central domain is empty, the comparison sets are empty
and we perform just the absolute construction on the
remaining members.

Take the boundary torsor of one degree \(r\ge2\)
on these domains. Over common opens the torsors
coincide. They are open on models of the single torsor
over \(Z_i\) by the ratio calculation of
Theorem~\ref{mx:tower}. Take regular log subdivisions
and restore the simultaneous common opens above the
comparison sets. This is possible since the two
subdivisions above the old common part are log
modifications there. All these steps are equivariant
for the moves by Lemma~\ref{mx:stableopen}, starting
with the pulled stable ideals. Retain all lifts of the
specified sets to this torsor, using throughout the
same symbol \(\theta\) for the pulled ratio. We have
strict windows \(V_j\), with common opens between
\(V_0\) and each \(V_j\) at the indicated lifts.
All windows have linearized ample bundles by homogeneous
composition and restriction.

Choose \(M\ge1\) with \(\pi^M\subset I\), put \(L=rM\),
and let \(a_e=a-e(a-a')/L\), \(0\le e\le L\).
Suppose the common opens are in place at \(a_e\).
Take the respective closed supremum ideals \(J_j\)
of the original \(I\) by Theorem~\ref{mx:four}(1).
On \(V_0\) take \(D_0\) as in part (4) of that
theorem principalizing \(J_0\). On each \(V_j,\ j>0\),
extend the ideal \(D_0\) from the old common open as
in Lemma~\ref{mx:overlap}, now using
Theorem~\ref{mx:four}(2) for the extension.
Indeed the common open is closed under strict moves
of its tube by equivariance and under open radius
balls by the centre condition. Thus the extended
ideal \(D_j^*\) has both stabilities, its model
over that open is the central modification, and
\(J_j\) is principal there.

Use part (3) on \(V_j\) with this old model, target
\(J_j\), comparison \(A,B\), and upper and lower
thresholds
\[
                          \exp(d a_e),\quad \exp(d a_{e+1}),
\]
where the index still denotes the step. At each
retained lift the old model condition holds whenever
\(\theta\le a_e\), by the common open. Thus the
new defining ideal \(D_j\) gives strict crossings
with \(J_j\) principal at every retained lift. Restrict
to this invariant open. Above \(\theta\le a_{e+1}\)
the new and old model ideals have constant norms on
the respective opposite unit balls. The previous
common open contains the projections of these balls,
since each ball stays at a single centre. The old
ideal there has the norm of a fixed power of \(D_0\).
Also any composite global ideal for a relative step
can be taken there to have norm that of the relative
ideal multiplied by a power of the previous principal
model ideal. That factor is constant on each ball.
Consequently Lemma~\ref{mx:unit} gives mutual control
of the new members and the new central model at
these lifts. Apply the simultaneous common open
construction, preserving all retained centres.
This restores the induction at \(a_{e+1}\). Each
step is equivariant for the moves by
Lemma~\ref{mx:stableopen}, so the next application
of Theorem~\ref{mx:four} is justified with the same
\(N\).

After \(L\) steps the original target \(I\) is
principal on all the resulting windows by
Proposition~\ref{mx:finite}. At the protected
central lifts where \(s_0\) controlled \(I\), the
initial \(I\) was already principal. Its initial
open unit ball therefore lifts unchanged through
the central modifications by
Theorem~\ref{mx:four}(4) and the same induction as
in Proposition~\ref{mx:finite}. The intervening log
blowups have this property as well, since their
defining monomial ideals have constant norm on unit
balls. Hence the defining ideal of the final central
model is controlled on the initial window at these
lifts by Lemma~\ref{mx:unit}. Include that initial
window as one further member for the final simultaneous
common open construction. Apply
Proposition~\ref{mx:torify} and Lemma~\ref{mx:weights}
to each final domain, using this one central refinement.
The quotient domains are equivariant log regular
opens of stable models \(t_j\). Principality of \(I\)
descends, as does that of \(s_0\) on the centre.
At the lower threshold we have common quotient opens
by the identical weight modification over the common
parts. At the protected central lifts the quotient
open is also open in a log blowup of the initial
central domain by Lemma~\ref{mx:ends}. Thus we have
all the asserted pointwise controls and equivalences.

Finally take compact sets \(C_j\) with the interior
hypotheses. Choose \(a'<b_1<b_2<a\). For \(U_0\)
take the open where \(s_0\) controls \(\theta\) in
the interior. For \(U_j\) intersect the corresponding
open for \(s_j\) with
\[
     \left(U_0\cap\operatorname{int}\{s_j\sim s_0\}\right)
                           \cup\{\theta>b_2\}.
\]
These opens contain the specified compact sets.
Use the pointwise assertion with thresholds \(b_1,b_2\).
The conclusions hold on the required neighbourhoods,
by intersecting with \(\{\theta<b_1\}\) for the lower
agreement and with the interior control locus of \(I\)
for the protected central conclusion.
\end{proof}

In particular, in degree zero, for any stable model
with strict crossings everywhere and any additional
stable ideal one can take a stable strict crossings
model dominating it and principalizing that ideal
everywhere. Use the whole sphere as \(U_0\), no other
members, and the two unit ideals for comparison.
After the operation, make the controlled ideals
principal on a regular log refinement. Every boundary
centre occurs on the sphere, and all ideals are
trivial away from the boundary. This is the global
stable version of Theorem~\ref{mx:absolute}.

\subsection{A numerical bound for the comparison of two models}

Let \(Y\to V\) be a map of strict crossings opens of
models over one \(Z\), with the common identity on the
field. Near the centres in question this is an open
in a normalized blowup over \(V\), by taking the
normalized graph. All maps below have these properties.
In particular supports of represented evaluations are
on the unchanged complement. For a lifted chart map
\(\Phi:S\to S'\) as in \S\ref{mx:partner}, take the
logarithmic derivative matrix by expanding the images
of the lower coordinates on the upper chart, using
relative increments in every branch slot, and dividing
each logarithmic row by its constant monomial times
unit. These divisions are integral. Its size \(d\)
is the common coordinate count. Write \(a\) for the
norm at \(P\) of its determinant in the untilt.

\begin{proposition}[The comparison ideal]\ResultNode{The comparison ideal}\label{mx:jac}
These norms give an invertible monomial ideal
\(\mathcal J_{Y/V}\) on \(Y\), multiplicative in
composites. They are positive and at most one.
If the defining ideal of the relative model has
constant norm on the lower open ball of radius \(R\)
at \(P\), then \(a\ge R^d\). Conversely a displacement
on \(V\) of size at most \(c<a^2\) lifts to the
upper open unit ball with size at most \(c/a\).
\end{proposition}

The direct bound uses the section already obtained.
For the reverse inequality the linear system is solved
in the destination quotient, where the determinant
still has its original norm.

\begin{proof}
Use the determinant identity after
Proposition~\ref{mx:sectiondisc} for the direct bound.
In particular a chart change has determinant norm one
by using the identity modification with \(R=1\).
For compatible lifts the usual chain rule gives the
product formula. To check independence of the lift,
write \(E,E'\) for the equations and
\(\Phi E=u E',\ \widetilde\Phi E=\widetilde u E'\).
The difference of maps divided by \(E'\) modulo \(E'\)
is a derivation along the common map. Write \(v\) for
its evaluated coordinate column, dividing in log slots
by the common nonzero value in the fraction field.
Write \(D,\widetilde D\) for the two evaluated matrices
and \(dE,dE'\) for logarithmic derivative rows. Then
\[
    \widetilde D-D=v\,dE',\qquad dE\,D=u\,dE',
                   \qquad dE\,v=\widetilde u-u.
\]
The derivation formula follows also by uniqueness on
the coordinates for the square-zero extension, since
the maps are continuous on the completed charts.
Consequently
\[
         \det\widetilde D
           =\det(1+v\,dE/u)\det D
           =(\widetilde u/u)\det D .
\]
The factor is a unit. On an overlap shrink to common
localizations, lift the identity between their
presentations as in \S\ref{mx:partner}, and apply
the chain rule with those changes. Thus the norms
are intrinsic.

Locally the relative defining ideal contains
\((h^m)\) for a boundary generator \(h\). Its norm
is constant on the open ball of radius \(b^{m+1}\)
by \((*)\), since differences of the generators are
smaller than \(b^m\) and the representative error is
at most \(b^{m+2}\). Hence the determinant has norm
at least \(b^l,\ l=(m+1)d\). Approximate the formal
determinant modulo the upper equation and \(h^{l+1}\)
by a regular function \(D_0\) on the upper chart.
It has exactly the determinant norm at every centred
representation there. In the normal local ring it
divides \(h^l\) by the dominating valuation test of
Theorem~\ref{mx:transfer}. Shrinking the chart realizes
this divisibility algebraically. Two such generators
on an overlap divide one another by that same test.
They therefore define the stated ideal, using the
unit ideal off the boundary. Its norm is continuous
on the sphere of this open. For instance extend
the ideal by closure with a sufficiently large
boundary power, and use the topology on the sphere
of the model. This agrees with the original sphere
topology on the tube by the compactness argument in
Theorem~\ref{mx:regularreduction}.

For the inverse choose an upper Witt lift, inducing
the lower lift. Denote by \(U\) the quotient for
the prescribed second evaluation. The old equation
has norm at most \(bc\) in \(U\), so the determinant
retains norm \(a\), by the clipped comparison after
\((*)\). The lower increments form a vector \(w\)
of norm at most \(c\) in \(U\). Write the lifted
normalized increments in this quotient as
\[
                       A(T)=D_U T+H(T),
\]
with integral series \(H\) of degree at least two.
In the complete closed ball \(\|T\|\le c/a\)
over the fraction field of \(U\), the map
\(T\mapsto D_U^{-1}(w-H(T))\) maps the ball to
itself and contracts with factor at most \(c/a^2\).
Indeed the inverse has norm at most \(1/a\) by the
adjugate, and a monomial of degree at least two is
Lipschitz there with constant at most \(c/a\).
Take the fixed point. Substitution in the upper
expansion gives exactly the desired lower coordinates,
and hence the lower evaluation by uniqueness at a
common near reduction. The image of the lower equation
is consequently zero, and its multiplier on the
upper equation is a unit. The resulting upper evaluation
has logarithmic and ordinary increment bounds \(c/a\).
The bound on the equation is \(bc/a\), either directly
or by applying \((*)\) with the chosen lift. It is
the required evaluation by the unchanged support
and separatedness. This proves the inverse assertion.
\end{proof}

We will use one other observation on motions. Under any
map of strict crossings charts preserving the boundary
ideal, an upper ball projects into the corresponding
lower ball, since the branch parameters pull back to
log sections. For a monomial modification a lower open
unit ball lifts entirely to the upper unit ball on a
regular subdivision, by Proposition~\ref{mx:sectiondisc}.
In adjoining a cube or torsor variable, points of the
old unit ball with a common leading term for the new
variable also belong to a single upper unit ball after
regular log refinement. To see this on the saturated
charts, all adjoined monomials are bounded and have
common leading terms, by multiplication and division
on nonzero values. The bounded unit characters thus
have identical residues. The original functions and
the finitely many character generators have a common
first-digit bound below one, hence so do all elements
of the local chart by the unit denominator test.
Each branch on a regular subdivision is a character
times a unit in the saturated chart. Apply the unit
ball test of Theorem~\ref{mx:transfer}.

\subsection{A model chosen before the comparison}

\begin{proposition}[Small defect at a Gauss valuation]\ResultNode{Small defect at a Gauss valuation}\label{mx:small}
For a base sphere point \(w\) and \(\epsilon>0\),
assuming \(\mathrm R_k\), there is a stable model
\(\Psi\) on the base with strict crossings everywhere
such that the following holds. Take an affine
neighbourhood \(\operatorname{Spec}A\subset X\) of
the centre of \(\eta(w)\). At every representation of
\(\eta(w)\) each nonzero \(f\in A\) has a common nonzero
leading term throughout the open ball of radius
\(\exp(-2\epsilon)\) on \(X_\Psi\).
\end{proposition}
The construction of \cite[Proposition 13.6]{M}
uses a scalar infimum. The lower bound on it is
the reason the original level \(N\) was fixed.

\begin{proof}
For each stable ideal \(s\) with strict crossings
model set
\[
                  a(s)=|\mathcal J_{X_s/X}|_{\eta(w)} .
\]
This is independent of representation by
Proposition~\ref{mx:jac}. It is at least
\(\exp(-Nd)\), since the defining ideal has constant
norm on the open \(b^N\)-ball at any representative
and \(b=\exp(-1)\). The candidate set includes the
identity. Choose \(\Psi\) with
\(a(\Psi)<\exp(\epsilon)\inf_s a(s)\).

For a given \(f\ne0\) the Gauss valuation has
\(|f|_{\eta(w)}>0\). Extend \((f)+\pi^m\) to an
admissible ideal \(I\) on \(X\) for \(m\) so large
that \(|f|_{\eta(w)}>b^m\). Use \(I_*,D\) from
Proposition~\ref{mx:gauss}. We have
\[
       I^D\subseteq I_*,\qquad
       |I_*|_{\eta(w)}=|I_*|_w
                        =|I|_{\eta(w)}^D .
\]
The first equality uses the strict move supremum
for the stable ideal, the second that for \(I\).
By Theorem~\ref{mx:familystep} and its final
consequence choose a stable strict crossings model
\(X_{s'}\) dominating \(X_\Psi\) and principalizing
\(I_*\). At the centre of \(\eta(w)\), \(f^D\)
divided by its generator is a unit, by the inclusion
and the equality of norms. Thus \(f\) is itself
a boundary section there. The relative determinant
norm for \(X_{s'}\to X_\Psi\) equals
\(a(s')/a(\Psi)>\exp(-\epsilon)\).
Proposition~\ref{mx:jac} puts the entire prescribed
ball in the open unit ball of this last model,
on which \(f\) has a common leading term.
Only \(s'\) depended on \(f\).
\end{proof}

\begin{lemma}[A whole level class]\ResultNode{A whole level class}\label{mx:class}
Let \([w]\) be the class of \(w\) for stable log
functions on the base. In cube degree \(i\) take a
strict equivariant log refinement \(V\) of the model
of the pullback of \(\Psi\) in
Proposition~\ref{mx:small}. Suppose \(U\to V\) is
an equivariant strict crossings open of another stable
model with a morphism over the cube. For a point \(u\)
above \([w]\) centred on \(U\), with \(d_i\) the
coordinate count at that degree, we have
\[
               |\mathcal J_{U/V}|_u
                      \ \ge\ \exp(-2d_i\epsilon).
\]
\end{lemma}
\begin{proof}
For \(v\in[w]\) one has \(\eta(v)=\eta(w)\) on the
base. Indeed by Proposition~\ref{mx:gauss} every
admissible norm at these valuations is determined
by the stable replacement norm at \(v,w\). The
separation argument of Theorem~\ref{mx:regularreduction}
identifies the points. Hence \(\eta(u)\) restricts
to \(\eta(w)\). Its centre on \(U\) is a generization
of that of \(u\), by the supremum formula on stable
charts in Lemma~\ref{mx:stableopen}. A generator of
\(\mathcal J_{U/V}\) at the latter centre retains
its norm under every strict move, because it is a
boundary section. Thus its value at \(u\) is its
value at \(\eta(u)\).

Work now at a representation of \(\eta(u)\). The
relative defining ideal can be taken to be the global
ideal defining the model of \(U\), pulled back to
\(V\), by the graph calculation. Near this centre
choose homogeneous generators on the original cube.
In the field each has form
\[
                       (f/g)\prod_j v_j^{n_j},
                            \qquad f,g\in A\setminus\{0\},
\]
since the invariant field of independent scalings is
\(K\). An open ball of radius \(\exp(-2\epsilon)\)
on \(V\) projects into the ball of this radius on
\(X_\Psi\). The two base values have nonzero common
leading terms throughout by Proposition~\ref{mx:small},
and the same is true of the \(v_j\), which divide
powers of the boundary. In particular each displayed
denominator stays nonzero and the norm of the relative
ideal is constant on the ball. Apply the direct bound
of Proposition~\ref{mx:jac}.
\end{proof}

\subsection{An interpolation on an entire strip}

\begin{theorem}[A base test for interpolation]\ResultNode{A base test for interpolation}\label{mx:interpolation}
Assume \(\mathrm R_k\). For each \(w\) of the base
sphere and each cube degree \(i\ge1\) there is a stable
base ideal \(\Psi\) whose pulled model is good everywhere.
Suppose a stable model \(s\) in degree \(i\) controls
\(\Psi\) near a compact set \(C\) above \([w]\).
There is a stable model \(S\) in degree \(i+1\)
controlling \(\Psi\) over a neighbourhood of \(C\)
and satisfying there, with \(\ell=\log|\mu|\)
for the new cube coordinate \(\mu\),
\[
          \ell<-7/8\ \Longrightarrow\ S\sim s,\qquad
          \ell>-1/8\ \Longrightarrow\ S\sim\Psi .
\]
The right sides mean the respective pullbacks.
\end{theorem}
The interpolation in \cite[Proposition 13.8]{M}
has two distinct cuts. A Jacobian cut gives enough
room for a radius ball to remain in a unit ball.
A second cut in \(\mu\) chooses between the two
endpoint models. Only the transition region of
this second cut needs a new resolution.

\begin{proof}
Fix \(r\ge2\) and choose \(\epsilon>0\) so small
that \(4rd_i\epsilon<1\). Take \(\Psi\) from
Proposition~\ref{mx:small}. Its model pulls up to
a log regular model, as in Proposition~\ref{mx:slice}.
Take a regular log refinement \(V\) on a stable
model \(s_1\) in degree \(i\), equivalent to the
pullback of \(\Psi\) everywhere. Use a global stable
model with these properties. Indeed all the log
modifications are proper over the whole cube, so
the open identification supplied by
Lemma~\ref{mx:stableopen} is surjective by properness
and density. Since \(s\) controls \(s_1\) near \(C\),
take a regular log refinement of its good locus
principalizing \(s_1\) at these centres and retain
its principal open locus, called \(U\), on a stable
model \(s'\). It maps to \(V\), still covers \(C\),
and is equivalent to \(s\) there. By
Lemma~\ref{mx:class} and the choice of \(\epsilon\),
the monomial ideal \(J=\mathcal J_{U/V}\) satisfies
\[
                        |J|^{2r}>\exp(-1)
\]
on \(C\). By continuity on the tube and the covering
condition, take a neighbourhood \(N_0\) of \(C\)
on the full sphere of this degree where the same
inequality and the original comparisons hold.
If \(C\) is empty the assertion is vacuous.

Take the next cube on \(V\) and make the following
three monomial ideals principal on a regular log
refinement:
\[
    (\pi^6,\mu^{16}),\qquad(\pi^{10},\mu^{16}),\qquad
                            (\mu^{32},\pi^{16}).
\]
Take its boundary radius torsor of exponent \(r\)
and regularly subdivide. Denote the resulting strict
window by \(Y\). In particular
\[
                 B_1=\mu^{16}\pi^4,\qquad
                 B_2=(\mu^{32},\pi^{16})
\]
are invertible monomial ideals there.
On \(U\) blow up the monomial sum
\(\pi+J^{2r}\), regularly refine and keep the open
\(U'\) where \(\pi\subseteq J^{2r}\). It covers
\(N_0\). On the cube and radius torsor over \(U'\)
pull back the preceding monomial modifications and
regularly refine, obtaining a second strict window
\(Y'\) mapping to \(Y\). All these operations respect
the original strict moves by Lemma~\ref{mx:stableopen}.
The schemes over \(U'\) in this construction are proper
log modifications of its corresponding cube and torsor
charts. Thus a represented point of \(Y\) whose
restriction to degree \(i\) has centre on \(U'\)
lifts to \(Y'\). The normalized graph and twist
construction realize \(Y'\) as an open of a normalized
blowup of \(Y\) with a homogeneous admissible centre
\(I_1\). This does not assume stability of \(I_1\)
at the radius. Indeed the same assertion for \(U\)
over \(V\) follows from the normalized graph. It
persists after cube and radius extension by taking
the same ratios in either order. Each further
modification on an open is realized by extension
and composition, and the final map to \(Y\) allows
one to take the graph over \(Y\).

Consider the subset of represented sphere points
of \(Y\) restricting to the tube of \(U'\).
It is closed under strict moves, since they restrict
to strict moves, and \(|I_1|\) is unchanged there
since \(I_1\) is principal on the equivariant \(Y'\).
It is also closed under open radius balls, with
\(|I_1|\) constant on each. In fact such a ball
projects into the ball of radius \(\tau=\exp(-1/r)\)
on \(V\), and at the specified centre on \(U\)
\[
                     \tau\le |J|^2 .
\]
The inverse assertion of Proposition~\ref{mx:jac}
puts the projected pair in one open unit ball
on \(U\), even in the equality case since the
original inequality on the displacement was strict.
Such a pair lifts to the same unit ball on the
log cut \(U'\). The values of the new cube and
radius variables have common leading terms since
they are boundary sections on \(Y\). The observation
after Proposition~\ref{mx:jac} therefore puts the
lifted pair in the same unit ball on \(Y'\).
This proves both assertions by principality there.

Take \(H,D\) from Theorem~\ref{mx:four}(2) applied
to \(I_1\). On the whole tube of \(Y'\) we have
\(|H|=|I_1|^D\). Indeed raise a seminorm to
\(-1/\log|\pi|\), retaining its centre and support,
and represent the result. Its restriction is centred
on \(U'\), hence equality holds at this normalized
point and then at the original point. Thus
\(H+I_1^D\) pulls back to \(I_1^D\) on \(Y'\)
by the valuation test. Its norm everywhere equals
that of \(H\), so it has both stabilities. Its
normalized blowup contains the actual open \(Y'\)
by the same ratio argument as in
Lemma~\ref{mx:stableopen}.

Choose \(M\ge1\) with \(\pi^{4M}\subseteq H+I_1^D\)
and put
\[
                   A=(H+I_1^D)\pi^{6M}+\mu^{16M}.
\]
This ideal again has both stabilities. Where
\(\pi^6\subseteq(\mu^{16})\), its blowup is the
identity. Where \((\mu^{16})\subseteq\pi^{10}\),
its blowup is that of \(H+I_1^D\), by the chosen
power inclusion. Thus at the indicated sphere
points we have strict crossings on the old model
in both endpoint charts. Outside these two charts,
the principalized comparisons force
\(x=|\mu|^{16}\in[\exp(-10),\exp(-6)]\), whence
\(x\exp(-4)>\max(x^2,\exp(-16))\).
Consequently \(|B_1|\le |B_2|\) implies that one
of the endpoint charts applies.

Apply Theorem~\ref{mx:four}(3) to the old ideal
\(A\), target the unit ideal, comparison \(B_1,B_2\)
and thresholds \(\exp(-1)<1\). The output gives strict
crossings at all indicated lifts. Its comparisons with
\(A\) hold on both endpoint strips, since
\[
   \log\frac{|B_1|}{|B_2|}
        =\begin{cases}
          -16\ell-4 &\ell\ge-1/2,\\
           16\ell+12&\ell\le-1/2 .
          \end{cases}
\]
For \(\ell<-7/8\) one is in the second endpoint
chart, and for \(\ell>-1/8\) in the first. The
unit-ball comparisons give mutual control by
Lemma~\ref{mx:unit}. As in Theorem~\ref{mx:familystep}
the extra factors used to realize the global models
are principal on the preceding common domain and
do not affect this argument.

Take the new strict crossings open as central domain,
and the two endpoint opens of \(Y'\) and \(Y\)
as members in the simultaneous common open
construction. Equivariance follows from the two
stabilities and Lemma~\ref{mx:stableopen}. Contract
the one central refinement by
Proposition~\ref{mx:torify} and Lemma~\ref{mx:weights}.
The two comparisons descend to opens of log blowups
on the respective endpoint cubes by Lemma~\ref{mx:ends}.
Indeed all refinements from the endpoint cubes
to their radius windows were monomial, and any
additional log blowup of an endpoint open extends
by Lemma~\ref{mx:log}. The central quotient makes
\(s_1\) principal by Lemma~\ref{mx:torsor} and occurs
on one stable model by Lemma~\ref{mx:stableopen}.
All lifts of \(N_0\) have centres on it, and all
those on the two strips have the required common
opens. This gives control of \(\Psi\) and the two
equivalences by transitivity. The conditions on
\(N_0\) and both strips are open, as required.
\end{proof}

For instance in the chart \(tv=p\) over
\(\mathbb Z_p[[t]]\) with boundary \(t=0\), blow up
\((t,v-c)\) for a constant lift of a nonzero residue.
On \(v-c=tz\) the log derivative of \(t\) in its own
direction is one and the ordinary derivative of
\(v\) in the \(z\)-direction is \(t\). Thus the
relative determinant has norm \(|t|\), which fails
the cut \(|t|\le|\mathcal J|^{2r}\) at any sphere
point of this chart. At the generic point of the
original component the blowup was the identity.
This is why the nearly minimal base model is chosen
before asking for a comparison on the whole class.

\begin{proposition}[One determinant in all degrees]\ResultNode{One determinant in all degrees}\label{mx:alllevels}
For the choice of \(\Psi\) in Proposition~\ref{mx:small} the
following stronger bound in Lemma~\ref{mx:class} holds
simultaneously in every degree
\[
       |\mathcal J_{U/V}|_u\ \ge\
              \frac{\inf_s a(s)}{a(\Psi)}>\exp(-\epsilon).
\]
\end{proposition}
This refinement uses the base determinant only once.
The new cube directions will contribute an identity
matrix even when the centre on a regular subdivision
has a different number of incident branches.

\begin{proof}
Work at the field valuation \(\eta(u)\), as in
Lemma~\ref{mx:class}. For all nonzero \(f,g\) occurring
in its finite list of homogeneous generators, take
the stable replacements in the proof of
Proposition~\ref{mx:small}. Principalizing their product
on one stable strict crossings model \(Z=X_s\)
dominating \(\Theta=X_\Psi\) makes all those functions
boundary sections at the centre of \(\eta(w)\).
Consequently on the cube over \(Z\) near the new
centre every indicated generator is a monomial
times a unit. Indeed it is regular by pullback
and its Laurent expression divides a boundary
power there, since the base factors and each \(v_j\)
do. Principalize this monomial ideal and take a regular
log subdivision \(D\) there, also dominating the
prescribed log refinement \(V\) by pulling up its
monomial centre. This gives a map to \(U\) on a
neighbourhood of the chosen centre by normalized
ratios and uniqueness of centres. Its composite
to \(V\) is the previous map by separatedness.

On \(D\) use the logarithmic matrix to the list
consisting of the coordinates of \(Z\) and all \(i\)
cube characters, treating every character as a log
slot, including units. This square matrix has norm
one for its determinant. To check it, expand on
\(Z\) with all open unit increments and append
independent relative increments in the \(v_j\).
In the series quotient of Lemma~\ref{mx:division}
each \(v_j\) maps to a nonzero Teichm\"uller scalar
times a unit. All the saturated monomial ratios of
the cube and the subsequent log modification at
the chosen centre are bounded there, by division
of their constant scalars. This gives a section on
the entire polydisc, since the ratios satisfy their
relations by cancellation and the functions inverted
at the centre have unit constant. Every branch
on \(D\) therefore maps to its scalar times a unit
as in Proposition~\ref{mx:sectiondisc}. Substituting
these relative series with zero increments at the
origin gives an integral right inverse for the linear
matrix in the evaluated quotient, by the first-order
argument following that proposition. In the appended
slots it gives the identity because the ratios of
the original cube characters have the prescribed
increments.

Now use on \(D\) the similar list from \(\Theta\)
and the same cube characters. Computing through
\(Z\) its determinant norm is
\[
                     |\mathcal J_{Z/\Theta}|_{\eta(w)}
                                  =a(s)/a(\Psi),
\]
since the coordinate change is block diagonal with
one identity block. Computing through \(U\to V\)
gives a product of three determinants with middle
factor the determinant for \(U/V\) and all entries
integral. The first and last maps use the strict
coordinates of \(D,U,V\) and the appended list for
\(\Theta\). The chart independence argument in
Proposition~\ref{mx:jac} applies to the appended list
as well. Append zeros to the row of the equation
derivatives. The additional entries of the difference
column are the differences of the two lifts of the
same characters divided by the equation, normalized
by their nonzero central values. The three displayed
identities in that proof are unchanged. Thus the two
computations have equal determinant norm. Bounding the
other factors by one proves the assertion.
\end{proof}

\begin{corollary}[Arbitrary endpoint intervals]\ResultNode{Arbitrary endpoint intervals}\label{mx:strips}
In Theorem~\ref{mx:interpolation} one can choose
\(\Psi\) independently of the cube degree and obtain
the two equivalences on neighbourhoods of
\(\ell\le\alpha,\ \ell\ge\beta\) for any
\(-1<\alpha<\beta<0\). The final model may depend on
the intervals.
\end{corollary}
\begin{proof}
Fix \(r=2\) and \(2r\epsilon<1\) in
Proposition~\ref{mx:alllevels}, so the same cut
works at every degree. Take integers \(m,a,b'\)
with \(-m\beta<a<b'<-m\alpha\). It suffices to take
\[
 m=\left\lfloor 2/(\beta-\alpha)\right\rfloor+1,\qquad
 a=\lfloor-m\beta\rfloor+1,\qquad b'=a+1.
\]
The strict width condition matters since the open
interval \((1,3)\) contains only one integer.
Principalize the three monomial sums with pairs
\[ 
    (\pi^a,\mu^m),\qquad (\pi^{b'},\mu^m),\qquad
(\mu^{2m},\pi^{a+b'}).
\]
For \(G=H+I_1^D\) in the proof of
Theorem~\ref{mx:interpolation}, choose \(M\) with
\(\pi^{(b'-a)M}\subseteq G\). Use the old ideal
\(G\pi^{aM}+(\mu^{mM})\). The two charts now give
respectively \((\mu^{mM})\) and \(G\pi^{aM}\).
The log ratio of \(\mu^m\pi^a\) to
\((\mu^{2m},\pi^{a+b'})\) equals
\(\min(z-a,b'-z)\), where \(z=-m\ell\). It is
nonnegative outside the charts. Choose
\(0<2\rho<\min(a+m\beta,-m\alpha-b')\)
and use \(\exp(-2\rho)<\exp(-\rho)\) in part (3)
of Theorem~\ref{mx:four}. The smaller comparison
then holds on open strips containing the required
closed ones. The same simultaneous descent finishes.
\end{proof}

\subsection{Return to the mixed projective problem}

\begin{theorem}[Mixed projective implication]\ResultNode{Mixed projective implication}\label{mx:return}
Assume the field assertion \(\mathrm R_k\) of
\S\ref{fr:R} for every required \(F\)-finite residue
field, in all effective dimensions and torus ranks.
Then \(P_0\) holds. Together with the protected
equal characteristic assertion~\ref{eq:protected}
this proves the mixed case of \ref{gl:component}.
\end{theorem}
\begin{proof}
Fix a faithful regular strict crossings input with
the data of \(P_0\). Choose \(N\) after these data
so every prescribed ideal, both comparison ideals
and the ideal defining the given model contain
\(\pi^N\). They are stable over this base by
Definition~\ref{mx:strictmove} and the following
observation there. We can therefore work with stable
models throughout, without approximating any of
the original ideals. Take the spheres and functions
of \S\ref{mx:cube}. Proposition~\ref{mx:slice} gives
the elementary rules, gluing and slicing.
Theorem~\ref{mx:familystep} gives the family operation.
Theorem~\ref{mx:interpolation} supplies precisely
the test and interpolation in
Proposition~\ref{gl:mixfill}, so we have local filling
in every degree. The finite rank bound is the local
dimension bound of Proposition~\ref{mx:leafless}.
Theorem~\ref{gl:patch} applies with shift zero and
the entire base sphere. The identity is good everywhere.

Use the target \(\pi ab\prod_j I_j\), level
\(\log|a|-\log|b|\) and thresholds \(-q'<-q\).
The given resolved open with principal ideals
gives all the required interior conditions. Thus we
have a good model controlling the target on the
whole sphere, equivalent to the prescribed model
near the smaller sublevel. Realize this control by
a regular log subdivision and principalization of
the factors. On the entire comparison neighbourhood
pass to regular subdivisions on both sides as in
Proposition~\ref{mx:leafless}. A log subdivision gives
mutual control, so transitivity also controls the
opposing subdivision ideals. On these strict models
we have the direct bounds needed for
Lemma~\ref{mx:common}. Apply it once to the whole
set of centres on that neighbourhood. The further log blowups
on the global side extend and compose there, without
losing principality. Every boundary centre occurs,
and the complement was unchanged. This gives \(\mathrm R\).
The case of an empty sphere uses the identity as in
Theorem~\ref{mx:regularreduction}.

Now \(\mathrm L\) follows by Corollary~\ref{mx:flag},
and Theorem~\ref{mx:regularreduction} proves \(P_0\)
on arbitrary inputs. Apply Theorem~\ref{mx:induct}
and the protected equal characteristic assertion to
restore every prescribed label. The conversion to
the ordinary blowup uses \ref{gl:normal}. None of
these mixed deductions assumes a bound on the torus
rank or dimensions available in the field assertion.
The two auxiliary bundles in the proof of
Theorem~\ref{mx:four} explain the need for the
full range.
\end{proof}
\section{What is determined by one completed divisor?}\label{mx:adexact}

We examine more closely the two passages between logarithmic and
ordinary charts in Lemmas~\ref{mx:log} and~\ref{mx:adic}.
A presentation along one monomial already controls arbitrary
monomial extensions near that divisor. Away from it the obstruction
to using an extension can be tested by a finite list of faces.

Let \(Q\) be a saturated affine monoid spanning a lattice
\(L=Q^{\rm gp}\), with a character \(q\mapsto x^q\) of \(L\) in a
field \(K\), taking \(Q\) into a Noetherian domain \(A\subset K\).
Choose \(\alpha,\beta\in Q\) with \(\beta\) interior, and put
\(a=x^\alpha\). In an \emph{adic chart} we have
\[
 B=\mathbb Z[Q][Y]\longrightarrow S,\qquad t=\chi^\alpha,\qquad
 S/(d)=\widehat A_{(a)},\qquad d=p-tg .
\]
The list \(Y\) is finite. The identification respects the characters
and identifies the images of \(Y\) with specified elements of \(A\).
Here \(S\) is Noetherian, complete for \((p,t)\), with \(p\)
regular, \(S/p\) flat over \(B/p\) and \(F\)-finite, and the
map formally \'etale modulo \(p^n\) for all \(n\ge1\).

\begin{proposition}[Exact existence test]\ResultNode{Exact existence test}\label{mx:adfirst}
At a log regular point with given sharp chart and nonzero proper
principal monomial ideal \(\pi\), these coordinates extend to an
adic chart on a principal neighbourhood with \(\pi=(a)\) precisely
when the quotient by \(\pi\) has characteristic \(p\) and finite
Frobenius on such a neighbourhood. One can retain the given total
boundary as \(V(x^\beta)\), and arrange that each component of every
closed face locus of the chart contains the given point.
\end{proposition}

\begin{proof}
Shrink first to realize finitely many monomials, relations and
transverse parameters. Take the sum of the monoid generators for
\(\beta\). The radical equality for the boundary and the equality
for \(\pi\) spread by finitely many ideal memberships, using powers
for the former. This includes finitely many lists of divisorial
valuations by taking the closed sets of their centres, omitting those
missing the point after shrinking. Necessity follows from
\(A/(a)=S/(p,t)\). For sufficiency the only use of finite type over
an \(F\)-finite field in Lemma~\ref{mx:adic} was finiteness of
Frobenius on \(A/(a)\) and hence on its residue fields. Apply that
proof, including the absolute residue basis, up to the construction
of \(S/(d)\). Flatness of \(S\) over \(B\) follows at all maximal
ideals by the local flatness criterion (\cite{Stacks}, \stacks{00ML})
along \((p,t)\), using the regular sequence and flat reduction.
The relative Frobenius calculation there now works for general
\(Q\). Both sides are flat over the second \(B/p\), so that \(t\)
from this factor is regular on both. Completeness and comparison
modulo \(t\) give the isomorphism, hence finite Frobenius on \(S/p\).
As after Lemma~\ref{mx:scalar}, Bhatt's Corollary 3.8
\cite{mxBhatt} gives formal \'etaleness modulo all \(p^n\).
Here \(B,S\) are \(p\)-torsion free and \(S/p\) flat over
\(B/p\), so both derived comparisons are ordinary.
There are finitely many faces.
Each locus defined by the characters outside one face has finitely
many components. Removing those missing the point takes one further
principal shrinking. Thus each remaining point in any such locus
has a common generization there with the given point.
\end{proof}

\begin{lemma}[Changing the monoid]\ResultNode{Changing the monoid}\label{mx:adchange}
Charts persist on principal opens, and a free factor on which
\(\alpha\) has zero projection may be moved to \(Y\), projecting
\(\beta\) to the retained factor. For a saturated affine enlargement
\(Q\subset Q'\subset L\), their equations persist under
\[
 D=A\otimes_{\mathbb Z[Q]}\mathbb Z[Q'],\qquad
 S'=(S\otimes_{\mathbb Z[Q]}\mathbb Z[Q'])^\wedge_{(p,t)}.
\]
In particular \(\widehat D_{(a)}=S'/(d)\).
\end{lemma}

\begin{proof}
Moving free variables leaves \(B\) unchanged. Inverting a function
amounts to inverting any lift to \(S\), then completing. For both
operations involving completion, the asserted comparison follows
modulo \((d,t^n)\), which contains \((p,t)^n\). The initial \(S\)
is flat over \(B\) by the local criterion along \(p\). Flatness and
formal \'etaleness modulo \(p\) persist before completion by base
change and localization, as does finite Frobenius by the polynomial
basis calculation. Flatness survives completion. Completeness for
\(p\) alone also follows since all powers of \(p\) are closed.

For clarity, relative Frobenius on any formally \'etale map of
Noetherian \(F\)-finite rings of characteristic \(p\) is invertible.
It is finite, and formally \'etale since both algebras are formally
\'etale over the base on the right. Thus it is \'etale
(\cite{Stacks}, \stacks{00UP}). Its kernel has zero \(p\)-th powers
and its image contains all \(p\)-th powers, so every geometric fibre
is a single reduced point. This identity commutes with completion
by finiteness over the first algebra and cofinality of Frobenius
powers on the target. It gives all the remaining chart properties
as in Proposition~\ref{mx:adfirst}.
\end{proof}

\subsection{Recovering the monomials from the local ring}

Localize at a point of \(V(a)\), writing \(R\) for its local ring.
Let \(F\) be the face mapping to units, \(G=F^{\rm gp}\) and
\(P=(Q+G)/G\). A relative interior lattice point of the face clears
all denominators in its span by taking large multiples. Thus \(G\)
is primitive and a lattice splitting gives \(Q+G=P\oplus G\).
Write \(I\) for the nonunit monomial ideal and \(H=R/I\).

\begin{lemma}[Exact calculation at the divisor]\ResultNode{Exact calculation at the divisor}\label{mx:admono}
Every upper set of \(P\) defines a monomial ideal of \(R\) with
exactly that exponent set. This correspondence preserves all
intersections and colons by characters of \(P\). The stratum \(H\)
is regular of dimension \(\dim R-\operatorname{rank}P^{\rm gp}\).
For each strictly positive integral weight on \(P\) the associated
graded ring is \(H[P]\).
\end{lemma}

\begin{proof}
By faithful flatness test the calculations in \(U/dU\), with
\(U\) the localization of \(S\) above the prime in the first
truncation. It is flat over \(\mathbb Z[G][P][Y]\) before
quotienting. On every monomial quotient after flat base change
\(d\) is a nonzerodivisor. Indeed before base change filter the
quotient by face rings. Among surviving monomials take one with
maximal annihilator, which is monomial and prime since any factor
whose product survives leaves the annihilator unchanged. Divide
out its cyclic module and repeat, terminating by Noetherianity.
On a face killing \(t\) use regularity of \(p\). On any other
face \(t\) is regular and \(p\) is regular modulo \(t\). Thus
\(dv=0\) implies \(v\in(t)\), and after cancelling \(t\) we can
iterate to apply Krull intersection.

Consequently positive Tor with \(U/dU\) vanishes on all these
quotients. Use the exact sequence for the intersection of two
ideals and the sequence for multiplication by a character into a
monomial quotient, whose cokernel is again such a quotient. This
proves the rules for finite intersections and colons. A missing
monomial stays missing, since its colon ideal lies in \(I\).
In terms of \(Q\), membership of \(x^q\) in the ideal of an upper
set \(E\) means \(q+f\in E\) for some \(f\in F\). Each weight
quotient, a sum of copies of the degree zero quotient indexed by
exponents of that weight, also survives tensoring with the same
basis and multiplication. All these maps descend by faithful
flatness. Weight tails of order \(Mn\) lie in \(I^n\), where
\(M\) bounds the generator weights. Since there are only finitely
many exponents below each cutoff, arbitrary intersections follow
from finite ones modulo tails and Krull intersection in the
quotient by the ideal of the intersection.

We have \(H=U/(p,I)\) by the first truncation. Its Frobenius is a
base change of that of \(\mathbb F_p[G][Y]\), hence flat. Apply
Kunz's theorem (\cite{Stacks}, \stacks{0EC0}). For the dimension
use the flat local dimension formula before and after killing
\(p,I\) in \(U\). The closed fibre is unchanged and the base
dimension drops by \(1+\operatorname{rank}P^{\rm gp}\), by the
dimension formula over \(\mathbb Z\) and \(\mathbb F_p\) at the same
residue field. Killing \(d\) alone drops dimension by one and the
flat local comparison with \(R\) has field fibre.
\end{proof}

\begin{proposition}[Intrinsic tests]\ResultNode{Intrinsic tests}\label{mx:adnormal}
The local ring is normal and log regular with characteristic \(P\)
for \(V(x^\beta)\). For \(0\ne f\in R\) the least monomial ideal
containing \(f\) is given by the minimal exponents of a finite sum
\[
                  f=\sum x^q h_q,\qquad h_q\notin I
\]
with mutually incomparable exponents in \(P\). In every such sum
membership in any monomial ideal holds term by term. Integral
closure of a monomial ideal in the fraction field amounts to
taking the lattice points of the convex hull of its upper set in
\(P^{\rm gp}_{\mathbb R}\).
\end{proposition}

\begin{proof}
Use Kato's local normality theorem in the form stated by Ishiro
\cite[Definition 3.2 and Theorem 3.13]{mxIshiro}.
The sharp chart \(P\) is finitely generated, cancellative and
saturated. Lemma~\ref{mx:admono} gives the regular quotient
\(H\) and the dimension equality for the Noetherian local ring
\(R\). Thus \(R\) is normal. The graded calculation makes each
strictly positive weight order a valuation.

Take the intersection in Lemma~\ref{mx:admono} of all the exponent
sets whose ideals contain \(f\). It has finitely many minimal
generators by Noetherianity of \(H[P]\). Writing \(f\) on them gives
coefficients outside \(I\), since otherwise one could delete the
corresponding exponent while keeping all its strict successors.
Conversely, if one exponent of an indicated sum is missing from
an upper set, adjoining the other terms' exponents still misses
it. The colon by this monomial lies in \(I\), which proves the
termwise criterion. It gives the minimum formula for each valuation.

In a product equal to a monomial both initial forms are monomials
with unit coefficients by the Laurent ring test. Hence every
strictly positive rational weight has a unique minimizer in either
support. This minimizer is constant, since any change along a
rational segment would yield a rational tie. The other exponents
then exceed it in the cone order by duality, so there are none.
Thus all factors are monomials times units, giving exactly the
divisorial characteristic asserted, since \(\beta\) is interior.
Lemma~\ref{mx:admono} gives log regularity. In particular strict
crossings are equivalent to \(P\) free.

For integral dependence over a nonzero monomial ideal, normality
puts the element in the ring. Its equation forces each valuation
to be at least the minimum on the ideal. These inequalities hold
on each term, also for nonnegative weights by a limit. Rational
separation gives precisely the stated hull, the sum of the convex
hull of the generators and the monoid cone. Clearing denominators
puts a power of each selected monomial in the corresponding power
of the ideal. Sums follow by taking integral closure of the Rees
algebra and comparing homogeneous degrees. The zero ideal is
immediate.
\end{proof}

The closure statements have two independent limits. First, \(A\)
must still be normal off \(V(a)\) for it to be normal. For odd
\(p\), take \(A=\mathbb F_p[u^2,u^3]\), \(a=u^2-1\).
Each truncation recovers \(u=u^3/u^2\), and the completion
splits into two series rings in \(a\) by the two simple roots of
\(U^2-1\). Two copies of \(\mathbb Z_p[[t]]\) with \(g=0\)
give a chart, while \(u\) is missing at the cusp by its linear
term. Secondly, the assertions of normality in \(K\) and the
closure formula there for any nonzero monomial ideal require
relative algebraic closedness of \(\operatorname{Frac}A\) in \(K\).
Indeed multiply any algebraic element by a common denominator to
make it integral, then by a nonzero ideal element to make it
integral over the ideal. Conversely all integral elements are
algebraic. For \(A=\mathbb F_p[x]\), \(a=x=v^2\) and
\(K=\mathbb F_p(v)\) one has \(xv\) integral over \((x)\)
but outside the fraction field.

For every face the ideal of its complement is prime, since the
induced graded ring is the face algebra over \(H\). The minimal
primes of the boundary are therefore precisely the complements
of facets. At such a prime the localized sharp monoid is
\(\mathbb N\) by saturation. The prime is generated there by a
character of primitive facet value one, so the order on the
whole lattice is that facet form. Verticality means positivity
on \(\alpha\). At a generization off \(V(a)\) where the boundary
is strict crossings, the remaining components have prime
parameters. These are factors of a power of \(x^\beta\) locally.
To see that their orders are separately realized by old characters,
let \(F_1\) be the new unit face. The ideal of its complement
defines a further generization below the given prime, and the
localized characteristic there is \((Q+F_1^{\rm gp})/F_1^{\rm gp}\).
Indeed factors of a monomial at that prime can be computed by
clearing a denominator outside the face ideal and using the
weight filtration of Lemma~\ref{mx:admono} after localization.
Here are details of this last observation. For any integral weight
vanishing precisely on \(F_1\), the same finite ideal computations
give the associated graded ring over the face quotient with a
basis indexed by the sharpened monoid after inverting \(F_1\).
Each degree is finite in that monoid. Further localization at a
prime containing the complement simply localizes the coefficients
by the images of the denominators in degree zero. The filtration
is separated there. Thus the initial form argument of
Proposition~\ref{mx:adnormal} applies directly at the generization.
It follows that the surviving sharp monoid is free. Representatives
\(t_i\in Q\) of its basis have facet orders \(\delta_{ij}\) on
the surviving components, are pairwise nonassociated prime elements
under the character map and generate every monomial modulo face
units. Their product defines the reduced boundary there.

\subsection{Cancellation under enlargement}

\begin{proposition}\ResultNode{Proposition}\label{mx:adclass}
Put \(A'=A[x^{Q'}]\). Then \(D\to A'\) is an isomorphism near
\(V(a)\) in \(\operatorname{Spec}D\), and \(A'\) has the enlarged
adic chart. Let \(R\subset R'\) be local rings of \(A,A'\) with
\(a\) a nonunit in \(R'\). In a reduced sum over \(R\), group the
terms whose characters become associates in \(R'\). Dividing
each such group by one of its characters gives an element nonzero
on the new stratum.
\end{proposition}

\begin{proof}
After inverting the interior monomial the map from \(D\) is an
isomorphism. Multiplication by that monomial is injective at
the points in question by the Tor calculation in
Lemma~\ref{mx:admono} applied to the new presentation and the
principal monomial quotient. Thus the kernel vanishes there,
and all truncations are unchanged.

Write \(F'\) for the unit face of \(Q'\) and \(F_1=F'\cap Q\).
The latter may be larger than the old unit face. If \(J\) is the
prime of \(R\) generated by the complement of \(F_1\), the tensor
calculation identifies the new stratum ring with a localization of
\[
 (R/J)[1/x^{F_1}]\otimes_{\mathbb Z[F_1^{\rm gp}]}
                              \mathbb Z[(F')^{\rm gp}].
\]
This is a Laurent polynomial extension before final localization
by primitivity of the face lattices. Within one group the exponent
differences belong to \((F')^{\rm gp}\) by the two divisibility
tests. Split them further modulo \(F_1^{\rm gp}\). Within any
one part translate the exponents by a common vector into \(F_1\)
by clearing finitely many face denominators. They remain an
antichain over \(R\), so the translated sum is nonzero modulo
\(J\) by Proposition~\ref{mx:adnormal}. The resulting Laurent
coefficients are nonzero and multiply distinct Laurent characters.
Localization preserves this nonvanishing.
\end{proof}

\subsection{The open set away from the completion}

Write \(R=A[1/a]\), \(B'=R[x^{Q'}]\), let \(T,T'\) generate
\(Q,Q'\), and denote their cones by \(C,D'\). Mark the facet forms
of \(C\) negative somewhere on \(T'\). Say that a face of \(D'\)
passes the test if the sum of the members of \(T\) on it is
strictly positive on every marked form. Put
\[
 J_m=(x^g:g\in T,\ m(g)>0),\qquad
 J_G=(x^g:g\in T\setminus G),
\]
for facet forms \(m\) and faces \(G\) of \(D'\), respectively.
Allow the whole cone as a face. These tests do not require
independence of the characters or an adic chart.

\begin{proposition}[Denominators]\ResultNode{Denominators}\label{mx:adopen}
Consider the following two conditions.
\begin{enumerate}
\item Some \(q\in Q\) satisfies \(Q'\subset Q+\mathbb Z\alpha+
\mathbb Z q\) and \(-q\in Q'+\mathbb Z\alpha\).
\item Some \(j\in Q\) clears \(Q'\), meaning
\(Q'\subset Q+\mathbb Z j\), and at every prime of \(R\)
there is a \(\gamma\in Q\) with \(\gamma-j\in Q'\)
and \(x^\gamma\) outside that prime.
\end{enumerate}
They are equivalent, respectively, to passing the test for
\[
 D'\cap\bigcap_{m(\alpha)=0}\ker m,\qquad
 D'\cap\bigcap_{J_mR\ne R}\ker m.
\]
The first implies the second, which gives \(B'=R[1/x^j]\).
They agree on an adic chart having a point of \(V(a)\) where
only the units of \(Q\) map to units.
\end{proposition}

\begin{proof}
Adding large multiples of a monoid element clears exactly the
facet inequalities positive on that element. Thus a clearing
\(j\) is precisely one positive on all marked forms. The first
condition puts \(q\) on the first face and requires that
\(\alpha+q\) clear. Since \(\alpha\) lies on this face, the sum
in the test works for \(q\) whenever a choice exists.

At a prime of \(R\) take \(s\) the sum of the old generators
mapping to units there. The least face of \(D'\) containing \(s\)
is cut out by the \(m\) with \(J_m\) in the prime. A possible
\(\gamma\) is in this face and so is its summand \(j\). Conversely
if \(j\) belongs to it, take \(\gamma=Ns\) for large \(N\).
Intersect the faces over all primes to obtain the second test,
again using the sum on the face as a witness. Since
\(x^\alpha\) is a unit on this open, the second face contains
the first. The \(x^\gamma\) generate the unit ideal on the open,
giving \(1/x^j\) in \(B'\) by division. Conversely the clearing
property suffices for inclusion in the localization. At a point
as in the last assertion, some power of \(a\) belongs to the
ideal of these \(\gamma\)'s in \(A\), hence \(N\alpha-j\in Q'\)
for some \(N\) by Lemma~\ref{mx:admono}. Take \(q=j\).
\end{proof}

If \(j\) may vary locally on \(\operatorname{Spec}R\), the exact
test is \(J_GR=R\) for every failing face \(G\), by considering
the least face at each prime. If the opens of choice must cover
\(\operatorname{Spec}A\), imposing the unit requirement only off
\(V(a)\), the exact test is
\[
 \sum_{m\in U}(J_m:a^\infty)=A
 \quad\text{whenever}\quad D'\cap\bigcap_{m\in U}\ker m
                         \text{ fails}.
\]
Indeed after localizing at a prime of \(A\) the second face uses
exactly those \(m\) whose contracted ideals \(J_mR\cap A\) are
in that prime. The finitely many exclusions persist on a common
principal open.

Restricting the varying test further to contractions from \(B'\)
requires just \(K_0B'=B'\), for \(K_0=(x^j:j\text{ clears})\).
Indeed \(x^\gamma=x^j x^{\gamma-j}\), and conversely one may take
\(\gamma=j\) when \(x^j\) is a unit. This gives an open immersion
with image \(D(K_0)\) by localization. The exact criterion for
an open immersion is
\[
 I B'=B',\qquad I=\bigcap_{h\in T'}\{f\in R:f x^h\in R\}.
\]
The same localization proof gives image \(D(I)\). Necessity follows
by clearing denominators of the generators in the common local
rings. Consequently normality and regularity off the divisor
pass to this open even under the last criterion. With a chart and
normal \(R\), Proposition~\ref{mx:adnormal} then gives normality
of the entire enlarged ring.

\begin{example}[Strictness of the tests]\ResultNode{Strictness of the tests}\label{mx:adstrict}
Use four orthant coordinates for \(p,y,z,w\) over
\(\mathbb Z_p[y^{\pm1},z,w]\) with \(\alpha=e_1\). Adjoin
\(e_3-e_2,-e_4\), obtaining the saturated monoid given by
\(v_1,v_3,v_2+v_3\ge0\). Take \(j=e_2+e_4,\gamma=e_2\).
The first test fails since its face kills the second and third
coordinates. This is an adic chart by completing the polynomial
model with \(y\) inverted and imposing \(t=p\).

For a local choice without a simultaneous choice take the orthant
\(Q'\) with coordinates for \(T,Y,Z,p\), and cut out \(Q\) by
\(u+v\ge w\) in the first three positions. Over
\(\mathbb Z_p[T,Y,Z,1/(T+Y)]\) the monoid algebra in these
three positions after localization contains \(Z\), by adding
\(TZ,YZ\) and dividing by \(T+Y\). Thus completing the localized
monoid model and imposing \(\chi^{e_4}=p\) again gives an adic
chart. Take \(j=\gamma=e_1,e_2\) on the two opens for \(T,Y\).
The primes \((T),(Y)\) force a simultaneous \(j\) to have first
and second entries zero, so it cannot clear \(e_3\). For a proper
extension add an independent polynomial variable, invert it
upstairs, and add its basis vector to each local \(j\).

For the last two implications take \(A=k[t,z,s]\), \(a=s\),
and cut the orthant in three variables by \(u\ge v\) on the
first two. Send the basis to \(t^2,1/t,s\). Then \(B'=R[1/t]\)
and \(x^{e_1}\) clears and is a unit there. But at \((t)\) a
candidate \(\gamma\) would have \(\gamma_1\ge j_1>j_2\ge0\)
and \(2\gamma_1-\gamma_2>0\). Sending the basis instead to
\(tz,1/z,s\) gives \(B'=R[1/z]\). The prime \((t)\) is now
in the image yet every clearing monomial vanishes there.
\end{example}

\subsection{Thresholds on an actual scheme}

Return to the finite Zariski log regular setting of
Lemma~\ref{mx:log} over the Cohen base. For a point \(z\) write
\(P_z\) for its characteristic and
\(\sigma_z=\operatorname{Hom}(P_z,\mathbb R_{\ge0})\).
The face calculations identify strata generalizing \(z\) with
faces of \(\sigma_z\). Indeed inverting a monoid face and killing
its complement gives the stratum of its annihilator face in
\(\sigma_z\). The complement ideal is prime, so only one such
generic point occurs locally. This also identifies every
generization cone with the corresponding face, with lattice
saturated in its span. Off \(V(\pi)\) use the same calculation
with crossing parameters. Evaluation on the primitive rays has
finite index in the lattice of all tuples exactly for a simplicial
cone, and index one exactly at a crossing, by dualizing the
matrix of primitive vectors. A finite affine cover and finitely
many components of each face locus give finitely many strata.

For a monomial centre with generators \(\Gamma\) including
\(n\alpha\) in exponent notation, the normalized \(j\)-chart uses
\[
 Q_j=\operatorname{Sat}_L\bigl(Q+\sum_{q\in\Gamma}
                         \mathbb N(q-j)\bigr).
\]
In fact the adjoining is integral over the ordinary chart by
taking powers, and normal by Propositions~\ref{mx:adnormal}
and~\ref{mx:adopen} with \(q=j\) in the first denominator test.
The interior monomial is still interior. Thus all boundary
characters upstairs come locally from fractions of old ones.

Here is a useful strengthening of monomial descent, including
ideals that have not been closed integrally.
\begin{proposition}\ResultNode{Proposition}\label{mx:adpush}
Direct image under a log blowup, and contraction to regular
functions from an open, take coherent admissible monomial ideals
to such ideals. An integrally closed admissible ideal becoming
invertible on a log blowup is monomial.
\end{proposition}

\begin{proof}
In a reduced sum downstairs, group the characters becoming
associates at a point upstairs whose local ring contains the
original one. Proposition~\ref{mx:adclass} puts the grouped
coefficients outside the stratum ideal, also for a generization
of the old centre. Choose minimal classes for divisibility.
Absorb higher terms into them, which changes their coefficients
only by elements of the stratum ideal. The reduced sum test now
forces all minimal classes, hence every term, into any monomial
ideal containing the sum. Off the divisor admissibility suffices.

For proper direct image apply this over the fibre. Each selected
character belongs on a neighbourhood of that fibre and hence
over a neighbourhood of the original point by properness.
For contraction from an open apply it to all generizations in
the open. A character defined nearby and belonging to the ideal
at these generizations belongs on the open after shrinking,
since none of the finitely many generic points of the failure
locus there specializes to the point. Coherence follows from
quasi-coherence and Noetherianity, using that the direct image
of the structure sheaf under the proper modification of a normal
scheme is the structure sheaf. A common boundary power exists
by quasi-compactness. For the last assertion the extended ideal
is monomial because its generators locally divide boundary powers,
and the original ideal is its direct image by the valuative
criterion \cite[Proposition 6.8.4]{frHS} and properness.
\end{proof}

\begin{proposition}[When a weight gives precisely a star]\ResultNode{When a weight gives precisely a star}\label{mx:adstar}
At a vertical stratum \(\eta\) choose an integral weight \(v\) in
the relative interior of \(\sigma_\eta\) of dimension at least two.
Write \(v=c v_0\) with \(v_0\) primitive. At specializations \(z\)
use the ideal \(I_N\) of monomials with \(v\ge N\), for an integer
\(N>0\), elsewhere the unit ideal. Put
\[
 S=v(P_\eta),\quad N'=\min(S\cap[N,\infty)),\qquad
 D=\operatorname{lcm}_{z,e,\ v(e)>0} v(e),
\]
where \(e\) runs over primitive extreme vectors of
\(\sigma_z^\vee\) at those specializations.
Then \(I_N\) is coherent, admissible and integrally closed. Its
normalized blowup gives exactly the star of \(v_0\) if and only
if \(D\mid N'\). The least integer all of whose positive multiples
work is \(D\) for \(D>c\), and one otherwise. In contrast the test
for \(\overline{I_N^n}=I_{nN}\) for every \(n\ge1\) is \(D\mid N\).
\end{proposition}

\begin{proof}
At \(\eta\) the ideal is the valuation ideal of \(v\).
Contract this inequality to all opens meeting the closure of
\(\eta\), taking the unit ideal elsewhere. On an affine meeting
that closure this contracts a valuation ideal from the local
ring, hence gives a coherent ideal by localization, with support
exactly that closure since the centre is \(\eta\). In a reduced
expansion at a specialization, Proposition~\ref{mx:adclass} for
the identity enlargement gives the termwise test at \(\eta\)
as in Proposition~\ref{mx:adpush}. This proves the claimed
description and integral closedness. Verticality gives
admissibility. The localized characteristic maps onto \(P_\eta\),
so \(S=v(P_z)\) throughout and \(\gcd S=c\).

The real cut \(\sigma_z^\vee\cap\{v\ge N'\}\) has vertices
\(N'e/v(e)\) on the indicated rays. If integral it is precisely
the Newton polyhedron by its recession cone. Its normal cone
for minima at any generator \(j\) is the join of
\(\sigma_z\cap j^\perp\) with the ray of \(v_0\) when
\(v(j)=N'\), and the old face alone otherwise, by the active
inequalities. This is the star. A cone with relative interior
in the old interior joins the new ray to an old face missing
at least one ray of \(\sigma_\eta\). Thus at any point above
\(z\) the old component orders are exactly those of the stratum
of this face and the sole additional order restricts to \(v/c\).
That stratum generalizes the point on both models, since the
old face is unchanged. It does not specialize to \(\eta\), and
the new order cannot be an old component as it lies in the
interior of a face of dimension at least two.

Conversely every vertex of the actual Newton polyhedron gives
an actual point over \(z\). Its full-dimensional normal cone gives
a sharp \(Q_j\), and one can send all nonconstant characters
to zero over the old residue map in the tensor presentation of
Proposition~\ref{mx:adclass}. Take a centred chart here. Hence
even just the asserted component description forces every facet
normal of the polyhedron to be old or on the new ray, since every
facet contains a vertex. Every old ray has minimum zero, as its
dual facet contains a lattice point of positive \(v\)-value,
which can be multiplied up. The minimum of \(v\) is \(N'\).
The facet inequalities force the entire real cut above and thus
integrality of its vertices. This proves the first test.

If \(D=c\) it always passes. Otherwise \(S/c\) contains all
large integers, as is seen modulo any positive member by taking
one representative of each residue in the generated subgroup,
which is the whole group. Thus if all multiples of \(M\) work,
\(D/c>1\) divides \(\lceil kM/c\rceil\) for all large \(k\).
Consecutive differences would take two consecutive values unless
\(c\mid M\), so \(D\mid M\). Finally ideal powers dilate Newton
polyhedra. When \(D\mid N\) this proves the power identity by
Proposition~\ref{mx:adnormal}. Otherwise some nonintegral vertex
of the real cut at \(N\) is missing from the lattice hull, but
its multiple by \(D/\gcd(D,N)\) is integral, contradicting the
identity in that degree.
\end{proof}

One can equivalently begin the procedure of Lemma~\ref{mx:log}
with a nonsimplicial face minimal among such faces, taking the
sum of its rays. Each changed cone is the join to an independent
ray of an unchanged face. If nonsimplicial, it contains that
nonsimplicial face properly. Hence the finite set of minimal
nonsimplicial strata strictly decreases. In the subsequent
determinant step every new face index divides a replacement
determinant by injection on lattice quotients. Thus one may
count all strata of largest index. Finally, disjointness of two
listed horizontal components of one label off the vertical divisor
suffices for disjointness on the final crossing model. Otherwise
their two parameters generate a prime avoiding the vertical
monomial, contrary to that disjointness.
\section{Integral support functions on all~characteristic~cones}
\label{eq:labelled}

A finite family of stars allows one common denominator, as in
Lemma~\ref{mx:log} and Proposition~\ref{mx:adstar}.
Example~\ref{mx:noncompact} precludes such an argument on a
general locally Noetherian scheme. Two questions survive.
Can one logarithmic blowup give a Zariski log structure?
Can one give a regular scheme if the initial log scheme is log regular?
We prove the conclusions of Nizio{\l}
\cite[Theorems 5.4 and 5.10]{frN} by two compatible choices on
\emph{all} lattice cones. The first separates the different
occurrences of a face, the second controls the lattice index
while keeping prescribed integral heights. A prescribed ideal
can force two steps in the second problem.

Throughout, cones are pointed rational polyhedral, with lattice
\(N\) in their span, \(M=N^\vee\), \(N_E=N\cap\operatorname{span}E\).
A height is a nonnegative minimum of finitely many integral linear
forms. Its fan consists of the maximal linearity cones and their
faces. Restriction of heights to faces restricts these fans.
Indeed any active locus of a form, even a redundant one, is a
face of a maximal domain. Use a maximal slope active at a
relative interior point of the locus. Its difference from the
form is nonnegative on the locus, hence zero throughout, and
equality cuts out exactly the locus on that maximal domain.
The same argument after restriction gives the claim.

We use twice the following elementary comparison. On a finite
polyhedral union, for continuous homogeneous piecewise-linear
\(a,b\) with finitely many pieces, \(b\ge0\), and \(a\le0\)
where \(b=0\), one has \(a\le Cb\) for some \(C\). Test on
generators of a common subdivision. In particular, on a finite
fan defined by a rational concave function \(g\), one can insert
compatible concave refinements on each cone with piecewise-linear
function \(a\) by taking \(Tg+a\) for \(T\) large. For a maximal
cone and a refined piece in it the slope of \(g\) strictly
majorizes \(g\) at every outside ray, so dominates any error
from extending the slope of \(a\). On that maximal cone the
comparisons are exactly those of \(a\). This works simultaneously
for a finite family. In a succession of stars we thus use the
rational functions \(\max\{t\ge0:x-tu\in C\}\) of
Lemma~\ref{mx:log} at the new centres \(u\), with zero on cones
missing them. We clear denominators only for such finite auxiliary
constructions, keeping track of where they vanish.

\subsection{Separating identified rays}

\begin{theorem}\ResultNode{Theorem}\label{eq:raylabels}
There is a choice of heights commuting with face restrictions
and lattice isomorphisms such that in every cone of the resulting
fan the rays have distinct labels
\[
          \rho\longmapsto [E_\rho,N_{E_\rho},\rho],
\]
the isomorphism classes using the smallest original face
containing the ray. Consequently any composite of original
face identifications taking one face of a subdivision cone
to another face of the same cone fixes the face pointwise.
\end{theorem}
\begin{proof}
Induct on dimension, transporting from representatives of
isomorphism classes. The group \(G\) of lattice automorphisms
of \(\sigma\) is finite by permutation of the primitive rays.
For the zero cone use \(\{0\}\). On each cone choose a finite
invariant list \(A\subset M\) defining the minimum. For
\(h\in G,\ p\in A\) set
\[
 D_h(p)=\{u\in N_{\mathbb R}:(p'-p)(u)\ge0
                   \text{ for }p'\in A,\ p'-p\in(h-1)M\}.
\]
Say \(p\) separates for \(h\) if \(u,hu\in D_h(p)\) forces
\(hu=u\). Our extra induction requirement is separation whenever
\(p\) is active both at \(x\) and \(hx\) for some
\(x\in\operatorname{relint}\sigma\).
This test on the entire vector space will pass through rounding
precisely because the differences used belong to the integral
image of \(h-1\).

\paragraph{Extending one face.}
Fix \(E<\sigma\), stabilizer \(K\), lattice quotient
\(\pi:N\to Q=N/N_E\) and a \(K\)-equivariant rational section
\(s\) obtained by averaging. Write \(r=1-s\pi\).
We need a smooth complete \(K\)-fan on \(Q_{\mathbb R}\) refining
the arrangement of a dual basis, its translates and all their
pairwise differences. The negative sum of the absolute values
of these forms gives the chamber fan. Subdivide barycentrically
by stars in descending dimension at sums of primitive generators.
The cones correspond to flags, so coloring by dimension separates
the rays in each cone. Resolve by the index procedure of
Lemma~\ref{mx:log}, choosing minimal nonsmooth faces. The colors
force each stabilizer to fix the face pointwise and prevent two
distinct translates occurring in the same cone. Thus one can
star each orbit simultaneously, using one fresh color.
Sum translates of the resulting rational concave function and
clear denominators, preserving all strict bends. Add a large
invariant linear form strictly positive on
\(\pi\sigma\setminus0\), obtained by summing translates of a
form exposing \(E\). This gives an integral concave function
\(g\) defining exactly this fan and positive there.

For a primitive ray \(v\) of this fan choose an integral lift
\(\hat v\) and put \(a_v=\hat v-sv\). For each \(m\in A_E\)
extend
\[
 \epsilon_m(v)=\lceil m(a_v)\rceil-m(a_v)
\]
linearly on each cone. The choice is independent of lift and
equivariant in \(m\). Take \emph{all} integral forms \(p\)
satisfying
\[
       p|_{N_E}=m,\qquad
       p(sv)\ge T g(v)+\epsilon_m(v)\quad\text{on every ray}.
                                                        \tag{1}
\]
This list \(P_{m,T}\) is finite since the rays positively span.
For large integers \(T\) its minimum equals
\[
          m(r x)+Tg(\pi x)+\epsilon_m(\pi x).
                                                        \tag{2}
\]
Indeed impose equality on one maximal cone. On the lifted
generators the values are \(Tg(v)+\lceil m(a_v)\rceil\),
integral on a basis complementary to \(N_E\) by smoothness.
All outside inequalities follow from strict majorization by the
slope of \(g\), for a common large \(T\).

\paragraph{Preserving separation.}
Let \(h\in K\) and suppose \(m\) separates for \(h|_E\).
Then for large \(T\) every \(p\in P_{m,T}\) separates for \(h\)
using the union of the lists (1) over \(A_E\).
Otherwise take counterexamples with \(T\to\infty\). Pass to a
subsequence on which \(ps/T\) tends to a form \(q\ge g\),
possible by positive spanning. Its contact set is a fan cone
\(\eta\). Indeed \(q\) is a convex combination of the maximal
slopes by separation, with equality on the intersection of the
domains of slopes occurring with positive coefficients.
The slack in (1) tends to infinity on every ray outside \(\eta\).

For each dual basis form sort its cyclic \(h\)-orbit in order
of increasing value on a chamber containing \(\eta\). Collect
the successive differences in a list \(\mathcal L\). They are
nonnegative on \(\eta\) and lie in \((h-1)Q^\vee\).
If all are nonnegative both at \(z\) and \(hz\), the two
sorted lists have identical multisets and agree termwise, so
\(hz=z\). Their sum \(w\) is strictly positive on every moved
ray of \(\eta\). For every \(\ell\in\mathcal L\) the form
\(p+\pi^*\ell\) belongs to \(P_{m,T}\) eventually, by slack.

For \(m'\in A_E\) with \(m'-m\in(h-1)N_E^\vee\) lift that
difference to \(\delta\in(h-1)M\) by lifting a preimage.
On fixed rays \(v\), \(\delta(sv)=0\) and the roundings agree
since \((m'-m)(a_v)=\delta(\hat v)\) is integral.
On moved rays of \(\eta\), a fixed large integer \(L\) gives
\(\delta(sv)+Lw(v)\ge\epsilon_{m'}(v)-\epsilon_m(v)\).
Thus \(p+\delta+L\pi^*w\in P_{m',T}\) eventually.
The inequalities defining \(D_h(p)\) at \(u,hu\) now force
\(h\pi u=\pi u\) by sorting. All added differences vanish on
\(s\pi u\), so the second set of comparisons gives
\(r u,h r u\in D_{h|_E}(m)\). This forces \(hu=u\),
the required contradiction.

\paragraph{Combining the faces.}
In view of (2) the minimum for \(E\) is \(F_E=B_E+T_E b_E\)
with
\[
 B_E=\min_m(mr+\epsilon_m\pi),\qquad b_E=g\pi.
\]
On \(\sigma\), \(b_E\) vanishes precisely on \(E\), where
\(B_E=f_E\) is the prescribed height. Transport all choices
along orbits. In increasing order of face dimension take
\(T_E\) sufficiently large, constant on orbits, subject to
the preceding bounds and the following comparisons.
\begin{enumerate}
\item Require \(F_E\ge0\) and \(F_E\ge f_D\) on every proper
face \(D\), strictly on \(D\setminus E\) for the latter.
The comparison at the start applies by compatibility on
\(D\cap E\).
\item For \(hE\ne E\) put \(D=E\cap h^{-1}E\).
Require \(2F_D(x)<F_E(x)+F_E(hx)\) off \(D\). Use
\(b_E(x)+b_E(hx)\), since on its zero set
\(F_D(x)=B_E(x)=B_E(hx)\).
\item For \(h\in K,\ m\in A_E\), let \(C\subset\sigma\)
be the locus where \(m\) realizes \(B_E\) at both \(x,hx\).
This is a finite polyhedral union independent of \(T_E\).
Its intersection with \(E\) is convex. If the intersection
misses \(\operatorname{relint}E\), it lies in some proper
face \(D<E\), by summing witnesses outside the facets.
Require \(F_D<F_E\) on \(C\setminus E\), using
\(F_D=B_E\) on \(C\cap E\).
\end{enumerate}
Take all lists together and their minimum. The first comparison
ensures the prescribed boundary values. If a form from \(E,m\)
is active at \(x,hx\) in the relative interior, the second
comparison and invariance force \(hE=E\). The third forces
simultaneous activity of \(m\) at some \(y,hy\) in the relative
interior of \(E\). Thus induction and the extension calculation
give separation, which persists on enlarging the list.

Finally, in any maximal domain take one active form from \(E\).
All original-boundary rays in that domain lie in \(E\) by the
first comparison. Their labels are distinct by restriction and
induction. Equal labels among interior rays would identify them
by some \(h\in G\), impossible for distinct rays by separation.
The labels persist on restriction, and an identification fixing
a ray fixes its primitive generator. This proves the last claim.
\end{proof}

\subsection{The overlap test}

There is a point to check in the descent criterion of
\cite[Proposition 2.8, p.~5, and Theorem 5.4, p.~19]{frN}.
Triviality of all automorphisms of each geometric characteristic,
even without requiring them to fix the Zariski characteristic,
does not suffice for descent.

\begin{example}[Two generizations at a node]\ResultNode{Two generizations at a node}\label{eq:node}
Over \(\mathbb Q\) let \(X\) be \(y^2=x^2(1+x)\) with \(1+x\)
inverted, and \(V=D(x)\) with coordinate \(t=y/x\). Take the
\'etale cover \(U\) adjoining \(s^2=1+x\) and inverting \(s+1\).
The node has just one lift. Over \(V\) the two sheets are
\(s=\pm t\). Put \(u=(x+y/s)/2,\ v=(x-y/s)/2\). Then
\(uv=0,\ u+v=x\), with \(D(u),D(v)\) the two sheets.

On \(U\) use the sharp saturated chart
\[
 P=\{(a,b)\in\mathbb N^2:b\equiv2a\bmod5\}
\]
sending the two axis generators \((0,5),(5,0)\) to \(u,v\)
respectively, and all interior points to zero. This is a
homomorphism by \(uv=0\). On \(V\) use the chart sending
\(1\in\mathbb N\) to zero. The two identifications, written
as characteristic and unit, are
\[
       (a,u^{(b-2a)/5}),\qquad (b,v^{(a-3b)/5}),
\]
since after inverting the corresponding axes the generators
modulo units are \((1,2),(3,1)\). The diagonal of the fibre
square is open and closed, and its complement lies over \(V\).
Thus identity there on the diagonal and comparison via \(V\)
give descent data, including the cocycle condition.

The primitive dual generators at the node are the two coordinate
projections, which cannot be interchanged since \((2,1)\notin P\).
The other characteristics are \(\mathbb N\). But a Zariski
section represented by \((a,b)\) at the node must give the same
generic value on both sheets, so \(a=b\). Indeed any \'etale
neighbourhood witnessing the equality of germs has open image
meeting both generic branches. In particular \((1,2)\) cannot
descend.
\end{example}

\begin{theorem}[One blowup giving Zariski descent]\ResultNode{One blowup giving Zariski descent}\label{eq:zar}
On locally Noetherian schemes with fine saturated \'etale log
structure, a coherent log ideal can be chosen compatibly with
strict base change so that the saturated log blowup has Zariski
log structure.
\end{theorem}
\begin{proof}
Use Theorem~\ref{eq:raylabels}. On an \'etale chart centred at a
geometric point, take its sharp characteristic \(P\) as chart.
Indeed invert the face of units at the point, after shrinking.
The sharp group is free by saturation, so split the quotient on
groups. Lifts differ by units, so the splitting restricts to the
sharp monoid and the unit factor can be dropped. On this chart
each characteristic cone is a face of
\(\sigma=\operatorname{Hom}(P,\mathbb R_{\ge0})\), with the
induced lattice, by inverting a face and sharpening.

Use all majorants of the height in \(P\), as in
\cite[Lemma 3.12 and Theorem 4.7]{frN}. The proof in
Lemma~\ref{mx:log} by lifting and adding an exposing form gives
exact restriction to each face. Thus the finitely generated
ideals agree on geometric stalks of overlaps by isomorphism
invariance. They glue and commute with strict base change.
On the ratio chart at \(a\) one adjoins \(b-a\) for all other
generators and saturates in \(P^{\rm gp}\), then pulls back.
This computes the saturated log blowup even on a nonregular
base, without any normality assertion about the underlying
scheme. The dual cone is the active locus of \(a\). Hence every
geometric characteristic cone upstairs identifies with a face
of a subdivision cone via the map to the base, with the induced
lattice by sharpening. This calculation too is stable under
strict pullback.

Each upstairs ray now has an intrinsic label in the cone at
its image. On a ratio chart centred as above shrink around
a chosen upstairs point so that generators invertible there
remain invertible. At every geometric point of the resulting
neighbourhood both characteristic maps are restrictions to
faces. Thus each surviving primitive vector and its label are
unchanged. Represent a characteristic germ by a chart element
and record its values on primitive rays indexed by label.
Every point uses the restriction of this same table to the
labels present there, which determine a characteristic element
uniquely since the rays span. Consequently both pullbacks agree
at \emph{every} geometric stalk on the fibre square over the
open image. This descends the section of the characteristic.

The lifts to the log structure are an \'etale
\(\mathcal O^\times\)-torsor by cancellation, hence Zariski
locally trivial by \cite[Tag \stacks{03P8}]{Stacks}. If two
Zariski representatives agree in the geometric characteristic,
the unique unit relating them on an \'etale neighbourhood
descends on its open image. Thus the characteristic of the
Zariski restriction maps bijectively to the geometric one
on stalks. On pulling back to the \'etale site the comparison
is also an isomorphism on units, hence on log structures.
\end{proof}

\section{Resolution with prescribed integral~boundary~values}
\label{eq:integralext}

The analogous problem for smoothness involves an extra index.
A ray primitive modulo a face may have no invariant integral
lift. We first isolate what a fixed lift buys, then construct
a simultaneous choice of heights which works without it.

\begin{theorem}[Extension over an unsplit boundary]\ResultNode{Extension over an unsplit boundary}\label{eq:prescribedheight}
On the proper faces \(E\) of \(\sigma\), let compatible heights
with smooth fans be prescribed. They extend unchanged to a
height with smooth fan. For invariance under a finite group
\(G\) preserving these data it suffices that for every \(E\)
and \(H\le G\) preserving \(E\),
\[
                       N^H\longrightarrow(N/N_E)^H
                 \quad\text{be onto}.                     \tag{3}
\]
This holds if \(N_E\) has a basis permuted by \(H\).
\end{theorem}
\begin{proof}
In a permuted basis write the difference of an averaged lift
and its original integral lift. The fractional parts of these
coordinates are constant on orbits, since translating the
difference changes it by a lattice element. Subtract these
fractional parts from the average. This is a fixed integral
lift.

We give a relative form of the lattice index argument of
Saint-Donat as used in \cite[Theorems 5.6 and 5.8]{frN}.
Write \(B*S\) for the direct sum of \(B\) and the cone spanned
by vectors \(S\) independent modulo \(\operatorname{span}B\).
Cone off the original boundary by the primitive generator
on the sum of the primitive rays. Every cone is now \(B*S\),
with \(B\) an old proper face and \(S\) primitive interior
generators, given invariant colors distinct in each cone.
We seek index one in
\[
 i(B*S)=[N_{B*S}:N_B+\textstyle\sum_{u\in S}\mathbb Zu].
\]
Choose a maximal cone of index greater than one with \(\dim B\)
largest among them. Modulo \(N_B\) take a nonzero lattice point
\(\sum b_u\bar u,\ 0\le b_u<1\). Use the face
\(C=B*\{u:b_u>0\}\). Every maximal cone containing \(C\) has
index greater than one, since the same expression still has
strictly fractional coefficients modulo its old face, by
independence. Hence its old face is exactly \(B\).

The stabilizer of \(C\) fixes each displayed \(u\) by colors.
Lift the point integrally and invariantly by (3), and add a
sufficiently large multiple of an invariant interior lattice
point of \(B\) so the component in \(B\) lies in its relative
interior. The primitive generator on this ray has coefficients
in \((0,1)\) for the displayed \(u\). This is a new interior
ray. Distinct translates of \(C\) cannot occur together in one
cone, by equality of the old faces and uniqueness of colors.
Star the orbit, using one fresh color. Each affected maximal
cone has children of two kinds. Replacing a displayed \(u\)
decreases the index by the determinant formula. Replacing \(B\)
by a facet decreases its dimension and preserves independence
since the chosen component is interior. The pair of dimension
and index decreases lexicographically along each branch. Finite
branching implies termination.

The same procedure works on a finite fan starting with a
subfan to be left intact, when the fixed lifts and colors
needed in this argument exist. Star all cones outside the
subfan in decreasing dimension at sums of primitive generators.
On a ray take its primitive marking. The resulting cones are
\(B*S\) with \(B\) in the preserved subfan and new rays indexed
by flags, colored by dimension. Here the old part of each
cone is its intersection with the preserved support. Apply
the index reduction just proved in the lattice of each span,
using (3) in the ambient lattice since the chosen class has
a representative in that span. At every step the old part
remains the same or shrinks. When vertices of the original
fan have distinct invariant colors within cones, the stabilizer
of \(B\) acts trivially on \(B\), so (3) holds by the first
paragraph.

Back on \(\sigma\), the interior stars give a rational defining
function zero on its boundary. Average and clear denominators
to get an invariant height \(g\). On each final cone \(B*S\)
extend \(f_B\) by zero on \(S\), obtaining a piecewise-linear
function \(a\). The index one property makes its slopes
integral and the inserted cones smooth. These prescriptions
agree on faces. The comparison at the start of
\S\ref{eq:labelled} gives the height \(Tg+a\) for large integral
\(T\), with all old values unchanged.
\end{proof}

Taking representatives by dimension yields a choice compatible
with face maps and all isomorphisms on any face-closed class
satisfying (3) for its full automorphism groups. One can take
zero on every smooth cone. Below we remove (3) for this choice
problem. For the extension of \emph{given} heights the following
small cone gives a sharp distinction.

\subsection{The exact threshold for a triangular prism}

\begin{proposition}\ResultNode{Proposition}\label{eq:prism}
In the lattice of integral solutions of
\(a_1+a_2+a_3=b_1+b_2\) take the nonnegative cone, with
\(G=\mathfrak S_3\times\mathfrak S_2\) permuting the two
lists. Prescribe zero on \(b_j=0\), and on \(a_i=0\)
prescribe \(k\min(a_p,a_q,b_1,b_2)\), where
\(\{i,p,q\}=\{1,2,3\}\) and \(k\) is a positive integer.
These compatible heights with smooth fans have an invariant
extension with smooth fan exactly for \(k\ge3\).
\end{proposition}
\begin{proof}
Write \(r_{ij}\) for the ray generator with \(a_i=b_j=1\),
other entries zero. On \(a_i=0\) the fan cones off the square
from \(s_i\) with remaining coordinates all one. For example
if \(b_1\) is minimal the coordinates on \(s_i,r_{p2},r_{q2}\)
are \(b_1,a_p-b_1,a_q-b_1\), giving smoothness by symmetry.
The triangles are smooth, and all intersections have height zero.

At \(s_3\) use lattice coordinates
\[
   x=a_1-b_1,\quad y=a_2-b_1,\quad z=b_1,\quad t=a_3 .
\]
The prescribed function on \(t=0\) is
\(k(z+\min(0,x)+\min(0,y))\).
The slopes active at \(s_3\) have form
\(kz+ix+jy+c_{ij}t\), where \(0\le i,j\le k\) by comparing
along both signs of the axes and all four corners occur.
Take an invariant list, keeping for each pair the least \(c_{ij}\).
Modulo the ray \(s_3\) the fan of its star is given by the
minimum with \(kz\) removed on \(t\ge0\). This follows by taking
directional derivatives, since all inactive forms have positive
gaps. Smoothness would persist on this quotient by deleting
a basis vector.

On \(t=1\) swapping both \(a_1,a_2\) and \(b_1,b_2\) acts by
central symmetry about \(P=(-1/2,-1/2)\), exchanging slopes
\((i,j)\) and \((k-i,k-j)\). Swapping the first pair alone
interchanges \(i,j\). A corner region has a quadrant as recession
cone by the slope square. Its cone therefore has two horizontal
primitive coordinate rays. Smoothness forces one additional
generator at height one, so its vertex is integral. If the corner
were active at \(P\), its opposite would tie there. Their
difference, opposite minus corner, increases strictly on both
recession rays and is nonnegative on this quadrant. Equality
forces \(P\) to be the integral vertex, impossible.
This excludes \(k=1\).

For \(k=2\), if only \((1,1)\) were active at \(P\), its
region would be a bounded centrally symmetric polygon with
interior, hence have at least four vertices. Its cone would
not be simplicial. Thus all edge midpoints are active by the
two symmetries. The region for \((1,0)\) satisfies
\[
           y+1/2\ge|x+1/2|
\]
by comparison with \((0,1),(2,1)\), so \(P\) is a vertex.
The two adjacent corners force a strip \(L\le x\le U\) with
integral endpoints. Since the other inequalities hold on the
whole strip for large \(y\), each endpoint gives a vertical
half-line whose lowest point is a further vertex. Together
with the recession ray this contradicts simpliciality again.
Here (3) fails on \(a_3=0\), since a fixed lift of \(t=1\)
under the simultaneous swaps would give \(x=y=-1/2\).

For \(k\ge3\) take \(\ell=k+1\), so \(k<\ell<3k/2\). Use also
\(v_j\) with all \(a_i=1,\ b_j=1,\ b_{j'}=2\) for \(j'\ne j\).
Put \(B_i=a_p+a_q\). The following lists give the slopes
of the minimum and the generators on which they are active.
\[
\begin{array}{rll}
 1& kB_i & r_{i1},r_{i2},s_p,s_q\\
 2& (2k-\ell)b_j+(\ell-k)B_i & s_p,s_q,v_j,r_{ij'}\\
 3& k b_j+(\ell-k)a_i &r_{pj'},r_{qj'},s_i,v_j\\
 4& \ell b_j &r_{1j'},r_{2j'},r_{3j'},v_j\\
 5& (2k-\ell)b_j+(\ell-k)b_{j'} &s_1,s_2,s_3,v_j .
\end{array}
\]
Substitution gives the heights \(0,k,\ell\) on \(r,s,v\)
respectively for listed generators and strict majorization
otherwise, using \(0<\ell-k<2k-\ell\). In the displayed
orders the inverse coordinates are
\[
\begin{array}{rl}
 1&(b_1-B_i,b_2-B_i,a_q,a_p)\\
 2&(b_j-a_p,b_j-a_q,B_i-b_j,a_i-b_j)\\
 3&(a_p-b_j,a_q-b_j,b_j-a_i,a_i)\\
 4&(a_1-b_j,a_2-b_j,a_3-b_j,b_j)\\
 5&(b_j-a_1,b_j-a_2,b_j-a_3,b_{j'}-b_j).
\end{array}
\]
Thus these are lattice bases. Order the \(a_i\) as
\(X\ge Y\ge Z\) and put \(b=b_j=\min b_i\). Use row 4
for \(b\le Z\), row 3 with \(a_i=Z\) for \(Z\le b\le Y\),
row 5 for \(b\ge X\). For \(Y\le b\le X\) use \(a_i=X\)
and row 2 if \(b\le Y+Z\), row 1 otherwise. This covers the
cone, so strict comparisons give exactly those domains.
Row 4 gives the triangular restrictions and rows 1 and 3
give the four square slopes, which the remaining forms
majorize in minimum by their positive coefficients.
\end{proof}

\subsection{A uniform multiplier on a link}

\begin{theorem}\ResultNode{Theorem}\label{eq:link}
Let \(f\) be integral, concave, homogeneous and piecewise linear
on \(P_{\mathbb R}\) for a lattice \(P\), with finite smooth
complete fan, invariant under a finite group \(K\). There exists
\(c=c(P,f,K)>0\) integral so that for every extension of lattices
\[
             0\longrightarrow P\longrightarrow N
              \xrightarrow{\pi} Q\longrightarrow0
\]
with action of a finite group \(H\) inducing a subgroup of
\(K\) on \(P\), the multiple \(cf\) extends to such an
\(H\)-invariant function with smooth complete fan on \(N\).
The fan may refine the inverse images of any prescribed finite
list of rational cones of \(Q\).
\end{theorem}
\begin{proof}
Use the complete equivariant arrangement refinement of
Theorem~\ref{eq:raylabels} in \(Q\), including all translates of
the equations and inequalities of the specified cones.
It is smooth with invariant colors distinct on each cone.
Lift every primitive generator \(v\) to \(\tilde v\) by
averaging an integral lift \(n_v\) under its stabilizer,
transporting along orbits. The kernel on \(P\) fixes \(n_v\)
since a finite order translation by an element of \(P\) is
trivial. Thus for \(d=|K|\) the class of \(\tilde v-n_v\)
belongs to \(A=(\tfrac1dP)/P\). Star any set of rays in one
cone of nonzero classes summing to zero, at the sum of their
primitive vectors, lifting by the sum. Smoothness persists by
column addition. This works on orbits by colors as before.
Each child has fewer nonzero classes, so termination follows by
finite branching. There remain fewer than \(|A|\) nonzero
classes in each cone, by comparison of partial sums including
zero. Let \(g\) be a strictly bending invariant integral
concave support function for this final fan, made by the
finite star construction of \S\ref{eq:labelled}.

The lifts give a continuous section \(s\) linear on each cone
\(\gamma\). The cones \(\tau+s(\gamma)\) for \(\tau\) in the
fan of \(f\) give a complete fan by the piecewise-linear
coordinates \((x-s\pi x,\pi x)\). Order the rays of \(\gamma\)
by color. For \(x=y+\sum t_i\tilde v_i\) the lattice condition
is
\[
             t_i\in\mathbb Z,\qquad y+\sum_i t_i a_i\in P ,
\]
where \(a_i\) represent their classes. Delete zero classes as
free factors. Only finitely many models remain, consisting of
\(\tau\) and an ordered list of fewer than \(|A|\) nonzero
classes, with the displayed lattice intersected with the span.
They are closed under faces. On a face the projection to the
extra coordinates has image a trivial lattice for any preserving
subgroup of the model stabilizer in \(K\), and kernel a
permutation lattice by smoothness of \(\tau\).
An invariant lift of a basis of the image exists by the
fractional-part argument of Theorem~\ref{eq:prescribedheight}.
Thus the entire face lattice is a permutation lattice.
By that theorem choose compatible heights with smooth fans on
all models in increasing dimension and by orbits, starting with
zero on empty lists. Restore the free factors by projection,
giving \(a\) on the fan.

Set \(b(x)=f(x-s\pi x)\). Over each \(\gamma\), use the
comparison in \S\ref{eq:labelled} on the cones
\(\tau+s(\gamma)\) to obtain exactly the indicated refinement
with \(cb+a\). The comparisons require only the finite models,
since both functions ignore the free factors. Choose \(c\)
simultaneously a multiple of \(d\) so that \(cb\) is integral
by the lattice formula. Then \(cb+a+Tg\pi\) for a sufficiently
large integer \(T\) takes care of all comparisons across distinct
maximal \(\gamma\), without changing the restriction \(cf\).
Only \(T\) depends on the individual extension and refinement
at this last stage.
\end{proof}

For the link of an interior cone in a smooth subdivision, the
star modulo its span is smooth and complete. Subtract an
integral active slope to descend the support, summing translates
of both function and slope for invariance under a stabilizer.
The theorem applies, with one multiple for all possible images
of the stabilizer by finiteness of the original cone group.

\subsection{Bounded repetitions in orthants}

For use below we need a version of the preceding residue
elimination compatible with faces across unbounded dimensions.

\begin{lemma}\ResultNode{Lemma}\label{eq:blocks}
For a fixed finite abelian group \(A\) and every homomorphism
\(\theta:\mathbb Z^I\to A\) on a finite set of axes there are
heights on the corresponding orthants with smooth fans in
which no cone has \(\operatorname{ord}(c)\) primitive generators
of image \(c\ne0\). They commute with coordinate restrictions,
permutations and automorphisms of \(A\), ignoring axes of
image zero.
\end{lemma}
\begin{proof}
After deleting those axes order the coordinates decreasingly.
In an ordering chamber write \(u_j\) for the sum of the first
\(j\) basis vectors. Their dual coordinates are successive
differences ending with the last coordinate. Call \(j\) the
level. For any block of \(p=\operatorname{ord}(c)\) rays of
common nonzero image \(c\) in one chamber star at their sum.
Process blocks in descending order of their least level.
A block survives until processed since no other block is
contained in it. Two distinct blocks at one level in a common
remaining cone would share its unique least member. Removing
that member from their union leaves a higher block already
subdivided. Thus simultaneous operations commute. The sums
have zero image, are primitive and preserve smoothness by
column addition. A face is affected only by blocks it contains,
so the fans restrict as required.

Choose an integer \(R\ge2\) larger than all element orders in
\(A\), and put \(W_0=0,\ W_j=R^j\) for \(j>0\). On each final
cone interpolate heights zero on old generators and \(W_m\)
on the sum for a block of least level \(m\). Call the result
\(a\). For a final maximal cone in a chamber let \(\alpha_i\)
be the value of its extended slope on \(u_i\). It is zero
for a surviving ray. For a ray removed by a block \(B\)
at level \(m\), its replacing sum survives, so
\[
       \alpha_i=W_m-\sum_{u_j\in B,\ j\ne i}\alpha_j,
       \qquad W_{m-1}<\alpha_i\le W_m\le W_i .
\]
The bounds follow by reverse induction since the other members
survive or are removed at lower levels. An absent block sum
of level \(j\) has a member removed at a higher level, else
the sum would have been inserted on this branch. Thus its
slope value strictly exceeds \(W_j\). These are precisely the
strict comparisons needed within a chamber.

Add the function linear on the ordering chambers with value
\(H_j\) at \(u_j\), where
\[
 H_0=H_1=0,\qquad H_{j-1}+H_{j+1}-2H_j=2W_j+1.
\]
Across an ordering wall the exchanged ray is
\(u_i'=u_{i-1}+u_{i+1}-u_i\), with \(u_0=0\).
For adjacent final cones across that wall the two slopes
agree on its span. Evaluating the first minus the second
at \(u_i'\) gives
\[
     2W_i+1+\alpha_{i-1}+\alpha_{i+1}-\alpha_i-\alpha_i'
                         \ \ge\ 1
\]
with \(\alpha_0=0\). Thus every bend is strictly concave,
which suffices by restriction to generic segments and continuity.
Both rules respect levels under face restriction. Integrality
follows from the lattice bases, and restoring the deleted axes
by projection proves the claim.
\end{proof}

\clearpage
\section{Simultaneous resolution of lattice cones}
\label{eq:globalheight}

The boundary values may now be chosen along with the extension.
The obstruction in Proposition~\ref{eq:prism} is a nonintegral
average of lifts. We retain the rational vector, record its
residue modulo the lattice, and arrange that whenever the base
cone persists, only a bounded list of new residues can occur.

\begin{theorem}\ResultNode{Theorem}\label{eq:simheight}
On all lattice cones there is a choice of heights \(f_\sigma\)
with smooth fans, invariant under lattice isomorphisms and
compatible with all face restrictions. One can take zero on
smooth cones and arrange in every product lattice that
\[
             f_{\sigma\times\mathbb R_{\ge0}^k}(x,y)
                          = f_\sigma(x).
\]
\end{theorem}
\begin{proof}
Use marked cones \(C=F*R\), with base \(F\) of lattice
\(P=N_F\) and an ordered list \(R\) of rational vectors \(v_i\)
independent modulo its span. The coordinates \(t_i\) in
\[
             x=y+\sum_{i\in R}t_i v_i,\qquad y\in P_{\mathbb R}
\]
must be integral on \(N\). Faces have the induced base and
sublist. Their residue groups inject into \(N_{\mathbb Q}/N\)
by saturation of the lattice of a face, so the orders and
equalities of the classes \(\theta_i=[v_i]\) are unchanged.
Require that each nonzero class \(c\) occur strictly fewer
than \(\operatorname{ord}(c)\) times. Integral marked vectors
split off by \(t_i\) as free axes and will always be ignored,
using projection. All isomorphisms of marked cones preserve
the base, order and vectors. Empty lists give the desired
statement on ordinary cones.

A primitive base ray \(e\) splits off the whole cone precisely
when there is an integral form taking value one on \(e\) and
zero on all other rays. The form is unique and splits the
lattice by subtraction. All such axes split simultaneously,
and no extra splitting arises from deleting them since a form
on the complement extends by zero. Require the height also to
ignore these axes. This decision respects faces whenever used,
since the splitting restricts on faces retaining the ray, and
the complementary face has smaller base dimension.

Induct on \(\dim F\). For smooth \(F\) proceed by number of
markers, taking zero in the unmarked case and ignoring split
axes as just explained. Otherwise extend from all proper
faces by Theorem~\ref{eq:prescribedheight}. The fixed lift
condition holds by the permutation lattice proof in
Theorem~\ref{eq:link}, since projection to the ordered extra
coordinates has trivial action and a smooth base face as kernel
on cones. This covers \(F=0\) too.

\paragraph{A finite family over a fixed face.}
Suppose \(F\) nonsmooth. Split off the intrinsic free axes
of \(F\) itself, writing \(P=P_*\oplus\bigoplus_e\mathbb Z e\)
for their lattice decomposition, and set
\[
       d=|\operatorname{Aut}(F,P)|,\qquad A=(\tfrac1d P_*)/P_*.
\]
Call the markers of class in \(A\) the tail. The face on
\(F\) and all other markers is the core \(C_0\), of lattice
\(N_0\). Induct next on the number of core markers.
When \(F\) is unchanged deletion preserves the classification.
For each fixed ordered core treat all tails simultaneously.
Their number of entries is bounded by
\(\sum_{c\in A,\ c\ne0}(\operatorname{ord}(c)-1)\).
Up to isomorphism over \(C_0\), only their ordered residues and
interleaving with core entries matter. In fact for tail lifts
\(a_i\in\tfrac1dP_*\) of the residues the lattice rule for
\(x=x_0+\sum_{\rm tail}t_i v_i\) is exactly
\[
             t_i\in\mathbb Z,\qquad
               x_0+\sum_{\rm tail}t_i a_i\in N_0,          \tag{4}
\]
by integrality of \(v_i-a_i\) and of the coordinates.
This is a finite family, with all identifications induced by
transport under \(K=\operatorname{Aut}(C_0)\) in the marked
sense. The group embeds in \(\operatorname{Aut}(F,P)\).
Faces not obtained by tail deletion have already been treated.

Any split base axis of the core stays split throughout the
family. Indeed its form vanishes on \(P_*\), hence extends
integrally by zero on tails by (4). Conversely restrict a
splitting to the core. If there are such axes apply the
deletion rule to the whole family, with all comparisons on
complementary faces available by the first induction. We
may thus suppose there are none.

\paragraph{The first stars.}
In \(C_0\) work with \(N^+=N_0+\tfrac1d P_*\). Original
marker coordinates are integral on this lattice and invariant.
We construct a \(K\)-invariant fan by interior stars leaving
the boundary intact. As in Theorem~\ref{eq:prescribedheight}
the cones are \(B*S\) with \(B\) an original proper face and
\(S\) new interior vectors with invariant colors distinct
within a cone. Now the vectors can be rational. Our target
is that each coordinate \(\lambda_u\) of \(u\in S\), vanishing
on \(B\) and the other new vectors, be integral on \(N^+\)
in the span. We also require \(t_i(u)\in\mathbb Z\) for every
original core coordinate.

With no core markers take the star at the sum of the primitive
rays of \(F\), marking the new ray by the primitive vector
for \(N^+\). Otherwise project modulo \(F\) to
\[
                   Q=N_0/P=N^+/(P+\tfrac1dP_*).
\]
Here \(K\) acts trivially, fixing all the projected markers.
Use the auxiliary interior stars of
Theorem~\ref{eq:prescribedheight} with trivial group on the
projection. Thus new primitive rays form a basis modulo
the remaining old face on each maximal cone. In dimension one
use the primitive vector as new generator over the zero face.

Lift this sequence to stars on cones containing \(F\).
For each projected generator \(q\), average an integral
\(N_0\)-lift \(x\) over \(K\). The difference from \(x\)
lies in \(\tfrac1dP\). On the split axes of \(P\) its fractional
parts are invariant by the argument for (3). Subtract them
from the average, obtaining an invariant lift in \(N^+\) of
residue in \(A\) modulo \(N_0\). Shift by an invariant interior
integral point of \(F\) times a sufficiently large integer.
The projected coefficients stay positive on the smallest
projected cone containing \(q\) in its relative interior.
The residual component now lies in the relative interior of
\(F\). This is an interior star since \(q\) is interior to
the projected original cone. Coning over facets shows it gives
exactly the intended subdivision modulo \(F\) on cones retaining
\(F\), including the one-dimensional case. The lifted vectors
have integral original coordinates. Every final cone containing
\(F\) now has the required integral new coordinates, by the
quotient basis, and its old face has lost a core marker.

\paragraph{Repair away from the base.}
Call a cone good if its new coordinates are integral as required.
This passes to faces. Each new ray by itself is good by primitive
projection or the initial primitive choice.
Choose a bad maximal cone with \(\dim B\) largest. The cones with
exact old face \(B\), modulo \(B\), form a simplicial subfan
of its quotient star, with lattice
\[
                  L=N^+/(N^+\cap\operatorname{span} B).
\]
Their marked rays are the projections of the corresponding
\(S\). Goodness is precisely integrality of these coordinates in
the projected span, since every projected lattice point there
lifts in the original span. The good cones form a subfan.

Apply the relative fan procedure of
Theorem~\ref{eq:prescribedheight} preserving that subfan,
equivariantly for the stabilizer of \(B\). Indeed colors on
projected rays are well defined by the bijection between cones
through \(B\) and cones of the quotient star. In particular the
stabilizers of its faces fix them pointwise. A bad projected
ray first receives its primitive marking. The new generators
form a basis modulo the surviving good face, so every coordinate
in the final projected system is integral. To see this, subtract
first the integral combination of the added vectors and then
use goodness on the remaining face.

Lift each new primitive projected vector by averaging an
\(N^+\)-lift under its stabilizer, then shifting into the
relative interior along \(B\) as before. The average need
only be rational. It still projects to the given primitive
vector, and its original \(t_i\) are integral by invariance.
The new ray itself is good by primitive projection.
Replacing a bad projected ray amounts to a star in its join
with \(B\). If \(B=0\) no ray requires replacement.
Every lifted centre is interior to \(C_0\), since its face
involves an interior ray. The first affected maximal cones
have old face exactly \(B\), by maximality of \(\dim B\).
Children retaining \(B\) follow the projected stars. Other
children lose part of \(B\) and are never touched again in
this sequence. Later projected stars lie over the affected
part by preservation of the good subfan. Thus operations at
distinct translates of \(B\) are disjoint on maximal cones
and use one fresh color per orbit. All affected maximal cones
retaining \(B\) end good. All others have smaller old face,
so descending through the old face dimensions finishes.

On a resulting cone \(B*S\), the surviving original coordinates
in its new decomposition are
\(t_i-\sum_{u\in S}t_i(u)\lambda_u\), hence integral.
Extend the fan by the tail orthant on each member of the family.
For a lattice point the core component belongs to \(N^+\) by
(4), so all coordinates remain integral for the actual lattice.
The base is \(D=B\cap F\). Keep surviving old markers in their
original order and append new ones in order of color.

\paragraph{Eliminating repeated residues.}
For each cone star the blocks of equal nonzero residue as in
Lemma~\ref{eq:blocks}, giving the new vectors their distinct
color levels and the original markers level \(+\infty\).
Each block has a new member since the old list was admissible.
Thus the least level is finite, and at a given level the same
union argument excludes two blocks in a remaining cone.
Star at the sum of the marked vectors. It is integral by
vanishing residue and primitive by any one of the block
coordinates. In a child omitting member \(i\), the sum has
coordinate \(t_i\) and the other block coordinates change to
\(t_j-t_i\), using the current coordinates. The sum splits
off as a free axis, and repetitions eventually satisfy the
required bounds. The construction commutes with tail deletion.
All block centres project to the interior of \(C_0\) since
they include an interior ray, so faces over proper core faces
are unchanged.

Ignoring the new free factors leaves faces of cones before
the block stars. If \(D<F\), their functions are available
by base dimension. If \(D=F\), they come from the first
projected construction with at least one core marker lost.
All new residues there belong to \(A\), no repair altered
these cones, and old tails stay in \(A\). Hence we have fewer
core markers. This applies on every face. The inductive heights
therefore give compatible smooth subdivisions of every final
cone, with a continuous piecewise-linear function \(a\) integral
and concave on each. Indeed the base is always intersection
with \(F\), and the orders and vectors restrict on every face.

\paragraph{Heights without rescaling the old values.}
The interior stars give a rational defining function on \(C_0\),
zero on the original boundary. Average over \(K\) and extend
independently of the tail. At each block level add the sum of
the corresponding star functions times one sufficiently small
positive rational number for the family. No cone is affected
twice at that level, and these functions restrict exactly
under tail deletion, becoming zero when the block is absent.
The finite comparison of \S\ref{eq:labelled} justifies each
choice. Clear all denominators simultaneously in the actual
lattices (4), to obtain \(g\). It vanishes over every proper
face of the core. Now choose a common large integer \(T\) for
the family and take \(Tg+a\). The same comparison proves
concavity with precisely the smooth fan required. Tail deletions
preserve the formula. All other proper faces already have their
assigned values since \(g=0\) there. Both inductions close,
and forgetting the markings gives the theorem with the product
rule by the initial splitting requirement.
\end{proof}

\subsection{One blowup and the obstruction to principalizing as well}

\begin{corollary}\ResultNode{Corollary}\label{eq:arbitrary}
On locally Noetherian log regular schemes with fine saturated
\'etale log structures, one saturated log blowup gives a regular
scheme and preserves its regular locus. Given also a coherent
log ideal nonempty at every geometric stalk, two such blowups
give a regular scheme with locally principal pullback and
preserve the locus of regularity and local principality.
Both constructions, including the ideals, commute with morphisms
inducing on each geometric characteristic an inclusion of a
summand \(P\to P\oplus\mathbb N^k\), with \(k\) allowed to vary,
and with prescribed ideal pulled back. The underlying changes
of base are ordinary fibre products.
\end{corollary}
\begin{proof}
For comparison, Illusie and Temkin
\cite[Expos\'e VIII, Theorems 3.3.16 and 3.4.9]{eqIT}
obtain functoriality of a tower under these morphisms after
omission of empty steps. Here the height of
Theorem~\ref{eq:simheight} gives one coherent ideal by the
majorant and ratio calculation in Theorem~\ref{eq:zar}.
The ratio monoids have the same group as the chart monoid,
and the scheme map to the chart base change is the identity.
Hence Tsuji's chart argument \cite[Proposition II.4.8]{eqTsuji}
gives log regularity. The characteristic cones upstairs are smooth.

For a log regular scheme smoothness of the characteristic cone
is equivalent to regularity of the underlying scheme at the point.
Work in a centred sharp \'etale chart. Free generators together
with lifts of stratum parameters generate the maximal ideal with
the correct count. Conversely by \cite[Lemmas II.4.9--10]{eqTsuji}
the height-one monoid primes give distinct height-one primes
whose orders on characters are evaluation on the primitive rays.
In a regular local ring each such prime is principal
\cite[Tag \stacks{0AG0}]{Stacks}, hence generated by one of its
generating monomials by Nakayama. Its orders give the dual
coordinate for the corresponding ray. Thus the rays are a
lattice basis. This proves regularity upstairs and preservation
downstairs since the chosen height is zero on smooth cones.
This includes the case of trivial monodromy without any finite
bound on the strata.

With a prescribed ideal first take its saturated log blowup.
This gives local principality and is the identity where that
already held. Its finitely generated ratio charts are log
regular by the same argument. Apply the first construction.

For the asserted base change, pull back a centred sharp chart
and adjoin lifts of the free generators. This gives a chart
\'etale locally, since comparison with a centred chart upstairs
changes generators by units respecting all relations by
cancellation. The majorant ideal on a product cone is exactly
the old one plus the free summand by testing on the old face
and applying the product formula. Adjoining ratios for either
ideal and saturating commutes with this direct sum. The free
polynomial variables therefore cancel in the tensor product
giving each ratio chart. Sharpening retains the old characteristic
and the free summand on surviving generators, since units are
preserved and reflected at points above a given point. Thus
the same argument applies at the second step and the comparisons
glue by the universal property.
\end{proof}

\begin{theorem}[A prescribed ideal can require two blowups]\ResultNode{A prescribed ideal can require two blowups}\label{eq:corridor}
There is a separated locally Noetherian regular scheme with a
Zariski log regular boundary and a coherent log ideal for which
no single saturated blowup of a coherent log ideal with nonempty
geometric stalks gives both regularity and local principality.
This holds even for principality of the associated ordinary
ideal. On every finite subfamily of the charts below one step
suffices.
\end{theorem}
\begin{proof}
Use the separated scheme of Example~\ref{mx:noncompact}, with
coordinates \(x,y,r,t_n^{\pm1}\), and on chart \(n\) prescribe
\[
        (y^2,xy,x^2r^n),\qquad
        h_n(a,b,t)=\min(2b,a+b,2a+nt)
\]
in the weights of \(x,y,r\). On \(D(r)\) the ideal is
\((x,y)^2\). For a hypothetical single blowup use the height
\(f_n\) given by a list of generators at a geometric generic
point of \(x=y=r=0\). The restrictions to \(t=0\) coincide,
by generization to the common \(x=y=0\) on \(D(r)\).
This applies to \'etale local generators since the original
chart identifies all these characteristic maps.

Each full-dimensional domain \(\tau\) of \(f_n\) has ratio
monoid \(\tau^\vee\cap\mathbb Z^3\). Its closed toric stratum
over \(k(t_n)\) occurs over the chosen point, also after
\'etale localization. Thus \(\tau\) is smooth by regularity
and Corollary~\ref{eq:arbitrary}'s local criterion.
Principality implies \(h_n\) linear on it. Indeed even for the
ordinary ideal some listed generator must generate by Nakayama,
and divisibility descends under faithfully flat \'etale local
extension. In the local monoid algebra at the monomial maximal
ideal a regular monomial ratio has exponent in the monoid,
by multiplying by a denominator with nonzero constant term.

The bend of \(h_n\) on \(t=0\) forces the ray \(v=(1,1,0)\).
The fan of its star modulo this ray is smooth in the half-plane
\(t\ge0\) with coordinates \(z=a-b,t\). It is given exactly by
the directional derivative
\[
              g_n(z,t)=\partial_{(z,0,t)}^+ f_n(v).
\]
Only slopes active at \(v\) contribute and distinct ones remain
distinct, since \(v,(1,0,0),(0,0,1)\) form a lattice basis.
The derivative of \(h_n\) is \(\min(0,z,2z+nt)\). Between the
required rays \((0,1),(-n,1)\), every \((-j,1)\) for integral
\(0\le j\le n\) must be primitive on a ray. In a smooth cone
of the sector it is a nonnegative integral combination of
generators of positive last coordinate. Along \(t=1\) each
of these rays forces a strict decrease of the integral slope,
so
\[
                    -g_n(-1,0)-g_n(1,0)\ge n+1.
\]
The left side is independent of \(n\), impossible.

For a finite family of maximum index \(N\), take the product
\[
              (y,x)^{N-n}\prod_{j=0}^n(y,xr^j).
\]
This glues by the common power \(N+1\) and realizes equality
at \(N\). With \(w_j=(0,j,1)\) the maximal cones have bases
\((v,e_1,w_0),(v,w_j,w_{j+1}),(v,e_2,w_n)\).
Their determinants are units and each refines a domain of
\(h_n\). The only original faces bent are the whole cone,
\(t=0\) and \(a=0\), exactly as for \(h_n\). Thus the
principal locus is preserved. Globally one may explicitly take
the second blowup after the prescribed ideal using on the middle
chart \(0\le b-a\le nt\) the height
\[
        2\sum_{j=1}^{n-1}\min(b-a,jt)-(n-1)(b-a).
\]
It is concave with zero ends, hence nonnegative and extends
by the unit ideal on adjacent charts and across \(D(r)\).
Its interior walls give exactly the missing smooth subdivision.
\end{proof}
\section{Precision and rigidity of the two readings}\label{mx:at}

We keep \(b\) for the boundary norm, \(\mu\) for the monomial
with that norm and \(\tau=|t|\) for the radius in
Proposition~\ref{mx:twofamilies}. Three different questions arise
even on a single chart. How much of the boundary can be matched
algebraically? Which constants are fixed by the moves? And what
is the distance recovered from their parameters?

\subsection{Matching a larger quotient}

\begin{proposition}\ResultNode{Proposition}\label{mx:athick}
In Lemma~\ref{mx:enlarge}, write \(A\) for the affine model after
the branch torsors. For this assertion alone let
\(\mu=\prod X_a^{\alpha_a}\) have arbitrary positive orders and
assume \(\mathfrak m_\Lambda A\subseteq(\mu)\).
For \(l\ge1\), one graded pair \(R,B\) as there matches
\[
                  R/JR=B/J^\flat
\]
for all homogeneous \((\mu^l)\subseteq J\subseteq(\mu)\) containing
\(\mathfrak m_\Lambda A\), with the same containments between
powers on the field side. The comparison extends to compatible
charts of the completions. Containment of the maximal ideal
image is necessary. Thus the greatest possible pure power
exponent is
\[
 \min_{a,i}\left\lfloor
          \operatorname{ord}_{X_a}(t_i)/\alpha_a\right\rfloor
 \qquad (t_0=p),
\]
allowing infinity for zero parameters.
\end{proposition}

\begin{proof}
Necessity follows by restricting to the zero section of the last
bundle, and the formula then follows by normality. It suffices to
identify the quotient for \(J_0=\mathfrak m_\Lambda A+(\mu^l)\)
since all larger ideals correspond by inverse image. In the
presentation of Lemma~\ref{mx:enlarge} put
\(G_i=\mu w_i\) for variables representing \(t_i/\mu\), and
\(G_*=\mu^l\). Add variables \(u_{ij}\) representing the identity
matrix with one extra zero column for \(*\), giving the entries
opposite weight to \(G_j\). Replace the initial equations by
\[
                  F_i=t_i-\sum_j G_j u_{ij}.
\]
Off the boundary differentiation in the last column has invertible
matrix. At a boundary point the vanishing \(X_a\) are independent
with the \(t_i\) in the polynomial ambient local ring, and replacing
\(t_i\) by \(F_i\) preserves this by row operations. Hence the
same graded complementary conormal construction gives \(R\) with
the remaining equations \(f\) as in Lemma~\ref{mx:enlarge}. The
entire list \(F_i,f\), together with the vanishing \(X_a\), is
independent at the boundary since \(R\) retains strict crossings.
The list remains independent on replacing the \(F_i\) again by
\(t_i\). Thus \(\bar f\) defines a regular field model along the
boundary even for simple orders. Setting all \(G_j=0\) makes the
two systems identical. Removing bad loci disjoint from the
boundary leaves this quotient unchanged since it is killed by
\(\mu^l\). The connectedness and branch arguments are unchanged.

On corresponding product charts let \(S^+/(F)=\widehat R\)
with \(F=p-\mu g\). Lift the images of \(G_j/\mu\)
homogeneously and multiply by \(\mu\) to get \(H_j\), keeping
\(H_*=\mu^l\). This uses projection to the required weight on
successive truncations. Write
\(p=cF+\sum H_j c_j\). Since \(p\) is regular modulo \(\mu\)
in \(S^+\), \(c\equiv1\bmod\mu\), so \((F,H_j)=(p,H_j)\).
We therefore have a map \(S^+/p\to\widehat B/J_0^\flat\widehat B\).
Lift the coordinates by homogeneous algebraic representatives,
retaining the \(X_a\), and use the absolute basis to lift the
map through all powers of \(J_0^\flat\). These powers and those
of \(\mu\) are cofinal. The map on completions is invertible by
comparison modulo \(\mu\) and cancellation of \(\mu\) on both
sides. Its reduction gives exactly the required identification.
As in Lemma~\ref{mx:family} bases spread by the finite Frobenius
comparison.
\end{proof}

\subsection{Absolute coefficients}

\begin{proposition}\ResultNode{Proposition}\label{mx:afixed}
Let \(A\) be a finite type domain over a field \(k\) of
characteristic \(p\), with finite absolute \(p\)-basis \((X,Y)\).
A split torus fixes \(k\) and the \(X_i\) are homogeneous of
rationally independent weights. At an integral point \(z\) in
a complete nontrivially valued field \(L\), suppose all \(z(X_i)\)
and the moving scale are nonzero. Let the moves translate all
\(Y\)-slots by independent small parameters multiplied by that
fixed scale or by one, keeping \(X\) fixed. The elements of \(k\)
unchanged under all sufficiently small moves at \(z\) are
exactly \(\bigcap_{n\ge0}k^{p^n}\), even at nongeneric support.
\end{proposition}

\begin{proof}
Let \(D_z:A\to L[[H]]\) be full absolute Taylor expansion evaluated
at \(z\). It is injective. Indeed for \(q=p^n\), modulo individual
\(q\)-th powers of the increments the coefficients in the translated
basis \((z(X,Y)+H)^I\), \(I<q\), are evaluations of \(q\)-th
powers. This is a basis by triangularity. Vanishing puts the
element in \((\ker z)^q\) for every \(q\). Localize at \(\ker z\)
and apply Krull intersection, using the domain hypothesis.

For a fixed \(a\in k\), invariance makes the restriction of
\(D_z(a)\) to the \(Y\)-increments \(U\) constant. Indeed those
increments contain a product of open balls at zero. In one
variable the first nonzero coefficient dominates at sufficiently
small arguments, and we can apply this one variable at a time.
Now apply a formal torus element to this restricted evaluation.
Taking a nonsingular minor of the weight matrix and using its
signed adjugate, we obtain independent parameters \(1+V_i\)
acting on \(X_i\) by \((1+V_i)^d\) for one \(d>0\).
This still fixes \(a\). The composite is full Taylor expansion
with
\[
 H_{X_i}=z(X_i)((1+V_i)^d-1),\qquad H_Y=W(U,V),\qquad W(U,0)=U
\]
by uniqueness in every Frobenius box. Here \(W\) is simply the new
tuple of \(Y\)-values minus the old one, so homogeneity of \(Y\)
is unnecessary. Change variables from \(U,V\) to \(W,V\) by formal
inversion. For \(d=p^\nu m\), \(p\nmid m\), the leading terms in
the remaining substitution are \(m z(X_i)V_i^{p^\nu}\), and
distinct lowest terms for the induced weights remain distinct.
The substitution is injective. Thus \(D_z(a)\) is constant.
The addition law applied with two independent increments says that
the full \(D_z\) of each positive Taylor coefficient of \(a\)
is zero. Injectivity kills these coefficients in \(A\).
In each translated box this forces \(a\in A^q\).

Choose a transcendence basis of \(\operatorname{Frac}A/k\), leaving
finite degree \(h\). Every algebraic element of that field has
degree at most \(h\) over \(k\), by linear disjointness with the
rational subfield. For \(p^e\ge h\) the \(p^e\)-th power of each
purely inseparable root in the field is therefore in \(k\).
Apply this to a \(p^{n+e}\)-th root of \(a\). Conversely all
elements of the stated intersection have constant Taylor series
by the same boxes.
\end{proof}

\begin{remark}[The order and the domain of an operator]\ResultNode{The order and the domain of an operator}\label{mx:asaturation}
An absolute basis \(B\) of a reduced \(\mathbb F_p\)-algebra \(A\)
can be infinite. The finiteness in \cite[Corollary 6.5(ii)]{eqAbad}
requires an order bound, since the coefficient of \(H^i\) in
the translate of \(t^{-1}\) on \(\mathbb F_p[t,t^{-1}]\)
is \((-1)^it^{-i-1}\) for every \(i\). Through degree \(n\)
one box of side \(q=p^e>n\) suffices, involving only finitely
many basis elements for each input. If \(J\) is the diagonal
ideal in \(A\otimes_{\mathbb F_p} A\), then
\[
 (A\otimes_{\mathbb F_p} A)/J^{n+1}
          = A[H_b:b\in B]/(H)^{n+1}
\]
via \(H_b=1\otimes b-b\otimes1\). Indeed both copies of every
\(q\)-th power agree, and translation of the right copy supplies
the inverse. An operator \(\Delta:A\to M\) of order at most
\(n\) corresponds to the left linear map
\(a\otimes f\mapsto a\Delta(f)\) factoring through this quotient
by the iterated commutator test. Its decomposition in the Taylor
operators \(D_\beta\) thus has coefficients
\[
     c_\beta=\sum_{\gamma\le\beta}(-1)^{|\gamma|}
            \binom\beta\gamma B^\gamma\Delta(B^{\beta-\gamma}).
\]
These coefficients are essential in the order argument of
\cite[Proposition 7.2, p.~16]{eqAbad}. For example at \(t=1\)
in odd characteristic let \(u=t-1,\ z=u+u^2/2\) and take the
coefficient of \(z^2\) in the completion. The values on
\(1,t,t^2\) are \(0,-1/2,0\), whereas on \(u^2\) the value is
one. Using the values on powers directly would give zero.

Indeed at a regular Noetherian local ring of this form an element
of order \(n\) has a degree \(n\) coefficient nonzero in a
power series presentation of its completion by Cohen structure
(\cite{Stacks}, \stacks{0323}). Extraction of that coefficient
to the residue field has order at most \(n\) by the product
rule. Restricting it and applying the decomposition gives some
nonvanishing \(D_\beta\) in residue through that degree. Conversely
lower orders vanish by the product rule, also after localization
by formal inversion. On a regular variety over any field of
characteristic \(p\), use the affine cover of
\cite[Theorem 4.11]{eqAbad}. The ideals obtained by applying
\(D_\beta\) through fixed order to finitely many ideal generators
localize by the product rule and agree by the operator description
at stalks. This gives the unique coherent saturation with those
stalks, and its zero set through order \(n\) is the locus of order
at least \(n+1\). The section assertion of
\cite[Proposition 7.4(i)]{eqAbad} holds for sheaf operators or
on affine opens, since in principal parts inverting a denominator
on the left inverts it on the right by nilpotence.

For an arbitrary open, a differential operator of its section
ring can fail that assertion. Fix \(n\ge1,\ m=n+1\). Glue the
smooth charts over \(\mathbb F_p\) with rings
\(k[x^{\pm1},y]\), \(k[y,z]\), on \(D(y)\), \(D(yz)\) respectively
by \(x=y^m z\). They generate the ring of the intersection,
using \(x^{-1}y^{m-1}z=y^{-1}\) and \(x^{-1}y^m=z^{-1}\), so the
surface is separated. Its section ring is \(k[x,y]\), since a
negative power of \(x\) contributes a negative power of \(z\).
The ideal generated by \(x\) has order \(m\) along \(y=0\)
in the second chart, but the section-ring derivation
\(\partial_x\) sends \(x\) to one. One may even omit the point
\((x,y)=(1,0)\) of the first chart, since intersection of the
localizations at \(y\) and \(x-1\) leaves its ring unchanged.
\end{remark}

\subsection{The fibre over a move}

Use lifts \(j:S\to W\) as in Lemma~\ref{mx:represent}, with
each branch lift a fixed Teichm\"uller scalar times a Witt unit.
Let \(d_i=x_i\) in branch slots and \(1\) elsewhere. For two lifts
near in the sense of a uniform bound below one on all absolute
differences in the destination untilt, write
\[
 D(j,j')=\max_i
       \frac{|j'(x_i)-j(x_i)|_{j'(E)}}{|j(d_i)|_{j'(E)}}.
\]
Here \(E=p-\mu g\). For \(b\le e<1\), nearness and \(D\le e\)
are equivalent to the absolute first-digit congruences at \(e\)
on the whole ring together with equal branch norms and relative
first-digit congruences at \(e\) in the branch slots. Indeed,
after removing the common branch scalars, reduction at \(e\)
is first-digit reduction. A near pair agreeing on coordinates
at this precision agrees on the whole ring there by the
nilpotent uniqueness argument of Lemma~\ref{mx:balls}. This is
also precisely the comparison \((*)\), since the monomial and
ordinary estimates give the equation estimate. In particular
the test is unchanged if either lift is replaced by one for the
same point. For a finer increment replace the \(i\)-th coordinate
by \(j(x_i)+j(d_i\mu^N)[\delta_i]\) with \(|\delta_i|\le1\),
\(N\ge1\). The expansion of Lemma~\ref{mx:balls} defines this
lift in \(W\), and the distance from \(j\) is exactly
\(b^N\max|\delta_i|\) by the displayed test for \(D\) itself.
Conversely a near lift with distance below \(b^N\) agrees in
its own quotient with such a displacement with
\(\max|\delta_i|<1\), by sharp surjectivity and the same
uniqueness argument.

The distance comparisons apply on the double charts of
Lemma~\ref{mx:family} to open and closed balls of radius
\(b<\tau<1\). Indeed for the paired points in
\S\ref{mx:partner} take the same \(e\ge b\), since the
identifications on the thickening and the divided branch
congruences are exactly those just tested. On a polynomial and
Laurent product chart the ball projects onto the base ball.
Lift any base displacement keeping the added coordinates in the
same Witt representatives, or the same relative representatives
for Laurent coordinates. This preserves the bound for every
polynomial by the product rule and for every inverted denominator
by inversion, since denominators retain norm one. The reverse
inclusion follows by restriction and cancellation of the unit
factors of the matched branches. Thus both sides may retain the
same chart, including any of its original basic opens.

\begin{proposition}[A unique pair of moves]\ResultNode{A unique pair of moves}\label{mx:apair}
On one product chart of Proposition~\ref{mx:twofamilies}, let
\(z,z'\) lie over \(P,P'\). They have identical residues there
and \(P'\) is in the open \(\tau\)-ball of \(P\) if and only if
one can get from \(z\) to \(z'\) by a torus move restricted to
the independent branch directions followed by a source move.
The torus multipliers have residue one. Both tuples are unique.
For the scaled parameters \(U\) of this source move and any
witnessing lifts \(j,j'\),
\[
          \max(b,D(j,j'))=\max(b,\tau\|U\|).
\]
\end{proposition}

\begin{proof}
A branch twist by principal units keeps the point over \(P\).
It changes the prescribed \(X_i\) and the corresponding Laurent
units in the source by exactly these factors, by the frame
bundle characters. On the remaining source functions this
comparison holds modulo the boundary by uniqueness on the
absolute basis, since all errors are bounded by the maximum
distance of the multipliers from one, which is nilpotent in
this quotient. A source move preserves residue and gives an
open ball downstairs by Lemma~\ref{mx:strictdict}.

Conversely choose a bound \(b\le e<\tau\) for the ball comparison.
The prescribed multipliers are \(z'(X_i)/z(X_i)\). They have
residue one even for a vanishing branch in the residue field,
since the relative comparison for that branch holds before
multiplying by the frame unit, and the frame units have identical
residues. After twisting write \(g\) for the resulting point.
The \(X\)-values now agree. Thus the source reductions agree
at \(e\) by the comparison before Proposition~\ref{mx:translate},
so all differences on the scaled coordinates are bounded by
\(e\). There is one common bound below one on the whole chart.
Indeed the coefficient field values, read through the reduced
source, differ by at most \(e\), and the other bound is the
maximum difference on finitely many algebra generators by
equality of residues. On the unscaled slots use the actual
differences and on the scaled slots divide by \(g(t)\).
These parameters have norms below one. Uniqueness on the
absolute basis modulo each positive precision then identifies
the moved point with \(z'\). This also proves uniqueness of
both tuples since the source fixes \(X\).

For any cutoff in \([b,1)\), comparison of the two reductions
is now equivalent to agreement of the scaled coordinates to
that precision, by the common strict bound and uniqueness
modulo nilpotents. Their largest difference is \(\tau\|U\|\).
Varying the cutoff proves the formula. In particular two
points in the same fibre with identical residue are joined
as claimed, allowing zero parameters.
\end{proof}

This also specifies the pointwise lifting implicit in the ideal
comparison of Lemma~\ref{mx:strictdict}. For a ball step choose
the first lift on the zero section and the second with the same
\(X\)-values and residues. To do so keep the units up to the
relative correction of the branch values, and use equal free
coordinates on the product. Equivalently lift in the common
absolute basis, with prescribed changes on the scaled readings
from the second source reduction and zero changes in the free
slots. These changes are below \(\tau\), and uniqueness modulo
the boundary gives that source reduction. The criterion for lying
over is precisely this reduction, since one can retain the
prescribed component tuple in choosing the product partner.
The resulting step uses the source alone. For a strict base move
the construction at the end of Lemma~\ref{mx:strictdict} gives
a target step up to a ball step and torus corrections. To land
over the prescribed first endpoint itself, keep the component
tuple and free coordinates and correct the source reduction as
above. In the construction there the reductions already coincide
at precision \(b\), so any partner produced with this reduction
also lies over that endpoint by the same criterion. Reversing
steps is allowed by the addition laws. Conversely a target step
gives a base move followed by a ball, by translating back from
the common target. Both projections are onto by the zero section
and existence of partners, and two projections of the same point
are within \(b\).

For completeness the algebraic domain of the partial translation
can also be used at integral parameters, beyond the open parameter
test in Proposition~\ref{mx:translate}. On an invariant affine
chart let \(C_i\) be its base parameters, and \(w\) the unit
relating the two equations before displacement. Dividing the new
equation by \(w\) gives \(E'\) with
\[
            E'-E\ \in\ \mu^{N+1}(C_i:i)
\]
since displacement changes ordinary functions by
\(\mu^N(C_i:i)\) and the base monomial relatively by this ideal.
By that proposition the target coordinates and the divided
branch ratios are regular, the latter invertible, along the
zero section. The domain for the finitely many generators and
unit ratios contains a principal neighbourhood with invariant
denominator equal to one on that section. Indeed the denominator
ideal contains an element restricting to one by comaximality
with the section ideal. Use homogeneous generators and take the
weight-zero part, at each truncation for completed coefficients,
or use equivariance on the reduction and lift its invariant
denominator. In the latter argument one first works on the
boundary zero section, then completes, where any further factor
invertible modulo \(\mu\) is a unit. The map from the affine
chart extends by completion because the monomial maps to
itself times a unit. At any integral \(\delta\) where this
denominator remains a unit substitute \(C_i=[\delta_i]\)
and pass to the quotient by the displaced equation. Convergence
uses completion along \((p,\mu)\), without requiring
\(\delta_i\) to be small. The affine values there are the old
representatives and the base values the displaced ones. The
branch ratios are units, so lifting back by
Lemma~\ref{mx:represent} realizes the translated reduction at
the same prescribed \(X_i\). The domain where the reverse
translation is defined as well is invariant under
\((s,C)\mapsto(s+C,-C)\) by the partial law. On an affine
one may first invert the chosen denominator, then its transform
by this map, to get an invariant principal neighbourhood of zero.
Unused Laurent units stay fixed throughout.

\subsection{Exponents in the norm comparison}

\begin{proposition}\ResultNode{Proposition}\label{mx:aprimary}
In Lemma~\ref{mx:norms}, suppose the input on either side has
ideal norm \(H^d\), agreeing at every partner. On a chart with
\(n\) absolute coordinates take integers \(m\ge1,\ a\ge0\)
such that \(b^m,|p|^{a+1}\le H^d\). Put \(q=p^a\).
The exponents \(dq\) towards the field side and \(dq^n\) towards
the mixed side suffice, including for homogeneous ideals.
In the split setting the inequalities need only be tested at
canonical pairs. On a finite cover take the largest of the
additional powers of \(p\).
\end{proposition}

\begin{proof}
In the digit argument of Theorem~\ref{mx:sup} we first track
the inverse Frobenius depth. Put \(B=S/p\) and \(B_i=B^{1/p^i}\)
in the perfection. The initial lift with Teichm\"uller coordinate
values belongs already to \(W(B)\). At each finite length the
kernel of the first component is nilpotent by
\(V(x)V(y)=pV(xy)\) for Verschiebung \(V\), and the coordinate
lifting formula gives compatible maps. The operator
\(\partial z=(z-[z_0])/p\) on Witt vectors over the perfection
takes \(W(B_i)\) to \(W(B_{i+1})\), since on characteristic
\(p\) rings multiplication by \(p\) is Verschiebung following
coordinatewise Frobenius. These identities also follow directly
from the Witt polynomials, computing the Verschiebung product
first on ghost components and using the Witt Frobenius
polynomials modulo \(p\).

For the lifted \(G\) of \(g\) put \(v=\mu\bmod p\) and
\(U=(1-[v]\partial G)^{-1}\in W(B_1)\). The inverse exists
by \(v\)-adic completeness on first components. In the canonical
quotient \(p=[vG_0]U\). In particular \(s=|p|=|vG_0|\), with
zero allowed. Starting at the lift \(z^{(0)}\) of a mixed
generator chosen modulo \(\mu^m\), iterate
\[
 c_i=(z^{(i)})_0,\qquad
 z^{(i+1)}=[c_i]+[vG_0]U\partial z^{(i)} .
\]
The quotient value is unchanged, and \(z^{(i)}\in W(B_i)\).
The digit bound of Theorem~\ref{mx:sup}, now with \(s\) for
the correction factor, gives
\[
 N(z^{(i)})\le\max(|c_i|,s^i),\qquad
 |z^{(a)}-[c_a]|_{\xi}\le\max(s|c_a|,s^{a+1})
\]
after specialization. Thus \(c_a^q\) in \(B\), over all generators,
together with \((vG_0)^{(a+1)q}\) and \(\mu^{mq}\), gives precisely
the desired norm after approximation modulo \(\mu^{mq}\). The
two cutoffs accommodate equality in the error bounds.

For the reverse direction lift the coefficients of the absolute
box expansions \(c=\sum_{I<q}\bar u_{cI}^q x^I\) of representatives
of the field generators modulo \(\mu^m\). In
\(S[Z_i]/(Z_i^q-x_i)_i\) set
\(h_c=(\sum u_{cI}Z^I)^q\). Take the determinant of multiplication
by \(\sum Y_c h_c\) with independent variables \(Y_c\).
Its degree is \(D=q^n\). As in Theorem~\ref{mx:sup}, after
splitting this is a product of linear forms counted with
multiplicity, one for each root tuple. Each tuple gives one
canonical partner for all \(c\). The lifting estimate at this
tuple has error at most \(|p|^{a+1}\), since taking the
\(q\)-th power improves a congruence modulo \(p\) to one modulo
\(p^{a+1}\). Each factor therefore has Gauss norm \(H^d\) when
both cutoffs are strictly smaller, and at most \(H^d\) otherwise.
Multiplicativity gives
\[
 H^{dD}=\max\{ b^{mD},|p|^{(a+1)D},
                    \text{norms of the determinant coefficients}\}.
\]
Approximate modulo \(\mu^{mD}\), adjoining the two indicated
powers. The gluing and invariance test in Lemma~\ref{mx:norms}
uses only this equality.

One can take \(D\) to be the order of the subgroup of
\((\mathbb Z/q)^n\) generated by all exponents of the \(h_c\)
in the box. The subgroup generated by differences within
each individual support of \(u_{cI}\) also suffices since a
sum of \(q\) exponents becomes a sum of differences. The
corresponding box span is a unital subalgebra and a module
direct summand. Intersecting a common triangular filtration of
the split algebra with this subspace retains one-dimensional
or zero successive quotients carrying the same scalar actions.
This proves the smaller formula including vanishing coordinates.
\end{proof}

\begin{proposition}[Unsplit test field]\ResultNode{Unsplit test field}\label{mx:aunsplit}
The norm comparison and these powers, including the smaller
determinant, still work over a perfect complete rank-one tilt
with all real radii, infinite residue field and realization of
the boundary seminorms on the two charts. Require the inequalities
at all mixed points and agreement at every corresponding pair
using arbitrary chart lifts with branch factorizations as above.
No realization for added polynomial variables is needed.
\end{proposition}

\begin{proof}
A mixed point has a lift \(j\). Choose each branch scalar of the
correct norm and lift the residual unit after division, using
arbitrary lifts in other slots. This uses only the quotient and
coordinate lifting in Lemma~\ref{mx:represent}. Let \(\sigma_0\)
be its first component and \(u=\sigma_0(v)\). The partners are
exactly the evaluations congruent to \(\sigma_0\) modulo \(u\)
with coordinates
\[
                \sigma_0(x_i)+u\sigma_0(d_i)Z_i,\qquad |Z_i|\le1.
\]
This follows by first-digit comparison after dividing branches
by their scalars. Each tuple works uniquely by lifting, or by
the absolute Taylor expansion. In particular the forward
argument is unchanged. In reverse we need the field ideal norm
on this ball after extending the field to split the determinant.

Pass to a complete algebraically closed extension. The map
of untilts defined by the same equation preserves norms since
every old nonzero integral value is a sharp scalar times a unit
and both factors preserve their norms. Each root tuple now
supplies a canonical partner in the extended ball. Its parameter
residues are old. Indeed in an ordinary slot, or a branch slot
after removing its scalar, write the original Witt value as
\([c]+pD_0\), with \(c\) a unit in the latter case. For the
corresponding canonical value \([w]\) we have
\[
       w^\sharp=c^\sharp+p\overline D_0,\qquad
       w-c=u\epsilon,\qquad \epsilon=Z_i\ \text{or}\ cZ_i
\]
in the two cases. The Witt vector
\(([w]-[c]-[u\epsilon])/p\) has zero image in Witt vectors of the
residue field, by \(p\)-torsion freeness there. Its untilt value
is strictly small. Dividing the equality by \(u^\sharp\)
and using \(|p|\le|u|\) therefore gives the old residue of
\((p/u^\sharp)\overline D_0\) for \(\epsilon^\sharp\), which
proves the assertion.

The Taylor images of the field generators in \(Z\) are restricted
series since the increments have scale \(u\). Their maximum norm
on every old tuple is the same \(C=H^d>0\) by the agreement
hypothesis. The Gauss test over the infinite old residue field
bounds every coefficient by \(C\). Two tuples with equal residues
give values differing by strictly less than \(C\). Lift the old
residues just found to an old tuple. This gives the required
equality on every linear factor after the cutoffs, without
extending \(H\). For twists one can use Teichm\"uller units in
the comparison of paired points. They give every nonzero residue,
which suffices to test all homogeneous components by the same
Gauss argument.
\end{proof}

\begin{example}\ResultNode{Example}\label{mx:asharp}
Even a field realizing the required seminorms need not supply a
canonical lift of every mixed evaluation. Take a large algebraically
closed \(L\) of characteristic two as in Lemma~\ref{mx:represent},
with transcendence degree greater than the cardinality of
\(\mathbb Z_2\), put \(k=L(s)^{\rm perf}\), and use the Hahn
field \(k((t^{\mathbb R}))\). It is perfect by extracting roots
termwise and complete by stabilization below each exponent.
It contains the realizing field with coefficient field \(L\)
and the same exponents. This preserves all the original
realizations by the isometry just proved. Complete
\(\mathbb Z_2[X,Y]\) along \((2,X)\) and take \(E=2-X\).
Send \(X\) to \([t]\) and \(Y\) to \(1+4[s]\).
The square test of Example~\ref{mx:split} still excludes a sharp
value for the image of \(Y\), since exactly the same odd pole
obstruction holds over \(L(s)\).
\end{example}

\subsection{Two scales for an ideal}

\begin{proposition}\ResultNode{Proposition}\label{mx:ascale}
Take \(R=k[y_1,\ldots,y_l]\) with a finite absolute \(p\)-basis
of \(k\), and \(I=(x^m,J)\subset R[x]\) for a nonzero proper
ideal \(J\). Fix \(x\) and translate the \(y_i\), either alone
or together with the basis of \(k\), at scale \(x^g\) with
\(m,g>0\) integers. For the corresponding unscaled Taylor
operators \(D_\alpha\) and nonzero generators \(f\in F\) of \(J\)
put
\[
 d=\min\{|\alpha|:D_\alpha f\notin J,\ f\in F\},\qquad
 \lambda=\min_{v,f,\alpha}
           \frac{|\alpha|a_v}{a_v-v(D_\alpha f)} .
\]
In the second minimum take the height-one valuations of the
normalized extended Rees ring \(R[Jt,t^{-1}]\) over \(t^{-1}\),
\(a_v=v(J)\), \(v(D_\alpha f)<a_v\), and
\(1\le|\alpha|\le\min_{f\in F}\deg_y f\). Strict stability
holds exactly for \(m/g\le d\), norm stability exactly for
\(m/g\le\lambda\).
\end{proposition}

\begin{proof}
For \(h<m\), \(x^h c\in I\) for \(c\in R\) exactly when \(c\in J\).
For integral membership the analogous condition is
\[
 m v(c)\ge(m-h)a_v\quad\text{for every indicated }v.
\]
Necessity follows by assigning \(x\) Gauss value \(a_v/m\)
over the restriction of \(v\). For sufficiency note that
\(a_v\ge v(t^{-1})\), so \(c^m t^{m-h}\) has nonnegative order
at every height-one prime of the normalized extended Rees ring,
automatically so away from \(t^{-1}\). This normal domain is
Noetherian by finite type over a field. Taking the homogeneous
part of an integral equation gives \(c^m\in\overline{J^{m-h}}\).
Multiply its equation of degree \(l\) by \(x^{hml}\) to get
integrality of \(x^hc\) over \(I\), since the coefficient at
distance \(mj\) belongs to \((x^m)^{hj}J^{(m-h)j}\).
The valuation set is nonempty since a nonunit stays a nonunit
under integral extension and \(J\) is proper.

Apply both tests with \(h=g|\alpha|\), using the product rule.
The equivalence with norm invariance is the coefficient and
inverse-move test of Lemma~\ref{mx:moves}, using exactly the
selected slots. A top monomial in a generator of least degree
gives a scalar derivative in that degree, and larger degrees
cannot lower the bounds. Varying the rational \(m/g\) proves
independence of the generating set.
\end{proof}

For \(J=(y^2+z^3,z^4)\), \(p>3\), one has \(d=1\) by \(2y\).
For \(a=v(J)\) the inequalities \(v(z)\ge a/4\),
\(2v(y)\ge\min(a,3v(z))\) give \(\lambda\ge8/5\). Substitution
\(y=t^3,z=-t^2\) and Gauss value \(8/m\) on \(x\) give value
\(8g/m+3\) on \(2x^g y\) against eight on \(I\), proving equality.

For one variable and \(J=(\prod_i f_i^{n_i})\) with distinct
monic irreducibles let \(b_i\) be one for absolute translation,
and the largest power of \(p\) with \(f_i\in k[y^{b_i}]\) when
the coefficients are fixed. Then
\[
       d=\min_i b_i p^{v_p(n_i)},\qquad
       \lambda=\min_i b_i n_i .
\]
Indeed the first positive degree for \(f_i\) is \(b_i\), with
some coefficient prime to \(f_i\). For ordinary translation this
is the derivative after extracting the indicated power from
the exponents. In the absolute case, if the ordinary derivative
vanishes some coefficient is outside \(k^p\) by irreducibility
and has nonzero basis derivative. Monicity keeps these derivatives
of smaller degree. At \((f_i)\) other factors become series
units. Raising the translated \(f_i\) to \(n_i\) gives its first
coefficient outside \((f_i^{n_i})\) in degree \(b_i p^{v_p(n_i)}\)
by first raising to the \(p\)-part and then the prime-to-\(p\)
part. Each term of degree \(j\) has order at least
\(n_i-\lfloor j/b_i\rfloor\), with order zero attained at
\(j=b_i n_i\). These give the two formulas by the same Gauss
test over the \(f_i\)-adic order and the integral-power test,
since divisibility by the required power of \(J\) can be checked
at each \(f_i\).

\subsection{Moving balls of arbitrarily small radius}

\begin{proposition}\ResultNode{Proposition}\label{mx:afine}
Under the chart assumptions of Proposition~\ref{mx:translate},
strict moves commute as a relation with every closed ball
relation of radius \(0<s<1\) and every open one of radius
\(0<s\le1\). The assertion includes a fixed base. Thus a chain
of the two relations reduces to one step of each, in either order.
\end{proposition}

\begin{proof}
It suffices to transport the reverse move \(Q\to P\) starting
at \(Q'\) in a closed \(s\)-ball of \(Q\). For an open ball
take a smaller closed ball. Let \(|d|=s\). At any chosen chart
lift \(j\) of \(Q\) there is a lift \(j'\) of \(Q'\) congruent
modulo \([d]\) on the entire chart and relatively so in branch
slots. Indeed in the quotient at \(Q'\) lift the differences
divided by \([d]\), removing the old coordinate first in each
branch slot. Use them to prescribe the new coordinates over
\(j\bmod [d]\). The expansion on these increments converges in
\(W\) for \((p,[d])\) and gives the congruences. Its reduction
in the destination agrees on coordinates and is uniformly close
on the ring, so is the required evaluation by Lemma~\ref{mx:balls}.
In particular this works below the first-digit cutoff.

In the positive-level case choose open base parameters realizing
the base of \(P\) from \(j\) by the displacement formula above.
Evaluate the displaced chart map in Proposition~\ref{mx:translate}
twice, starting at \(j,j'\) with exactly the same parameters.
The two readings before imposing the displaced equation agree
modulo \([d]\) by continuity. The denominators are units by
the zero-section condition. The first output equation \(\eta\)
generates the untilt ideal of \(P\) by distinguishedness. For
the second equation \(\eta'\), the two displaced base boundary
monomials still agree relatively modulo \([d]\). Indeed each
has the old base monomial multiplied by the appropriate product
of factors \(1+h^N C_i\), and the old monomial is a product
of branch powers and a unit. Therefore
\[
                         |\eta|_{\eta'}\le bs.
\]
To obtain precisely \(P\), divide its desired torus values by the
unchanged Witt representatives read in this first output. The
ratios are units of residue one by the leading term condition,
since after removal of the common branch scalar the residue of
a Witt unit is independent of the quotient. Lift these ratios
to Witt units and use the same twist in both outputs, fixing the
base. Agreement on the base and the torus identifies the first
output with \(P\) since on inverting the boundary and the torus
axes the model is an open of the base times the torus. The second
output \(P'\) is a strict move of \(Q'\), with the same bound on
the base parameters and the same residue condition on torus
coordinates.

To compare outputs, lift any function read by the completed
target map to the completed localized polynomial model before
imposing the displaced equation. This is possible by successive
corrections in powers of the boundary, since \(p\) is in its
ideal in the quotient. Include the twisting variables by the
coaction before evaluating them. The representatives then agree
modulo \([d]\), and relatively on homogeneous branch parameters
by the unit ratios of Proposition~\ref{mx:translate}. Altering a
representative in the first output costs at most \(bs\) in the
second, which is enough since every branch norm is at least
\(b\). This proves \((*)\).

For a fixed base use just the same twist in the original two
quotients. The equation comparison already holds by \((*)\).
On a graded affine compare homogeneous summands with the same
character unit. The absolute bound persists on localization at
the centre by inversion of units and the relative bound follows
using homogeneous branch generators. A local change of generator
uses only the absolute estimate on its unit ratio. Thus no grading
on the local ring is required.

Both relations are equivalence relations, allowing identity
steps. For moves use the ultrametric inequality of \((*)\) on
the base at fixed norm, and that two sharp representatives of
the same nonzero torus value have ratio of residue one. The
interchange just proved, its reverse and transitivity give the
last claim.
\end{proof}

In these tests one may equally start from a valued evaluation of
a local subalgebra of the function field with kernel its maximal
ideal, containing a witnessing chart \(A\) on which values are
integral. Localize \(A\) at the kernel of the evaluation on it,
which is possible inside the given ring. This gives a tube
representative with centre at the prime of functions of norm
less than one, since the boundary has norm strictly between zero
and one. Its support is off the boundary, where the modifications
are isomorphisms. The centre local ring and those of all its
projections retain their evaluations. Separatedness ensures that
using another witnessing chart gives the same map on their common
domain, by equality at the generic point. This explains why all
ideal values in these ball and control tests can be read on tube
points.

\subsection{A canonical stable majorant}

For a homogeneous admissible ideal \(I\) and a point \(P\) let
\(E_I(P)\) be the supremum of \(|I|\) along finite chains of
strict moves and open \(\tau\)-ball steps. Use the identity in
the absence of strict moves. This is a more precise version of
the second assertion of Theorem~\ref{mx:four}.

\begin{theorem}\ResultNode{Theorem}\label{mx:aorbit}
For \(\pi^M\subset I\) with \(M\ge1\) and \(n\) bounding the
coordinate counts of the enlarged double charts, put
\[
                  d=p^{M-1},\qquad D=d\,p^{(Md-1)n}.
\]
There is a stable integrally closed admissible \(J\) with
\(|J|=E_I^D\). The supremum is unchanged on allowing closed
\(\tau\)-balls. It is the least majorant constant on the two
relations and satisfies
\[
 E_{I+I'}=\max(E_I,E_{I'}),\qquad E_{II'}=E_I E_{I'} .
\]
\end{theorem}

\begin{proof}
First, for a homogeneous ideal \(L\) on the field product frame
of Proposition~\ref{mx:twofamilies} let \(\sigma_U,\rho_W\)
be the two substitutions. The smallest ideal containing \(L\)
and strictly stable under both is generated by the coefficients
of
\[
                       F_j(U,W)=\sigma_U(\rho_W f_j)
\]
for homogeneous generators \(f_j\). Indeed another first
substitution adds to \(U\). Another second substitution with
variables \(K\) gives \(F_j(U,W+g(U,K))\) by reordering in
Proposition~\ref{mx:twofamilies}. Here one first combines the
two second substitutions with independent variables, then
substitutes \(g\), avoiding any coefficient action on \(g\).
All coefficients are integral, the change has zero constant
term, and the product rule proves strict stability. Homogeneity
follows from the parameter weights. Minimality follows by applying
the two substitutions successively. This calculation localizes
by inversion of series with unit constant and is independent of
charts by invertible integral parameter changes. It therefore
gives a coherent ideal \(C(L)\). If \(t^k\in L\), modulo \(t^k\)
one may use just the coefficients of numerators after clearing
the polynomial denominators of the two rational substitutions,
normalized to constant one. Both series division and multiplication
by those denominators preserve the generated coefficient ideal.

By the Gauss test of Lemma~\ref{mx:moves}, \(|C(L)|\) is the
supremum of \(|L|\) after one open first move and one open second
move from the given point in any such chart. Likewise the Gauss
norm of the entire presentation word on \(L\) at a point above
a step-closed set on which that norm of \(L\) is prescribed and
constant along steps is the starting value. Indeed the open word
has this value throughout by the dictionary, including the torus
by homogeneity, and taking the parameter radii to one computes
its Gauss value.

Take for \(L\) the field ideal with norm \(S_I^d\) above the
mixed points, where \(S_I\) is the closed ball supremum.
To see the exponent directly, in Theorem~\ref{mx:sup} the
initial truncated Witt expressions lie in \(W((S/p)[Z])\)
before perfection by the finite length lift of
Proposition~\ref{mx:aprimary}. Each digit correction uses at most
one inverse Frobenius. After \(M-1\) corrections the remaining
untilt error is at most
\(\max(b|a_{M-1}|,b^M)\), sufficient for the cutoff. Thus the
polynomial coefficients after raising to \(d\) already give
\(L\) on the field side, with \(\mu^{Md}\) adjoined. The
comparison holds for every partner since canonical lifts within
\(b\) have the same ball and product balls project onto base
balls. The powers agree on overlaps, so take integral closures
and pull to the final product as in Lemma~\ref{mx:strictdict}.

Now descend \(C(L)\) by that lemma. Polynomial bundle contraction
costs no exponent. The lower bound \(b^{Md}\) is still valid so
Proposition~\ref{mx:aprimary} applies with \(m=Md,\ a=Md-1\)
in reverse, giving exactly \(D\) overall. Take integral closure.
Stability of the descended norm and the inclusion \(L\subset C(L)\)
give \(|J|\ge E_I^D\). Conversely every endpoint of the two
open moves projects to a point in the chain, and the open
supremum of \(I\) there equals \(S_I\) by the polynomial Gauss
test. This gives \(|J|\le E_I^D\). The same open and closed
supremum equality applied to \(J\) gives constancy on closed
balls by symmetry. Leastness and the sum formula are immediate.

For a finite list use common \(M,d\). The two-move suprema can
be approached simultaneously. At parameter radii below one
choose a maximizing series per ideal, normalize by its Gauss
norm and avoid the zeros of all its nonzero reductions at once
over the infinite residue field. Let the radii increase to one.
At each projected endpoint do the same with the finitely many
polynomials computing \(S_I\), approaching the closed radius
from within. A maximum at the cutoff is automatic by the
boundary power included. This yields points of the original
chain approaching all the suprema simultaneously. Multiplying
ideal norms gives the product formula.
\end{proof}

By Proposition~\ref{mx:afine}, \(E_I\) can also be computed as
the supremum of \(S_I\) over one strict move, or by taking first
the strict-move supremum and then the ball supremum, open or
closed.

\begin{corollary}\ResultNode{Corollary}\label{mx:aretract}
The vector \((E_I(P))_I\) is realized by a unique boundary
seminorm satisfying the maximum rule on weight decompositions
on graded affines. Its centre generalizes that of \(P\). On
vectors of admissible ideal norms the resulting map is an
increasing continuous retraction in the product topology.
Its value is the greatest vector agreeing on stable coordinates
and the least fixed vector above the input.
\end{corollary}

\begin{proof}
Work on a graded affine containing the centre. All steps keep
that centre by the relative and residue tests. For homogeneous
\(f\) write \(h(f)\) for the supremum of its norm on the chain.
Extend \((f)+\pi^m\) to an admissible homogeneous ideal by
contraction from this open. Indeed on invariant affines this is
the contraction on a finite cover by homogeneous principal opens,
hence homogeneous and coherent, and still contains \(\pi^m\).
The product formula applied to two such ideals and passage to
\(m\to\infty\) gives \(h(fg)=h(f)h(g)\), since all other terms
of the product have norm at most \(b^m\). On arbitrary elements
take the maximum over homogeneous terms. This gives a multiplicative
seminorm, since the sum of the last maximizing weights in a
lexicographic order admits just one maximizing pair, and zero
maxima cause no difficulty. It dominates the starting seminorm,
so its centre is a generization. It has the desired values by
homogeneous generation. Use realization for this single boundary
seminorm, without asserting that it is an actual member of the
chain.

The maximum rule persists on homogeneous principal localizations
at elements of norm one and hence on other graded charts through
the new centre. Any candidate is centred in the original affine
by testing the reduced ideal of its complement plus the boundary
ideal, which has value one. Then the extended ideals above force
its values on homogeneous functions in the limit. This proves
uniqueness. Each output coordinate is a positive root of one
stable input coordinate by Theorem~\ref{mx:aorbit}, giving
continuity and monotonicity. Stable coordinates do not change.
The assertion on greatest vectors follows by applying the
majorization to the whole fibre, and leastness among fixed
upper bounds follows by monotonicity.
\end{proof}

\subsection{Principality without a crossings assumption}

\begin{corollary}\ResultNode{Corollary}\label{mx:alink}
At any corresponding points of the mixed and field frames let
\(I,J\) be stable ideals matched up to positive powers with
\(I',J'\). The centres on the normalized \(I,I'\) models agree
in each of the following tests separately.
\begin{enumerate}
\item The boundary has strict crossings.
\item The transform of the second ideal is principal.
\end{enumerate}
Under the first condition constancy of the second norm throughout
the open logarithmic unit ball on the mixed model is equivalent
to control of the second ideal on the field model.
\end{corollary}

\begin{proof}
Pass to the middle pair by pulling up on the mixed side and
contracting on the field side, changing powers to achieve equality.
The extra open polynomial bundle on the field side causes no
loss by Lemma~\ref{mx:strictdict}. Integral closure preserves
the tests. Indeed if the extended closure is generated by \(a\),
write the extended ideal as \(aL\). An integral equation for
\(a\) gives \(1\in L\) by cancellation. In the opposite direction
divide an integral equation by powers of a generator and use
normality. This also identifies the two normalized blowups by
their universal properties. They commute with polynomial and
Laurent extensions by normality, as in Theorem~\ref{mx:wfour}.
Local principality is detected by faithfully flat local extension.
For the crossing test at an arbitrary point of such a product
lift parameters of the regular fibre and kill them. The resulting
local ring is flat over the base with extended maximal ideal,
by the local flatness criterion for the successive fibre
nonzerodivisors. Thus the old cotangent space after scalar extension
is its cotangent space. The fibre parameters are independent already
in the original cotangent space of the product, so the dimension
and embedding dimension have both increased by the fibre dimension.
The same computation preserves and reflects independence of old
branch classes, with branches still prime. The open unit balls
project onto the corresponding balls by freely lifting added
coordinates at the given residue. This proves all reductions
to the middle models.

If the original chart has \(l\) coordinates one can restrict the
radii to \(\tau\) in at most \(2l\) slots, keeping unit radii in
all the others. For each replacement \(x_i=X_i/\lambda_i\)
restrict both entries and retain the original restrictions in
unreplaced slots. Quotients of relative changes below \(\tau\)
still satisfy that bound. Partner comparison and projection
prove constancy throughout these polydiscs for both pairs at
once. Here \(l\) equals local dimension plus residue \(p\)-degree
in logarithmic units, namely \(\log_p[\kappa:\kappa^p]\) for
the residue contribution. Indeed modulo \(p\) on the lifted chart
the Frobenius rank is \(p^l\), also the length after killing the
\(p\)-th powers of parameters times the residue degree of Frobenius.
The length is \(p^{\dim}\) by regularity. Quotienting the lift by
the boundary equation instead preserves dimension and residue.
Thus even the count \(r\ge4l+1\) suffices for the usual determinant
test. Theorem~\ref{mx:transfer} needs only the strict inequality
\(b<\tau\) with the constancy hypothesis and gives the crossing
test in both directions and the comparison of unit balls. On a
crossing model control is the full Taylor supremum test of
Lemma~\ref{mx:moves}. This proves the assertion concerning control.

For the remaining test apply Lemma~\ref{mx:centres} to the first
pair and to the product with the second pair. The resulting
bijections commute with projections by correspondence of centres,
since every boundary point of a product model occurs. The fibre
of the projection from the normalized product model over a point
of the first model is a singleton exactly when the second ideal
is principal there. Principality gives an isomorphism nearby by
the universal property. Conversely choose an affine neighbourhood
of the sole point over an affine base neighbourhood. Properness
lets us shrink the latter by a principal open to avoid the image
of the complement. The inverse image is now affine, hence finite
over the base by properness (\cite{Stacks}, \stacks{01WN}), and
birationality and normality give an isomorphism. Principality
follows, proving the criterion even at a singular centre.
\end{proof}

For fixed-base moves all assertions of Theorem~\ref{mx:four}
can accordingly be obtained using the single family. The strict
moves over a fixed base are precisely principal-unit twists on
the torus coordinates on the support, by the open immersion
used in Proposition~\ref{mx:afine}. They preserve every homogeneous
ideal norm. Stability and all control comparisons are therefore
unchanged, and the sets tested for equality in the majorant
assertion satisfy the single-family test as well.
\section{Tests on the reduced boundary and optimal precision}
\label{mx:discsharp}

We give two refinements of the chart comparison. In the first,
the equality needed for transfer can be checked at finitely many
divisorial orders on the characteristic-\(p\) side. In the second,
the number of roots required for uniform approximation need not
equal the number of distinct values at a single test point.

\subsection{Fractional presentations of a section}

Retain the coordinates and log lift \(\Phi:S\to S'\) of
Proposition~\ref{mx:sectiondisc}, taking the equation \(E\)
to a unit times \(E'\) and the boundary \(\mu\) to a unit
times \(\mu'\). The expansion downstairs into the moving series
quotient is denoted by \(k\). Let \(b\) be the norm of \(\mu\).

\begin{proposition}\ResultNode{Proposition}\label{mx:sfrac}
Suppose a finite list containing \(f_0\) has constant maximum
norm \(B>0\) on the given open polydisc and its image modulo
\(E'\) is generated by \(\Phi(f_0)\). The section and the
determinant bound hold under the following assumptions alone.
\begin{enumerate}
\item For every \(v\in S'\) and \(l\ge1\), modulo \(E'\)
one can write
\[
 \Phi(a_1)=\Phi(f_0)^m u,\qquad
 \Phi(a)=\Phi(a_1)(v-(\mu')^l y)
\]
with \(a,a_1\in S\) of norms at most \(B^m\) on the disc,
\(m\ge0\), \(u\) a unit and \(y\) integral upstairs.
\item Whenever \(\Phi(e)\in(E',\Phi(f_0)^m(\mu')^l)\),
the norm of \(e\) on the disc is pointwise at most
\(|f_0|^m b^l\), for all \(m,l\ge0\).
\end{enumerate}
The section is unique among maps extending \(k\) and killing
\(E'\).
\end{proposition}

\begin{proof}
At zero \(f_0\) has norm \(B\), so \(a_1\) has norm \(B^m\).
By Lemma~\ref{mx:division}, \(k(a)/k(a_1)\) is defined in the
series quotient and the denominator has constant norm \(B^m\).
For two choices at orders \(l,l'\) the cross difference satisfies
the second test with exponent the sum of the two denominator
exponents and order \(\min(l,l')\). The ratios thus form a
Cauchy family with bound \(b^{\min(l,l')}\) on differences.
Sums and products using common denominators give a homomorphism
in the limit. For the image of the lower ring and the equation
use constant approximations. Each ratio specializes at zero
within \(b^l\) of the required value. Every possible section
has this same approximation bound throughout the disc since
it sends the upper monomial to the lower monomial times a unit.
The upper branch estimates and the determinant bound now follow
as in Proposition~\ref{mx:sectiondisc} by factoring the boundary
and comparing the linear expansions.

On the normalized chart localized further at a function \(h\)
one obtains the first hypothesis by approximating the upper
class by \(z/h^j\) and clearing a common power \(f_0^m\) on
\(z,h^j\), both in the normalization of the ordinary ratio
chart. The bounds hold by integrality, and the second test
follows from the direct section. On a general affine open
containing the centre one can instead use the direct section
localized at that centre. Every point on the disc has that
same centre, and agreement of sections on the open follows
by the same fractions on a principal neighbourhood of it.
Indeed the extra localization denominators are units in the
series quotient by their central value. Powers of \(f_0\) are
cancellable by divisibility by a Teichm\"uller scalar times a unit.
\end{proof}

There is also a useful criterion independent of the disc on
the opposite side. Use the two pairs of equations with indices
\(s,o\) as in Lemma~\ref{mx:unique}. Form the matrix of first
normalized increments over \(S'\) before imposing either equation
and denote its determinant by \(\Delta\). For radius \(b^{1/r}\)
in \(l\) slots and radius one elsewhere, \(2l+1\le r\) gives
\(|\Delta|^2>b\) by the section calculation. The two quotient
norms of \(\Delta\) agree by first-digit comparison. When this
strict bound holds at all lifts, \(\Delta\bmod E'_s\) is a unit
times a monomial at every regular crossing centre admitting the
valuation tests. Otherwise a prime through the centre contains
it and avoids \(\mu'\). On the resulting local domain a
dominating discrete valuation gives a test positive and strictly
small on \(\mu'\), killing the determinant, which is impossible.
Thus \(\Delta\) divides a boundary power and the assertion follows
by factoriality.

\begin{lemma}\ResultNode{Lemma}\label{mx:suni}
Under this strict determinant bound, uniqueness in
Lemma~\ref{mx:unique} requires on side \(s\) only the following
property. To every order in \(\mu'\), every upper function
modulo \(E'_s\) can be approximated by a lower fraction whose
denominator upstairs divides a power of \(\Phi(\mu)\).
\end{lemma}

\begin{proof}
This property gives uniqueness on side \(s\) at once. Cancel
the nonzero denominator in a common quotient and compare modulo
arbitrarily high powers of the boundary. It holds on the localized
normalized chart because \(f_0\) there divides a boundary power.
For two maps on side \(o\) agreeing downstairs take the Witt
lifts \(j_1,j_2\) of Lemma~\ref{mx:unique} and the same two
targets \(U,U_*\). In \(U_*\) the projected lower maps agree to
absolute and relative precision \(b\). Put \(d=|j_2(\Delta)|\),
the same in both targets since \(d^2>b\). The contraction in
Proposition~\ref{mx:jac} gives a correction at \(j_2\) of size
at most \(b/d\) inducing \(j_1\Phi\) there. Indeed that argument
only requires uniform nearness and the coordinate bounds in the
chosen quotient. It gives uniqueness among uniformly near maps
with normalized increments below \(d\), by using as radius the
maximum of the norms of any two solutions, since the Lipschitz
factor is at most that radius divided by \(d\). The correction
kills \(E'_s\) by the equation identity and therefore equals
\(j_1\) in \(U_*\). All upper differences, relatively for branches,
are now bounded by \(b/d\). This bound passes back to \(U\)
by first digits after removing common branch scalars, since
\(b/d\ge b\). There the lower differences are zero and \(b/d<d\),
so the same uniqueness identifies the original maps.
\end{proof}

Consequently two centred field embeddings of the fraction field
of the completed local domain upstairs that agree on a subring
containing the lower affine image agree everywhere. The nonzero
branch coordinates survive by faithful flatness. Agreement
downstairs extends to the boundary completion by geometric decay
of the powers of the monomial. Apply the lemma, then localize
and pass to the maximal ideal completion by the same decay for
a finite set of generators. For the last descent in
Theorem~\ref{mx:transfer} one may in general take any local map
of complete Noetherian local domains with normal source, finite
residue extension, and extended maximal ideal containing a power
of the new maximal ideal. Equality of dimensions modulo a common
nonzero nonunit gives equality of dimensions. Lifting a vector
space basis of the finite closed fibre gives finiteness by
successive approximation, and the dimension test gives
injectivity. If the induced field extension is separable and
there is at most one centred extension of the given embedding
into an algebraically closed valued field, its degree is one.
Indeed integrality bounds all conjugates and the maximal ideal
power condition centres them all. Normality then gives the
isomorphism.

\begin{remark}[Size of the test field]\ResultNode{Size of the test field}\label{mx:srealize}
The large Hahn field chosen in Lemma~\ref{mx:represent} also
realizes seminorms bounded on a Noetherian \(I\)-adically complete
ring with \(p\in I\), essentially finite type reduction over
\(k\), and strictly small on \(I\). Indeed the ring embeds as a
set in the product of its truncations, each of cardinality at most
\(\max(|\Lambda|,\aleph_0)\) by finite generation of the graded
pieces. The same argument applies to completed local domains and
their injective tests by dominating discrete valuations
(\cite{Stacks}, \stacks{00PH}). For a trivial seminorm on the
fraction field modulo the kernel first adjoin a variable of
strictly small positive Gauss norm.

Even the polynomial realization property over \(k^{\rm perf}\)
suffices here in place of the Hahn construction, given the untilt
and splitting properties. First take a bounded polynomial seminorm
over \(\Lambda\) small on its parameters \(p,t_j\). In the
completed algebraic closure of its field modulo the kernel choose
a tilted scalar \(h\), \(0<|h|<1\), bounding these norms from above.
The reduction modulo \(h^\sharp\) identifies with tilt reduction
modulo \(h\), since the Witt ideal generated by \([h]\) and the
Fontaine equation equals \(([h],p)\). Lift the resulting residue
coefficient map of \(k\) to the tilt with prescribed sharp
preimages of the residue basis lifts, using the absolute basis
in each successive quotient by powers of \(h\). Extend to the
perfection. Adjoin variables \(x_0,T_j,Y_i\) representing sharp
preimages of the values of \(p,t_j\) and the polynomial variables.
Realize this same polynomial seminorm in the test field and
pass to the perfection \(B\) of that polynomial ring.

On \(W(B)\) the original evaluation and the new one with equation
\(p-[x_0]\) give identical norms. Indeed replace \(p\) in the
digit correction of Theorem~\ref{mx:sup} by \([x_0]\). Both
evaluations stay unchanged, and the two norms agree above every
cutoff \(|x_0|^l\), or by first digits if \(x_0\) evaluates to
zero. Lift the ground map into successive quotients of \(W(B)\)
by powers of \((p,[T_j]:j)\) with the specified residues and
parameter coordinates, by the absolute basis on \(\Lambda/p\).
Use \([Y_i]\) for the variables. Both evaluations of these
approximants converge with errors at most \(|h|^l\) at level
\(l\). The first limit is the original map by coordinate uniqueness
modulo powers of \(h^\sharp\), proving polynomial realization
over \(\Lambda\).

For the complete ring above, lift the coefficient map from
\(\Lambda\) modulo \(I\) through its powers with \(t_j\) sent
to zero. Apply polynomial realization to finitely many lifts of
algebra generators before localization and generators of \(I\).
The presentation kernel vanishes by equality of norms. Invert
the elements which are units of the complete ring, all of norm
one. The resulting subring surjects modulo \(I\) and is dense
by correction with monomials in its ideal generators. Their
maximum norm is strictly below one, giving convergence in the
chosen untilt. Thus this argument retains the window comparison
also with a test field specified only by the realization
properties.
\end{remark}

\subsection{The price of approximating every representative}

Call a field representative exact for a mixed point if its
canonical Witt lift gives that evaluation in the specified
quotient. We work again with splitting. In the chart equation
\(p-\mu g\) assume \(g\in(\mu^{a-1},p)\), \(a\ge1\). Factoring
out a unit rewrites the equation as \(p-\mu^a G\).
Write \(b=|\mu|\), fix \(m\ge1\), and put
\[
         k=\left\lfloor(m-1)/a\right\rfloor,\qquad q=p^k .
\]

\begin{proposition}[Optimal forward exponent]\ResultNode{Optimal forward exponent}\label{mx:sforward}
For every \(h\in S\) there is \(c\in S/p\) such that, at every
field evaluation \(z\) with canonical lift \(j_z\),
\[
   \max(|j_z(h)|,b^m)^q=\max(|z(c)|,b^{mq})
\]
where the left-hand value uses the canonical quotient.
The uniform exponent \(k\) in this Frobenius power cannot be
lowered, even for linear \(h\).
\end{proposition}

\begin{proof}
Use Proposition~\ref{mx:aprimary} on one element before adjoining
cutoff generators. Since \(|p|\le b^a\) the error bound there
suffices after \(k\) corrections. To test sharpness for \(k>0\)
take the completion of
\(\mathbb Z_p[T,X_i,Y_i:1\le i\le k+1]\) at \((p,T)\),
\(\mu=T\), equation \(p-T^a\), and \(h=\sum_i(X_i-Y_i)\).
These are free charts by the polynomial basis calculation and
completion. The mixed coefficient ring is a discrete valuation
ring by Eisenstein.

Let \(P_j\) be the ordinary Witt coordinates of
\(\sum_i([X_i]-[Y_i])\). The integral ghost identities
\[
       \sum_{l=0}^j p^l P_l^{p^{j-l}}
                     =\sum_i (X_i^{p^j}-Y_i^{p^j})
\]
give at \(X=Y=\lambda\) the derivatives
\(\partial_{X_i}P_j=\lambda_i^{p^j-1}\), by differentiating,
using vanishing on the diagonal, and cancelling \(p^j\) before
reduction. Take the \(\lambda_i\) linearly independent over
\(\mathbb F_p\) in a finite field of constants. For \(0\le j\le k\)
the matrix is invertible. Multiplying each column by \(\lambda_i\)
shows a row dependence would give a nonzero additive polynomial
of degree at most \(p^k\) with at least \(p^{k+1}\) roots.
Keeping \(Y=\lambda\), solve \(P_0=\cdots=P_{k-1}=0,\ P_k=U\)
in formal series over the finite field with \(X(0)=\lambda\),
using this matrix at each order. Evaluate \(T,U\) on the field
side at norms \(b,b^\theta\) with \(0<\theta<1\) irrational.
The first nonzero digit gives norm
\(b^{ak+\theta/q}>b^m\), since later terms have norm at most
\(b^{a(k+1)}\). Every nonzero evaluation of an element of
\(S/p\) has norm exponent in \(\mathbb N+\theta\mathbb N\),
by substitution into the series in \(T,U\) and unique smallest
weight. The exponent \(akp^s+\theta p^{s-k}\) for \(s<k\)
is impossible.
\end{proof}

In reverse, given \(c\in S/p\) seek one monic polynomial over
\(S\) of positive degree whose roots in every mixed quotient
approximate precisely the values \(z(c)^\sharp\) of all exact
representatives. Each root must be within \(b^m\) of some such
value, and each value within \(b^m\) of some root. Count values
at one point modulo errors of norm at most \(b^m\).

\begin{theorem}[Optimal degree]\ResultNode{Optimal degree}\label{mx:sdegree}
For \(n\ge1\) coordinates and \(m\le a\) the least uniform degree
and the largest possible count are both one. Otherwise put
\[
   d=q/p,\quad \delta=m/a-k,\quad
   \sigma_j=\sum_{i=1}^j p^{-i},\quad
   t=\min\bigl(\{n\}\cup\{1\le j\le n:\delta\le\sigma_j\}\bigr).
\]
The least uniform degree is \(d^n p^t\). The largest count at
one point is
\[
 \begin{cases}
 d^n,&\delta\le 1/(p-1),\\
 q^n,&\delta>1/(p-1).
 \end{cases}
\]
In particular for \(a=1\) the degree is \(q^n\) even in
characteristic two, where the count for \(m>1\) is only
\((q/2)^n\).
\end{theorem}

\begin{proof}
The box construction of Theorem~\ref{mx:sup} applied with
\(Z_i^q=x_i\) approximates in both directions by
\(Y^q\), \(Y=\sum_{I<q}c_I Z^I\), using lifted coefficients
of \(c\). Indeed any root tuple supplies a simultaneous exact
representative by lifting the roots to Teichm\"uller scalars,
and conversely take roots in the tilt. The error is at most
\(|p|^{k+1}\le b^m\). This proves the degree \(q^n\) bound
and settles \(k=0\). Assume \(k>0\).

\paragraph{A shorter root tower.}
Write \(W_i=Z_i^p,\ W_i^d=x_i\) and separate the terms of
\(Y^q\) with all exponents divisible by \(p\):
\[
                       Y^q=P(W)+q f_0(Z).
\]
Here divisibility of the remaining coefficients follows by
differentiation in a variable with exponent prime to \(p\)
over a universal integral polynomial ring. Work over the free
\(W\)-algebra given by the displayed power equations. For each
\(f_j=\sum_{I<p} h_I Z^I\) over this algebra put
\[
 A_j=\sum_{I<p}h_I^p W^I,\qquad f_{j+1}=(f_j^p-A_j)/p .
\]
The multinomial identity gives integral coefficients. If \(t<n\),
adjoin only
\[
          B_j^p=A_j+pB_{j+1}\quad(j=t-1,\ldots,0),\qquad B_t=0 .
\]
Use the characteristic polynomial of multiplication by
\(P(W)+q B_0\) in this free algebra of rank \(d^n p^t\).
For each tuple \(W\) the choices of roots on both sides exist,
and each gives a root of its multiplication polynomial with
all roots so obtained by the local Artin factor calculation.
For any of these choices
\[
                   |B_j-f_j(Z)|\le b^{a\sigma_{t-j}} .
\]
Start at \(j=t\) with bound one. For \(h=t-j\) the difference
of \(p\)-th powers has norm at most
\(b^{a(1+\sigma_{h-1})}=b^{ap\sigma_h}\). A difference larger
than \(b^{a\sigma_h}\) would have its \(p\)-th power strictly
dominating the other terms of the binomial difference since
\(\sigma_h<1/(p-1)\). This proves the estimate, and the final
error after multiplication by \(q\) is at most \(b^{a(k+\sigma_t)}
\le b^m\). For \(t=n\) retain the original full box.

When \(\delta\le1/(p-1)\), two choices of \(Z\) over one \(W\)
change \(Y\) by at most \(|p|^{1/(p-1)}\). Indeed nontrivial
\(p\)-th roots of unity have this distance from one in mixed
characteristic, by factoring the cyclotomic polynomial at one
and taking ratios by geometric sums. In characteristic \(p\)
there is no change. Each \(p\)-th power improves a valuation
bound at least \(1/(p-1)\) by at least one in units \(v(p)=1\).
Thus the class of \(Y^q\) depends only on \(W\) and the count
is at most \(d^n\). The full box always bounds it by \(q^n\).

\paragraph{Separated values.}
For both lower bounds complete \(\mathbb Z_p[X_1,\ldots,X_n]\)
at \((p,T)\), where \(T=X_n=\mu\). Take \(p-T^a\) as equation
and \(c=1+\sum X_i\). Choose a canonical mixed point with
\(T\) of norm \(b\) and the remaining variables units of
algebraically independent residues. Write \(x_i\) for their
values, \(z_i^q=x_i,\ w_i=z_i^p,\ y=1+\sum z_i\), and normalize
by \(v(p)=1\), so the error threshold is \(k+\delta\). The
difference of \(y^q\) and the value at \((\xi_i z_i)_i\) for
\(\xi_i^q=1\) has factors
\[
         1-\omega+\sum_i(1-\omega\xi_i)z_i,\qquad\omega^q=1 .
\]
At each cyclotomic level \(p^l\) nonzero differences from one
for primitive roots have valuation \(1/(p^{l-1}(p-1))\), by the
same polynomial and geometric sum calculation. Ratios at equal
level reduce to \(\mathbb F_p^\times\). The last slot adds
\(1/(aq)\), smaller than the gap between distinct levels.
Thus there is no lowest-order cancellation, by independence
of the residues of \(1,z_1,\ldots,z_{n-1}\).

If any \(\xi_i\) has order at least \(p^2\), the \(p\) factors
with \(\omega^p=1\) each have valuation at most
\(1/(p(p-1))+1/(aq)\). The remaining factors contribute at
most \(k-1\) by their constant terms. Hence the total is at most
\[
              k-1+1/(p-1)+p/(aq)< k+\delta
\]
since \(q\ge p^2,\ \delta\ge1/a\). This separates the \(d^n\)
tuples \(w\). If \(\delta>1/(p-1)\), for any distinct tuples
separate only the factor \(\omega=1\). The bound is
\(k+1/(p-1)+1/(aq)<k+\delta\), since the positive gap
\(\delta-1/(p-1)\) is at least \(1/(a(p-1))\).
This proves both exact counts.

\paragraph{Degree forced by approximation.}
The chart image lies in the completion \(K\) of
\(\mathbb Q_p(x_1,\ldots,x_n)\). For a root \(\beta\) of any
competing polynomial approximating \(y^q\) let
\[
                E=K(\beta),\quad H=K(w_i:i),\quad L=K(z_i:i).
\]
Every \(E\)-embedding of \(EL\) preserves the valuation by
completeness and uniqueness of extension. It takes \(y^q\)
within the threshold of itself. By separation it fixes all the
\(w_i\). Thus \(H\subset E\) by separability. The Eisenstein
equation \(x_n^a=p\) and algebraic independence of unit residues
give \(v(K^\times)=\tfrac1a\mathbb Z\) and residue field
\(\mathbb F_p(\bar x_i:i<n)\). Indeed the latter variables
have the Gauss valuation and the powers of \(x_n\) below \(a\)
have distinct values modulo \(\mathbb Z\). For \(e=d,q\)
and \(u_i=z_i^{q/e}\),
\[
 v\left(\sum_{I<e} c_I u^I\right)
     =\min_{I<e}\{v(c_I)+I_n/(ae)\},\qquad c_I\in K .
\]
Distinct last indices give distinct cosets, and at fixed last
index the residual box monomials are independent over
\(\mathbb F_p(\bar x_i:i<n)\) by the polynomial basis.
In particular \([H:K]=d^n\), \(w_n\) is a uniformizer of \(H\)
and \(\mathcal O_L\) is free over \(\mathcal O_H\) on \(z^I\),
\(I<p\), by the same minimum calculation.

Specialize the earlier \(f_j,A_j\) for \(Y=1+\sum Z_i\).
In \(E\) form
\[
 b_0=(\beta-P(w))/q,\qquad b_{j+1}=(b_j^p-A_j)/p .
\]
By binomial expansion \(v(b_j-f_j(z))\ge\epsilon_j\) with
\(\epsilon_0=\delta,\ \epsilon_{j+1}=\min(\epsilon_j,p\epsilon_j-1)\).
Through \(j=t-1\) these are positive since \(\delta>\sigma_{t-1}\).
Indeed above the fixed value \(1/(p-1)\) they stay constant,
and below it they are \(p^j(\delta-\sigma_j)\). They belong to
\(\tfrac1a\mathbb Z\), so in particular they are at least
\(v(w_n)\). It suffices to prove that the \(p^t\) box monomials
in the first \(t\) functions \(f_j\) are independent over
\(\kappa_H\) in
\[
 \mathcal O_L/(w_n)=
       \kappa_H[Z_i:i]/(Z_i^p-\bar w_i:i).
\]
For then a dependence over \(H\) among the corresponding
monomials in \(b_j\), scaled to least coefficient valuation zero,
would contradict this by reduction in \(\mathcal O_{EL}/(w_n)\),
which contains the displayed ring by the valuation test.

Compute the gradients there. They satisfy
\[
 \partial_i f_0=Y^{q-p}(Y^{p-1}-Z_i^{p-1}),\qquad
 \nabla f_{j+1}=f_j^{p-1}\nabla f_j-C(\nabla f_j),\qquad
 C(v)_i=Z_i^{p-1}v_i^p .
\]
For the first identity differentiate before reduction and divide
by \(q\). The omitted terms of \(Y^{q-1}\) have exponents
\(p-1\) modulo \(p\) at \(i\), zero modulo \(p\) elsewhere.
In \(Y^{q-p}Y^{p-1}\) this part is \(Y^{q-p}Z_i^{p-1}\).
For the second, before substituting \(Z^p=W\) differentiate
the diagonal terms \(\sum h_I^p Z^{pI}\), treating \(h_I\)
as coefficients. After division by \(p\) their derivatives
reduce to \(C(\nabla f_j)\).

In the residue field of \(L\) put
\(u_i=\bar y^{p-1}-\bar z_i^{p-1}\).
Since \(\bar y\ne0\), the recurrence identifies the span of the
first \(t\) gradients with that of \(u,C(u),\ldots,C^{t-1}(u)\)
by a triangular change with nonzero diagonal. All \(n\) such
vectors are independent. Only the first has nonzero last entry.
For \(i<n\) the others have entries
\(\bar z_i^{-1}(\bar z_i u_i)^{p^j}\), \(1\le j<n\).
The functions \(\bar z_i u_i\) have independent linear terms
in the independent residues, so the additive-polynomial argument
of Proposition~\ref{mx:sforward} applies to their \(p\)-th powers.

Over an algebraic closure of \(\kappa_H\) translate each \(Z_i\)
by its residual root. The new variables have \(p\)-th power
zero. Complete the first \(t\) functions by coordinates to an
invertible gradient matrix and subtract their constants. These
functions generate modulo the square of the maximal ideal, hence
generate the algebra by nilpotence. Their \(p\)-th powers vanish,
so their \(p^n\) box monomials are a basis by dimension. Restoring
the constants is triangular. This proves the required independence
and hence \([E:H]\ge p^t\), giving the stated lower bound even
for the degree of the selected root.
\end{proof}

\subsection{Detecting the centre map by pure prime powers}

Return to a matched pair of admissible ideals \(J,J^\flat\)
on normal excellent affine charts \(A,A^\flat\), with the
correspondence and realizations of \S\ref{mx:partner}. Normalize
the powers so that the norms agree. Denote the common norm by
\(B\) and let \(e\ge1\) be an exponent such that both ideals
contain the corresponding boundary powers, so \(B\ge b^e\).
Let \(D_I\) denote the full Taylor coefficients on the field
completion, using relative increments in log slots. Use one
fixed finite generating list \(f\) of \(J^\flat\).

\begin{lemma}\ResultNode{Lemma}\label{mx:sstrict}
For an admissible ideal \(K\) and an affine function \(h\) on
either chart, \(|h|<|K|\) throughout the tube if and only if
\(v(h)>v(K)\) on the finitely many components of the boundary
of its normalized blowup. Equivalently
\(h^N\in u\overline{K^N}\) for some \(N\ge1\), where \(u\)
generates the boundary ideal.
\end{lemma}
\begin{proof}
Realization gives the divisorial tests. Choose \(N\) such that
\(N(v(h)-v(K))\ge v(u)\) for each component. Then \(h^N/u\)
belongs to the invertible transform of \(K^N\) at all height-one
points, hence everywhere by normality. Properness and normality
of the base put it in the ground ring. Every valuation centred
there lifts, so \cite[Proposition 6.8.4]{frHS} gives the asserted
integral closure. The reverse implication
is the monic equation bound since \(|u|<1\). The same argument
without \(u\) and with \(N=1\) gives the integral-closure test
for weak inequalities.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{mx:spartners}
For all partners of each fixed mixed evaluation, the following
conditions on the field side are equivalent.
\begin{enumerate}
\item The centre on the ordinary blowup is the same.
\item The same generators attain the maximum \(B\).
\item For each \(f\) and \(1\le|I|\le e\), an affine lift of
\(\mu^{|I|}D_I f\) modulo \(\mu^{e+1}\) satisfies
Lemma~\ref{mx:sstrict} for \(J^\flat\).
\item For each \(l\ge0,\ c\in\overline{(J^\flat)^l}\) and any
two partners \(z,z'\), one has \(|z(c)-z'(c)|<B^l\).
\item For some \(\eta\in(0,1)\), the field norm of the ideal is
constant on every open normalized polydisc of radius \(b^{1-\eta}\).
\end{enumerate}
The third test may be restricted to \(I\) supported in one
coordinate with order a power of \(p\).
\end{theorem}

\begin{proof}
A generator attains the maximum precisely on its blowup chart,
so (1) implies (2). The partners are exactly the closed normalized
\(b\)-polydisc about an exact representative, by the calculation
in Proposition~\ref{mx:aunsplit}. Divide the series for \(f\)
there by a scalar of norm \(B\). It is integral by the Gauss
test and matchedness, and its reduction is a polynomial. Under
(2) that polynomial vanishes everywhere or nowhere, so is
constant over the algebraically closed residue field. This gives
(3), since the terms past degree \(e\) and the lift errors are
already strictly small. Every field evaluation is exact for its
canonical mixed point.

Conversely under (3) all the divided generators have constant
reduction, as do all unscaled affine functions on this disc.
For \(c\) in (4) divide its series by the \(l\)-th power of the
same scalar. Its reduction is integral over the constants by
reducing its divided monic ideal equation, hence constant by
degree. This gives (4). Taking ratios by a maximizing generator
gives (1), even with equality of the geometric reductions on
the normalized charts.

Choose a common \(N\) in the third test. Then
\(|\mu^{|I|}D_I f|\le Bb^{1/N}\) through degree \(e\), including
the affine approximation error. Thus one may enlarge to the open
radius in (5) with
\(\eta=\min(1/(Ne),1/(e+1))\). The tested terms stay strictly
small and all higher terms are below \(b^e\). Conversely the
Gauss bound on an intermediate smaller closed disc gives (3)
by shrinking back to \(b\).

To prove the reduction to pure orders and quantify the result
let \(D_{i,j}=D_{j e_i}\), and let \(v\) range over the divisors
in Lemma~\ref{mx:sstrict} for \(J^\flat\), evaluated continuously
on the completion. Put
\[
 \lambda_i=\sup\left(\{0\}\cup
   \left\{\frac{v(J^\flat)-v(D_{i,j}f)}{jv(\mu)}:
           f,v,\ j=p^h,\ h\ge0\right\}\right)
\]
omitting zero images. These numbers are rational, since the
fractions are at most \(e/j\) and any positive supremum is
attained. We claim that constancy on open normalized polydiscs
with radii \(b^{s_i}\), \(s_i\ge0\), at every point means
precisely \(s_i\ge\lambda_i\).

Necessity follows by taking the Gauss bound at divisorial
points. For sufficiency, the given inequalities imply
\(|D_{i,j}f| b^{js_i}\le B\) at every point for pure prime
powers. Indeed for rational \(a/m\ge js_i\), approximate
\(\mu^a(D_{i,j}f)^m\) by an affine element modulo
\(\mu^{em+1}\), use the weak divisorial test against
\((J^\flat)^m\), then take roots and decrease the upper bound
to \(js_i\). Fix the direction \(i\), with \(R=b^{s_i}\).
If on some closed disc of radius \(\rho<R\) the largest Gauss
norm \(B'\) of the generator expansions exceeds \(B\), choose
a term of degree \(l>0\) realizing \(B'\). Choose \(j=p^h\)
at a nonzero digit of \(l\), so \(\binom lj\) is a unit by
the base-\(p\) factorization of \((1+X)^l\). At every displacement
\(t\) of norm at most \(\rho\), the ideal norm is bounded by
\(B'\) and the boundary norm is unchanged. The order-\(j\)
test there bounds
\[
              \left|\sum_{k\ge j}\binom kj D_{i,k}f\, t^{k-j}
                  \right|\le B'/R^j
\]
by composition of increments. In a log slot the additional
factor \((1+t)^j\) has norm one. Taking the Gauss bound gives
\(B'/\rho^j\le B'/R^j\), a contradiction. Therefore all
increments on the open disc are strictly smaller than \(B\)
by the intermediate-radius argument. Change one coordinate
at a time to get the polydisc assertion.

In particular (5) means \(\lambda_i<1\) for all \(i\).
Only pure orders at most \(e\) can obstruct this. If \(q_0\)
is the largest power of \(p\) at most \(e\) and \(N\) works
for these orders, one may take
\(\eta=\min(1/(Nq_0),1-e/(pq_0))\) by the displayed formula
for \(\lambda_i\).
\end{proof}

Both terms can matter. With log coordinate \(x\), ordinary \(y\),
equation \(p-x^N\), \(\mu=x^N\), \(N\ge2\), and \(e\) a power
of \(p\), take \((\mu^e,xy^e)\) on both sides. These match since
\(|y|>b\) fixes its norm across partners, while at or below that
cutoff the second generator is smaller than \(b^e\).
The pure \(y\)-coefficient at order \(e\) scaled at \(b\)
has norm \(b^{e+1/N}\), lower positive orders vanish, and log
increments have bound \(bB\). Thus \(N\) works and the radius
\(b^{1-1/(Ne)}\) is optimal at \(y=0\).
For \(\mu=x,\ e+1=p^h>1\) use \((x^e,y^{e+1})\).
Now \(N=1\) works for the tests, yet the optimal open radius
at zero is \(b^{e/(e+1)}\). Finally \((x^j,y^j)\) with
\(j=p^h,\ e=j\) misses precisely the pure test of order \(j\)
in the ordinary variable. For \(j=1\) the mixed point at \(y=0\)
has partners with \(y=0,x\), giving residues zero and one for
\(y/x\). Matching alone thus permits failure of the centre map.

\subsection{Comparing all products at once}

For finitely many matched pairs write
\[
 C=\bigoplus_{\mathbf d\in\mathbb N^l}
       \overline{\prod_i J_i^{d_i}}T^{\mathbf d},\quad
 E=C/\sqrt{u C}
\]
and similarly \(C^\flat,E^\flat\) on the field side. Here \(u\)
is a local equation of the boundary. At each corresponding pair
use arbitrary tilted scalars \(\gamma_i\) of norms \(B_i=|J_i|\).
Evaluate the coefficients of degree \(\mathbf d\) by
\[
 \operatorname{res}\frac{P(h)}{(\gamma^{\mathbf d})^\sharp},
 \qquad
 \operatorname{res}\frac{z(c)}{\gamma^{\mathbf d}},
\]
retaining the variables \(T_i\).

\begin{theorem}\ResultNode{Theorem}\label{mx:sgraded}
These evaluations embed the two reduced algebras in a product
of polynomial rings. Their perfections inside the product
allowing degrees in \(\mathbb N[1/p]\) agree exactly when
Theorem~\ref{mx:spartners} holds for each individual pair.
Each direction of comparison uses a single power of Frobenius
on the entire algebra and gives a finite map before perfection.
The identification is independent of scales and restricts to
all product diagonals.
\end{theorem}

\begin{proof}
The normalization of the multi-Rees algebra lies in the normal
polynomial ring with the same fraction field, hence is
\(\mathbb N^l\)-graded by \cite[Theorem 2.3.2]{frHS}.
In each degree take the matching homogeneous part of a monic
equation, and conversely homogenize the ideal equation.
This identifies it with \(C\), finite by excellence.
The displayed evaluations
are defined by the weak norm bound. A term mapping to zero at
all tests has a power in \(uC\) by Lemma~\ref{mx:sstrict},
so the reduced map is injective. Use the same argument on the
other side.

Agreement after perfection forces the scaled residues of the
field generators to be independent of the partner of a given
\(P\), since mixed evaluations have this property and roots
are unique. This gives the second condition of
Theorem~\ref{mx:spartners}. Conversely its last condition gives
a common larger disc for the finite list. Thus every product
enjoys its fourth condition, including degree zero by the base
congruence.

In degree \(\mathbf d\) put
\(L=\sum_i e_i d_i,\ B=\prod B_i^{d_i}\ge b^L\) with the
respective exponents of the boundary powers. Take \(q=p^a\)
such that \(|p|^{a+1}<B\) on all canonical pairs, for example
\(a=L\). For a mixed element \(h\) use the final digit \(v\)
of Proposition~\ref{mx:aprimary}. On a canonical pair
\[
 |P(h)-v^\sharp|\le\max(|p||v|,|p|^{a+1}).
\]
Thus \(|v|\le B\) and the error is strictly smaller than \(B\).
Approximate \(v^q\) in the affine field ring modulo the boundary
power of exponent \(Lq+1\). The error is below \(B^q\) and
the weak test puts the result in degree \(q\mathbf d\). Its
scaled residue is the required \(q\)-th power since sharp is
multiplicative and induces the residue identification. Every
pair follows by using an exact partner for the same \(P\) and
then the proved partner independence.

For a field element \(c\) take the determinant of its single
multiplier in Proposition~\ref{mx:aprimary}, of rank \(D=q^n\)
or the smaller subgroup rank. Every factor after splitting
differs from the sharp of the value at an exact partner by
strictly less than \(B\). All therefore give the same residue
after dividing by the sharp scale. The determinant has norm
at most \(B^D\), and approximation modulo the boundary power
of exponent \(LD+1\) gives an element of degree \(D\mathbf d\)
with the required \(D\)-th power residue.

Choose finite homogeneous algebra generators over the reduced
base and take the largest required power in either direction
on each list. The base is common and \(F\)-finite by the
coordinate box, and finite type algebras over it are again
\(F\)-finite. Each image contains a Frobenius power of the
target since the composites are Frobenius powers. This proves
finiteness. A scale change acts on both evaluations by the same
residue-unit substitution. In the degrees \(j\mathbf d\) the
boundary radical can be tested by powers inside those degrees
alone, so the comparisons restrict also to nonprimitive product
diagonals.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{mx:scentre}
For a single matched pair even a set map on the normalized
blowup boundaries carrying mixed centres to field centres of
all partners suffices for Theorem~\ref{mx:transfer}. This is
equivalent to existence of an isomorphism of perfected reduced
boundaries over the perfected reduced base identifying all these
geometric reductions. The isomorphism is unique, identifies
the restricted transform line bundles and commutes with compatible
restrictions and contractions.
\end{corollary}

\begin{proof}
A set map gives the first condition of Theorem~\ref{mx:spartners}
by projection to the ordinary blowup. Even meeting the same
generator opens suffices by its second condition. The last
condition then gives the strict radii of Theorem~\ref{mx:transfer}.
For the scheme assertion use Theorem~\ref{mx:sgraded}. The
reduced boundary is \(\operatorname{Proj} E\), since on the
original generator opens the normalized Rees descriptions
apply and reduction commutes with these localizations. The
graded maps give opposite morphisms of Proj since their
composites are Frobenius powers. On the generator opens they
give finite maps by the same power test in degree-zero
localizations. The scaled evaluations there identify each
residue of a ratio with its indicated Frobenius power, the
scales cancelling. The same ratios are transition functions for
the transforms, since the images of the generating sections
generate the corresponding tensor power by their nonvanishing
on those opens. After perfection undo the corresponding powers
of Frobenius. This gives inverse maps with the claimed effect on
line bundles and residues. All points occur by realization and
geometric evaluations detect equality of regular functions on
a reduced scheme. Thus both the point map and scheme map are
forced, and compatibility follows by the same test. Conversely
perfection preserves the underlying space as inclusions of
primes and principal opens are detected by powers.
\end{proof}

\subsection{The exponent at a positive level}

For the valuation in Proposition~\ref{mx:gauss} a power is
needed only on the varying part of a base function. Even a
constant Witt vector can change its norm as the quotient
equation moves. We estimate this change in the calculation of
the varying terms.

\begin{theorem}\ResultNode{Theorem}\label{mx:slevel}
On the same base chart with \(n\ge1\) coordinates let \(N\ge1\)
be the level of the moves. For a regular function \(f\) put
\[
 C_f(P)=\max\{b^m,\ \sup_{B(P,b^N)}|f|\},\qquad
 e=\max\{0,\lfloor(m-N-1)/a\rfloor\}.
\]
Then \(C_f^{D}\) is an ideal norm with \(D=p^{2ne}\). For
\(e>0\) one can also take \(D=p^{(2e-1)n+t}\), computing \(t\)
in Theorem~\ref{mx:sdegree} at precision \(m-N\). Thus
Proposition~\ref{mx:gauss} can use the largest local power
for its chosen cutoffs, or one for an empty list.
\end{theorem}

\begin{proof}
Fix an exact representative \(z\) of \(P\). Lift the Taylor
expansion of \(f\) as in Theorem~\ref{mx:sup}, with the
increments \(T\) still formal. The expanded equation becomes
\(E(T)=p-[\mu]^a C(T)\) over the perfect closure of \(S/p\),
including the log unit factors in \(C\). Starting with the
lift \(H_0\), write coefficientwise
\[
 H_i=A_i+pB_i,\qquad A_i=\sum_\nu[u_{i,\nu}]T^\nu,\qquad
 H_{i+1}=A_i+[\mu]^a C B_i .
\]
The classes are unchanged, and
\(u_{i,\nu}^{p^i}\in S/p\) by Proposition~\ref{mx:aprimary}.

After specializing by \(z\), set \(R=b^N,\ \lambda=b^a\).
Write \(B\) for the uncut closed supremum of \(f\),
\(c_0=|f(P)|\) for the central norm, and \(v_*\) for the
supremum of digit norms.
Put
\[
 V_i=v_*(H_i(0)),\qquad
 U_i=\sup_{\nu\ne0} R^{|\nu|}v_*((H_i)_\nu),\qquad
 D_i=\sup_{\nu\ne0}R^{|\nu|}|z(u_{i,\nu})|.
\]
The central digit calculation gives
\(V_i\le\max(c_0,\lambda^i)\). Choose a sharp representative
\([c]\) of the central value, so that
\(H_i(0)=[c]+E(0)L\) and \(|c|=c_0\le V_i\).
Then \(v_*(L)\le V_i\) by cancelling \(E(0)\) modulo a
Teichm\"uller factor as in Proposition~\ref{mx:gauss}. At
\(T_j=[z(\mu)^N y_j]\) with \(|y_j|\le1\) the norm of
\(E(0)-E(T)\) is at most \(R\lambda\). Thus in the moving
quotient the error on replacing the entire constant term
by \([c]\) is at most \(R\lambda V_i\).

The nonconstant part of \(A_i\) has supremum \(D_i\).
For \(D_i>0\) divide by a maximizing Teichm\"uller factor
and reduce. The surviving terms form a nonzero polynomial
in the residues of \(y\) because \(R<1\), and these residues
can be chosen freely even as the quotient varies. Hence
\[
 \begin{aligned}
 D_i&\le\max(B,R\lambda V_i,\lambda U_i),\\
 U_{i+1}&\le\max(D_i,R\lambda V_i,\lambda U_i),\\
 B&\le\max(c_0,D_i,R\lambda V_i,\lambda U_i).
 \end{aligned}
\]
The middle estimate uses the terms of \(C B_i\) with either
a positive degree in \(B_i\) or a positive degree in \(C\)
multiplying a constant. Starting at \(U_0\le R\) we get
\(U_i\le\max(B,R\lambda^i)\). Since
\(R\lambda^{e+1}\le b^m\), the two errors at \(i=e\)
are at most \(\max(\lambda B,b^m)\), giving
\[
                C_f(P)=\max(b^m,c_0,D_e)
\]
by the open and closed equality of Proposition~\ref{mx:gauss}.

Only the indices \(0<N|\nu|<m\) can affect this formula.
Take \(q=p^e\) and lift the box expansions
\[
      u_{e,\nu}^q=\sum_{I<q^2}\bar h_{\nu I}^{q^2} x^I .
\]
Adjoin \(Z_i^{q^2}=x_i\) simultaneously and put
\(Y_\nu=\sum h_{\nu I}Z^I\). At each tuple of roots the
values \(Y_\nu^q\) approximate \([z'(u_{e,\nu})]\) to
precision \(b^{m-N}\) for one common exact representative
\(z'\). Indeed lift the chosen roots to sharp representatives
and use their \(q^2\)-powers for the coordinates. Before
raising to \(q\) the first digits agree, so the error after
powering is at most \(|p|^{e+1}\). The formula for \(C_f\)
holds with this \(z'\). Consequently the Gauss norm of
\[
        U_0\mu^m+U_1 f+\sum_\nu U_\nu'\mu^{N|\nu|}Y_\nu^q
\]
with independent variables equals \(C_f(P)\) for every
tuple. Take the determinant of multiplication and approximate
its coefficients modulo \(\mu^{mD}\), retaining \(\mu^{mD}\),
as in Proposition~\ref{mx:aprimary}. Its rank is \(q^{2n}\),
also when \(e=0\).

When \(e>0,\ t<n\), work with the polynomial
\[
       J=\sum_\nu U_\nu'\mu^{N(|\nu|-1)}Y_\nu^q.
\]
The shorter tower of Theorem~\ref{mx:sdegree} applies directly
to \(J\), since the divisibility by \(q\) away from exponents
divisible by \(p\) holds term by term. Here \(W_i^{q^2/p}=x_i\).
Take the determinant using \(U_0\mu^m+U_1 f+\mu^N V\) where
\(V\) is the approximation to \(J\) in that tower. To evaluate
its coefficient norm, extend the Gauss norm on the polynomial
variables to an algebraic closure of the rational function
field. Each tuple in the tower admits a choice of the \(Z_i\),
necessarily algebraic over the original valued field. Their
values therefore lie in the original algebraically closed
untilt. The error \(|V-J|\le b^{m-N}\) gives equality of the
two norms after adjoining the cutoff, since the Gauss norm of
the original form is at least \(b^m\). This proves the new
rank bound by the same determinant argument. Taking the
largest power over the finite list works by divisibility.
\end{proof}

The varying constant matters even at the threshold \(m=N+a\).
For \(p-T^aX\) with boundary \(T\), take \(X=0\) at the centre
and \(f=p\). Then \(D_0=c_0=0\), while the closed supremum
is \(b^{N+a}\), attained at \(|X|=b^N\).

\begin{corollary}\ResultNode{Corollary}\label{mx:sattain}
With residue field of cardinality greater than
\(|\Lambda|\), as in Lemma~\ref{mx:represent}, one closed move attains
\(\eta(w)\) simultaneously on every regular function of the
original centre ring. The valuation is idempotent under the
same construction.
\end{corollary}

\begin{proof}
For a nonzero affine base function take \(m\) large enough
that \(b^m<B\), using faithfulness. In the preceding calculation
the two errors are strictly smaller than \(B\). Hence the
initial form of
\[
 [c]+\sum_{\nu\ne0}[z(u_{e,\nu})]T^\nu
\]
after rescaling at \(B\) gives a nonzero polynomial in the
residues of the increments \(y_j\). There is no cancellation
between the constant and positive degrees as polynomials.
Thus avoiding one zero locus attains \(B\). The number of
tests is at most the cardinal of the infinite base ring
\(\Lambda\) since the affine algebra is of finite type. Choose
the residues algebraically independent over the field generated
by the detecting coefficients. At the resulting closed base
move do the same for the initial Laurent forms over the entire
base function field, after scaling each coordinate to its fixed
norm. These choices stay in the original homogeneous opens by
the denominator calculation in Proposition~\ref{mx:gauss}.
They realize its field valuation, and the denominator argument
there gives the local assertion. Closed base balls and the
coordinate norms have not changed, so the supremum formula
gives idempotence.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{mx:sprincipal}
At the centre \(R\) of \(\eta(w)\) on any normal admissible
model suppose for some boundary section \(m\) and some \(n>0\)
we have \(|I_*|^n=|m|\) on the tube points with that centre.
Then \(IR\) is principal. In rank zero the fibres of \(\eta\)
are the equivalence classes for all stable admissible ideal
norms on the sphere. The saturation of any compact set for
this equivalence is compact.
\end{corollary}

\begin{proof}
We have \(I^{Dn}R\subset mR\). Indeed the inequality of norms
holds at every point of the specified centre, hence for every
discrete valuation dominating the positive-dimensional normal
local domain \(R\) by Lemma~\ref{mx:represent}. Apply the test
for principal ideals in Theorem~\ref{mx:transfer}.
At \(\eta(w)\) the norms of
\(I^{Dn}\) and \(m\) are equal by idempotence. A generator
attaining this equality gives a unit after division by \(m\).
Thus \(I^{Dn}R=mR\), which suffices.

Stable norms take the same values at a point and its Gauss
valuation by the strict supremum formula. For rank zero the
converse follows as in Lemma~\ref{mx:class} since the full
set of ideals is available for stabilization. The stable
norm map goes from a compact space into a Hausdorff product
by Proposition~\ref{mx:slice}. A compact image is closed and
its inverse image is precisely the saturation.
\end{proof}

\subsection{The unmodified test at a log regular centre}

\begin{proposition}\ResultNode{Proposition}\label{mx:sminimum}
At a log regular centre the lifted control test of
Proposition~\ref{mx:leafless} is equivalent to the monomial
bound at the centre itself. There is one sphere point \(w_0\)
such that for every admissible \(J\), the minimum among the
maximal \(w\)-norms of all bounding lists is \(|J|_{w_0}\).
Control means equality of this value with \(|J|_w\).
\end{proposition}

\begin{proof}
Give the sharp exponents weights \(-\log|x^q|_w\). These are
finite and strictly positive on nonzero exponents. The minimum
weight of a reduced expansion as in Proposition~\ref{mx:adnormal}
is a valuation on the local domain. For integral weights this
follows from the graded domain of Lemma~\ref{mx:admono}, for
rational weights by clearing denominators, and for real weights
by passage to the limit from the rational interior, since every
expansion in the test is finite. Extend to the fraction field.
The corresponding norm is bounded on this ring with the given
boundary value. Its centre is a generization of the original
centre, so the same generators of \(J\) still work. The
monomials of their reduced expansions give the required bound
and occur in every monomial overideal by
Proposition~\ref{mx:adnormal}.

On a log modification every upper monomial ideal containing
the transforms of the generators also contains the indicated
terms, by the grouping argument of Proposition~\ref{mx:adpush}
at the single lifted centre. Thus every monomial bound contracts
with no increase. Pullback preserves bounds since boundary
sections pull back, proving the equivalence. In particular
Remark~\ref{mx:seeing} holds on any log regular open and for
any realization of its normalized blowup as an open over the
original scheme. The centre lies on that open by properness
over the old domain and separatedness of the ambient model.
A map obtained by principalization therefore lands there after
shrinking. If the reduced boundary has a single prime equation,
every log blowup is already an isomorphism near the point.
The resulting section over a neighbourhood is a closed immersion
containing the generic point, hence an isomorphism onto the
integral inverse image there.
\end{proof}

\paragraph{Homogeneity of the construction.}
Here is the invariance argument for log regular opens and
their monomial ideals used in \S\ref{mx:cube}, even with
nonfree characteristics. Extending a normal local ring to a
localization of its Laurent polynomial ring over the closed
point leaves the sharp boundary monoid unchanged. Components
extend bijectively. The ideal of an effective sum of components
extends as the ideal of the same divisor, since the symbolic
orders in the Laurent polynomial ring are tested coefficientwise,
and principality descends by faithful flatness. The stratum
ideal thus extends and the ring and its quotient have the same
increase in dimension. Regularity of the quotient is equivalent
before and after the extension by flat descent and regularity
of the Laurent fibres. This proves preservation and reflection
of log regularity. The action and projection are related by
the automorphism \((g,z)\mapsto(g,gz)\), so they have the same
inverse image of the log regular open. Each component is fixed
since its product with the torus is irreducible and its image
lies in the boundary and contains the component.

For a coherent monomial ideal, the local lists of component
orders of its generators determine membership of any given
monomial by the divisibility test of
Proposition~\ref{mx:adnormal}. Along one torus fibre the
components passing through the translated point are constant,
and each list persists locally by shrinking the domain on
which its generators and their divisors are given. Thus the
two pullbacks agree along the entire connected fibre by
comparison at the identity. This proves homogeneity by Laurent
coefficient comparison. Schematic closure and adjoining a
boundary power preserve it, as do the twists for composition.
Consequently all the log refinements in \S\ref{mx:cube} may
be taken on homogeneous models. In the cube with new variable
\(u\) and boundary exponent \(c\in P\), the chart adjoining
\(u,x^c/u\) has saturated monoid
\[
 \{(h,i)\in P^{\rm gp}\oplus\mathbb Z:
             h-\max(0,-i)c\in P\}.
\]
It is the \(u\)-chart of the log blowup of \((u,x^c)\)
on the line with its axis added to the boundary. The enlarged
boundary on this chart is the pulled back old boundary since
\(u\) divides \(x^c\), as required for the pullback test.

\subsection{Arbitrary heights and local wall data}

The valuation and contraction arguments admit the following
form, useful when the bounds on the new coordinate are not
normalized in advance. A frame here is an invariant open of
a normalized monomial blowup of the product of the base with
affine space, using the axes of the added coordinates \(v_i\)
in the log structure of the product. Its own boundary is
pulled back from the base. Assume that \(|v_i|>0\) for every
centred tube seminorm. This is a condition on the open. For
instance the affine line with only its vertical boundary
over \(\mathbb Z_p\) fails the condition at evaluation at zero.

\begin{proposition}\ResultNode{Proposition}\label{mx:sframes}
The strict domain, valuation and stable open conclusions of
Proposition~\ref{mx:gauss}, Lemma~\ref{mx:stableopen} and
Corollary~\ref{mx:sattain} hold for these frames at a positive
level on a strict crossings base. On adjoining a last variable
\(T\), let \(U\) be a homogeneous equivariant strict crossings
open of a model of the upper frame. Assume locally on \(U\)
that two homogeneous admissible ideals on the lower frame pull
back to principal ideals with generators \(a,b\) from its field
and \(T^r b/a\) is a unit. Assume the upper local rings dominate
the corresponding lower local rings. Then the normalized
character modification on \(U\) is equivariant and log regular,
and its contractions are log regular for the same boundary.
For a cube of any positive integral height, the contractions
form an equivariant homogeneous open of a model of the lower
frame, and principality of any pulled up admissible ideal on
\(U\) descends to this open. The same holds for the boundary
torsor with the ratio of the boundary ideal to the unit ideal.
\end{proposition}

\begin{proof}
Near each boundary point \(v_i\) divides a power of a local
boundary equation \(h\). Otherwise a prime through that point
kills \(v_i\) but avoids \(h\). A discrete valuation dominating
the local quotient by this prime would contradict the tube
hypothesis. By quasi-compactness \(|v_i|\ge|h|^c\) for one
\(c\) on the entire tube. Thus the calculation in
Proposition~\ref{mx:gauss} uses just a larger cutoff on
negative powers. Its remaining arguments and the map into
the series quotient in Lemma~\ref{mx:stableopen} use the
same saturated monomial charts with homogeneous denominators.
Indeed a character in each chart evaluates as a scalar times
a unit by the prescribed coordinate changes, and saturation
only imposes integral bounds already true at the source.
For the strict domain with fixed base and arbitrary invertible
boundary, omit all base increments and use the fixed quotient
equation. This argument only concerns the torus variables in
that case, with no assertion of faithfulness on the base.

Choose generators from homogeneous generating lists at the
dominated point, possible since one of each list generates
in the local ring. Shrink on homogeneous affines so these
generators work and \(u=T^r b/a\) is a unit. The map to the
lower affine is given there by its finite set of generators
in the upper field. The two boundaries come from the same
base equation by separatedness. The argument of
Lemma~\ref{mx:weights} works on these charts. It uses only
the indicated form of the field with its independent weights,
a unit of weight \(r\), and equivariance of \(U\) for the
strict domain just verified. Thus the character modification
is equivariant by Lemma~\ref{mx:stableopen}. Locally the
proof of Proposition~\ref{mx:torify} applies on each such
affine since \(T\) is a unit away from the boundary. The
invariant ring description of each contracted stalk uses
the same invariant denominator \(z^r u^{-\deg z}\) as
Lemma~\ref{mx:torsor}. This gives both log regularity
statements.

Write \(A,B\) for the lower ideals and \(c_0\) for the cube
height. In the proof of Proposition~\ref{mx:slice} replace
\(\pi^d B\) by \(\pi^{c_0r}B\) and \(v^d B\) by \(T^r B\).
Indeed on the contracted stalk, with \(h_1=a/b\), both
\(h_1=T^r/u\) and \(\pi^{c_0r}/h_1\) are integral there by
the cube equations. On the comparison open downstairs where
\(\pi^{c_0r}B\subset A\subset B\) and the two ideals are
invertible, the torsor is the normalized ratio open where
\(A=T^r B\) on the cube of that open. For each local generator
\(f\) of \(\pi^{c_0}\) one has
\[
               T^r=h_1u,\qquad (f/T)^r=(f^r/h_1)u^{-1}.
\]
These integrality tests work also with several generators.
One may first adjoin the lower model ratios or the cube ratios
since the final normalization is the same. Closure, composition
and the normalized graph over \(U\), as in that proposition,
now identify the desired open on a model of the torsor.
Lemma~\ref{mx:torsor} gives the open downstairs and descends
principality there.

No stability of \(A,B\) away from the wall is required.
For a lower strict move starting at this open, lift its
source with \(T\) of norm \(|h_1|^{1/r}\), using the full
inverse image assertion of Lemma~\ref{mx:torsor}. This is
in \([|\pi|^{c_0},1]\). Lift the target with the same sharp
representative, which gives a point of the ambient cube
without any condition on the new value of \(h_1\). Both
lifts on supports are given by adjoining the Laurent variable
and localizing at the evaluation kernel. The lifted move is
strict. Equivariance of the character modification implies
the target also lands on it with the same residue map and
boundary norms. These conclusions contract since every lower
boundary section remains a boundary section upstairs. The
boundary torsor works directly with
\(|T|=|\pi|^{1/r}\).
\end{proof}

\paragraph{Weak inequalities in gluing.}
The gluing proof of Lemma~\ref{mx:glue} also works pointwise
in the sense of Proposition~\ref{mx:slice}. For the first
opening take all good centres controlling both ideals on that
side and likewise on the second. Apply the common refinement
to the simultaneous set where the two models control each
other. This works for arbitrary sets by Lemma~\ref{mx:common}.
The comparison therefore holds wherever the respective
pointwise hypotheses hold. In the sum calculation even
\(|\alpha|\le|\pi\beta|\) suffices if the comparison sum is
principal. At equality a maximizing local generator of
\(\pi\beta\) still generates that sum since its quotient
by a generator is a unit. At a common log regular centre the
two summands of the weighted sum are monomial. Their
normalized sum blowup is log regular there by the chart
calculation before Proposition~\ref{mx:adpush}. The centre
on the global sum model has exactly its local ring, since
an attaining product recovers the original ratios in one
direction and principality supplies the reverse map. Thus
the two models are equivalent by
Proposition~\ref{mx:sminimum}. Clearing the two input
denominators first gives the same pointwise result for
rational log norms.

\subsection{Joining on a compact part of a singular base}

The construction in Theorem~\ref{mx:regularreduction} avoids
a join on an arbitrary compact set. We prove this stronger
comparison as well, since it describes how to prescribe a
model near one end of a strip before the whole base has been
resolved.

Two details of the radius calculations apply unchanged to this
variant. First, the inverse argument of Proposition~\ref{mx:jac}
only uses an integral vector of power series \(E\) with zero
constant terms and a relation \(G(E)=uG'\) of distinguished
equations with a unit multiplier. If \(\|y\|<a^2\) for the
central determinant norm \(a\), work in the quotient by
\(G([y])\). The inverse tuple there is unique even among
solutions of norm strictly below \(a\), since for two such
solutions with maximum norm \(d<a\) the same Lipschitz
estimate bounds their distance by \(d/a\) times itself.
Taking sharp representatives \(z\) of the solution gives
\(\|z\|\le\|y\|/a\) and \(G'([z])\in(G([y]))\). The two
elements generate the same ideal since modulo the residue
valuation both reduce to \(p\) times a unit in the residue
Witt ring. Strictness here is the one in the polynomial
Hensel estimate \cite[Theorem 22, p.~19]{mxKHensel}.
The weak inequality in the introduction there, p.~5, would
allow \(f=tX+t^2\) at zero over \(\mathbb F_p((t))\),
whose root has value exactly \(v(t)\).

Second, in Theorem~\ref{mx:familystep} one may
retain a single radius lift for each point throughout, since
the construction works for all lifts. The degree there may
in particular be \(4(d+1)+1\) for \(d\) the absolute coordinate
count before adding that variable. At any intermediate step
where \(I\) has a monomial bound in the central window its
norm is constant on the entire open unit ball by
Lemma~\ref{mx:unit}. The central modification therefore
lifts this ball unchanged by Theorem~\ref{mx:four}(4) and
Proposition~\ref{mx:sectiondisc}. The lifted bound persists
by pullback. Hence this one step already gives mutual control,
including after the log refinements, by
Proposition~\ref{mx:sminimum}.

\begin{proposition}\leavevmode\ResultNode{Proposition}\label{mx:scompact}\ignorespaces
On a faithful rank-zero frame with invertible boundary and
regular complement, assume the degree-zero gluing and central
family operations, and a degree-zero join for the stable
systems over all strict crossings opens of models at sufficiently
high levels. Then the unrestricted interior join of
Theorem~\ref{gl:patch} holds on any compact subset of the
ordinary sphere. With local good models the prescribed lower
end conclusion holds there too.
\end{proposition}

\begin{proof}
By Proposition~\ref{gl:basejoin} we may require the upper
model \(t\) to control the lower model \(s\) near the entire
upper ray \(K_{\ge x}\). Write \(\psi\) for the comparison
of the two ideal norms and \(J\) for the target, clearing
denominators. Choose \(x<y_0<y\) and work near the closed
strip \(K_{[x,y_0]}\), using just \(t\) on the upper side
if this strip is empty. Refine \(s\) into a model \(d\)
with a strict crossings open \(B\) over the strip on which
the two comparison ideals and \(J\) are principal. This
uses Lemma~\ref{mx:hull} on a regular log subdivision,
giving equivalence near the strip. Refine \(t\) likewise
to \(e\), including \(d\) among the ideals to principalize,
possible by transitivity. The refined upper model maps
locally to \(X_d\). On \(B\) the model of \(e\mathcal O_B\)
therefore coincides near the strip with the upper one,
by the normalized graph argument in
Theorem~\ref{mx:regularreduction}. The lower one on \(B\)
is the identity.

The sphere of \(B\) is the closed tube described in that
theorem. An ideal \(h\) defining a model over \(B\) extends
by closure and a boundary power, then by twisting and
composition, to an ideal whose transform on \(B\) is
\(d^m h\). Its model dominates \(X_d\). Comparisons of the
lifted models on this tube are the same as on \(B\), since
the extra factor is an invertible boundary ideal. For
instance, its removal from a monomial bound follows by the
product rule of Proposition~\ref{mx:sminimum}. This also
identifies all interior comparisons inside the interior of
the tube.

Choose a finite union of closed boxes in ordinary ideal
norms whose interior contains the strip and which is contained
in the preceding neighbourhood. This is possible by the
compact embedding used in Theorem~\ref{mx:regularreduction}.
On \(B\) choose the level so high that all box tests, model
ideals and target and comparison ideals are stable, using the
estimate following Definition~\ref{mx:strictmove}. The boxes
on the smaller sphere now give a compact union of whole
stable classes. Apply the assumed join there between \(x\)
and \(y_0\), then lift back. It controls the target and
comparison ideals near the strip and agrees up to equivalence
with \(s,t\) near respective end bands of positive width.
Glue to \(t\) across two distinct levels in that upper band
on \(K_{\ge x}\). This proves the restricted join and hence
both assertions by Proposition~\ref{gl:basejoin}.
\end{proof}

\clearpage
On the entire sphere apply the result to the product of any
finite list and principalize by Lemma~\ref{mx:hull} after
subdivision. Every boundary point is a sphere centre. For the
relative conclusion one may first normalize the blowup of
the product including the boundary and comparison ideals,
keeping the given open on the normalized graph because each
factor is already principal there. Apply the prescribed lower
end assertion on this auxiliary base with target the unit
ideal. Refining a common open by Lemma~\ref{mx:common} as
in Theorem~\ref{mx:return} gives the required comparison over
the smaller tube.
\sectionbreakifneeded
\section{From valuation charts to the~marked~projective~theorem}\label{gl:assembly}

There are two uses of a regular starting scheme. For a variety it
is the open set protected throughout the construction. Over a
complete local base of mixed characteristic a regular scheme with
crossings boundary is itself an input on which one must solve the
relative ideal problem.

\begin{theorem}[The two field conclusions]\ResultNode{The two field conclusions}\label{gl:fieldreturn}
For every \(F\)-finite field \(k\) of positive characteristic,
\(\mathrm R_k\) holds in all effective dimensions and torus ranks.
For the full torus-invariant data of Theorem~\ref{fr:vc} one
also obtains its chart on every Gauss extension of the selected
radii, with a unit witness whenever the corresponding radius
is below the cap.
In particular every frame admits the pointwise relative
construction of Proposition~\ref{fr:point} and the order reduction
of Corollary~\ref{fr:mixed} for every order. An integral
separated scheme of finite type over \(k\) with a proper closed
subset admits the ordinary blowup of Proposition~\ref{fr:variety}
preserving the whole strict crossings open. A reduced separated
scheme of finite type over \(k\) admits a regular blowup with
centre supported on the singular locus.
\end{theorem}
\begin{proof}
Corollary~\ref{gl:fullLU} gives local monomialization in every
transcendence degree. Thus the hypothesis of Corollary~\ref{fr:both}
holds at every stage of the induction. For the additional
assertion on charts, apply Theorem~\ref{fr:sharpfull} to
discharge the other hypothesis of Theorem~\ref{fr:vc}.
Here the invariant field can be taken in any finite degree.
The choice of the radii precedes the Gauss extension.
For the frame induction the direct formal construction already
suffices.
For the frozen centre of Corollary~\ref{fr:frozen} there are
no extra axes. For Theorem~\ref{gl:directions-return} the single
list contains the axes from all cells, with the degree bound
unchanged. This gives both inputs of Theorem~\ref{fr:induct}.
Over a perfect field Corollary~\ref{fr:Vframe} gives the
same conclusion for frames defined by \'etale arrows.
The regular chart for the direct induction requires only
the formal action, so the rational generation condition
needed in the sharp-field assertion does not enter this
extension.

The resulting field assertion \(\mathrm R_k\) gives the modification
with prescribed open by \ref{fr:variety} and \ref{fr:reduced},
and the order assertion by \ref{fr:orders} and \ref{fr:mixed}.
Indeed the models in Proposition~\ref{fr:orders} are chosen
before the link point and even before the order bound. Their
agreement wherever the old models agreed implies agreement on
the smaller comparison region for every order. This proves
parts (p0)--(p2) of \cite[Corollary 9.2]{F}. For (p3)--(p6)
the hull and the Gauss representative are given together by
Proposition~\ref{gl:stabletest}. The stable operations and
the refinement detecting principality are Lemmas~\ref{fr:stability}
and~\ref{fr:compare}. In the latter comparison the centres
are the unique lifts to the normalized blowups. A domination
between the local rings is equivalent to principality there
of the ideal of the lower model, by the universal property
and normality of the upper one. Positive rescaling preserves
the centres and raises every ideal norm to the same positive
power, so it preserves every test for control.
\end{proof}

\begin{theorem}[Marked projective resolution]\ResultNode{Marked projective resolution}\label{gl:bridge}
Problem~\ref{gl:component} has a solution, with a single ordinary
blowup for all marks and all prescribed ideals.
\end{theorem}
\begin{proof}
The geometric conclusion of Theorem~\ref{gl:fieldreturn} gives \(\mathcal L(k)\) of \S\ref{eq:inputs}, hence
the protected result \ref{eq:protected} and the simultaneous
principalization \ref{eq:projective}. This already treats the
component if \(p\) vanishes in its function field, since that
component is integral.

For the remaining components distinguish the mixed problem
\(\mathrm R\) from \(\mathrm R_k\). In \ref{mx:last} the norm
condition concerns the ideal defining the modification itself.
This is the second use of the field theorem. We need both
residue-field operations in Corollary~\ref{fr:mixed}.
Part~(3) gives principalization at the prescribed radius in
Theorem~\ref{mx:wfour}, with the return to the flag in
Corollary~\ref{mx:flag}. Constancy descends through the bundles
and persists for the defining ideal, so the radius assertion
\ref{mx:window} is available at every stage. Part~(2) gives
the relative comparison at two different thresholds. It enters
the family operation~\ref{mx:familystep} and hence the
interpolation~\ref{mx:interpolation}. These
allow the same level induction~\ref{gl:patch} to be used
on the base sphere. Thus Theorem~\ref{mx:return} applies, with
its equal characteristic input already obtained. It accounts for every horizontal index and every
prescribed ideal on this component.
\end{proof}

\subsection*{The support of the global ideal}\phantomsection\label{gl:backreturn}
\begin{proof}[Proof of Theorem~\ref{gl:target}]\SeparateProof{gl:target}
The strict crossings locus is open by Lemma~\ref{gl:snc}.
At a generic point of the image of the remaining failure locus
there are two possibilities. In residue characteristic zero
Proposition~\ref{gl:zero} preserves the prescribed transverse
open. In residue characteristic \(p>0\) the hypothesis on \(H\)
allows Theorem~\ref{gl:bridge} on each normal component over the
completion. Proposition~\ref{gl:descent} combines the ideals by
the conductor and descends the result with the horizontal indices
intact. Theorem~\ref{gl:global} now removes that entire fibre
from the failure locus. Its induction starts by extending \(I_B\)
to an invertible ideal and uses only centres mapping into \(H\).
Consequently the composite is a single ordinary blowup.
Its ideal restricts to \(\gO_G\), so the whole of \(G\)
survives, including the strict crossings points on \(B\) itself.
\end{proof}

\clearpage
\section{What the strict conclusion gives}\label{gl:uses}

\begin{proposition}[Pairs, valuations and ideals]\ResultNode{Pairs, valuations and ideals}\label{gl:cor}
Let \(X\) be a reduced Noetherian quasi-excellent scheme.
Theorem~\ref{gl:target} has the following consequences.
\begin{enumerate}
\item Let \(Z\) be closed nowhere dense and \(T=Z\cup\gSing X\).
Assume the residue hypothesis at closed points of \(T\setminus G(X,T)\).
One blowup supported on \(T\) gives a regular scheme on which the
reduced inverse image of \(T\) has strict crossings.
\item With \(Z=\varnothing\) and the residue hypothesis at the
closed singular points this gives resolution preserving the
regular locus. If \(X\) is integral every valuation ring of \(K(X)\)
dominating a local ring of \(X\) has a centre with regular local
ring on this same model over the original centre.
\item Given any coherent ideal \(I\), put \(T=V(I)\cup\gSing X\).
Assume the residue hypothesis at the closed points in \(T\).
Blow up \(I\) and then an ideal supported above \(T\). The second
ideal can be chosen so that the output is regular, the full inverse
image of \(T\) has strict crossings after reduction, and the extension
of \(I\) is invertible. The composite is a blowup supported on \(T\).
\item Let \(B\) be as in Theorem~\ref{gl:target} and contain the zero sets
of finitely many coherent ideals \(I_i\). Put
\(U=\{x\in G(X,B):\text{all }I_{i,x}\text{ are invertible}\}\).
Assume the residue hypothesis at closed points of \(X\) outside \(U\).
One blowup with centre supported exactly on \(X\setminus U\) gives
a regular scheme with strict crossings over \(B\). The extensions of
\(I_B\) and all \(I_i\) are monomial in the same boundary parameters.
\item Let \(X\) be integral and impose the residue hypothesis at all
closed points. Fix a valuation ring of \(K(X)\) centred at \(x\)
and finitely many of its nonzero elements. On some blowup of an affine
neighbourhood of \(x\) the valuation has a regular centre where these
elements are monomials up to units in a common system of parameters.
\end{enumerate}
\end{proposition}
\begin{proof}
Quasi-excellence makes \(\gSing X\) closed and reducedness excludes
all generic points from it. Now (1) follows by Lemma~\ref{gl:closed}.
For (2), a valuation ring \(V\) dominating \(\gO_{X,x}\) gives
\(\gSpec V\to X\) with closed point over \(x\). The generic point
lifts uniquely over the regular locus. Properness extends this lift
to \(\gSpec V\) in every rank \cite[Tag \stacks{0BX4}]{Stacks}.

For (3) let \(X_1=\gBl_I X\) and \(T_1\) be the inverse image of
\(T\). This step can be necessary even on a regular scheme.
The charts are reduced. No generic point of \(X_1\) lies on
the Cartier divisor of the extended ideal. In the isomorphism locus
off \(V(I)\) it maps to a generic point of \(X\), hence outside \(T\).
Thus \(T_1\) is nowhere dense. It contains \(\gSing X_1\), and
\(X_1\) is quasi-excellent by finite type permanence. A closed point
of \(T_1\) maps to a closed point of \(T\) by properness, with a
finite residue extension by finite type of the fibre. We can apply
(1) upstairs and finish by Lemma~\ref{gl:calculus}. At a point of
the regular output a generator of the extended ideal is a unit
times a monomial in boundary parameters by factoriality.

A component on which \(I\) vanishes loses its generic point.
There is no birational assertion there. For \(I=0\) the blowup is empty.

For (4) blow up the evaluation ideal \(\tau(I_B\prod_i I_i)\).
By Lemmas~\ref{gl:calculus}, \ref{gl:trace} and~\ref{gl:snc},
\(U\) is open, the centre misses \(U\) and every factor becomes invertible.
As in (3) the blowup is reduced and quasi-excellent. The inverse boundary
contains the singular locus since the map is unchanged off \(B\).
It is nowhere dense since the extended \(I_B\) is invertible.
Each bad point lies over \(X\setminus U\) with finitely generated residue
extension. Lemma~\ref{gl:closed} and the degree calculation below suffice.
Apply Theorem~\ref{gl:target} and compose by Lemma~\ref{gl:calculus}
with centre disjoint from \(U\). Each factor stays invertible. Its zeros lie
on the boundary, so factoriality gives a monomial \cite[Tag \stacks{0AG0}]{Stacks}.
Conversely, off the centre the pair and ideals are unchanged, hence good.

For (5) write the elements as \(a_i/b_i\) on an affine neighbourhood.
Lemma~\ref{gl:closed} on \(X\) allows restriction to this open.
Apply (4) to \((a_i,b_i)\) with boundary
\(\gSing X\cup V(\prod_i a_i b_i)\) there. Lift the valuation as in (2).
At its centre write \((a_i,b_i)=(q_i)\). If \(b_i/q_i\) were a nonunit,
then \(a_i/q_i=(a_i/b_i)(b_i/q_i)\) would lie in the maximal ideal
of the valuation ring, although the two quotients generate the unit ideal. Thus \(a_i/b_i\)
is regular. Both numerator and denominator have only boundary prime factors,
so cancellation leaves nonnegative exponents.
\end{proof}

\paragraph{Fields and arithmetic bases.}\label{gl:bases}
For a finite type scheme over a quasi-excellent ring satisfying the
residue hypothesis at every prime, all its residue fields satisfy
the same condition. In positive characteristic adjoining \(r\)
transcendentals to \(k\) multiplies the degree over \(p\)-th powers
by \(p^r\), by the monomial basis with exponents below \(p\).
A finite extension \(L/K\) preserves the degree since
\([L^p:K^p]=[L:K]\). Thus the global assertion gives both pair
and ordinary resolution over every \(F\)-finite field, including
perfect fields, and over characteristic zero fields. For the latter
the assertion itself follows already from Theorem~\ref{gl:global}.

The same implication applies to \(\mathbf Z\), the rings of integers
of number fields and complete discrete valuation rings with the
indicated residue condition, including \(\mathbf Z_p\) and the Witt
rings of perfect fields of characteristic \(p\). Here the integer
rings are finite over \(\mathbf Z\), the positive-characteristic
residues there are finite, and the complete rings are excellent
(\cite{Stacks}, \stacks{07QW}, \stacks{07QU}). For an integral flat
proper scheme over a number ring regular away from finitely many
specified nonzero primes, use the union of those fibres. It misses
the generic point by flatness and contains all singularities.
The output is regular and proper with the prescribed reduced fibres
jointly strict, unchanged away from them. It stays flat since each
local domain upstairs is torsion free over the corresponding discrete
valuation ring.

\begin{example}[Multiplicity is separate]\ResultNode{Multiplicity is separate}\label{gl:mult}
For a uniformizer \(\varpi\) in a discrete valuation ring \(A\),
\(A[T]/(T^2-\varpi)\) is a discrete valuation ring. Indeed Eisenstein
gives a domain, it is finite over \(A\), and its only maximal ideal
is generated by \(T\). The reduced fibre is already a parameter
divisor. The scheme fibre has multiplicity two. Any blowup of a
nonzero ideal here is the identity. Thus even with smooth generic
fibre when \(2\ne0\) in the fraction field, strict resolution in
this sense cannot by itself give a reduced semistable fibre.
\end{example}

\subsection{The characteristic zero tower}
\begin{theorem}[Smooth pullback with individual centres]\ResultNode{Smooth pullback with individual centres}\label{gl:tower}
Simultaneously over all characteristic zero fields \(k\) there
is a rule assigning to each reduced finite type \(k\)-scheme a
finite sequence of blowups over its nonsmooth locus, ending
in smooth schemes with strict crossings reduced inverse image of
the nonsmooth locus. The composite is proper and is an isomorphism
over the smooth locus, whose inverse image is dense. The sequence
for a smooth pullback or an arbitrary extension of the ground
field is obtained by pulling back the centre ideals and deleting
precisely the empty centres.
\end{theorem}
\begin{proof}
Take \(Z_X\) to be the reduced complement of the smooth locus.
Over a perfect field regularity and smoothness agree for schemes
locally of finite type (\cite{Stacks}, \stacks{04QM}). In particular
\(Z_X\) contains no component. Apply the fixed principalization
functor of Temkin \cite[Theorem 1.1.11]{TemkinE} to \((X,Z_X)\).
These are Noetherian quasi-excellent characteristic zero schemes,
and the permitted support \(Z_X\cup\gSing X\) is precisely \(Z_X\).
Strict monomiality of the total transform gives strict crossings
on radicalizing and the regular output is smooth. Properness and
preservation follow as before. Each chart \(R[I/f]\subseteq R_f\)
contains the dense principal open where \(f\) is invertible, on which
the blowup agrees with the old model. Therefore a dense open of
the old model avoiding the centre remains dense, by induction.

Both maps \(X'\to X\) are regular. For a field extension this
follows from separability in characteristic zero and finite type
base change along \(X\to\gSpec k\)
\cite[pp.~2, 7, Corollary 4.6]{glBMT}.
Lemma~\ref{gl:snc} for the
empty family gives equality of the regular loci under preimage, and
the reduced base change argument there gives
\(Z_{X'}=Z_X\times_X X'\) as schemes. This is the strict regular
pullback in Temkin's theorem. If the original length is \(n\) and
the surviving centre indices in \(0,\ldots,n-1\) are
\(r_0<\cdots<r_{h-1}\), put \(r_h=n\).
The \(i\)-th scheme of the new tower identifies with the pullback
of stage \(r_i\) for \(0\le i\le h\). Indeed each skipped step is the
canonical isomorphism of the blowup of the unit ideal, and each
surviving step is the blowup of the pulled-back ideal by flat base
change. These identifications commute with all projections and
retain the scheme structures of the centres.
\end{proof}

\begin{corollary}[Principalization with controlled transform]\ResultNode{Principalization with controlled transform}\label{gl:controlled}
Let \(X\) be smooth of finite type over a characteristic zero
field, \(I\) nonzero on every component, and \(E\) an ordered
list of smooth divisors meeting with simple normal crossings.
There is a rule with the same two pullback properties as
Theorem~\ref{gl:tower}, starting at \(I_0=I,\ E_0=E\).
At step \(i\) blow up a smooth centre of ideal \(J_i\supset I_i\)
having normal crossings with \(E_i\), take the strict transforms
in their order and append the exceptional divisor. Then
\[
 (J_i\gO_{X_{i+1}}) I_{i+1}=I_i\gO_{X_{i+1}},\qquad
 I_n=\gO_{X_n},\qquad
 I\gO_{X_n}=\prod_{i<n}J_i\gO_{X_n}.
\]
For empty initial boundary and a closed immersion \(j:S\hookrightarrow X\)
of smooth schemes, locally a coordinate inclusion of fixed
positive codimension in the \'etale topology, the rule for
an admissible ideal \(L\) on \(S\) pushes forward to the rule
for \(\ker(\gO_X\to j_*(\gO_S/L))\) on \(X\). At each step
the new ambient centre is the image of the centre on the
current strict transform of \(S\).
\end{corollary}
\begin{proof}
Take Koll\'ar's marked order reduction at mark one
\cite[Definitions 30--31, \S34 and Theorem 69]{glKL}.
The boundary already has the requisite ordering and the ideal
is nonzero at each generic point. The order locus is \(V(I)\).
The smooth centres in this locus respect the ordered boundary,
and a centre of ideal \(J_i\) gives \(I_i\subseteq J_i\)
and the displayed division by definition of the marked transform.
Order below one means the unit ideal. Iteration gives the product
with \emph{total} pullbacks. A nonempty Cartier centre is retained
even when its blowup is an isomorphism. Smooth pullback deletes
just the empty steps and a surjective pullback deletes none,
as for a field extension.

The kernel in the last assertion contains the ideal of \(S\),
so is the unit ideal at each generic point of \(X\). Its quotient
is precisely \(j_*(\gO_S/L)\). Thus the pushforward identity
for this same functor applies
\cite[Claim 71.2, p.~42, proved in \S108, p.~64]{glKL}.
Here the mark and empty boundary matter. Wherever the ideal is
proper, a normal coordinate forces its order to be one. Each new
inclusion is the blowup of \(S\) along its own centre by
\cite[Tag \stacks{080E}]{Stacks}. This gives the controlled
form of \cite[\S2, Theorem H and \S12, Theorem B]{glOverview}.
\end{proof}
\subsection{Keeping a subvariety transverse}\label{fr:emb}

An embedded resolution must preserve information lost on
principalizing the ideal of the subvariety. We resolve the
subvariety first and lift its two blowups. A third blowup
then makes its strict transform transverse by enlarging the
ideal of normal coordinates. Only at that point do we resolve
the ambient scheme. This is the four-step construction of
\cite[\S11.3, pp.~92--93]{glOverview}. Here the support conclusion
of Theorem~\ref{gl:target} dispenses with the auxiliary division
of the centres.

In this subsection schemes are Noetherian and quasi-excellent
with finite Frobenius on all residue fields of positive
characteristic. These hypotheses persist under finite type maps
by \cite[Tag \stacks{07QU}]{Stacks} and the residue field calculation
in \S\ref{gl:uses}.
Closed sets carry their reduced structures.

\begin{proposition}[Monomials with a prescribed boundary]\ResultNode{Monomials with a prescribed boundary}\label{fr:embmon}
On reduced \(M\) let \(I\) be an ideal and \(E\) closed,
with \(V(I)\) and \(E\) nowhere dense. Put
\(B=V(I)\cup E\cup\gSing M\). Blow up \(I\), then an ideal
supported above \(B\). The latter can be chosen so that the
composite \(\pi:W\to M\) is proper, \(W\) regular, and on
an affine neighbourhood of each point
\[
 I_{\pi^{-1}B}=\Big(\prod_{i\in S}t_i\Big),\qquad
 I\gO_W=\Big(\prod_{i\in S}t_i^{a_i}\Big),\qquad a_i\ge0
\]
in parameters at that point. The second centre is absent over
every open on which \(I\) is invertible and \(V(I)\cup E\)
has strict crossings. The composite is an isomorphism there.
\end{proposition}
\begin{proof}
As in Proposition~\ref{gl:cor}(3), the first blowup is
reduced, its singular locus lies over \(B\) and the inverse
image of \(B\) is nowhere dense. On the indicated open the first
map is an isomorphism and \(B=V(I)\cup E\). Apply
Theorem~\ref{gl:target} upstairs. Lemma~\ref{gl:calculus}
preserves invertibility, and factoriality
\cite[Tag \stacks{0AG0}]{Stacks} gives the second equality
of ideals at the stalk. Both equalities spread by coherence.
This proves \cite[\S11, Theorem D, p.~92]{glOverview}.
\end{proof}

Call \(X\) transverse to \(E\) at \(x\in X\) if in a regular
system of parameters at \(x\), the reduced ideal of \(E\) is
a product of distinct parameters and that of \(X\) is generated
by a disjoint subset. Again these equalities extend to an
affine neighbourhood.

\begin{theorem}[Embedded resolution]\ResultNode{Embedded resolution}\label{fr:embfour}
Let \(M\) be regular, \(E\) a strict crossings divisor, possibly
empty, and \(Z\subseteq X\subseteq M\) closed with \(Z\)
nowhere dense in \(X\). Suppose \(X\) is transverse to \(E\)
along \(X\setminus Z\). There are four successive blowups with
centres over \(Z\) whose composite \(\pi:W\to M\) is proper
and an isomorphism off \(Z\), with \(W\) regular. Both
\(\pi^{-1}(Z\cup E)\) and \(\pi^{-1}Z\) have strict crossings.
The strict transform
\[
                  X'=\overline{\pi^{-1}(X\setminus Z)}
\]
is transverse to \(\pi^{-1}(Z\cup E)\) everywhere on \(X'\).
The same morphism is a single blowup supported on \(Z\).
\end{theorem}

Here the closure is taken upstairs as in
\cite[\S2, Theorem K(i), p.~21]{glOverview} and
\cite[\texttt{Together/Embedded/Statement.lean}, lines 67--74]{A}.
Putting it inside the inverse image as printed in
\cite[\S11, Theorem E, p.~92]{glOverview} would give a false
assertion. Take a line \(X\) in the affine plane, \(Z\) one
closed point on it and \(E=\varnothing\). The proper map is
surjective by density. At a generic point of the nonempty
divisor over \(Z\), the total inverse image of the line has
the same reduced equation as that divisor, since the local
ring is a discrete valuation ring. Disjoint parameters are
impossible.

\begin{proof}
Write \(I=I_X\), \(J=I_Z\). For components \(X_i\) of \(X\)
let \(c_i\) be their codimensions in \(M\). Set
\[
 \Phi=I+\sum_i\operatorname{Fitt}_{c_i}(I)
                   \prod_{l\ne i} I_{X_l}.
\]
For a presentation of \(I\) on \(m\) generators the indicated
Fitting ideal uses the minors of size \(m-c_i\) of the relation
matrix \cite[\S31.9, \stacks{0C3C}]{Stacks}. Off \(X\) the
first summand suffices. On \(X\setminus Z\) just one component
passes and \(I\) has \(c_i\) generators by transversality.
Thus \(\Phi\) is a unit off \(Z\).

\paragraph{Two lifted centres.}
Apply Proposition~\ref{fr:embmon} on \(X\) to \(J\Phi\gO_X\)
and \(E\cap X\). Indeed the ideal cuts out \(Z\), and
transversality gives regularity and strict crossings on
\(X\setminus Z\), with \(E\) missing every generic point
of \(X\). Both centres are therefore supported over \(Z\).
Use \(J\Phi\) for the first ambient blowup and the inverse
image of the second ideal under restriction to the first
strict transform for the second ambient blowup. Each strict
transform is the blowup of the restricted ideal
\cite[Tag \stacks{080E}]{Stacks}, since the blowups of
the reduced \(X\) are reduced with dense preimage of
\(X\setminus Z\). Thus in \(M_2\) the transform \(Y\)
is the regular scheme just constructed.

Both \(J\) and \(\Phi\) have invertible extensions to \(M_2\)
and to \(Y\) by Lemma~\ref{gl:calculus}. On \(Y\) the inverse
image of \(Z\cup E\) has strict crossings. Apply
Lemma~\ref{eq:labels} there with vertical ideal \(J\gO_Y\)
and marks the pulled back equations of the individual
components of \(E\). Off \(Z\) its hypothesis holds by
transversality.

\paragraph{Uniform exponents.}
Let \(P\) denote the ideal of \(Y\) in \(M_2\). Choose \(k\)
with \(J^k P\subset I\gO_{M_2}\), since \(P/I\gO_{M_2}\)
is coherent and supported over \(Z\). Near a point of \(Y\)
above \(Z\), write \(R\) for the ambient local ring,
\(J R=(s)\), \(B=R/P\), and use bars in \(B\). Then
\(\bar s\) is a nonzero monomial up to a unit, and every
incident component equation \(e\) of \(E\) has
\[
              \bar e=\bar v\,\bar m\,\bar z
\]
with \(\bar v\) a unit, \(\bar m\) a monomial in the parameters
dividing \(\bar s\), and \(\bar z\) either one or a further
parameter, distinct for different nonunit horizontal factors.
Choose \(h\ge1\) with \(J^h\subset\Phi\) and with every
\(\bar m\) dividing \(\bar s^h\). The latter requires only
the finitely many orders of the pulled back component divisors
along the components above \(Z\) on \(Y\).

\paragraph{The dilatation.}
For \(N>k+h\) blow up \((I+J^N)\gO_{M_2}\). Its restriction
to \(Y\) is invertible, generated locally by \(\bar s^N\).
Thus the strict transform is still \(Y\), in the chart
\(R'=R[I/s^N]\subset R[1/s]\). The chart map to \(B\) kills
these fractions, as seen in \(B[1/\bar s]\). Denote its kernel
by \(P'\) and work locally at the point on \(Y\). We have
\[
     P'=(P,I/s^N),\qquad
     P\subset s^{N-k}(I/s^N)\subset s^{N-k}P'.
\]
In particular \(P'\) is generated by the fractions alone.
We show that \(c=c_i\) suffice, where \(X_i\) is the component
dominated by the local branch of \(Y\).

In the domain \(B\), every summand defining \(\Phi B\)
vanishes except possibly the one indexed by \(i\), since
\(I_{X_i}B=0\). Thus \(\operatorname{Fitt}_c(I)B\) is
invertible by Lemma~\ref{gl:calculus}. Choose a presentation
at the original point of \(M\) and a minor \(d\) of size
\(m-c\) generating this ideal on \(B\). This is possible
since the ideal is principal and \(B\) is local. For \(m=c\)
there is nothing to eliminate. Otherwise the chosen relations
give by the adjugate formula
\[
                  d g_j=\sum_{\nu=1}^{c} d_{j\nu} f_\nu ,
\]
where \(g_j\) are the selected generators, \(f_\nu\) the
remaining ones, and each \(d_{j\nu}\) is a signed minor of
the same size. In \(R\) we have \(s^h\in(d)+P\), because
\(\bar s^h\in\Phi B\). In \(R'\) the error in \(P\) belongs
to \(s^{h+1}P'\), so \(s^h\in(d)\) locally. It follows that
\(P R'\subset(d)\) and hence every \(d_{j\nu}\in(d)R'\),
by reduction modulo \(P\) in \(R\). As \(s\) is regular in
the chart, so is \(d\). Cancel \(d\) after dividing the
relations by \(s^N\). This proves \(P'=(f_\nu/s^N)_\nu\).

The prime \(P'\) has height \(c\), as its generic point lies
over \(X_i\setminus Z\) where all three maps are isomorphisms.
A chain through \(P'\) gives dimension at least \(c+\dim B\).
The displayed generators and lifts of parameters of \(B\)
generate the maximal ideal in that many elements. Hence the
chart is regular here and these are parameters.

Lift the monomial expression of \(\bar s\) in those parameters.
The error belongs to \(P R'\subset s^{h+1}P'\), so \(s\)
is associated to that lifted monomial. In particular the lift
\(m\) of every vertical monomial divides \(s^h\). Now
\(e-vmz\in s^{h+1}P'\), so \(e=vm(z+\delta)\) with
\(\delta\in sP'\). A unit stays a unit, and replacing all
horizontal lifts \(z\) this way preserves the parameter
system by reduction modulo the square of the maximal ideal.
This proves transversality to the total boundary along \(Y\).

\paragraph{The last centre.}
The third ambient scheme is reduced by the affine blowup
charts. The total boundary is nowhere dense, since the
blowup charts have dense inverse image of the complement of \(Z\cup E\), and contains the
singular locus by regularity off \(Z\). Theorem~\ref{gl:target}
gives a fourth blowup with centre missing \(Y\) and supported
over \(Z\), since the original boundary was strict off \(Z\).
This keeps the transverse equations. The pullback of \(J\)
is still invertible, so its support is a union of components
of the final strict boundary by factoriality. Properness
and the one-blowup presentation follow from the blowup
properties in \S\ref{gl:methods}.
\end{proof}

\begin{corollary}[The singular locus as support]\leavevmode\ResultNode{The singular locus as support}\label{fr:embsing}\ignorespaces
Every reduced closed subscheme \(X\) of regular \(M\) admits
an embedded resolution by one blowup supported on \(\gSing X\),
with regular strict transform transverse to the reduced inverse
image of \(\gSing X\). This includes finite type schemes over
any perfect field. For integral \(M\) the output is integral.
\end{corollary}
\begin{proof}
Take \(E=\varnothing\) and \(Z=\gSing X\), closed and nowhere
dense by quasi-excellence and reducedness. At every regular
point of \(X\) its ideal is generated by part of a regular
system of parameters \cite[Tag \stacks{00NR}]{Stacks}.
Apply Theorem~\ref{fr:embfour}. A blowup of an integral
scheme in a nonzero ideal is integral by the affine charts
and their common generic point. This gives
\cite[\S2, Theorem J(ii), p.~20]{glOverview} by the argument
for Theorem K(i) there.
\end{proof}

\begin{corollary}[Finite Frobenius]\ResultNode{Finite Frobenius}\label{fr:embfinite}
For Noetherian schemes of characteristic \(p>0\) with finite
Frobenius the conclusions of Theorem~\ref{gl:target},
Propositions~\ref{gl:cor} and~\ref{fr:embmon} and
Theorem~\ref{fr:embfour} hold with their respective conditions
on reducedness, regularity and the closed sets. The valuation
assertion uses an integral scheme.
\end{corollary}
\begin{proof}
Kunz's excellence theorem, as stated by R.~Datta and
K.~E.~Smith in
\href{https://par.nsf.gov/servlets/purl/10121008\#page=4}{\emph{Excellence
in prime characteristic}}, Theorem~2.5, p.~4, applies on
each affine. Finite Frobenius passes to quotients and
localizations, hence to residue fields. This proves the
assertions, including \cite[\S2, Theorem L, p.~21]{glOverview}.
For finite type schemes over such a ring use also
the residue field calculation
in \S\ref{gl:uses}.
\end{proof}

\begin{corollary}[Uniformization without thickness]\ResultNode{Uniformization without thickness}\label{fr:embLU}
Let \(K/k\) be finitely generated, with \(k\) an \(F\)-finite field of
characteristic \(p>0\). For every nontrivial real valuation
trivial on \(k\), monomial chart uniformization of
\S\ref{eq:lu} holds, including the denominator over the
given affine model. For perfect \(k\) this gives
\cite[\S9, Theorem B, p.~73]{glOverview} without a thickness
hypothesis.
\end{corollary}
\begin{proof}
Here we may use the global theorem already proved. The thick
case of Corollary~\ref{gl:fullLU} was needed before that theorem.
Use \(A,\Psi,n,r,s,c\) of \S\ref{eq:lu}. Enlarge \(\Psi\)
by \(r\) elements of independent values and \(s\) elements of
norm one with algebraically independent residues. Write its
members as \(a_i/b_i\) over \(A\). Multiply all the \(a_i,b_i\)
and a nonzero element vanishing on the singular locus to
obtain \(f\). Blow up \(\prod_i(a_i,b_i)\), then apply
Theorem~\ref{gl:target} with boundary the inverse image of
\(V(f)\). The first scheme is integral and regular off this
boundary. Lemma~\ref{gl:calculus} gives one blowup of \(H\)
containing a power of \(f\), with every pair ideal invertible.

At the valuation centre the local ring \(B\) is a localization
of \(A[H/b]\) for some \(b\in H\). Every bounded request lies
in \(B\), since one member of each pair divides the other
and a quotient of norm one in the centred ring is a unit. Thus
\(\kappa(B)\) has transcendence degree \(s\). Take parameters
\(t_1,\ldots,t_d,y\) with the \(t_i\) defining the branches.
Each factor of \(f\), and also \(b\) since it divides a power
of \(f\), is monomial up to a unit.

Split the kernel of the weight map
\(\mathbf Z^d\to\mathbf R,\ I\mapsto-\log|t^I|\).
The quotient has rank \(r\) by the value requests. As in
Lemma~\ref{fr:torusLM}, choose a positive basis of this
quotient in which each projected coordinate vector has
positive entries. Write \(x,z\) for the Laurent monomials
of a lifted basis and a kernel basis, respectively.
In \(R=B[x,z^{\pm1}]\) localized at the centre, every
\(t_i\) lies in \((x)\) and is monomial in \(x\) up to a unit.
The residue field, between \(\kappa(B)\) and the valuation
residue field, still has transcendence degree \(s\).
Hence \(B\) and \(R\) both have dimension \(n-s\)
\cite[Tags \stacks{00P0}, \stacks{00P1}]{Stacks}.
Modulo \(x,y\), the latter is a quotient of a localization
of a Laurent polynomial ring in \(d-r\) variables over
\(\kappa(B)\). Its maximal ideal therefore needs at most
\(d-r\) generators, by regularity of polynomial rings
\cite[Tag \stacks{00OQ}]{Stacks}.
Together with \(x,y\) their lifts give at most
\(r+(n-s-d)+(d-r)=n-s\) generators. Thus \(R\) is regular
with \(x\) among its parameters, and \(c\) others.

Finally the denominator argument of Lemma~\ref{eq:adapt}
applies. A denominator in \(A\) for \(t_i\) has the form
\(b^N h\) with \(h\in A[H/b]\) a unit at the centre.
Its numerator is then monomial too, allowing inversion.
Thus the generators of \(A[H/b]\) and the new monomials
have one common monomial denominator in \(A\).
\end{proof}

\clearpage
\routegroup{Sharp bounds for Taylor translation}
\section{The radius of Taylor translation}\label{eq:digits}

We determine the exact bounds in Lemma~\ref{eq:finitetest}.
The distinction between a uniform inequality and convergence
at the largest possible radius already occurs for rational
function fields. Fix the absolute basis \(t\) of that lemma
and put \(L_{i,n}g=t_i^nD^t_{ne_i}g\). These are the
coefficients of translation in \(t_i\) by \(t_iT\), denoted
by \(\mathcal T_i\). Throughout, \(q\) runs over the powers
of \(p\), including one.

\begin{theorem}\ResultNode{Theorem}\label{eq:digits-test}
For fixed \(b_i\ge0\) and \(0\le s\le1\), in the setting of
Lemma~\ref{eq:finitetest} the uniform relative error bound
\(s\) for all radii and maps with the given input bounds
is equivalent to
\[
               b_i^q M_{i,q}\le s,\qquad M_{i,q}=\|L_{i,q}\|.
\]
Under these inequalities the implication for restriction holds
if and only if \(b_i^q|L_{i,q}g|\to0\) for every \(i,g\).
For \(\sigma(n)\) the sum of base \(p\) digits,
\[
             \|L_{i,n}\|\le R^{(pn-\sigma(n))/(p-1)} .
\]
\end{theorem}
\begin{proof}
Test \(\mathcal T_i\) against the constant map at \(b_i>0\).
This gives necessity. At \(b_i=R^{-p/(p-1)}\) with all other
bounds zero, Lemma~\ref{eq:finitetest} gives error at most
\(R^{-1/(p-1)}\), proving the last assertion at \(n=q\).
Before scaling by the \(t_i\), the Taylor operators compose
with binomial factors by iterativity. Adding digit by digit
without carries gives units, by factoring
\((1+X)^n=\prod_j(1+X^{p^j})^{n_j}\) for digits \(n_j\).
Thus each digit costs its own operator bound, proving
the estimate for all \(n\). In the Taylor formula for \(\psi\)
over \(\varphi\) each positive digit with multiplicity costs
at most \(s\) after weighting. For decay apply a largest digit
order first to \(g\). Its weighted value tends to zero as
total order tends to infinity, and all remaining operations
cost at most one. Each summand separately is restricted, so
approximation by finite sums suffices.
\end{proof}

\begin{example}\ResultNode{Example}\label{eq:decay}
Take \(K=\mathbb F_p(w,x)\) with the \(w\)-adic norm and
write \(\mu=w^p,\ a=|\mu|\), \(u=x^p-\mu^{p-1}x\).
The old \(p\)-box is orthogonal by orders modulo \(p\)
and independence of the residue monomials over powers.
For \(w,u\) the optimal constant is \(C=a^{-(p-1)^2}\).
Indeed substitute \(x=(x^p-u)/\mu^{p-1}\) in each old
monomial. The bound is attained at \(u^{p-1}\) in \(x^{p-1}\).
Fix \(w\) and add \(\mu\sum_{j\ge0} T^{p^j}\) to \(x\).
This subtracts \(\mu^p T\) from \(u\). At radius one
the relative basis error \(a^p\) gives error
\(C^{1/(p-1)}a^p=a\) on \(x\), without decay. At radii below
one the first order still attains the bound, now with decay.
At radii between one and \(a^{-p}\) the basis error remains
below one while the output coefficients are unbounded.

To separate the two multipliers, take \(x_1=w,\ x_i=wv_i\)
for \(2\le i\le m\), using independent residue variables
\(v_i\) in the rational field with \(|w|=\rho<1\). Again the
old box is orthogonal by total order modulo \(p\) and residue
monomials. Replace any \(h\) of the \(x_i\) by
\(x_i^p-\mu^{p-1}x_i\). The changed \(R_i\) are
\(R=\rho^{-(p-1)^2}\) by differentiation, the others one.
The product of the changed \(x_i^{p-1}\) realizes
\(C=R^{h(p-1)}\) by the same substitution. For \(h=m\ge2\)
add the same series to \(x_m\). The error \(a^p/\rho^p\)
on that entry gives the exact output \(a/\rho\), again at
\(RB^{p-1}=1\) without decay. When \(R=1\), translating
one entry by itself times \(T\) at radius one already
prevents decay on its reciprocal.
\end{example}

\subsection{The endpoint}

Fix a direction and suppress \(i\) from the notation.
The roots \(M_q^{1/q}\) increase weakly to a finite \(1/d\ge1\)
by testing on \(t_i^q\), comparing order \(pq\) on \(g^p\)
with order \(q\) on \(g\), and applying Theorem~\ref{eq:digits-test}.
Put \(\gamma_q=d^q M_q,\ \Gamma=\sup_q\gamma_q\).

\begin{proposition}\ResultNode{Proposition}\label{eq:critical}
For \(0<s\le1\) the largest relative error allowed in this
direction alone is \(b_*(s)=d\inf_q(s/\gamma_q)^{1/q}\).
It equals \(d\) for \(s\ge\Gamma\). Below \(\Gamma\)
a finite order determines it. At \(s=1\) a finite order
suffices exactly for eventually constant roots.
The restriction implication holds below \(d\). If it
holds at \(d\), then \(\Gamma=1\) and
\(d^n|L_n g|<|g|\) for every \(n>0,\ g\ne0\).
\end{proposition}
\begin{proof}
The factors in the infimum tend to one, so the assertions
through the open disc follow from Theorem~\ref{eq:digits-test}.
At the endpoint with restriction, the last maximizing indices
of the translates of \(g\) and \(g^{-1}\) add to zero by
multiplication. This gives strictness.

If \(\Gamma<1\), choose an auxiliary basis \(z\) with
\(C_z^{p/(p-1)}\theta<1\) for \(\Gamma<\theta<1\).
At \(d\) the nonconstant parts of \(\mathcal T(z_j)\)
have relative norms at most \(\Gamma\), by the digit bound.
Truncate them to polynomials with relative errors below
\(\epsilon\). Their relative norms stay below \(\theta\)
on a slightly larger disc. The resulting Taylor substitution
in \(z\) is contractive and restricted there by
Lemma~\ref{eq:finitetest}. At \(d\) it differs from
\(\mathcal T\) by at most \(C_z^{1/(p-1)}\epsilon\) in relative
norm by the same lemma. Take \(\epsilon\) small enough that
twice this error suffices in the lemma for the original basis.
On that finite basis the error stays within the doubled bound
on some larger disc, since both maps have restricted images
there. Thus \(\mathcal T\) is contractive beyond \(d\),
a contradiction.
\end{proof}

For arbitrarily late first attainment, on
\(\mathbb F_p(w,x,y)\) with the \(w\)-adic norm replace \(y\)
by \(y-w^{-p}x^Q\), \(Q=p^N>1\). The normalized \(x\)-translation
then adds \(w^{-p}x^Q T^Q\) to \(y\). Hence \(M_q=1\) for
\(q<Q\), and \(M_Q=|w|^{-p}\) with \(d=|w|^{p/Q}\).
Indeed in the old Gauss coordinates the map is contractive
through order \(Q-1\) at one and in all orders at \(d\),
by polynomial expansion and recursive inversion. Test on
\(x^q,y\) respectively. In contrast, the first example of
\ref{eq:decay} gives \(d=a^p,\ \Gamma=a\), by rescaling
\(T\) to normalized \(u\)-translation and testing \(x\).

\begin{theorem}\ResultNode{Theorem}\label{eq:late}
For every prime there is a valued field with absolute
\(p\)-basis of length two for which each \(q\) uniquely
determines \(b_*(s)\) on some open interval. No finite
order suffices at \(s=1\), yet restriction holds at \(d\).
This also occurs on a rational field of transcendence degree
four over \(\mathbb F_p\), and on both completions.
\end{theorem}
\begin{proof}
Fix \(0<\rho<1\) and choose a field \(E\) with elements
\(a_j\) of norm \(\rho^{\lambda^j}\), \(0<\lambda<1/p\).
For the first example take \(\lambda=p^{-2}\),
\(E=\mathbb F_p(w)^{\rm perf}\), \(|w|=\rho\), \(a_j=w^{\lambda^j}\).
For the second take the smaller root of
\(X^2-(p+1)X+1\), and \(E=\mathbb F_p(w,z)\) with Gauss
weights \(\rho^{1/(p-1)},\rho^{\lambda/(p-1)}\).
For \(\lambda^j=A_j+B_j\lambda\) with integral coefficients
use \(a_j=(w^{A_j}z^{B_j})^{p-1}\). Put
\[
 S=1/(p-\lambda),\qquad A=S-\lambda/(1-\lambda^2)>0.
\]

On \(K=E(x_0,x_1)\) set \(x_{j+2}=(x_j-x_{j+1}^p)/a_j\).
The unit Gauss norms in successive adjacent pairs decrease
on polynomials since each preceding pair is integral in the
next. All \(x_i\) have limiting norm one by backward substitution.
The limit is faithful. Indeed translate \(x_0,x_1\) independently
at radius \(b=\rho^{1/(1-\lambda)}\). The increments obey the
same recursion, so the increment of \(x_j\) costs at most
\(b/\prod_{l<j}|a_l|\le1\). Thus at each stage the translated
polynomial has norm at most the stage norm. A maximal degree
monomial of degree \(D\) and coefficient \(c\ne0\) contributes
exactly \(c\) at its increment monomial, giving lower bound
\(|c|b^D\). Extend the multiplicative limit by quotients.
In particular both coordinate derivatives are bounded. In
the second example fix \(x_0,x_1\) and use \(v\partial_v\)
for \(v=w,z\). This is contractive on \(E\). In the recursion
the bound on the derivative of \(x_i\) changes to at most
the maximum of one and that bound divided by \(|a_i|\)
for \(x_{i+2}\), in all sufficiently late pairs. The resulting
bound \(b^{-1}\) passes from the pair to polynomials by Gauss
and then to the field. Thus both examples are thick.

Translate \(x_1\) by \(T\), fixing \(E,x_0\), and weight
at \(d=\rho^S\). Scaling \(T\) by the unit \(x_1\) gives
the same coefficient norms as normalized translation.
Place the increment of \(x_{k+1}\) at position \(k\).
From \(k\) a contribution moves one step by taking the
\(p\)-th power and multiplying by \(-a_k^{-1}\), or two by
multiplying by \(a_{k+1}^{-1}\). Subtract \(S\lambda^k\)
from the logarithm to base \(\rho\) of its weighted norm.
This difference starts at zero, is multiplied by \(p\) on
single steps, and increases by \(A(1-\lambda^2)\lambda^k\)
on double steps. Interchanging successive lengths \(2,1\)
to \(1,2\) strictly decreases it. Thus at degree \(q=p^r\)
and position \(k=r+2l,\ l\ge0\), the unique largest term
takes its \(r\) single steps first. Summation gives weighted
norm \(\rho^{A\lambda^r+(S-A)\lambda^{r+2l}}\). Other positions
give zero. Letting \(l\to\infty\) proves the lower bound for
\[
                         d^q M_q=\rho^{A\lambda^r}.
\]
For the converse all positive coefficients through \(q\)
in both increments of any adjacent pair cost at most this
much. Polynomial expansion at that stage, passage to the
limit and inversion give the same relative bound on the field.

Taking roots verifies \(d\). For \(s=\rho^u<1\) maximize
\((u-A\lambda^r)/p^r\). Its difference with the next term
has the sign of \(u-A(p-\lambda)\lambda^r/(p-1)\), proving
the assertions about all orders. By the digit formula every
positive weighted coefficient is strictly smaller than the
input norm. Polynomials have polynomial translates. Therefore
geometric inversion gives restriction on the field at \(d\).

All these operator norms persist on completion by continuity.
The bounded coordinate derivations give independence, while
the finite span of the box over the complete field of powers
is closed and contains the dense subfield. Contraction
passes restriction to every input by approximation.
\end{proof}

\subsection{Equal norms and different convergence}

A useful observation is that translation in any direction is
contractive through order \(q\) at \(M_q^{-1/q}\), by
monotonicity and composition without carries. On adjoining
a Gauss variable this estimate persists whenever the images
of the variable through that order satisfy it. This follows
by polynomial expansion and recursive inversion.

\begin{proposition}\ResultNode{Proposition}\label{eq:extenddigits}
Any field in Theorem~\ref{eq:digits-test} has an isometric
extension with the same basis and all the same digit norms,
where restriction fails at every critical radius. If
\(\Gamma=1\), there is a unit with weighted coefficient
limsup one in that direction. The assertions persist on
completion.
\end{proposition}
\begin{proof}
By Proposition~\ref{eq:critical} it suffices to treat each
direction \(i\) with \(\Gamma=1\) successively. Fix
\(0<\rho<1\) and for \(n\ge0\) choose \(g_n\ne0,q_n\)
with \(d^{q_n}|L_{i,q_n}g_n|/|g_n|>\rho^{p^{-2n}}\).
Adjoin independent Gauss variables \(z_n\) of norm
\(|g_n|^{-1}\) and all their \(p\)-power roots, fixed by
all translations. Put \(c_n=z_ng_n\). Over the resulting
union take an increasing union of rational fields in Gauss
units \(s_n\), identifying \(s_n=s_{n+1}^p+c_n\).
Both unions are isometric by monomial comparison and
translation of a Gauss unit by an integral element.
For each direction prescribe \(\Delta=\mathcal T_j-1\) by
\[
                    \Delta s_n=\sum_{h\ge0}(\Delta c_{n+h})^{p^h}.
\]
These sums are locally finite in degree and compatible with
the inclusions. At every \(q\) the preceding observation
applies first to the variables and their roots and then
to \(s_n\), since \(|c_n|=1\). Thus all digit norms persist,
using restriction to the old field for the lower bound.
Generation over powers follows from the defining relations,
independence from the first derivatives, so these maps are
indeed the unique translations. In degree \(q_np^n\) on
\(s_0\) the term with \(h=n\) has weighted norm greater than
\(\rho^{p^{-n}}\), with no cancellation by independence
of the monomials \(z_h^{p^h}\). The completion argument
is the one in Theorem~\ref{eq:late}.
\end{proof}

In the two element example one can take \(c_n=x_{n+1}\)
without any preliminary extension. At degree \(p^{2n}\)
the terms for \(h<n\) vanish. The one for \(h=n\) has weighted
norm \(\rho^{S(p\lambda)^n}\). For \(n<h\le2n\) the bound
is \(\rho^{A p^h\lambda^{2n-h}}\), strictly smaller since
\((A/S)(p/\lambda)>1\) at \(\lambda=p^{-2}\).

\begin{theorem}\ResultNode{Theorem}\label{eq:twobases}
A single rational field of transcendence degree five over
\(\mathbb F_p\) has two ordered bases with matching entry
norms and all digit norms equal, but different convergence
at the same critical radius in a common entry. The distinction
persists on completion.
\end{theorem}
\begin{proof}
Use the four variable example in Theorem~\ref{eq:late}.
There \(d=|w/z|\), since \((1-\lambda)(p-\lambda)=p-1\).
Adjoin a Gauss unit \(s\). Put
\(\mu=w^D,\ m=|\mu|,\ \alpha=\mu^{p-1},\ c=\mu^p z/w\),
taking \(D\) large enough that
\(m<\rho^A,\ \max(|c|,|\alpha|)<\min(|w|,|z|)\).
For \(\epsilon=0,1\) take
\[
         w,z,x_0,x_1,\ u_\epsilon,\qquad
 u_\epsilon=s^p-\alpha s-w-z-\epsilon c x_1 .
\]
Both last entries are units and recover \(s\) over powers.
Boundedness of derivatives persists by the Gauss rule.

For normalized translation write \(\delta=\Delta s\).
The first four directions give the old translations on \(K\).
In \(x_0\) we have \(\delta=0\), while in \(x_1\) we have
\(\delta^p-\alpha\delta=\epsilon c x_1T\).
For \(\epsilon=1\) the only positive orders are the digits
with norms \(md^{-q}\) by recursion. At the old radius
\(d(\rho^{A\lambda^r})^{-1/q}\) for \(q=p^r\), the weighted
coefficients through \(q\) thus cost at most \(m/\rho^{A\lambda^r}<1\).
Hence the digit norms are unchanged in both directions.

For \(v=w,z\) put \(t=|v|/m^p>1\). Now
\[
 \delta^p-\alpha\delta
   =vT+\epsilon x_1\Delta c+s\Delta\alpha+(\Delta\alpha)\delta .
\]
The coefficients of \(\Delta c,\Delta\alpha\) cost at most
\(|c|,|\alpha|\) by binomial expansion. Thus
\(|[T^n]\delta|\le mt^n\) for \(n>0\), with equality on digits.
Indeed \(vT\) dominates at one. At higher orders the right
side after division by \(\alpha\) costs at most \(mt\) or
\(mt^{n-l}\) for \(l>0\) by induction. Only the power on the
left can attain the bound, giving equality recursively.
The new digit norm is therefore
\(\max(M_{v,q}^K,mt^q)\). Test on \(K\) and \(s\), and at
the reciprocal \(q\)-th root of this maximum bound the
weighted increment in order \(n\le q\) by \(m^{1-n/q}\).
For the last direction \(K\) is fixed and the right side
is \(u_\epsilon T\) alone, giving norm \(m^{1-pq}\) in both
cases by the same calculation.

Finally in direction \(x_1\) at \(d\), for \(\epsilon=0\)
the old argument with polynomial translates and geometric
inversion still applies. For \(\epsilon=1\) the weighted
coefficients on \(s\) have norm \(m\) at every digit.
Completion preserves both assertions as before.
\end{proof}

\clearpage
\section{Separability and triangular stabilizers}\label{eq:covtests}

Theorem~\ref{eq:covariant} uses separability on only one
side. We determine how large a test is needed to detect
failure when neither side has this property. Already the
pure powers suffice, even for infinite absolute \(p\)-rank.

Let \(E/K\) be an extension in characteristic \(p>0\),
and \(W\) a subspace of the span of \(X_1^p,\ldots,X_m^p\)
over \(K\). A test fails if \(W\) is unwound but no
nonidentity polynomial additive subgroup over \(K\) of
its lower unitriangular stabilizer commutes with all the
\(E\)-points of this stabilizer. Regard \(W\) as a row space.
For \(L/K\) put
\[
 \mathfrak s_L=\{D\text{ strictly lower triangular over }L:
                          W_LD^{[p]}\subset W_L\}.
\]
Brackets denote entrywise powers. This is an associative
nilpotent \(L\)-algebra, and the stabilizer on \(L\)-points
is \(1+\mathfrak s_L\).

\begin{theorem}\ResultNode{Theorem}\label{eq:hyperplane}
All tests pass if and only if \(E/K\) is separable.
In the separable case a single subgroup linear in the
parameter works over all separable extensions. Otherwise
let \(d\) be the least length of a list in \(K\) independent
over \(K^p\) and dependent over \(E^p\). The least \(m\)
for a failed hyperplane test is \(d+2\).
Every integer \(d\ge2\) occurs.
\end{theorem}
\begin{proof}
For separable \(L/K\) we have
\(\mathfrak s_L=L\mathfrak s_K\).
Indeed expand \(D=\sum t_iD_i\) with \(t_i\) independent
over \(K\), \(D_i\) over \(K\). The \(t_i^p\) are independent
over \(K\) by linear disjointness from \(K^{1/p}\)
\cite[Tag \stacks{031U}]{Stacks}, so the stabilizer
equations hold on each \(D_i\). Taking positive coefficients
of an unwinding curve gives \(\mathfrak s_{K^{\rm sep}}\ne0\).
Thus \(\mathfrak s_K\ne0\), and a nonzero \(H\) in its
last nonzero power gives the required \(1+TH\).

For a hyperplane of normal column \(c\), the equations are
\(D^{[p]}c=0\) by nilpotence on the line. Let \(h_L\) be
the first length at which a prefix of \(c\) is dependent
over \(L^p\), using \(m+1\) if none. Unwoundness means
\(h_K<m\), since a relation with coefficients \(v_i^p\)
through that length gives \(1+T e_m v\), and conversely
each nonzero row supplies a relation on the preceding
entries. If \(h_E=h_K<m\) this subgroup commutes since
all first \(h_K\) rows of \(\mathfrak s_E\) vanish.
If \(h_E<h_K<m\), take the last occupied column \(j\)
of any nonzero \(D(T)\in\mathfrak s_K[T]\).
Then \(j\ge h_K\), so a relation over \(E\) supported
through \(h_E\) gives \(e_j w\in\mathfrak s_E\) with
\(wD=0\), \(De_jw\ne0\). This excludes commutation.
Thus failure is equivalent to \(h_E<h_K<m\). This implies
\(d\le h_K-1\le m-2\), and appending two zeros to a shortest
list realizes equality.

\paragraph{The norm field.}
Use Hoffmann's inclusion, proved for quasilinear quadrics
with Laghribi and for general \(p\) by Hoffmann
\cite[Lemma 2.8 and Proposition 4.10]{eqScully}.
For lists \(a,c\) of lengths at least two each independent
over \(K^p\), put
\[
        \varphi_c=\sum c_i X_i^p,\qquad N(c)=K^p(c_i/c_1).
\]
If \(c\) loses independence over \(K(\varphi_a)^p\),
then \(N(a)\subset N(c)\). Indeed both forms are anisotropic,
and the dependence gives the rational map from the
projective hypersurface of \(\varphi_a\) to that of
\(\varphi_c\) required there. In the subform argument of
\cite[Proposition 4.6]{eqSplitting} take the generating
ratios \(a_i/a_1\) as in \cite[Proposition 4.10]{eqScully}.
This ensures that the binary form is a subform of the
defining form after scaling, as required by
\cite[Lemma 4.5]{eqSplitting}. For arbitrary elements of
the norm field this can fail even up to similarity. Over
\(\mathbb F_3(v,w)\) the span \(V\) of \(1,v,w\) over
cubes satisfies \(V\cap vwV=0\) by monomial independence,
excluding every multiple of \(\langle1,vw\rangle\).

Take \(s=d-2\), \(K=\mathbb F_p(a_1,\ldots,a_s,b)\)
rational, and \(E=K(\varphi_\psi)\) with
\(\psi=(1,a_1,\ldots,a_s,-b)\).
On the last affine chart the equation solves for \(b\)
as \(t_0^p+\sum a_i t_i^p\), giving a rational field.
The tuple \(\psi\) loses independence. Since \(\psi\)
is independent by the monomial basis, Hoffmann's inclusion
forces every such lost list \(c\) of length \(h\) to satisfy
\[
              p^{d-1}=[N(\psi):K^p]\le[N(c):K^p]\le p^{h-1}.
\]
In particular \(d>2\) gives inseparability even with
\(K\cap E^p=K^p\).
\end{proof}

\subsection{Tests on arbitrary subspaces}

\begin{theorem}\ResultNode{Theorem}\label{eq:testsize}
If a test fails on \(m\) variables with \(a=\dim W\),
\(b=m-a\), then
\[
  d+\dim_K\mathfrak s_K\le\binom m2,\qquad
  d\le ab-\min(a,b)\le\left\lfloor(m-1)^2/4\right\rfloor,
\]
\[
                   d\le\left\lfloor(m+1)^2/8\right\rfloor-1 .
\]
\end{theorem}
\begin{proof}
Write \(D\in\mathfrak s_E\) as \(\sum t_iD_i\) as before.
Every equation on \(D^{[p]}\) with coefficients in \(K\)
whose \(K^p\)-span has dimension below \(d\) holds on
the \(D_i^{[p]}\). Expand the coefficients on a basis of
that span, which stays independent over \(E^p\), then take
roots of the resulting equations over \(K^p\). Independence
of the \(t_i\) gives the assertion. Also failure requires
\(\mathfrak s_E\ne E\mathfrak s_K\) by the last-power
argument. Choose \(D\) outside that span and subtract a
linear combination killing \(\dim\mathfrak s_K\) coordinate
entries detecting \(\mathfrak s_K\) injectively. The number
of remaining entries must be at least \(d\), since otherwise
in every equation the coefficients on the \(t_i^p\) span
a space of dimension below \(d\) over \(K^p\), forcing each
\(D_i\in\mathfrak s_K\).

\paragraph{The ends of the flag.}
Take reduced rows \(w_i\) of \(W\) with rightmost pivots \(i\)
and dual kernel columns \(v_j\in V=W^\perp\) with nonpivot
coordinates those of \(e_j\). Then \(w_i\) is supported on
\(i\) and earlier nonpivots, \(v_j\) on \(j\) and later pivots.
Position one must be a nonpivot and \(m\) a pivot, else
the central unit \(e_m e_1^{\rm t}\) works. In
\(w_iD^{[p]}v_j=0\) one needs only nonpivots strictly
between \(j,i\) together with \(i\) for row choices, and
pivots strictly between them together with \(j\) for column
choices. Thus there are at most \(b\) and \(a\) choices,
respectively, losing one if \(j>1\) and \(i<m\), respectively.

If \(d>ab-\min(a,b)\), impose on strict lower matrices
over \(K\) all equations except \((m,1)\), giving a
space \(U\) with \(\mathfrak s_E\subset EU\).
For \(F,G\in U\), subtract a multiple of \(e_m\) from
\(G^{[p]}v_j\) to put it in \(V\). Its first entry is zero,
so it uses only \(v_l\) with \(l>1\), which \(F^{[p]}\)
takes into \(V\), killing \(e_m\). Thus \(U^2\subset
\mathfrak s_K\subset U\). A nonzero matrix in the last
nonzero power of \(U\) therefore works if \(U^2\ne0\),
and otherwise any nonzero matrix in \(\mathfrak s_K\)
works. This proves the second bound, whose middle product
has factors summing to \(m-1\).

\paragraph{The image and kernel of a least-rank matrix.}
Take \(H\ne0\) in \(\mathfrak s_K\) of least rank \(r\),
minimizing also its last nonzero column index minus its
first nonzero row index. For every strict lower \(L\) over
\(K\), each of \(HL,LH,HLH\) vanishes if it belongs to
\(\mathfrak s_K\). Indeed the rank cannot increase and
the secondary measure strictly decreases. In particular
\(H^2=0\). Choose an echelon basis for its image at first
nonzero coordinates and extend successively to the kernel
and the whole space by clearing earlier pivots. Ordering by
pivot gives a lower triangular change \(B_0\), with
\(W\) replaced by \(WB_0^{[p]}\) and matrices conjugated
by \(B_0^{-1}\). The product vanishing property persists.

Let \(C,A,B\) index the three successive parts of this
basis, of sizes \(r,u=m-2r,r\), allowing interlacing.
Only the \(CB\) block of \(H\) is nonzero and it is invertible.
A nonzero determinant term matches each \(B\)-index with
a later \(C\)-index. Thus at most \(\binom r2\) positions
in the \(BC\) block are strictly lower. Assume
\(d>(m+1)^2/8-1\). The equations for \(HDH\) in the
stabilizer algebra involve just these positions, fewer than
\(d\). Hence they descend to each \(HD_iH\), which must
vanish. Thus the \(BC\) blocks of all \(D_i\) vanish.

Let \(l\) be the dimension of the projection of \(V\)
onto \(B\). Its annihilator in \(B\)-rows equals the
part of \(W\) supported there, containing \(W H^{[p]}\).
We need this part multiplied by \(D_i^{[p]}\) to annihilate
\(V\). If nonzero take its reduced rows with rightmost
pivots and lift the corresponding dual kernel columns
to \(V\), adding a basis of the projection kernel.
In any resulting equation on \(D^{[p]}\), the \(BA\)
block contributes at most \(xu\) entries with \(x=l+1\le r\).
The \(BB\) block contributes at most \(l(r-l)\) by the
same pivot count, and \(BC\) contributes none. Thus at most
\[
 xu+(x-1)(r-x+1)=x(m-r-x+1)-(r-x+1)
              \le x(m-2x+1)-1\le(m+1)^2/8-1
\]
entries occur. All equations descend. Thus \(HD_i\) belongs
to the stabilizer algebra and vanishes. Transpose and reverse
coordinates, interchanging \(W,V\), to get \(D_iH=0\)
by the same argument. The conditions dualize because
\(W D^{[p]}\subset W\) means \(D^{[p]}V\subset V\).
The forbidden subgroup \(1+TH\) proves the last bound.
\end{proof}

\begin{example}[Rectangular tests]\ResultNode{Rectangular tests}\label{eq:rectangle}
For \(r,s\ge4\), or \(r,s\ge3\) with \(p\) odd, one can
have \(d=rs\) with failure on \(s+2r\) variables. When
\(s=2r\) this gives the exact minimum \(4r\), since at
\(4r-1\) variables Theorem~\ref{eq:testsize} gives at
most \(2r^2-1\).

Take
\[
   K=\mathbb F_p(x_1,\ldots,x_{r-1},y_1,\ldots,y_{s-1}),
   \qquad k=K^p,\qquad v_{ij}=x_i y_j,\quad x_0=y_0=1
\]
with independent generators. Write \(V\) for the \(k\)-span
of these \(rs\) box monomials. Take further independent
\(t_{ij}\) for \((i,j)\ne(0,0)\) and put
\[
 z_{ij}=t_{ij}^p,\quad F=k(z_{ij}),\quad
 b=\sum_{(i,j)\ne(0,0)} z_{ij}v_{ij},\quad
 E=K(t_{ij},b^{1/p}).
\]
Then \(E^p=F(b)\) has degree \(p\) over \(F\) by box
independence. We claim \(d=1+\dim_{F(b)} F(b)V\).
The \(v_{ij}\) are dependent there, giving the upper bound.
For a shortest lost list \(c_1,\ldots,c_d\) write a
normalized relation as
\[
 \Phi(b)=0,\quad\Phi(X)=c_1+\sum_{l=2}^d c_l P_l(X),
                      \qquad P_l\in F[X],\quad\deg P_l<p .
\]
Some \(P_l\) is nonconstant by independence over \(F\).
Thus \(\Phi'(b)\ne0\) by independence of the last \(d-1\)
entries over \(F(b)\) and the degree bound. In \(K(z_{ij})\)
differentiate over \(K\) with respect to each \(z_{ij}\).
This places \(\Phi'(b)v_{ij}\) in the \(F(b)\)-span of
those \(d-1\) entries, also for \(v_{00}\) by the formula
for \(\Phi'\), proving the claim.

To see the dimension is \(rs-1\), check independence over
\(F\) of \(b^l v_{ij}\), \(0\le l<p\), excluding \((1,1)\).
The coordinate minors are polynomial in the \(z_{ij}\).
Specialize \(b\) to
\(f=\sum_{\nu=1}^{h} x_\nu y_\nu\), with \(h=3\) for
\(p=2\), otherwise \(h=2\). In the associated graded for
total box degree the variables have zero \(p\)-th power,
with no other relations by the basis count. Test leading
terms there by bidegrees.
In equal bidegrees \((a,a)\) with \(0<a<p\), cancel
\(f^{a-1}\) in the ordinary polynomial ring, since nothing
truncates. The remaining \(f\) and positive-index products
excluding \((1,1)\) are independent by the missing monomial.
Degree zero is immediate. For degrees \((l+1,l)\) and
\((l,l+1)\) likewise cancel \(f^l\) until \(l=p-1\).
There the variable times \((x_\nu y_\nu)^{p-1}\) with
\(\nu\) different from its index survives uniquely.

In degree \((p,p)\), the diagonal pair \((i,i)\), \(i>1\),
is isolated by \((x_1y_1)^{p-1}x_i y_i\).
For \(i\ne j\) the difference of exponent vectors,
padded by zeros, identifies the pair. Choose
\(\nu\le h\) outside both indices so
\((x_\nu y_\nu)^{p-1}x_i y_j\) survives. The exception is
\(h=2,\ \{i,j\}=\{1,2\}\). Then
\((x_1y_1)^{p-2} x_2 y_2 x_i y_j\) survives with coefficient
\(p-1\). This proves the dimension claim.

Use consecutive blocks \(A,B,C\) of lengths \(s,r,r\).
With \(\alpha=(y_j)_j\) a column and \(\beta=(x_i)_i\)
a row put
\[
                   W=\alpha^\perp\oplus K\beta\oplus K\beta .
\]
For \(D\in\mathfrak s_K\), the diagonal blocks of \(D^{[p]}\)
preserve the indicated lines on columns or rows and act
by zero on them by nilpotence. Thus these blocks vanish
by independence. Pairing the \(BA,CA\) blocks between
\(\beta,\alpha\) gives zero, so they vanish as well by
product independence. The \(CB\) block has left eigenvector
\(\beta\). The eigenvalue lies in the \(k\)-span of the
\(x_i\) and preserves it. Multiplying by \(x_j\) with
\(j>0\) different from each \(i>0\) and testing \(x_ix_j\)
forces the eigenvalue into \(k\). Thus the block is scalar.
Consequently \(\mathfrak s_K=KH\) with \(H\) the identity
block at \(CB\) and zero elsewhere. Over \(E\) the \(BA\)
block \(N=(t_{ij})\), filled by \(-b^{1/p}\) at \((0,0)\),
defines an element of \(\mathfrak s_E\) by the pairing.
Since \(HN\ne0=NH\), no nonidentity polynomial subgroup
over \(K\) commutes with \(1+N\).
\end{example}

\subsection{A uniform error for lifting a residual translation}

\begin{proposition}\ResultNode{Proposition}\label{eq:liftthreshold}
Let \(P_0\) be perfect of characteristic \(p\) realizing
every positive norm and \(|c_n|<1\) in \(P_0\), \(n\ge0\).
Take the unit Gauss union of \(P_0[z,x_n]\) by
\(x_n=x_{n+1}^p+c_nz\). Write \(N\) for the completed
fraction field and \(A\) for the closure of the union.
Then \(z\) is an orthonormal absolute \(p\)-basis of \(A\).
Translation by \(T\) on \(\bar z\) fixing the other residue
generators is a locally finite iterative action. It lifts
to a contractive homomorphism \(A\to N\langle T\rangle\)
with constant term the inclusion exactly when
\[
                      |c_n|^{p^n}\longrightarrow0 .
\]
On \(A^\circ\) approximate lifts fixing \(P_0^\circ\)
with each additive and multiplicative error strictly below
one always exist. A uniform bound below one is equivalent
to the same limit.
\end{proposition}
\begin{proof}
The transitions are isometric since their reductions are
injective. Thus
\(\widetilde A=\widetilde P_0[\bar z,\bar x_0^{1/p^\infty}]\),
giving the action. The powers of \(z\) below \(p\) span
over \(p\)-th powers in the union by the transition formula.
Their orthogonality follows by reduction after scaling.
Hence the expansion extends to \(A\) by continuity of the
coefficient roots.

On each integral element choose any polynomial lift of the
translated residue with the prescribed constant term, taking
constant polynomials for scalars and small elements. All
individual errors reduce to zero. Suppose a map \(B\)
of this kind into the integral restricted series, allowing
arbitrary lifts, has common bound \(a<1\) on the errors.
An exact lift fixes \(P_0\) since it preserves all powers.
With \(H=B(z)-z-T,\ Y_n=B(x_n)-x_n\) one has
\[
 Y_n=Y_{n+1}^p+c_n(T+H)+E_n,\quad
                   \|H\|<1,\quad \|E_n\|\le a
\]
by the integral product estimate. Thus
\(V=\sum_{j\ge0}(c_jH+E_j)^{p^j}\) is restricted.
Iteration through \(m\) gives
\(c_m^{p^m}=[T^{p^m}](Y_0-V)\), since later powers
cannot contribute there. This proves necessity, even with
the indicated freedom in \(B(z)\).
Conversely take \(z\mapsto z+T\) and
\[
             x_n\longmapsto x_n+\sum_{j\ge0}c_{n+j}^{p^j}T^{p^j}.
\]
The hypothesis gives restrictedness and strictly small
positive parts on the \(x_n\). Frobenius gives compatibility,
Gauss gives contraction, and completion gives the lift.

For \(0<|\pi|<1\), \(c_n=\pi\) works whereas
\(c_n=\pi^{1/p^n}\) fails. Thus even one orthonormal basis
element does not remove the finite generation issue in
the uniform lifting argument of \S\ref{eq:arcs}. Here
\(\widetilde A\) needs unbounded root depth, so there is
no finite affinoid presentation with the normed surjectivity
used there over the closure of \(P_0\).
\end{proof}
\clearpage
\routegroup{Semistable models over valued fields}
\section{The function field over valued constants}\label{eq:constant}

We turn to the local assertion needed for semistable reduction.
Here the base \(k\) is an algebraically closed field with a
nontrivial real valuation, countable value group and residue
characteristic \(p>0\). Its valuation ring is \(O\), with maximal
ideal \(\mathfrak n\). All fields are taken inside an
algebraically closed complete valued extension. Write
\(\Gamma_E=\log|E^\times|\), and for a finitely generated
extension \(K/k\) put
\[
 n=\operatorname{trdeg}_k K,\quad
 r=\operatorname{rk}_{\mathbf Q}(\Gamma_K/\Gamma_k),\quad
 s=\operatorname{trdeg}_{\tilde k}\widetilde K,\quad c=n-r-s .
\]
The joint Gauss test \cite[Lemma 2.5]{eqK} gives \(c\ge0\).
The group \(\Gamma_K\) is countable. Indeed in each finite
polynomial span of a generating list, representatives of
distinct classes modulo \(\Gamma_k\) are linearly independent.
Take the union and then differences of logarithms.

\subsection{The chart and its ring}

A model is a finite type \(O\)-subalgebra \(B_0\subset K^\circ\)
with fraction field \(K\). The centre ring of a model is its
localization at the elements of norm one. A chart consists of
such a centre ring \(R\), and elements
\(x_0,x=(x_i)_{1\le i\le r},y=(y_j)_{1\le j\le c},W=(W_l)_{1\le l\le s}\)
in \(R\) satisfying the following conditions.
\begin{enumerate}
\item \(x_0\prod x_i=\pi\in\mathfrak n\setminus\{0\}\).
The \(x_i\), including \(x_0\), and the \(y_j\) are small.
The values of \(x\) are rationally independent modulo
\(\Gamma_k\), and the residues of \(W\) are algebraically
independent over \(\tilde k\).
\item The maximal ideal is \((\mathfrak n,x_0,x,y)\).
The residue field is separable algebraic over
\(\tilde k(\bar W)\).
\end{enumerate}
A monomial means \(a x^I u\), \(a\in k^\times\),
\(I\in\mathbb Z^r\), \(u\in R^\times\). We say \(K\)
admits uniformization if for every model \(B_0\) and finite
\(S\subset K^\times\) we can find a chart satisfying
\[
  B_0\subset R,\quad
  g\in R\ \Longrightarrow\ gb\in B_0
                   \text{ for some monomial }b\in B_0,
\]
in which the elements of \(S\) are monomials, belong to \(R\)
when bounded and to \(\mathfrak nR\) when small. The latter
ideal is the union of \(aR\), \(a\in\mathfrak n\), by the
valuation property.

\begin{proposition}[Preserving the denominators]\ResultNode{Preserving the denominators}\label{eq:d01-transfer}
The chart can always be presented by an injective \'etale map
from
\[
 A=O[X_0,X,Y,U]/(X_0\textstyle\prod X_i-\pi)
\]
to a model with centre ring \(R\), using exactly the displayed
coordinates. In particular uniformization gives the \'etale
chart of \cite[\S2.1]{SS} with the prescribed monomial
denominators over \(B_0\).
\end{proposition}
\begin{proof}
The ring \(A\) is normal by the intersection calculation of
\cite[\S2.1, p.~6]{SS}. Indeed in
\(k[X^{\pm1},Y,U]\) its coefficient at \(X^IY^JU^L\)
must belong to \(\pi^{\max(0,-I_i)}O\), and this suffices
by eliminating \(X_0\). This is exactly intersection with
the Gauss valuation rings of weight one and those giving a
single \(X_i\) weight \(|\pi|\).

Adjoin the coordinates to a model for \(R\) without changing
its localization. Every derivation of the enlarged model over
\(A\) into the centre residue field extends to \(R\), kills
the displayed maximal ideal and then vanishes by separability.
Thus for a finite list of algebra generators we can select
as many relations with invertible Jacobian at the centre,
by the conormal sequence. The square presentation with
determinant inverted maps onto the enlarged model with that
unit inverted. Its kernel is a prime above zero since the
residue extension at the kernel is finite and the generic
fibre of \(A\) is a Laurent polynomial ring in \(n\)
variables over \(k\). Any nonzero contracted relation would
lower the transcendence degree.

This prime cuts out an open and closed component. Indeed the
square presentation is \'etale, hence flat and normal by
\cite[Tags \stacks{00U0}, \stacks{034F}]{Stacks}, also over
the nondiscrete ring. It embeds in its generic fibre, a
finite product of fields. The kernels of the projections
are its finitely many minimal primes and are pairwise
comaximal because its local rings are domains. Thus the
quotient is \'etale. Only the presentation changed, so every
previous fraction \((gb)/b\) over \(B_0\) still works.
\end{proof}

\subsection{The one-variable reduction}

Use the henselization at the fixed prolongation
\(D^h=\widehat D\cap D^{\rm sep}\). Indeed the henselization
embeds in the completion by henselianity, and a separable
element there approximated beyond all its conjugate distances
belongs to the henselization by Krasner's lemma \cite[Theorems 9.6 and 9.9]{eqHensel}. In particular
\(D\subset E\subset D^h\) gives \(E^h=D^h\). Equality of
henselizations preserves \(n,r,s\), by algebraicity and density.
A terminal pair for \(K\) is a finitely generated field
\(l/k\) of transcendence degree \(n-1\) with the same \(r,s\)
and a parameter \(T\) with \(l(T)^h=K^h\). Thus \(c>0\)
is necessary. The extension \(l(T)/l\) may have a nontrivial
finite change of values or residues. Over the algebraic closure
\(D\) of \(l\), however, \(D(T)/D\) is immediate, by
divisibility of \(\Gamma_D\) and algebraic closedness of
\(\widetilde D\). In particular every approximation to
\(T\) in \(D\) can be strictly improved.

\begin{proposition}[Unbounded derivations]\ResultNode{Unbounded derivations}\label{eq:d06-thin}
If some \(k\)-derivation of \(K\) is unbounded, there is a
terminal pair with parameter on any given separating
transcendence basis.
\end{proposition}
\begin{proof}
For a basis entry \(T\) write \(M\) for the rational field
on the others and \(F=M(T)\). If \(d\) is the distance from
\(T\) to the algebraic closure of \(M\) and \(d>0\), the
derivation \(d/dT\) on \(F\) has norm at most \(d^{-1}\) by
factoring rational functions and using logarithmic derivatives.
It extends continuously to \(\widehat F\), then by separability
to the finite extension \(\widehat K\). This extension of
the derivation is bounded by equivalence of norms in a finite
basis, since the additional terms are given by a fixed matrix.
As the partials span, some \(T\) has \(d=0\).

For this \(T\), \(K\) lies in the closure of the algebraic
closure of \(M\), hence of \(M^{\rm sep}\). For the first
assertion approximate the coefficients of a monic equation
over \(F\) and take the closest root, using the product of
the distances. For the second in equal characteristic,
approximate \(a\) with \(a^q\in M^{\rm sep}\) by roots of
\(X^q+bX-a^q\) for a \(p\)-power \(q>1\) and nonzero
\(b\in M\) tending to zero. They stay bounded. Thus by
Krasner's lemma a primitive element for \(K/F\) belongs
to \(\widehat F N\) for a finite Galois \(N/M\). Restrict
the subgroup fixing \(\widehat K\) to \(N\) and let \(l\)
be its fixed field there. Restriction is injective, so
\(\widehat K=\widehat F l=\widehat{l(T)}\). Both fields
before completion are finite separable over \(F\), proving
the equality of henselizations. The two invariants agree
since \(l,K\) contain \(M\) and lie in the completion of
its algebraic closure.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{eq:d07-narrow}
In characteristic zero the unbounded case has positive corank.
If \(t\) is a transcendence basis in \(K\) and
\(k(t)\subset K'\subset K^h\), any bounds on the logarithmic
partials in \(t\) hold unchanged in \(K'\).
\end{corollary}
\begin{proof}
Every basis separates. For the second assertion extend the
partials to the completion by continuity and restrict, using
implicit differentiation of elements algebraic over \(k(t)\).
\end{proof}

\subsection{Primitive extensions and separable density}

The positive-distance argument in Proposition~\ref{eq:d06-thin}
concerns approximation in a common overfield. An assertion
of separable density inside the given field would change it.
For complete fields \(L=\widehat{K(t)}\), use the completed
module \(\widehat\Omega_{L/K}\) for the maximal seminorm
making \(d\) contractive. It detects bounded derivations into
Banach modules by \cite[Lemma 4.3.3]{eqMet}, allowing rescaling
of the target norm. In any characteristic, if \(t\) has positive
distance to \(K^{\rm alg}\), the logarithmic derivative bound
above gives a bounded derivation taking \(t\) to one.
Consequently vanishing of \(\widehat\Omega_{L/K}\) implies
\(L\subseteq\widehat{K^{\rm alg}}\).

\begin{proposition}\ResultNode{Proposition}\label{eq:primitive}
In characteristic \(p>0\),
\[
      \widehat\Omega_{L/K}=0
                   \quad\Longleftrightarrow\quad L=\overline{KL^p}.
\]
The separable closure of \(K\) inside \(L\) need not be dense
in this case, contrary to \cite[Lemma 2.4(b)]{eqKT} and
\cite[\S4.1.5]{eqTop}.
\end{proposition}
\begin{proof}
The completed differential kills \(E=\overline{KL^p}\).
If \(t\notin E\), then \(E(t)\) has degree \(p\) over \(E\),
so is complete and equals \(L\). Ordinary differentiation
in this basis gives a bounded derivation with value one
on \(t\).

Take \(K=\mathbb F_p((u))\), \(L=\widehat{K^{\rm perf}}\)
and \(t=\sum_{i\ge1}u^{i+p^{-i}}\).
In the closure of \(K[t]\), recover \(u^{1/p^h}\)
successively for \(h\ge1\). Raise the series to \(p^m\),
subtract through index \(m+h-1\) using the earlier roots,
and divide by \(u^{(m+h)p^m}\). The remaining error in the
desired root is at most \(|u|^{p^m}\). Hence \(t\) generates
topologically. The field \(L\) is perfect by continuity
of taking roots, but every separable algebraic member lies
in \(K\). Indeed approximate it by a purely inseparable
element closer than any other conjugate. Every automorphism
over the complete \(K\) fixes the approximant and is isometric,
hence fixes the given element. The extension is proper by
values.

More precisely let \(J\) be the diagonal ideal in
\(L\widehat\otimes_K L\) and \(T=1\otimes t-t\otimes1\).
The diagonal differences of polynomials show
\(J=\overline{(T)}\), by approximation with finite tensors
and subtraction of their products on the first side.
The equality \(J=(T)\) used on p.~4 of \cite{eqKT} fails.
The contractive \(K\)-linear projection to exponents in
\(1/p+\mathbb Z\) on the union of the Laurent fields extends
to \(L\). Applying it to the second factor and multiplying
detects the first term of \(t\), so \(T\ne0\).
For a finite partial sum \(a\) and all sufficiently large \(m\),
\(\|T^{p^m}\|\le|t-a|^{p^m}\). Hence \(1-bT\) is a unit
for every \(b\). Yet \(T\) is a \(p\)-th power in \(J\), so
principality by \(T\) would give \(T=bT^2\).
\end{proof}

Conversely \(z^p=u\) over the same \(K\) gives a finite
algebraic extension with nonzero completed differential
of \(z\), detected by \(z\,d/dz\). Thus a single independent
differential need not give topological transcendence in
positive characteristic \cite[Lemma 4.1.8(ii)]{eqTop}.

\begin{theorem}\ResultNode{Theorem}\label{eq:onegenerator}
For complete nontrivially valued \(K\) of characteristic \(p\)
the completed perfection \(L\) is primitive if and only if
some countable subset generates a dense subfield of \(K\)
over \(K^p\). In that case the \(t\) for which \(K[t]\)
is dense form a dense subset of \(L\).
\end{theorem}
\begin{proof}
If \(K(t)\) is dense, approximate \(t\) by a sequence from
the perfection. The successive finite extensions \(V\) generated
by the initial segments have dense union. Set \(S=K^{1/p}\),
a closed \(K\)-subspace. In the image of \(V\) in \(L/S\)
choose a basis with term projections bounded by two, by
the distance construction in Lemma~\ref{mx:array}.
Lift each vector to \(v_i\in V\) and choose \(s_i\in S\)
within twice its quotient norm. Sending \(v_i\) to \(s_i\)
and fixing \(V\cap S\) gives \(P_V:V\to S\) with
\[
              |v-P_Vv|\le4\operatorname{dist}(v,S).
\]
Hence the images together span a dense subspace of \(S\).
Take \(p\)-th powers of their basis elements.

Conversely all iterated roots of the countable generators
generate densely over \(K\), by taking roots of approximations
successively. Scale into the unit ball and enumerate them
with infinite repetitions as \(b_n\), including one.
For \(0<|\pi|<1\) in \(K\), \(a\in K^{\rm perf}\) and
any integer \(j\ge0\), set
\[
              t=a+\sum_{n\ge1}\pi^{j+n}b_n^{1/p^{m_n}},
\]
choosing \(m_n\ge n\) so the preceding partial sum \(s_n\)
has \(p^{m_n}\)-th power in \(K\). Then
\(\pi^{-(j+n)p^{m_n}}(t^{p^{m_n}}-s_n^{p^{m_n}})\)
approximates \(b_n\) to within \(|\pi|^{p^{m_n}}\).
These algebraic elements therefore belong to the closed
algebra generated by \(t\), as do their inverses when nonzero.
Varying \(a,j\) proves density.
\end{proof}

\paragraph{The endomorphism application.}
The implication through the completed algebraic closure is
enough for \cite[Theorem 1.2, pp.~5--6]{eqKT}. Here are the
details with coefficients one over any field \(k\) of
characteristic \(p\). In a rational-exponent Hahn extension
of \(F=k((t))\) set
\[
 m_i=i^2,\quad d_0=1,\quad
 d_{i+1}=p^{m_{i+1}-m_i}(d_i+i+1)+1,\quad
 x=\sum_{i\ge0}t^{e_i},\qquad e_i=d_i/p^{m_i}.
\]
The exponents increase to a finite limit by summability of
\((i+1)p^{-m_i}+p^{-m_{i+1}}\).
Write \(\alpha_i\) for the partial sum through \(i\).
No fixed algebraic \(y/F\) can have distance from \(x\)
below all \(|t|^{e_{i+1}}\). Otherwise
\(|y-\alpha_i|=|t|^{e_{i+1}}\) forces value-group index
at least \(p^{m_{i+1}}\) for \(F(y,t^{1/p^{m_i}})/F\),
whose degree is at most \([F(y):F]p^{m_i}\).
Thus \(x\) has positive distance from \(F^{\rm alg}\).
In \(L=\widehat{F(x)}=\widehat{k((x))(t)}\), differentiate
over \(k((x))\) after taking \(p^{m_i}\)-th powers for
\(i>0\). Only \(t^{d_i}\) in the powered partial sum
contributes, giving
\[
        \|\widehat d t\|\le |t|^{p^{m_i}e_{i+1}-d_i+1}
                         = |t|^{i+2+p^{m_i-m_{i+1}}}.
\]
Thus the differential vanishes by density, so \(t\) belongs
to the completed algebraic closure of \(k((x))\). This
last field strictly contains the completed algebraic closure
of \(F\) by the distance just proved. The isometry \(x\mapsto t\)
fixing \(k\) extends to an isometry of completed algebraic
closures. Precompose with the proper inclusion to obtain a
nonsurjective endomorphism.

\subsection{The integral differential criterion}

The complementary case, in which every \(k\)-derivation
\(K\to K\) is bounded, will be called broad. The comparison
with positive characteristic in that case uses two integral
consequences of the Cartier isomorphism.

\begin{theorem}\ResultNode{Theorem}\label{eq:d09-package}
Suppose \({\rm char}(k)=0\) and write \(B=K^\circ\), allowing
here any valued extension. The cotangent complex \(L_{B/O}\)
is a torsion free module in degree zero, and
\(H_1(L_{B/O[t]})=0\) for every algebraically independent
tuple \(t\subset B\) over \(k\). For \(a\in B\) and
\(\pi\in O\) with \(|p|\le |\pi|<1\),
\[
        da\in\pi\Omega^1_{B/O}\quad\Longrightarrow\quad
                        a\in B^p+\pi B .
\]
\end{theorem}
\begin{proof}
Bouis \cite[Lemma 3.5, Theorem 3.1 and Remark 3.3]{eqBouis}
applies since Frobenius on \(O/p\) is onto and \(p^{1/p}\)
has nonzero nilpotent image there. Thus \(L_{(B/p)/(O/p)}\)
is a flat module in degree zero and the degree zero inverse
Cartier map is onto. By torsion freeness for \(p\) on \(B\),
cotangent base change identifies this complex with the cone
of multiplication by \(p\) on \(L_{B/O}\). Hence \(p\)
acts injectively on every homology group. Every nonzero
element divides a power of \(p\). Inverting \(p\) gives
the cotangent complex of a separable field extension in
characteristic zero, concentrated in degree zero by passing
to the union of finitely generated subextensions. This proves
the first assertion. Transitivity identifies \(H_1(L_{B/O[t]})\)
with the kernel of the map from the free \(B\)-module on
\(dt_i\) to \(\Omega^1_{B/O}\). This is already zero after
inverting \(p\), by independence. For the complex operations
see \cite[Tags \stacks{08QL}, \stacks{08QR}, \stacks{08PL},
\stacks{08QY} and \stacks{08R4}]{Stacks}.

Choose \(v^p=p/\pi\) in \(O\). The differential of
\(v^pa\) vanishes modulo \(p\). Inverse Cartier expresses
its class as a sum of powers times constants, hence a
single power by surjectivity on \(O/p\). Write
\(v^pa=z^p+pb\), \(z,b\in B\). Then \(|z|\le|v|\) and
\(a=(z/v)^p+\pi b\), as required.
\end{proof}

\begin{corollary}[Formal smoothness]\ResultNode{Formal smoothness}\label{eq:formalsmooth}
In Theorem~\ref{eq:d09-package} let
\(V=\Omega^1_{K/k}\), \(M=\Omega^1_{B/O}\subset V\).
If \(n=\operatorname{trdeg}_kK\) is finite, \(B/O\) is formally
smooth exactly when \([\widetilde K:\widetilde K^p]=p^n\).
For finitely generated \(K/k\) this means \(s=n\).
More generally for \(n\) at most countable the criterion is
\[
 \dim_{\widetilde K}\operatorname{im}
  (M\cap U\longrightarrow\Omega^1_{\widetilde K/\tilde k})
                      =\dim_K U
\]
for every finite dimensional subspace \(U\subset V\).
\end{corollary}
\begin{proof}
By \cite[Tags \stacks{08R6}, Lemma 92.11.3,
\stacks{00TH}, Proposition 10.138.8, and \stacks{0593}]{Stacks}
the cotangent calculation makes formal smoothness equivalent
to freeness of \(M\). Localization gives \(KM=V\), and
the maximal ideal of \(B\) is \(\mathfrak n B\) by density of
the ground group. Thus \(M/\mathfrak nM\) is the residue
differential module by \cite[Tag \stacks{00RM}, Lemma 10.131.12]{Stacks}.

In a free basis only finitely many coordinates are needed
for \(U\). Normalize a matrix of basis columns for \(U\)
to the identity on a largest full minor in absolute value.
The resulting coordinates are integral by Cramer's rule,
so these columns span \(M\cap U\) with independent reductions.
Conversely, under the dimension test, lift an image basis to
\(M\cap U\). Dividing by a largest coefficient and reducing
shows independence over \(K\) and integrality of all coordinates
of elements of \(M\cap U\) in this basis. For countable rank
exhaust \(V\) by finite subspaces and extend the image bases
successively, keeping previous lifts. Their union is a free basis.

In finite rank it therefore suffices to test \(V\), of dimension
\(n\). Apply \cite[Tag \stacks{07P2}]{Stacks} over the perfect
residue ground. A residue \(p\)-basis is algebraically independent
by grouping exponents modulo \(p\) in a shortest degree relation.
Conversely if \(s=n\) and \(K/k\) is finitely generated,
lifting a residue transcendence basis makes \(K\) finite
over a Gauss rational field. The residue extension is finite
by lifting independent vectors, so cancellation of its degree
under Frobenius gives the stated \(p\)-degree.
\end{proof}

For example, take \(k=\overline{\mathbb Q}\) with a \(p\)-adic
norm and a Gauss variable \(z\) of norm outside the ground
group. One may also adjoin countably many independent Gauss
units. In either case \(M\cap K\,dz/z=\mathfrak n B\,dz/z\).
Indeed \(z\partial_z\) is contractive and kills representatives
of all residues in the rational field of the units. Conversely
for \(a\) small choose \(c\in k^\times\) with
\(|a|\le|cz|<1\) and write \(a\,dz/z=(a/(cz))d(cz)\).
Thus the image of this line vanishes by idempotence of
\(\mathfrak n\), even when both differential dimensions
are countably infinite.

\subsection{Normalized generators in mixed characteristic}

Theorem~\ref{eq:d09-package} also supplies the valued-line
input of \cite[Appendix B, (2)]{SS}. Indeed one may take the
ground to be any algebraically closed intermediate field \(E\)
and \(K=E(t)\), since the cotangent argument uses no countability.
The other input has an additional conclusion on actual generators
which is useful independently of the differential criterion.

\begin{proposition}\ResultNode{Proposition}\label{eq:Kummer}
For any field \(M\) between \(k\) and the ambient field,
the relative algebraic closure is a directed union of towers
of finitely many steps \(D\subset D'\) in which each finite
list in \((D')^\circ\) belongs to the localization at the
valuation centre of \(D^\circ[z]\) for some \(z\in (D')^\circ\)
with monic minimal polynomial over \(D^\circ\).

If \(b^p\in M,\ |b|\le1\) and \(\operatorname{dist}(b,M)>0\),
a finite list in \(M(b)^\circ\) even lies in \(M^\circ[(b-h)/d]\)
for \(h,d\in M,\ |b-h|\le|d|\le1\). For any such pair
the minimal polynomial is \(d^{-p}((h+dZ)^p-b^p)\).
\end{proposition}
\begin{proof}
Put \(F=M^h\), dense in its completion \(\widehat M\).
For the last assertion \(b\notin F\), so \(F(b)/F\) is cyclic
of degree \(p\) by the roots of unity in \(k\).
All conjugates of \(b-h\) have the same norm, giving
\(|b-h|^p=|b^p-h^p|\) and the integral equation asserted.
Write each nonzero list member as \(P(b)\) of degree below
\(p\) over \(M\). For every root \(a\) of such a polynomial,
its conjugates over \(F\) remain conjugate over \(F(b)\)
by coprime degrees. As in Lemma~\ref{eq:trace} their average
and then an approximation in \(M\) are within \(|b-a|\)
of \(b\). Choose a closest \(h\) among the resulting finite
list and zero. Put \(r=|b-h|\). Factoring shows that for
\(P(h+Z)=\sum c_iZ^i\) one has \(|c_i|r^i\le |P(b)|\le1\).
If \(r\in|M^\times|\) take \(|d|=r\). Otherwise \(r^p\)
belongs to this group, so each inequality with \(0<i<p\)
is strict at one. Increase \(r\) slightly to \(|d|\) in the
dense ground group while retaining all inequalities.

For the step \(M\subset F\), a finite list belongs to
a finite simple intermediate extension. The construction
of Corollary~\ref{eq:hensel} gives a generator \(z\) with
integral monic minimal equation \(G\) and unit derivative.
It uses only density and separability. Take \(v\in M\)
arbitrarily close to \(z\). Then
\(z-v=-G(v)/D\), where the divided difference \(D\)
is a unit at the centre of \(M^\circ[z]\). Expand the list
as polynomials in \(z\) about \(v\). All constant terms
are bounded, and positive coefficients become integral on
multiplication by the corresponding power of \(G(v)\).

Take all finite Galois extensions \(N/F\), with group \(G\)
and kernel \(I\) on residues. Lift a primitive generator of
the separable residue subextension of degree \(d\) by Hensel's
lemma. Its lift is fixed by \(I\) and has degree \(d\)
by residue independence. Since \([G:I]\le d\), it generates
\(N^I\). Its first \(d\) powers are orthonormal, giving
the assertion for this step. On \(I\) the characters
\(x\mapsto\overline{\sigma(x)/x}\) on \(N^\times\)
give an abelian quotient with \(p\)-group kernel.
Indeed for an element of prime order \(l\ne p\) in the kernel
and \(u=\sigma(x)-x\ne0\), the \(l\) terms
\(\sigma^i(u)/u\) reduce to one but sum to zero.
Thus above \(N^I\) one can use cyclic steps of prime
degrees by solvability.

For each such step \(D\subset D(b)\) of degree \(l\),
take an integral nonfixed eigenvector \(b\), so \(b^l\in D\).
The conjugate distances give positive distance to \(D\).
For \(l=p\) apply the last assertion. Otherwise if the value
of \(b\) occurs on \(D\), normalize to a unit. The distinct
residue conjugates give an orthonormal basis of powers.
If the value is new, the terms of a polynomial expression
of degree below \(l\) have distinct nonzero norms after
omitting zero terms. For integral evaluations the positive
degrees have norms strictly below one. Take \(z=b/d\)
for \(|d|\) just above \(|b|\) as before.
\end{proof}

\subsection{Additive approximation with a valued field of constants}

For the rest of this section \(k\) has characteristic \(p\).
The terminal argument of Theorem~\ref{eq:endzero} allows
a finite number of section classes of the errors. With valued
constants one class can now contribute arbitrarily close to
the boundary. Its treatment will use algebraic closedness of
the constants.

\begin{lemma}[Minimizing on a finite fibre]\ResultNode{Minimizing on a finite fibre}\label{eq:finiteerror}
For an additive polynomial system \(P\) over \(k\) with input
powers \(q_l\), use positive real weights and write
\[
  D(x)=\max_l(\mu_l|x_l|)^{q_l},\qquad
                      \|y\|=\max_i \nu_i |y_i|.
\]
Suppose \(\|P(x)\|=D(x)\) for \(D(x)>1\). There is a fixed
subset \(I\) of rows such that for every \(b\) the function
\(\max(1,\|P(x)-b\|)\) takes its minimum at a point of the
fibre \(P_I(x)=b_I\), which has at most \(\prod_l q_l\) points.
\end{lemma}
\begin{proof}
Set all but input \(l\) to zero and approach \(1/\mu_l\)
in norm from above avoiding the finitely many ties. Each
coefficient of \(X_l^d\) in row \(i\) has norm at most
\(\mu_l^d/\nu_i\). Thus \(\|P(x)\|\le\max(1,D(x))\)
always. Above one the lower terms are strictly smaller than
\(D(x)\). By homogeneity and perfection the matrix of top
columns is therefore isometric for the powered input weights.
Choose a maximal minor maximizing its norm times the product
of its row weights. Cramer's rule shows that those rows alone
retain the maximum. In particular the corresponding square
system has the same norm property above one.

Multiply it by the inverse top matrix. In degrees
\(\deg X_l=(\max q_i)/q_l\) the resulting components have
leading terms \(X_l^{q_l}\). Their monomials times the box
of monomials with exponents below \(q_l\) have distinct
leading terms exhausting all monomials. This gives finite
freeness of the indicated rank, so all fibres are nonempty
with at most that many points. Given \(x\), solve
\(P_I(z)=P_I(x)-b_I\). Then
\(\|P(z)\|\le\max(1,D(z))\le\max(1,\|P(x)-b\|)\).
Replacing \(x\) by \(x-z\) gives the assertion.
\end{proof}

Let \(k_0\subset k\) be a residue section, obtained by taking
a maximal trivially valued subfield as in Proposition~\ref{mx:survive}.
Let \(F/k_0\) be trivially valued and finitely generated.
More generally suppose every finite subset lies in a finitely
generated subfield over which \(F\) is separable.
Take
\[
 H=\overline{k(F,y)},\qquad
 \lambda_i=\log|y_i|,\qquad
 \mathbb R=\Gamma_k\oplus\Delta ,
\]
where \(\Delta\) is a rational complement containing the
\(\mathbb Q\)-independent \(\lambda_i\). Write
\(\Lambda_0=\sum_i\mathbb Z\lambda_i\).
For immediate \(M/H\) adjoin a formal Gauss section
\(\pi(\delta)\), \(\delta\in\Delta\), of norms \(e^\delta\),
as before Theorem~\ref{eq:strictsystem}. Put
\[
         M'=\overline{M(\pi)},\qquad H_1=\overline{H(\pi)},
       \qquad T_i=y_i/\pi(\lambda_i),\qquad D=F(T).
\]

\begin{theorem}[The zero section exponent]\ResultNode{The zero section exponent}\label{eq:d03-add}
The conclusion of Theorem~\ref{eq:strictsystem} holds for
\(M'/H_1\). In fact for \(Q=\max q_l\), writing \(d\)
for distance to \(H_1\),
\[
   a=\max_l d(x_l)^{q_l},\qquad
   e=d(P(x)),\qquad
   e=a\ \text{if }a\ge1,\quad e\le a^{1/Q}\ \text{if }a<1.
\]
The same estimates hold in Theorem~\ref{eq:strictsystem}.
\end{theorem}
\begin{proof}
The second estimate follows by additivity. For the first,
divide the input coordinates by scalars of norms \(a^{1/q_l}\)
and the outputs by one of norm \(a\). The hypotheses persist.
For \(a=1\) approximation gives \(e\le1\), so only the strict
implication needs proof.

The field \(H\) has log group \(\Gamma_k\oplus\Lambda_0\)
and residue \(F\). Indeed each finite list in \(F\)
independent over \(k_0\) is orthonormal over \(k\) by reduction.
Use fractions and then the distinct value classes of the
\(y\)-monomials. The variables \(T\) are unit Gauss over
\(M\) by independence of the section indices. Use finite sums
\[
 S=\sum_{\delta\in\Delta}\pi(\delta) M(T),\qquad
 R=\bigoplus_{\delta\in\Delta}\pi(\delta)
                  (k\otimes_{k_0} D)\subset S .
\]
In \(S\) group indices modulo \(\Lambda_0\), absorbing
\(\pi(\lambda_i)=y_i/T_i\). Distinct classes have distinct
norms, and each nonzero grouped term is invertible there.
In \(R\), for an arbitrary \(k_0\)-basis \(w_j\) of \(D^m\),
\[
 \left\|\sum_{\delta,j}\pi(\delta)c_{\delta j} w_j\right\|
        =\max_{\delta,j}e^\delta |c_{\delta j}|,\qquad
                                        c_{\delta j}\in k .
\]
This follows by reduction at each index and distinct value
classes modulo \(\Gamma_k\). A nonzero scalar sum thus has a
leading term \(\pi(\delta)c w\) with \(w\in D^\times\)
and strictly smaller remainder. Geometric inversion proves
density of \(S,R\) respectively in \(M',H_1\), both having
residue \(D\) and full value group. Deleting classes modulo
\(\Lambda_0\) is contractive in both rings and agrees on \(R\).

Suppose the input distances are at most one and the output
distance below one. Replace coefficients by their representatives
in \(D\), preserving the top isometry. Translate the inputs
by an \(H_1\)-tuple to have norms below \(r>1\), where
\(r^Q\) times every coefficient change is below one.
Thus for the new system \(A\), top part \(U\), we have
\(\|A(x)-b\|<1\) for some \(b\in R^m\).
Approximate \(x\) within one strictly by a tuple in \(S\)
and retain its finite class set \(C\). For every \(t>1\)
approximate \(x\) within \(t^{1/Q}\) by \(u\) in \(R\).
Deletion of classes outside \(C\) preserves this accuracy
by comparison with the fixed tuple. Then
\[
       \|A(u)-b\|\le t,\qquad
       v=U(u)\ \text{is supported over }C'=\bigcup_l q_l C .
\]

Write \(E=D^m\) and let \(a_{li}\) be the coefficient
vectors of \(A\). Its top identity makes
\(I=\bigoplus_l a_{l d_l}D^{q_l}\subset E\)
a direct sum over \(D^Q\). Project onto it by a
\(D^Q\)-linear map \(\rho\), with
\(\rho(w)=\sum_l a_{l d_l} R_l(w)^{q_l}\).
One can arrange for these maps to preserve the subfield
\(D_0=F_0(T)\) for one finite type \(F_0/k_0\) containing
the data of \(A,b\), over which \(F\) is separable.
Indeed a \(Q\)-box of \(D_0\) extends to one of \(D\).
To see the required compatibility with \(I\), choose bases
of the spaces \(D_0^{q_l}\) over \(D_0^Q\) from that box.
Their images under multiplication by the top columns are
independent over \(D^Q\). Extend first to a basis of
\(D_0^m\) over \(D_0^Q\). The additional vectors remain
independent modulo \(I\), since all remaining box monomials
in \(D^{q_l}\) involve some new basis entry and multiplication
by an old column retains that nonzero exponent. Extend the
projection accordingly.

Extend \(\rho\) at each index by \(k\)-linearity. On
\(R^m\) use the additive operators
\[
 J_l(\pi(\delta)c w)=\pi(\delta/q_l)c^{1/q_l}R_l(w),
                 \qquad N=(A-U)J .
\]
These respect the tensor relations by perfection of \(k_0\).
We have \(JU=1, UJ=\rho\). Each summand of \(N\) divides
section indices by \(p^h\), \(h=d_l-i>0\), takes
\(p^h\)-th roots of the constants and acts on \(E\) by
\(L(w)=a_{li}R_l(w)^{p^i}\). Thus
\(\|N(z)\|\le t^{1/p}\) for \(\|z\|\le t\), \(t\ge1\).
Since \(\|(1+N)v-b\|\le t\), for all sufficiently large
\(n\) we have
\[
              \left\|v-\sum_{i<n}(-N)^i b\right\|\le t,
\]
by the bound on the iterated remainder.

At nonzero indices this sum restricted to classes in \(C'\)
eventually stabilizes. Indeed for any fixed nonzero index
\(\delta\) of \(b\), the sequence \(\delta/p^i\) visits
each class only finitely often by the free lattice calculation
in Theorem~\ref{eq:strictsystem}. Project the stable sum by
\(\rho\). The result \(v_*\) is within \(t\) of the
nonzero part of \(v\) since projection is contractive and fixes
that part. Thus the discrepancy from the nonzero part of
\(b\) after applying \(1+N\) is at most one by letting
\(t\) decrease to one.

At index zero, all geometric sums lie in \(k\otimes V\)
for one finite dimensional \(k_0\)-space \(V\subset D_0^m\)
stable under the maps \(L\). To construct it use field
generators \(z\) for \(D_0/k_0\), including the entries of
the vectors expressing \(b_0\). Give all coordinates of the
finitely many \(L(z^I e_j)\), \(I<Q\), a common polynomial
denominator \(d\) and numerator degree bound \(B\). Use
polynomials of degree at most \(b'\) over \(d^Q\) for
\(V\). Sorting numerator exponents modulo \(Q\) and using
\(L(f^Qw)=f^{Q/p^h}L(w)\) restores the same denominator,
with degrees at most \(b'/p+B+Q\deg d\). Choose \(b'\)
large enough for stability and inclusion of the initial list.

The zero part of \(v\) lies in \(k\otimes I\), within
\(t\) of \(k\otimes V\). In a basis adapted to both spaces
discard the terms outside \(W=I\cap V\), at cost at most
\(t\) by the norm formula. Hence \((1+N)\) on \(k\otimes W\)
approximates \(b_0\) within every \(t>1\). In bases of
\(W\subset V\) precompose by coordinatewise \(Q\)-th powers.
This preserves the image, giving an additive system with top
the coordinate inclusion on those powers and all other terms
of smaller degree over \(k_0\). Lemma~\ref{eq:finiteerror}
therefore gives \(v_0\in k\otimes W\) with discrepancy at
most one. Now \(z=J(v_*+v_0)\) satisfies
\(\|A(z)-b\|\le1\). Thus \(\|x-z\|\le1\), since outside
that ball the top terms dominate. Immediacy improves every
remaining equality to strict inequality.
\end{proof}

\subsection{The polynomial family over the valued ground}

\begin{theorem}\ResultNode{Theorem}\label{eq:d03-block}
For \(K/k\) broad in characteristic \(p>0\) with \(c>0\),
there is a \(k\)-algebra map \(\theta:K\to K[[T]]\)
satisfying all conclusions of Problem~\ref{eq:pff}.
Its polynomial basis is separating, and
\(\limsup_i\sup_{g\ne0}|\theta_i g|\Lambda^i/|g|=1\).
\end{theorem}
\begin{proof}
We verify the changes required in the induction proving
Theorem~\ref{eq:successor}. In that induction the length of
the graded prefix was called \(s\). Denote it here by \(g\)
to distinguish it from the relative residue transcendence
degree. Absolute and relative derivations agree by perfection
of \(k\), so \(K\) is thick. By the box proof of
Proposition~\ref{gl:pfnormal}, take a prefix \(t'=(W,x)\)
lifting a residue \(p\)-basis and a basis of
\(\Gamma_K/p\Gamma_K\). The residues are independent over
the perfect \(\tilde k\). The value classes are rationally
independent modulo \(\Gamma_k\), since a relation, on removing
common powers of \(p\), contradicts their independence modulo
\(p\) by divisibility of \(\Gamma_k\). Hence
\(g\le r+s<n\). Use the Gauss layout with the actual
coefficient norms, by the joint Gauss test. All intermediate
fields between \(K^q\) and \(K\) contain \(k\), are finitely
generated over it, and their absolute bases are separating by
\cite[Corollary A1.5]{glEis}.

\paragraph{Constants in the comparison of discs.}
Use the prime field for the large ambient extensions. Over
the embedding of the prescribed model retain \(k\) among
the constant values in each comparison, using \(k(t_b)\)
for the base field of a prefix. All contractions with
specified centre are constant on \(k\) since these values
are \(q\)-th powers for arbitrarily large \(q\). In
particular every evaluation fixes the specified copy of
\(k\), and the isometry extensions preserve this agreement.
The initial model of Proposition~\ref{gl:initial} applies
with both ground lists empty. The tail condition on ground
entries is empty at every stage. In the construction of
Theorem~\ref{eq:layer} the base series ring contains the
image of \(k\) as constants from \(P_0\), fixed by decks.
Both the original and the returned model therefore use
that same image of \(k\).

Here is the replacement for the only approximation of
constants in the two closed disc arguments. For any of the
model fields \(K_1\) with basis \((t_b,y)\), if \(P\)
contains the images of \(k,t_b\) under the embedding
\(\xi\), then
\[
             P(\xi K_1)/P(\xi y)\quad
                        \text{is finite separable}.
\]
This follows by extending scalars on the separating basis.
Thus use this field itself for the dense field in
Lemmas~\ref{mx:onedense} and \ref{eq:hullfield}. In the
former use the series embedding into the completed Gauss
field, in the latter the centre in the total field, with
\(P=J\). All ensuing degree and attainment arguments use
only this finiteness and the \(m\) independent reductions.
In particular a dependence of \(m+1\) integral approximants
over \(P\) is scaled by a largest coefficient before
reduction. This verifies the inputs to Theorems~\ref{mx:disc}
and \ref{eq:affinoid}, on the original fields and on the
shortened base in Corollary~\ref{eq:shifted}. The graded
approximation of Proposition~\ref{gl:leadscalar} is unchanged.

\paragraph{Relations and finite pairs.}
Take \(C=k\), \(\alpha(c)=\eta(c)\),
\(\alpha_T(c)=\eta(c)\) as a constant series. Its weighted
norm is \(|c|\), and its error is zero for every \(c\).
The ring in Theorem~\ref{eq:flag} is defined over \(k\)
using the absolute box, after adjoining one denominator
inverse. The evaluated generator lists still give precisely
the images of the given elements of \(K\), and the
independence over powers is that of Lemma~\ref{eq:hullfield}.
In Theorem~\ref{eq:normal} substituted relations and all
polynomial multipliers are now polynomials over \(J\).
The finitely many digit decompositions have finite norms,
and sorting a restricted series into digit classes retains
restriction since the scalar root coordinates satisfy
\(|d_I|^p\le |c|\) on each coefficient \(c\in J\).
Thus the idempotent kernel argument and the adjoining of
a polynomial approximation to its annihilator apply. For
clarity, a lift \(H\) of a reduced relation in the resulting
algebra has evaluation of norm below one. Subtract a normed
restricted lift of that evaluation. Truncating the multipliers
expressing the difference in the specialized kernel now gives
an exact polynomial relation with reduction \(\bar H\).
Do this on finitely many generators. This permits every
required degree cutoff without reducing any unbounded
coefficient individually.

All linked pairs in the proofs of Theorems~\ref{eq:rigid}
and \ref{eq:window} agree on the given constants. Even a
common bound strictly below one on differences implies
equality by taking arbitrary power roots. Substitution
therefore preserves the coefficient identities and the
weighted estimates on differences. For Theorem~\ref{mx:pairs}
the generic Taylor embedding of \(J\) and the constant
embedding of \(P\) agree on \(\eta(k)\) by the same power
argument. Thus agreement on the ambient constants gives
linkage on all of \(k\) with error zero. Use the prime
field with empty basis in the bounded ground test of
Proposition~\ref{mx:test}, retaining all relations over
\(k\). At the fixed origin the Taylor evaluations also
agree exactly on \(k\), so the relations hold there by
applying the second evaluated map to the original identities.
This gives the bounded map on the quotient by its normed
presentation, as in that proof. No countability of the
ground field enters Theorem~\ref{gl:countcomponents},
which uses the countably many closed radii with the base
already fixed.

\paragraph{The terminal level.}
At \(j=g\) only the case of Theorem~\ref{eq:endzero}
occurs. In Proposition~\ref{eq:intersection} start with
\(B=\overline{\eta(k)(\eta(t'))}\). The perturbed pair in
Theorem~\ref{eq:pairfield} agrees on \(k\) since both Taylor
maps are constant there. Hence we obtain the same finite
separable \(H/B\) in \(J\cap\overline L\), containing the
relation rows, with orthogonal \(p\)-basis \(t'\). Identify
fields with their images in what follows.

We need the version of Lemma~\ref{eq:monomialfield} with
nontrivial constants. Now \(\widetilde B=\tilde k(\bar W)\),
and \(\Gamma_B/\Gamma_k\) is free on the classes of the
\(x_i\). The finite residue extension in \(H\) is separable
by independence of the same residue box over powers.
Lift a primitive generator by its simple equation over
\(k_0(W)\), obtaining a residue section \(F\) finite
separable over \(k_0(W)\). The larger relative value group
is free of the same rank by finite index and divisibility
of the ground group. Its index over the former is prime to
\(p\) by precisely the orthogonality argument of that lemma,
since factors in \(k\) are powers. Choose elements \(y_i\)
with log norms a basis modulo \(\Gamma_k\). Multiply them
by ground factors to put their logarithms in a rational
complement \(\Delta\). In the expressions of \(x_i\) as
products of \(y\)-monomials, ground factors, elements of
\(F^\times\) and principal units, absorb the units by the
same adjugate argument. Thus \(\overline{k(F,y)}\) contains
\(B\), and \(H\) is finite immediate over this field. The
latter is defectless by \cite[Theorems 1.1 and 2.14]{eqK}
and \cite[Theorem 5.2]{eqKcomp}, because \(k(F,y)/k\)
has no transcendence defect. Hence \(H=\overline{k(F,y)}\).

Take a multiplicative section on \(\Gamma_k\) in \(k\)
and on \(\Delta\) in \(P_0\), choosing compatible rational
powers on vector space bases. In Proposition~\ref{eq:obstruction}
use distinct section indices only in \(\Delta\), absorbing
the other factors in \(H\). Tied coefficient norms now have
distinct classes modulo \(\Gamma_k\), separated modulo high
powers of \(p\) in the free relative group. Thus the scalar
Gauss identity there, its row version and its obstruction
hold over \(H_1=\overline{H(\pi(\Delta))}\).
In Theorem~\ref{eq:endzero} take a spherical immediate
extension \(M/H\) by Lemma~\ref{eq:immediate}.
Its box argument applies to orthogonal entries of arbitrary
norm. The leading approximations preserve those norms, and a
ball in the coefficient product has the corresponding radius
divided by the norm of each box monomial, followed by taking
the \(p\)-th root. Thus the best approximation argument
still applies. Adjoin the
formal section on \(\Delta\) only. The same normalized box
works on \(H_1,M',J\) since all additional ground factors
are powers. Thus the amalgamation by Taylor series and the
weighted transitions of that proof apply, with
Theorem~\ref{eq:d03-add} in place of
Theorem~\ref{eq:strictsystem}. This gives the required
terminal contradiction.

\paragraph{Conclusion of the induction.}
If there is no family, take the least admissible level,
which exceeds \(g\) by the preceding paragraph. By
Theorem~\ref{eq:completelevel} the deck group is finite,
and Corollary~\ref{eq:flatlevel} yields the wound flat
frame. The ground motion estimate at the shortened level
is empty and the shifted anchor is still the constant
embedding, since the line acts trivially on \(k\). Thus
Theorems~\ref{eq:flatindependent} and \ref{eq:visiblemodel}
lower the level for a visible line. For an invisible one
the unchanged flag and the supplementary basis in
Corollary~\ref{eq:shifted} give Theorem~\ref{mx:hidden}.
Both alternatives contradict the choice. The resulting
family fixes \(k\) by perfection. Its basis separates, and
Proposition~\ref{gl:exit} gives the asserted upper limit.
\end{proof}

\begin{corollary}[Slicing over valued constants]\ResultNode{Slicing over valued constants}\label{eq:d05-slice}
In the situation of Theorem~\ref{eq:d03-block} there exists
a terminal pair \((l,W)\) with \(W\in K\).
More generally let \(K/k\) be broad and suppose a \(k\)-algebra
map \(\theta:K\to K[[T]]\) with identity constant term satisfies
(F1), (F2) with a bound strictly below one, and (F3).
In place of polynomiality
and restriction it suffices that a finite type \(k\)-algebra
\(A_0\) of fraction field \(K\) is stable under the coefficients
and for some \(R>\Lambda\)
\[
     \sup_{i,j\ge0}|\theta_i\theta_j(g)|R^{i+j}<\infty
                          \qquad(g\in A_0).
\]
The same terminal pair conclusion holds in this generality.
\end{corollary}
\begin{proof}
For the family just obtained Proposition~\ref{gl:models}
supplies such an \(A_0\) by taking words of length at most two.
For the general assertion the bound gives restriction of both
the single and the double series on \(A_0\) at every smaller
radius. For any fixed fraction with denominator in \(A_0\)
both denominator series have strictly dominant constants at
\(\Lambda\), by (F1) applied once or twice. This persists
on a slightly larger disc. Thus finitely many fractions can
be included by localization, with coefficient stability by
formal inversion. Include representatives of independent
relative values and lifts of independent residues of lengths
\(r,s\). This is exactly the starting point of the proof of
Lemma~\ref{eq:grp} after the common radius construction.
The subsequent conductor localization for \(t\) is legitimate
since \(k\) is perfect, so \(A_0\) is finite over its \(p\)-th
powers. The exclusion of countably
many radii is valid by countability of \(\Gamma_K\).
Ground elements have degree zero because they are constant.
All bounds on the almost orthogonal basis and its translation
use only the absolute box. Thus Lemma~\ref{eq:divide} and
the quotient and lifting construction of
Theorem~\ref{eq:terminal} apply, with the quotient norm on
the image of \(k\) equal to its original norm.
The lift \(j\) there fixes \(k\) exactly. Indeed, for
\(a=b^q\) in \(k^\times\), take \(b\) itself as degree
zero lift. Its relative error is at most \(\alpha\beta<1\),
so that on \(a\) it is at most \((\alpha\beta)^q\) for
arbitrarily large powers \(q\) of \(p\).

Put \(l=j(E)\). The two chosen independent lists are preserved
to strict relative accuracy, so the ranks agree. A separating
basis of \(E/k\) lifts into \(K\) by the construction of
\(j\), so \(l\subset K^h\) by separability and approximation.
As in Theorem~\ref{eq:terminal}, this basis and \(W\) are
independent over \(k\), and \(l(W)\) is dense in
\(\widehat K\). In \(K l\), finite separable over \(K\),
any derivation killing \(l(W)\) is continuous. Indeed its
restriction to \(K\) has coordinates in a \(K\)-basis of
\(K l\) which are bounded \(k\)-derivations. Extend those
to \(\widehat K\) and combine using the same multipliers.
This continuous derivation agrees on \(K l\) by separability.
It therefore vanishes by density. Thus \(K l/l(W)\) is
finite separable by the differential criterion. The common
completion gives \(l(W)^h=K^h\), and the degree count gives
\(\operatorname{trdeg}_k l=n-1\).
\end{proof}
\clearpage
\section{When strict approximation survives a change of residue field}\label{eq:residue}

In Theorem~\ref{eq:d03-add} the assumption about finitely
generated subfields of \(F\) was used only for the terms of
section exponent zero. Here we identify exactly what is needed
in their place. Retain the notation of that theorem, allowing
arbitrary \(F/k_0\) and arbitrary nontrivially valued
algebraically closed constants \(k\) of characteristic \(p\)
with residue section \(k_0\). The construction always exists.
On \(k\otimes_{k_0}F\) take the maximum norm in a \(k_0\)-basis
of \(F\). This is multiplicative by scaling and reduction in
\(F\). Take fractions and adjoin the required independent
values by Gauss extension. Write \emph{strict approximation}
for the implication of Theorem~\ref{eq:strictsystem} over
\(M'/H_1\), for all the additive systems there.

\begin{proposition}\ResultNode{Proposition}\label{eq:sectiondistance}
Adjoining the section does not change the distance of any
\(x\in M\) from \(H\), or attainment. Under strict approximation
\(H_1\) is relatively algebraically closed in \(M'\). Thus
if strict approximation holds for all immediate \(M/H\),
\(H\) has no proper immediate algebraic extension. Even with
\(F=k_0\), the latter assertion can fail for \(H_1\).
\end{proposition}
\begin{proof}
The coefficient comparison before Theorem~\ref{eq:strictsystem}
works with the section restricted to \(\Delta\). For a closed
ball of positive radius meeting \(H_1\), approximate the point
by a fraction with error below the radius and use the
maximizing denominator coefficient. At distance zero use
completeness. If an algebraic element has positive distance
from \(H_1\), divide it by a scalar in \(H_1\) of that norm.
Its Frobenius powers are linearly dependent.

Write \(L(X)=\sum a_i X^{p^i}\) for the nonzero additive
polynomial vanishing at the normalized element \(x\).
Take the largest \(h\) attaining \(\max_i|a_i|\). Replace
\(x\) by \(x-z\) for \(z\in H_1\) with \(|x-z|\) close enough
to one that \(|a_i/a_h||x-z|^{p^i}<1\) for all \(i>h\).
After division by \(a_h\) and truncation through \(h\)
the output is at distance below one, the input at distance
one, a contradiction. Thus an algebraic element already
belongs to \(H_1\). The distance identity gives the assertion
over \(H\).

For the last claim take no \(y\), \(k_0=\overline{\mathbb F}_p\)
and \(k\) an algebraic closure of \(k_0((s))\) with its
extended norm. Take \(\delta>0\) in the complement of the
rational line of ground values. For
\(x^p-x=\pi(\delta)\), telescoping gives
\[
 \left|x-\sum_{i=1}^n\pi(\delta/p^i)\right|
                            =e^{\delta/p^{n+1}}
\]
as in the example of Abhyankar in \cite[Example 3.12]{eqDefect}.
No finite section sum over \(H\) is within one of \(x\),
by choosing \(n\) for which its support omits \(\delta/p^n\).
Such sums are dense by geometric inversion. The extension
is immediate since the value group is full and the residue
field algebraically closed.
\end{proof}

\subsection{Which exponent groups suffice?}

Theorem~\ref{eq:strictsystem} has an independent extension
in the value direction. Take any additive subgroup
\(\Gamma\subset\mathbb R\) and a trivially valued field
\(F\) of characteristic \(p\). Put
\[
       D=\widehat{\operatorname{Frac}(F[\Gamma])},
                   \qquad |X^\gamma|=e^\gamma .
\]
Its elements are series having only finitely many terms
above each log weight, by geometric inversion and stabilization
of coefficients under Cauchy approximation. Thus \(D\) embeds
in the Hahn field via \(X^\gamma=u^{-\gamma}\) and has the
same residues and values.

\begin{theorem}\ResultNode{Theorem}\label{eq:exponents}
The following are equivalent.
\begin{enumerate}
\item \(\bigcap_{j\ge0}p^j\Gamma=0\).
\item The finite correction procedure of
Theorem~\ref{eq:strictsystem} gives an approximation within
one, replacing Laurent monomials by \(X^\gamma\), over
every immediate extension of \(D\).
\item Strict approximation there holds for all such extensions
after adjoining the full Gauss section as in that theorem.
\item \(D\) has no proper immediate algebraic extension.
\item \(D\) is defectless.
\end{enumerate}
\end{theorem}
\begin{proof}
In the proof of Theorem~\ref{eq:strictsystem} the use of
a lattice is confined to the height bound. Indeed immediacy
still gives a leading monomial, the same denominators
and finite sets of section classes apply and every correction
strictly decreases the discrepancy. For \(\delta>0\)
use the height
\[
 b_\delta=\max\bigl(\{0\}\cup
     \{j\ge0:r\delta\in p^j\Gamma\text{ for some integer }
                                    r\text{ prime to }p\}\bigr).
\]
Under (1) this is finite. Otherwise fix one \(r_0\)
giving \(g=r_0\delta\in\Gamma\). For arbitrarily large
\(j\) there is an \(r\) prime to \(p\) with
\(rg\in p^j\Gamma\), hence \(g\in p^j\Gamma\) by
B\'ezout, impossible. In the lattice case this is the
previous formula by clearing prime-to-\(p\) denominators.
Equality of the classes of \(\delta/p^i,\delta/p^j\)
for \(j>i\) gives \(j\le b_\delta\) by taking
\(r=1-p^{j-i}\). The same bound on the number of steps
proves (2), which gives (3) by the denominator and final
immediacy arguments. The additive equation proof of
Proposition~\ref{eq:sectiondistance} uses only the full
value group after adjoining the section and projection
of distances. Hence (3) gives (4).

For every \(\Gamma\), \(D\) is inseparably defectless.
For \(q=p^a\) choose a basis \(b_i\) of \(F/F^q\) and
representatives \(s\) of \(\Gamma/q\Gamma\). The family
\(b_iX^s\) is orthogonal over \(D^q\) by leading terms.
It gives convergent expansions by grouping exponents
and expanding each coefficient, since above each cutoff
there are only finitely many terms, each requiring finitely
many coordinates. Each grouped scalar is a \(q\)-th power
by dividing the shifted exponents by \(q\). Thus taking
roots gives an orthogonal expansion of \(D^{1/q}\) over
\(D\). Every finite dimensional subspace has an orthogonal
basis. For any nonzero vector choose a coordinate attaining
its weighted norm. Projection onto that vector along the
coordinate kernel and its complement are contractive,
so split off this line and iterate in the kernel.
Apply this to a finite purely inseparable extension.
In each value class rescale its basis entries over \(D\)
to equal norms and divide by one of them. The residues
are independent by orthogonality. Thus the degree is
bounded above by value index times residue degree, giving
equality by the fundamental inequality. Now (4) gives
(5) by Kuhlmann's characterization
\cite[Theorem 1.2]{eqKcomp} with \cite[p.~2 and
Lemma 3.1]{eqKcorr}. The corrected lifting argument uses
relative separable-algebraic closedness.

If (1) fails take \(0<g\in\bigcap_j p^j\Gamma\).
The Hahn element \(\sum_{j\ge1}X^{g/p^j}\) solves
\(Z^p-Z=X^g\) and has distance one from \(D\), unattained,
by the negative-exponent example following
Lemma~\ref{eq:perfectarc}. It gives an immediate extension
of degree \(p\), excluding (5). It defeats the finite
correction already at section exponent zero.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{eq:artin}
Put \(\wp z=z^p-z\). Partition \(\Gamma_{>0}\) by ratios
in \(p^\mathbb Z\), taking the least member \(\lambda\)
of each class or, when none exists, the representative in
\([1,p)\). Call the latter classes divisible. Then
\[
             D/\wp D\simeq F/\wp F\oplus
                            \bigoplus_\lambda F^{\rm perf}.
\]
Use the constant class and send \(aX^{p^h\lambda}\)
to \(a^{p^{-h}}\). A nonzero class gives an immediate
extension exactly when its positive part is nonzero and
belongs to \(\bigoplus_{\lambda\ {\rm divisible}} F_\infty\),
where \(F_\infty=\bigcap_{j\ge0} F^{p^j}\).
\end{proposition}
\begin{proof}
The strictly negative tail \(v\) is \(\wp(-\sum v^{p^i})\),
summing from zero. Move the finitely many positive terms
in each class up to the largest exponent by Frobenius.
Their coordinate annihilates \(\wp D\) and vanishes exactly
when this collected term cancels. Every coordinate can be
realized by moving high enough, giving the formula.

For each nonzero coordinate \(b\), take the least integer
\(h\) with \(p^h\lambda\in\Gamma\), \(b^{p^h}\in F\).
Only divisible classes with \(b\in F_\infty\) lack a
least index. If any least indices occur, put all freely
divisible terms below those exponents. At the largest
remaining term \(aX^\gamma\), the root has log norm
\(\gamma/p\), giving new value if \(\gamma\notin p\Gamma\)
and otherwise new residue \(a^{1/p}\) after scaling,
by minimality. A nonzero constant class alone gives residue
degree \(p\).

In the remaining case put
\(\theta=\sum_\lambda\sum_{j\ge1}b_\lambda^{1/p^j}
X^{\lambda/p^j}\) and take a constant \(d\) with
\(\wp d\) representing the constant class. In the Hahn
field over \(F(d)\), \(D(\theta+d)\) has unchanged values
and degree \(p\), since disjoint chains give infinitely
many positive terms. A residue increase would give the
whole \(F(d)\) of degree \(p\). Simple-root lifting would
put \(d\) in this complete extension. It would then equal
\(D(\theta)\), whose residue field is \(F\), impossible.
\end{proof}

\subsection{A criterion in arbitrary rank}

Return to the valued constants of Theorem~\ref{eq:d03-add}.

For a field \(D/k_0\) use systems
\[
 A(X)=\sum_{l,i} a_{li}X_l^{p^i},\qquad
 U(X)=\sum_l a_{l d_l}X_l^{q_l},
\]
\[
 a_{li}\in E=D^m,\quad 0\le i\le d_l,\quad q_l=p^{d_l}.
\]
Assume \(U\) injective over \(D\), put \(I=U(D^n)\),
\(R_l=(U^{-1})_l\) on \(I\), \(h=\max d_l,\ Q=p^h\), and
\[
 L_s(w)=\sum_{d_l-i=s}a_{li}R_l(w)^{p^i}\qquad(1\le s\le h).
\]
Each \(L_s\) is additive with \(L_s(cw)=c^{1/p^s}L_s(w)\)
for \(c\in k_0\). The condition on \(D\) is the following
finite-span implication for every such system. For any
sequence \(v_j\in I\), zero for \(j<0\), put
\begin{equation}\label{eq:recurrence}
                b_j=v_j+\sum_{s=1}^h L_s(v_{j-s})
                                   \qquad(j\ge0).
\end{equation}
If the \(b_j\) have finite dimensional span over \(k_0\),
then so do the \(v_j\).

\begin{lemma}\ResultNode{Lemma}\label{eq:rationalres}
The implication passes from \(F\) to \(D=F(T)\) for any
finite tuple of independent variables \(T\).
\end{lemma}
\begin{proof}
Suppose \(Q>1\). For \(w=P/g^Q\in I\), with polynomial
numerator vector of degree at most \(N\), we claim
\[
 R_l(w)=P_l/(gd)^{Q/q_l},\qquad \deg P_l\le N/q_l+C
\]
with \(d\ne0,C\) independent of \(P,g,N\). Clear all system
denominators by \(a\) and solve
\(\sum_l a a_{l d_l}Y_l^{q_l}=aP\) with
\(Y_l=g^{Q/q_l}R_l(w)\).
Choose a \(p\)-basis \(B\) of \(F\) and a finite subset
\(B_0\) such that all coefficients of \(a a_{l d_l}\)
are in \(F^Q(B_0)\). Expand \(Y_l\) in the box of \(B,T\)
over the \((Q/q_l)\)-th powers. Equating the coordinates
of the resulting \(Q\)-box and taking \(Q\)-th roots gives
linear equations for the roots of the expansion coefficients.
For fixed exponents on \(B\setminus B_0\) the matrix uses
only the finite remaining box. Indeed multiplication by
the cleared columns preserves the exterior exponents, and
input \(l\) contributes exactly when all are divisible by
\(q_l\). Thus only finitely many matrices occur and each
has independent columns by injectivity of \(U\).
Right sides are polynomials of degree at most
\((N+\deg a)/Q\) by grouping exponents. Fixed left inverses
give a common denominator \(d\) and numerator degrees
at most \(N/Q\) plus a constant. Reassembling the boxes
gives the claim.

Choose \(g\) a high power of a common multiple of \(a,d\)
and the denominators of a basis of the span of the \(b_j\),
so \(ad^{Q/p}\mid g^{Q-Q/p}\). Each \(L_s(w)\) then has
denominator \(g^Q\) and numerator degree at most \(N/p+C'\),
with fixed \(C'\). Take \(N\) large enough for the \(b_j\)
and \(N/p+C'\le N\). Induction puts all \(v_j\) within
that bound. The \(R_l(v_j)\) therefore lie in fixed finite
dimensional \(F\)-spaces with bases \(u_{lt}\). Substitute
\(X_l=\sum_t u_{lt}Z_{lt}\) and take output coordinates
in a basis over \(F\) of the span of all \(a_{li}u_{lt}^{p^i}\).
The new principal form remains injective. Its inverse
returns exactly the coordinates of \(R_l(v_j)\), so the
same recurrence holds over \(F\), proving the lemma.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{eq:residuecriterion}
The finite-span implication on \(F\) is equivalent to strict
approximation for every choice of \(k,y,\pi,M\). It suffices
to test systems over \(F\) with output in \(H^m\) for
\[
       k=k_0((t^{\mathbb R})),\qquad
       H=\overline{k(F)},\qquad M=F((t^{\mathbb R})),
\]
without value parameters or further section.
\end{theorem}
\begin{proof}
These Hahn fields give an admissible choice with an immediate
extension by \cite[\S3 and Corollary 4]{frP}. For the necessity
of the finite-span condition, take a recurrence over \(F\)
with the \(b_j\) in a fixed finite span. Form Hahn series
\[
 x_l=\sum_{j\ge0}t^{-p^{-j}/q_l}R_l(v_j),\qquad
 A(x)=\sum_{j\ge0}t^{-p^{-j}} b_j\in k\otimes_{k_0}F^m .
\]
Leading coefficients give the principal norm identity by
injectivity. Partial sums give input distances at most one.
Strict approximation thus gives finite tensor approximants
within one strictly, using tensor density by geometric
inversion. In particular all negative coefficients match.
The \(R_l(v_j)\) then have finite span, and so do the \(v_j\).

Conversely repeat the proof of Theorem~\ref{eq:d03-add}
through all nonzero indices, using any \(D^Q\)-linear
projection onto \(I\), \(D=F(T)\). Only the zero index
remains. There are \(b\in k\otimes_{k_0}E\) and
\(w^\epsilon\in k\otimes_{k_0}I\) for every \(\epsilon>0\)
such that
\[
   \left\|\left(1+\sum_s N_s\right)w^\epsilon-b\right\|
         \le e^\epsilon,\qquad
             N_s(cw)=c^{1/p^s}L_s(w).
\]
We must achieve bound one by a single vector. Choose a
\(k_0\)-basis of \(E\) extending one of \(I\) and extend
the \(L_s\) by zero on the complementary basis.

Give \(k/k^\circ\) the norm \(\log\max(1,|c|)\) over the
trivially valued \(k_0\). On its completion \(V\), inverse
Frobenius \(Z\) scales norms by \(1/p\). Thus \(V\) is a
left vector space over the skew Laurent series division ring
\(k_0((Z))\) with \(Za=a^{1/p}Z\). Indeed the series act
by convergent sums, their multiplication by composition
by truncating, and factoring the first monomial gives
inversion by geometric series. Complete the direct sum of
copies of \(V\) indexed by the chosen basis in the maximum
norm. Here each \(N_s\) induces an operator of norm at most
\(p^{-s}\) by the basis formula. Consequently
\[
             w=\left(1+\sum_s\overline N_s\right)^{-1}\bar b
\]
is defined and lies within \(\epsilon\) of the image of
each \(w^\epsilon\). Its complementary coordinates vanish.

Choose a basis \(\xi_\nu\) over the division ring for the
span of the finitely many coordinates of \(\bar b\). Then
\[
               \bar b=\sum_\nu\sum_{j\ge j_0}
                            (Z^j\xi_\nu)\otimes b_{\nu j}
\]
where \(\nu\) ranges over this finite basis and \(b_{\nu j}\)
use a fixed finite set of coordinates of \(E\). For each
\(\nu\) solve \eqref{eq:recurrence} recursively in \(E\)
from \(j_0\), starting at zero in earlier indices. In the
last formula replacing \(b_{\nu j}\) by \(v_{\nu j}\) gives
\(w\), since the terms converge to zero and applying the
operator recovers \(\bar b\) by shifting indices. In every
complementary coordinate independence over the division
ring and uniqueness of Laurent coefficients force that
coordinate of every \(v_{\nu j}\) to vanish. They therefore
lie in \(I\). Apply Lemma~\ref{eq:rationalres} and the
finite-span condition to these finitely many sequences.

Thus \(w\) has finite support. Delete all other coordinates
of \(w^\epsilon\). The deleted terms cost at most \(e^\epsilon\)
in the original norm, so the error bound persists. Use the
span of the retained basis vectors as domain and enlarge
the target by their \(L_s\)-images and the coordinates of \(b\).
After precomposing by \(Q\)-th powers in the domain, the
leading terms are those powers with coordinate inclusion.
Lemma~\ref{eq:finiteerror} gives a single vector of error
at most one over \(k\). This avoids lifting any general
element of \(V\) to \(k\). The nonzero indices and the final
strict improvement are as in Theorem~\ref{eq:d03-add}.
\end{proof}

\subsection{Testing one orbit at a time}

A \emph{Cartier operator} on an \(F\)-space is an additive
map \(C\) to itself with \(C(a^p v)=aC(v)\). Say that \(F\)
satisfies the \emph{orbit condition} over \(k_0\) if for
each such operator on each finite dimensional \(F\)-space
the orbit of each vector spans a finite dimensional
\(k_0\)-space. There is no common bound on the dimensions.

\begin{lemma}\ResultNode{Lemma}\label{eq:residueobstruction}
Let \(U(X)=\sum a_l X_l^p\) be injective on \(F^n\) with
values in \(F^m\), and \(A:F^n\to F^m\) a surjective
linear map. Suppose
\[
      U(u_i)=v_i,\qquad Au_i=v_{i+1}\quad(i\ge0)
\]
with the \(v_i\) spanning an infinite dimensional space over
\(k_0\). For any fixed \(k,y,\pi\) and any spherically
complete immediate \(M/H\), some \(x\in M^n\) of maximum
distance one from \(H_1\) has \(P(x)=U(x)-Ax\in H^m\).
The principal norm identity holds on \(M'\).
\end{lemma}
\begin{proof}
Injectivity persists on \(F(T)\) by clearing denominators
and comparing coefficients. Divide an input by a largest
entry and reduce to obtain the norm identity on \(M'\).
Fix \(c\in k\) with \(|c|>1\), put \(c_i=c^{1/p^i}\),
and choose \(x\) in all the nested closed balls of radii
\(|c_{r+1}|\) about
\[
                      s_r=\sum_{i<r} c_{i+1}u_i .
\]
Its maximum distance from \(H\) is at most one. No tuple
of \(H\) lies within one. Indeed it would suffice to test
finite Laurent sums in \(y\) over \(k\otimes_{k_0}F\),
dense by geometric inversion. The constant Laurent
coefficients of such a tuple belong to \(k\otimes W\)
for one finite dimensional \(k_0\)-subspace \(W\subset F^n\).
They must approximate \(s_r\) within \(|c_{r+1}|\) for
each \(r\). In a basis adapted to \(W\), the first \(u_i\)
outside \(W\) contributes a coordinate of norm
\(|c_{i+1}|>|c_{i+2}|\) to \(s_{i+1}\), impossible.
Use Proposition~\ref{eq:sectiondistance}.

Now \(P(s_r)=cv_0-c_r v_r\), hence
\(\|P(x)-cv_0\|\le |c_r|\) for every \(r\).
The limit bound one permits a lift \(b\in H^m\) with
\(\|e\|=\|P(x)-b\|<1\) by immediacy, where \(e=P(x)-b\).
For a right inverse \(B\) of \(A\) over \(F\), the map
\(z\mapsto B(U(z)-e)\) contracts the closed ball of radius
\(\|e\|\) into itself in \(M^n\), since the principal
norm of a difference is its norm to the power \(p\).
Subtract the fixed point to obtain the claim.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{eq:cartier}
For finite \(p\)-rank the orbit condition is equivalent to
the conditions of Theorem~\ref{eq:residuecriterion}.
It is enough to test strict approximation for one fixed
choice of \(k,y,\pi\), one spherically complete immediate
\(M/H\), and systems \(P\) as in Lemma~\ref{eq:residueobstruction}
with inputs in \(M\) and outputs in \(H\). The orbit
condition passes to rational function fields in finitely
many variables.
\end{theorem}
\begin{proof}
Suppose the orbit condition holds. In \eqref{eq:recurrence}
over \(D=F\), let \(h>0\) and extend \(L_s\) by first
projecting \(E\) onto \(I\) over \(F^Q\). On \(E^h\)
give factor \(i\), starting at zero, scalar action
\(a\cdot w=a^{Qp^i}w\). This space is finite dimensional
over \(F\). The operator
\[
        (w_0,\ldots,w_{h-1})\longmapsto
        \left(-\sum_{s=1}^h L_s(w_{s-1}),w_0,\ldots,w_{h-2}\right)
\]
is Cartier by \(L_s(a^{Qp^s}w)=a^Q L_s(w)\). Iterating it
and adding \((b_j,0,\ldots,0)\) at step \(j\) produces
first coordinates \(v_j\). They are contained in the
span of the first coordinates of the orbits of a finite
basis of the forcing terms. This is finite dimensional even
for ordinary scalars by perfection of \(k_0\). For \(h=0\)
the assertion is immediate. Thus strict approximation
holds universally. Lemma~\ref{eq:immediate} provides the
extension in the restricted test.

Conversely a Cartier operator with an orbit of infinite
span may be restricted to its stable image, since the images
are descending \(F\)-subspaces and any tail suffices. In
coordinates on this image write
\[
    v=\sum_j e_j D_j(v)^{[p]},\qquad C(v)=\sum_j A_j D_j(v)
\]
in a basis \(e_j\) over \(F^p\), brackets indicating entrywise
powers. This follows by applying \(C\) to the expansion, and
\(A=(A_j)_j\) is surjective. Take \(u_i=(D_j(v_i))_j\)
for this orbit and \(U(X)=\sum e_j X_j^{[p]}\).
Lemma~\ref{eq:residueobstruction} contradicts even the restricted
test. The rational extension assertion follows from
Lemma~\ref{eq:rationalres} and the equivalence.
\end{proof}

\begin{example}\ResultNode{Example}\label{eq:rescounter}
Write \(F_\infty=\bigcap_{r\ge0} F^{p^r}\).
For \(t\in F_\infty\setminus k_0\), use
\(v_i=t^{1/p^i}\), \(u_i=v_{i+1}\) and \(P=X^p-X\).
The \(v_i\) are independent by transcendence of \(t\).
This is the obstruction after perfection of
\cite[Examples 3.9 and 3.12]{eqDefect}, here with arbitrary
value parameters and with the section adjoined. In particular
for perfect \(F\), strict approximation in all immediate
extensions holds precisely for \(F=k_0\), by
Theorem~\ref{eq:d03-add}.

Even \(F_\infty=k_0\) need not suffice. In \(k_0((a))\)
put \(\epsilon_i=1\) for \(i\) a power of two and zero
otherwise, and let
\[
 t_i=\sum_{j\ge0}\epsilon_{i+1+j}a^{p^j}
             =t_{i+1}^p+a\epsilon_{i+1},\qquad
              F=k_0(a,t_i:i\ge0).
\]
Only constant Laurent series have all iterated roots, and
\(F=F^p(a)\) with \(a\notin F^p\). The \(t_i\) are independent
since for \(0\le i\le N\) and \(m>2N+2\) a power of two,
the exponent \(p^{m-i-1}\) isolates \(t_i\) among these
series. Further \(F\) has transcendence degree two. It is
algebraic over \(k_0(a,t_0)\) and a relation
\(\sum_{i\le N}f_i(a)t_0^{p^i}=0\) with polynomial coefficients
would force all \(f_i=0\), since for large such \(m\) the
degree intervals of \(a^{p^{m-1+i}}f_i(a)\) separate
from one another and from all remaining terms. Such a
relation is necessary for algebraicity of \(t_0\) over
\(k_0(a)\). Apply Lemma~\ref{eq:residueobstruction} with
\[
 v_i=t_i,\quad u_i=(t_{i+1},\epsilon_{i+1}),\qquad
 P=X^p+aY^p-X .
\]
If \(k\) is spherically complete, choose the second coordinate
there, take \(B(e)=(e,0)\) and move the second term to
the right. For instance with \(k=k_0((u^{\mathbb Q}))\)
use \(y_i=u^{-\lambda_i}\) in
\(F((u^{\mathbb Q+\Lambda_0}))\), an immediate spherical
extension of \(H\) by the group and residue calculation.
Then \(X=\sum_{i\ge1}t_i u^{-1/p^i}\),
\(Y=\sum_{i\ge1}\epsilon_i u^{-1/p^i}\) give output
\(u^{-1}t_0\) without correction.

In both scalar examples the corrected element generates an
immediate extension of degree \(p\), by the translation
action of the nontrivial Galois group. The distance cut
in additive valuation notation is \(0^-\), unchanged by
multiplication by \(p\), since every difference has negative
valuation and they approach zero. These Artin--Schreier
defect extensions are therefore independent by
\cite[Proposition 4.2]{eqKcomp}.
\end{example}

\subsection{Enlarging the constants}

For a \(p\)-basis \(b\) of finite size \(d\), define
\(C_e\) by \(z=\sum_{0\le e<p} b^e C_e(z)^p\).
In a power series field one has the classical criterion of
Denef--Lipshitz, Sharif--Woodcock and Harase in terms of
all iterated sections, as recalled in
\cite[Theorem B and (1.1)--(1.2)]{eqChristol}. Here we
need to detect all words by iterating just one map on an
abstract field.

\begin{theorem}\ResultNode{Theorem}\label{eq:allconstants}
For \(F/k_0\) of \(p\)-rank \(d<\infty\) the following are
equivalent.
\begin{enumerate}
\item The transcendence degree is \(d\).
\item Every finite subset lies in a finitely generated
subfield over \(k_0\) over which \(F\) is separable.
\item The orbit condition holds on
\(F_K=\operatorname{Frac}(F\otimes_{k_0}K)\) over \(K\)
for every algebraically closed extension \(K/k_0\).
\item It holds there for \(K=\overline{k_0(Z_1,\ldots,Z_d)}\)
with the \(Z_i\) independent indeterminates.
\end{enumerate}
For uncountable \(k_0\) the orbit condition on \(F\) suffices.
\end{theorem}
\begin{proof}
The tensor product is a domain. Indeed specialize the finitely
many coefficients in any putative zero product in a basis of
\(F/k_0\), inverting one nonzero coefficient of each factor
before applying the Nullstellensatz \cite[Tag \stacks{00FV}]{Stacks}.
Independence of monomials on a transcendence basis thus
persists and so does algebraicity over it. A \(p\)-basis
\(b\) persists as well, by tensoring its box decomposition
and localizing over the fraction field of \(F^p\otimes K\),
since \(K\) is perfect and the resulting finite dimensional
domain is a field.

The \(b_i\) are algebraically independent by grouping a
shortest polynomial relation modulo \(p\). In (1) the
extension of \(k_0(b)\) is therefore separable algebraic
by independence of the box. This gives (2). Conversely
any independent list in (2) has size at most \(d\), since
the finite type field has \(p\)-rank equal to its transcendence
degree by cancellation of the finite algebraic degree under
Frobenius, and its box stays independent. The same
equivalence holds over \(K\), giving (3) under (1) by
Theorems~\ref{eq:d03-add} and \ref{eq:cartier}. Clearly
(3) gives (4).

If (1) fails choose \(v\) transcendental over \(k_0(b)\).
All words in the \(C_e\) on \(v\) span an infinite dimensional
space \(W\) over \(k_0\). Otherwise \(L=k_0(b,W)\) is
finitely generated with \(L=L^p(b)\) by stability, though
it contains \(b,v\). Over \(K\) iterate \(C=\sum Z^e C_e\).
Then
\[
        C^i(v)=\sum_{e_1,\ldots,e_i}
           Z^{e_i+e_{i-1}/p+\cdots+e_1/p^{i-1}}
                C_{e_i}\cdots C_{e_1}(v).
\]
For fixed \(i\) the multipliers are independent over \(k_0\),
since raising to \(p^{i-1}\) gives distinct base-\(p\)
monomials. Finitely many iterates involve only finitely
many coordinates in a \(k_0\)-basis of \(F\). If they span
the orbit, independence forces every word to use only those
same coordinates, impossible. For uncountable constants,
choose \(Z_i\in k_0\) independent over the countable field
generated over the prime field by all coordinates of all
words. The same argument applies. In either case even
\(\sum b^e X_e^p-\sum Z^e X_e\) detects failure by
Lemma~\ref{eq:residueobstruction}.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{eq:rootcoordinate}
For finite \(p\)-rank, the orbit condition over \(F\) can
be tested by \(C_0\) alone on its separable closure \(S\),
with the same \(p\)-basis.
\end{lemma}
\begin{proof}
The box remains a basis in every finite separable extension
by cancellation of its degree, so \(C_0\) there gives a
Cartier operator over \(F\). Conversely any Cartier operator
on \(F^m\) is \(z\mapsto C_0(Az)\) for a matrix \(A\),
since \(C_e(z)=C_0(b^{-e}z)\) and outside coefficients
move in as \(p\)-th powers. Extend to \(S\) and prove
the assertion by induction on \(m\) for any matrix there.
A basis change by \(B\) replaces \(A\) by
\((B^{[p]})^{-1}AB\). Begin with a kernel vector in the
singular case, and otherwise a nonzero solution of
\(y^{[p]}=Ay\) by Lang's fixed basis theorem
\cite[Expos\'e XXII, 1.0.6 and Proposition 1.1]{eqLang}
for the spanning map \(A^{-1}y^{[p]}\). The last \(m-1\)
coordinates evolve independently. By induction their
contribution to the first lies in a finite dimensional
\(k_0\)-space. The first coordinate evolves by adding
that contribution to zero or to \(C_0\) of its previous
value. Take the span of the \(C_0\)-orbits of a basis of
the contribution space and of the initial first coordinate.
Perfection makes this space stable, proving the assertion.
\end{proof}

We need one denominator bound. The method is that of Derksen
\cite[\S5, Lemma 5.1 and Proposition 5.2]{eqDerksen}.
Compare the contraction for Cartier modules in
\cite[Proposition 9.2.2]{eqBlickle}. We allow mixed
powers over arbitrary perfect constants.

\begin{lemma}\ResultNode{Lemma}\label{eq:degree}
Let \(D/k_0\) be finitely generated. For an injective
\(U=\sum a_l X_l^{q_l}:D^n\to D\) as above, there is a
finitely generated \(k_0\)-algebra \(B\subset D\) containing
any prescribed finite list, with generator degree satisfying
\[
 U(x)\in B\quad\Longrightarrow\quad
          x_l\in B,\qquad q_l\deg x_l\le\deg U(x)+C.
\]
Degree is minimum total degree in the chosen generators,
with zero assigned degree zero.
\end{lemma}
\begin{proof}
Take bases \(e_{lj}\) over \(D^{Q/q_l}\) and extend
the \(a_le_{lj}^{q_l}\) to a basis over \(D^Q\), possible
by injectivity. Denote its coefficient roots by \(R_b\).
Choose algebra generators \(t\) of a domain with fraction
field \(D\) containing the list and the \(e_{lj}\).
Adjoin \(h^{-1}\) for a common denominator \(h\) of all
\(R_b(t^\alpha)\) in the \(Q\)-box. All box monomials
in the enlarged list still have roots in the resulting
algebra, by writing \(h^{-i}=h^{Q-i}h^{-Q}\) and grouping
exponents modulo \(Q\). The same grouping in a minimal
expression gives \(\deg R_b(z)\le\deg z/Q+O(1)\).
Now
\(x_l=\sum_j e_{lj}R_{a_le_{lj}^{q_l}}(U(x))^{Q/q_l}\).
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{eq:countable}
Over countable \(k_0\), for \(0<d<t\le\aleph_0\),
\(d\) finite, there exists a countable separably closed
\(F\) of \(p\)-rank \(d\) and transcendence degree \(t\)
satisfying the orbit condition.
\end{proposition}
\begin{proof}
In an algebraic closure of \(k_0(b,v)\), with \(d\)
variables \(b\) and \(t-d\) further variables \(v\), enumerate
all elements with infinite repetition. Start at \(k_0(b)\),
building finitely generated fields \(L\) keeping \(b\)
\(p\)-independent. At each visit adjoin the next unused
variable of \(v\) if any, then the listed element if it is
separable algebraic over the current field. These operations
preserve independence.

If the element is now present, iterate the partial \(C_0\)
on it, defined on \(L^p(b)\) with values in \(L\).
Every defined step persists in later fields by independence.
If the orbit stays there, complete \(b\) to a \(p\)-basis
of \(L\). The full constant coordinate agrees on this orbit
and Lemma~\ref{eq:degree} for the full box, prescribing
the initial element, bounds all degrees by iteration of
\(n\mapsto n/p+O(1)\). This gives finite span. If instead
the first undefined step occurs at \(g\notin L^p(b)\),
adjoin \((g/b_1)^{1/p}\). Independence persists since
\(g/b_1\) has degree \(p\) over both \(L^p\) and \(L^p(b)\),
and now \(C_0(g)=0\).

Finish each visit by completing \(b\) to a \(p\)-basis
\((b,w)\) of the current field and adjoining \(w^{1/p}\).
The old field is generated by \(b\) over the new powers
and independence persists. Thus in the union \(b\) is a
\(p\)-basis. Every separable equation over the union is
already defined at some stage, so repetition ensures
separable closedness. Every orbit has been settled as well,
and Lemma~\ref{eq:rootcoordinate} concludes. For \(d=0\)
the same conclusion is impossible by Example~\ref{eq:rescounter}.
\end{proof}
\section{Strict approximation and Frobenius bases}
\label{eq:arity}

At the last step of exact descent, the test in
Theorem~\ref{eq:strictsystem} concerns a quotient which can be
larger than the quotient of the residue fields. Even on residues
there is an obstruction beyond regularity of the field extension.
We determine the test with a fixed bound on the number of inputs
and construct regular extensions with each possible first failure.

Let \(M/K\) be any ultrametric extension of characteristic \(p>0\)
with residue extension \(L/k\). Write \(\delta(x)=\inf_{c\in K}|x-c|\).
For an additive system \(P\) over \(K^\circ\) as in
Theorem~\ref{eq:strictsystem}, let its principal part be
\(B Y^{[q]}\), with \(Y^{[q]}=(Y_i^{q_i})_i\) and \(q_i=p^{d_i}\).
The \emph{strict test} is the implication
\[
 \delta(y_i)\le1,\quad \delta(P_j(y))<1\ \text{for all }i,j
       \quad\Longrightarrow\quad\delta(y_i)<1\ \text{for all }i,
\]
for each system satisfying \(\|BY^{[q]}\|=\max_i |Y_i|^{q_i}\)
over \(M\). This last identity is equivalent to anisotropy of
\(\bar B Y^{[q]}\) over \(L\). Lift a nonzero zero for necessity.
For sufficiency, among indices attaining the nonzero maximum
choose \(j\) with largest \(q_j\). Divide by \(Y_j^{q_j}\)
and reduce, retaining \(Y_i/Y_j^{q_j/q_i}\) at the ties and
using zero for every other input.

\begin{theorem}[Tests with at most \(n\) inputs]\ResultNode{Tests with at most n inputs}\label{eq:strictmodule}
Let \(\Phi\) act by Frobenius and \(k\) by integral lifts on
\[
        Q=\{x\in M:\delta(x)\le1\}/\{x\in M:\delta(x)<1\}.
\]
For \(n\ge1\) the strict test with at most \(n\) inputs holds
if and only if every submodule of \(Q\) generated by at most
\(n\) elements is free over the skew ring
\(k[\Phi]\), \(\Phi c=c^p\Phi\), acting on the left.
Equivalently one may test just single equations, or require
the principal identity just over \(K\), or both.
When \(k\) is perfect the one-input test suffices for all \(n\).
\end{theorem}
\begin{proof}
The action follows from \(\delta(bx)=|b|\delta(x)\) for
\(b\in K\) and \(\delta(x^p)\le\delta(x)^p\). Thus an integral
additive equation acts on \(Q\) by its reduced skew row.
For the unrestricted module theory see Kuhlmann
\cite[(3), Remark 24]{eqAdd}.

Assume the single-equation test with the identity over \(M\).
Any anisotropic scalar principal form over \(k\) in at most \(n\)
inputs stays anisotropic over \(L\). Otherwise take a zero in
\(L\) of minimal nonempty support and divide by the power at
a largest exponent on that support as above. The remaining
form on the support is anisotropic over \(L\), by minimality.
Its value on the normalized tuple lies in \(k\). Lifting its
coefficients and the tuple integrally gives a test putting
the whole normalized tuple in \(k\), a contradiction.

Choose a shortest generating tuple of the given submodule.
Suppose it satisfies a nonzero skew relation. Reduce this row
by invertible column operations until its active variables
have anisotropic principal part. Indeed for a principal zero
over \(k\), normalize as above to make its \(j\)-th entry one,
and add to each other input \(Y_i\) on the support the normalized
entry times \(Y_j^{q_j/q_i}\). Only the degree in \(Y_j\) changes,
and it drops, counting an absent variable as degree zero.
The inverse changes the tuple without changing its span.
The resulting active row lifts to a test by the preceding
paragraph. Every active entry of the new tuple therefore vanishes
in \(Q\), contradicting shortest length. Over perfect \(k\)
an anisotropic scalar row has only one active input, so in
this proof only that test is needed.

Conversely express the classes of the inputs in a free basis
of their span. On any nonzero column of coordinates \(R_i\in
k[\Phi]\) the coefficient in the output at
\(h=\max_{R_i\ne0}(d_i+\deg R_i)\) is
\(\bar B b^{[q]}\), with \(b_i\) the leading coefficient
at a maximizing index and zero elsewhere. It is nonzero by
the principal identity even over \(K\). Hence zero output in
\(Q\) forces every column zero.
\end{proof}

For integral inputs the quotient is simply \(L/k\), and the
test is exactly that for \(L/k\) with trivial norms. In fact
every residual system can be lifted without changing the
indicated powers and the principal identity is detected on
residues. In this test, restricting to single equations
\(\sum b_iY_i^p\) with the principal identity over \(M\)
is equivalent to separability of \(L/k\). By
\cite[Tag \stacks{030W}]{Stacks} separability means that
\(k^p\)-independent lists in \(k\) remain independent over
\(L^p\), since the kernel of the tensor map to the compositum
with \(k^{1/p}\) is nil. In a shortest failing list the last
member is a combination of the others over \(L^p\). The
\(p\)-th roots of those coefficients give the forbidden test.
Conversely under separability a ground value in the
\(L^p\)-span of an independent list belongs to its \(k^p\)-span,
so uniqueness gives the test.

\subsection{The obstruction over imperfect constants}

Kuhlmann's Theorems 10 and 11 in \cite[p.~13]{eqAdd} treat
function fields of one variable over perfect constants.
The following answers his Open Problems 9 and 10
\cite[pp.~30--31]{eqAdd}.

\begin{theorem}[Frobenius-closed bases]\ResultNode{Frobenius-closed bases}\label{eq:freebasis}
For a finitely generated field extension \(L/k\) with \(k\)
relatively algebraically closed, each of the following is
equivalent to \(L=k\) or \(k\) perfect.
\begin{enumerate}
\item \(L\) has a \(k\)-basis closed under Frobenius.
\item The additive quotient \(L/k\) is free over \(k[\Phi]\).
\end{enumerate}
In the affirmative case there is a basis consisting of \(1\)
and disjoint forward Frobenius chains. In fact both assertions
fail over imperfect \(k\) for \emph{every} extension of positive
transcendence degree.
\end{theorem}
\begin{proof}
For perfect \(k\) take a normal proper model with function field
\(L\) by normalizing a projective closure, finite by
\cite[Tag \stacks{0335}]{Stacks}. Filter \(V=L/k\) by the
largest pole order at any prime divisor, taken to be zero in
the absence of poles. Each function has only finitely many
poles, and height zero gives just \(k\) by normality,
properness and the assumption on constants
\cite[Tags \stacks{031T}, \stacks{0BUG}]{Stacks}. The resulting
subspaces \(V_m\) satisfy
\[
     V_0=0,\qquad \Phi^{-1} V_m=V_{\lfloor m/p\rfloor}.
\]
In \(V/\Phi V\) extend a basis through the successive images
of \(V_m\), lifting each vector at its first step. Perfectness
makes \(\Phi V\) a subspace. For the span \(U\) of the lifts,
\[
          V_m=(U\cap V_m)\oplus\Phi V_{\lfloor m/p\rfloor}.
\]
Thus iterates of the lifts span by induction on \(m\), and
are independent by reducing a relation modulo \(\Phi V\),
extracting one Frobenius and repeating. Choosing representatives
in \(L\) and adjoining \(1\) gives the basis. This also covers
the zero quotient directly.

For \(a\in k\setminus k^p\), \(t\in L\) transcendental, set
\[
 y_i=\frac{t^i}{1-a t^p}\quad(0\le i<p),\qquad
 \sum_{i=0}^{p-1}a^i y_i^p=y_0.
\]
This geometric sum uses the form of Oesterl\'e in
\cite[Proposition 9.4]{eqRig} after
\(\lambda=a^{-1}, X_{p-1-i}=a y_i\).
Compare Rosengarten's parametrization in the proof of
\cite[Lemma 8.1]{eqRig} with \(\beta=0,\gamma=1,T=-1/t\).
Only the identity is needed, with arbitrary imperfection degree.
The top form is anisotropic over \(k\), since
\([k^p(a):k^p]=p\). In a free quotient a nonzero column of
the \(y_i\) would give a nonzero coefficient one degree beyond
its last occupied degree, a contradiction.

In a Frobenius-closed basis the expansion of \(y_0\) would
use a nonperiodic member, since periodic members are algebraic.
On its orbit take the last member occurring in the expansions
of all \(y_i\) together. This exists even on a doubly infinite
chain. At the successor the left side has a nonzero coefficient
by anisotropy and injectivity of Frobenius, the right side zero.
\end{proof}

\begin{corollary}[How many residues to test]\ResultNode{How many residues to test}\label{eq:strictcut}
The strict test on integral inputs in at most \(p\) variables
is equivalent to that in any number, and to
\[
 L=k\quad\text{or}\quad
      k\text{ perfect and relatively algebraically closed in }L .
\]
This remains true without restricting the inputs if every
distance one to \(K\) is attained, in particular for discrete
ground value group or spherically complete ground field.
\end{corollary}
\begin{proof}
Any new algebraic residue satisfies a monic additive equation
by linear dependence of its Frobenius powers. Otherwise a
transcendental residue over imperfect \(k\) gives the preceding
\(p\)-input equation. Its top stays anisotropic, since
\(a^{1/p}\notin L\). Conversely over perfect \(k\) use
Theorem~\ref{eq:strictmodule} for the trivial norms. A single
input giving ground output must be algebraic.
When distance one is attained translate the inputs by ground
elements into the valuation ring. A strictly decreasing
sequence of errors tending to one would have successive
differences of approximants of these same norms, impossible
for discrete ground group. Under spherical completeness
intersect the ground balls about the approximants with radii
their errors.
\end{proof}

\subsection{Fewer than \(p\) variables}

For a rational function field the dimension bound of Rosengarten
\cite[Lemma 2.7.2 and Example 2.7.4, pp.~27--28]{eqTorsor}
already excludes a first failure below \(p\). A nonconstant
rational tuple with constant output would give, by sums of
differences of its values, a nontrivial unirational subgroup of
the additive kernel. Indeed the closures of these images of
successive products are nested and geometrically integral.
Equality of dimensions at one step gives stability under
addition of all differences, hence a subgroup by density and
symmetry. Anisotropy makes it wound by comparing highest terms
on a polynomial curve. Its dimension is at most the number of
variables minus one, whereas the cited bound is \(p-1\).
To obtain all intermediate first failures we need control at
inseparable divisors. One estimate handles both poles and the
leading form at infinity.

\begin{lemma}[Loss per missing rank]\ResultNode{Loss per missing rank}\label{eq:orders}
Let \(F/k\) carry an integer order \(\nu\), infinite precisely
at zero, invariant under \(k^\times\), satisfying the
ultrametric inequality and \(\nu(x^p)=p\nu(x)\). Take the
minimum on vectors. Suppose that for each coordinate derivation
\(D\) of a \(p\)-basis of \(k\), rows \(b\) over \(k\) of length
at most \(m\), and matching columns \(w\) over \(F\),
\[
       \nu((Db)w^{[p]})\ \ge\ \nu(bw^{[p]})-1 .             \tag{*}
\]
For \(B\) over \(k\) with \(m\) columns, \(B Y^{[q]}\)
anisotropic over \(k\), and \(u\ne0\) in \(F^m\),
\[
 \nu(Bu^{[q]})\ \le\ \min_i q_i\nu(u_i)
             +(m-\operatorname{rank} B)\max_i q_i/p .
\]
If \(m<p\), every additive system over \(k\) with this
principal part and ground output on \(u\) has
\(\nu(u_i)\ge0\) for all \(i\).
\end{lemma}
\begin{proof}
Induct lexicographically on \(\sum q_i\) and the rank deficiency.
Invertible row operations preserve order. Full rank gives
equality. With a linear column reduce it to the first unit
vector. If that input alone realizes the minimum the first
row gives equality with the minimum. Otherwise delete the row
and column. Anisotropy persists since the discarded variable
can cancel the first row, and the deficiency is unchanged.

Now all powers are multiples of \(p\). In reduced row echelon
form, if all entries are in \(k^p\), take roots of the matrix,
divide the powers by \(p\) and apply induction. Otherwise some
row has nonzero derivative, by the \(p\)-basis criterion
\cite[Tag \stacks{07P2}]{Stacks}. This derivative vanishes in
every pivot column. Adjoin it, gaining one rank at a cost of
at most one in order by (*) with \(w_i=u_i^{q_i/p}\).
The saving in the inductive bound is \(\max q_i/p\ge1\).

If some inputs have negative order, restrict to these columns
and put \(H=\max(-q_i\nu(u_i))>0\). On them \(q_i\le H\).
Their principal contribution has order at most
\(-H+(m-1)H/p\le-2H/p\), whereas all other terms have order
at least \(-H/p\), impossible.
\end{proof}

For \(F=k(T)\) take any finite prime \(s\) or infinity,
extending \(D\) by \(DT=0\). Condition (*) follows since
differentiation loses at most one in the local parameter.
In particular, for \(m<p,\ q_i\le p^h,\ h\ge1\), integral
polynomials \(g_i\in k[T]\) satisfy
\[
  s^{(p-1)p^{h-1}}\mid B g^{[q]}
               \quad\Longrightarrow\quad s\mid g_i\ \ (1\le i\le m)
\]
at every finite prime. A unit input would bound the order by
\((p-2)p^{h-1}\). Ground output in the lemma excludes all
poles and hence forces constant inputs. Over imperfect \(k\)
the first failure for \(k(T)/k\) is therefore exactly \(p\),
by the tuple in Theorem~\ref{eq:freebasis}.

For the trivial order on \(F\), a sufficient condition for
(*) is that the kernel of
\[
       \Omega_{k/\mathbb F_p}\otimes_k F\longrightarrow
                      \Omega_{F/\mathbb F_p}
\]
meet the extension of every subspace of dimension \(<m\)
in zero. Indeed a nonzero row \(b\) with \(bw^{[p]}=0\)
gives a vector in that kernel,
\[
       \sum w_i^p\,db_i=b_j\sum w_i^p\,d(b_i/b_j)
                          \quad (b_j\ne0),
\]
lying in the extension of a space of dimension at most \(m-1\).
Its vanishing gives (*). The lemma then shows that all such
principal parts stay anisotropic over \(F\).

\begin{theorem}[First failure at a prescribed number]\ResultNode{First failure at a prescribed number}\label{eq:prescribed}
For each \(2\le n\le p\) the strict test can first fail at
\(n\) inputs on a regular extension of transcendence degree
\(n-1\) of a rational field of the same transcendence degree
over \(\mathbb F_p\). The extension can have degree \(p\)
over the field of a separating transcendence basis. This holds
both for trivial norms on \(L/k\) and for \(L((t))/k((t))\),
with single equations or systems.
\end{theorem}
\begin{proof}
Take \(k=\mathbb F_p(a_2,\dots,a_n)\) rational and let \(L\)
be the fraction field of
\[
 R=k[x_1,\ldots,x_n],\qquad x_1^p-x_1+\sum_{i=2}^n a_i x_i^p=0
\]
with just this relation. Over \(\bar k\) replace \(x_n\) by
\(z=x_1+\sum a_i^{1/p}x_i\). This eliminates \(x_1=z^p\),
giving geometric integrality and hence no new algebraic constants.
Over \(S=k[x_2,\dots,x_n]\) the algebra is finite \'etale
free on \(1,x_1,\dots,x_1^{p-1}\). The coefficient derivatives
\(D_j=\partial/\partial a_j\) extend fixing \(S\)'s variables
and sending \(x_1\) to \(x_j^p\).
Differentiating any zero of the principal form thus forces
all inputs but the first to vanish, hence all. The defining
relation gives the required failure.

Take \(m<n\) inputs with anisotropic principal part over \(k\)
and ground output. At each prime polynomial \(h\) of \(S\)
use the minimum order of the coefficients on the displayed
basis over \(\operatorname{Frac}(S)\). Reduction of the
localized algebra modulo \(h\) is reduced by \'etaleness, so
Frobenius multiplies order by \(p\). Each \(D_j\) preserves
the localized algebra, hence loses at most one in order on
its fraction field by differentiating \(h^e\) times an integral
element. Lemma~\ref{eq:orders} puts all inputs in \(R\).

The graded algebra for total degree is
\(k[Z_1,\ldots,Z_n]/(Z_1^p+\sum a_i Z_i^p)\) since the
relation generates a principal ideal. This is a domain since
\(\sum a_i Z_i^p\) has nonzero \(a_n\)-derivative in the
rational field on \(Z_2,\ldots,Z_n\).
Write \(F\) for its fraction field and \(z_i\) for the classes.
The differential kernel above is the line on
\((z_2^p,\ldots,z_n^p)\), by solving for \(a_n\) and using
the remaining independent generators. This line lies in no
proper extended \(k\)-subspace by independence of
\(z_2,\ldots,z_n\). The principal system remains anisotropic
over \(F\). Thus a positive maximum of \(q_i\deg y_i\)
is impossible, since in this degree the ground output would
give a zero on the tied leading forms.

For Laurent series, subtraction of the negative part and
reduction identify \(Q\) with \(L/k\). Apply
Theorem~\ref{eq:strictmodule}, or lift the failing equation on
constants. The same transfer holds for every residue example
here, including \(k(T)\).
\end{proof}

Already \(v^p-v=a u^p\) for any \(a\notin k^p\) gives the
two-input phenomenon over arbitrary imperfect \(k\).
The same elimination over \(\bar k\) and separability of
\(k(u,v)/k(u)\) give regularity, so the one-input test holds
while \(a\) remains a nonpower.

\begin{example}[An inseparable version]\ResultNode{An inseparable version}\label{eq:inseparablearity}
With \(k=\mathbb F_p(a_1,\ldots,a_n)\) rational choose two
independent generic points \(U,V\) on the hyperplane
\(\sum a_i^{1/p}X_i=-1\) over \(k^{1/p}\). Put \(L=k(U)\)
and \(F=k(U,V)\). In the basis \(da_i\) the differential
kernels over these two fields are respectively
\[
              L U^{[p]},\qquad F U^{[p]}+F V^{[p]} .
\]
Indeed solve for the first one or two \(a_i\) respectively,
using the generically invertible minor. The remaining
generators are independent by transcendence degree.
The affine hyperplane \(a\cdot Z=-1\) spans \(k^n\), so its
two generic points \(U^{[p]},V^{[p]}\) stay independent modulo
any extended \(k\)-space of dimension at most \(n-2\).
The first kernel has no nonzero ground vector. In particular
\(L\cap k^{1/p}=k\) by differentiating \(p\)-th powers.
This excludes all new algebraic constants by the rational
overfield over \(k^{1/p}\).

The equation \(a\cdot U^{[p]}=-1\) violates the test, since at
a principal zero the vector of powers lies in \(LU^{[p]}\)
by differentiation and is perpendicular to \(a\), hence zero.
In fewer than \(n\) inputs anisotropic principal parts remain
anisotropic over \(F\) by the differential criterion. Given
a tuple \(y(U)\) with ground output, substitute
\(U+T(V-U)\) into its rational expressions over \(k^{1/p}\).
This preserves the relation and the output, with denominators
nonzero at both endpoints by genericity. The rational pole
bound over \(F\) forces \(y(U)=y(V)\). The rational fields
on the independent lists intersect only in \(k^{1/p}\), so
the tuple is over \(k\). Thus this extension too first fails
at \(n\) inputs.
\end{example}

\subsection{When the residue orbit prevents descent}

Corollary~\ref{eq:strictcut} makes the residue orbit condition
of Theorem~\ref{eq:exact} automatic for imperfect ground
residues or algebraic residue extensions. Here is the first
possible obstruction.

\begin{example}[A wound line of degree \(p\)]\ResultNode{A wound line of degree p}\label{eq:orbittest}
There are complete perfect \(M/K\) with full value groups,
residue transcendence degree one and strict approximation for
all finite systems, yet no exact descent for a frame of size two
with wound reduction.
\end{example}
\begin{proof}
Take \(K=\widehat{\operatorname{Frac}(k[\mathbb R])}\) as in
Theorem~\ref{eq:exponents} with \(k\) algebraically closed.
With \(a=X^1\) the Hahn sum
\[
 \beta=\sum_{i\ge1} X^{1/p^i},\qquad \beta^p-\beta=a
\]
has distance one to \(K\), unattained since every element of
\(K\) has finite positive support. Write \(c_n\) for its first
\(n\) terms and \(R_n=|\beta-c_n|\downarrow1\).
Then \(E=K(\beta)\) is immediate, of degree \(p\) by the
translation group. Give \(t\) the unit Gauss norm over \(E\)
and put
\[
 F=\widehat{\bigcup_{j\ge0} E(t^{1/p^j})},\quad
 \sigma(\beta)=\beta+1,\quad \sigma(t^{1/p^j})=t^{1/p^j}-1,\quad
 M=F^{\langle\sigma\rangle}.
\]
This is an isometry over \(K\), by completeness on the finite
extension and Gauss translation in both directions. Perfection
of \(K\) follows by taking roots on finite sums then limits,
and passes to \(E,F,M\), the last by uniqueness. Both \(K,M\)
are complete with full value groups. With \(\tau=\bar t\)
and \(x=\beta+t\in M\),
\[
                  x^p-x-a=t^p-t,\qquad
               |x-c|=|\beta-c|>1\quad(c\in K).
\]
The residue field of \(M\) contains \(\tau^p-\tau\) and lies
in \(k(\tau)^{1/p^\infty}\).

By Theorem~\ref{eq:strictmodule} test one input \(y\in M\)
with \(\delta(y)\le1\) and \(\delta(P(y))<1\).
There is \(b\in E\) with \(|y-b|\le1\). Indeed approximate
\(y\) within one strictly by a fraction \(f/g\) in one of the
roots of \(t\). At any index of maximum coefficient of \(g\)
take \(b=f_i/g_i\). Then
\(|b-c|\le\|f-cg\|/\|g\|=|f/g-c|\) for every \(c\in K\).
Now \(P(y-b)\) is integral with residue in \(k\), by
additivity and \(\widetilde E=k\). Its reduced polynomial has
nonzero top coefficient, so \(\overline{y-b}\in k\).
Adjust \(b\) to give strict error. Thus
\(r=|(\sigma-1)b|<1\).

Write \(b=\sum_{j<p} b_j(\beta-c_n)^j\) over \(K\).
The \(i\)-th difference of the \(j\)-th power is zero for
\(j<i\), equals \(i!\) for \(j=i\), and otherwise has degree
at most \(j-i\) with integral coefficients. Since
\(|(\sigma-1)^i b|\le r\) for \(i\ge1\), descending induction
gives \(|b_i|\le rR_n^{p-1-i}\) for \(1\le i<p\). Hence
\(|b-b_0|\le rR_n^{p-1}<1\) for large \(n\), as required.

Take \(A\) unitriangular with lower entry \(x\), and \(I\)
spanned by the multiples of \(X_1-1\) of degree at most \(p\)
and \(X_2^p-X_2+a\). Modulo the multiples, inverse substitution
gives \(X_2^p-X_2-(t^p-t)\). Evaluating at \(X_1=1\)
commutes with reduction here since the leading coefficient
detects the scalar and the kernel is generated by the indicated
multiples. Thus the residual line after evaluation is monic
with parameter \(\tau^p-\tau\). A stabilizing polynomial curve
of lower entries satisfies \(h^p-h=0\) and is constant.
For a residue entry \(h\in\widetilde M\) the changed parameter
is \((\tau-h)^p-(\tau-h)\). Descent would put \(\tau-h\)
in \(k\), impossible since \(\sigma\) fixes \(k,h\) but moves
\(\tau\). Both transition norms to the matrices with entries
\(c_n\) tend to one, and none with entry over \(K\) attains one.
\end{proof}
\clearpage
\section{Adjoining the parameter of a terminal pair}\label{eq:wild}

Over a valuation ring two modifications of the field argument
in \cite[\S\S2--5]{LU} are needed. In varying one multiplicative
coordinate we must move a second branch to preserve the product.
In mixed characteristic we must also choose the centre at which
a power is taken. We give a common proof in both characteristics,
retaining the hypotheses of \S\ref{eq:constant}.

\subsection{Changing the chart}

Call a monomial adapted if it satisfies the bounded and small
conditions of the uniformization assertion. In a final chart
let \(M\) be the group of monomials. The elements with monomial
denominators over a ring \(A\) are precisely \((M\cap A)^{-1}A\).
Every monomial in this localization is invertible there, since
its numerator also belongs to \(M\). Thus denominator assertions
compose whenever intermediate monomials remain monomials. This
includes passage to a centre inside the chart, because denominators
in it of norm one are units of the final chart.

\begin{lemma}[Branch coordinates]\ResultNode{Branch coordinates}\label{eq:branches}
Put \(z=(x,y,W)\), with \(\nu_i=x_i\) on the \(x\) indices
and \(\nu_i=1\) otherwise. Every chart on \(l\) has normal
ring \(R\), the centre of
\[
            B[\theta],\quad B=O[x_0,z],\qquad
          G(\theta)=0,\qquad |G'(\theta)|=1 ,
\]
with \(G\in B[Z]\) monic and minimal over \(k(z)\).
The basis \(z\) separates. The derivations
\(d_i z_j=\nu_i\delta_{ij}\) preserve \(R\).

One can enlarge the ring to adapt any finite list of monomials,
putting all branch norms arbitrarily close to one from below.
Old monomials, derivations and denominator assertions persist.
In proving uniformization it therefore suffices to work over one
model, retaining its denominators and asking only for monomiality
of arbitrary finite lists.
\end{lemma}
\begin{proof}
Use Proposition~\ref{eq:d01-transfer} and the local structure
of \'etale maps \cite[Tag \stacks{00UE}]{Stacks}. Normality
of \(B\) puts the minimal monic factor over \(B\), with
unit derivative by the product rule. Implicit differentiation
preserves \(R\), using \(d_i x_0=-x_0\) for a multiplicative
index and zero otherwise.

Scale \(x'_i=x_i/\lambda_i\) for \(0\le i\le r\), with
small ground factors making their norms just below one,
possible by density of \(|k^\times|\). Their product \(\pi'\)
is still a small ground element. Adjoining these small entries
and taking the centre preserves the residue field and gives
the required maximal ideal by reduction. For a monomial of
norm one the exponent on \(x\) vanishes by independence. For
one of norm below one write
\[
     a x^I u=a\lambda^I(\pi')^{-b}u
                    (x'_0)^b\prod_{i>0}(x'_i)^{I_i+b},
\]
taking \(b\ge0\) to clear negative exponents. The ground
factor tends in norm to \(|a x^I u|\) and hence is small
for all demands simultaneously. The new entries have ground
denominators. To change models include generators of the
desired model, and numerators and denominators there of all
generators of the original model, among the requested
monomials. Scale and compose denominators.
\end{proof}

\begin{lemma}[The extra unit]\ResultNode{The extra unit}\label{eq:wildtorus}
Let \(u\) be small and transcendental over \(l\), leaving the
ranks \(r,s\) unchanged. There is a unimodular Laurent change
up to ground factors
\[
           (x,u)\longleftrightarrow (x',\zeta),\qquad
      \zeta=a x^I u^e,\qquad |\zeta|=1,
\]
where \(e\) is the order of \(\log|u|\) modulo
\(\Gamma_k+\sum_i\mathbb Z\log|x_i|\).
With \(x'_0\) chosen by the product rule, the centre of
\(R[x'_0,x',\zeta]\) is a chart preserving the old monomials
and with monomial denominators over \(A[u]\) if \(R\)
had them over \(A\). Any finite list of small ground Laurent
monomials in \(x,u\), including all old branches and \(u\),
can be put in \(\chi O[x'_0,x',\zeta^{\pm1}]\) for one
nonzero \(\chi\in\mathfrak n\).
\end{lemma}
\begin{proof}
The value map from \(\mathbb Z^{r+1}\) modulo \(\Gamma_k\)
has torsion free image of rank \(r\). Extend the primitive
generator of its kernel to a lattice basis. Scale as in
Lemma~\ref{eq:branches}, choosing \(\pi'\) so \(|x'_0|\)
also approaches one. Remove powers of \(\zeta\) before
clearing negative exponents. The finitely many resulting
small ground coefficients have a common small divisor.

The new unit residue is algebraic over the old centre
residue field since the latter has transcendence degree \(s\).
Lift its minimal polynomial to \(H\in R[Z]\). The new maximal
ideal is \((\mathfrak n,x'_0,x',y,H(\zeta))\), by reduction
followed by localization, since all old branches already lie
in the ground ideal. The residue field is obtained by adjoining
\(\bar\zeta\). Lift a new separating basis over the perfect
\(\tilde k\) to allow even inseparability over the old field.
The extra small coordinate is \(H(\zeta)\). Both assertions
about monomials and denominators follow by Laurent inversion.
\end{proof}

\subsection{Returning through a simple root}

\begin{lemma}[The centre after Newton approximation]\ResultNode{The centre after Newton approximation}\label{eq:rootcentre}
Let \(A\subset K^\circ\) contain \(O\) and have fraction
field \(K\). Suppose \(G\in A[Z]\) is monic minimal for
\(\theta\), \(|G'(\theta)|=1\) and
\(|\theta-\theta_0|<1\) for \(\theta_0\in A\).
A chart \(R'\) on \(K(\theta)\) with monomial denominators
over \(A[\theta]\) and \(G(\theta_0)\in\mathfrak nR'\)
contracts to a chart \(R\) on \(K\) with monomial denominators
over \(A\). The product and residue field are unchanged.
Each upper monomial equals a lower one times an upper unit.
Small ground multiples contract to small ground multiples.
Conversely adjoining such a root to a chart and taking the
centre preserves its coordinates, with denominators extended
by the same root. This ascent only requires a monic equation
over the chart with unit derivative and a given residue lift.
\end{lemma}
\begin{proof}
In ascent the monic minimal factor has coefficients in the
chart by normality. Thus localization after adjoining the
root is faithfully flat, since it is flat and local. The
divided difference is a unit, so the maximal ideal extends
and residues agree. The coordinates suffice and denominators
compose.

For descent put \(\delta=G(\theta_0)\). If it vanishes,
\(\theta=\theta_0\). Otherwise for any monomial \(b\) of
\(R'\) and fixed \(m\) we have
\(\delta^n/b\in\delta^m R'\) for large \(n\). Indeed each
inverse branch is the product of the other branches divided
by \(\pi\), and powers of a fixed small ground divisor of
\(\delta\) absorb all ground denominators. Newton approximants
\(\theta_i\in K\) from \(\theta_0\) satisfy
\(\theta-\theta_i\in\delta^{2^i}R'\) by Taylor expansion
and have denominators of norm one over the initial data.

Write generators of an affine model for \(R'\), including
all its coordinates, as \(g_j=P_j(\theta)/Q_j(\theta)\)
over \(A\) with monomial denominators. Put
\[
  n=2^i,\qquad b_j=Q_j(\theta_i),\qquad
        g'_j=P_j(\theta_i)/b_j,\qquad h_j=\delta^n/b_j .
\]
Choose one \(i\) so large that \(b_j/Q_j(\theta)\)
is within \(\delta^2R'\) of one and
\(h_j,g'_j-g_j\in\delta^2R'\), also after division of
each branch error by that branch. Take the centre \(R\)
generated by \(g'_j,h_j\) over the finite type subalgebra
of \(A\) containing all polynomial data, \(\theta_0\)
and a finite list generating \(K\) as a field. The centre
of \(R[\theta]\) is \(R'\). Indeed the same Newton
congruence holds there and gives
\[
                 g_j=(g'_j+h_j u)/(1+h_j v)
\]
with \(u,v\) in that centre. Conversely all its generators
lie in \(R'\). Minimality gives faithful flatness as above,
so \(K\cap R'=R\) by contraction of principal ideals and
\(A\subset R\).

Use the approximants to \(x_i\) for \(i>0\), to \(y,W\),
and recover the zeroth branch by the product rule. It belongs
to \(R\) by contraction, as all branches differ from the
old ones by units upstairs. The required maximal ideal
therefore extends to the upper one and contracts back.
Residue and product are as claimed. Comparing the branch
ratios proves the monomial assertion, including contraction
on \(K\). Dividing by a small ground factor proves the
analogous contraction. Now \(b_j\) is a lower monomial,
and clearing the norm-one Newton denominators gives
monomial denominators for \(g'_j,h_j\) over \(A\).
\end{proof}

\begin{proposition}[An isolated root]\ResultNode{An isolated root}\label{eq:isolated}
Let \(B\) be a normal bounded \(O\)-algebra of fraction
field \(K\). Suppose \(f\in B[Z]\), \(f(a)=0\), \(\tau\in B\)
and \(R'\) is a chart with monomial denominators over
\(B[a]\), in which \(f'(a)\) is monomial and
\[
          e_i=(\tau-a)^{i-1}f^{[i]}(a)/f'(a)\in\mathfrak nR'
                                                 \quad(i\ge2).
\]
Here superscripts in brackets are Hasse derivatives.
Then the conclusions of Lemma~\ref{eq:rootcentre} on
contraction hold with denominators over \(B\). In particular
any monomial divisor of an element of \(K\) in \(R'\) can
be replaced downstairs by one of the same norm.
\end{proposition}
\begin{proof}
Denominators force the upper field to be \(K(a)\). For
\(a\ne\tau\), put \(F=f(\tau), F_1=f'(\tau)\),
\(E=1+\sum e_i, E_1=1+\sum i e_i\). Thus
\(F=(\tau-a)f'(a)E\) and \(F_1=f'(a)E_1\) is monomial.
The element \(Z=F/(F_1(a-\tau))=-E/E_1\) solves
\[
   X^d+X^{d-1}+\sum_{i=2}^d
      \frac{f^{[i]}(\tau)F^{i-1}}{F_1^i}X^{d-i}=0,
                              \qquad d=\deg f .
\]
Each displayed fraction equals
\(E^{i-1} E_1^{-i}\sum_{j\ge i}\binom ji e_j\).
The monic minimal factor and complement have coefficients
in \(B[1/F_1]\cap R'\) by normality on both sides. The
complement is a unit at \(-1\) by simplicity in reduction,
so the minimal factor there belongs to \(\mathfrak nR'\).
Enlarge \(B\) by the minimal coefficients. Since
\(a=\tau+F/(F_1 Z)\) gives the new denominators,
Lemma~\ref{eq:rootcentre} applies. Powers of the contracted
monomial \(F_1\) clear the enlarged ring into \(B\).
For a divisor replace the upper monomial by its lower
associate before contraction.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{eq:hensel}
Finitely generated fields with the same henselization
admit uniformization together.
\end{corollary}
\begin{proof}
Pass to their compositum. For a finite extension inside
\(K^h\) choose a bounded primitive generator \(a\), then
\(\tau\in K\) close enough to make all ratios \(e_i\) of
the preceding proof small for its minimal equation. That
proof gives a primitive \(Z\) with monic bounded minimal
equation \(G\), unit derivative and \(|Z+1|<1\).
Work over a model containing the coefficients. In descent
request \(G(-1)\) adapted and use Lemma~\ref{eq:rootcentre}.
For ascent it suffices to make finitely many polynomial
values \(P(Z)\ne0\) over the model monomial. Take Newton
approximations \(Z_i\) with
\(|G(Z_i)|<|P(Z)|\), adapt \(P(Z_i)\) and the small
ratios \(G(Z_i)/P(Z_i)\), omitting zeros. After adjoining
\(Z\), its difference from \(Z_i\) is a unit multiple
of \(G(Z_i)\), so \(P(Z)/P(Z_i)\) is a unit.
Lemma~\ref{eq:branches} finishes both directions.
\end{proof}

\subsection{Which roots are counted}

Fix the lower transcendence degree. Assume uniformization
there, simultaneously for all fields \(l\) of that degree.
Use a transcendental \(U\) over \(l\) leaving both ranks
unchanged. Write
\[
 \delta=\inf_{a\in l}|U-a|,\qquad
 B_l(U)=\{z:|U-z|<|U-a|\text{ for every }a\in l\}.
\]
We consider \(|U|<1\) and \(|U|=\delta=1\). For a finite
list \(\mathcal P\) of nonzero polynomials in \(l[X]\)
count the roots of its product with multiplicity, setting
\[
        d=\#\{\tau\in B_l(U)\},\qquad
        E=\sum_{\text{all roots }\tau}[l^h(\tau):l^h].
\]
An unattained infimum allows equality with \(\delta\) in
the first count.

Given a model \(A\) of \(l\) and finite \(\Psi\subset l^\times\),
seek a chart over \(A[U]\) with monomial denominators,
adapting \(\Psi\) and making all \(P(U)\) monomial.
For small \(U\) require also a monomial divisor of \(U\)
of norm \(|U|\). We call these the basic requirements.
In addition, for one given polynomial \(h\in l[X]\) with
bounded coefficients and \(|h(U)|<1\), require
\(h(U)\in\mathfrak nR\).

Here are two bookkeeping observations. In the small case
the last condition follows on requesting the coefficients
of \(h\) adapted and adapting the divisor of \(U\), since
\(h(0)\) is small. If \(a\in l\) with
\(|U-a|<|U|\le1\), a solution of the basic requirements
on \(U-a\) and the translated polynomials suffices for
the original basic requirements. Request \(a\) and its
denominator over \(A\) adapted. This restores denominators
over \(A[U]\). Adapt the quotient of the new small divisor
by \(a\) to make \(U/a\) integral. We retain also the
divisor of \(U-a\).

\begin{lemma}[A separated power]\ResultNode{A separated power}\label{eq:wildorbit}
Fix \(|p|<\vartheta<1\), using \(|p|=0\) in equal
characteristic. Suppose some algebraic point over \(l\) is
strictly closer than \(\delta\) to \(U\). Then there exist
\(q=p^j\), \(c_0\in l\) and \(a_0\) separable over \(l\)
such that
\[
   |(U-c_0)^q-a_0|<\delta^q,\qquad
             |p||U-c_0|^q<\vartheta\delta^q\quad(j>0).
\]
Take \(c_0=0\) when \(j=0\) or \(\delta=|U|\), otherwise
\(|U-c_0|<|U|\). The power is minimal among all such
approximations over \(l_1=l(a_0)\), allowing arbitrary
centres there. The other conjugates of \(a_0\) over \(l\)
are at distance at least \(\delta^q\) from it. Further
\(a_0\in l^h(\tau)\) for every algebraic \(\tau\) strictly
closer than \(\delta\) to \(U\). If \(j>0\) each such
\(\tau\) has degree at least \(q\) over \(l_1\).
\end{lemma}
\begin{proof}
If all conjugates of \(t\) over a field of distance
\(\delta\) from \(U\) are within \(b<\delta\) of \(U\),
write the degree with multiplicities as \(Qm\),
\(Q\) a \(p\)-power, \(p\nmid m\).
Choose a centre \(c\) with \(R=|U-c|\) near enough to
\(\delta\) that \(bR^{Q-1}<\delta^Q\) and
\(|p|R^Q<\vartheta\delta^Q\). The elementary symmetric
function of order \(Q\) on the translated conjugates differs
from \(\binom{Qm}Q(U-c)^Q\) by at most \(bR^{Q-1}\).
The binomial coefficient reduces to \(m\), so division
gives the required approximation for this power.

Take one such close \(t\), and over \(l^h\) a finite Galois
closure of a separable power \(t^r\), using \(r=1\) in
characteristic zero and a \(p\)-power otherwise. The
automorphisms with \(|\sigma t-t|<\delta\) form a subgroup
by isometry. Over its fixed field \(D\) all conjugates are
close. If the distance to \(D\) drops below \(\delta\)
use a linear approximation. Otherwise apply the preceding
argument. Choose the least possible power over \(D\).
For \(q>1\) change the centre \(b'\) to a specified \(c_0\)
in \(l\) with distance sufficiently near \(\delta\), adding
\((b'-c_0)^q\) to the approximant. This works since
\[
        |(x+y)^q-x^q-y^q|\le |p|\max(|x|,|y|)^q .
\]
Approximate the monic minimal polynomial of the new
approximant over \(l^h\) by one of the same degree over
\(l\). Simple-root lifting in \(D\) followed by Krasner's
lemma gives a root \(a_0\in D\) as close as desired
generating the same extension of \(l^h\). The polynomial
is still minimal over \(l^h\), hence over \(l\).

The binomial bound gives the equivalence
\[
        |v-U|<\delta\quad\Longleftrightarrow\quad
                         |(v-c_0)^q-a_0|<\delta^q .
\]
For the reverse implication, at \(|v-U|\ge\delta\)
the mixed terms have norm strictly below \(|v-U|^q\).
Thus any conjugation moving \(a_0\) by less than
\(\delta^q\) takes \(t\) to a close point, hence fixes
\(a_0\). Separation follows, and the same equivalence and
Krasner give the inclusion for every \(\tau\). Finally
minimality persists over \(l_1^h\) by density. When
\(q>1\) this field has distance \(\delta\) and all its
conjugates of \(\tau\) are close by the equivalence.
The symmetric function calculation proves the degree bound.
\end{proof}

It will suffice over \(l_1\) to achieve the basic requirements
and the auxiliary condition with an additional monomial divisor
of \(g=(U-c_0)^q-a_0\) of norm below \(\delta^q\).
Indeed let \(f\) be the minimal equation of \(a_0\), scaled
to bounded coefficients. First take a chart \(S\) of \(l\)
over \(A\) adapting \(\Psi,c_0\) and these coefficients.
Use a model for \(S\) with \(a_0\) adjoined on the upper
side, requesting also the branches of \(S\) and all nonzero
\(f^{[i]}(a_0)\), \(i\ge1\), as adapted. For the divisor
\(\beta\) thus obtained, adapt
\(\beta^{i-1}f^{[i]}(a_0)/f'(a_0)\), \(i\ge2\).
Their norms are at most \((|\beta|/\delta^q)^{i-1}\)
by expansion in the other linear factors. Multiplying by
\((g/\beta)^{i-1}\) gives the hypotheses of
Proposition~\ref{eq:isolated} over \(R_S[U]\), a polynomial
ring over a normal domain. Its denominators over \(A[U]\)
persist since the old branches are monomial. This proves
descent of every required property.

In the unit case \(|U|=\delta=1\) the extra divisor also
gives the auxiliary condition upstairs. Divide \(h\) by
\(X^q-a_0\). Quotient and remainder have bounded coefficients.
The residue degree of \(U\) over \(\widetilde{l_1}\) is
\(q\), since any smaller residue power would give a smaller
admissible power at centre zero. Thus the remainder has small
coefficients, since its value is small. Request the coefficients
of both polynomials adapted and adapt the given divisor.

\begin{remark}[Descent of values]\ResultNode{Descent of values}\label{eq:wildvalues}
The same descent works for any bounded \(c_0\), integer
\(q\ge0\), and simple root \(a_0\) satisfying
\(|f^{[i]}(a_0)|b^{i-1}\le|f'(a_0)|\), \(i\ge2\),
with \(|g|<b\le1\) and supplied divisor of norm below \(b\).
Only these inequalities were needed, with \(b=\delta^q\).
For polynomials in the ambient field, given the full upper
assertion, the lower one holds precisely when all the values
\(P(U)\) belong to \(l(U)\). Indeed the values enter only
at contraction, and lower monomials necessarily belong to
this field.

Even one constant can fail. In odd characteristic take
\(k=\overline{\mathbb F_p(t)}\) with a prolongation of
the \(t\)-adic valuation, \(h\in\widehat k\) small and
transcendental over the countable \(k\), and \(a\) a unit
Gauss variable over \(\widehat k\). Put
\[
 l=k(a^2),\quad U=a+h,\quad f=Z^2-a^2,\quad
 a_0=a,\quad c_0=0,\quad q=b=1 .
\]
The ranks are \(0,1\) throughout, \(U\) is transcendental
over \(k(a)\) and \(\delta=1\) by residue degree two.
The Hasse bounds hold. For a unit Gauss variable \(v\)
the centre of \(O[v]\) is \(k(v)^\circ\) and every element
of \(k(v)^\times\) is a scalar times a unit, by scaling a
largest denominator coefficient. Thus \(l\) has uniformization.
Choose \(|h|<|\gamma|<1\) in the ground group. The centre
of \(O[a,h/\gamma]\) has residue \(\tilde k(\bar a)\)
and maximal ideal generated by \(\mathfrak n,h/\gamma\)
by reduction, giving the chart with one ordinary small
coordinate and arbitrary \(x_0=\pi\). It adapts every
element of \(k(a)^\times\). A denominator of \(a\) in
any model there is monomial, hence so are denominators
of the generators over that model with \(U\) adjoined.
The ground element \(\gamma\) divides \(U-a\). Any
auxiliary polynomial small at \(U\) is small at \(a\)
and the difference is divisible by \(\gamma\). This proves
the upper assertion for the constant \(a\), whereas
\(a\notin l(U)\) by relative algebraic closedness of \(l\)
in a rational function field.
\end{remark}

\subsection{When the nearest value is missing}

In the next two arguments rename \(l_1\) as \(l\) and
assume \(q>1\), so \(\delta\) is unchanged. Assume that
the desired assertion, including the auxiliary condition,
is available for families of count \(d'\) with \(pd'\le d\).
In the second argument only small variables are needed.

\begin{proposition}\ResultNode{Proposition}\label{eq:wildout}
If some \(|U-c|\) does not occur in \(l\), the basic
requirements can be met with the extra divisor.
\end{proposition}
\begin{proof}
Such a distance must be the minimum \(\delta\), since a
better approximation would realize it by subtraction.
Thus \(\delta<1\) and \(|U|<1\). Take \(c=0\) if
\(\delta=|U|\). Put \(u=U-c\) and
\(a=a_0-(c-c_0)^q\). Then
\(|u^q-a|<\delta^q=|a|\), and each term of the difference
between the two errors is smaller than \(\delta^q\) by
the binomial bound.

Use a chart \(S\) on \(l\) adapting \(\Psi\), the two centres
and their denominators, \(a\), and coefficients of the error
difference and all translated polynomials \(\varphi=P(X+c)\).
The order \(e\) in Lemma~\ref{eq:wildtorus} divides \(q\)
by monomiality of \(a\), and exceeds one by the missing
value. Here the exact order is taken modulo the coordinate
lattice, even if the order modulo the full value group is
smaller. For each \(\varphi\) divide by a term
\(M=\varphi_{i_0}u^{i_0}\) of largest norm. Apply that lemma
to all small term ratios and to the mixed error terms divided
by \(u^q\), removing unit factors. Thus for
\(D=O[x'_0,x',\zeta^{\pm1}]\) all small ratios lie in
\(\chi D\) times old units, all old branches and \(u\)
belong to \(\chi D\), and
\[
     \varphi_i u^i/M=v_i\zeta^{b_i},\quad i-i_0=e b_i
     \quad\text{on maximal terms},\qquad
     a/u^q=v\zeta^{-q/e},
\]
where \(v_i,v\in R_S^\times\).

Lift \(G\) of Lemma~\ref{eq:branches} to a polynomial
in independent branch variables and set them to zero
in this lift. The resulting \(G_0\) has a root \(\theta_0\)
within one strictly of \(\theta\), with unit derivative.
Let \(S_0\) be the centre of \(O[y,W,\theta_0]\)
and \(R_*\) that of \(D[S_0,\theta]\). For any
\(f\in R_S\) and any \(N\ge1\),
\[
 f=f_0+\chi P_0+\chi^N s_0,\quad
 f_0\in S_0,\quad P_0\in D[S_0],\quad s_0\in R_*.
\]
Indeed substitute \(X(x_i/\chi)\) for each branch in the
lift, solve recursively at \(\theta_0\) and truncate at
\(X=\chi\). The unit divided difference gives the stated
congruence for \(\theta\). In every chosen fraction for
\(f\) the denominator becomes a unit in constant degree,
so the same holds by formal division. This avoids imposing
the product equation on the independent variables.

Set \(l'=k(y,W,x',\theta_0)\).
Laurent inversion gives
\(l(u)(\theta_0)=l'(\zeta)(\theta)\).
Counting transcendence degrees shows that \(l'\) has the
old lower degree and \(\zeta\) is transcendental over it.
The ranks are unchanged by the independent \(x',\bar W\)
and the upper bounds in the common algebraic extension.
Expand the units above, choosing
\(|\chi|^N<|\varphi(u)/M|\). Clearing negative exponents
by \(\zeta^b\) gives
\[
      \zeta^b\varphi(u)/M=Q(\zeta)+\chi^N s,
       \quad Q\in S_0[x'_0,x'][Z],\quad s\in R_* .
\]
With \(P_1(X)=\varphi(uX)/M\), \(Q_1(X)=Q(\zeta X)\)
the surviving terms give
\[
    X^{i_0}\overline{Q_1}(X^e)
                =\bar\zeta^b X^{eb}\overline{P_1}(X)\ne0 .
\]
Multiplicity at one after reduction counts the roots strictly
within one of one, by reducing the normalized linear factors.
Since \(e\) is a positive power of \(p\), each root counted
for \(Q\) accounts for at least \(e\) roots in the old disc,
where the minimum is attained. Thus the new count satisfies
\(pd'\le d\).

Writing \(v=v_0+\chi s_1\), prescribe the auxiliary
polynomial \(Z^{q/e}-v_0\), small at \(\zeta\).
Use the assumed assertion over \(O[y,W,x'_0,x',\theta_0]\)
with the new branches adapted. If \(\zeta\) has distance
below one to \(l'\), translate it by an approximant there,
translating all polynomials and requesting the approximant
and denominator as before. This preserves the count and
auxiliary condition. The resulting chart contains
\(D[S_0]\) since \(\zeta\) is a unit. Adjoin \(\theta\)
over \(\theta_0\) by Lemma~\ref{eq:rootcentre}. It now
contains \(R_*\) and \(R_S\). Adapt \(\chi^N/Q(\zeta)\)
to make the omitted tails small relative to the leading
answers. This makes the original values monomial. Moreover
\[
     (u^q-a)/u^q=\zeta^{-q/e}(\zeta^{q/e}-v_0-\chi s_1)
                              \in\mathfrak n R .
\]
The mixed error terms divided by \(u^q\) already belong to
\(\chi R\), so a small ground multiple of \(u^q\) divides
the original error.

The upper denominators compose over \(R_S[u][\theta_0]\)
by the Laurent expressions and \(\theta\in R_S\).
Descend by Proposition~\ref{eq:isolated} for
\(G_0,\tau=\theta\), since \(\theta-\theta_0\in\chi R\)
and the derivative is a unit. Retain the divisor and return
from \(u\) to \(U\) by the translation observation.
\end{proof}

\subsection{When all distances occur in the lower field}

\begin{proposition}\ResultNode{Proposition}\label{eq:wildin}
If each \(|U-c|\), \(c\in l\), occurs in \(l\), the
basic requirements with the extra divisor follow using
only the assertion for small variables at \(pd'\le d\).
\end{proposition}
\begin{proof}
Set \(R_0=|U-c_0|\) and
\(E_0=\max(|(U-c_0)^q-a_0|,|p|R_0^q)<\delta^q\).
Choose \(c\) with \(R=|U-c|\le R_0\) close enough to
\(\delta\) to have
\[
    \max(E_0/R^q,\sqrt{|p|})<\sigma<(\delta/R)^{2q},
                      \qquad \sigma=|\epsilon|,\quad\epsilon\in k .
\]
Take zero if \(\delta=|U|\) and otherwise require \(R<|U|\).
Take \(b\in l\) with \(|b|=R\), and put
\[
 T=(U-c)/b,\qquad
 a=(a_0-(c-c_0)^q)/b^q+\epsilon,\qquad
 \kappa=(\delta/R)^q .
\]
Then \(|T|=1\) and \(|T^q-a|=\sigma\) by the strict
choice and the binomial estimate. Every point of degree
below \(q\) has distance at least \(\kappa^{1/q}\) from
\(T\), by Lemma~\ref{eq:wildorbit}. Hence
\(\operatorname{dist}(a,l^p)\ge\kappa\), where here
\(l^p\) denotes the set of powers. Indeed a closer power
\(g^p\) would give \(|T^{q/p}-g|^p<\kappa\) by the binomial
bound and then a root of \(X^{q/p}=g\) too close to \(T\).
Translate each given polynomial to \(P(bX+c)\) and scale by
a ground factor to have bounded coefficients. Retain the
letter \(P\).

\paragraph{The exchange.}
Expand each polynomial uniquely as
\(P=\sum_h P_h(X)(X^q-a)^h\), \(\deg P_h<q\).
Take a lower chart \(S\) adapting the nonzero coefficients
of these bounded polynomials, \(a,\Psi,b,c\), denominators
of \(b,c\), and the coefficients of the mixed terms in
the final translation below. In its coordinates
\[
                         \max_i |d_i a|\ge\kappa .
\]
In equal characteristic this is Proposition~\ref{eq:exactdiff},
as \(|z_i|\le|\nu_i|\). In mixed characteristic suppose
otherwise. Take \(\lambda\in O\) with norm between
\(\max(|p|,\max|d_i a|)\) and \(\kappa\). For each
multiplicative direction choose a ground \(b_i\) with
\(|b_i|\ge|x_i|\) so close that
\(|d_i a||b_i/x_i|\le|\lambda|\). Write
\[
 da=\sum_{i\text{ mult.}}(d_i a)(b_i/x_i)\,d(x_i/b_i)
          +\sum_{i\text{ ord.}}(d_i a)\,dz_i .
\]
The right side belongs to \(\lambda\Omega^1_{l^\circ/O}\),
and the equality holds there in the ambient integral module
by torsion freeness. Theorem~\ref{eq:d09-package} contradicts
the distance bound.

Take a direction with \(D=|d_i a|\ge\kappa\).
Use Lemma~\ref{eq:branches} to make \(|\nu_i|>\sigma/\kappa^2\).
In the resulting presentation write \(a=P'/Q'\), \(|Q'|=1\).
Vary \(z_i\) to \(z_i+\nu_i X\) and \(\theta\) to
\(\theta+Y\), changing \(x_0\) to \(x_0/(1+X)\) in the
multiplicative case. The equations \(G=0,P'-T^q Q'=0\)
have integral coefficients as series in \(X,Y\), errors
of norm at most \(\sigma\) and Jacobian determinant of
norm \(D\). Indeed elimination of the generator by its
unit derivative gives
\(Q'd_i a+(a-T^q)d_i Q'\). Subtraction of the inverse
initial matrix applied to the equations is contractive
on the ball of radius \(t=\sigma/D<D\) with constant
\(t/D\), by telescoping nonlinear terms. It gives a unique
solution even in the open ball of radius \(D\), by comparison
on any smaller closed ball containing two solutions.

Call the new entries \(w,\theta_0\), the new tuple
\(z^0\), and the updated branch \(x_0^0\). Clearing
denominators gives a nonsingular square system, so
\(l'=F(w,\theta_0)\) is finite separable over
\(F=k(T,z_{j\ne i})\). Choose \(\lambda\in O^\times\)
so \(a'=w+\lambda\theta_0\) separates the conjugate pairs
and preserves the maximum distance of every pair. Only
finitely many residues cause cancellation. The other
conjugates have distance at least \(b'=|\nu_i|D\)
by uniqueness. Clear its minimal equation to obtain
\(f\in O[T,z_{j\ne i}][Z]\). Put \(\nu=w\) in the
multiplicative case and \(\nu=1\) otherwise, and
\(U'=(z_i-w)/\nu\). Then
\[
              l(T)(a')=l'(U')(\theta).
\]
Hence \(l'\) has the old lower degree and \(U'\) is
transcendental over it. The ranks agree by preservation
of values of the multiplicative entries and residues of
the residue tuple.

\paragraph{The two counts.}
Use Taylor expansion \(\Theta\) on \(R_S\) at the new tuple
in the variable \(z_i=w+\nu X\). Solve for the generator
at \(\theta_0\) and expand inverse units, as in
Proposition~\ref{eq:wildout}. The coefficients are bounded,
and the truncation before degree \(N\) evaluated at \(U'\)
gives the original element modulo \((U')^N R_*\), with
\(R_*\) the centre of \(O[T,z^0,x_0^0,\theta_0,\theta,U']\).
In particular \(\theta-\theta_0\in U'R_*\).
For monomials all coefficients are bounded by the norm
of the monomial, by the factors \((1+X)^{\pm1}\).
We have \(\Theta_0 a=T^q\), and \(a_1=\Theta_1 a\)
equals \(\Theta_0(d_i a)\), within \(t\) of \(d_i a\).
Thus \(|a_1|=D\), and
\(a-T^q=a_1 U'+(U')^2 s\), \(s\in R_*\),
forces \(|U'|=t\).

For a given \(P\) let \(m\) be the last index maximizing
\(|P_h(T)|\sigma^h\). On \(T+X\) at radius \(\sigma^{1/q}\),
each nonzero \(P_h\) has last maximal index zero by root
separation, and the power factor has index \(q\) and norm
\(\sigma\) since \(|p|<\sigma\). Thus \(P\) has last
index \(qm\), counting its roots in this closed ball.
They give old roots strictly closer than \(\delta\).
On the Taylor line at radius \(t\), apply \(\Theta\)
to coefficients, evaluating at \(T\). The power factor
now has last index one and norm \(\sigma\).
By factoring \(P_h\),
\[
        |P_h(T)|\ge\kappa^{\deg P_h/q}\|P_h\|_1
                         \ge\kappa\|P_h\|_1 .
\]
Its Taylor value differs from this scalar by norm at most
\(t\|P_h\|_1\), strictly smaller. Thus the last index
on the new line is \(m\). Both counts follow since tied
summands have distinct last indices, and these indices add
on products.

Truncate before one common degree \(N>m\) for all \(P\),
with \(t^N<|P(T)|\) and \(N\ge2\), obtaining
\(Q_P\in l'[X]\) with
\[
         P(T)-Q_P(U')\in(U')^N R_*,\qquad
                                  |Q_P(U')|>t^N .
\]
The last index remains \(m\). Every counted root on the new
line has norm \(t\), hence \(pd'\le\sum_P qm\le d\).

\paragraph{Return.}
Apply the assumed assertion to the small variable \(U'\)
over the model \(O[T,z^0,x_0^0,\theta_0]\). Request the
updated branches, \(w,a_1\), nonzero \(f^{[j]}(a')\),
\(j\ge1\), and denominators over \(O[T,z_{j\ne i}]\)
in expressions of \(w,\theta_0\) in powers of \(a'\).
The chart provides a monomial divisor \(\beta'\) of \(U'\)
of norm \(t\). The old branches are monomial by
\(1+U'\) and its inverse. Adjoin \(\theta\) over
\(\theta_0\) by Lemma~\ref{eq:rootcentre}. This chart
contains \(R_*,R_S\). Adapt the small monomials
\[
    (\beta')^N/Q_P(U'),\qquad \beta'/a_1,\qquad
                (\beta')^{j-1} f^{[j]}(a')/f'(a') \quad(j\ge2),
\]
omitting zeros. The last are small by \(t<b'\) and
separation. Thus \(P(T)\) is monomial and \(a_1\beta'\)
divides \(T^q-a\). Since
\(z_i+\lambda\theta-a'\in U'R_*\), the last tests permit
descent by Proposition~\ref{eq:isolated} over \(R_S[T]\).
Indeed the requested denominators express \(w,\theta_0\)
over \(R_S[T,a']\), and only monomial denominators enter
\(x_0^0,U'\). The ascending generator is in \(R_S\).
We retain a divisor \(\beta\) of norm \(\sigma\).

Finally
\[
    g=b^q(T^q-a)+b^q\epsilon+
          \sum_{0<i<q}\binom qi(c-c_0)^{q-i}b^i T^i .
\]
Divide by \(b^q\beta\), of norm \(R^q\sigma<\delta^q\).
The second quotient is a unit monomial and the mixed
coefficients divided by \(b^q\beta\) are small monomials, which we
adapt. This gives the required divisibility. The selected
denominators for \(b,c\) return from \(T\) to \(U\).
For small \(U\) use divisor \(b\) when \(c=0\), and
otherwise \(c\) after adapting \(b/c\).
\end{proof}

\begin{proposition}[Exact radius of the first count]\ResultNode{Exact radius of the first count}\label{eq:wildcut}
For the two counts of Proposition~\ref{eq:wildin} allow
\(|T|,|a|\le1\), keep the separation
\(|T-\tau|^q\ge\kappa\) for all degrees below \(q=p^j>1\),
and impose only
\[
   0<\sigma=|T^q-a|<\kappa^2\le1,\qquad
              |p||T|^{q-q/p}\le\sigma^{1-1/p}.
\]
Both counts and the exchange from \(T\) through the divisor
of norm \(\sigma\) still hold under the other hypotheses
of that exchange, including
\(\operatorname{dist}(a,l^p)\ge\kappa\). The last inequality
in the display is necessary for the first count to hold
for every polynomial.
\end{proposition}
\begin{proof}
Separation from zero gives \(|T|^q=|a|\ge\kappa\).
Some root of \(X^q-a\) lies within \(\sigma^{1/q}\)
of \(T\) by the product formula. All do exactly when
their diameter is at most that radius. The diameter is
\(|T||p|^{1/(q-q/p)}\). Indeed it is zero in equal
characteristic. Otherwise all primitive \(p^i\)-th roots
of unity are equally distant from one by the geometric
sum for exponents prime to \(p\), since they reduce to one.
The product of those distances is \(|p|\) by the cyclotomic
polynomial at one, and the largest distance occurs for
\(i=j\). Thus the displayed inequality is exact by taking
\(P=X^q-a\), and under it the power factor has last index
\(q\) and norm \(\sigma\) as needed.

The derivative test also survives, since
\(|p||a|\le\sigma^{1-1/p}|a|^{1/p}<\kappa\).
Choose \(\lambda\in O\) with
\(|a|\le|\lambda|^p\), \(|p||\lambda|^p<\kappa\) by
density. Apply the same differential argument to
\(a/\lambda^p\) with bound \(\kappa/|\lambda|^p>|p|\)
and scale back. This gives \(D\ge\kappa\) and the rest
of the exchange is unchanged.

The uniform threshold \(|p|\le\sigma^{1-1/p}\) is already
sharp at a unit. Over \(k=\overline{\mathbb Q}\) with a
\(p\)-adic norm take a small transcendental \(h\) in the
completion as before and a unit Gauss variable \(z\)
over the completion. Use \(l=k(z)\), \(a=z\), \(\kappa=1\),
\(T^q=z+\epsilon(1+h)\) for any \(0<|\epsilon|=\sigma<1\)
in the ground group. The ranks are unchanged, \(T\) is
transcendental over \(l\), and the residue of \(T\)
has degree \(q\) by Eisenstein at \(\bar z\), giving the
required separation.
\end{proof}

\subsection{Termination}

\begin{theorem}[The terminal pair]\ResultNode{The terminal pair}\label{eq:wild-terminal}
Uniformization at every field of degree \(n-1\) implies
uniformization for every field of degree \(n\) admitting
a terminal pair. In fact, for fixed \(K\), one need only
assume uniformization for the lower fields of all terminal
pairs with henselization \(H=K^h\). This assertion allows
arbitrary ground value group and an incomplete algebraically
closed ambient field.
\end{theorem}
\begin{proof}
Prove the basic and auxiliary requirements simultaneously
by lexicographic induction on
\((2d+\mathbf 1_{|U|=1},E)\). At first entry zero choose,
for each root \(\tau\), a centre in \(l\) at least as close
to \(U\). Among these finitely many centres and zero take
the closest \(c\), preferring zero at equality. For
\(u=U-c\), each translated polynomial \(P(X+c)\) at \(u\)
has norm its Gauss norm at \(|u|\), by its linear factors.
Adapt the translated coefficients, \(\Psi,c\) and a
denominator for \(c\) in a lower chart. Apply
Lemma~\ref{eq:wildtorus} to the small ratios to a maximal
term after removal of units. Tied ratios are units by
the lattice kernel. Each sum divided by its chosen term
therefore belongs to the chart and has norm one. This
gives the basic requirements with divisor \(u\), returning
by translation if necessary. The auxiliary condition follows.

Otherwise there is an algebraic point at distance at most
\(\delta\), either a counted root or zero. Over the algebraic
closure of \(l\) every approximation improves strictly as
observed in \S\ref{eq:constant}. Thus \(\delta>0\) and
Lemma~\ref{eq:wildorbit} applies. Passing to \(l_1\)
can only decrease the disc. If \(q=1\), translate by
\(a_0\), obtaining a small variable. If the first induction
entry is unchanged there is a counted root even after the
extension. For every such root
\[
 |U-\tau|<|U-a_0|<\delta,\qquad
                  a_0\in l^h(\tau)\setminus l^h .
\]
The second exclusion follows by density. Thus its degree
over \(l_1^h\) drops strictly, and no degree increases.
Induction on the translated family gives a divisor of
\(U-a_0\) of norm below \(\delta\). Use the translation
and auxiliary observations and descend.

For \(q>1\) the distance stays \(\delta\). If \(d>0\)
then \(pd'\le d\) implies \(2d'+1<2d\).
If \(d=0\) then \(\delta=1\) and all distances occur in
the lower field, since a missing distance would be the
minimum. In this case the induction still covers small
variables with \(d'=0\). Propositions~\ref{eq:wildout}
and \ref{eq:wildin} therefore give the basic requirements
and extra divisor in every case. Add the auxiliary condition
and descend as after Lemma~\ref{eq:wildorbit}.

To see the asserted restriction on induction, start with
\(l(U)^h=H\) and keep just these pairs. The separated
\(a_0\) belongs to \(H\), since every \(H\)-conjugate
has the same distance to \((U-c_0)^q\), strictly below
the separation. Affine changes leave the rational field
unchanged. In Proposition~\ref{eq:wildout} the root
\(\theta_0\) is the simple lift near \(\theta\) over \(l\).
Conversely \(\theta\) is the simple lift near \(\theta_0\)
over \(l'(\zeta)\), giving \(l'(\zeta)^h=H\) by the field
identity there. In Proposition~\ref{eq:wildin} the trial
value \(z_i+\lambda\theta\) lies in \(H\), at distance
at most \(t<b'\) from \(a'\), so separation again puts
\(a'\) in \(H\). The reverse lift of \(\theta\) near
\(\theta_0\) gives \(l'(U')^h=H\). Thus all invocations
of lower uniformization stay in the stated class, with
ranks and degrees as checked in the exchanges. Compare
\cite[Remark 3.6 and Lemmas 5.9 and 5.22]{LU}.
Only density of the divisible nontrivial ground group,
finite lists and the infinite perfect residue field were
used here. The integral differential test in mixed
characteristic applies to each field individually. The
analytic solutions obtained in a completion are algebraic
by the nonsingular equations, hence already in the original
algebraically closed ambient field.

Finally scale the given terminal parameter to a small \(U\).
Use the assertion on numerator and denominator polynomials
over \(l\) of the prescribed elements of \(l(U)\).
Lemma~\ref{eq:branches} and Corollary~\ref{eq:hensel}
give the theorem.
\end{proof}

\begin{proposition}[Corank zero]\ResultNode{Corank zero}\label{eq:zero-valued}
In either characteristic every field with \(c=0\) admits
uniformization.
\end{proposition}
\begin{proof}
A maximal pair of independent lists \(x,W\) gives a
transcendence basis by the joint Gauss test. Thus
\(\Gamma_K/\Gamma_k\) is free of rank \(r\) by finite
index and divisibility, and \(\widetilde K\) is finite over
\(\tilde k(\bar W)\). Choose anew \(x\) representing an
integral basis and \(W\) lifting a separating basis. Lift a
primitive residue generator in \(K^h\) to \(b\) by a monic
lift of its separable equation, lifting coefficients over
\(\tilde k\) individually in rational expressions in \(W\).
Residue degree forces equality of degrees. Thus
\(F=k(x,W,b)\) has the same values and residues as \(K\).
The extension \(K^h/F^h\) is finite immediate, since
\(K F^h=K^h\) by henselianity of algebraic extensions.
It is trivial by \cite[Theorems 1.1 and 2.14 and
Corollary 2.15]{eqK}, applied to the extension \(F/k\)
without transcendence defect.

Scale \(x\) small and choose \(x_0\) small by the product
rule. The centre of \(O[x_0,x,W,b]\) gives a chart on \(F\)
since modulo \((\mathfrak n,x_0,x)\) it is precisely
\(\tilde k(\bar W)[\bar b]\) by the lifted equation after
inverting the coefficient denominators. Write numerators and
denominators in a prescribed list as sums of \(x\)-monomials
with polynomial coefficients in \(W,b\) of \(b\)-degree
below the residue degree, clearing denominators. Each nonzero
coefficient divided by a largest ground coefficient is a unit
by residue independence. Distinct exponents give distinct
norms. Adapt every term ratio to the largest term by
Lemma~\ref{eq:branches}. Each sum is now a monomial times
a unit. This suffices by the same lemma and
Corollary~\ref{eq:hensel}.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{eq:r8}
Uniformization holds in equal characteristic \(p\).
\end{corollary}
\begin{proof}
Induct on \(n\) for all fields simultaneously. At corank
zero use Proposition~\ref{eq:zero-valued}. Otherwise use
Proposition~\ref{eq:d06-thin} or Corollary~\ref{eq:d05-slice},
then Theorem~\ref{eq:wild-terminal}.
\end{proof}
\clearpage
\section{Returning a chart from the tilt}\label{eq:tilt}

We finish the valued argument in characteristic zero.
Write \(\Omega\) for the complete algebraically closed ambient
field and set \(\alpha=|p|\), \(\rho=\sqrt\alpha\).
The tilt of \(\Omega\) is perfect. The field we need inside
it must retain a full \(p\)-basis. We construct it by keeping
track of the accuracy of approximation at every level of a
root tower. We will use this construction twice, with two
different transcendence bases, as required for the return
in \cite[\S2.3 and Appendix A.1(iii)]{SS}.

\subsection{Logarithmic derivatives and one step up the tower}

On a broad field \(K/k\) of degree \(n\), for every \(E>1\)
there is a transcendence basis \(t\) with
\[
  E^{-1}\le|t_i|\le1,\qquad
  D_i t_j=\delta_{ij} t_j,\qquad |D_i g|\le E|g| .
\]
Indeed choose any basis of derivations and take the columns
of their values on \(g\in K^\times\) divided by \(g\).
The supremum of absolute determinants is finite and positive.
Choose columns within factor \(E\) of it. Differential
independence gives a transcendence basis and column replacement
gives the bounds by Cramer's rule. Ground rescaling leaves
the columns unchanged. Call such a basis \(E\)-good.

\begin{theorem}[The logarithmic Taylor estimate]\ResultNode{The logarithmic Taylor estimate}\label{eq:logTaylor}
For the formal Taylor map \(t_i\mapsto t_i(1+X_i)\)
over \(k\), let \(T_I\) extract the coefficient of \(X^I\).
Given the derivative bounds above, even without bounds on
\(|t_i|\), one has
\[
      \|T_I\|\le E^{|I|}\min(E,\alpha^{-1})^{v_p(I!)} .
\]
For each fixed \(I\) this is the supremum, allowing extra
coordinates with index zero. When \(E\in|k^\times|\) the
bound can be attained on a unit Gauss rational field with
all chosen coordinates units.
\end{theorem}
\begin{proof}
The map is unique by separability, lifting a simple primitive
equation degree by degree. The Euler identity
\((1+X_i)\partial_{X_i}T(g)=T(D_i g)\) follows by agreement
on the basis. Thus \(T_I=\prod_i\binom{D_i}{I_i}\), giving
the bound involving \(\alpha^{-1}\).

Put \(a(I)=|I|+v_p(I!)\). For the bound \(E^{a(I)}\)
induct on \(|I|\), the cases zero and one being clear.
When \(I=J+L\) is a nontrivial split with unit binomial
coefficient,
\[
 \binom IJ T_I=T_J\prod_i\binom{D_i-J_i}{L_i}.
\]
The second operator is conjugate to \(T_L\) by multiplication
by \(t^J\), preserving its norm. Now \(a\) adds on this
split. Such a split exists except for one coordinate of
order a \(p\)-power, by expanding the binomial in base
\(p\) after reduction. In that case every proper split
has \(a(J)+a(L)\le a(I)-1\). By the product rule
\(T_I\) on \(V=K^\circ\) modulo the ball of radius
\(E^{a(I)-1}\) is a derivation killing the coordinates
and their ground multiples in \(V\). Rescale them to
\(s_i\) of norms in \((R^{-1},1]\) for arbitrary \(R>1\).
Since \(dg=\sum (D_i g/s_i)ds_i\), any ground scalar of
norm at most \((ER)^{-1}\) kills \(\Omega^1_{V/O[s]}\)
by torsion freeness in Theorem~\ref{eq:d09-package}.
Thus \(|T_I g|\le R E^{a(I)}\) on \(V\). Let \(R\)
decrease to one and scale by constants for arbitrary inputs.

For sharpness take one order \(m>0\), using independent
unit Gauss variables. At \(E=1\) test \(x^m\) in its own
coordinate. Otherwise choose \(|c|=E^{-1}<1\).
When \(|c|\le\alpha\), use
\(t=x^{p^e}+(c/p)x^p\), \(e>1\) with \(\alpha^e<|c|\).
Then \(\partial=cD\) takes \(x\) to
\(t/(x^{p-1}+(p^e/c)x^{p^e-1})\), of norm one, and
has bound one by the Gauss formula. On reduction it sends
\(\bar x\) to \(\gamma\bar x\) with
\(\gamma=\bar t/\bar x^p\ne0\) killed by the derivation.
Hence \(\prod_{j<m}(\partial-cj)x\) reduces to
\(\gamma^m\bar x\), giving equality.

When \(\alpha<|c|<1\), let \(h\) be the digit sum of \(m\).
Use \(h\) variables with coordinates
\[
   t=x_1^p+cx_1,\qquad w_i=x_i^p+cx_i-b_i t
                                      \quad(2\le i\le h)
\]
for ground units \(b_i\), putting \(b_1=1\). These are
units and generate a field over which all variables are
algebraic. All logarithmic partials have bound \(E\)
by the denominators \(p x_i^{p-1}+c\) on the Gauss generators.
On the \(t\)-axis put \(Z_i=T(x_i)-x_i\). Then
\((x_i+Z_i)^p-x_i^p+c Z_i=b_i t X\).
The residue of \(c^{a(d)}[X^d]Z_i\) for \(d>0\) vanishes
except at \(d=p^j\), where it is
\(\epsilon_j(\bar b_i\bar t)^{p^j}\), with
\(\epsilon_0=1,\ \epsilon_{j+1}=-\epsilon_j^p\).
Indeed all mixed terms have a factor \(p\) and are strictly
smaller after division by the linear coefficient, by the
upper bound and \(\sum a(d_l)\le a(\sum d_l)\).
For a pure term use \(a(pd)-p a(d)=s_p(d)\), the digit
sum. Thus equality can propagate only from a power of \(p\),
giving the formula by induction.

In \(T_m(\prod x_i)\) a surviving normalized product needs
at least \(h\) such powers, hence all entries with no carry.
Up to a common nonzero factor the reduction is the sum of
the distinct monomials \(\prod \bar b_i^{p^{j_i}}\) for the
assignments of the digits of \(m\). They remain distinct on
setting \(b_1=1\), so choose the remaining residues to make
the sum nonzero. For a multi-index use disjoint sets of
variables and multiply the tests. Finally approximate any
\(E>1\) from below by ground norms.
\end{proof}

\begin{proposition}[The discrete case with lifted parameters]\ResultNode{The discrete case with lifted parameters}\label{eq:residualTaylor}
Suppose \(K\subset L\) are complete discretely valued fields
of mixed characteristic with equal value groups. For separable
residue extension \(\ell/\kappa\) with finite relative
\(p\)-basis, let \(u_i\) be any lifts of this basis. The
continuous \(K\)-derivations of \(L\) have a unique dual
basis \(\partial_i\) to \(du_i\). They commute and
\(\|\partial^I/I!\|=1\) for all \(I\).
\end{proposition}
\begin{proof}
This is the norm assertion of \cite[Definition 2.2.2 and
Remarks 2.2.3--2.2.4]{eqSwan} with the separability
qualification to Hypothesis 2.1.3(b) credited to L.~Xiao.
For the necessity, complete
\(\mathbb Q_p(y^p)\subset\mathbb Q_p(y)\) with \(y\) a
Gauss unit. The residues have relative \(p\)-basis \(\bar y\),
but \(dy=0\) over the lower field, so the dual operator of
Definition 2.1.4 does not exist.

For sufficiency present \(D=L^\circ\) as a polynomial
quotient over \(K^\circ\) on \(U_i,Y_\lambda\), with
\(U_i\mapsto u_i\), kernel \(J\) and common uniformizer
\(\pi\). Reduction preserves the kernel \(J/\pi J\) by
torsion freeness. Differentiating relations and dropping
the \(U\)-coordinates gives an isomorphism
\[
       J/(J^2+\pi J)\longrightarrow\bigoplus_\lambda
                                          \ell\,dY_\lambda
\]
since the residue extension is formally smooth and the
\(d\bar u_i\) are a basis of its differentials
\cite[Tags \stacks{0321}, \stacks{00TH}, \stacks{07P2}]{Stacks}.
Thus the residue map lifts uniquely to
\(D\to D[[X]]\) over \(K^\circ\) sending \(u_i\) to
\(u_i+X_i\). Indeed lift modulo successive powers of
\(\mathfrak a=(\pi,X)\). For arbitrary lifts of the \(Y\)
the errors on relations at step \(m\) factor through the
displayed source into \(\mathfrak a^m/\mathfrak a^{m+1}\).
Subtract their images on \(dY_\lambda\) via the isomorphism
and take the complete limit. Uniqueness gives identity at
zero and composition by addition. Hence the linear terms
commute and higher coefficients are \(\partial^I/I!\).
They preserve \(D\), giving the norm bound after inverting
\(\pi\), with equality on \(u^I\). A continuous derivation
killing all \(u_i\) is bounded on \(D\) by scaling and, if
nonzero, rescales to give a nonzero residue derivation
killing the basis, impossible.
\end{proof}

\begin{proposition}[Adjoining all coordinate roots]\ResultNode{Adjoining all coordinate roots}\label{eq:tiltstep}
Put \(B=n(p-1)\). Let \(t\) be \(E\)-good and
\(\alpha E^{B+2}<r_0<1\). For \(u_i^p=t_i\) the box
\(u^a\), \(0\le a_i<p\), is a basis of \(K(u)/K\).
For \(Z=\sum x_a u^a\), \(Y=\sum x_a^p t^a\),
\(M=\max |x_a^p t^a|\), one has
\[
 M\le E^B|Y|,\quad |Z^p-Y|\le\alpha M,\quad
 |Z|^p=|Y|,\quad
 |(D'_i Z)^p-D_iY|\le\alpha E M ,
\]
where \(D'_i\) are the new logarithmic partials. The tuple
\(u\) is \(E^{1/p}\)-good. Each element of \(K^\circ\)
and each \(p\)-th power of an integral element upstairs
is within \(r_0\) of an element of the other set.
\end{proposition}
\begin{proof}
Apply the interpolation operators
\[
 P_a=\prod_i\prod_{0\le b<p,\ b\ne a_i}
                         \frac{D_i-b}{a_i-b}.
\]
They sum to one and have norm at most \(E^B\). On
\(z=x_c^p t^c\), \(|(D_i-c_i)z|\le\alpha E|z|\).
Telescoping gives \(|P_a z-\delta_{ac}z|\le\alpha E^B|z|\).
For a maximizing index this proves the first bound.
Binomial expansion gives the next two, hence independence,
and the equations give spanning. The new partials restrict
to \(pD_i\) on \(K\). In \(D'_i Z\) the differentiated
coefficients contribute at most \(\alpha E M^{1/p}\).
Taking powers and using \(a_i^p\equiv a_i\bmod p\)
gives the last estimate, hence the new bound.

To approximate \(y\in K^\circ\), rescale to \(s_i\) as
above with \(\alpha E^{B+2}R^{B+1}<r_0\), using roots
of the same factors upstairs. By Theorem~\ref{eq:logTaylor}
the full falling product of length \(p\) has norm at most
\(\alpha E^{p+1}\). Thus
\(\|(D_i-a_i)P_a\|\le\alpha E^{B+2}\).
For \(v=P_a y/s^a\) we have \(|v|\le E^B R^B\) and
the coefficients of \(dv\) on \(ds_i\) are bounded by
\(C=\alpha E^{B+2}R^{B+1}\).
Choose ground scalars with
\[
 E^B R^B\le |c|<r_0/\alpha,\qquad
                 \max(\alpha,C/|c|)<|\lambda|<r_0/|c|.
\]
Apply Theorem~\ref{eq:d09-package} to \(v/c\) with
\(\lambda\), then multiply back by the ground power \(c\).
Thus each \(v\) is within \(r_0\) of a power. Sum over
the box and use the power error above, also for the converse.
\end{proof}

\subsection{An imperfect subfield of the tilt}

Write \(z_N=(z^{1/p^N})^\sharp\) for the coordinates on
\(\Omega^\flat\). We use the multiplicative description of
the tilt, the identification modulo \(p\) by sharp, and
algebraic closedness \cite[Lemma 3.4, Proposition 3.6 and
Theorem 3.7]{mxSch}, also for \(k^\flat=(\widehat k)^\flat\).
The completion of an algebraically closed field is algebraically
closed by approximation of monic equations and the product
of root distances. Each projection is onto by taking roots.
It follows that the grounds have the same values and residues.
For integral \(z,w\) and \(\alpha\le d<1\) we have
\[
 |z-w|\le d^{p^N}\quad\Longleftrightarrow\quad
 |z_N-w_N|\le d .                                           \tag{*}
\]
Indeed projection at \(N\) is additive modulo \(p\).
Put \(G=4p+2B+1\), take \(\rho E^G<1\), choose
\(t^\flat\) with sharp \(t\), and write
\(K_N=K(t_N)\), \(t_N=(t^\flat)_N\), \(E_N=E^{1/p^N}\).
Proposition~\ref{eq:tiltstep} applies repeatedly with
\(r_0=\rho\), giving \(E_N\)-good bases.

\begin{theorem}\ResultNode{Theorem}\label{eq:tilted}
There is a closed subfield \(L/k^\flat\) in \(\Omega^\flat\)
whose integral elements are exactly those integral \(z\)
with \(z_N\) within \(\rho\) of \(K_N\) at every level.
Conversely every integral element of \(K_N\) occurs within
\(\rho\) of such a projection. The tuple \(t^\flat\) is a
\(p\)-basis with logarithmic partials bounded by \(E\).
\end{theorem}
\begin{proof}
Consider tails \(a_N\in K_N\) with
\(\sup |a_N|^{p^N}<\infty\) and
\(\limsup |a_{N+1}^p-a_N|<1\). After dividing by compatible
roots in \(k\) of a large scalar the entries are integral,
and strictness of the upper limit is unchanged. For integral
entries the limits \(\lim_m a_{N+m}^{p^m}\) exist since
powering sends an error \(d<1\) to at most
\(\max(\alpha d,d^p)\). The resulting tilt element has
projections within uniformly strict error on the tail.
This characterizes it by (*), so termwise operations give
field operations, using additivity modulo \(p\) after scaling.
Indeed for a nonzero result the tail norms agree with the
projection norms since these tend to one, allowing inversion.
Take \(L\) to be the represented field. It contains \(k^\flat\)
by density on the ground.

For an integral represented element, start far enough up the
tail and replace each downward power by an element of the lower
field using Proposition~\ref{eq:tiltstep}. Errors decrease to
\(\rho\) or below after finitely many steps independent of
the starting level. Conversely approximations within \(\rho\)
at all levels form a representing sequence, by the same
estimate. This proves closedness by (*) and ground scaling.
Starting with a prescribed integral entry one can also lift
successively upwards within error \(\rho\) by the proposition.

Take representatives \(z'_N\) within \(\rho\) for integral
\(z\in L\). Write
\[
 z'_{N+1}=\sum b_{N,a}t_{N+1}^a,\qquad y_N=\sum b_{N,a}^p t_N^a .
\]
With \(D_N\) the column of logarithmic partials,
Proposition~\ref{eq:tiltstep} gives
\[
 |b_{N,a}|^p\le E_N^{2B},\quad |y_N-z_N'|\le\rho,\quad
 \|(D_{N+1}z'_{N+1})^p-D_Nz'_N\|\le\rho E_N .
\]
Thus termwise differentiation defines derivations on \(L\).
Changing representatives has uniformly strict effect since
\(E_N\to1\), and arbitrary representatives reduce to this case
by ground scaling. The derivations kill \(k^\flat\) and have
the asserted bound by eventual equality of norms on nonzero
tails.

Replace each \(b_{N+1,a}^p\) by \(c_a\in K_N\) with error
at most \(\alpha E_N^{3B}\), using the power estimate of
the proposition on \(b_{N+1,a}\). Then
\(\sum(b_{N,a}-c_a)t_{N+1}^a\) has norm at most
\(\max(\rho,\alpha E_N^{3B})\) by comparison with \(y_{N+1}\).
Passing to any coefficient costs a factor at most
\(E_N^{2B/p}\) by the box bound. Thus \(b_{N,a}\) represents
an element of \(L\) for each \(a\), and \(y_N\) supplies the
\(p\)-expansion of \(z\). Ground scaling gives spanning.
The projectors \(P_a\), now exact, give independence.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{eq:tiltmodel}
There is a dense broad function field \(L_f/k^\flat\) in
\(L\) with the same \(n,r,s\) as \(K/k\).
\end{proposition}
\begin{proof}
Let \(F=k(t)\), \(F^\flat=k^\flat(t^\flat)\), and
\(L_0\subset L\) the field constructed for \(F\).
First \(L_0=\overline{F^\flat}\). For this let \(P\)
be the completed perfect closure of \(F^\flat\), still
perfect by continuity of taking roots. The set
\[
 A=\left\{\sum_{i\ge0}p^i a_i^\sharp:a_i\in P^\circ\right\}
\]
is a ring by the Fontaine map on \(W(P^\circ)\) induced from
\(\Omega\), by \cite[Lemmas 3.2--3.3]{eqBMS}.
An element of norm at most \(\alpha\) can be divided by \(p\)
in \(A\) by dividing \(a_0\) by a compatible system above
\(p\) in the ground. Thus \(A\) is closed, since a series
with terms in \(p^jA\) lifts to a convergent Witt vector
series. For \(x,y\in A\), \(0<|x|\ge |y|\), first divide
both by powers of \(p\) until \(|x|>\alpha\). Then divide
both by the leading sharp of \(x\), possible termwise since
the leading coefficient of \(y\) and the sequence above
\(p\) have at most this norm. The new denominator is one
plus a small element, so \(y/x\in A\). Since \(A\) contains
\(O,t_N\), it contains \(k(t_N)^\circ\). Thus every
\(z\in L_0^\circ\) has \(z_N\) within \(\rho\) of some
\(a^\sharp\) from \(P^\circ\). Now (*) gives \(z\in P\)
by approximation by \(a^{p^N}\).

On \(L_0^{1/p}\) project to the constant digit by taking
the root of the constant projection on \(L_0\), with cost
\(E^{B/p}\). Iteration from \(L_0^{1/p^m}\) to \(L_0\)
costs at most \(E^{B/(p-1)}\) and carries
\((F^\flat)^{1/p^m}\) into \(F^\flat\) since the same
digits work there. Applying these projections to approximants
proves the claimed equality.

Now \([L:L_0]\le [K:F]=d\). Otherwise take \(d+1\)
independent integral elements \(z_i\). Their approximations
in \(K_N\) at level \(N\) satisfy a relation over \(k(t_N)\)
normalized to maximum coefficient norm one. Approximate the
coefficients by projections of integral \(b_i\in L_0\) using
Theorem~\ref{eq:tilted}. Thus
\(|\sum b_i z_i|\le\rho^{p^N}\) while \(\max|b_i|=1\),
contradicting equivalence of norms over a complete field.
The common \(p\)-basis gives \(L=L_0L^p\), hence separability
by iteration. Approximate a primitive equation over \(F^\flat\)
to get by Hensel and Krasner a nearby generator. Adjoin it to
\(F^\flat\) to obtain \(L_f\). The basis \(t^\flat\) is
algebraically independent by \(p\)-independence over a perfect
field. Its bounded partials restrict by implicit differentiation
and give broadness.

Values and residues of \(L\) are powers of those at high
levels in \(K_N\), hence add only torsion and algebraic elements
respectively. Conversely all residues and, after ground scaling
into \((\rho,1]\), all values of \(K\) occur by approximation
at zero. Passing to a dense subfield preserves both.
\end{proof}

\subsection{Degrees and joint normal closures}

The perfectoid equivalence applies at the top of these towers.
Two points require descent. The fields \(L\) and \(L_0\)
can be imperfect, and even when coordinates work for several
extensions individually there is no assumed estimate on
their compositum.

\begin{proposition}\ResultNode{Proposition}\label{eq:localdegree}
With the chosen tower over \(F=k(t)\) one has
\[
       [L:L_0]=[\widehat K:\widehat F]=[K^h:F^h].
\]
Sharp identifies the graded valued fields of \(L,K\)
and of \(L_0,F\). Thus value index, residue degree and
defect agree, including between nested members with
these same good coordinates.
\end{proposition}
\begin{proof}
For each graded piece scale its radius into \((\rho,1]\)
by ground elements with compatible roots. Sharp is additive
modulo \(p\) there and identifies strictly smaller errors
by (*). It is multiplicative and onto on the ambient
fields. Approximation at level zero in both directions
identifies the leading terms of the indicated subfields.

Put \(P_K=\widehat{\bigcup_N K_N}\) and
\(Q_K=\widehat{L^{\rm perf}}\), likewise for \(F,L_0\).
We have
\[
                   P_K=\widehat K P_F,\qquad
                   P_K^\flat=Q_K=LQ_F .
\]
The first equality holds by closedness of a finite extension.
Every coordinate of an integral \(z\in L\) belongs to
\(P_K\) by approximating at large levels and powering down.
Conversely each integral element of \(P_K\) is within
\(\rho\) of such a coordinate by Theorem~\ref{eq:tilted}.
Repeat on the difference divided by a ground scalar of
norm \(\rho\). This gives a \(p\)-th power approximation
modulo \(p\), since each coordinate and that scalar have
\(p\)-th roots in \(P_K\) and \(\rho^2=\alpha\). Thus the
complete nondiscrete \(P_K\) is perfectoid. Its tilt
contains \(Q_K\), and any integral sequence of the tilt
can be approximated at level \(N\) to within \(\rho\)
by a coordinate \(z_m\) as above with \(m\ge N\).
By (*) this approximates the sequence by \(z^{1/p^{m-N}}\)
within \(\rho^{p^N}\). Finally \(L=L_0L^{p^a}\) for all
\(a\) by separability, so \(Q_K=LQ_F\) by closedness.
These arguments apply also to \(F\).

The degree \([K^h:F^h]\) equals
\([\widehat K:\widehat F]\), since \(K^h=KF^h\) and
the coefficients of monic factors over \(\widehat F\)
are algebraic over \(F^h\), hence in \(F^h\) by Krasner.
At each finite level the digit estimates of
Proposition~\ref{eq:tiltstep} preserve independence of
the box on completing, and the span stays closed and
dense. Thus the degrees of adjoining \(t_N\) to both
completed fields are \(p^{Nn}\). The degree over
\(\widehat F\) survives extension to \(P_F\) as well.
Indeed the union of the \(\widehat F(t_N)\) is henselian
and relatively algebraically closed in its completion,
so any factor there already occurs at a finite stage.
Likewise \(L_0\) is relatively separably closed in
\(Q_F\) by applying Krasner to the henselian perfection.
Consequently \(L/L_0\) retains its degree over \(Q_F\).
Scholze's equivalence for finite extensions
\cite[Theorem 3.7]{mxSch} identifies the degrees over
\(P_F,Q_F\), as claimed. Take degree ratios and use the
graded identifications for the final assertions.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{eq:joint}
For finitely many extensions \(K/F\) with the same \(E\)-good
coordinates and root choices, the joint normal closures
\(N/\widehat F\) of the \(\widehat K\) and \(S/L_0\) of
the corresponding \(L\) have canonically isomorphic Galois
groups for this tower. The isomorphism identifies individual
stabilizers, hence intermediate fields and embeddings.
For two different embeddings of one member the distance
\[
          d(\sigma,\tau)=\sup_{x\ne0}
                       \frac{|\sigma x-\tau x|}{|x|}
\]
is the same on both sides and at least \(E^{-1}\).
\end{theorem}
\begin{proof}
Include all conjugates over \(\widehat F\), transporting
derivations isometrically. An embedding of \(\widehat K\)
extends uniquely to \(P_K\) fixing \(P_F\) by the degree
calculation. On tilting it preserves the integral test
at every level, so gives an embedding of \(L\).

Write \(d\) for the mixed characteristic distance, equivalently
the supremum of differences on \(K^\circ\) by ground scaling
and density. Modulo the ball of radius \(d^2\) the difference
is a derivation with module action by the first embedding,
since products of differences vanish. It kills \(t\) and
all its integral rescalings. The annihilator calculation
in Theorem~\ref{eq:logTaylor} gives \(d\le ERd^2\) for
every \(R>1\). Thus \(d>0\) implies \(d\ge E^{-1}>\rho\).
By (*) at zero and approximation of the two unit balls in
both directions within \(\rho\), the distances agree after
taking their maximum with \(\rho\), hence agree exactly.
The embeddings are distinct on \(L\) and exhaust the tilted
ones by Proposition~\ref{eq:localdegree}.

Now \(P=NP_F\) has tilt \(Q=SQ_F\) by the same finite
extension equivalence applied to composita, since all
conjugates have been included. We have \(S\cap Q_F=L_0\)
by relative separable closedness. For \(N\cap P_F\)
consider all rotations
\[
             t_{a,i}\longmapsto \xi_{i,a} t_{a,i},
    \qquad \xi_{i,0}=1,\quad \xi_{i,a+1}^p=\xi_{i,a}\in k .
\]
These act on \(P_F\) by the tower degrees. Their common
fixed field is \(\widehat F\). Indeed the projections to
individual terms with fractional exponents in
\(([0,1)\cap\mathbb Z[1/p])^n\) are compatible at all
levels and bounded in norm by
\(\prod_{a\ge1} E^{B/p^a}=E^n\) by the successive
box estimates. Thus they extend continuously. Every
nonconstant projection of an invariant vanishes by some
rotation, so the nonconstant terms of any finite-level
approximant all have norms at most \(E^n\) times its error.
Passing to the limit proves the claim.

It remains to lift each rotation to \(P\) fixing \(N\).
On each \(P_K\) separately the rotation exists fixing
\(\widehat K\). On \(Q_K\) it preserves \(L\) by the
level test and sends \(T_i=t^\flat_i\) to
\(\xi_i T_i\) with \(\xi_i=(\xi_{i,a})_a\in k^\flat\).
Its restriction \(\gamma_K\) to \(L\) satisfies
\[
                 |\gamma_K z-z|\le\rho |z|
\]
by approximation at zero from \(K\), (*) and ground scaling.
In particular \(|\xi_i-1|\le\rho\).

On \(S\) use the single formal substitution
\(T_i\mapsto T_i(1+X_i)\). Here \(T\) remains a \(p\)-basis
by finite separability. Modulo \((X_i^q)_i\), \(q=p^a\),
use the \(q\)-box and keep \(q\)-th powers fixed. This
defines compatible homomorphisms restricting to those on
every \(L\). For \(z=\sum_b h_b^q T^b\) there one has
\[
                   |h_b^q T^b|\le E^{n(q-1)}|z|
\]
by iteration of the digit projectors at costs
\(E^B,E^{pB},\ldots,E^{p^{a-1}B}\). Taking the least
\(q>\max I_i\) bounds each nonconstant coefficient at
\(I\) by \(E^{np|I|}|z|\). Thus substitution at
\(X=\xi-1\) converges since \(\rho E^{np}<1\).
The \(q\)-box truncation there differs from \(\gamma_K z\)
by at most \(\rho^q E^{n(q-1)}|z|\) by comparing
\(h_b,\gamma_K h_b\) before powering. Thus the evaluation
agrees with every \(\gamma_K\).

Every element of \(S\) is a finite sum of products from
the individual fields since their generated ring is a
finite domain over \(L_0\). Consequently the same evaluation
converges throughout \(S\), respecting all relations and
giving an automorphism with inverse from the inverse
rotation. It is isometric by uniqueness over \(L_0\)
and extends to \(Q=\widehat{S^{\rm perf}}\). It fixes
\(k^\flat\) pointwise. Apply the equivalence over the
perfectoid base \(\widehat k\) of Scholze and Weinstein
\cite[Theorem 6.2.7]{mxSW}. This choice of base permits
the rotation on \(Q_F\). By functoriality the resulting
action on \(P\) restricts to the original rotation on each
\(P_K\), hence fixes \(N\). This proves \(N\cap P_F=\widehat F\).

Finally restriction and tilting give
\[
 \operatorname{Gal}(N/\widehat F)
 \simeq\operatorname{Gal}(P/P_F)
 \simeq\operatorname{Gal}(Q/Q_F)
 \simeq\operatorname{Gal}(S/L_0).
\]
The two restrictions are onto by the intersections just
proved. Fixing \(\widehat K\) amounts to fixing \(P_K\),
hence \(Q_K\), hence \(L\), proving compatibility.
\end{proof}

\begin{remark}[Perfection in a tower of fields of norms]\ResultNode{Perfection in a tower of fields of norms}\label{eq:apf}
The distinction between a separable extension and its completed
perfection affects the older comparison for local fields with
perfect residue field. In Wintenberger's notation
\cite[\S\S3.2, 3.4 and Remark 4.3.6]{eqWint}, let
\(L\subset M\) be infinite strictly APF extensions of \(K\)
and set
\[
             X=X_K(L),\qquad T=X_{L/K}(M).
\]
The field \(T\) itself is never perfect, since it is separable
over the characteristic \(p\) discrete valuation field \(X\)
and so lacks a \(p\)-th root of a uniformizer.

If \([M:L]\) is infinite, it is \(\widehat T\) that is perfect.
Indeed write \(G,H,H'\) for the absolute Galois groups of
\(K,L,M\) in a common closure. By the field of norms
equivalence, \(H,H'\) identify with those of \(X,T\).
Write \(v=\psi_{L/K}(u)\). By \cite[Corollary 3.3.6]{eqWint},
\(H^v=H\cap G^u\). Thus the openness of \(G^uH'\) gives
that of \(H^vH'\) by intersection. For \(u\ge0\), inserting
\(G^u(H\cap G^0)\) in the index
\(I_{M/K}(u)=[G^0:G^u(H'\cap G^0)]\) gives
\[
          I_{M/K}(u)=I_{L/K}(u)I_{T/X}(v).
\]
Integration yields \(\psi_{M/K}=\psi_{T/X}\circ\psi_{L/K}\),
so \(\psi_{T/X}(v)/I_{T/X}(v)\) has positive lower limit
by the same property for \(M/K\). This is strict APF by
\cite[\S1.2.1]{eqWint}. Apply \cite[Corollary 4.3.4]{eqWint}
in characteristic \(p\).

Writing \(R\) for exact root sequences, the composition
in Remark 4.3.6 therefore reads
\[
 X_K(M)\simeq X_X(T)\ \xrightarrow{\Lambda_{T/X}}\
 R(\widehat T)\simeq\widehat T\
 \xrightarrow{\Lambda_{M/L/K}} R(\widehat M).
\]
To check it gives \(\Lambda_{M/K}\), let \(M_1\) be the
maximal tame subextension of \(M/K\). Its compositum
\(M_1L\) corresponds to the maximal tame subextension
\(T_1\) of \(T/X\), since \(H^{0+}=H\cap G^{0+}\)
by the filtration formula and
\(H'H^{0+}=H\cap H'G^{0+}\). For \(a\in X_K(M)\)
and \(M_1L\subset F\subset M\) finite over \(L\),
write \(a_F\in X_K(F)\) for the restriction of
\cite[Proposition 3.4.1]{eqWint}. The zeroth coordinate
of \(\Lambda_{T/X}\) gives \(\lim_F a_F^{[F:M_1L]}\),
since \([F:M_1L]=[X_K(F):T_1]\). By \cite[\S4.3.1]{eqWint}
the final image is \(\lim_F\Lambda_{F/K}(a_F)\).
At coordinate \(j\) the inner limit uses \(a_E^{[E:M_1]/p^j}\)
for \(E\subset F\) finite over \(K\), containing \(M_1\),
with the exponent integral \cite[Proposition 4.2.1]{eqWint}.
Every finite starting field for a tail of the limit over
\(M\) lies in every sufficiently large \(F\). The inner
limits thus lie in every prescribed closed error ball
eventually, as required.

For finite \([M:L]\), including \(M=L\), the field
\(T=X_K(M)\) is already complete and imperfect. Instead
send \(a\) to \(a^{[M:M_1L]}\) in the completed perfection
of \(T\), then apply \(\Lambda_{M/L/K}\).
This gives \(\Lambda_{M/K}\) directly by the same
\cite[\S4.3.1]{eqWint}.
\end{remark}

\subsection{Changing the basis and identifying the field again}

\begin{lemma}\ResultNode{Lemma}\label{eq:tiltchart}
For \(H>1\) one can choose a chart of \(L_f\) with
\(|\pi_f|>H^{-1}\) for which \(f=(x,1+y,W)\) is a
\(p\)-basis of \(L\) and \(\|D^f_i\|\le H\) on \(L\)
for the logarithmic partials.
\end{lemma}
\begin{proof}
Take a fixed basis of derivations of \(L_f/k^\flat\).
Choose \(n\) logarithmic columns within factor \(H\) of
the supremum determinant as at the start of this section,
and prescribe their arguments as monomials by
Corollary~\ref{eq:r8}. Scale the branches as in
Lemma~\ref{eq:branches}. The matrix expressing the chosen
logarithmic differentials in \(d\log f\) is integral by
the monomial formula and preservation of the centre ring.
Thus \(f\) itself meets the same determinant bound, giving
the partial estimates. The tuple separates and hence is
a \(p\)-basis of \(L_f\). Each digit projection has norm
at most \(H^B\) by the interpolation formula, so the
coefficients of any Cauchy sequence are Cauchy. Thus the
basis persists in \(L\), with the same partial estimates.
\end{proof}

\begin{proposition}[Attainment]\leavevmode\ResultNode{Attainment}\label{eq:attainment}\ignorespaces
On a broad function field \(D/k\) in either characteristic
and for a separating basis \(t\), put
\[
   J_t(g)=\det\bigl(D^t_i(g_j)/g_j\bigr),\qquad
   c(t)=1/\sup_{g\in(D^\times)^n}|J_t(g)|.
\]
For a chart \(C\) put \(f=(x,1+y,W)\). Then
\[
      c(f)=\inf_{C'} |J_{f'}(f)| ,
\]
where \(C'\) contains the centre ring of \(C\), has monomial
denominators over it and retains its multiplicative parameters
as monomials. Here assume uniformization of \(D\) for this
formula. Both extrema are attained exactly when \(r+s=n\).
In this case choose \(X\) lifting a lattice basis of
\(\Gamma_D/\Gamma_k\) and write \(t_j=\gamma_j X^{a_j}u_j\)
with \(\gamma_j\in k^\times,\ |u_j|=1\). Then \(c(t)=1\)
precisely when
\[
       \bigl(a_j\bmod p,\,d\log\bar u_j\bigr)_j
               \quad\text{is a basis of}\quad
       \widetilde D^{\,r}\oplus\Omega^1_{\widetilde D/\tilde k}.
\]
In particular unit coordinates with all logarithmic partials
bounded by one exist precisely for \(s=n\).
\end{proposition}
\begin{proof}
The change-of-basis formula gives
\(|J_{f'}(f)|=1/|J_f(f')|\). Each tuple \(g\) becomes monomial
on some such \(C'\) by prescribing it with the old branches
over a model of \(C\). There \(|J_{f'}(g)|\le1\) by
Lemma~\ref{eq:branches}. This proves the formula and
transfers attainment. Multiplying rows or columns corresponding
to \(1+y,W\) by those units leaves the norm unchanged,
so the same infimum works for the mixed ordinary and
logarithmic derivatives of that lemma. It is positive
by broadness. Any maximizing tuple is itself a separating
basis by differential independence, and a separating tuple
maximizes precisely when its own \(c\) equals one.

Column replacement gives \(c(t)=1\) precisely for partials
bounded by one. This means the \(d\log t_i\) are an
orthonormal basis for the K\"ahler seminorm, since it is
the largest seminorm bounding every \(d\log g\) by one
\cite[Theorem 5.1.8]{eqMet}. Temkin's
\cite[Theorem 5.7.8]{eqMet} then gives the generalized
Gauss valuation on \(k(t)\). Indeed \(k\) is almost tame
by algebraic closedness \cite[\S5.5.13]{eqMet}. Thus
\(r+s=n\). The lattice of exponent vectors with value in
\(\Gamma_k\) has rank \(n-r\) and its basis gives,
after ground scaling, independent residues by Gauss.

Conversely let \(r+s=n\). Take \(X\) as above and \(W\)
lifting a separating residue basis. The field calculation
of Proposition~\ref{eq:zero-valued} gives
\(D^h=k(X,W,b)^h\), where \(b\) is a simple lift of a
primitive residue generator. In particular \(D/k(X,W)\)
is separable. The logarithmic partials on \(X,W\) have
bound one on \(k(X,W)\) by Gauss and thus on its completion.
They retain this bound on adjoining \(b\), by implicit
differentiation with unit derivative and orthonormality
of the first powers by residue independence. They restrict
to \(D\) in the resulting complete field by separability.
Thus \(d\log X,d\log W\) are a basis of the \(D^\circ\)-span
of all \(d\log g\). In its reduction, ordinary differentiation
of integral elements factors through residue since
\(dh=h\,d\log h\) vanishes there for small \(h\).
On \(\bar W\) this identifies the residue differential
summand, so the reduced columns of \(d\log t_j\) are
exactly the ones displayed. Invertibility is detected on
reduction, proving the test and the assertion on units.
\end{proof}

\begin{theorem}[Transfer of the chart]\ResultNode{Transfer of the chart}\label{eq:d08-transfer}
Every broad \(K/k\) in mixed characteristic has the same
henselization as a function field with a chart and the same
\(n,r,s\).
\end{theorem}
\begin{proof}
In the preceding construction take \(H>1\) with
\(\rho H^{4G}<1\), \(\alpha H^{32}<1\). Lift \(f\) to
any integral tuple \(u\) in \(K\) within \(\rho\) of
\(f^\sharp\) by Theorem~\ref{eq:tilted}. Then
\(|u_i|=|f_i|>H^{-1}\).

\emph{The new partials.}
Write \(D,D^\flat\) for the logarithmic partials on
\(t,t^\flat\). For integral \(g\in K,z\in L\) with
\(|g-z^\sharp|\le\rho\) we have
\[
             \|Dg-(D^\flat z)^\sharp\|\le\rho E .
\]
Indeed use \(g\) at zero in the derivative construction of
Theorem~\ref{eq:tilted}. Divide the resulting representatives
by successive roots of a ground scalar of norm at least \(E\).
They become integral with errors at most \(\rho\), so powering
back to zero proves the estimate as the scalar norm decreases
to \(E\). Put
\[
        M=(Du_j/u_j)_j,\qquad N=(D^\flat f_j/f_j)_j ,
\]
with the indicated columns. Both norms are at most \(E\),
and \(\|M-N^\sharp\|\le\rho EH\). The error of sharp on
a finite sum is at most \(\alpha\) times the largest norm by
scaling and reduction modulo \(p\). Thus
\(D^\flat z=ND^f z\) gives
\[
                \|Dg-M(D^f z)^\sharp\|\le\rho EH^2 .
\]
With \(g=t_j,z=t^\flat_j\) this gives a right inverse of
\(M\) of norm at most \(H\) up to error \(\rho E^2 H^2<1\),
by dividing by \(t_j\). Hence \(\|M^{-1}\|\le H\).
The tuple \(u\) is a transcendence basis. For any integral
\(g\) we may choose \(z\) as above, giving
\(\|M^{-1}Dg\|\le\max(H,\rho EH^3)=H\). By ground scaling
\(u\) is \(H\)-good.

\emph{The lifted centre.}
Use Lemma~\ref{eq:branches} to write the tilted centre
with generator \(\theta_f\) and monic equation \(P_f\).
Choose \(\pi\in k\) within relative error \(\alpha\) of
\(\pi_f^\sharp\). Take the corresponding blocks of \(u\)
as \(x,1+y,W\) and put \(x_0=\pi/\prod x_i\).
All multiplicative parameters have relative error at most
\(\rho H\), including \(x_0\). Small coordinates stay small
and residue coordinates retain their residues. Express the
coefficients of \(P_f\) as integral polynomials in the
zeroth parameter and \(f\), and replace each ground coefficient
by an integral ground approximation to its sharp within
\(\alpha\). Evaluation on \(x_0,u\) gives a monic \(P\)
with coefficient errors at most \(\rho H\). At an integral
approximation to \(\theta_f^\sharp\) in \(K\) within \(\rho\)
the value of \(P\) is bounded by \(\rho H\) and its derivative
is a unit. Thus there is a root \(\theta\in K^h\) within
\(\rho H\) of \(\theta_f^\sharp\).

The centre of \(O[x_0,u,\theta]\) on \(K'=k(u,\theta)\)
is a chart. Indeed modulo \((\mathfrak n,x_0,x,y)\) the
localization is a quotient of the localized residue equation
over \(\tilde k(\bar W)\), a field by the simple root.
Thus the maximal ideal and separability assertions hold.
The independence assertions hold by preservation of norms
and residues. Since \(K'\subset K^h\) neither invariant can
increase. The same conclusions hold for any lifts with the
specified parameter errors and with equation and root errors
at most \(\alpha^{1/4}\) and unit derivative.

\emph{A substitution on the whole completion.}
Take common sharp lifts \(v\) of \(u\). By
Corollary~\ref{eq:d07-narrow} apply Theorem~\ref{eq:tilted}
with bound \(H^4\) to \(K'\) and \(K^+=K(\theta)\), giving
\(L'\subset L^+\) by the integral criterion. By (*) we have
\(\|v-f\|\le\rho\). There is a \(k^\flat\)-embedding
\(\iota:L\to\Omega^\flat\) taking \(f\) to \(v\), with
\[
             |\iota(z)-z|\le\beta|z|,\qquad
                   \beta=\rho H^{2B+1}<1 .
\]
Indeed in the expansion \(z=\sum_{0\le a_i<q}b_a^q f^a\),
\(q=p^m\), iteration gives
\(|b_a^q f^a|\le H^{B(q-1)/(p-1)}|z|\) by multiplying
the one-digit bounds raised to \(1,p,\ldots,p^{m-1}\).
Substitute \(f+X\) for \(f\) keeping \(q\)-powers fixed.
These homomorphisms modulo \((X_i^q)_i\) are compatible.
For \(I\ne0\) take the least \(q>\max I_i\), giving
\((q-1)/(p-1)\le2|I|\). Thus the coefficient at \(I\)
has bound \(H^{(2B+1)|I|}|z|\), including division by
\(f^I\). Evaluation at \(v-f\) proves the assertion.

In fact \(\iota(L)=L^+\). Each field approximates the other
on the unit ball within \(\beta\) by (*) and the two directions
of approximation at zero, since \(K\) is dense in \(K^+\).
By ground scaling this gives relative error at most \(\eta\)
for any \(\beta<\eta<H^{-4n}\), possible by the choice of
\(H\). In either field use the \(q\)-expansion on \(v\)
with bound \(H^4\) in place of \(H\). Approximate each
coefficient \(b_a\) in the other field with relative error
at most \(\eta\). This gives relative error at most
\(\eta^q H^{4n(q-1)}\) on the sum, tending to zero. Both
fields are closed.

\emph{Recovering the simple root.}
It suffices for equality \(L'=L^+\) that \(b=\iota(\theta_f)\)
belong to \(L'\), by density of \(k^\flat(f,\theta_f)\)
in \(L\). At each level \(N\) the coefficients of
\(\iota(P_f)\) project to within \(\alpha\) of integral
elements of \(K'_N=K'(v_N)\). Indeed they are polynomials
in \(v\) and the integral quotient \(\pi_f/\prod v_i\)
over the multiplicative block. Approximate the projected
ground numerator sufficiently closely before division,
then use additivity modulo \(p\). This gives a monic
equation \(P_N\) with
\[
               |P_N(b_N)|\le\alpha,\qquad |P_N'(b_N)|=1 .
\]
The residue \(d=\bar b_0=\bar\theta\) is separable over
\(A=\tilde k(\bar W)\). Thus \(A(d)=A(d^q)\) for \(q=p^N\)
since the extension is also purely inseparable.
Consequently \(\bar b_N=d^{1/q}\in A^{1/q}(d)\), already
in the residue field of \(K'_N\) by its unit coordinates.
Lift this simple root in the completion of \(K'_N\). The
root is within \(\alpha\) of \(b_N\) since the divided
difference is a unit. Thus \(b_N\) is within \(\rho\) of
\(K'_N\) for every \(N\), as required.

Finally the common tilted field gives approximation of
integral elements of \(K^+\) by \(K'\) within \(\rho\)
at level zero. Scale to obtain a uniform relative error
strictly below one and iterate on the difference. Hence
\(K^+\subset(K')^h\) by density and separability, giving
\((K')^h=K^h\).
\end{proof}

\begin{theorem}[Uniformization over valued constants]\ResultNode{Uniformization over valued constants}\label{eq:valued}
Every function field over the base of \S\ref{eq:constant}
admits uniformization, including the \'etale presentation,
prescribed monomial denominators and small ground factors.
\end{theorem}
\begin{proof}
By Corollary~\ref{eq:r8} it remains to induct on \(n\)
in mixed characteristic, simultaneously for all such fields.
Use Proposition~\ref{eq:zero-valued} at corank zero.
At positive corank a terminal pair suffices by
Theorem~\ref{eq:wild-terminal}. Proposition~\ref{eq:d06-thin}
gives it in the unbounded case. Otherwise take the chart
of Theorem~\ref{eq:d08-transfer}, presented by
Lemma~\ref{eq:branches}. Put \(T=y_c\) and set \(T=0\)
in the monic equation. This preserves its reduction, hence
there is a simple lift \(\theta_0\) with the old residue
in \(K^h\). Put \(l=k(x,y_1,\ldots,y_{c-1},W,\theta_0)\).
It has degree of transcendence \(n-1\), and \(x,W\)
force both invariants to remain unchanged. Conversely the
original root is recovered over \(l(T)^h\) by uniqueness
in the same residue class. Thus \(l(T)^h=K^h\).
Proposition~\ref{eq:d01-transfer} gives the presentation.
\end{proof}
\clearpage
\section{Separability and one ordinary blowup}\label{mx:separables}
An extension of constants which solves a semistable modification
problem can have a large inseparable part. One can remove it
with control of the ramification and even retain the local
centres to any prescribed precision. The decisive fact is
that an ordinary blowup, with all its powers of the ideal,
costs a \emph{constant} number of digits of precision. We
first prove this independently of semistable reduction.

A trait here is the spectrum of a discrete valuation ring.
Write \emph{order \(n\)} for reduction modulo the \(n\)-th
power of its maximal ideal. An ideal is vertical if it is
coherent and the unit ideal on the generic fibre. A standard
chart over a discrete valuation ring \(B\) with parameter
\(z\) means an \'etale map from a Zariski open set to
\begin{equation}\label{mx:chart}
 \operatorname{Spec}B[x_1,\ldots,x_r,y_1,\ldots,y_b]/
                         (x_1\cdots x_r-z),\qquad r\ge1 .
\end{equation}
In particular, the total space is regular and the special
fibre is reduced with strict normal crossings. At a special
point the vanishing \(x_i\) are part of a regular system of
parameters, as one sees in the model by eliminating the
class of \(z\) in the cotangent space and then by \'etaleness.

\subsection{A fixed loss for every power of the centre}

\begin{theorem}[Precision for the entire Rees algebra]\ResultNode{Precision for the entire Rees algebra}\label{mx:precision}
Let \(Y\) be flat, separated and of finite type over a trait
\(B\), with vertical ideal \(J\). There exists \(c\ge1\)
depending only on these data. Let \(Y'\) over \(B'\) satisfy
the same scheme hypotheses and identify the bases and the
two schemes over them to order \(M\ge n+c\), \(n\ge1\).
Take for \(J'\) the inverse image of the transported image
ideal at order \(M\). There is an induced isomorphism at
order \(n\) of the two graded Rees algebras, compatible with
reduction. In particular the ordinary blowups with their
tautological quotients agree to order \(n\).
For a fixed finite tower of such blowups the sum of the
successive losses suffices for transport of the entire tower.
\end{theorem}
\begin{proof}
We use the first relations of a presentation that becomes
polynomial after inverting \(z\). The difficulty is to
obtain a bound on torsion for the \emph{new} presentation
using only relations on the old one.

Choose \(h\ge1\) with \(z^h\in J\) by quasi-compactness and
write \(J=(z^h,f_1,\ldots,f_m)\) on a member
\(\operatorname{Spec}R\) of a finite affine cover.
In \(S=R[T_0,\ldots,T_m]\) take the complex
\[
 \bigwedge^2 S^m\xrightarrow{D} S^m\xrightarrow{d} S,\qquad
 d_i=z^hT_i-f_iT_0,\quad D(e_i\wedge e_j)=d_i e_j-d_j e_i .
\]
Put \(L=\operatorname{im}d\). The kernel \(H\) of the
Rees presentation sending \(T_0,T_i\) to \(z^ht,f_i t\)
is \(L:z^\infty\). Indeed the formula holds after inverting
\(z\) by elimination and the image is \(z\)-torsion free
by flatness. After inversion the \(d_i\) are polynomial
variables together with \(T_0\), hence form a Koszul regular
sequence by \cite[Lemma 15.31.2, Tag \stacks{062D}]{Stacks}.
Thus \(H/L\) and \(\ker d/\operatorname{im}D\) are finite
modules over the Noetherian ring \(S\) vanishing after inversion.
Choose one \(c\ge h\) on the cover such that
\[
               z^cH\subset L,\qquad
               z^c\ker d\subset\operatorname{im}D .
\]

Pass to corresponding stalks along the closed fibres.
Lift \(z\) to \(z'\), a uniformizer since \(M\ge2\). Arbitrary
lifts of the \(f_i\) together with \((z')^h\) generate
\(J'\), as they generate its image to order \(M\) and include
\((z')^M\) in their ideal. Form \(D',d',H',L'\) in the same
way, so \(H'=L':(z')^\infty\).

Suppose \((z')^k x'=d'u'\) for \(k>c\). Transferring \(u'\)
to order \(c+1\) yields \(du=z^{c+1}v\). Thus \(v\in H\).
Write \(z^cv=dw\), so \(z^c(u-zw)=Db\) for some \(b\).
Transfer this last expression back to order \(c+1\). We get
\[
         (z')^cu'=D'b'+(z')^{c+1}w'
\]
with some \(b',w'\). Apply \(d'\) and cancel \((z')^{c+1}\).
This gives \((z')^{k-1}x'=d'w'\), even if \(k>M\).
Repeating proves \(H'=L':(z')^c\).

Consequently on both sides the test for membership at
order \(n\) is the same finite one,
\[
 x\in H+z^nS\quad\Longleftrightarrow\quad z^c x\in L+z^{n+c}S.
\]
For the reverse direction subtract \(z^n\) times the error
coefficient before using saturation. These tests compare the
relations independently of the lifts. Indeed the image ideal
at order \(M\), tensored down to order \(n\), is canonically
\(J/z^nJ\) since \(z^M\mathcal O_Y\subset z^nJ\). Thus the
relation ideals in the symmetric algebra on this common
degree-one module agree on all stalks. This proves the
assertions about gluing and reduction. Relative Proj on these
algebras commutes with reduction by homogeneous localization
in degree zero \cite[Tag \stacks{0804}]{Stacks}. The common
degree-one maps give the tautological quotients. All stages
remain flat by the Rees inclusion and localization, so the
losses add, starting with zero for the empty tower.
\end{proof}

\begin{example}\ResultNode{Example}
This loss can be arbitrarily large already at \(n=1\).
In residue characteristic different from two compare
\(x^2=z^e\) with centre \((z^h,x)\) for \(e=2h,2h+1\).
The data agree through order \(2h\). The relation
\(T_1^2=z^{e-2h}T_0^2\) puts the whole blowup in the
\(T_0\)-chart. There \(v=x/z^h\) gives exactly
\(v^2=z^{e-2h}\) by freeness and comparison after inverting
\(z\). One special fibre consists of two points and the
other is a double point.
\end{example}

\begin{corollary}[Stability of standard charts]\ResultNode{Stability of standard charts}\label{mx:near}
Under the hypotheses of Theorem~\ref{mx:precision}, suppose
the old blowup has standard charts and the new generic fibre
is smooth. Then the new blowup has standard charts as soon
as \(M\ge c+2\).
\end{corollary}
\begin{proof}
Lift the transported coordinate functions at order two near
any special point. Their product is \(z'(1+z'u)\), so divide
one by the unit \(1+z'u\). This defines a map to
\eqref{mx:chart} inducing the given \'etale map on reduction.
Use the fibre criterion \cite[Tag \stacks{00MP}]{Stacks}
for the local maps from \(B'\) through the model to the
new blowup. Its local ring is a finite nonzero module over
itself, flat over \(B'\), and flat over the reduced-base
model after reduction. Thus the map is flat there. It is
locally of finite presentation between Noetherian schemes
and the fibre at the image is \'etale there, so it is
\'etale on a neighbourhood \cite[Tag \stacks{02GU}]{Stacks}.
The smooth generic fibre has charts with \(r=1\).
Order one alone cannot ensure this conclusion, since
\(xy=z\) and \(xy=z^2\) agree on the special fibre but
the latter local ring at the origin is singular.
\end{proof}

\subsection{Approximating an extension at a single place}

Let \(F\) have value group \(\mathbf Z\). We fix a prolongation
when assigning values in an algebraic extension. The valuation
ring in a finite extension is a localization of the integral
closure at a maximal ideal, by Marker
\cite[Theorem 3.24, p.~34]{mxMarker}. It is discrete since
the ramification index \(e\) and residue degree \(f\) have
product at most the degree. Indeed products of representatives
of distinct value classes and lifts of a residue basis are
independent by leading terms. Over a complete discrete base
these products span. After subtracting a combination to cancel
the leading term, the integral order increases at every
repetition, giving convergent coefficient sums in the base.
In particular every finite extension of a complete discrete
field is complete and has degree \(ef\). Completion preserves
the values and residues, by approximation within strictly
smaller norm.

\begin{proposition}[One place, including defect]\ResultNode{One place, including defect}\label{mx:approximation}
Let \(E/F\) be finite and \(L\) its maximal separable
subextension over \(F\). For each \(M\ge1\) there is a finite
separable \(E'/F\) containing \(L\), with a place giving
the same value group and residue field as \(E\) in a common
valued closure. The valuation rings of \(E,E'\) agree to
order \(M\) over that of \(L\), and
\[
                  [E':L]=e(E/L)f(E/L).
\]
In particular the new degree over \(F\) divides the old one.
In characteristic \(p>0\), \(E'/L\) may be taken elementary
abelian.
\end{proposition}
\begin{proof}
Only characteristic \(p>0\) needs attention. Work inside a
valued algebraic closure of \(\widehat L\) and allow
\(L_0=L\) or \(\widehat L\). We prove a simultaneous assertion.
If \(K/L_0\) is finite purely inseparable, there exist
elementary abelian \(A_n/L\) of degree \(e(K/L_0)f(K/L_0)\)
such that every \(a\in K\) has approximants \(a_n\in A_n\)
with
\begin{equation}\label{mx:conjapprox}
        \max_{\sigma\in\operatorname{Gal}(A_n/L)}
                      |\sigma a_n-a|\longrightarrow0 .
\end{equation}
An upper bound by this degree suffices. Approximate a
uniformizer and lifts of a residue basis of \(K\). Eventually
the values and residues include those of \(K\), hence both
are equal and the degree is forced by the preceding inequality.

Start with \(A_n=L\) for \(K=L_0\) and adjoin successive
\(p\)-th roots \(\alpha\) of elements \(a\in K\). In each
nontrivial step \(ef\) relative to the preceding field is
one or \(p\), since both indices are powers of \(p\) and
the degree is \(p\). Indeed the value quotient is killed by
\(p\) and the residue extension purely inseparable. When
\(ef=1\), cancellation of leading terms as above gives density
of \(K\) in \(K(\alpha)\). Choose approximations to \(\alpha\)
in \(K\) tending to it, then approximate them by \eqref{mx:conjapprox}
on successive tails to obtain one sequence. The same fields
\(A_n\) suffice.

For the other step one can perturb the inseparable equation
as in Ax \cite[\S3, p.~426, \((*)\)--\((**)\)]{mxAx}
and Kuhlmann \cite[\S4.2, (4.9)--(4.10), p.~33]{eqKcomp}.
But an equation over \(A_n\) would give no control over the
group over \(L\). We descend the right side after raising
it to a high power.

Take \(a_n\) as in \eqref{mx:conjapprox}. Let \(b=b_n\in L^\times\)
tend to zero so slowly that for \(y=a_n/b^p\)
\[
                 \delta=\max_\sigma|\sigma y-y|<1
\]
on a tail. Choose \(w\in A_n\) of trace one by separability
\cite[Tag \stacks{0BIL}]{Stacks}. For each \(n\) choose
\(m\) large enough that for \(c=\operatorname{Tr}_{A_n/L}
(wy^{p^m})\) and every \(\tau\) in the group,
\[
 |c-(\tau y)^{p^m}|\le\max_\sigma|\sigma w|\,\delta^{p^m}<1 .
\]
This uses the weighted trace identity of
\cite[proof of Lemma 4.2.5, p.~35]{mxBenois}, subtracting
\(\sum_\sigma\sigma w\,(\tau y)^{p^m}\). The Frobenius
power absorbs the entire cost of the trace-one element.
In the cited lemma one takes equality if the conjugate
displacement is zero, since even at \(\alpha=0\) a strict
bound by zero is impossible. Here the strict inequality
is against one and includes this case.
Adjoin \(Z\) with \(Z^p-Z=c\). All roots are prime-field
translates, so the enlarged field remains elementary abelian
over \(L\) and gains a factor of at most \(p\). In it put
\[
 \beta=b\left(Z-\sum_{j<m}y^{p^j}\right),\qquad
 \beta^p-b^{p-1}\beta=a_n+b^p(c-y^{p^m}).
\]
The conjugates of the right side tend uniformly to \(a\).
All conjugates of \(\beta\) are bounded by the monic equation,
so their \(p\)-th powers tend to \(a\), proving convergence
to \(\alpha\). Polynomial expressions give the assertion
for the entire step. As both indices multiply in towers,
this proves \eqref{mx:conjapprox}. Only immediate steps
have dropped degree.

Apply this with \(K=E\), \(L_0=L\). For a uniformizer \(u\)
of \(E\) and units \(v_j\) lifting a residue basis over \(L\),
every integral class of order \(M\) has the form
\[
          \sum_{0\le i<M,\ 1\le j\le f} a_{ij}u^iv_j,
               \qquad a_{ij}\in\mathcal O_L,
\]
by successive residue subtraction. For large \(n\) the same
holds in \(A_n\) using approximants for \(u,v_j\), and the
two lists agree modulo elements of norm at most \(|u|^M\).
Thus both truncated rings have the same image in that
quotient of the ambient valuation ring. Take \(E'=A_n\).
\end{proof}
\clearpage
\section{The two fields of definition for semistable~modification}\label{mx:ssmodels}

We seek a single ordinary blowup, after a finite extension of
a discretely valued field \(F\), with the product charts
\eqref{mx:chart}. In the terminology of \cite[Theorem A]{SS}
the generic fibre is smooth and must be left unchanged.
There are two different tasks in the extension of constants.
The stratum calculation needs every residue in an algebraic
closure but still needs a discrete group. The scheme
conclusion needs an extension of finite degree. In between we
can work over the valuation ring of the algebraic closure
itself. We explain why this does not lose control of the
finite models or of the centres.

Fix a prolongation to an algebraic closure \(k\) and write
\(V=k^\circ,\ \mathfrak n=k^{\circ\circ},\
\kappa=V/\mathfrak n\), normalizing \(v(\pi)=1\) for a
parameter of \(F\), with \(|x|=\exp(-v(x))\). For
\(F\subset D\subset k\) put \(V_D=D^\circ\).
By the extension theorem of Marker
\cite[Theorems 3.18 and 3.24, pp.~31--34]{mxMarker} the
place selects a localization of the integral closure and
the values in any finite extension have finite index over
\(\mathbf Z\). One can also see the localization directly.
For \(x\in V_D\) take \(h=(1+\pi x^N)^{-1}\), with \(N\)
so large that \(|\pi||y|^N>|y|\) for every conjugate \(y\)
of \(x\) outside the unit ball. All conjugates of \(h,hx\)
are integral in the valuation ring. Their monic equations
over \(F\) have integral coefficients by symmetry. As \(h\)
is a unit at the selected place, \(x\) belongs to the
localization.

\begin{lemma}[How many powers one denominator clears]\ResultNode{How many powers one denominator clears}\label{mx:sdenom}
Let \(B\) be the integral closure, in a valued field, of a
subring of its valuation ring. Suppose \(0<|x|\le1\) and
\(\sum_{l=0}^d c_l x^l=0\) with \(c_l\in B\) and some
\(|c_l|=1\). For \(j\) the last such index let
\(b=\sum_{l\ge j}c_lx^{l-j}\). Then \(|b|=1\) and for
\(i\) the last index below \(j\) with nonzero coefficient,
\(b x^k\in B\) for \(0\le k\le j-i\).
\end{lemma}
\begin{proof}
All coefficients are bounded by integrality. The first term of
\(b\) strictly dominates, so the expression
\(-\sum_{l<j}c_lx^{l-j}\) for \(b\) ensures \(i\) exists.
Multiplication by \(b x^k\) preserves
\(\sum_{0\le m<d} Bx^m\). On \(x^m\) use the first
expression when \(m+k<j\) and the second otherwise.
All resulting exponents lie between zero and \(d-1\).
The characteristic polynomial on a finite generating list
annihilates the module, which contains one. This proves
integrality. This form of the denominator of \cite[(3.2)]{SS}
is sharp. In \(\mathbb F_p(t)\) at \(t=1\) take
\(B=\mathbb F_p[t]\), \(x=1/t\), equation \(t^hX^h-1\).
Then \(b=t^h\) fails on the next power by the order at
\(t=0\). Over a discrete valuation ring one obtains the
hypothesis for every nonzero algebraic \(x\) of norm at most
one by clearing denominators and removing the common parameter
power. For zero take denominator one.
\end{proof}

The full value group is \(\mathbf Q\), by taking roots of
\(\pi\), and \(\kappa\) is algebraically closed by lifting
monic polynomials and factoring them. Take a maximal extension
\(E_0\) of \(F\) in \(k\) retaining value group \(\mathbf Z\),
using unions of chains. It has residue field \(\kappa\).
Indeed residues are algebraic by lifting independent lists.
A missing residue can be obtained by lifting its monic
minimal polynomial and choosing a root above the given one.
The residue degree already accounts for the full possible
degree, so the value group could not have grown. Here and
below \(ef\le [L:D]\) follows by multiplying representatives
of distinct value classes by lifts of a residue basis and
comparing leading terms.

A \emph{small level} is finite over \(F\), and a \emph{large
level} is finite over \(E_0\), always in \(k\). Both systems
give discrete valuation rings with directed union \(V\).
A large level can have infinite degree over \(F\). All the
inclusions of valuation rings here are faithfully flat,
being local and torsion free.

Two useful finite coordinate choices require no residue
or value hypothesis. For a finite list in the valuation
ring of a valued extension of \(D\), adjoin \(1\).
Its \(V_D\)-span is finite free by elimination. Indeed
in a dependence over \(D\) divide by a coefficient
of least value to remove one generator. The vector
\(1\) is primitive since the entire span lies in the
valuation ring, hence extends to a basis. This gives
a \(D\)-independent spanning list. Independently, any
list starting with \(1\) admits coordinates in \(V_D\)
starting with \(1\) preserving every linear relation
after reduction. Apply a \(\kappa_D\)-linear functional
on the residue span sending \(1\) to \(1\), and lift
its values.

\subsection{Finite lists and unbounded families on a fixed form}

In a finitely generated field \(K/k\), a form over \(D\)
is a finitely generated \(K_D/D\) in \(K\) such that
\(K_D\otimes_D k=K\) by multiplication. Unless the
constant field is specified, a form will mean one over
a small or large level. The models we use
are integral separated schemes of finite type over \(V\)
in \(K\), with normal affine charts unless explicitly stated
otherwise. We identify a point with its local ring in \(K\).
To recognize this convention, clear denominators in both
directions between any two affine charts having the same
local ring. This gives common principal neighbourhoods after
shrinking once more, with the identifications unique in \(K\).
On a separated model containment of one such ring in another
is localization at the centre, by domination by a valuation
ring and uniqueness of its centre.

\begin{lemma}[Forms and contractions]\ResultNode{Forms and contractions}\label{mx:forms}
A finite collection of forms, elements of \(K\), finitely
generated algebras in it, and finite presentations of maps
and coherent ideals can be realized at one level in either
system, provided the prescribed fields of constants lie
in such a level. Enlarging a form extends its field by
compositum. On any algebra \(A=V[A_D]\) with \(A_D\)
a \(V_D\)-subalgebra of \(K_D\), we have
\[
       A=A_D\otimes_{V_D}V,\quad A\cap K_D=A_D,\quad
       A_P\cap K_D=(A_D)_{P\cap A_D}.
\]
Every prime downstairs occurs. Finiteness of an inclusion
of such algebras is equivalent to finiteness on their forms.
Integral closure contracts to integral closure, and
finite intersections, finite colons of submodules and
contraction of ideals between such algebras preserve
generation over the form.
\end{lemma}
\begin{proof}
For existence, take field generators and descend generators
of the ideal of relations over \(k\). After taking fractions,
the new scalar tensor is a domain algebraic over a field,
hence a field, necessarily \(K\). To include given elements
use their finite scalar expansions in any one form. To
include other forms use their field generators in this
argument. Each extended form still gives \(K\) after
tensoring to \(k\), so any inclusion between such forms at
the same level is equality. This also proves directedness
inside a given large form over \(D\). The small subfields
of \(D\) have union \(D\), and a prescribed uniformizer
of \(D\) can be included in any finite list. It remains a
uniformizer at the resulting small level since the two
groups are then equal.

The fraction field condition on an image algebra \(A_D\subset K_D\)
can conversely be recovered from \({\rm Frac}(V[A_D])=K\).
Indeed for \(H={\rm Frac}(A_D)\), the subalgebra
\(k\otimes_D H\subset K\) is a field by algebraicity. It
contains \(V[A_D]\), so equals \(K\), giving \(H=K_D\)
by faithful flatness. For any presentation \(P\to A_D\)
over \(V_D\), its kernel after extension to \(k\) and
composition with the map into \(K\) is the extension of
the original kernel by flatness and the field tensor identity.
This holds without finite generation.

For the algebra assertion \(A_D\otimes V\) embeds by flatness
in \(K_D\otimes_{V_D}V=K\). The same calculation works with
every intermediate valued extension in \(k\). The denominator
ideal for \(f\in K_D\) extends by flatness since it is the
kernel of \(s\mapsto sf\bmod A_D\). Testing if this kernel
is contained in the prime gives the local assertion. Faithful
flatness gives prime lifting and contraction. For module
finiteness after extension, express a finite generating list
by finitely many old elements with scalar coefficients.
The old elements generate by faithful flatness. For integrality
apply this to the algebra on one element. The module operations
are flat kernel tests, in particular for a fractional colon
use the kernel of \(K_D\to(K_D/I_D)^r\) given by multiplication
by the specified list. The same proof with the local flat
map applies to modules extended to a point.

Finite type algebras and finite ideals in the field are
torsion free over \(V\), hence finitely presented as algebras
and modules respectively, by Nagata's theorem
\cite[Tag \stacks{053E}]{Stacks}. Thus one can include
relations on overlaps as well as generators. More explicitly,
each finite affine cover has a finite principal refinement
on its overlaps, since the underlying spaces are Noetherian
topologically. They are unions of two Noetherian fibres.
Record the maps in both directions, the finite equations of
agreement on triple overlaps and the identities expressing
the chosen covers of the overlaps. All occur at a common
level and agree there by the embeddings. Separatedness
descends since on pairs of affines the diagonal is a closed
immersion after faithfully flat base change. To descend
specified \'etale charts one can use standard \'etale
presentations on a finite open refinement with the inverse
identifications, including inverses of the Jacobian
determinants. Covers descend by surjectivity. This proves
the assertions about finite data.
\end{proof}

At a vertical prime over a large level, reduction of
\(A\) modulo \(\mathfrak n\) agrees with reduction of \(A_D\)
modulo its parameter. Thus every vertical prime corresponds
to a unique prime on the other side. For \(S=(A_D)_q\)
the local extension is obtained by inverting in \(V[S]\)
the complement of the ideal generated by \(\mathfrak n\)
and \(\mathfrak m_S\), since the quotient is \(\kappa(q)\).
For a horizontal prime of a finite type algebra, include
generators of the generic prime at a larger level. Then
\(\kappa(q)\otimes_D k\) is an algebraic domain over
\(\kappa(q)\), hence a field, so extension of this generic
local ring is already local.

\begin{proposition}[Finiteness on the valuation ring]\ResultNode{Finiteness on the valuation ring}\label{mx:formfinite}
Let \(A_0\) be a chart ring or a point ring and let
\(K_D\) be a form over a discretely valued \(D\).
Any family in \((A_0\cap K_D)^m\), for fixed finite \(m\),
has a finite subfamily with the same \(A_0\)-span.
In particular the elements of \(K_D\) which are
nonunits of a point ring have one
upper bound strictly below one at any real valuation centred
there. On localizations \(R\subset S\) of finite type
\(V\)-subalgebras of \(K\), contraction of a finitely
generated ideal of \(S\) gives a finitely generated ideal of \(R\).
Horizontal reduced closures and scheme-theoretic closures
of coherent closed subschemes of opens are coherent.
\end{proposition}
\begin{proof}
Adjoin to \(D\) finitely many constants in \(k\) to
include the chart generators in the enlarged form, by
their tensor expressions. The extension is finite,
so its valuation is still discrete. All vectors lie
in the contracted Noetherian chart or local ring by
Lemma~\ref{mx:forms}. Take a finite generating
subfamily there. On the nonunits use the largest of the
finitely many norms. The assertion applies in particular
to all coefficients of any number of series with entries
in one such ring. Discreteness matters already for \(K=k\).
In \(V\) the elements \(\pi^{1/n}\) for \(n\ge1\) are
nonunits with norms tending to one.

For contraction it suffices to take \(R=A\) before
localization. Write \(S=U^{-1}B\), including the finitely
many generators of \(A\) in \(B\), and the ideal as
\(I=JS\) with \(J\) finitely generated in \(B\). Work at
one large level \(D\) containing the finite data. Write
\(z\) for its parameter. The chain of colons of \(J_D\)
by \(z^i\) stabilizes at \(N\ge1\), so the same holds
for \(I\) by flatness. With \(H=I:z^N\) we have
\[
                  I=H\cap(I+z^NS)
\]
because \(H:z^N=H\). The contraction of \(H\) to \(A\)
is saturated, so the quotient is torsion free over \(V\).
It is finitely presented over \(A\) by
\cite[Tag \stacks{053E}]{Stacks}. This also proves the
assertion about horizontal closures. For the second ideal,
replace each \(u\in U\) by a lift in \(B_D\) of its reduction.
Modulo \(z^N\) the difference is nilpotent, since every
small constant has some power divisible by \(z^N\).
Inverting these lifts thus has the same effect. The kernel
of the map to the localized quotient is extended from a
kernel in \(A_D\) by flatness. It is finitely generated
even for infinite \(U\). The intersection is finitely
generated by coherence, again \cite[Tag \stacks{053E}]{Stacks}.

For closure on another affine \(A\), a finite number of
localizations \(B_s\) of the original charts suffice on
the overlaps. Even when \(A\) is a further chart in the
field, the locus on a given \(B\) where \(A\subset B_P\)
is a finite union of principal opens, by coherence applied
to the denominator ideals of generators. The test that
an element of \(A\) belong to the given ideal at every
such point is the kernel of the map to the finite product
of the \(B_s/JB_s\). This kernel descends by flatness and
commutes with localization on \(A\). Thus it gives the
coherent closure, also for this more general test.
\end{proof}

In particular a closed complement of an open can be cut
out coherently. Choose finite ideals locally by topological
Noetherianity, close their subschemes, and multiply the
ideals. For a torus grading on invariant charts with
invariant open one can do this homogeneously. The radical
on each chart is stable under unit-valued torus elements.
Taking finitely many evaluations with invertible character
matrix, possible by independence of Laurent monomials over
the infinite residue field, extracts every homogeneous
component. Replace each generator by its components and
use the same action for closure.

\subsection{Height and domination}

\begin{proposition}\ResultNode{Proposition}\label{mx:formtest}
Let \(R=A_P\) for a finite type \(V\)-domain in \(K\)
with fraction field \(K\). For a vertical prime,
\[
 \dim(R/\mathfrak nR)+\operatorname{trdeg}_\kappa\kappa(P)
                      =\operatorname{trdeg}_kK .
\]
Every prime minimal over a nonzero nonunit has height one.
If \(R\) is normal it is the intersection of its height-one
localizations, which are rank-one valuation rings.

If \(R\ne K\), a dominating valuation ring can be replaced
by one of rank one preserving any prescribed finite list of
its nonunits as nonunits. For a finite fractional ideal
\(J=(f_i)\) we have the test
\[
    f\in\overline J
     \quad\Longleftrightarrow\quad
    |f|_w\le\max |f_i|_w
            \quad\text{at every field valuation centred on }R
\]
using real absolute values. Use the trivial absolute value
at \(K\). On \(k\) the restriction can be taken to be the
given absolute value or the trivial one as appropriate.
\end{proposition}
\begin{proof}
At a large level the map on local rings is flat with
zero-dimensional fibres. On the generic part this follows
from algebraicity and on the special part from the vertical
prime correspondence. Flat going down and incomparability
therefore preserve heights. On the discrete level apply the
dimension formula and the flat local dimension equality
\cite[Tags \stacks{02II}, \stacks{00OG}, Lemma 10.112.7]{Stacks}.
The discrete valuation ring is universally catenary by
Cohen--Macaulayness \cite[Lemma 10.105.9, Tag \stacks{00NH}]{Stacks}.
This gives the formula since the special ring and residue
field are unchanged. Lifts of a residue transcendence basis
take every primitive integral polynomial to a unit by
reduction, and each further ring element satisfies a
primitive residue relation with these lifts.

Descend a generator to use the principal ideal theorem
\cite[Tag \stacks{0BBZ}]{Stacks}, with minimality preserved
by flat going down. Normality contracts, and the normal
Noetherian intersection theorem
\cite[Lemma 10.157.6, Tag \stacks{031O}]{Stacks} excludes
any element outside \(R\) at a height-one prime at a level
containing it. Lift that prime by faithful flatness, using
local contraction to retain exclusion. Each height-one
localization is a directed union of the corresponding
discrete valuation rings, hence a valuation ring, and
any two positive values in it bound multiples of each
other by taking a common level.

To preserve specified nonunits, adjoin the list to \(A\)
and let \(Q\) be the resulting centre. Write \(Q=\sqrt I\)
with \(I\) finitely generated by topological Noetherianity.
Choose a nonzero generator \(b\) of least value and adjoin
\(I/b\). A prime minimal over \(b\) inside the new centre
contracts to \(Q\), and has height one by the preceding
argument. Normalize this chart and lift the prime by lying
over. The normalization is finite by Lyu
\cite[Theorem 7(i), p.~3]{mxLyu}, since \(V\) is an
absolutely integrally closed valuation ring. Incomparability
shows that the lifted prime still has height one, proving
the assertion by the normal case. A real normalization of
this valuation is possible by rank one, and scaling on
\(\pi\) suffices if its restriction is nontrivial.

Finally, if \(f\ne0\) is not integral over \(J\), the ideal
generated by the maximal ideal and all \(f_i/f\) in
\(R[J/f]\) is proper. Otherwise expanding one and dividing
by one minus the constant term gives a monic equation.
Localize above this ideal, dominate by
\cite[Tag \stacks{00IA}]{Stacks} and apply the rank-one
assertion. This contradicts the required inequality.
The other implication follows from the monic equation.
For the same test with all valuation overrings and arbitrary
fractional spans over any subring, the same proper-ideal
argument uses only domination, omitting the maximal ideal
from the generators. It gives
\(\overline J=\bigcap_W WJ\), and localization commutes with
closure by clearing the finite denominators in each equation.
For local \(R\) the same proof with its maximal ideal
included allows just the dominating valuation rings,
also for infinite spans since each expression is finite.
The intersection formula gives idempotence, the product
rule \(\overline I\,\overline J\subseteq\overline{IJ}\)
and the equivalence between testing \(f\) over \(J\)
and testing \(f^n\) over \(J^n\), \(n>0\). Indeed each
element in a span over a valuation ring belongs to a
principal span of one generator, and a finite product
of \(n\) generators is divisible by the \(n\)-th power
of one of them. Principal spans are closed over an
integrally closed base in the field. The equation
also gives \(\overline J\subseteq\sqrt J\) there for
ordinary ideals. For a seminorm bounded by one on the
base, any real upper bound on the generators extends to
the closure wherever the seminorm is defined on both,
by dominance of the leading term otherwise.
\end{proof}

\subsection{How normalization descends}

\begin{proposition}[The normalized charts on a specified form]\ResultNode{The normalized charts on a specified form}\label{mx:ratios}
For \(D\) discrete, \(A_D\) a finite type \(V_D\)-domain
with fraction field a form \(K_D\), normalization is finite.
If \(A=V[A_D]\), contracting all the local rings of the
normalization of \(A\) to \(K_D\) gives exactly the local
rings of the normalization of \(A_D\). The result applies
also to the ratio charts for a blowup with given generators
over the form, and to the Rees algebra of a nonzero finite
fractional ideal.
\end{proposition}
\begin{proof}
Finiteness downstairs is Conrad's theorem
\cite[Theorem A.6, p.~30]{mxConrad}. The algebra is flat of
finite type over a discrete valuation ring and the generic
fibre is geometrically integral by the form hypothesis.
For a direct reduction to the finiteness on \(V\), take
the finitely many module generators of the normalization
over \(A\) given by Lyu \cite[Theorem 7(i)]{mxLyu}. Expand
them in \(K_D\otimes_D k\). A common denominator in \(A_D\)
and a power of its ground parameter clear respectively
the fractions over \(D\) and the constants. This gives
\(0\ne a\in A_D\) with \(a A^{\rm nor}\subset A\).
By contraction the downstairs normalization is contained
in \(a^{-1}A_D\) and hence finite by Noetherianity.
This denominator proof of finiteness needs only real
rank one on the algebraically closed ground and the
form tensor identity. For the upper normalization Lyu's
theorem itself works in arbitrary rank.

Write \(B_D=A_D^{\rm nor}\). The algebra \(V[B_D]\) is
faithfully flat over \(B_D\) and \(A^{\rm nor}\) integral
over it, so every prime of \(B_D\) occurs. Before localizing
the integral constants at the chosen place, the normalization
upstairs is the integral closure of \(B_D\) in \(K\), since
adjoining the constants is integral. Normalization commutes
with this localization. At a prime upstairs one can now use
going down \cite[Tag \stacks{00H8}]{Stacks} before localization
to lift each height-one prime under the contraction. All
these primes survive the localization. The local ring over
such a prime contracts to its discrete valuation ring, since
it dominates it. Intersect the latter rings using normality
of the Noetherian \(B_D\). This proves the local assertion.

For a nonzero generator \(f\) the formation of \(A_D[I_D/f]\)
commutes with flat extension by the embedding in \(K\).
For Rees algebras use
\(K_D(T)\otimes_D k=K(T)\), an algebraic domain over the
smaller rational field with the required fraction field.
The degree-\(m\) piece of the normalization is
\(\overline{I_D^m}T^m\) for \(m>0\), by the graded
calculation in Lemma~\ref{gl:normal}, clearing a common
fractional denominator. Its proof only requires the
finiteness just established.
In particular finite normalization for finite type
charts in \(K(T)\) suffices for coherence of closed powers
on a normal model over a valuation ring. Take homogeneous
module generators, then each degree is finite by taking
components. The degree description follows by comparing
the homogeneous terms of an integral equation. Even
without a Noetherian hypothesis on the base, normalization
is graded here. For a polynomial integral over the graded
ring, replace \(T\) by \(ZT\) with \(Z\) an indeterminate.
It is then integral over the polynomial ring over the
normalization, so each \(Z\)-coefficient belongs to the
normalization by normality of that polynomial ring.
Apply Nagata's theorem as in Lemma~\ref{mx:forms}
to the resulting finite torsion-free ideal.
\end{proof}

In particular, if a normalized blowup has a cover defined
over a fixed form and the original ideal has form generators,
its contraction is the normalized blowup of that ideal on
the contracted scheme. To see this also on other affines,
lift a valuation over \(K_D\) to \(K\) by dominating the
tensor product of its valuation ring with \(V\) at a prime
over its maximal ideal. This tensor embeds in \(K\) and
is faithfully flat. The new ring contracts to the given
one by domination. Two possible centres in the form cover
would give centres upstairs, hence agree. Conversely an
upstairs point whose contraction belongs to one of the
form charts contains that chart's generators. Dominate its
local ring to see by separatedness that the point is on
the extended chart. Hence extension recovers the overlaps,
every contracted affine lifts to the corresponding affine,
and contracted ideals agree on all these charts by faithful
flatness. The ratio assertion follows from
Proposition~\ref{mx:ratios} since the local rings identify
the model in the field. In particular each of the normalized
ratio charts is itself defined over the form.

\begin{lemma}[The finite components]\ResultNode{The finite components}\label{mx:sscomponents}
Let \(X\) be separated, flat of finite type over \(V_F\)
with smooth generic fibre. After choosing one small level
the geometric generic components have integral closures
as subschemes of the base change, meaning schematic closures
of the individual components. They form a scheme-theoretic
union and their normalizations are finite, have smooth
generic fibres and geometrically reduced special fibres.
These conclusions and the formation of the closures and
normalizations persist at all further discrete levels
and over \(V\).
\end{lemma}
\begin{proof}
The geometric components are open and closed by smoothness.
Descend the corresponding finitely many idempotents on a
finite affine cover and their agreement on the overlaps.
The generic components at this level are geometrically
integral and disjoint. Their fields are forms. The schematic
closures have ideals given by kernels of restriction to
these components, hence are integral, flat and commute with
flat base change. The intersection of the ideals is zero by
flatness of \(X\).

Apply Raynaud--Faltings
\cite[Theorem A.2 and Remark A.3, p.~28]{mxConrad}
to each of these flat finite type schemes over the discrete
valuation ring. After a common finite extension and choice
of the place this gives the asserted finite normalizations
with geometrically reduced special fibres. The reduction
in that theorem is redundant by geometric integrality of
the generic components and flatness. Normality persists
over any further discrete level by Remark A.3, since the
new generic fibres are smooth and the new special fibres
reduced. One can also see it directly. An integral fraction
lies in the generic ring, so has denominator a power of the
new parameter. If the least such power is positive, clearing
the monic equation makes the numerator nilpotent modulo the
parameter, contradicting minimality. The base change is
therefore the normalization, by finiteness and birationality.
The result over \(V\) follows by taking directed unions,
since integral equations use finite lists.
\end{proof}

\begin{proposition}[An ordinary centre on the whole scheme]\ResultNode{An ordinary centre on the whole scheme}\label{mx:actual}
At a fixed discrete level in Lemma~\ref{mx:sscomponents}
suppose on each normalized component one has a succession
of normalized blowups of vertical ideals giving standard
charts. Then on the base change of \(X\) at this very level
one ordinary blowup of a vertical ideal gives the disjoint
union of those modifications.

More generally let \(S\) be quasi-compact over a discrete
valuation ring with parameter \(t\), and \(Z_i\) finitely
many closed subschemes flat over that ring whose generic
fibres give the disjoint union of the generic fibre of \(S\).
For arbitrary quasi-coherent ideals on the \(Z_i\) equal to
one generically, the disjoint union of their ordinary blowups
is a blowup of a quasi-coherent ideal on \(S\) equal to one
generically. It can be of finite type if the given ideals are
and \(S\) is quasi-separated.
\end{proposition}
\begin{proof}
For the first assertion apply Lemma~\ref{gl:normal} using
Proposition~\ref{mx:ratios} in place of the Nagata assumption
at each stage. Combine by Lemma~\ref{gl:calculus}. For the
finite normalization \(\nu:Z^n\to Z\) let \(J\) be the
resulting ordinary ideal on \(Z^n\). Given any vertical
ideal \(e\) on \(Z\), choose \(a\) with
\[
          t^a\nu_*\mathcal O_{Z^n}\subset e ,
\]
using finiteness, quasi-compactness and the generic isomorphism.
Then \(b=t^a\nu_*J\) is a vertical ideal contained in \(e\).
Its blowup over \(Z\) is precisely that of \(J\) over \(Z^n\).
Indeed on a chart the ratios with denominator \(t^aj\)
contain the entire normalization algebra by multiplying that
denominator by its elements. They give exactly the ratios
with denominator \(j\) upstairs. This is the conductor
calculation of \ref{gl:conductor}.

For the general assertion put \(A=\mathcal O_S\),
\(C=\bigoplus_i\mathcal O_{Z_i}\), with the sheaves viewed
on \(S\). The cokernel of \(A\to C\) is of finite type and
vanishes generically, so \(t^nC\) lies in the image for one
\(n\ge0\). The kernel is precisely the \(t\)-power torsion.
Let \(J\) be the inverse image of \(\bigoplus_i t^n b_i\)
where \(b_i\) are the given ideals. Use \(b=tJ\).
In fact any \(b\subset tA\) mapping onto
\(\bigoplus_i t^r b_i\), \(r\ge1\), works. The map of Rees
algebras onto that of the image in the schematic union has
kernel killed elementwise by powers of \(t\), hence by powers
of the irrelevant ideal. It induces an isomorphism on Proj.
In the image the positive degrees are
\(\bigoplus_i t^{rd}b_i^d\) in degree \(d\), as mixed
products vanish. Localization at a denominator supported
on one summand gives exactly its ratio chart, since the
degree-zero map surjects onto the corresponding component
algebra. The powers of \(t\) cancel by flatness.

For the last assertion lift finite lists locally on a
finite affine cover. On each overlap each lift lies locally
in the opposite ideal modulo \(t\)-power torsion. Choose
a finite cover of each overlap and multiply all local
ideals by one common power \(t^m\), \(m\ge1\), killing
the finitely many differences. They glue as required.
\end{proof}

With no torsion and with the component ideals already
contained in the images of the intersections of the other
defining ideals, one simply uses the direct sum in \(A\).
The inclusion direction matters. For
\(A=V_D[x]/(x(x-t))\) these images are both \((t)\).
The unit ideals do not admit lifts supported on separate
components because the two residues must agree at the
crossing. For \((t^2)\) the generators lift to \(t(t-x),tx\).
For unbounded torsion take the square-zero extension of
\(V_D\) by \(\bigoplus_{n\ge1} V_D/(t^n)\). The inverse
image of the unit ideal of \(V_D\) gives the identity,
whereas blowing up \((t)\) gives exactly the image ring
in the generic fibre, namely \(V_D\).

\paragraph{Local factors in the conductor.}
For any domain \(O\) with finite normalization \(A\), normal
where a finitely generated ideal \(J=(g_i)\) is the unit
ideal, some power \(J^s A\) lies in \(O\). Clear the
denominators of finite module generators in each \(O_{g_i}\),
giving \(g_i^{m_i}A\subset O\), with \(m_i=1\) allowed
for zero. Take \(s>\sum_i(m_i-1)\).

For a finite list \(S\) in \(A\) put \(I=(S)\) and
\(H=\overline{I^d}\), \(d\ge1\), in the ambient field.
Suppose the normalized charts are \(C_a=A[H/a^d]\) for
\(0\ne a\in S\), and \(J\) is generated at each local
ring there by a nonzero member of \(J\). Then for
\(P=J^sH\subset O\) the local rings of the ordinary blowup
of \(P\) occur on these normalized charts. The proof
only needs the displayed assumptions and the valuative
description of \(H\), so the two subrings can even be
given without the finiteness assertion.

In fact let \(R\) be a local ring of \(O[P/j]\) for \(0\ne j\in P\).
The inclusion \(A\subset R\) follows from \(Aj\subset P\).
Dominate \(R\) by a valuation ring of the ambient field.
In a finite expression for \(j\) choose a summand \(xh\),
\(x\in J^s,\ h\in H\), of least order and choose \(a\in S\)
generating the extended \(I\). Then \(j/(xa^d)\) is in
the valuation ring and its inverse in \(R\), hence this
inverse is a unit of \(R\). As \(xH/j\subset R\), this
gives \(C_a\subset R\). In the localization \(R'\) of
\(C_a\) dominated by \(R\), let \(g\in J\) generate \(JR'\).
Then \(j'=g^sa^d\in P\) and \(P/j'\subset R'\). Now
\(j/j'\) is a unit there since its inverse is in \(R\).
Thus \(O[P/j]\subset R'\), and every denominator for \(R\)
is already a unit of \(R'\), proving equality.

\paragraph{The universal component test.}
For finitely many defining ideals \(q_i\) with intersection
zero on any scheme, put \(H_i=\bigcap_{j\ne i}q_j\).
Suppose \(b=\sum_i(b\cap H_i)\). Where its image in a
test scheme is generated by a nonzerodivisor, one summand
must generate at each stalk by the local unit test. Since
that summand annihilates \(q_i\), the map factors through
\(V(q_i)\) on this open. More precisely an individual
section of the summand generates on a neighbourhood, since
the quotient by the given Cartier generator is a unit there.
Conversely, on every open factoring through \(V(q_i)\)
all other summands vanish, so this one generates. Thus the
largest such opens form a disjoint cover. The ordinary
blowup property on each gives the universal property for
the coproduct of the component blowups.

\begin{corollary}[The finite return]\ResultNode{The finite return}\label{mx:finiteback}
It suffices to produce on the normalized components over
\(V\) a finite succession of normalized vertical blowups
with the following property. All the models and centres
have form covers and form generators at one common large
level \(D\) extending the given small forms. Each final
vertical local ring contracts to an essentially \'etale
standard chart for a uniformizer \(t\) of \(D\). The result
is one ordinary blowup over a small level with parameter
exactly \(t\).
\end{corollary}
\begin{proof}
By Proposition~\ref{mx:ratios} and its consequence each
contraction gives the prescribed normalized blowup at \(D\).
Essentially \'etale presentations around vertical points
spread to open charts by clearing the finite denominators
of the equations and inverse identifications. Smooth generic
points have \'etale coordinates over \(D\).
On a horizontal local
ring containing \(k\), a field log chart for the unit ideal
has no sharp exponents. Every character divides a power of
the interior one, which is a unit. The ordinary coordinates
therefore suffice for a valued chart, since dividing any
polynomial in the residue and simple-root conditions by a
largest coefficient leaves integral coefficients and preserves
the tests. The vertical standard parameter is transported
by any specified isomorphism of the discrete valuation rings,
since their images at the generic point are fixed. Retain a finite
cover, including a finite principal refinement of any
prescribed affine covers. Apply Lemma~\ref{mx:forms} inside
the chosen forms over \(D\), including the uniformizer \(t\)
itself. Every chart comparison, finite ideal and coordinate
map now occurs over one common small subfield of \(D\).
This argument works on the given affine charts themselves,
recording any finite \'etale refinements in addition.
It applies to any finite list of normal models with smooth
generic fibres and the stated chart hypotheses. Smoothness
of a generic fibre can be read after extending constants
to \(k\), by faithful flatness on the presenting differential
minors. The same covers work after every intermediate
enlargement retaining \(t\).
The original ideals remain vertical by faithful flatness,
and the contractions on this small level are precisely the
normalized blowups by the same ratio argument. Apply
Proposition~\ref{mx:actual}.
\end{proof}
\sectionbreakifneeded
\section{From logarithmic coordinates to a common semistable level}\label{mx:ssheight}

We now work with the large levels of \S\ref{mx:ssmodels}.
The transition from local coordinates to a global modification
requires two integral structures. Orders on the components
of the special fibre determine the first one. After a common
ramification the characters include a fraction of the
uniformizer class. We will construct a centre for this second
lattice and prove that it gives \eqref{mx:chart} with exactly
the prescribed parameter.

\subsection{A chart test and the ideals it detects}

At a vertical point with local ring \(R\) take
\(e\in(K^\times)^r,\ y\in\mathfrak m_R^c,\ W\in R^d\),
where \(r+c+d=\operatorname{trdeg}_k K\), and a nonempty
finite list \(t_s\in(k^\times)^r\). Put
\[
  \mathcal T=\{a e^\nu : a\in k^\times,\ \nu\in\mathbf Z^r,\
                         |a t_s^\nu|\le1\ \text{for all }s\}.
\]
These are \emph{log coordinates} if the following tests hold.
The vectors \(v(t_s)\) affinely span \(\mathbf R^r\), the
terms in \(\mathcal T\) belong to \(R\), and those with
at least one strict inequality together with the \(y_i\)
generate \(\mathfrak m_R\). The residues of \(W\) give a
separating transcendence basis of the residue field over
\(\kappa\). The first condition is equivalent to the absence
of allowed inverse pairs with nonzero exponent, since the
rows are rational. At a horizontal point omit the rows, take
\(r=0\), and require ordinary parameters \(y\) generating
the maximal ideal and a separating residue basis \(W\)
over \(k\), still with the dimension equality. These are
the coordinates of \cite[\S5.1]{SS}. The boundary is given
up to radical by any nonzero small constant.

\begin{lemma}[The local model]\ResultNode{The local model}\label{mx:sschart}
The coordinates form a separating transcendence basis.
On a principal neighbourhood in a given chart, the resulting
map to the algebra of allowed terms with polynomial variables
\(y,W\) is \'etale, and is already so over a sufficiently
large level. Each \(y_i\) generates a prime ideal in \(R\).
\end{lemma}
\begin{proof}
Choose a level \(D\) with the data, with parameter \(z\).
Write \(\lambda_s=\operatorname{ord}_z(t_s)\), \(M=\mathbf Z
\oplus\mathbf Z^r,\ \ell=(1,0)\), \(N=M^\vee\). In \(N_{\mathbf R}\)
let \(\sigma\) be the cone on the rows \((1,\lambda_s)\).
It is pointed and full dimensional. For \(Q=M\cap\sigma^\vee\)
we have
\[
 \begin{split}
 P_D&=V_D[Q][Y,W]/(\chi^\ell-z)
     =\bigoplus_{\nu\in\mathbf Z^r} V_D[Y,W]T_\nu,\\
 T_\nu&=z^{h(\nu)}X^\nu,\qquad
 h(\nu)=\max_s(-\lambda_s\cdot\nu).
 \end{split}
\]
Here \(\chi^{(a,\nu)}\) maps to \(z^a X^\nu\). The formula
follows by collecting terms and reducing to the least order
for each exponent. The monoid is finitely generated by
triangulating its cone and reducing by integral ray vectors
to bounded parallelepipeds. The ring is normal by intersection
of the Laurent polynomial ring over \(D\) with the Gauss
valuation rings of the rows, giving \(Y,W\) value zero in
additive notation. The same applies after omitting any
\(Y_i\). At ramification index \(a\) all rows \(\lambda_s\)
and \(h\) scale by \(a\), so these presentations extend by
scalars, even to \(V\). Horizontally use \(P_D=D[Y,W]\)
and extend to \(k\).

Map the extended algebra \(P\) to \(R\) by the given
elements. Differentials of the generators of the maximal
ideal vanish in \(\Omega^1_{R/P}\), so differentials of
all its elements vanish modulo that ideal times the module.
Lift simple residue equations over the field on \(W\),
clearing the denominators by units. Differentiation gives
the same vanishing for each element of \(R\). The module
is finite, hence zero. On fraction fields we get a finite
separable extension of the field generated by the coordinates
by \cite[Tag \stacks{090W}]{Stacks}. The dimension equality
forces independence. In particular \(P\to R\) is injective.

By Lemma~\ref{mx:forms} and flat base change of differentials
the local map downstairs has zero differentials too.
On a neighbourhood put in the finite list of algebra
generators of \(P_D\). Choose from a presentation as many
equations as variables with a Jacobian determinant nonzero
at the point. Keeping these equations and inverting the
determinant gives an \'etale algebra surjecting locally
onto the given ring. Its local ring at this point is a
domain by \cite[Tags \stacks{00U0}, \stacks{025P}]{Stacks},
and its generic fibre a field by quasi-finiteness.
The kernel misses all nonzero base elements, hence is zero.
Invert a single further element to kill the remaining
finitely many relations. This proves the assertion on a
principal neighbourhood. Modulo any \(Y_i\) the nonzero
local quotient is again a normal domain by the same
\'etale argument at every higher level. These local quotients
inject into the one over \(V\) by faithful flatness and
exhaust it.
\end{proof}

Write \(\tau\) for the Taylor map over \(k\) determined by
\[
        e\mapsto e(1+U),\qquad y\mapsto y+H,\qquad
        W\mapsto W+Z.
\]
The operations are componentwise. The simple equations for
the separable field extension give existence and uniqueness
by successive lifting. On the chart the map preserves the
local ring, coefficient by coefficient, by integral binomial
expansion and formal \'etaleness
\cite[Tag \stacks{00UR}]{Stacks}. This holds also on the
local forms of Lemma~\ref{mx:sschart}. More generally
a Taylor map given on a separating basis by these two
kinds of substitutions preserves a common field of definition.
Include a primitive generator and all constants in its
equation and in the expressions for the prescribed field
generators. Each successive equation for its image has the
original nonzero derivative as leading coefficient.

\begin{proposition}[Arbitrary invariant ideals]\ResultNode{Arbitrary invariant ideals}\label{mx:sstaylor}
If all coefficients of \(\tau f\) belong to \(I\) for every
\(f\) of an ideal \(I\subset R\), then the allowed terms
in \(I\) generate it. This holds without any finiteness
condition on \(I\).
\end{proposition}
\begin{proof}
For an individual \(f\in I\) choose a local form \(S\)
containing it as above. Then \(J=I\cap S\) is itself
invariant. Vertically set \(B=V_D[W]_{(z)}\), horizontally
\(B=D(W)\). At the base point all \(Y_i\) and all \(T_\nu\)
for \(\nu\ne0\) vanish, and \(W\) is residually independent.
The completion of \(S\) consists of unique sums
\[
                        \sum_{\nu,b} d_{\nu b}T_\nu y^b
\]
over a finite unramified local extension \(B'\) of
\(\widehat B\). In the field case use a finite separable
extension and just the index \(\nu=0\).

Indeed after adjoining \(B\) to the base chart, powers of
the maximal ideal are generated by products of \(Y_i\)
and finitely many nonunit monoid generators, including
\(z\) vertically. Only finitely many basis terms survive
modulo each power, and the coefficient conditions are
independent by the direct sum formula. At fixed indices the
orders required of the coefficients tend to infinity, since
\[
       (a,\nu,b)\longmapsto
          a+\operatorname{avg}_s(\lambda_s\cdot\nu)+|b|
\]
is additive and strictly positive on these generators.
Localization at the maximal ideal does not change the
quotients. Horizontally use ordinary power series.
For the local \'etale extension, lift the primitive equation
of its finite separable residue extension over \(\widehat B\)
to obtain \(B'\). The completed base tensored with \(B'\)
is complete local with the prescribed residue field. Lifting
the residue identification in both directions through
successive maximal ideal powers gives the asserted
isomorphism by formal \'etaleness, using the uncompleted
local algebra for the maps out of \(S\).

A coefficient operator of degree \(i\) lowers maximal
ideal order by at most \(i\), by the product rule.
It extends continuously and preserves \(J\widehat S\)
by closedness. Set \(Z=0\), so \(B'\) is fixed by
uniqueness at its simple root. The \(U\)-action multiplies
the terms with a given \(\nu\) by \((1+U)^\nu\).
Modulo each maximal ideal power only finitely many
\(\nu\) survive under this action. Clear negative
exponents by multiplication by one monomial in \(1+U\),
then shift the resulting polynomial by \(-1\) to recover
each of its coefficients. Closedness therefore puts the
entire \(\nu\)-part in \(J\widehat S\).
Take its \(H^b\)-coefficient and translate once more,
substituting \(-y\) for the new increment. This converges
and preserves ideal membership. It gives \(d_{\nu b}T_\nu\)
in the ideal. Each nonzero coefficient is a unit times
a power of \(z\), or a unit in the field case. The resulting
terms belong to \(J\) by faithful flatness of completion
\cite[Tag \stacks{00MC}]{Stacks}. Their ideal in the
completion is closed and contains \(f\). Contracting
again proves the assertion for this \(f\).
\end{proof}

\subsection{The intrinsic complex}

\begin{proposition}\ResultNode{Proposition}\label{mx:strata}
For finitely many models with log coordinates, and prescribed
initial forms, one large level suffices for all the charts.
There the vertical strata give a finite complex of pointed
rational cones. Each inclusion is a saturated lattice face
inclusion, compatible with the class of the uniformizer,
which takes value one on all primitive rays. At a vertical
point every divisor of a power of the uniformizer in its
local ring is a unit times a term. The last assertion holds
also over \(V\), using any nonzero small constant.
\end{proposition}
\begin{proof}
Take a finite subcover of the special fibres by
Lemma~\ref{mx:sschart} and apply Lemma~\ref{mx:forms}.
Extension of the charts and the special point comparison
justify one common choice. Work first at that level.

In a chart the exponents of unit terms at a vertical point
form a face \(Q\cap\delta^\perp\) of \(Q\) for a nonzero
face \(\delta\le\sigma\). Indeed a sum is in this set
exactly when each summand is, and a violating real relation
on the finite generators would give a rational one, hence
an integral one. Terms outside this face generate a prime
at the point. On the base the quotient is
\(\kappa[Q\cap\delta^\perp][Y,W]\), normal by the Laurent
intersection test in its own lattice. Its local \'etale
extension is again a normal domain. The same argument
applies to every nonzero subface of \(\delta\).

For a ray \(v\) of \(\sigma\), the order on a Laurent
polynomial is the least term order at that row, after
collecting coefficients. The positive ideal is the ray
prime just described. At this prime \(z\) generates the
maximal ideal. Indeed each term of positive order divided
by \(z\) becomes regular after multiplication by a term
of order zero. Use a large multiple of an integral form
exposing the ray, zero there and strictly positive on
all other rays. The ray primes exhaust the vertical
height-one primes, since every vertical prime contains a
face ideal for a nonzero face and hence at least one ray
prime. At our point precisely the rays of \(\delta\)
survive. Their extensions are prime by the quotient
calculation, with parameter still \(z\) at their generic
points by \'etaleness. Again they exhaust the vertical
height-one primes there.

For \(b>0\) the quotient by the order-\(\ge b\) ideal
on the base embeds in the quotient of the ray localization
by \((z^b)\). The injection persists after the flat local
map. The latter quotient now has a filtration by the powers
of \(z\) whose successive quotients are localizations of
the extended face domain. Thus elements outside the extended
prime act injectively on the former quotient too. The
extended ideal is consequently the contraction of the
order condition at the new ray prime. Finite intersections
commute with flat extension. On the base, simultaneous
order conditions are termwise by the Gauss formula, so
upstairs they generate precisely the ideal of the same
orders.

For \(f\) dividing a power of \(z\), take as lower bounds
its orders on the surviving rays. The resulting ideal
is \((f)\) by the height-one intersection theorem, since
all other height-one orders are zero. Some generating
term must generate it by locality. Over \(V\) include the
divisibility equation at a higher level to obtain the
same conclusion.

The monoid of divisors of powers modulo units at the
point is therefore intrinsic and is the integral dual
monoid of \(\delta\) in
\[
                   M_\delta=M/(M\cap\delta^\perp).
\]
Two terms have unit ratio exactly when their restrictions
agree. Any form nonnegative on \(\delta\) lifts to \(Q\)
by adding a large multiple of an integral form exposing
\(\delta\). The generic point defined by all nonunit
monomials is the stratum point. Every nonzero subface
gives a unique generizing stratum by the local prime
calculation, distinct subfaces giving distinct primes.
Conversely every generizing stratum occurs this way by
its unit terms. The dual inclusion is that of \(N\)
intersected with the real span of the face, so is saturated.
These maps compose by localization and preserve the height
\(\ell\) of the uniformizer. There are finitely many strata
since each face locus in each of finitely many charts has
finitely many generic points.
\end{proof}

We record a useful shrinking in this description. At a
given point invert a term exposing \(\delta\). The resulting
monoid is \(M\cap\delta^\vee\), and the projection to
\(M_\delta\) splits preserving \(\ell\) since its class
has value one on a ray. This gives the chart for \(\delta\)
with additional invertible variables. Remove from each of
its face loci all irreducible components missing the given
point and shrink to a principal neighbourhood. For each
face exactly one component remains by the local prime
calculation. Now every vertical point uses a specific face
stratum through the chosen point. This prevents imposing
the weights for one component on another lying over the
same face. One also sees that the log locus is open.
In such a chart at any vertical point, use the characters
from the splitting, and choose the ordinary parameters and
residue basis on the smooth torus times affine space of
its stratum. These lift by the same variables and the
residue extension is separable by \'etaleness. Explicitly
over the perfect \(\kappa\), select a basis of the residue
differentials among the coordinate differentials, then
choose elements in the point ideal accounting for the
kernel in the cotangent sequence. The latter part generates
the point ideal locally by smoothness and Nakayama. The
monomial prime accounts for the remaining generators
upstairs. The counts give the required dimension equality.
The generic part of the chart is smooth.

\subsection{The height of a projective subdivision}

For this calculation allow arbitrary integral positive heights
\(\ell\) on a finite family of cones as in
Proposition~\ref{mx:strata}, always in their own spans. Face
lattices are induced and each face of a cone is identified
with a unique member, compatibly with composition and
without self-identifications. Intersections may be unions
of faces. Call \(h>0\) \emph{admissible} if each slice
\(\ell=h\) has a lattice triangulation, compatible on faces,
such that every maximal simplex gives a basis of
\[
                 N_h=\{v\in N:\ell(v)\in h\mathbf Z\}.
\]
Require one integral weight \(\omega(v)\) per vertex, agreeing
on faces, and for each maximal simplex \(T\) of each slice
an \(m_T\in M\) giving those weights on \(T\) and strictly
majorizing them at all other vertices of that slice.
For the zero cone this imposes no condition.

\begin{lemma}[A common height]\ResultNode{A common height}\label{mx:commonheight}
Admissible heights exist. For a given subdivision the
basis condition is equivalent to unimodularity in the
affine lattice of the slice. A subset of a basis here
generates a saturated sublattice of \(N_h\).
\end{lemma}
\begin{proof}
Start with a common multiple of the heights of the primitive
rays. The slices are full dimensional lattice polytopes
in their affine hyperplanes, with difference lattice
\(\ker\ell\). Apply the projective Knudsen--Mumford--Waterman
theorem in the complex form of
Adiprasito, Liu and Temkin \cite[Theorem 3.3, p.~7]{mxALT}
to the map to a point. The alteration of the point is
trivial, so the induced alteration of the source is
trivial by their formula (1). Dilation by \(c\) here
means multiplying the height by \(c\) and retaining the
difference lattice, as is seen by choosing an old lattice
vertex for origin and its multiple at the new height.

If intersections are unions of faces, first use flag
simplices on the barycentres of the nonempty faces. Two
flags meet in their common subflag since each face occurs
only once within a given cone. The barycentric subdivision
is projective on every original cell with compatible
weights. Induct on dimension, taking the weight at the
interior barycentre sufficiently high that the affine
extensions from the triangulated facets through this point
strictly majorize all vertices outside the corresponding
facet. The induced lattice on a flag simplex is the full
lattice in its affine span. A preliminary common dilation
clears all denominators. The theorem applies to this
complex. Projectivity composes by adding a large multiple
of the old roof to the new one, using the finitely many
strict gaps. In either case choose the sign for upper
supports. All equalities of weights and supporting forms
and all strict inequalities at other vertices are rational
linear conditions. Rational approximation within the
equality space and a common multiplication give integral
weights and integral linear forms on the original lattices,
homogenizing constants by \(\ell/h\).

From a lattice vertex at height \(h\) and a basis of the
difference lattice one obtains a basis of \(N_h\) and
conversely, by subtracting this vertex from all others.
This proves both the equivalence and the saturation
assertion. Saturation in the original \(N\) need not
hold even for a singleton, as the height-\(h\) point
on the standard ray shows.
\end{proof}

For completeness, the resulting subdivisions work also for
cones given in larger ambient lattices by finite lists of
generators with saturated face maps. Intersect each lattice
with the rational span. These intersections give the same
face lattices, since a multiple of any lattice vector of the
face span is already in the image. The supporting forms
extend by splitting off a complement. In a labelling with a
unique source for each nonempty face, a label that occurs
as a source is its own full-face source, by composition and
uniqueness. Its full self-map is an injective idempotent,
hence the identity. Any other copy can be given the
subdivision of its full-face source. Each point then has
unique relative interior coordinates in its minimal face
label, unchanged by any identification. This gives the
embedding and intersection properties used above. In
particular every \(h\)-fold multiple of an original generator
belongs to the integral span of every maximal simplex in its
cone. All rational coverage statements follow by normalizing
to the slice and taking rational barycentric coordinates.

\begin{proposition}[Supporting the smaller simplices]\ResultNode{Supporting the smaller simplices}\label{mx:smallweights}
In dimension \(d\) a simplex with \(k\ge1\) vertices admits
an integral majorant with exact contact after multiplication
of the weights by any \(q\ge d-k+1\). This bound is optimal
for each \(d,k\), even at height one with nonnegative
weights.
\end{proposition}
\begin{proof}
Fix a maximal simplex \(T\) containing it. For each omitted
vertex \(x\in T\), take the majorant from across the opposite
facet. If this is a boundary facet use \(m_T\) plus an
integral form exposing the corresponding cone facet.
At an interior facet a neighbouring simplex exists by
approaching a relative interior point from the other side,
using finiteness and the common-face property. All these
forms agree on the desired simplex, each is strict at its
omitted vertex, and \(q-d+k\) additional copies of \(m_T\)
give strictness outside \(T\). For an empty contact set
one can use a large multiple of the height.

For sharpness let \(a=d-k+1>1\). Take the height-one simplex
on the vectors \(e_i\) for \(i<a\) and \(-\sum e_i\) in
\(\mathbf Z^{a-1}\), using first coordinate \(1\) to cone
them. Star at the origin of the slice. Give the negative
sum weight \(-1\) and all others, including the origin,
weight zero. The zero form and the respective coordinate
forms give the maximal contacts. Each maximal simplex
is a basis since any \(a-1\) of the displayed vectors
are a basis. Take the product cone with the standard
\((k-1)\)-orthant, extending heights by one and weights
by zero on its new rays. A form contacting precisely the
origin of the old slice and the new rays must have strictly
positive integral coefficients on the \(e_i\) with sum
less than \(q\), so \(q\ge a\). Translate all weights by
the height to make them nonnegative, which translates
the supports by \(q\) times the height. For \(a=1\) the
bound is immediate.
\end{proof}

\begin{proposition}[Control under a further dilation]\ResultNode{Control under a further dilation}\label{mx:moreheight}
Every positive multiple \(dh\) of an admissible height is
admissible by a refining subdivision. With the construction
below, the weights at dilated old vertices are multiplied
by \(d(1+A(d-1)C)\), with \(A=dh/\gcd(dh,2)\) and a
computable constant \(C\) independent of \(d\).
\end{proposition}
\begin{proof}
Use the ordered simplex triangulation of
\cite[Definition 4.9 and Theorem 4.11]{mxHPPS}.
Order all old vertices globally, with labels \(1,\ldots,M\),
and write \(y_v\) in an old maximal simplex \(T\) for its
basis coordinates, extended by zero at absent labels.
At height \(dh\) these are nonnegative with sum \(d\).
For each interval \(I=(s,t]\) with \(0\le s<t<M\) put
\(p_{I,T}=\sum_{v\in I} y_v\). These expressions agree
on faces. Sum the functions \(F_d(p_{I,T})\) to define
\(Q\), where \(F_d\) linearly interpolates \(x(d-x)\)
at \(0,1,\ldots,d\).
The integral cuts of all the \(p_{I,T}\) triangulate
each simplex unimodularly. Indeed proper partial sums in
the local ordering give nondecreasing coordinates between
\(0\) and \(d\) with the full integer lattice by
successive differences. The cuts are their integral levels
and those of their differences, including possibly
complementary sums giving the same cuts. They order the
fractional parts in every unit cube. Each simplex has
successive edge differences given by the coordinate
vectors in that order, starting from the lower corner
with the largest fractional part first. The boundary
inequalities occur among the cuts. This proves coverage,
compatibility and the basis assertion also for singleton
slices.

For each new maximal simplex in \(T\) take a unit interval
\([n,n+1]\) for the range of each \(p_{I,T}\). On \(T\)
the affine form
\[
             B_T=\sum_I\big((d-2n-1)p_{I,T}+n(n+1)\big),
                   \qquad n=n(I),
\]
majorizes \(Q\) with exactly the required contacts by the
strict slope drops. Homogenizing the constants by
\(\ell/(dh)\), \(A B_T\) is integral on \(N\). Indeed
\(h p_{I,T}\) is integral by the old basis test, and
\(h\mid A(d-2n-1)\), using even slopes when \(d\) is odd.
All \(n(n+1)\) are even.

For \(C\) take an integral upper bound on
\(\sum_I|\mathbf1_I(v)-p_{I,T}(v)|\) over all old maximal
\(T\) and all old vertices \(v\) of their respective cones.
Let \(\Omega\) interpolate the old weights homogeneously.
At \(x=\sum_{v\in R} y_v v\) in another old cone on a
simplex \(R\), at height \(dh\), we have
\[
 \begin{split}
 Q(x)-B_T(x)&\le (d-1)C\sum_{v\in R\setminus T}y_v,\\
 m_T(x)-\Omega(x)&\ge\sum_{v\in R\setminus T}y_v .
 \end{split}
\]
The first inequality uses the very same supporting lines
at \(p_{I,R}(x)\) and their slope bound \(d-1\). The second
uses integral strict gaps. Thus \(L\Omega+A Q\) with
\(L=1+A(d-1)C\) has the required integral supports
\(L m_T+A B_T\). At \(dv\) the perturbation is zero.

The factor \(A\) clearing the pieces of \(Q\) is optimal
for this interpolation when \(d\ge2\). Take the cone in
\(\mathbf Z^2\) of height the first coordinate, on rays
\((h,1),(1,0)\). Order the two height-\(h\) vertices as
\((h,1),(h,0)\). For this slice with zero old weights
the sole interval sum is the second coordinate.
On \([1,2]\) the first coefficient after homogenization
is \(2/(dh)\).
\end{proof}

\subsection{A centre in the changed lattice}

\begin{theorem}[Simultaneous refinement]\ResultNode{Simultaneous refinement}\label{mx:refine}
For the family of Proposition~\ref{mx:strata} choose any
admissible height \(h\). At a common level of ramification
index \(h\) there are coherent vertical ideals generated
locally by monomials whose normalized blowups have standard
charts. Both models and ideals, and the normalized blowups
after extension to \(V\), are defined over those forms.
\end{theorem}
\begin{proof}
If desired take \(D_+=D(t)\) with \(t^h=z\). The distinct
value classes of \(1,t,\ldots,t^{h-1}\) show that the degree
is \(h\) and \(V_{D_+}=V_D[t]\) by the minimum formula for
orders. This works even in residue characteristic dividing
\(h\). In any extension of index \(h\), write \(z=u t^h\)
with \(u\) a unit. The same constructions use the new
uniformizer \(t\), since units do not affect the ideals.
For one cone put
\[
       M_h=M+\mathbf Z\ell/h=N_h^\vee,\qquad
       Q_h=M_h\cap\sigma^\vee .
\]
A term \(t^a X^\nu\) represents \((a/h,\nu)\), exactly
the lattice with the scaled inequalities of
Lemma~\ref{mx:sschart}. This identification is intrinsic
on each stratum. Taking the \(h\)-th power of a term
gives, up to a unit, an old term, and its old class divided
by \(h\) gives the new class. Unit comparisons of old terms
descend by contraction. Restriction to a face is still
surjective on character lattices, carrying \(\ell/h\)
to its counterpart.

Use one integer \(b\ge0\) making \(\omega+b\) nonnegative
everywhere and put
\[
  b_T=m_T+b\ell/h,\qquad
  J_\sigma=\{a\in M_h:a(v)\ge\omega(v)+b
                         \text{ at all subdivision vertices}\}.
\]
Each \(b_T\) belongs to this ideal of \(Q_h\), as does
one common large multiple of \(\ell/h\).
The ideal is finitely generated since the monoid algebra
over a field is Noetherian and its monomials are a basis.
It localizes to the ideal of each nonzero face. Indeed
lift any admissible exponent on that face and add a large
multiple of an integral form exposing it. This corrects
all inequalities away from the face and the correcting
term is a unit there. Thus the finite lists of terms glue
on the shrunken charts after Proposition~\ref{mx:strata},
with the unit ideal off the special fibre. Over \(V\)
the result is coherent by flat extension and has form
generators on every affine defined over the form by the
affine comparison after Proposition~\ref{mx:ratios}.
Locally these generators can be taken among monomials
of the contracted local ring since every generating term
divides a power of \(t\).

The real polyhedron of the inequalities defining \(J_\sigma\)
is
\[
                \operatorname{conv}\{b_T\}+\sigma^\vee.
\]
Indeed a separating functional with finite minimum on the
right lies in \(\sigma\). In the cone on \(T\) it attains
that minimum at \(b_T\), whereas every point satisfying
the inequalities gives at least that value. For a rational
point the convex coefficients can be taken rational by
approximation keeping all active equalities. Consequently
for \(a\in J_\sigma\) there are integers \(n_T\ge0\) with
\(q=\sum n_T>0\) and
\(qa-\sum n_T b_T\in Q_h\). On the ratio chart for
\(\chi^a\) this makes the product of the ratios for
\(\chi^{b_T}\), raised to powers \(n_T\), a unit. Hence
the charts for the \(b_T\) cover even before normalization.

For one such chart the ratio monoid is
\(Q_h+\langle J_\sigma-b_T\rangle\). Its saturation is
\(M_h\cap(\mathbf R_{\ge0}T)^\vee\), writing
\(\mathbf R_{\ge0}T\) for the cone on \(T\). Containment
in this monoid follows from the contacts. Conversely if
\(x\in M_h\) is nonnegative on \(T\), the strict gaps imply
that \(b_T+x/d\) belongs to the real polyhedron for a
large integer \(d\). Clearing denominators in its rational
description gives a positive multiple of \(x\) in the ratio
monoid, as claimed.

In the basis of \(N_h\) given by \(T\), the saturated
monoid is free with \(\ell/h\) the sum of its generators.
Thus its algebra on the base is
\[
           P_T=V_{D_+}[Z_0,\ldots,Z_r,Y,W]/
                                (Z_0\cdots Z_r-t).
\]
Terms reduced until one \(Z\)-exponent is zero are independent
since their exponents are distinct modulo the diagonal.
This gives the asserted presentation in the original field.
For a chart \(H\) \'etale over the old monomial base \(P\)
at this level, \(H\otimes_P P_T\) is still inside the
form field, by flatness applied to \(P_T\subset\operatorname{Frac}P\).
It is integral over the ratio algebra by saturation and
is normal by \'etaleness over the regular \(P_T\). It is
therefore precisely the normalization. Its special fibre
is reduced by the squarefree equation and \'etaleness.
The generic fibre is unchanged. The least denominator
argument of Lemma~\ref{mx:sscomponents} now identifies
its extension to \(V\) with the normalization there.
If a member has empty special fibre we use the unit ideal
throughout.

Finally at a point with vanishing factors \(Z_0,\ldots,Z_s\)
absorb the other unit factors into \(Z_0\).
The allowed terms in \(e_i=Z_i\), \(1\le i\le s\), have
coefficient order at least \(\max(0,-\nu_1,\ldots,-\nu_s)\).
These inequalities give precisely the standard simplex
vertices. The nonunit terms generate the joint ideal of
the vanishing factors. Use ordinary parameters and a
separating basis on the smooth residual stratum as above.
This gives the semistable log coordinates also on every
contracted vertical ring, including \(s=0\).
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{mx:logreturn}
In Corollary~\ref{mx:finiteback} it suffices to obtain log
coordinates over \(V\) on the normalized components by
finitely many normalized blowups of coherent vertical ideals.
\end{corollary}
\begin{proof}
Choose one large level for all finite chart and centre
data, with the prescribed component fields, and enlarge it
as in Proposition~\ref{mx:strata}. Apply
Lemma~\ref{mx:commonheight} and Theorem~\ref{mx:refine}
to append the final modification. The form, contraction
and generator requirements in Corollary~\ref{mx:finiteback}
are then satisfied simultaneously.
\end{proof}
\clearpage
\section{Gauss rings and changes of the~ground~valuation~ring}\label{fr:gfinite}

On affine models the normalization problem in
\cite[\S\S3.2--3.3, 12.3]{SS} can be localized at the Gauss
valuations. Two refinements are useful. One can test finiteness
for an individual field extension, and in residue characteristic
zero one can prescribe an integral basis by simultaneous reductions.

Let \(O\) be a valuation ring of \(C\) of any rank, \(T\) a
finite transcendence basis of \(K/C\) and \(K/F\) finite for
\(F=C(T)\). Write
\[
       P=O[T],\qquad G=P_{\mathfrak m_O P}.
\]
The latter is the Gauss valuation ring. Indeed reducing primitive
polynomials proves multiplicativity of the largest coefficient
value, and every rational function is a constant times a quotient
of primitive polynomials. In particular \(G\cap C[T]=P\).
Superscript \(\nu\) denotes integral closure in \(K\).

\begin{proposition}\ResultNode{Proposition}\label{fr:gtest}
The module \(G^\nu\) is finite over \(G\) precisely when every
valuation ring in \(K\) dominating \(G\) is a localization of a
finite type \(O\)-subalgebra. In that case \(P^\nu\) is finite
over \(P\). If this polynomial finiteness holds for every choice
of \(T\), then every finite type \(O\)-subalgebra of \(K\)
with fraction field \(K\) has finite normalization.
\end{proposition}
\begin{proof}
For a prolongation, the criterion of Datta
\cite[Theorem 1.2(ii)--(iii)]{frDat} for essential finite type
over \(G\) is trivial defect and equality of initial and ramification
indices. Imposed at every prolongation this is Endler's criterion
for finite free integral closure
\cite[Theorem 2.1]{frCN}. The valuation rings dominating \(G\)
restrict to \(G\) since the inverse of every excluded element
is in its maximal ideal. Essential finite type over \(G\) or
over \(O\) is equivalent here. In one direction adjoin \(T\)
and localize at the centre, in the other enlarge coefficients
inside the given valuation ring.

Apply Lyu \cite[Corollary 24(ii)]{mxLyu} to the finite
\(P\)-algebra obtained as follows. Multiply finite generators of
\(G^\nu\) by primitive polynomials clearing their monic equations,
so that the products are integral over \(P\). The algebra they
generate has localization \(G^\nu\) over \(\mathfrak m_O P\)
and fraction field \(K\), since every algebraic element becomes
integral after clearing a denominator. Its finite normalization
is exactly \(P^\nu\).

For the last assertion use the proof of
\cite[Lemma 29]{mxLyu} on the individual algebra \(A\).
At every maximal ideal one can localize off it to make \(A\)
quasi-finite over a polynomial \(O\)-algebra on exactly
\(\operatorname{trdeg}_C K\) generators by
\cite[Tags \stacks{00QE}, \stacks{00QK}]{Stacks}, applied over
the contraction for the fibre dimension. Thus those generators
form a transcendence basis by generic quasi-finiteness.
By \cite[Tag \stacks{00Q9}]{Stacks} one more localization
at an element integral over this polynomial ring identifies
the normalization there with the same localization of the
polynomial normalization, by transitivity of integrality.
Finiteness follows on a finite cover. This argument also works
in higher rank and needs no perfection.
\end{proof}

Two immediate cases are worth recording. For algebraically closed
\(C\) use \cite[Theorem 4 and Corollary 19]{mxLyu} directly,
since \(O\) is integrally closed with algebraically closed
fraction field. For a DVR with fraction field of characteristic
zero use excellence \cite[Tags \stacks{07QW}, \stacks{07QV}]{Stacks},
even in positive residue characteristic. Over any field \(C\)
the integral closure of a finite type \(C\)-subalgebra in
a finitely generated field \(K/C\) is finite. Indeed the relative
algebraic closure of its fraction field in \(K\) is finite by
\cite[Tag \stacks{037J}]{Stacks} and the algebra is Nagata
by the same excellence result.

\begin{lemma}\ResultNode{Lemma}\label{fr:gchart}
In real rank one, assume semistable local uniformization with
monomial denominators at one Gauss extension \(v\) to \(K\).
Then \(O_v\) is the localization at its centre of a finite type
\(O\)-subalgebra with fraction field \(K\).
\end{lemma}
\begin{proof}
The residues of \(T\) already exhaust the relative transcendence
degree. Scale field generators into \(O_v\) by powers of a small
constant and apply the asserted chart with empty prescribed list.
The rank and corank terms vanish. Thus the sole semistable
letter is the constant parameter and there is a finite type
algebra \(E\subset O_v\) of fraction field \(K\), \'etale
over \(O[W]\) with \(W\) having independent residues.
The base is normal by the intersection description for its Gauss
ring, and \(E\otimes_{O[W]}C(W)=K\) by algebraicity.
Hence \(E\) is normal by \cite[Tag \stacks{03GE}]{Stacks}.
For \(x\in O_v\) normalize a polynomial relation over \(C[W]\)
by a largest scalar coefficient. Some coefficient has value one
by residue independence. If \(a\) is the leading coefficient,
\(ax\) is integral, hence in \(E\). For \(a\) of value one we
are done. Otherwise absorb \(ax\) into the next coefficient,
preserving at least one coefficient of value one. This gives
the result by descent of degree.
\end{proof}

\subsection{Simultaneous residues}

The denominator argument of Kuhlmann \cite[Lemma 6.50]{frK}
and Marker \cite[Lemma 3.23]{mxMarker} works for any subring
\(A\subset M\) of a field such that any \(N+1\) elements of
\(M\) have a linear relation over \(A\) with a unit coefficient.
This holds for \(G\subset K\) by normalizing a dependence with
\(N=[K:F]\). Given a valuation ring \(V\) dominating \(A\)
and \(0\ne x\in V\), take such a relation on \(1,x,\ldots,x^N\)
and let \(j\) be the \emph{last} unit index. Then
\[
 b=\sum_{i\ge j}a_i x^{i-j}
   =-\sum_{i<j}a_i(x^{-1})^{j-i}
\]
is a unit in \(V\), and \(b,bx\) are integral over \(A\).
Indeed the two expressions test membership in every valuation
ring of \(M\) containing \(A\). A nonintegral \(z\) is excluded
by dominating at a prime over \(z^{-1}\) in \(A[z^{-1}]\)
by \cite[Tag \stacks{00IA}]{Stacks}. For any valuation on \(M\)
a tie among the largest terms of the relation puts a positive
power of \(|x|\) in the group generated by the nonzero values
on \(A\), also for \(x\) outside \(V\). In particular a divisible
value group of a subfield containing those values already gives
every value on \(M\).

\begin{proposition}\leavevmode\ResultNode{Proposition}\label{fr:gbasis}\ignorespaces
Let \(A\) be any valuation ring in \(F\) with divisible value
group and residue characteristic zero. For \(K/F\) finite,
write \(B\) for the integral closure and \(k_i\) for the
residue fields of all prolongations. Then
\(B\to\prod_i k_i\) is onto, and arbitrary lifts of a residue
basis over \(\kappa(A)\) form an \(A\)-basis of rank \([K:F]\).
This applies to \(A=G\) for \(C\) algebraically closed of
residue characteristic zero.
\end{proposition}
\begin{proof}
We use the determinant argument of \cite[Lemma 12.1]{SS}
also to identify the residue space. First take \(K/F\)
Galois and fix a prolongation \(V\).
If an automorphism \(\rho\) acts trivially after reduction
on \(B\), then
\[
                 |\rho z-z|_V<|z|_V\qquad(z\ne0).
\]
Indeed divide \(z\) by a constant of \(F\) to make a unit by
divisibility and the tie argument. Write that unit as a quotient
of elements of \(B\) with nonzero residues by the denominator
calculation. The inequality follows and persists for all powers.
For \(x=\rho y-y\ne0\) and \(m\) the order of \(\rho\),
\(\sum_{i<m}\rho^i x=0\) would then give
\(|mx|_V<|x|_V\), impossible.

Thus the characters \(b\mapsto\overline{\sigma b}\) of the
multiplicative monoid of \(B\) in the residue field of \(V\)
are distinct. By \cite[Tag \stacks{0CKL}]{Stacks} choose \(y_j\in B\)
with \((\sigma y_j)_{\sigma,j}\) invertible over \(V\).
Solving against \((\sigma x)_\sigma\) for \(x\in B\) gives
coefficients fixed by row permutation, hence in \(V\cap F=A\).
This gives a basis. For general \(K\) descend finite generation
from its Galois closure \(M\) by the projection
\([M:K]^{-1}\operatorname{Tr}_{M/K}\), which preserves
integrality since every integer denominator is a unit.
Thus \(B\) is finite torsion-free, hence free of rank \([K:F]\).

By \cite[Lemma 6.50, pp.~162--163 and p.~165]{frK},
the localizations at all maximal
ideals are the prolongations. Their maximal ideals are generated
by \(\mathfrak m_A\) since the value groups agree. Hence
\(B/\mathfrak m_A B\) is a finite algebra over \(\kappa(A)\)
whose maximal localizations are fields. It equals their product,
and every lifted basis works by Nakayama and rank.
\end{proof}

\subsection{Simultaneous reduction at infinitely many places}

For comparison the residue calculation extends to a global
finiteness test when simultaneous reductions to all orders
are available. A domain is Japanese when its integral closure
in every finite extension of its fraction field is finite.
It is universally Japanese if every finite type domain over
it has finite normalization.

\begin{theorem}\ResultNode{Theorem}\label{fr:gentire}
Let \(D=\bigcap_i V_i\) in its fraction field of characteristic
zero, with \(V_i\) discrete valuation rings. Suppose for every
\(0\ne d\in D\) the map
\[
              D\longrightarrow\prod_{i:\,d\notin V_i^\times}
                                  V_i/dV_i
\]
is surjective. Then \(D\) is Pr\"ufer and universally Japanese.
In particular this holds for the ring of entire functions on
the complex plane.
\end{theorem}
\begin{proof}
For \(f,g\ne0\) use \(d=fg\), prescribing \(h\) to be zero
modulo \(d\) where the order of \(f\) exceeds that of \(g\)
and one in the opposite case. Then \(hg/f,(1-h)f/g\in D\).
In each local ring at least one of \(h,1-h\) is a unit, giving
comparability. Thus \(D\) is Pr\"ufer and by
\cite[Theorem 4]{mxLyu} it suffices to prove the Japanese property.

In a finite extension of degree \(r\) choose an integral field
basis by clearing denominators. Let \(M\) be its free \(D\)-span
and \(d\ne0\) the determinant of its trace pairing. The integral
closures \(B,B_i\) satisfy
\[
          B=\bigcap_i B_i,\qquad V_i M\subset B_i\subset d^{-1} V_i M .
\]
Indeed the minimal polynomial of a common member has coefficients
in each \(V_i\) by conjugation and normality. The bounds follow by
applying the adjugate to traces of products. The simultaneous
reduction has kernel \(dD\). In basis coordinates this identifies
\(B/M\) with the product of \(B_i/V_i M\) inside the product of
\((V_i/dV_i)^r\), since membership in \(B\) is coordinatewise.
Each factor needs at most \(r\) generators as \(B_i\) is contained
in a free module of this rank over a PID. Pad with zeros and
assemble by index. This gives \(r\) generators over the product
ring, proving finiteness on lifting and adjoining the original
basis.

For entire functions the rings of order at each point have
intersection \(D\) by removal of poles. Reduction prescribes
Taylor jets of orders below the zero multiplicities \(m_i\)
of \(d\). Use polynomial interpolation for a finite set.
Otherwise enumerate the zeros \(z_i\) by increasing modulus,
allowing ties, and realize the first jet by a polynomial.
At \(z_i\ne0\) correct the running sum by
\[
 \prod_{j<i}(X-z_j)^{m_j}(X/z_i)^N R_N(X-z_i),
                    \qquad\deg R_N<m_i .
\]
Invert the first factors to the required jet order. For fixed
\(i\) the coefficients of \(R_N\) grow at most polynomially
in \(N\) by the negative binomial expansion. Choose \(N\)
to bound this correction by \(2^{-i}\) on \(|X|\le |z_i|/2\).
Since \(|z_i|\to\infty\), local uniform convergence gives all
jets simultaneously.
\end{proof}

This corrects the conclusion of \cite[Remark 9, p.~3]{mxLyu}.
The ultraproduct of copies of \(\mathbf Z\) there has a least
positive element and its quotient by the diagonal \(\mathbf Z\)
is divisible. For any \(n\) the remainder on division by \(n\)
is constant on a set in the ultrafilter. Thus the group satisfies
the condition of \cite[Lemma 18(ii)]{mxLyu}. The finiteness
criterion itself remains applicable, and the argument above
uses the main theorem of that paper.

\subsection{The prescribed discrete base}\label{fr:gchange}

For the passage back to the crossed fibre, we make explicit the
scheme underlying the stalk description of
\S\ref{mx:ssmodels}. Identify the chosen discrete level ring
with \(O\) by a fixed isomorphism. For a separated space of
stalk rings in one function field with a finite nonempty cover
by normal affine models, the scheme realizing it is integral,
separated and flat of finite type over \(O\) with this very
structural map. Indeed for a sublist of the cover take \(B\)
generated by its chart algebras in the common field. A valuation
ring dominating \(B_{\mathfrak p}\) dominates the localizations
at every contracted prime. These local rings agree by
separatedness. They contain \(B\) and invert its elements missing
\(\mathfrak p\) by domination, hence equal \(B_{\mathfrak p}\).
Conversely each common stalk comes from \(B\) by contraction.
Clearing denominators for finitely many generators now makes
\(\gSpec B\) an open subscheme of each member, with the same
argument on triples. Glue by these identifications. On pairs
the tensor product surjects onto \(B\), giving a closed diagonal.
The specified map acts on all rings by inclusion after the
identification, and flatness is torsion freeness.

Given a finite extension of DVRs \(O\to O'\) the map is injective,
since otherwise \(O'\) would be finite over a field. Embed its
fraction field into the algebraically closed valued ground over
the old level. Integrality puts \(O'\) inside the restricted
valuation ring. Its parameter has positive value in additive
notation since a power is a unit times the old one, proving
equality of rings with the prescribed parameter. By
Lemma~\ref{mx:forms} the new field form is the compositum and
extension of each affine chart is tensor product inside that
field. The charts remain integral with a common generic point.
Their further extension to the large ground recovers the given
charts there, and faithful flatness and contraction of localizations
give precisely the prescribed new stalk space. On changing cover
use common principal refinements upstairs, where the same stalk
identifies neighbourhoods by clearing denominators. This proves
compatibility for any realizing scheme. Flatness also identifies
each extended ideal power with the power after extension, so
ordinary blowups commute with the change.

Finally, any flat finite type model over a DVR with smooth generic
fibre is reduced, with dense regular generic fibre. Indeed its
affine rings inject into their localizations at the parameter,
and smoothness gives regularity there by the \'etale charts of
\cite[Tag \stacks{054L}]{Stacks}. In residue characteristic
zero the whole model is over \(\mathbf Q\), so the special
fibre contains every singular point and there is no positive
characteristic condition to check.
\clearpage
\section{The ramification of a crossings model}\label{mx:sskummer}

In residue characteristic zero the missing modification in
Corollary~\ref{mx:logreturn} can be made directly by the
method of \cite[\S12]{SS}. We give the calculation for
arbitrary ramification index. Besides proving sufficiency
of a common multiple of the orders, it determines exactly
how much nilpotence remains when an order is missed. The
unit in the equation of the fibre matters because we need
charts on Zariski opens of the normalization itself.

Let \(O\to O'\) be a local injection of discrete valuation
rings, with parameters \(\pi,t\) and \(\pi=\epsilon t^e\)
for a unit \(\epsilon\). Let \(W\) be regular, flat and
of finite type over \(O\), with smooth generic fibre and
strict normal crossings on the reduced special fibre.
For each irreducible component \(D\) of this fibre let
\(a_D\) be the order of \(\pi\) there. At a point with
crossing parameters \(x_1,\ldots,x_l\) we have
\[
                  \pi=u x^a,\qquad a_i=a_{D_i}>0 .
\]
Indeed a power of the product belongs to \((\pi)\), and
the parameters are nonassociate prime elements by regularity
also after quotienting by any one of them
\cite[Tag \stacks{00NN}]{Stacks}. Cancel these primes
successively from a factorization of that power, then
localize at the corresponding minimal primes of \((\pi)\).
The argument works for a quasi-compact locally Noetherian
scheme over any local ring with principal maximal ideal
and this same crossings hypothesis. All positive orders
occur among the finitely many generic orders on a finite
affine cover.

\begin{theorem}[The exact residual index]\ResultNode{The exact residual index}\label{mx:nilindex}
Let \(W'\) be the normalization of \(W_{O'}\).
Over the generic point of each \(D\) every local ring of
the special fibre of \(W'\) contains an element of
nilpotence index
\[
                  r_D=a_D/\gcd(a_D,e).
\]
Suppose the \(a_D\) are invertible in \(O\) and the residue
fields at vertical points of \(W\) are separably generated
over the ground residue field. Then normalization is finite
and the least positive exponent killing the entire
nilradical of its special fibre is
\(\max(\{1\}\cup\{r_D\}_D)\), also after any residue field
extension. If this maximum is one, \(W'\) has Zariski open
\'etale monomial charts with all primitive heights one.
Thus for this fixed model the least sufficient ramification
index is \(\operatorname{lcm}_D a_D\), taken as one in the
empty case.
\end{theorem}

For the lower bound the changed scheme is flat and reduced
by the injection into its smooth generic fibre. Points over
each generic point exist by field extension and lying over.
In a normal local domain there \(x^{a_D}\) equals \(t^e\)
times a unit. Put \(r=r_D,\ f=e/\gcd(a_D,e)\).
Then \(x^r/t^f\) is a unit since a positive power is a
unit. Choose \(i,j\) with \(fi+rj=1\). The fraction
\(z=x^i t^j\) has \(z^r=t\) times a unit, so belongs to
the ring by normality. Its reduction has index \(r\)
since \(z^{r-1}\in(t)\) would make \(z\) a unit.
This also applies to a normal flat model dominating the
given one and meeting those fibres. It imposes no such
condition if one can contract components.

\subsection{The unit root and the normalized equation}

Write \(d=\gcd_i a_i\) at a special point, and choose
\(c_i\in\mathbf Z\) with \(\sum c_i a_i/d=1\).
Complete \(x\) to regular parameters by \(y\) and lift
a separating residue basis \(v\). On an affine neighbourhood
\(\operatorname{Spec} A\) the map
\[
 \begin{split}
 O[X,Y,U]/(X^a-\pi)&\longrightarrow A[w]/(w^d-u),\\
 (X_i,Y_j,U_k)&\longmapsto(w^{c_i}x_i,y_j,v_k)
 \end{split}
\]
is \'etale after shrinking, provided \(d\) is invertible.
Indeed the unit cover is finite \'etale. At each point
over our point the contraction is \((X,Y)\) by residue
independence, its images generate the maximal ideal, and
the residue extension is finite separable. This gives
unramifiedness. The local dimension upstairs is at least
the number of these generators by going down.

Here we use the following dimension test. For a finite
type map over a Noetherian ring, unramified at a point
where the contraction has \(n\) generators and the local
dimension upstairs is at least \(n\), factor the map
locally through a standard \'etale algebra followed by
a quotient \cite[Tag \stacks{0395}]{Stacks}. The
intermediate local ring still has maximal ideal generated
by the \(n\) elements, by the field fibre. Its dimension
is at least \(n\) by the quotient. Thus it is regular of
dimension \(n\) and a domain. A nonzero kernel would lower
dimension, so the quotient is an isomorphism locally and
hence on a neighbourhood by finite generation. Apply this
test to the entire finite fibre and remove the closed image
of the bad locus to get the asserted shrinking.

After the ground change put \(R=A\otimes_O O'\).
The corresponding map
\[
      O'[X,Y,U]/(X^a-t^e)\ \longrightarrow\
              R[w]/(w^d-u/\epsilon)
\]
with the same coordinate rule is \'etale. Adjoining
\(s^d=\epsilon\) identifies it with the old one by replacing
the old root by \(sw\) and scaling \(X_i\) by \(s^{c_i}\).
Flatness and vanishing of differentials descend by this
faithfully flat test.

\begin{lemma}[The individual binomial]\ResultNode{The individual binomial}\label{mx:binomial}
Let \(c=\gcd(d,e)\), \(g=d/c,\ b_i=a_i/c,\ M=e/c\).
For the equation \(X^b=t^M\) take the lattice
\[
  \Lambda=\langle u_1,\ldots,u_l,q_0\mid
                     \textstyle\sum b_i u_i=M q_0\rangle ,
  \qquad
  \begin{cases}
     h_j(u_i)=\delta_{ij}\, e/\gcd(e,a_j),\\
     h_j(q_0)=a_j/\gcd(e,a_j).
  \end{cases}
\]
With \(Q=\{\lambda\in\Lambda:h_j(\lambda)\ge0\ \forall j\}\)
the normalization is finite and given by
\[
           T=O'[Q]/(\chi^{q_0}-t),\qquad X_i=\chi^{u_i}.
\]
The assertion allows extra polynomial variables. Over every
extension of the residue field the nilradical of the special
fibre has power \(\max_j h_j(q_0)\) zero.
\end{lemma}
\begin{proof}
The relation is primitive since \(\gcd(g,M)=1\). Changing
the old basis to include \(\sum_i(b_i/g)u_i\) shows
\(q_0=gq\) with \(q\) primitive. The \(h_j\) respect the
relation and are jointly injective since the \(u_i\)
are a rational basis. Every element of \(Q\) is a
nonnegative rational combination of the \(u_i\).
Subtract integral parts to obtain finiteness by the
bounded box. Each class modulo \(\mathbf Z q_0\) gives
one free basis element over \(O'\), represented by its
least translate lying in \(Q\). Indeed on each such
line the relation just evaluates a polynomial variable
at \(t\). Generically every character occurs and we get
a Laurent polynomial algebra on a complement of \(q\)
over the field defined by \(s^g=t\), \(s=\chi^q\).
This is also the generic algebra of the given equation
since there every \(X_i\) is invertible. The original
equation is flat since the binomial remains nonzero
modulo \(t\), allowing cancellation of \(t\).

For each \(j\) take the Gauss valuation with coefficient
order \(h_j(q)\operatorname{ord}_s\) and character weights
\(h_j\) on the complement. In the line basis over the old
fraction field, terms with the same complement exponent
cannot cancel their leading parts. Their \(s\)-orders are
distinct modulo \(g\). Thus each valuation is the minimum
on this basis. Each representative \(\lambda\) has some
\(h_j(\lambda)<h_j(q_0)\), excluding negative ground
order of its coefficient. The intersection of the generic
algebra with the valuation rings is exactly \(T\). This
proves normality, with polynomial variables given weight
zero.

In the special fibre project to each face \(h_j=0\).
Each target is a domain over any residue field extension.
By the same basis the joint kernel is spanned by surviving
monomials positive at all rows. Products of \(\max h_j(q_0)\)
such terms are divisible by \(\chi^{q_0}\), hence zero.
Thus the kernel is precisely the nilradical.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{mx:nilindex}]\SeparateProof{mx:nilindex}
For the upper bound one can pass to finite faithfully flat
\'etale covers. Normalization is the integral closure in the
smooth generic algebra and commutes with such base change
by \cite[Tag \stacks{03GE}]{Stacks}. Module finiteness descends
by keeping the finitely many elements appearing in tensor
expressions for generators. The vanishing on products of
nilpotents descends also after residue extension. Use the
unit cover above and adjoin all \(d\)-th roots of unity,
which is \'etale since \(d\) is a unit. Locally the new
ground is still discrete with parameter \(t\).
The equation \(X^a=t^e\) splits generically into disjoint
equations \(X^b=\zeta t^M\), \(\zeta^c=1\).
Scale the variables by powers of a \(g\)-th root of
\(\zeta\), available among the \(d\)-th roots, using
\(\gcd_i(b_i/g)=1\). The product of these quotients is
finite over the binomial algebra with the same generic
algebra. Apply Lemma~\ref{mx:binomial} to each factor.
The nilpotent ideal there extends with reduced quotient
under \'etale pullback, so the upper bound holds also at
intersections. The lower bound persists by faithful
flatness.

When \(a_i\mid e\) for all \(i\), we have \(c=d,\ g=1\).
In this case the required Zariski charts use no extension
by roots of unity. In the \'etale map to the unit cover,
impose \(X^b=t^M\), and base change to the normalization
of this equation in Lemma~\ref{mx:binomial}. The result
is finite over \(R\), but now the cover variable is
determined generically by \(w=t^M/x^b\), which has
\(d\)-th power \(u/\epsilon\). Thus the generic algebra
is exactly \(R[1/t]\). The resulting flat normal algebra
is the normalization and is \'etale over the indicated
monomial chart. Its special fibre is geometrically reduced
by the lemma. On the generic fibre take smooth coordinates.
The descriptions glue by uniqueness. The extension
\(t^{m_0}=\pi\) attains \(m_0=\operatorname{lcm}_D a_D\)
by the Eisenstein construction in Theorem~\ref{mx:refine}.
\end{proof}

\begin{example}\ResultNode{Example}
For \(x^3=\pi\) over \(\mathbf Q[[\pi]]\) and
\(\pi=t^3\), the generic formula gives \(w=t/x\).
The normalization \(\mathbf Q[[t]][w]/(w^3-1)\)
has both a linear and a quadratic factor. Choosing a
single root would discard a generic component.

Both hypotheses for the upper bound are substantive.
Over \(\mathbf F_p(c)[[\pi]]\), with \(c\) transcendental,
\(x^p=c+\pi x\) defines a discrete valuation ring with
vertical order one, since the reduction is a field and
the maximal ideal is generated by \(\pi\). After adjoining
\(c^{1/p}\) to the residue ground at index one,
\(z=x-c^{1/p}\) satisfies \(z^p=\pi(z+c^{1/p})\).
This is Eisenstein, giving a normal model with special
nilpotence index \(p\).
Over \(\mathbf F_p[[\pi]]\) take \(x^p=\pi(1+x)\)
and \(\pi=t^p\). Here the order \(p\) is cleared,
but \(y=x/t-1\) satisfies \(y^p=t(1+y)\). This
Eisenstein equation gives the normalization since the
new ring is finite with the same generic algebra.
Again the index of nilpotence is \(p\). Both original
generic fibres are smooth by the derivative \(-\pi\).
\end{example}

\begin{proposition}[Prescribed unit factors]\ResultNode{Prescribed unit factors}\label{mx:twist}
Suppose \(\pi=t^e\) with all \(a_i\mid e\), and let
\(A\) be any \(O\)-algebra with \(\pi=u x^a\) and
\(u\) a unit. Put \(b_i=a_i/d\). Suppose units \(v_i\)
of \(A^+=A[w]/(w^d-u)\) satisfy \(v^b=w\) and
\[
 O[X,Y]/(X^a-\pi)\longrightarrow A^+,\qquad
               X_i\mapsto v_i x_i,\quad Y_j\mapsto y_j\in A
\]
is \'etale. The integral closure of \(R=A\otimes_O O'\)
in \(R[1/t]\) is finite and \'etale over the normalized
chart of Lemma~\ref{mx:binomial} with the \(Y\)-variables.
No invertibility of \(d\) is needed in this version.
\end{proposition}
\begin{proof}
The original binomial is flat by cancellation modulo
\(\pi\), hence \(A^+\) is flat and so is its direct
summand \(A\). Base change the given map to \(T[Y]\)
of the lemma. This is a finite \(R\)-algebra since imposing
\(X^b=t^{e/d}\) is a quotient and the normalization
of this equation is finite. It is flat over \(O'\) and
integrally closed in its generic algebra by
\cite[Tag \stacks{03GE}]{Stacks}. Generically the single
relation \((v x)^b=w x^b=t^{e/d}\) eliminates \(w\)
and satisfies its defining equation automatically, so the
generic map is an isomorphism. This identifies the closure.
More generally the same argument applies to a finite
\(R\)-algebra \(C\) \'etale over any ring integrally
closed in its localization at a nonzerodivisor mapping to
\(t\) in \(C\), provided \(C\to R[1/t]\) splits the
localized map and each element of \(C\) comes from \(R\)
after multiplication by some power of \(t\). The latter
condition gives surjectivity of the localized map, hence
the required isomorphism.
\end{proof}

For instance over \(\mathbf F_p[[\pi]]\) take
\(\pi=t^p,\ A=O[x,y^{\pm1},u^{\pm1}]/(\pi-u x^p y^p)\).
For \(d=p,\ (v_1,v_2)=(1,w)\) use \(X_1=x,\ X_2=wy,\ Y=y\).
The map identifies \(A^+\) with the localization inverting
\(X_2,Y\), and the normalization after extension is
\(O'[X_2^{\pm1},Y^{\pm1}]\) by \(X_1 X_2=t\).
If instead all the \(x_i\) vanish at a residue point
where \(d\) vanishes, the derivation killing \(A\)
and taking \(w\) to one in that residue field contradicts
unramifiedness of the displayed map.

\subsection{Application over the valuation ring}

\begin{theorem}[Residue characteristic zero]\ResultNode{Residue characteristic zero}\label{mx:zeroSS}
A separated model over \(V\) with smooth generic fibre
admits a coherent vertical ideal whose normalized blowup
has log coordinates everywhere if \(\operatorname{char}\kappa=0\).
For any separated flat scheme of finite type over \(V_F\)
with smooth generic fibre and this residue characteristic,
one ordinary vertical blowup after a finite extension at
one place gives the standard charts \eqref{mx:chart}.
\end{theorem}
\begin{proof}
Take a large form by Lemma~\ref{mx:forms}. It is reduced,
flat with dense smooth generic fibre, by the embeddings
in the form field and descent of smoothness. Its base
is a discrete valuation ring of residue characteristic
zero, hence contains \(\mathbf Q\) and is excellent by
\cite[Tag \stacks{07QS}]{Stacks}. The finite type scheme
is excellent too. Apply Proposition~\ref{gl:zero} to the
support of the Cartier special fibre, taking the failure
locus of regularity and strict crossings for \(F\) in
that proposition. This locus is closed by the crossings
test of Lemma~\ref{gl:snc}, and is vertical by generic
smoothness. We obtain a single ordinary blowup giving a
regular \(W\) with the required crossings, unchanged even
over the good part of the special fibre. Its flatness
follows from the Rees inclusion. Just vertical support
alone would allow blowing up \((\pi,x)\) in the affine
line over \(\mathbf Q[[\pi]]\), creating an exceptional
line over a smooth point.

Apply Theorem~\ref{mx:nilindex} with the least common
multiple. In characteristic zero the orders are units
and all the residue extensions in question are separably
generated. Embed the new field in \(k\) over the old one.
More generally any finite extension of discrete valuation
rings can be realized here by embedding its fraction
field. Integrality puts the ring in \(V\) and its
uniformizer has positive order since a power is a unit
times the original parameter. The restricted valuation
ring is thus precisely the new one. The prescribed form
extends by compositum. The ordinary blowup commutes with
this flat ground change on each power of its ideal.
The normalizations then commute with further extension
to \(V\) by their geometrically reduced special fibres
and smooth generic fibres as in Lemma~\ref{mx:sscomponents}.
Thus we have the normalized blowup of the original
extended ideal.

In each vertical chart of Lemma~\ref{mx:binomial} all
\(h_j(q_0)=1\). At the point invert a character from
the relative interior of its unit face. Only inequalities
with value zero on that character remain, by adding a
large multiple of it. There is at least one such active
inequality, since \(t\) is a nonunit. Split off the
common kernel of the active forms as Laurent variables,
then split off \(q_0\) using one active form. In a basis
\(u'_i\) of the remaining complement the vertices are
\((t^{h_j(u'_i)})_i\) for the active \(j\). They are
sharp by removal of the kernel. The remaining parameter
and residue coordinates come from the smooth stratum as
in Proposition~\ref{mx:strata}. This calculation works
for any list of integral inequalities taking the value
one at \(q_0\) over a perfect residue field, even with an
initial common kernel.

The very same tuple works over \(V\). For each exponent
the least allowed coefficient order is already attained
over the level field. Strict terms over \(V\) are therefore
old strict terms times units or allowed terms times small
constants. These and the old parameters generate the new
maximal ideal by the special fibre comparison, with the
same residue field. Smoothness gives the horizontal
coordinates. This proves the first assertion. Apply it
to the normalized components of Lemma~\ref{mx:sscomponents}
and then use Corollary~\ref{mx:logreturn}.
\end{proof}
\sectionbreakifneeded
\section{Stable modifications over a valued ground}\label{mx:ssframes}

Assume from now on that \(\operatorname{char}\kappa=p>0\).
The nilpotent examples in \S\ref{mx:sskummer} explain why
we need to obtain log coordinates \emph{over \(V\)} before
choosing the degree of ramification. We do this by the
relative method of \cite[\S\S5--7]{SS}. The comparison
with \S\ref{fr:R} requires care about the ground field,
the lack of Noetherianity, and the algebraic presentations
of formal actions.

\subsection{The two arrows of a presentation}

A frame consists of a normal model \(X\) over \(V\) with
smooth generic fibre and boundary \(P=(\pi)\), a split
torus grading with finite homogeneous affine cover, and
an ordered chain. As in \S\ref{fr:R} the grading can be
given in the field by independent weight spaces closed
under multiplication and homogeneous inversion, with
fraction field \(K\) for their sum. The torus acts by the
indicated characters on each chart, compatibly on overlaps
by agreement in \(K\). Write \(K_0\) for the invariant field,
\(n=\operatorname{trdeg}_k K_0\), and \(j\) for the rank
of the occurring weights. Homogeneous fractions of basis
weights give a rational basis over \(K_0\) as in
\S\ref{fr:codim}, so \(\operatorname{trdeg}_k K=n+j\).

The first block is the formal torus at the identity.
Each later block is a family on a finite affine cover.
On each member \(A\) we have an expansion
\(q:K\to K[[U]]\) over \(k\) preserving \(A\),
with constant map the identity, and an element \(b\in A\)
fixed by it. The radius \(b\) is a nonzero divisor of
a power of \(\pi\), the same for the whole family.
The coaction laws are
\[
          U_i+U'_i+\epsilon_i b U_i U'_i,\qquad
                         \epsilon_i\in\{0,1\}.
\]
There is a subalgebra \(B\subset A[[U]]\) receiving
two \'etale maps from \(A[U]\), fixing \(U\) and acting
on \(A\) by the inclusion and \(q\) respectively.
Both give trivial residue extensions at every prime
over \(b=0\). On overlaps the substitutions between
members are integral with zero constant and invertible
linear part. Earlier blocks normalize later ones as in
\S\ref{fr:R}, with integral changes reducing to the
identity when the earlier variables vanish and to zero
in the later slots when the later variables vanish.
We require a common form over a small or large level
preserved coefficientwise by the members including
the torus. This requirement persists on enlarging
the level.
Where \(b\) is a unit require log coordinates and full
linear rank of the torus followed by the member, on
ordinary increments and on character increments divided
by the original characters. This means a unit minor
of size \(n+j\).

A vertical ideal is \emph{stable} if homogeneous and
carried coefficientwise into its integral closure by
each member, \emph{strictly stable} if carried into
itself. We also use strict preservation for ideals
without a cosupport condition. Write \(X_s\) for the
normalized blowup of a stable \(s\). The following
observation keeps the two arrows on such models.

\begin{lemma}[Relations in series]\ResultNode{Relations in series}\label{mx:ssseries}
Let \(A\) be an affine chart and \(A[U]\) act on
\(A[[U]]\) by an expansion as above or by inclusion.
For any subalgebra \(B\) \'etale for this action, each
finite list in \(B\) has all coefficients in a common
form over a large level.
If \(0\ne b'\in B,\ b'x\in B\), where \(x\in A[[U]]\)
has coefficients in one such form, the ideal
\(\{a\in B:ax\in B\}\) generates the unit ideal in
\(A[[U]]\).
\end{lemma}
\begin{proof}
Take a common level for \(A\), an \'etale presentation,
the section at \(U=0\), and the expansion on \(A\).
For the last item use the preserved form enlarged to
include the chart. The coefficients on that chart
contract there by Lemma~\ref{mx:forms}. Lifting the
constant terms through the successive powers of \((U)\)
by formal \'etaleness proves the first assertion.

Enlarge to include the given elements and all coefficients
of \(x\). At this Noetherian level the series algebra is
flat over the algebra \(B_D\) so obtained. Indeed untwist
the action on the series by the automorphism applying
the expansion to coefficients and fixing the variables.
It has an inverse by successive degree since its constant
action is the identity. The section modulo \(U\) cuts out
an open and closed part by separatedness and \'etaleness.
Its idempotent lifts between successive truncations, and
that factor is the truncated polynomial algebra by the
unique lifting of both inverse maps. Thus the series
algebra is a factor of the completion, flat by
\cite[Tag \stacks{00MB}]{Stacks}. Apply flatness to the
kernel of the row \((b'x,-b')\). The solution \((1,x)\)
is a series linear combination of solutions \((a,d)\)
over \(B_D\). In the original domain cancellation gives
\(ax=d\), and the first components give the claim.
\end{proof}

\begin{lemma}[Transport of the chain]\ResultNode{Transport of the chain}\label{mx:ssstable}
Integral closure of a stable ideal is coherent and strictly
stable. Stable ideals are closed under products and sums,
pullback to stable models and restriction to invariant opens.
The normalized blowup inherits the chain with all old
choices at every centre, and these assertions hold on
invariant open restrictions. A strictly stable vertical ideal
on such an open extends by contraction. For a strictly stable
vertical \(J\) on \(f:X_s\to X\), the strictly stable ideals
\[
                 T_d=f_*(s^d J)\subset\mathcal O_X
\]
satisfy \(T_d\mathcal O_{X_s}=s^dJ\) for all sufficiently
large \(d\). The normalized blowup of \(s T_d\) gives the
successive normalized blowups.
\end{lemma}
\begin{proof}
We examine the points in the proof of Lemma~\ref{fr:stability}
affected by changing the ground. For a real valuation
centred on the local ring, take the supremum norm on
the expansion. It is multiplicative. First give each
variable weight \(r<1\), using the first maximizing term
in a monomial ordering, then let \(r\) increase to one.
An integral equation over an ideal bounds the value by
its maximum on that ideal since the leading term cannot
strictly dominate. The argument works for seminorms too.
For strict stability of the closure, apply this test to
the expanded equation and use Proposition~\ref{mx:formtest}
on each coefficient. The inequalities for sums and products
follow in the same way. In particular if \(a\) divides
\(\pi^N\) the series \(q(a)/a\) is integral coefficientwise
and has constant one, since the values for the two factors
cannot increase with their product fixed. This applies
also to quotients of such monomials. Integral closure
is coherent by taking degree one in the finite normalized
Rees algebra as in Proposition~\ref{mx:ratios}. Torus
gradings extend to normalization by its universal property
and normality of Laurent extension. The individual weights
can also be extracted from the series at one by a unit
minor, since distinct Laurent monomials remain independent
after reduction, clearing denominators and translating.

Take ratio charts for the strict closure. They have the
same normalization as the original charts since an
integral element divided by a local generator is integral
and thus regular there. For a denominator \(g\), division
of expansions by \(q(g)/g\) now preserves the ratio
algebra itself. For a fraction integral over this algebra,
its expansion is integral over the power series algebra
of the normalized chart and belongs to its fraction field.
Take a common form for the chart, the fraction, its
equation and the expansion. The normalized chart contracts
to a normal Noetherian domain by Lemma~\ref{mx:forms}.
Its power series ring is normal. Indeed intersect the
power series rings over its height-one localizations
and over its field of fractions, all regular, using
coefficientwise intersection. This proves preservation.
Localization uses formal inversion of unit constants.

For the two arrows take any normal affine chart \(C\)
of this modification over a member \(A\). Compare the two
pullbacks of \(B\) to \(C[U]\), each along its own arrow,
near the sections at \(U=0\). At a sufficiently large
level the chart and the arrows descend with these sections
by Lemmas~\ref{mx:forms} and~\ref{mx:ssseries}.
The old fields are the same as those of the changed charts
under either birational map, and the components through
the sections embed in the series rings. Indeed the local
rings are normal by \'etaleness and inject into their
completions along the sections by Noetherian separation.
The section completions identify with \(C_D[[U]]\).
On these completions the two sets of fractions correspond
by the expansion and its degree-recursive inverse, both
preserving \(C_D[[U]]\) by contraction. Thus on either
side each fraction required by the other is regular
near the section. One can apply Lemma~\ref{mx:ssseries},
or contract numerator membership in the principal
denominator ideal by faithful flatness at the section.
The finite lists identify open neighbourhoods by
generic equality. Inside such an open one can choose a
principal affine neighbourhood of the entire section by
a function restricting to one there and zero on the
complement. After extending constants the charts embed
in the series ring by the same section argument at
all higher levels. The original residue requirement
over \(b=0\) is preserved by base change since the \'etale
fibres there are disjoint unions of rational points.
Take these refinements over each old member separately.
Group identities and substitutions pull back by the
maps on local rings.

Where \(b\) is a unit at the new centre, it is so below.
The submersion minor there allows formal inversion in
its chosen variables, setting unused variables to zero.
Use the relative character increments, integral by the
monomial test above, and the ordinary differences. Agreement
on the separating coordinates gives agreement in the
field by Lemma~\ref{mx:sschart}. Hence the full Taylor map
is an integral substitution in the combined action.
By Proposition~\ref{mx:sstaylor} the strict closure of
the centre ideal is monomial there.

More generally on a log chart a normalized monomial
modification preserves log coordinates and changes the
Taylor variables by an invertible integral substitution.
Indeed adjoin the indicated term ratios, imposing their
linear inequalities on the old polytope. At a level
including all vertices of the resulting rational polytope
the saturated monoid consists of precisely the terms
nonnegative there. This follows by rational cone duality
and clearing denominators as in Theorem~\ref{mx:refine}.
For the empty polytope the parameter is inverted after
saturation. Otherwise the normalized chart is the
corresponding monomial chart, by the Laurent intersection
calculation of Lemma~\ref{mx:sschart} with \'etale pullback
and flat inclusion in the field. Split off the unit face
as in Proposition~\ref{mx:strata}. A basis change on the
full character lattice modulo the uniformizer is unimodular.
Use unit characters as ordinary invertible coordinates,
multiplying their relative rows by units. Then adapt
the ordinary coordinates on the smooth stratum by an
invertible matrix on differentials. These operations give
the invertible linear part even when the sharp rank falls.
This proves the required unit-radius condition on the
modified model. The same argument gives the log refinement
assertion for arbitrary term ratios on their domain of
definition.

Extension from an open uses Proposition~\ref{mx:formfinite}.
Membership is tested at generizations there, where every
old choice is available. The torus test preserves
homogeneity. For \(T_d\), normality of \(X\) and the
valuation test give \(f_*\mathcal O_{X_s}=\mathcal O_X\).
Coherence follows by the finite chart kernel calculation
in Proposition~\ref{mx:formfinite}. The upstairs generator
of \(s\) is multiplied by a unit series, so all these
membership tests preserve the coefficients. On a ratio
chart of denominator \(g\), take generators \(a\) of
\(J\). On the chart for \(g'\), multiplying \(a\) by a
high power of \(g/g'\) clears the denominators on the
overlap. Thus \(g^d a\) extends as required, simultaneously
on a finite cover. Finally a dominant normal model making
\(sT_d\) invertible makes both factors invertible and
then \(J\) invertible. Conversely the successive normalized
blowups do this. The universal property gives the asserted
identification, as in Lemma~\ref{fr:stability}.
\end{proof}

\subsection{Two seminorms and their centres}

A point \(w\) of the normalized tube consists of a
horizontal support and a real absolute value of its
residue field, extending the given one on \(k\), with
centre on \(X\). The maximal ideal of the centre is
detected by values below one. In local tests we also
allow the trivial restriction on \(k\). The value
\(|J|_w\) is the maximum on any finite list generating
the ideal there. For a word \(q\), meaning the torus
followed in order by one choice from each family at
the centre \(R\), define
\[
                  |f|_\eta=\max_\alpha |[U^\alpha]q(f)|_w
                              \qquad(f\in R).
\]
The variables of distinct blocks are disjoint. Define
the level class \([w]\) by agreement on the norms of
every stable ideal.

\begin{lemma}[The word and the cube]\ResultNode{The word and the cube}\label{mx:ssgauss}
The maximum gives a tube point \(\eta\) independent of
the word. It represents its own class, is the same for
all points in \([w]\), and determines that class.
All members preserve the support and centre ideals of
\(\eta\), and act with coefficient bounds at \(\eta\).

Use the following codimension bound \(m\). At each point
require \(\rho\ge n+j-m\) pairs \(f_i,g_i\) of elements
of \(R\) monomial at the centre of \(\eta\), whose word
series, divided separately by elements of their respective
maximum norms in the valued support field, have ratios
of reductions algebraically independent over its residue
field. The bound \(n+j\) always holds. Every bound persists
on stable models, on invariant opens and on cubes.

The normalized tube with the topology of all vertical
ideal norms is compact Hausdorff. The cubes obtained by
adjoining independent \(T_a,\pi^{N_a}/T_a\), \(N_a\ge1\),
and normalizing have the same \(n\) and \(j\) increased
by the number of variables. Projection together with
the log radii admits a unique continuous section over
the product with \(\prod_a[-N_a,0]\).
\end{lemma}
\begin{proof}
The coefficients of a section belong to one form by
including the section there and using the common field.
Their span is generated by finitely many by
Proposition~\ref{mx:formfinite}. Thus the supremum
is attained, and the multiplicative argument of
Lemma~\ref{mx:ssstable} gives a seminorm with horizontal
kernel and centre generalizing \(R\). This convention
of generalization refers to the point of \(R\) on the
scheme. Changes in one word block give integral
substitutions in both directions. Acting on their
coefficients by the other blocks keeps them integral,
so the maximum is unchanged.

For any coherent vertical \(I\) the ideal generated by
the word coefficients of its sections is coherent by
the same finite span test applied on a finite cover,
using the product rule to localize. It is the smallest
strictly stable ideal containing \(I\). Indeed in a word
with one repeated block move that copy next to its own
by the normalizing substitutions, change the member
if necessary and combine by the coaction law. This gives
only linear combinations over the local ring of old
coefficients, as in \cite[Lemma 4.8]{V}. The torus gives
homogeneity. The same calculation on one element proves
the coefficient bounds at \(\eta\), including after
localizing by its norm-one elements, and by its nonzero
elements for the support assertion. Thus \(\eta\) is
fixed by the construction. The norm of the enlarged ideal
at \(w\) is \(|I|_\eta\), and \(|I|_\eta=|I|_w\) for
stable \(I\) by passing to its strict closure.

Vertical ideal norms separate points. Use the complement
ideals of Proposition~\ref{mx:formfinite} plus \((\pi)\)
to detect affine neighbourhoods of the centre by norm
one. In a common chart extend \((f,\pi^a)\) by contraction
and let \(a\) tend to infinity to determine \(|f|\).
This proves the class assertion by the strict enlargements.
As in Lemma~\ref{fr:cube}, take the finite disjoint union
of spaces of bounded seminorms on the charts. Each is a
closed subspace of a product of copies of \([0,1]\).
Restriction of the ground norm gives closed conditions
and the ideal norms are continuous on each chart.
Their separation proves the stated compact Hausdorff
property. Proper modifications identical on the generic
fibre give homeomorphisms by the valuative criterion,
and restrictions to sublists of cube variables are
continuous by pullback of ideals. The inverse image by
the centre map of a closed subset of the special fibre
is open, by the strict inequality for its defining ideal.

For the codimension test one can choose normalizers
as actual maximizing coefficients evaluated in the
support field. Nonzero reductions of the denominators
permit clearing any common degree bound on the
exponents. Independence is equivalently the assertion
that each linear combination of the cleared products
with bounded coefficients, one of value one, has
coefficient norm one. Here attainment for these
combinations follows by lifting the finitely many
scalars to fractions at the horizontal support and
using finite coefficient spans. More explicitly, after
clearing the common horizontal denominator the vectors
of coefficients are evaluated at \(w\) from one form,
and a finite generating sublist gives the maximum.
For each finite test a nonzero finite minor witnesses
independence. Thus it persists under extension of the
support field. The empty list gives \(m=n+j\).
Under stable blowup the support is unchanged and a lifted
word restricts to the original one, so the new Gauss
centre dominates the old by separatedness. Monomials
remain monomial there and all witnesses persist.

Give each cube variable a new independent weight and
fix it under every old family. The two arrows extend
by adjoining the same pairs on both sides and normalizing,
using \'etale base change of integral closure
\cite[Tag \stacks{03GE}]{Stacks}. Keep the branches
through the sections as in Lemma~\ref{mx:ssstable}.
On log charts this is the product of the old polytope
with the intervals, by the term presentation in
Lemma~\ref{mx:sschart}. A new interval gives an additional
character or, at an endpoint, an invertible smooth
coordinate, in either case with a unit derivative in
the new torus direction. This proves the unit-radius
condition. Normalization in stages gives the simultaneous
normalized algebra by integrality. The weight assertions
are immediate from independent scaling. For the codimension
test add the pairs \(T_a,1\) normalized by themselves.
Their ratios are independent \(1+U_a\) in new variables,
and the old list still works by the minor test.

The Gauss extension on the valued support field with
the specified radii gives a lift, since boundedness passes
to integral closure. It is continuous on each chart since
after inverting \(\pi\) each section is a Laurent polynomial
and its value is the maximum of the term values. This
descends through the compact presentation of the tube and
commutes with restriction. Any different lift over one
base point has smaller value on some Laurent polynomial
over the support field. Clear denominators to make it a
section on a cube chart. The difference would persist on
a relative open set of the radius box for a continuous
section, since chart values there are uniform limits of
the tests \((f,\pi^a)\). But a strict drop requires a tie
between distinct exponents, confined to finitely many
proper affine hyperplanes.
\end{proof}

The level values at any point with support field \(L\)
span over \(\mathbf Q\) a space of dimension at most
\[
       1+\operatorname{trdeg}_k L-
           \operatorname{trdeg}_\kappa\widetilde L\ \le\ n+j+1,
\]
where \(\widetilde L\) is its valuation residue field.
Choose maximizing generators, then a list of quotients
whose log values are independent modulo \(\mathbf Q\).
These and lifts of any independent residues are algebraically
independent by grouping terms of a polynomial by quotient
exponent. The coefficient polynomials have the largest
coefficient norm by reduction, and the groups have distinct
norms since the ground log group is \(\mathbf Q\).
This bound is attained already for a cube over a point
with \(j\) independent log radii modulo \(\mathbf Q\),
of codimension bound zero.

\subsection{Control by the full Taylor map}

Call a centre \emph{good} when it has log coordinates.
On the good locus of \(X_s\), put \(D_i J\) equal to the
ideal of all full log Taylor coefficients through degree
\(i\) on the pullback of a vertical ideal \(J\), and
\(D J\) for all orders. With \(C_i(J)=|D_i J|_w\) put
\[
 B_J(r)=\sup_{\alpha,f\in J\mathcal O_{X_s,w}}
              |[U^\alpha]\tau f|_w\, r^{|\alpha|},
                 \qquad 0\le r\le1 .
\]
Here the subscript \(w\) on the ring denotes the centre.
We say \(s\) controls \(J\) at \(w\) if the centre is
good and \(B_J(1)=|J|_w\). Mutual control is equivalence
at \(w\).

\begin{lemma}[A common twist for all orders]\ResultNode{A common twist for all orders}\label{mx:sscoeff}
The ideals \(D_i J\) are intrinsic, coherent, and stabilize
at some finite \(h\) on the whole good locus. We have
\[
                    B_J(r)=\max_{0\le i\le h} C_i(J)r^i.
\]
This profile is unchanged by integral closure of \(J\).
For strictly stable \(J\) there are increasing strictly
stable ideals \(H_i\) on \(X\), constant from \(h\)
onward, with \(H_i\mathcal O_{X_s}=s^d D_i J\) there
for one \(d\ge1\). The ideal \(D J\) is monomial.
\end{lemma}
\begin{proof}
Under domination between good points the larger Taylor
map restricts on the smaller by an integral substitution
without constant term. Indeed take ordinary differences
and relative character differences as in
Lemma~\ref{mx:ssstable}. For the same centre one has
both substitutions, for a log refinement an invertible
substitution by the character calculation there.
Thus the ideals are intrinsic. They are computed on a
finite generating list by the product rule and commute
with localization. The available Taylor parameters in
each \'etale chart continue to compute them on the chart,
since passing to a face retains the unit-character rows.
Take a finite log cover by topological Noetherianity.
The series on each chosen list belong to a common
Noetherian form, giving the asserted stabilization and
formula. The profile is the maximum on generators of
a multiplicative seminorm by the weighted Gauss argument,
so is unchanged by integral closure. For individual
\(C_i\) this can fail. At \(x=0\) on the line, the ideal
\((x^2,\pi^2)\) gives \(C_1=|\pi|^2\), but the integral
element \(\pi x\) gives a first coefficient of norm \(|\pi|\).

Conjugate log translation by an old expansion acting
on coefficients and fixing its own parameters. The
conjugate is an integral substitution in the Taylor
variables, vanishing at zero in those variables, by
subtraction and division as above with parameters
retained. Indeed both the expansion and its formal
inverse multiply every monomial by a unit series.
Thus old actions on Taylor coefficients through order
\(i\) use only that order range on coefficients of
the old action. Strict stability of \(J\) proves
coefficient preservation of \(D_i J\), including for
the torus. The full ideal is preserved by log translation
itself by its two composition laws, hence monomial by
Proposition~\ref{mx:sstaylor}. Extend the finite list of
ideals by closure and apply Lemma~\ref{mx:ssstable} with
a common large \(d\), which preserves the inclusions.
\end{proof}

\begin{lemma}[Refining a control]\ResultNode{Refining a control}\label{mx:ssprincipal}
A stable log refinement of \(s\) makes \(J\) principal
wherever \(s\) controls the stable ideal \(J\).
Control is transitive and equivalent models give identical
truncated norms and profiles. For a finite list \(s_0,\dots,s_l\)
one can refine them by stable log refinements to have
identical centre rings for the new \(s_i,s_0\) wherever
the original pair was equivalent. Control of old ideals
by a pulled-back model on a cube is equivalent to control
below. All basic control rules and the gluing operation of
\S\ref{gl:patchsection} hold.
\end{lemma}
\begin{proof}
Use \(D\overline J\) on the good locus, extending and
twisting as in Lemma~\ref{mx:sscoeff} and retaining
\(s\) as a factor. This gives a log refinement by
Lemma~\ref{mx:ssstable}. At a controlled point a maximizing
old generator divided by the new monomial generator is
a unit. Thus \(J\) itself becomes principal. In particular
if \(t\) controls \(s\), such a refinement on \(t\)
dominates the centre on \(s\). Integral substitution
decreases the profile and each truncated norm while
log refinement preserves them, proving transitivity and
the equality assertions.

Refine \(s_0\) successively for all \(s_i\), obtaining
\(t\), then each \(s_i\) for \(t\). Where the original
pair was equivalent we obtain inclusions of centre rings
\(R\subset D\subset E\) on \(s_i,t\) and the refinement
of \(s_i\), respectively. Their composite Taylor change
has invertible linear part by log refinement. Both
matrices being square, the first therefore has unit
determinant in \(E\), hence in \(D\) by domination.
The full coefficient ideal of \(\bar t\) on \(R\)
extends to the one computed on \(D\) by inverse substitution.
There it is just \(tD\), since that ideal is principal
vertical. Thus \(D\) already principalizes the ideal
defining the refinement of \(s_i\), giving \(E=D\)
by the normalized ratio charts.

For cubes, normalizing after adjoining the ratio list
and the cube pairs is independent of the order of these
operations. In the product log chart the old Taylor
series ignore the extra variables, and passage to a
face has invertible change as above. Finally the Taylor
seminorm at radius one gives a point of the tube detecting
all bounds, since it fixes \(\pi\) and its centre
generalizes the given one. Apply the control argument
of Lemma~\ref{fr:cube} and the weighted sum of
Lemma~\ref{fr:glue}. These use only the single testing
point, the product rule, the common centre refinement
and the uniform boundary powers. All are available
here with the constant \(\pi\).
\end{proof}

\begin{corollary}[A sum with several weights]\ResultNode{A sum with several weights}\label{mx:ssweighted}
Take a nonempty finite list of stable models \(s_i\)
and stable weights \(A_i\). There is one stable model
equivalent at any given point to every \(s_i\) for
\[
      i\in E=\{i: |A_i|\ge|\pi|\max_j|A_j|\}
\]
provided these \(s_i\) are pairwise equivalent there
and each controls all the weights. With the hypotheses
on neighbourhoods the conclusions hold on neighbourhoods.
\end{corollary}
\begin{proof}
Use Lemma~\ref{mx:ssprincipal} on each \(s_i\) for
all \(s_j,A_j,A_j+\pi A_l\). Take the product of its
defining refinements to obtain \(S_i\), a log refinement
since the individual ideals are monomial at good centres.
Choose \(h>0\) with \((\pi)^h\subseteq S_i\) for every
\(i\), and use \(R=\sum_i S_i A_i^h\).
A maximizing summand has index \(k\in E\) by the choice
of \(h\). At the \(S_k\)-centre all weights and comparison
sums are principal, as are the \(s_i\) for \(i\in E\).
Hence that centre dominates the corresponding \(s_i\)-centres
and each \(S_i\) with \(i\in E\) becomes monomial there.
Choose \(j\) maximizing \(|A_j|\). For \(l\notin E\)
the sum \(A_l+\pi A_j\) is generated by \(\pi A_j\),
so \(S_l A_l^h\subseteq S_j A_j^h\). Thus \(R\) is
monomial there and the \(R\)-centre dominates this
centre by the maximizing product pivot as in
Lemma~\ref{fr:glue}. This gives the equivalences.
Nearby the active list can only lose entries by strict
exclusion of the others. Apply transitivity with any
surviving entry to obtain every required comparison.
\end{proof}

\begin{proposition}[Descent from the representative]\ResultNode{Descent from the representative}\label{mx:ssclass}
On each stable model, goodness of the centre, principality
of any stable ideal there and control of any stable ideal
are constant on \([w]\). One can keep a given simplex of
vertices in descent from the Gauss centre. On the model
there is a strictly stable vertical ideal \(\phi\) with
unit locus the good locus.
\end{proposition}
\begin{proof}
Let \(Z\) be a vertical centre and \(D=Z_{\mathfrak q}\)
the centre of its word representative. By attainment
\[
       \mathfrak q=\{f\in Z:\text{every word coefficient
                           of \(f\) belongs to }\mathfrak m_Z\}.
\]
We use the two projections of an actual \'etale
neighbourhood to compare these local rings. Choose a
common discrete level for the two arrows of each block
through the centre and any prescribed finite list. On
a common affine around the point restrict the arrows
to that affine on both sides, keeping the section.
Compose their correspondences in the order of the word
by fibre products, adjoining the other variables to each
arrow. Both projections of the result to the chart with
all variables adjoined are \'etale, and the completion
along the section represents the word by uniqueness of
formal lifting. We can use a single affine neighbourhood
of the section after shrinking. These constructions
descend to a sufficiently large level by the finite data
and Lemma~\ref{mx:ssseries}.

In this correspondence take the prime given by reducing
the section expansion into \(\kappa(Z)[[U]]\) and taking
its kernel. It is a generization of the residue point of
the section. Its local ring \(B\) receives flat local
maps from \(Z_E\) and \(D_E=(Z_E)_{\mathfrak q\cap Z_E}\)
at this level \(E\), by the two projections forgetting
the variables. The claimed second contraction follows
from the displayed test. Both maps are essentially smooth
as polynomial extension followed by \'etale localization.
If a finite ideal of \(Z\) is preserved by the word, its
two extensions agree in \(B\) once its generators have
been included in the level. Indeed coefficient membership
contracts by faithful flatness and the series automorphism
preserves the extended ideal in both directions by degree
recursion. Thus the two ideals agree in the completion at
the section along the variables, and hence at the section
by faithful flatness there. Localizing gives equality in
\(B\). There is no need for excellence of a general
discrete level in this comparison.

It follows by faithful flatness that such an ideal
contracts from \(D\), and has the same minimal number
of generators there as at \(Z\), by comparing the
dimensions after reduction at \(B\). For contraction
include any membership relation at a larger level.
In particular \(D\cap Z[1/\pi]=Z\) by the tests on
powers of \(\pi\). For a stable ideal \(J\) principal
in \(D\), its strict closure generates the same ideal
there by normality. Its pullback to \(Z\) is therefore
principal, say \((g)\). Dividing an integral equation
for \(g\) over \(JZ\) by its leading term gives
\(1\in g^{-1}JZ\), proving principality without assuming
strict stability of \(J\).

Suppose \(D\) has log coordinates. Each allowed term
divides a power of \(\pi\) there. Contract its principal
ideal to \(Z\). This ideal is finite by
Proposition~\ref{mx:formfinite} and preserved by the
word since monomials change by unit series. Thus the
contraction is principal. Express each character as a
ratio of terms and replace both by generators of their
contractions. The characters so obtained differ by
units of \(D\) and belong with their inverses to \(Z[1/\pi]\)
because the contractions contain powers of \(\pi\).
Every allowed term with these new characters belongs to
\(Z\) by the intersection just proved, and strict terms
remain nonunits.

Take a large level containing these characters, the
original log chart at \(D\), the vertex constants and
the comparing units. In \(Z_E\) use the ideal of the
strict terms at this level, generated by a finite term
list including its uniformizer. It is preserved since
each term divides a power of the uniformizer. In \(D_E\)
it cuts out the regular stratum. By the common essentially
smooth local comparison over \(B\) its quotient in \(Z_E\)
is regular too. Indeed regularity ascends along the
second map by regularity of its closed fibre and flatness,
then descends by faithful flatness along the first.
The residue quotient over \(V\) is the same since the
least coefficient for each exponent occurs at the level
and in degree zero we kill all small constants. This
local regular domain has the same fraction field as the
stratum at \(D_E\), by localization. Its regular parameters
and a separating residue basis therefore have lengths
summing to the old stratum dimension as a variety.
Lift them to \(Z\) to obtain the coordinates with
unchanged vertices. In the other direction a log chart
gives coordinates at all its generizations by the face
description. A simplex restricts to a simplex on any
active face.

This comparison applies on any stable model. Indeed
Lemma~\ref{mx:ssstable} identifies norms of strictly
stable ideals on it with quotients by powers of the
model norm. For arbitrary stable ideals use their
closures. Thus points of the original class stay in one
class on that model. For control apply
Lemma~\ref{mx:sscoeff} to the strict closure of the
test ideal. On the good locus, both its value and its
full coefficient norm are constant on the class by
the same twist comparison.

Finally choose a coherent ideal cutting out the closed
bad locus and include \((\pi)\). Take its strict word
enlargement in Lemma~\ref{mx:ssgauss}. If \(Z\) is bad,
choose a normalized field valuation centred there by
Proposition~\ref{mx:formtest}. Its Gauss centre is bad
by what was just proved. The starting ideal there is
proper, so the enlarged ideal has norm below one at
\(Z\). This gives the desired \(\phi\).
\end{proof}

The restriction to strictly preserved ideals for contraction
and generator counts cannot be suppressed. On the affine
three-space over \(V\) use the additive family of radius
\(\pi\) translating \(x,y,z\) by \(\pi U_1,U_2,U_3\)
and the trivial torus. At the valued origin the two
centres are defined by \((\mathfrak n,x,y,z)\) and
\((\mathfrak n,x)\). The ideal
\[
                   J=(\pi^2,x^2,\pi xy,\pi xz)
\]
is stable since its coefficients lie in
\((\pi,x)^2\subseteq\bar J\). But \(\pi x\) belongs to
\(JD\cap Z\) and is absent from \(JZ\).
There are four minimal generators at \(Z\), three at \(D\),
by the monomial test at a level with parameter \(\pi\)
and faithful flat local extension.
\clearpage
\section{Neighbourhoods of vertical strata}\label{mx:ssvertical}

The first change from pointwise control to control on a
neighbourhood uses the residue \emph{field} theorem.
The obstacle is that a point of a tube can have a good
centre even when arbitrarily close points have centres
outside the good open. Indeed the condition that the
centre lie in a Zariski open is closed on the tube.
We will arrange good charts on the entire closure of
each relevant stratum.

\begin{theorem}[Neighbourhood refinement]\ResultNode{Neighbourhood refinement}\label{mx:nearbound}
For stable \(s,J\) there is one stable \(s'\) such that
at every normalized point where \(s\) controls \(J\),
\(s'\sim s\) and \(s'\) controls \(J\) on a neighbourhood
of that point.
\end{theorem}

\subsection{The normal residue model}

Work first at a large discrete level with parameter \(\varpi\).
Take the level data for a frame and a good open \(G\)
containing its generic fibre. Use a form of an invariant
open \(Y\) on a stable modification unchanged over \(G\).
We take the level large enough to have actual log charts
on the good opens in use. Suppose \(\xi\) is the generic
point of a vertical stratum there and let \(Z\) be its
closure in \(Y\), with reduced ideal \(I\). This ideal
is strictly preserved. At \(\xi\) the maximal ideal is
generated by nonunit monomials, and each principal term
ideal is preserved since its generator divides a power
of \(\varpi\). Contract to any chart meeting \(Z\).
The torus is included in this argument.

We use invertible strictly stable vertical ideals
\(\phi\subseteq\sigma\) on \(Y\) with the following
properties.
\begin{itemize}
\item The unit locus of \(\phi\) is the old open over
\(G\), containing \(\xi\). On \(Z\) there, every nonunit
monomial at the point vanishes at \(\xi\).
\item Where \(\sigma\) is proper there are log charts.
At points of \(Z\) where \(\phi\) is proper, every
family radius is a nonunit.
\end{itemize}
In these hypotheses a monomial is any divisor of a
power of the parameter. We use bars for reduction at
\(\xi\), with values in \(K'=\kappa(\xi)\), and primes
for pullback to \(Z^\nu\), its normalization.

\begin{lemma}[Restriction to the residue ground]\ResultNode{Restriction to the residue ground}\label{mx:resframe}
On \(Z^\nu\) the reduced families and torus give a frame
over the perfect field \(\kappa\) as in
Corollary~\ref{fr:Vframe}, with boundary \(\phi'\).
Strict preservation passes to extended images of ideals
and to inverse images taken on all normalization branches.
\end{lemma}
\begin{proof}
On each affine meeting \(Z\) take its image in \(K'\)
and the finite normalization there. The given actions
preserve \(I\) and thus act on \(K'\) and the image.
A normalized element has series integral over the
normalized power series ring and lying in its fraction
field. This gives preservation by normality as in
Lemma~\ref{mx:ssstable}. The torus grading descends to
the quotient and extends to normalization. The boundary
has nonzero image since \(\phi\) is a unit at \(\xi\).

To keep both \'etale arrows, their extended ideals of \(I\)
agree near the section by strict preservation in both
directions in the section completion, followed by
faithfully flat contraction. Reduce by this common ideal
and normalize. By \'etale compatibility of normalization
these are the two base changes to the normalized residue
charts. Use the component through the section as in
Lemma~\ref{mx:ssstable}, for every member separately.
Over radius zero the residue extensions stay trivial.
In descending the original arrows to the level, this last
property on a vertical locus is unchanged since each
vertical prime and its residue field correspond exactly
by Lemma~\ref{mx:forms}. All commutations and invertible
changes specialize. Even if a substitution was only given
over \(V\), its coefficients at the lifted special point
reduce in the corresponding special local ring since
the special fibre is unchanged. The inverse determinant
remains a unit. We need only finitely many coefficients
in each degree.

On \(Z\) off \(\phi\) the face prime at a point is
precisely \(I\) locally. Indeed the first hypothesis
ensures that no transverse term becomes a unit at
\(\xi\). The description of the prime follows from
Proposition~\ref{mx:strata}. The quotient there is
smooth, so the normalization is trivial. A radius with
nonzero image must be a unit there by the same hypothesis,
hence divides a power of the new boundary locally.
The other possible radius is zero, allowed on the field
frame. If the radius is a unit, the second hypothesis
puts us off \(\phi\). In the full minor upstairs use
these log coordinates, possible by invertible changes
of variables. Delete the character rows and reduce the
ordinary and residue rows to the face. They remain
independent. This proves submersivity there, the ground
being perfect. Thus all the hypotheses in
\cite[Definitions 4.5--4.6]{V} hold. The assertion on
images now follows by the product rule, that on inverse
images by testing in every branch where every original
member lifts. The inverse image is coherent by the
kernel description using the finite direct image.
\end{proof}

At \(\xi\) write \(P_0\) for the sharp characteristic
monoid of Proposition~\ref{mx:strata}. In its group
\[
       M=\mathbf Z q_0\oplus\mathbf Z^r,\qquad
       q_0=[\varpi],\qquad r+\operatorname{trdeg}_\kappa K'
                              =\operatorname{trdeg}_k K ,
\]
choose multiplicative representatives \(x(q)\) as
fractions of monomials, with \(x(q_0)=\varpi\).
The splitting uses the height-one rays, and the dimension
follows from the smooth stratum at its generic point.
Define \(H_q\), for \(q\in P_0\), by imposing on regular
functions at least the orders of \(x(q)\) along all
vertical components through \(\xi\). On \(Z^\nu\)
let \(D_q\) be the fractional module generated by
\(\overline{h/x(q)}\) for local \(h\in H_q\). Indeed
\(H_q\mathcal O_\xi=x(q)\mathcal O_\xi\) by the normal
height-one test.

\begin{lemma}[One list of fractional ideals]\ResultNode{One list of fractional ideals}\label{mx:resideals}
For any finite list of \(q\)'s there is a strictly stable
ideal \(\mathfrak a\) on \(Z^\nu\), supported as centre on
\(\phi'\), with regular normalized blowup \(T\), strict
crossings on the boundary and all indicated \(D_q\)
invertible on \(T\). We may require \(\mathfrak a\)
monomial wherever \(\sigma'=\phi'\).
\end{lemma}
\begin{proof}
Each \(H_q\) is coherent by its finite symbolic power
conditions and contains a parameter power. At each tested
prime an expansion multiplies a local parameter by a
unit series. Indeed it preserves that localization and
fixes the constant which there is a unit times a power
of the parameter. The divisibility test in the normal
power series ring gives the assertion. Thus \(H_q\)
is strictly stable. It is monomial at log points by the
simultaneous order calculation in Proposition~\ref{mx:strata}.
On \(Z\) off \(\phi\) the characteristic monoid at the
point is the one at \(\xi\) by the first hypothesis.
Thus \(H_q\) is principal there. For generators \(q_i\ne0\)
of \(P_0\), the \(H_{q_i}\) lie in \(I\) and sum to
\(I\) there.

Finite local generators give generators of \(D_q\),
at least one with nonzero fractional residue. For a
member \(\tau\) put \(U=\overline{\tau(x(q))/x(q)}\).
The induced action takes \(D_q\) into \(U^{-1}D_q[[X]]\)
and \(D_q^{-1}=(\mathcal O:D_q)\) into \(U D_q^{-1}[[X]]\).
Indeed multiply the transformed inverse section divided by
\(U\) by \(U\tau'(d)\) for each \(d\in D_q\). The latter
has coefficients in \(D_q\) with constant \(d\). Induct
on degree using integrality of the product. Hence the
integral ideal \(\Delta_q=D_qD_q^{-1}\) is strictly stable,
and is the unit ideal off \(\phi'\).

Where \(\sigma\) is proper, \(I\) is a prime face ideal
of the log chart by contraction from \(\xi\). The face
quotient is normal and \(\phi'\) is a surviving term up
to a unit. Every surviving term divides a power of it
locally, since it is a unit off \(\phi'\) by the first
hypothesis. Thus this quotient is log regular for the
induced boundary. Up to a common fractional factor,
\(D_q\) is generated by Laurent terms on the face.
Indeed divide its contributing term generators by any one
with nonzero fractional residue. Their exponent differences
lie in the face group since their classes at \(\xi\) agree.
The inverse module is the intersection of the corresponding
inverse principal modules, again generated by terms by
the facet inequalities and flat \'etale pullback. Thus
\(\Delta_q\) is monomial there.

Apply relative resolution over \(\kappa\) by
Corollaries~\ref{fr:Vframe} and~\ref{gl:fullLU}, with
target \(\prod_q\Delta_q\), initial model the identity,
comparison ideals \(\sigma',1\), and thresholds
\(\exp(-1)<1/2\). The input holds on \(|\sigma'|<1\)
by monomiality, which bounds the Taylor norm even for
a nonprincipal target. Use Lemma~\ref{fr:compare} to
principalize the target where controlled and then the
toric refinement after Lemma~\ref{fr:stability}. This
covers every boundary point by the link, and gives the
regular crossings model \(T\). Every fractional factor
becomes invertible since their product is invertible,
without commuting formation of the inverse with pullback.

The refinements preserve equivalence where the initial
model was retained. On the open \(\sigma'=\phi'\)
the norm on the link is \(\exp(-1)\), so the resulting
ideal there is controlled by the identity. Thus its
full Taylor coefficient ideal has the same norms on
all centred valuations, by rescaling and by the unit
test off the boundary. Their integral closures agree.
By Lemma~\ref{fr:finite} the full coefficient ideal is
monomial. Its closure is monomial too by stability under
full Taylor translation. Use this strict closure of
the model ideal for \(\mathfrak a\).
\end{proof}

Take the inverse image \(J_0\) on \(Y\) of
\[
                     (\phi')^s\overline{\mathfrak a^d}
\]
for large \(s,d\ge1\). This contains \(I\), is strictly
stable by Lemma~\ref{mx:resframe} and is a unit off
\(\phi\). The ordinary \(J_0\)-charts, reduced at \(\xi\)
where the denominator survives, give precisely the
fraction charts on \(T\). Indeed for an affine residue
algebra \(A\) with finite normalization \(B\), and local
generator \(b\) of the boundary, \(A[1/b]\) is normal.
Take \(b^{s-1}B\subseteq A\) uniformly and apply
Lemma~\ref{gl:normal} to \(\mathfrak a\).
The module therefore lies in \(A\) and on division by
any nonzero denominator of its list the ratios include
\(B\). They give precisely the asserted normalized
modification there. In particular if \(j\) is this
denominator lifted to \(Y\), then \(\bar j\) is a unit
times a product of \emph{positive} powers of all boundary
parameters at the resulting point of \(T\). It is divisible
by \(b\) and divides a power of \(b\).
Where \(\sigma=\phi\) at a log point the ideal \(J_0\)
is monomial. This is immediate outside \(Z\), and on
\(Z\) follows by lifting the residue terms and including
the prime face ideal, using that integral closure of the
residue term ideal stays monomial.

\subsection{Rescaling the transverse monomials}

Choose nonzero generators \(q_1,\ldots,q_l\) of \(P_0\).
Write each of the last \(r\) basis vectors of \(M\) as
an integral combination of \(q_0,\ldots,q_l\), retaining
\(q_0\) for the first. Substitution in \(q_i\) gives
relations
\[
  q_i=\sum_{a=0}^l c_{ia}q_a,\qquad
  b_i=q_i+\sum_a c_{ia}^-q_a=\sum_a c_{ia}^+q_a .
\]
Use \(q_i,b_i\) for \(1\le i\le l\) as the finite list
in Lemma~\ref{mx:resideals}. In products involving the
index zero we use \((\varpi)\) itself.

\begin{proposition}[Vertical dilatation]\ResultNode{Vertical dilatation}\label{mx:vert}
There exist constants \(c_1,c_2,m\ge0\) determined by
these data such that the following construction works.
Choose integers \(A,D_i\) and an integral linear form
\(\ell:M\to\mathbf Z\) satisfying
\[
 \begin{split}
 A&\ge\max(c_1+1,c_1+m,c_2),\\
 \ell(q_i)&\ge A+c_2+m,\qquad D_i\ge\ell(q_i)+m.
 \end{split}
\]
With \(N=\max_i D_i\), put
\[
             J=J_0\Big(J_0^N+I J_0^{N-A}
                              +\sum_i H_{q_i}J_0^{N-D_i}\Big).
\]
This strictly stable ideal is a unit wherever \(\phi\)
is, and is monomial at all old log points with
\(\sigma=\phi\). Every point of the closure of \(\xi\)
on its normalized blowup has an \'etale monomial chart
at the discrete level, now allowing rational vertex
orders. The corresponding points of the normalized blowup
over \(V\) have log coordinates.
\end{proposition}
\begin{proof}
The stability and monomial assertions follow from those
for the summands. We give the uniform estimates needed
to obtain the charts.

\paragraph{The first two sets of fractions.}
Let \(R'\) be a local ring on the indicated closure with
old centre \(R\). In terms of rings \(R'\subseteq
\mathcal O_\xi\). Both factors of \(J\) are principal
there. Take \(j\in J_0\) generating the first. A generating
summand for the second must remain a unit at \(\xi\).
Thus it comes from \(J_0^N\) and \(j^N\) generates.
Consequently \(R'\) is a localization of the normalization
of
\begin{equation}\label{mx:vertchart}
         R[J_0/j,\ I/j^A,\ H_{q_i}/j^{D_i}\ (1\le i\le l)] .
\end{equation}
Use \(B_0,B_1\) for the localizations at the induced
centres after adjoining just the first, then the first
two sets of fractions. The image of \(B_0\) by reduction
is a local ring \(T_0\) of \(T\).

For \(H=H_q,\ x=x(q)\) on the list, or \(H=R,\ x=1\),
let \(D\) be the kernel of \(h\mapsto\overline{h/x}\)
on \(H\). On an affine meeting \(Z\) this is a finite
submodule localizing at the points of \(Z\). Off \(J_0\)
we have \(D=I H\). Indeed this is automatic outside
\(Z\). On \(Z\), the unit condition on \(J_0\) forces
\(\phi\) a unit by the conductor factor and lying over,
so \(H\) is generated by one lift with nonzero fractional
residue. Thus a uniform power of \(J_0\) takes \(D\)
into \(IH\). Artin--Rees \cite[Tag \stacks{00IN}]{Stacks}
for \(D\subseteq H\) gives, after increasing \(c_1\),
\[
          D\cap J_0^{n+c_1}H\subseteq J_0^n IH
                         \qquad(n\ge0).
\]
Use one constant on a finite affine cover and the finite
list of modules. Padding the numerator of a fraction
in \(HB_0\) by powers of \(j\), up to a unit from
localization, now gives
\[
 \{f\in HB_0:\overline{f/x}=0\}
      \subseteq j^{-c_1} I H B_0
      \subseteq j^{A-c_1}P_1 H B_1,\qquad
                     P_1=(I/j^A)B_1 .
\]
Indeed a numerator in \(J_0^{n+c_1}H\) over \(j^{n+c_1}\)
lies in the displayed intersection if the residue vanishes.

The new fractions in \(B_1\) vanish at \(\xi\) and hence
are in the maximal ideal at the centre. A localized
denominator still has unit constant part there.
The estimate for \(H=R\) therefore gives \(B_1/P_1=T_0\).
Lift the boundary parameters to \(z\) in \(B_0\).
Since \(\bar j\sim\bar z^\mu\) with every \(\mu_i\ge1\),
where \(\sim\) here means equality up to a unit, the
error estimate in \(jP_1\) yields \(j\sim z^\mu\)
already in \(B_1\).

For each \(q\) choose \(h_q\) from a fixed finite list
in \(H_q\) so its fractional residue generates \(D_qT_0\).
Every other generator differs from a \(B_0\)-multiple by
an element of the estimated kernel. Thus \(H_qB_1=h_qB_1\)
by Nakayama. More precisely if \(h\in H_q\) and
\(\overline{h/h_q}\sim\bar z^\alpha\) with
\(0\le\alpha_i\le m\), then \(h/h_q\sim z^\alpha\)
in \(B_1\). Lift the comparing unit. The difference after
division by \(h_q\) belongs to \(j^{A-c_1}P_1\), and
\(z^\alpha\) divides \(j^m\), proving the assertion if
\(A-c_1\ge m\).

\paragraph{The lattice errors.}
Use \(h_i=h_{q_i},\ h_0=\varpi\) in the chosen expressions
for the basis to define multiplicative representatives
\(X:M\to K_E^\times\), with \(K_E\) the field at the
chosen level. Both
\[
       L_i=h_i\prod_a h_a^{c_{ia}^-},\qquad
       U_i=\prod_a h_a^{c_{ia}^+}
\]
belong to \(H_{b_i}\). Each corresponding product ideal
\(B\), obtained by using \(H_{q_a}\) or \((\varpi)\),
satisfies \(J_0^c H_{b_i}\subset B+I H_{b_i}\) for
some uniform \(c\). Indeed off \(J_0\) the inclusion
without the power follows from the identical monomial
orders on \(Z\), and is automatic outside \(Z\).
Dividing by \(h_{b_i}\) in \(B_1\) and reducing shows
that both ratios by this generator divide \(\bar j^c\)
in \(T_0\). They are units times nonnegative boundary
powers. Fix \(m\) to bound these powers before choosing
\(A\). This is possible since each nonzero residue ratio
is from fixed finite lists of functions, and all orders
are taken along the finitely many components on \(T\).
For a given ratio use the components at which it is
regular generically. The preceding lifting estimate for
these two ratios now gives
\[
                 h_i\sim X(q_i)z^{\nu_i},\qquad
                            |(\nu_i)_j|\le m
\]
by division of \(L_i\) by \(U_i\).

\paragraph{The intermediate chart.}
Choose \(c_2\) with \(J_0^{c_2} I\subseteq\sum H_{q_i}+I^2\)
by the equality along \(Z\) off \(J_0\) and coherence.
Set
\[
                w(q)=X(q)z^{-\ell(q)\mu}.
\]
In the following two comparisons the remaining exponents
are nonnegative by the asserted bounds:
\[
 \begin{split}
 w(q_i)&\sim (h_i/j^{D_i})z^{(D_i-\ell(q_i))\mu-\nu_i},\\
 h_i/j^{A+c_2}&\sim w(q_i)z^{(\ell(q_i)-A-c_2)\mu+\nu_i}.
 \end{split}
\]
The first puts the \(w(q_i)\) in \(R'\). Adjoin them
to \(B_1\) and localize at the induced centre, giving
\(B_2\). They vanish at \(\xi\), so the reduction still
has image \(T_0\). Its kernel is generated by the \(w(q_i)\)
alone. Indeed divide the inclusion for \(j^{c_2}I\)
by \(j^{A+c_2}\) and use the second comparison to get
\[
        P_1 B_2\subseteq(w(q_i):i)+j^{A-c_2}(P_1B_2)^2 .
\]
Nakayama applies since \(P_1\) is in the maximal ideal,
even for \(A=c_2\).

With \(a\) boundary parameters \(z\), the monoid of our
chart terms \(X(q)z^\beta\) is the integral shear
\[
                     q\in P_0,\qquad \beta+\ell(q)\mu\ge0
\]
of \(P_0\oplus\mathbf N^a\). Its parameter vector
\((q_0,0)\) is interior since \(q_0\) is interior and
\(\ell(q_0)>0\). Thus the facet inequalities can be
scaled to give rational rows of height one. In the
term algebra take integer coefficient orders satisfying
these rational inequalities. It is normal by the Laurent
intersection argument of Lemma~\ref{mx:sschart}.
Complete \(z\) on \(T_0\) to regular parameters by \(y\)
and choose a separating residue basis \(W\), lifting
them to \(B_0\). The nonunit terms and \(y\) generate
the maximal ideal of \(B_2\) by the kernel calculation.
The number of coordinates
\[
         r+a+\#y+\#W=r+\operatorname{trdeg}_\kappa K'
                            =\operatorname{trdeg}_k K
\]
gives independence and \'etaleness by the differential
argument of Lemma~\ref{mx:sschart}, which at a discrete
level used only normality of the term algebra, the residue
test and this count.

The remaining fractions in \eqref{mx:vertchart} are
Laurent terms times units by the first comparison.
Adjoin them and saturate. The enlarged cone cannot
contain the negative parameter vector since \(R'\)
still has \(\varpi\) a nonunit, and the parameter stays
interior. Its dual therefore has a nonempty compact
rational section at height one. The saturated monomial
chart gives \(R'\) by the same two inclusions as in
Theorem~\ref{mx:refine}, using normality and localization
at the chosen centre. This local presentation spreads
by finite presentation.

For the assertion over \(V\), take any point of the
normalized blowup over this closure. Its contraction is
one of the discrete normalized charts by
Proposition~\ref{mx:ratios}. After extending constants
and normalizing again the rational rows have the same
description with \emph{all} allowed coefficients. Indeed
first take a further level clearing their denominators.
The extra terms have powers in the extended monoid by
clearing that common denominator, the saturated algebra
is normal by the Laurent test, and flat \'etale pullback
embeds in the extended form field. From this level on the
charts extend by scalars, so Lemma~\ref{mx:sschart} and
the face calculation give the assertion.
\end{proof}

In particular the extra separation of exponents can be
bounded independently of \(A\). For a fixed integral
\(\lambda\) positive on all \(q_i\), take
\(l_*=\min_i\lambda(q_i)\), choose
\(\ell=\lceil(A+c_2+m)/l_*\rceil\lambda\) and put
\(D_i=\ell(q_i)+m\). Then
\(N=A\max_i\lambda(q_i)/l_*+O(1)\).

\subsection{Processing the strata}

\begin{proof}[Proof of Theorem~\ref{mx:nearbound}]\SeparateProof{mx:nearbound}
We first solve the problem for the identity and the unit
test. Choose \(\phi\) with the good open \(G\) of
Proposition~\ref{mx:ssclass} as its unit locus. Blow it
up with normalization so that it becomes invertible,
without changing \(G\). The finitely many vertical stratum
points of \(G\) are given by Proposition~\ref{mx:strata}
at a common large level. All subsequent modifications
will be unchanged over \(G\). Order these points with
specializations first. We maintain log coordinates on
the entire closures of the processed points on the current
model over \(V\).

At each step choose a large level for the current model,
the designated open, the log charts on the good locus,
the chain and the ideals already in use. This is possible
by Lemmas~\ref{mx:forms}, \ref{mx:sschart},
\ref{mx:ssseries} and the common field condition.
Strict preservation descends by contraction for finite
generators. In particular this works for every original
member at every chart where it is used, with comparisons
on the residue charts as in Lemma~\ref{mx:resframe}.
On increasing the level, the special fibres correspond
with unchanged residue field, and the strata on \(G\)
correspond by the power test in Theorem~\ref{mx:refine}.

Use the product \(B\) of the reduced closure ideals of
the processed strata at this level, extended to \(V\),
with the empty product one. The use of a level here
gives finite ideals even for a nondiscrete valuation.
Each closure ideal is strictly preserved by contraction
from the stratum and is monomial at log points by the
face calculation. The same is true of \(\phi\) there
because it is principal vertical. Normalize the blowup
of \(B+\phi\) and use the invariant opens
\[
        Y_+=\{\phi\subseteq B\},\qquad
        Y_-=\{B\subseteq\phi\}.
\]
They cover since the sum is principal. Every point of
\(Y_-\) has log coordinates. Indeed below it either
\(B\) is proper, giving a processed closure, or \(\phi\)
is a unit, and the change was monomial. No point of
a processed closure belongs to \(Y_+\), since its generic
point has \(B\) proper and \(\phi\) a unit. The next
stratum \(\xi\) belongs to \(Y_+\) by the chosen order.

On \(Y_+\) use \(\sigma=B+\phi\), which equals \(\phi\)
on the overlap. Where \(\sigma\) is proper we lie over
a processed closure and still have log coordinates.
Enlarge the level as necessary to realize these charts
and opens. On the closure of \(\xi\) off \(\phi\),
a nonunit monomial failing to vanish at \(\xi\) would
give at that point a face stratum strictly specializing
\(\xi\), already processed. This is excluded on \(Y_+\).
A unit family radius would imply membership of the
image in the original good open, hence \(\phi\) a unit.
Thus the hypotheses of Proposition~\ref{mx:vert} are
satisfied on the level form of \(Y_+\).

Extend the constructed ideal by scalars there and by
schematic closure over the whole model. It is strictly
stable by Lemma~\ref{mx:ssstable}. It is the unit ideal
above \(G\), because this condition holds on \(Y_+\)
above \(G\) and membership is tested at generizations.
On \(Y_-\) it is monomial. Indeed at a log point of
this open the full Taylor expansion preserves every
localization at a generization in the overlap and
multiplies each monomial there by a unit series by the
divisibility test of Lemma~\ref{mx:ssstable}. It therefore
preserves the contraction, which is monomial by
Proposition~\ref{mx:sstaylor}. This avoids any exchange
of infinite intersections and scalar extension.
Now the normalized blowup preserves the old log charts
on \(Y_-\) up to monomial refinement and supplies them
on the closure of \(\xi\) by Proposition~\ref{mx:vert}.
For the latter assertion every point of that closure
specializes the unchanged generic point, hence contracts
into the corresponding closure at the level. This proves
the induction.

By composition obtain one stable model ideal \(a\)
whose modification is the identity over \(G\), with the
ideal a unit there. At a normalized point with old centre
in \(G\), its vertical stratum point in \(G\) has closure
containing this centre on the final model. The centres
lying in that closure form a tube neighbourhood, by
the strict inequality for its defining ideal, which
one may take extended from the level. The whole
neighbourhood now has good centres, and \(a\sim1\)
at the old point. This is simultaneous at all such
points.

For general \(s,J\) first take the principalizing
refinement \(s_1\) of Lemma~\ref{mx:ssprincipal}.
Pass to \(P_1=s_1 J\). Its normalized blowup is the
successive modification, since on a ratio chart for
\(fg\) the ratios include \(s_1/f,J/g\), and products
of these generate the same ring before normalization.
Thus at every old controlled centre the last step is
trivial and \(P_1\sim s_1\sim s\).
Apply the just-proved assertion on \(X_{P_1}\).
Compose by Lemma~\ref{mx:ssstable} so the resulting
stable \(s'\) pulls back there to \(P_1^d a\) for
some \(d\). At the indicated points \(a\) is a unit
and \(P_1\) principal, so \(P_1\) controls \(s'\).
The reverse bound holds by domination and principality.
The new good neighbourhood principalizes \(J\) throughout
because the modification factors through \(X_{P_1}\).
This proves both conclusions.
\end{proof}
\sectionbreakifneeded
\section{Slicing a valued cube and adjoining a~ball~action}\label{mx:sswall}

\subsection{Contraction through a character modification}
Fix a projection \(p\) forgetting \(T,\pi^N/T\) and \(M>0\).
The wall for two stable ideals \(a,b\) below is the equality
\[
                     |a|=|T|^M |b|.
\]
A stable model \(\Xi\) upstairs detects this wall at a point
if equality holds and \(\Xi\) controls both lifted ideals.
The problem in restricting a model to the wall is that
its local ring, even when good, need not have a good
degree-zero subring. We use the character modification of
\cite[\S7.1]{SS}.

\begin{lemma}\ResultNode{Lemma}\label{mx:ssquotient}
On the open on \(X_\Xi\) where \(a=(f),\ b=(g)\) and
\(u=T^Mg/f\) is a unit, blow up with normalization
\[
                 W=\prod_{l=0}^{M-1}W_l,\qquad
 W_l=(hT^l:h\in K,\ hT^l\text{ regular}),
\]
where \(K\) denotes the field below. This is the restriction
of a stable modification of the whole cube. There is a
stable model \(r\) below such that each resulting local ring
on this open contracts to a local ring on \(X_r\) with
\(a,b\) principal, and is itself a local ring on the model
\(p^*r(a+T^Mb)\). Over good points of the open both local
rings are good.
\end{lemma}
\begin{proof}
Choose \(f,g\) from homogeneous lists on their generation
loci. On a homogeneous affine the last degree \(l\) piece
generates \(W_l\). Indeed a homogeneous fraction regular at
a point admits a homogeneous denominator \(c\) missing that
point since the ideal of denominators is graded. For \(c\)
of last degree \(d\), multiply both entries by
\(c^{M-1}u^{-d}\) to have denominator of degree zero.
On a finite list of algebra generators extract all \(M\)-th
powers from products, correcting each by a power of \(u\)
to have degree zero. Finitely many bounded exponents remain,
each with a unique adjustment by \(u\) to degree \(l\).
This proves coherence. Each ideal contains \(T^l\) and is
strictly stable since the old families act on \(K\) and
fix \(T\). Use Lemma~\ref{mx:ssstable} to extend and compose.
Denote by \(J\) the strict closure of the resulting model
ideal on the initial cube.

For the contraction, first take the base model
\(ab(a+b)(a+\pi^{MN}b)\). Every ring under consideration
maps to the open where \(h=f/g\) and \(\pi^{MN}/h\) are
regular, since \(h=T^M/u\). Over an affine \(C\) there
put
\[
       B=\operatorname{Nor}_{K(T)} C[u,u^{-1}],
                              \qquad T^M=hu.
\]
Both cube entries are integral over the Laurent algebra,
so this is precisely the normalized chart obtained by
adjoining both ratios of the summands of \(a+T^M b\).
We may calculate the rings in question by normalized
blowup of \(JB\). Indeed adding the extra base ratios
and \(u^{\pm1}\) to the original charts of \(J\), then
normalizing and localizing at the same points, leaves
each local ring unchanged because it is normal and
already contains these fractions.

The zero piece \(B_0\) equals \(C\) by intersection with
\(K\) and normality. Each piece is finite over \(C\) by
the bounded exponent argument. Set \(H=((JB)^M)_0\).
This ideal is coherent, commutes with restriction and is
strictly stable by transport of the chain on the normalized
ratio chart. For homogeneous generators \(z_i\) of \(JB\)
of last degrees \(d_i\), put \(b_i=z_i^M u^{-d_i}\).
Then
\[
          (b_i)\subset H\subset\overline{(b_i)},\qquad
             \overline{HB}=\overline{(JB)^M}.
\]
In fact the \(M\)-th power of each degree-zero product
of \(M\) generators with a compensating coefficient is
a product of \(M\) of the \(b_i\) times an element of \(C\).
In \(B\) one can correct arbitrary \(M\)-th powers of the
generators by units. Over the normalization of
\(C[b_j/b_i:j]\) the chart of \(z_i\) is the normalization
after adjoining \(u^{\pm1}\), since
\((z_j/z_i)^M=(b_j/b_i)u^{d_j-d_i}\).
Its localized intersection with \(K\) is the corresponding
localization of that base chart by the degree-zero
denominator calculation. This works for arbitrary primes.
Extend \(H\) and compose on the base by
Lemma~\ref{mx:ssstable} to get \(r\). The description
over this last zero chart identifies the required
upstairs local ring on \(p^*r(a+T^M b)\).

To apply the torification argument of
Proposition~\ref{mx:torify}, choose a discrete level
containing the homogeneous presentations, the unit \(u\),
the original log chart with all its vertices and the
finite lists defining the two normalized charts just
constructed, including their fraction expressions and
monic equations. By contraction to form fields the
normalizations persist at every higher level. The gradings
are direct so weight pieces and their generating lists
commute with these extensions. The chart of
Lemma~\ref{mx:sschart} at the level is log regular for
the reduced special fibre, by its saturated monoid
presentation and smooth stratum. One can work on a
saturated affine neighbourhood in this locus. Indeed
the torus translates of the log regular open give an
invariant open, and from its complement ideal one may
choose a homogeneous \(c\) missing the point and invert
\(c^M u^{-\deg c}\). Equivalently one can make this
choice over \(V\) and include the resulting finite open
cover by translates in the descent.

The proof of Proposition~\ref{mx:torify} uses only log
regularity here. Simplicity holds since the connected
torus preserves each boundary component, whose orders
separate the elements of the sharp monoid. The stabilizers
are contained in \(\mu_M\), so the multiset of degrees
\(0,\ldots,M-1\) covers every nonzero transverse
character. Consequently the normalized blowup of \(W\)
is log regular with toroidal action by
\cite[Corollary 4.4.7, Theorem 4.5.1]{mxAT}. The strictly
local quotient calculation there and the Laurent descent
of Proposition~\ref{mx:torify} give log regularity on the
zero charts too. The support remains the special fibre
since \(T\) divides a power of \(\pi\).

On both charts every vertical prime divisor gives the
uniformizer \(z\) of the level order one. Otherwise,
at such a DVR with parameter \(x\) and order \(a>1\)
on \(z\), extend by \(\lambda^a=z\). The integral
element \(\lambda/x\) is missing in the free extension
on \(1,\lambda,\ldots,\lambda^{a-1}\), contradicting
persistence of normality. At a vertical stalk the group
of the sharp monoid is therefore free with \(z\) primitive.
Indeed orders embed the group in a lattice and membership
in the monoid is nonnegativity of the orders by normality.
Complete \(z\) to a basis, lift to the fraction field and
use the remaining orders as rows in the chart test, in
units of \(v(z)\). The rows affinely span by injectivity.
Log regularity gives a regular stratum and the dimension
equality in that test, by the dimension formula over the
DVR. Lift its parameters and a separating residue basis.
The least-order formula of Lemma~\ref{mx:sschart} extends
the term presentation to \(V\), proving goodness. On the
generic fibre the cube and base charts are smooth.
\end{proof}

\begin{proposition}[Simultaneous slices]\ResultNode{Simultaneous slices}\label{mx:ssslices}
For a finite list \((a_i,b_i,\Xi_i)\) with common exponent
\(M\) and distinguished index zero there are stable \(r_i\)
below. Where the wall is detected, suppressing the index,
\(r\) controls \(a,b\), and \(p^*r\) controls \(\Xi\).
The last control is mutual when \(|T|=1\) or when
\(\Xi=p^*s\) with \(s\) good at the base point.
Where both walls are detected and \(\Xi_i\) is equivalent
to \(\Xi_0\), the models \(r_i,r_0\) are equivalent.

Thus on the graph \(\log|T|=(\log|a|-\log|b|)/M\)
in the cube interval, one \(r\) controls every \(J\) whose
lift is controlled by a detecting \(\Xi\). It can retain
equivalence to either of two prescribed good models
whenever their lifts are equivalent to \(\Xi\).
This conclusion also holds on neighbourhoods of closed
sets for constant interior slices of any finite cube
provided the respective hypotheses hold on neighbourhoods
of those slices, with goodness on the corresponding base
neighbourhoods.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{mx:ssprincipal} on each \(\Xi\) first
to \(ab(a+T^M b)\), then for common centres relative
to index zero. At a detected point the product is
controlled. Each factor becomes principal and the two
generators of the sum become associates by equality
of norms. Thus Lemma~\ref{mx:ssquotient} applies.
At identical centres it uses the very same \(W\), so
the final centres coincide, by the normalized chart of
a maximizing generator. Their contractions coincide too,
giving equivalence on the base.

For one wall the good contraction controls \(a,b\)
by principality. Hence \(p^*r\) controls \(p^*r(a+T^M b)\)
by the cube and sum rules. The latter model has the
good upstairs centre principalizing \(\Xi\), giving the
first conclusion. If \(T\) is a unit then \(W=(1)\).
For a pulled-back good model all steps up to \(W\) have
been log refinements of a product chart. There the
last-weight ideals are monomial. Indeed the ratios
adjoined are term ratios up to units by
Proposition~\ref{mx:sstaylor}, and saturation gives
the term presentation over the base chart as in
Lemma~\ref{mx:ssstable}. Thus each homogeneous numerator
is a sum of terms of the indicated last weight with
base coefficients. For a homogeneous denominator
missing the point, one of its terms of that same
weight is a unit. Divide the numerator terms by this
unit term, then multiply by the unit term divided by
the denominator. This proves monomial generation even
at nonhomogeneous primes. Consequently the final step
too is a log refinement, proving the reverse control
since \(p^*r\) is principal there.

Add the two pulled-back models as auxiliary triples
with the same \(a,b\). The graph assertion follows by
transitivity and the cube test, taking the Gauss lift
of Lemma~\ref{mx:ssgauss}. For constant slices use
compactness. The projections to base and radius box
of the closed failures outside the given neighbourhoods
are compact. Thus one nearby rational radius vector
works on neighbourhoods of all the respective closed
sets. Slice off one entry at a time with \(a=\pi^q\),
\(b=1\) and \(q\) the negative of its log radius.
\end{proof}

\subsection{Two radii read from stable ideals}

Say that \(I\) has order at most \(e\) at a good centre
with its point \(w\) if \(C_e(I)=B_I(1)\). By the finite
maximum in Lemma~\ref{mx:sscoeff} this means
\(B_I(r)\ge B_I(1)r^e\) throughout \([0,1]\).
For the converse take \(r<1\) sufficiently close to one.
In particular this test is unchanged by integral closure.
At the Taylor Gauss point of radius \(l\) the profile
is \(B_I(\max(l,r))\). Indeed composition of translations
gives the upper bound by the ultrametric inequality, and
setting either tuple to zero proves equality. A principal
vertical factor scales the profile and each \(C_i\) by
its own value, using its normalized unit series and
the inverse series.

Here are the radii for the order and interpolation
steps of \cite[\S7.2]{SS}. We give the formula with
the smallest common power because the construction will
compare different models at one and the same power.

\begin{lemma}\ResultNode{Lemma}\label{mx:ssradii}
Let \(s\) be a stable model. In each case below there
are stable \(a,b,c,H\), a stable log refinement \(S\)
of \(s\) and a homogeneous good open on \(S\) with
a radius \(\Lambda\in(0,1]\) satisfying
\[
 |a|=|b|\Lambda^M,\quad B_H(\Lambda)=|c|\Lambda^e,\quad
                   B_H(r)> B_H(\Lambda)\quad(\Lambda<r\le1).
\]
The profiles of \(a,b,c\) at \(\Lambda\) equal their
values. At \(\Lambda=1\) all three are principal.
Further stable log refinements preserve these conclusions.
\begin{enumerate}
\item For stable \(I,P\) and \(e>0\), the open includes
all points where \(s\) controls \(P\) and \(I\) has order
at most \(e\). There \(s,P,b,c\) are principal. Take any
common multiple \(M>0\) of \(1,\ldots,e\). For some
\(d\ge1\) we have
\[
 H=I s^d,\qquad
 \Lambda=\gamma=\max_{0\le i<e}
       (C_i(I)/B_I(1))^{1/(e-i)} .
\]
In particular \(\gamma=1\) where \(s\) controls \(I\),
and \(C_i(H)\gamma^i=|c|\gamma^e\) for some \(i<e\).
\item Suppose \(s\) controls \(g_1,g_2\) throughout
its good locus, \(l=|g_1|/|g_2|\le1\) there, and \(W\)
is stable of order at most \(h\) there. Use this locus,
\(e=0\), and a positive common multiple \(M\) of
\(1,\ldots,h\). With \(U=B_W(l)\), we have
\[
 H=W s^d g_2^h,\qquad |c|=U|s|^d |g_2|^h,\qquad
 \Lambda=\lambda=\max\{r\le1:B_W(r)\le U\}.
\]
One may take \(g_2\) principal on the retained open.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case take the \(H_i\) of
Lemma~\ref{mx:sscoeff} for \(\bar I\), and put
\[
          c=H_\infty,\quad b=c^M,\qquad
          a=\sum_{i<e}H_i^{M/(e-i)}c^{M-M/(e-i)}.
\]
Refine for \(Psc\) by Lemma~\ref{mx:ssprincipal}, and
retain over the good locus its principal locus with
\(c=H_e\) after pullback. This includes the indicated
points because \(s\) controls the monomial \(c\), and
equality in the order test gives a unit ratio to the
generator of \(c\). At any retained point \(\gamma\)
is the least positive \(r\) giving equality in
\(B_I(r)\ge B_I(1)r^e\), by comparing all lower
degrees. Thus it agrees for \(I,\bar I\). Clearing the
powers gives the formula for \(|a|/|b|\), and scaling
by the principal twist proves the assertions on \(H\).
At the Gauss point of radius \(\gamma\), \(B_I(1)\)
and the least radius of equality are unchanged by
the composition formula, so \(a,b,c\) have unchanged
norms. Finally \(a\subset b\) by the centred test of
Proposition~\ref{mx:formtest} and principality of \(b\).
Equality of norms therefore gives equality of ideals.

In the second case use \(H_i\) for \(\bar W\) and put
\[
 c=\sum_{i=0}^h H_i g_1^i g_2^{h-i},\quad
 a=c^M,\quad b=a+\sum_{i=1}^h(H_i g_2^h)^{M/i}c^{M-M/i}.
\]
The order bound permits computing the profile through
\(h\), so the inequalities \(C_i(\bar W) r^i\le U\)
give precisely the asserted endpoint formula, also
when \(h=0\). The norms of \(g_1,g_2,s\) are unchanged
at the Gauss point of radius \(\lambda\) by control.
As \(l\le\lambda\) and \(B_W(\lambda)=U\), composition
preserves \(U,\lambda\) there, proving the three profile
equalities. Refine for \(abcg_2\) as before. This makes
the factors principal at \(\lambda=1\). If needed refine
separately for \(g_2\) throughout. The product identity
for profiles now gives the claimed formula for \(H\).
\end{proof}

The least uniform power in each case is the least common
multiple. For a positive order bound \(d\) use the model
\(V[x,y,z]/(yz-\pi)\) with no actions. Take \(c_i\)
of distinct residues, \(X_i=x-c_i\) and
\[
 I=\prod_{i=1}^d (X_i^d,yX_i^{d-i},\pi),\qquad
 W=\prod_{i=1}^d (X_i^i,y),\qquad g_1=(\pi),\quad g_2=(1).
\]
Only one factor can be proper at a given centre, and
translation of \(x\) gives both order bounds. On \(x=c_i\)
take the Gauss valuation \(v(y)=u\) irrational with
\(0<u<1/d\). The profiles are
\(\max(r^d,|y| r^{d-i},|\pi|)\) and \(\max(r^i,|y|)\).
Both radii are \(|y|^{1/i}\). On any modification ideal
norms still have logarithms in \(\mathbf Q+u\mathbf Z\),
so \(i\) must divide the clearing power.

\subsection{Counting the independent leading ratios}

\begin{lemma}\ResultNode{Lemma}\label{mx:ssfull}
At a good centre \(R\) suppose the independent ratios of
Lemma~\ref{mx:ssgauss} number \(n+j\) for one point.
At every point with this centre the word seminorm on
\(R\) is the full Taylor seminorm. Every stable ideal
is controlled there and its local integral closure
is monomial.
\end{lemma}
\begin{proof}
With the coordinates of \S\ref{mx:ssheight}, let \(P\)
be the ideal of strict terms. Reduce the word series
at the given point into \(L[[X]]\) for the residue
field \(L\) of the valued support. Its kernel
\(\mathfrak q\) contains \(P\) since the word multiplies
each term by a unit series. By attainment
\(R_{\mathfrak q}\) is the word Gauss centre.
All the strict terms remain strict there, so one retains
the same character basis, adapting parameters and residue
basis along the smooth stratum. Every boundary monomial
there is a term times a unit by
Proposition~\ref{mx:sstaylor}, applied to its principal
ideal. If \(\rho\) is the reduction map on the word,
all the leading ratios thus belong to the field generated
over \(L\) by \(\rho(R)\) and the \(r\) reduced relative
character series \(U_i\). Indeed clear denominators outside
\(\mathfrak q\) before reducing. Their reduced series
are nonzero even if their original constant term vanishes
at the support. The term factors contribute the corresponding
Laurent powers of \(U_i\) up to nonzero scalars.

The transcendence degree of this field is at most
\(r+\operatorname{trdeg}_\kappa\operatorname{Frac}
(R/\mathfrak q)\). Since \(R/P\) is a smooth stratum
of function field transcendence degree \(n+j-r\),
we must have \(\mathfrak q=P\), and the \(U_i\) are
independent over \(L(\rho(R))\). Both facts persist
at every point centred at \(R\). The reduced coefficients
are defined over \(\kappa(R)\). For a finite list of
coefficients of a proposed polynomial relation, clear
denominators and take a \(\kappa(R)\)-basis of the span
of the finitely many series in \(\rho(R)\) used. The
independence of these series, and then of their products
with the prescribed distinct monomials in the \(U_i\),
is witnessed by finite nonzero coefficient minors over
\(\kappa(R)\).

For \(f\ne0\) in \(R\), its full Taylor coefficient ideal
is finite by descent of the series to a level and Taylor
stable by composition. Take irredundant term generators
\(\mu_i=a_i e^{\nu_i}\) by Proposition~\ref{mx:sstaylor}.
The exponents are distinct since constants are ordered
by divisibility. In \(f=\sum\mu_i b_i\) every \(b_i\)
lies outside \(P\). Otherwise the Taylor-stable ideal
\((\mu_j:j\ne i)+\mu_iP\) would contain \(f\) and hence
\(\mu_i\), contradicting irredundancy. At the point
being tested divide the word by a maximizing scalar
\(\mu_i(w)\). Its reduction
\[
                 \sum_j \overline{\mu_j(w)/\mu_i(w)}
                                     U^{\nu_j}\rho(b_j)
\]
is nonzero by Laurent independence. This proves equality
of seminorms. Applied to a stable ideal this gives control,
and to its integral elements it gives the same bound by
their integral equations. The centred test of
Proposition~\ref{mx:formtest} now proves Taylor stability
of its local closure, hence monomiality.
\end{proof}

\subsection{Changing the codimension bound}

Take the data of Lemma~\ref{mx:ssradii}, using \(N\)
large enough for every \(\Lambda\) to be in the cube
interval in multiplicative notation. This exists since
\(a\) contains a uniform power of \(\pi\). Keep on the
normalized model
\[
                    Q=Sabc(a+T^M b)
\]
the open over the retained locus where \(a=T^M b\)
as ideals. Its tube consists exactly of the points
over that locus with \(|T|=\Lambda\), since both
summands generate the sum at equality. Call this
open the wall.

\begin{lemma}\ResultNode{Lemma}\label{mx:ssball}
On the wall append the family with full Taylor increments
\(TX\), fixing \(T\). This is a frame with the original
field of degree zero, of codimension bound \(m-1\) if
the original bound is \(m>0\).
\end{lemma}
\begin{proof}
Over each log chart of \(S\) the indicated expansion
\(\beta\) has additive or \(X+Y+TXY\) law. It acts
integrally on the chart with both cube entries.
At the wall centre, for every centred valuation the
expansions of elements of \(a,b,c\) have norms bounded
by the respective ideal norms by Lemma~\ref{mx:ssradii}.
The same is true for \(S\) and \(a+T^M b\).
Divide by a local generating entry from each ideal
and use Proposition~\ref{mx:formtest}. Thus the generators
are multiplied by unit series and all ratios are
preserved. The passage to the normalization is exactly
the common-level normal series argument of
Lemma~\ref{mx:ssstable} since the expansions are defined
at a common level by Lemma~\ref{mx:sschart}.

For the two algebraic arrows first use the term and
ordinary polynomial algebra with \(T\) adjoined and
the multiplicative \(1+TX_i\) inverted. There the
substitution is an isomorphism fixing \(T,X\).
Take the fibre product of the two copies of the
\'etale chart over this identification. The projections
are \'etale. At \(T=0\) remove the complement of the
diagonal, closed in that fibre, by inverting a function
one on the section \(X=0\) and zero on the excluded set.
Thus all remaining residue extensions over \(T=0\)
are trivial. Take the branch through the identity
section. This correspondence embeds in series near the
section by the normality and completion argument of
Lemma~\ref{mx:ssstable}. Pull it back along each arrow
to an affine of the wall, with the same variables.
The two resulting algebras in series have the same
fraction field, since the wall chart lies in the
fraction field of the chart with \(T\) adjoined.
By Lemma~\ref{mx:ssseries} they become identical after
localization near the section, as in the proof of
Lemma~\ref{mx:ssstable}. This gives both arrows with
the residue property.

Changes of Taylor parameters evaluated on \(TX\)
and divided by \(T\) are integral with invertible linear
part. To compare \(\beta_X P_U\) with \(P_U\beta_Y\)
for an earlier member \(P\), take ordinary or relative
differences between \(\beta_X P_U\) and \(P_U\) on
base coordinates and divide by \(P_U(T)\). These
differences are divisible by \(T\) since \(P\) acts
on the old chart and multiplies characters by unit
series. Also \(P_U(T)/T\) is a unit series, including
for the extra torus. With the resulting \(Y\) the
identity follows by separability, and \(Y=X\) at
\(U=0\), \(Y=0\) at \(X=0\). All constructions can
use one field of definition by taking a finite cover.

When \(T\) is a unit the centre is the original cube
centre over \(S\). Indeed \(a,b,c\) are principal below
and \(a=b\) there. For the latter, test on all valuations
centred at the base point. In either construction the
radius is one there since \(a,b\) are principal, one
contains the other and the values agree at the given
point. In the second construction \(a\subset b\) by
definition, in the first by the centred test.
The new torus and ball directions have full linear
rank. This gives both the unit-radius condition and
the independent leading ratios, since the reduced
coordinate increments have independent linear terms.
Ordinary coordinates become units at the word centre.

Suppose now \(|T|<1\). Use the independent ratios on
the base and the additional one from \(T\). For an old
witness monomial at the old word centre on \(S\), its
positive ball degree \(i\) coefficients have old word
norm at most \(|T|^i\) times the old word norm of the
witness. Indeed at that centre the Taylor series divided
by the monomial is integral, and the old word norm
is evaluation at the word point. Thus the old reductions
are unchanged. The new word centre projects to a
generization of the old one since the constant ball
coefficients persist.

By the centred test \(H\subset T^e c=(g)\) on the
wall. Some old generator \(f\) of \(H\) has a positive
ball coefficient of norm \(|g|\), since the finite profile
increases strictly above \(|T|\) and therefore a positive
degree attains the maximum there. The full word norm of
\(f\) is at most \(|g|\), and equals it by setting old
parameters to zero. Thus \(f/g\) is a unit at the new
word centre. Use \(f,1\) as a further pair, normalizing
\(f\) by the scalar \(g(w)\) at the point in question.
Its reduced series is nonconstant in the ball variables
at zero old parameters, hence transcendental over the
residue field by least degree after subtracting the
constant term. More generally, \(h\) such functions
with independent reduced ball series give \(h\) new
ratios independent over the fraction field of the old
series. For every finite set of distinct monomials
in them, a coefficient minor in the ball variables is
nonzero at zero old parameters, hence a unit over the
old series ring. Taking \(h=1\) proves the bound, since
the cube added just one transcendence degree and left
the invariant field unchanged.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{mx:ssback}
A stable model on the wall with the added family extends
to a stable cube model \(Z\) for the old chain with the
same centres above the wall. At good centres it controls
\(S,a,b,c\), and at \(|T|=1\) it is equivalent to \(S\)
pulled up. In the first construction of
Lemma~\ref{mx:ssradii}, the order of the lifted \(I\)
on \(Z\) is at most the first \(i<e\) with
\(C_i(H)|T|^i=|c||T|^e\) below.

For that construction, take the same \(I,e,M,N\) on
two models. At identical refined base centres in the
retained opens the wall centres coincide at every lift
of the common radius. One stable ideal for the enlarged
chain can be transported from the first wall to the
second, agreeing after integral closure at every such
comparison.
\end{lemma}
\begin{proof}
Forget the family and use Lemma~\ref{mx:ssstable} to
extend and compose. Comparisons transfer by domination
after log refinement as in Lemma~\ref{mx:ssprincipal}.
This uses only the centres, with no equality of norms
of the model ideals defining them. Principality gives
the indicated controls, and at radius one the unit
wall model controls the added stable ideal by the
full minor in Lemma~\ref{mx:ssball} and
Lemma~\ref{mx:ssfull}. At a good centre of the new
model the added action is an integral substitution in
the full Taylor map by ordinary and relative differences.
Consequently the truncated norm of \(H\) there through
degree \(i\) is at least the old \(C_i(H)|T|^i\).
All coefficients are bounded above by \(|T|^e|c|\)
because of \(H\subset T^e c\) and principality. Cancel
the principal \(s^d\) using its normalized inverse
series. This proves the order drop.

For the comparison, at the first wall centre the second
\(S,b,c\) are principal by the common base ring.
Throughout its centred tube, the two radius tests agree
by Taylor invariance. Thus the second \(a\) equals
\(T^M b\) there by the centred test and a unit ratio.
This gives domination, hence equality by symmetry.
Common local rings give common opens by clearing finite
lists of denominators for the birational identifications.
Use the union of the common opens of the walls over
the common base opens. It is invariant by equivariance,
and the added families there agree up to integral
substitutions by Lemma~\ref{mx:ssball}. Restrict the
strict closure of the first ideal and extend by
contraction using Lemma~\ref{mx:ssstable}.
\end{proof}

\subsection{Refining a family and interpolating}

Write \(\mathcal R(n,m)\) for relative control on every
frame with these bounds, allowing any grading rank.
Explicitly, given a stable \(J\), stable \(A,B\), real
\(x'<x\), and a stable \(s\) controlling \(J,A,B\)
near \(\{\psi\le x\}\), where
\(\psi=\log|A|-\log|B|\), one model must control \(J\)
everywhere and be equivalent to \(s\) near
\(\{\psi\le x'\}\). Equivalently one may allow rational
scaling of the level by rescaling the cutoffs. The empty
sector is allowed.

At any bound where this assertion is available we have
the pointwise version of Proposition~\ref{fr:point}.
One model works at every point where the implication
\(\psi\le x\Rightarrow s\text{ controls }J,A,B\)
holds pointwise, giving control and the indicated
equivalence pointwise there. Indeed the proof of that
proposition applies verbatim to the constant boundary
\(\pi\). For its refinement use
Lemma~\ref{mx:ssprincipal}, for invariance of the
principal and good loci use the torus and
Proposition~\ref{mx:ssclass}, and for the extension
back use Lemma~\ref{mx:ssstable}. The open restriction
preserves the dimensions and bounds, and only the unit
reference is used in \(\mathcal R\).

\begin{proposition}[Finite families]\ResultNode{Finite families}\label{mx:ssfamily}
Assume \(\mathcal R(n,m-1)\) if \(m>0\).
For stable \(I,A,B,s_0,\ldots,s_q\) and cutoffs
\(x'<x\), choose models \(t_i\) with the following
pointwise property on the given frame of bound \(m\).
If \(s_i\) controls \(A,B\), and for \(i>0\)
\(\psi\le x\) implies \(s_i\sim s_0\), then \(t_i\)
controls \(I,s_i\), with mutual control of \(t_i,s_i\)
if \(s_i\) controls \(I\). For \(i>0\) and
\(\psi\le x'\) also \(t_i\sim t_0\).
In particular the family operation of
\S\ref{gl:patchsection} holds.
\end{proposition}
\begin{proof}
Add the premise that \(I\) have order at most \(e\)
for \(s_i\) at the point. Induct on \(e\) simultaneously
for all grading ranks. For \(e=0\) use the \(s_i\)
themselves, also for \(m=0\) by Lemma~\ref{mx:ssfull}.
Otherwise use the first construction of
Lemma~\ref{mx:ssradii} with \(P=AB\) on every model,
common \(M=e!\), common \(N\), and the final
common-centre refinements of Lemma~\ref{mx:ssprincipal}.
At tested comparisons the refined centres coincide,
so the reference order test also holds and the two
walls agree there by Lemma~\ref{mx:ssback}.

On the reference wall with the new chain use pointwise
relative control at bound \(m-1\) with unit target and
empty comparison sector. This gives a model good
everywhere on that wall. Transport it to each other
wall by Lemma~\ref{mx:ssback}. On the latter use
pointwise relative control with the transported
reference, unit target, pulled-back \(A,B\) and cutoffs
\(x''=(x+x')/2,\ x\). These two ideals are principal
vertical on the wall, thus stable even for the new
family. At each tested lift of radius \(\gamma\) the
premise holds. Indeed if \(\psi\le x\), the transported
centre agrees with the good reference centre, and
otherwise there is no condition. We get good output
centres, equivalent to the reference output at the
tested lifts with \(\psi\le x''\).

Return to the cube by Lemma~\ref{mx:ssback}, retaining
these comparisons and obtaining order at most \(e-1\)
for the lifted target. Apply order induction there
with cutoffs \(x',x''\). The models obtained control
the wall extensions, hence the two radius ideals for
the respective walls as well as \(I,s_i\) pulled up.
Slice simultaneously by Proposition~\ref{mx:ssslices}.
This retains all required base controls and the
comparisons to the reference where \(\psi\le x'\).
If \(s_i\) already controlled \(I\), its radius is
one. Then its lift is equivalent to the wall extension,
hence to the order induction output by the reverse
clause. At radius one slicing retains this equivalence,
proving the reverse control as well.

A finite \(e\) suffices by Lemma~\ref{mx:sscoeff}.
For the neighbourhood version apply the pointwise one
with lower cutoff \((x+x')/2\). Near any point where
the premises are prescribed, retain the relevant
neighbourhood controls and either the input equivalence
or the strict inequality \(\psi>x\). Near the smaller
sector also keep \(\psi<(x+x')/2\).
This proves the required operation. For compact member
sets one can even retain the comparison at \(x\) itself
by first increasing the upper cutoff, since the compact
complement of the input equivalence neighbourhood in
each member lies strictly above \(x\).
\end{proof}

\begin{proposition}[Interpolation]\ResultNode{Interpolation}\label{mx:ssinterp}
Under the same induction hypothesis let \(t,W\) be stable
models. On a set \(C\) suppose both centres are good,
the \(W\)-centre dominates the \(t\)-centre, and at each
such \(W\)-centre there are boundary monomials \(m_1,m_2\)
and \(j>0\) such that throughout its centred tube
\[
 |m_1|\le |m_2|,\qquad
 B_W(r)\le |W|\ \Longleftrightarrow\
               r^j |m_2|\le |m_1| .
\]
The profile is taken at the \(t\)-centre. Suppose \(t\)
controls \(A,B\) wherever it is good. For \(a_0<b_0\)
one model controls \(t\) on \(C\), is equivalent to \(W\)
there for \(\psi\le a_0\), and is equivalent to \(t\)
at every good \(t\)-point with \(\psi\ge b_0\).
\end{proposition}
\begin{proof}
At bound zero use \(t\) by Lemma~\ref{mx:ssfull}.
Otherwise choose \(D\) with \(\pi^D\in W\), rational
\(v\in(a_0,b_0)\) and integers \(d>0,i_1,i_2\ge0\)
with \(i_1-i_2=dv,\ d(v-a_0)>D\). Set
\[
       F=A^d\pi^{i_1},\quad G=B^d\pi^{i_2},\quad
       g_1=F,\quad g_2=F+G,\quad E=F+\pi^D G .
\]
Log refine \(t\) for \(ABFGg_2 E\), localize over its
original good locus and use the unit model \(s\) there.
Apply the second construction of Lemma~\ref{mx:ssradii}
and take its wall. The argument of \(B_W\) defining
\(U\) is \(\min(1,\exp(d(\psi-v)))\), hence at
\(\psi\le v-D/d\) it is at most \(|\pi|^D\le|W|\).
There \(U=|W|\) since positive coefficients are integral.

We claim that on this low sector over \(C\) the wall
centre is good and equivalent to the lifted \(W\)-centre.
First the normalized model \(WS\) on the localization
has a good centre \(x\) equivalent to the original
\(W\)-centre. Indeed each refinement of the dominated
\(t\)-centre pulls up as a log refinement above that
\(W\)-centre, since its generators remain boundary
monomials. Normalizing the common ratio chart gives
the same ring in either order. At \(x\) the principal
ideals \(E\) and \(\pi^DG\) agree by equality of
values. Thus \(U=|W|\) throughout the tube centred
there. The formula for \(c\) gives \(c=Ws^{d'}g_2^h\)
there, with \(d'\) the twist exponent of Lemma~\ref{mx:ssradii}. Indeed divide by the generator
on the right and use the centred test, then a unit
ratio. Thus \(a\) is principal as well. The root test
survives the log refinements by profile invariance.
Consequently
\[
                      |b|^j |m_1|^M=|a|^j |m_2|^M
\]
throughout this tube. The same centred test makes
\(b^j(m_1^M)\) principal, hence \(b\) principal.

On the wall \(H\subset c\) by Lemma~\ref{mx:ssball}
and at the point the ideals have equal norms, giving
\(H=c\) by principality. Factoring \(H\) makes \(W\)
principal, so the wall centre dominates the lift of
\(x\). Conversely on this lift the wall ideal is
monomial by the preceding paragraph. Its log refinement
gives the wall centre since \(WS\) is already principal
there. This proves the claim.

On the wall with the added family apply pointwise relative
control at bound \(m-1\) with unit target and reference
and cutoffs \(a_0,v-D/d\) for the same \(A,B\), now
principal. The claim supplies the low premise over
\(C\). Above that cutoff there is no premise. Return
to the cube by Lemma~\ref{mx:ssback}. At all tested
lifts the result controls \(S,a,b\), with equivalence
to the lift of \(W\) on \(C\) for \(\psi\le a_0\).
At \(\psi\ge b_0\) we have \(\lambda=1\), giving
equivalence to \(S\). Slice in \(T\) with prescribed
comparisons to \(W,s\) by Proposition~\ref{mx:ssslices}.
Extend from the localization by Lemma~\ref{mx:ssstable}.
The lifted comparisons give the desired original ones
by the log refinement calculation above.
\end{proof}

In particular on an extra cube one can interpolate
with \(\psi=\log|L|\) for its coordinate \(L\) and
any two interior cutoffs. The root test pulls back
by the cube formula. The endpoint used in this argument
is a supremum for retention of the exact centre, a
distinction relevant to \cite[Definition 10.10]{V}.
For the blowup of \(W\) at a good base point put
\(\rho=\max\{r:B_W(r)=|W|\}\). For \(r<r'<\rho\)
choose a maximizing denominator \(f\) for \(W\).
On the \(r'\)-ball the positive terms of its expansion
have norm at most \(|f|r'/\rho\), so its reciprocal
has norm \(1/|f|\). The ratio algebra and its normalization
are bounded there, using integral equations and the
fact that their elements are fractions with denominators
powers of \(f\) by normality after inversion. At \(r\)
all positive terms then have norm below one, preserving
the centre. Complementary factors of powers of \(\pi\)
show that boundary norms are unchanged. Conversely these
conditions imply equality for \(W\) by principality.
At the endpoint equality need not retain the centre.
For \(W=(\pi,y)\) on the line and the point \(y=0\)
the endpoint is \(|\pi|\). There \(y/\pi\) has Gauss
norm one and the centre has left its zero locus.
\clearpage
\section{Centres supported on a horizontal subvariety}\label{mx:sssupport}

The point that represents a level class can have nonzero
support. We give the lifting argument of \cite[\S6.3]{SS}
in a form that uses only a normalized modification in
the smaller function field.

\subsection{The determinant to be principalized}

Let \(\xi\) be a point of codimension \(c>0\) in the
smooth generic fibre of a model \(Y\). Write \(Z\)
for its reduced closure, \(P\) for the ideal of \(Z\)
and \(L=\kappa(\xi)\). Suppose the cut is smooth of
codimension \(c\) on the generic fibre. Choose an \(L\)-basis
of the conormal space at \(\xi\). On the normalization
\(Z^n\) let \(D\) be the fractional ideal generated by
the determinants of \(c\) conormal columns from \(P\).
Put
\[
                  \mathfrak d=D(\mathcal O_{Z^n}:D).
\]
It is independent of the basis. Finite generators for
\(P\) suffice for the columns. Locally divide \(D\) by a
nonzero determinant so it contains one. Its inverse then
lies in the ring and is a finite intersection of denominator
ideals, coherent by Proposition~\ref{mx:formfinite} and
its proof. On the generic fibre the conormal sheaf is
locally free of rank \(c\), so \(\mathfrak d\) is vertical.
Where the pullback of \(\mathfrak d\) is invertible, so
is the span of \(D\). Indeed in the local ring one product
of generating entries generates the principal product
ideal by division and reduction modulo the maximal ideal.
Its two factors then generate their separate modules.
No commutation of the colon with pullback is required.

Two equivariance checks explain why this construction
works with a grading and also with formal expansions.
Let \(\sigma\) preserve the ambient chart, its cut and
the maximal ideal at \(\xi\), and let the residue expansion
\(\rho\) on \(L\) preserve the local ring \(S\) on
\(Z^n\). In the conormal basis the columns transform
by \(M\rho(v)\) with \(M(0)=1\), by expanding modulo
the square. Taking determinants gives
\(u\rho(D)\subset D[[T]]\) with \(u=\det M\).
These corrected series span \(D[[T]]\) in the sense
that one may subtract a corrected series for the constant
term, then monomial multiples for the first degree,
and continue to any order. Therefore for \(aD\subset S\)
we obtain \((\rho(a)/u)D\subset S[[T]]\), by multiplying
the corrected series. The two factors \(u\) cancel and
\(\mathfrak d\) is preserved.

Likewise, for a cut with ideal \(I\) in a smooth chart
over a field, an expansion over the field preserving
\(I\) preserves the failure locus of the rank \(c\)
Jacobian test. Indeed
\(d\sigma(f)=\sum_i\sigma(\partial_i f)d\sigma(x_i)\)
in \'etale coordinates, since the derivations agree on
those coordinates. The matrix of \(d\sigma(x_i)\) is
invertible by its constant term. Taking its \(c\)-th
exterior power proves preservation of \(I\) plus the
\(c\)-rowed minors, using all \(f\in I\) or any generating
list by the product rule modulo \(I\). Its radical is
preserved by reduction of powers at the primes containing
the ideal. Applied to the formal torus, both arguments
give homogeneity by character extraction.

\subsection{Lifting the modification}

\begin{lemma}[Horizontal dilatation]\ResultNode{Horizontal dilatation}\label{mx:sshorizontal}
Suppose \(Z\) is invariant and a homogeneous vertical
ideal \(\mathfrak a\) on \(Z^n\) gives a good normalized
blowup \(B\) on which \(D\) is invertible. One homogeneous
vertical ideal on \(Y\) gives a normalized blowup with
log coordinates along the entire closure of \(\xi\).
\end{lemma}
\begin{proof}
By the normalized Rees calculation in
Proposition~\ref{mx:ratios}, \(B\) is the ordinary
blowup of \(\overline{\mathfrak a^d}\) for a sufficiently
divisible \(d\). Normalization of \(Z\) is finite by
\cite[Theorem 7(i)]{mxLyu} and is an isomorphism on
the smooth generic fibre. Multiply this ideal by
\(\pi^s\) for \(s\) large enough to put its image in
\(\pi\mathcal O_Z\), using the conductor. Take the
inverse image \(J\) in \(\mathcal O_Y\). This is coherent
by finiteness and coherence of \(P\). It is homogeneous
by equivariance. More generally, a compatible residue
expansion preserving the starting ideal up to integral
closure preserves this preimage strictly by the integral
equation argument of Lemma~\ref{mx:ssstable}, also on
a common discrete form with the constant chosen there.
All these tests can be made on homogeneous generators
before choosing \(s,d\). Their residue identities contract
by flatness, and coefficient membership in integral
closure descends by contracting the relation
\(f^n\in\sum_{i=1}^n f^{n-i}I^i\).

Use the vertical ideal
\[
                       J\big(J^e P+J^{3e}\big).
\]
At any specialization of \(\xi\) before normalization,
one generator \(j\) of \(J\) generates the first factor
and has nonzero image at \(\xi\). Then \(j^{3e}\)
generates the second factor. In fact the other summand
vanishes at \(\xi\) and none of its elements can generate
the second factor at such a specialization. Thus on
an affine \(A\) use
\[
                    A_0=A[J/j],\qquad A_e=A_0[P/j^{2e}].
\]
The image of \(A_0\) in \(L\) gives the chart of \(B\).
The ratios with denominator the reduction of \(j\)
recover the whole normalization algebra, since every
multiple of that reduction by a section of the
normalization lies in the prescribed ideal. This is
the conductor calculation of Proposition~\ref{mx:actual}.
At the point write \(j=\pi b+p\) with \(p\in P\).
Since \(1-p/j\) is a unit, \(j\) is divisible by
\(\pi\) locally on \(A_0\).

Let \(P_0,P_e\) be the kernels of reduction to \(L\).
The first is finite by Proposition~\ref{mx:formfinite}
and becomes generated by \(P\) after inverting \(j\).
Choose \(h\) with \(j^h P_0\subset PA_0\).
For \(2e>h\) we have
\[
              P_e=(P/j^{2e}),\qquad
                       P_0\subset j^{2e-h}P_e .
\]
Indeed the added fractions vanish under reduction and
the constant term of any relation lies in \(P_0\).
At the corresponding local ring \(S\) on \(B\), choose
\(c\) elements \(f_i\) from a generating list for \(P\)
whose determinant generates \(DS\). For every generator
\(f\) of \(P\), Cramer's rule and lifting from \(S\) give
\(f-\sum b_i f_i\) in the conormal kernel at \(\xi\),
with the \(b_i\) in the local ring of \(A_0\).
After inverting \(j\) the difference lies in \(P^2\) since
the cut there is on the generic fibre, with locally
free conormal sheaf injecting into its generic fibre.
Thus \(j^q(f-\sum b_i f_i)\in P^2 A_0\) locally, for
some \(q\). All choices work in neighbourhoods on \(B\).
Take one \(q\) on a finite cover and \(2e\ge q\).
After dividing by \(j^{2e+q}\) the relation gives
generation of \(P_e/P_e^2\) by the \(f_i/j^{2e}\).
Nakayama gives generation of \(P_e\).

We must lift the term relations on \(S\) simultaneously.
Take a finite cover by the charts of Lemma~\ref{mx:sschart},
with finite lists of term generators. Express each
character and its inverse with denominators powers of
\(\pi\), possible by boundedness of the finite rows.
Lift the numerators to the corresponding localizations
of \(A_0\). Opposite products differ from one by
elements of \(\pi^{-b}P_0\) for a fixed \(b\). Likewise
each product for a term generator differs from its
regular lift by such an element after increasing \(b\).
Choose \(2e-h\ge b\). Then \(\pi^{-b}P_0\subset P_e\)
locally since \(j\) is divisible by \(\pi\). Opposite
products are now units congruent to one. Replace the
negative lifts by actual inverses. This changes every
term product by a unit congruent to one and makes all
the prescribed terms integral with the right reductions.
These finite tests use a common \(e\) by quasi-compactness.

Lift the ordinary variables and append the \(f_i/j^{2e}\).
The relative differentials modulo \(P_e\) vanish by the
conormal sequence, since these last entries generate
\(P_e\) and the quotient chart is \'etale. Nakayama
gives unramifiedness. The dimensions of the two function
fields over \(k\) agree, as
\(\operatorname{trdeg}_k K=\operatorname{trdeg}_k L+c\).
The argument of Lemma~\ref{mx:sschart} gives an \'etale
chart even before normalization. Thus normalization
does not change these points.

The same proof works over one fixed DVR for given
\'etale term charts on the support modification, with
finite normalization for the two fields and their
rational extensions. Use its uniformizer instead of
\(\pi\). For rational row orders keep all integer
pairs \((a,\nu)\) satisfying
\(a+\lambda_s\cdot\nu\ge0\), without requiring the
\(\lambda_s\) integral. This monoid is finite type by
the bounded parallelepiped proof, including opposite
generators for lineality. Its algebra is normal by the
same intersection of row valuation rings. Hence the
term lifting and unramified calculation work without
extending the constants.
\end{proof}

\begin{proposition}[Proper support]\ResultNode{Proper support}\label{mx:ssproper}
For a frame of data \(n,m,j\), suppose relative control
holds at smaller \(n\) in all ranks and bounds, and at
the same \(n,m\) in smaller grading rank. If the word
representative of a class has proper horizontal support,
any stable \(J_*\) is controlled by one stable model near
that class.
\end{proposition}
\begin{proof}
The support ideal of \(\eta\) is strictly preserved by
Lemma~\ref{mx:ssgauss}. At its horizontal point \(\xi\)
each family radius is a unit. If a family were present,
the submersion minor with the torus would express full
Taylor by substitution, as in Lemma~\ref{mx:ssstable}.
The nonzero maximal ideal at the smooth point \(\xi\)
cannot be preserved by every translation, since a
regular parameter has first coefficient one. Thus
only the torus remains.

On the generic fibre the closure is a smooth cut of
codimension \(c=\operatorname{codim}\xi\) near \(\xi\)
since \(k\) is perfect. Use the rank \(c\) Jacobian
test above. A unit minor gives the smooth cut locally
by selecting \(c\) equations, since in the resulting
regular local domain the remaining prime has height
zero. Contract the reduced ideal of the failure locus
to the model, obtaining a coherent homogeneous ideal
\(b\). Pick \(M>0\) with
\(|b|_\eta>|\pi|^M\), possible since \(b\) is a unit
at \(\xi\). On the normalized model
\(J_* C_M\), \(C_M=b+(\pi^M)\), keep the open \(Y\)
where \(b\) generates \(C_M\). All centres of the
class lie there as \(|C_M|>|\pi|^M\) on the class.
The generic fibre now has the required transverse cut.

Normalize the closure \(Z\) of \(\xi\) in \(Y\).
Its graded affine cover gives one on \(Z^n\) by
normality of Laurent extension. With the torus alone
this is a frame. A common field of definition is
obtained by including homogeneous generators and their
fraction expressions. Every invariant fraction of
\(L=\kappa(\xi)\) is a ratio of same-weight elements
by comparing degrees in the denominator identity.
Lift these homogeneously to \(Y\). Their quotient is
an invariant defined at \(\xi\), so algebraic independence
in the residue lifts to the original invariant field.
Thus the new invariant degree is at most \(n\).
In case of equality, the grading rank drops by \(c\)
by transcendence degree. The bound \(m\) persists.
Indeed project each tube point to \(Y\). The graded
expansion commutes with restriction to the support.
The independent ratios there restrict to regular pairs
on \(Z^n\) with the same leading relations, also for
a nonzero kernel, by the finite minor test of
Lemma~\ref{mx:ssgauss}. At the projected word centre
their monomials divide powers of \(\pi\), so they
remain monomial and nonzero at the new word centre.

Apply the smaller assertion to \(\mathfrak d\) with
empty comparison sector. Principalize it by
Lemma~\ref{mx:ssprincipal}. This gives a good model
with \(D\) invertible everywhere since every vertical
point is a centre by Proposition~\ref{mx:formtest}.
Apply Lemma~\ref{mx:sshorizontal}, extend from \(Y\)
and compose by Lemma~\ref{mx:ssstable}, giving a stable
ideal \(I\). Write \(P_I\) for the reduced closure
ideal of \(\xi\) on the resulting model. At \(\eta\)
we have \(|P_I+(\pi)|=|\pi|\). This norm is continuous
on the original tube and constant on the class by
descent of a high twist in Lemma~\ref{mx:ssstable}.
Thus the simultaneous strict inequalities
\[
             |C_M|>|\pi|^M,\qquad |P_I+(\pi)|<1
\]
hold near the class. They place the centre over \(Y\)
and on the indicated closure, so it is good with
\(J_*\) principal, as required.
\end{proof}
\clearpage
\section{Detecting symmetries on a semistable chart}\label{eq:symmetries}

We need a chart carrying several actions and detecting the
radii of several further translations, all after one Gauss
extension. There is a complication over a valued ground.
A symmetry at the generic parameter may take values in a
henselization. We shall recognize which of those values
give regular coefficients using the component valuations,
and which quotients can be made regular using an open ball
of points. We then apply the word construction of
\S\ref{fr:genericsec} on a sequence of centres. The
comparison of embeddings will use relative logarithmic
differentials in both characteristics.

Use \(k,V,\mathfrak n,\kappa\) of \S\ref{mx:ssmodels} with
\({\rm char}(\kappa)=p>0\). For charts \(C\) use the
notation of \S\ref{eq:constant} with \(O=V\), and let
\(R_C\) be their local rings. The first two tests also
work without a discrete level over the general ground there.
The ambient algebraically closed complete field \(\Omega\)
has residue field \(\ell\). Write \(\mathcal B(C)\) for the
\(V\)-maps \(P:R_C\to\Omega^\circ\) inducing the given
reduction and satisfying
\[
      |P(x_i)-x_i|<|x_i|\qquad(0\le i\le r).
\]
One can use any centred reference point with the same branch
norms in this definition. The relative conditions and the
ordinary bound on all differences have a common upper bound
below one by the finite generators and unit inversion.
The condition on the zeroth branch follows from the product.
Rescaling branches as in Lemma~\ref{eq:branches} preserves
the ball bijectively, since the new values are forced by
division and give the prescribed residues.

\subsection{Recognizing monomials and quotients}

\begin{proposition}\ResultNode{Proposition}\label{eq:components}
For \(R=R_C,\ M=k^\times x^{\mathbf Z^r}R^\times\) the
ideals \(\mathfrak p_i=(\mathfrak n,x_i)\) give valuation
rings with the ground value group, and
\[
       R=R[1/\pi]\cap\bigcap_i R_{\mathfrak p_i},
       \qquad R[1/\pi]^\times=M.
\]
For \(0\ne f\in R,\ b\in M\),
\[
 \sup_{P\in\mathcal B(C)} |P(f)|/|b|
       =\inf_{C'}\max_i |f/b|_{i,C'},
\]
where \(C'\) runs through branch rescalings and \(i\) through
their components. The infimum is attained exactly when this
number is a ground norm. In particular a bound of one on the
ball puts \(f/b\) in the ring after any sufficiently close
rescaling toward branch norms one.
\end{proposition}
\begin{proof}
The localizations are the generic local rings of the special
components. Indeed each branch cut on the special fibre is
\'etale locally over a polynomial ring and is a domain at the
point. Apply the rank-one valuation and intersection theorem
\cite[Proposition 2.3(c,d), p.~176]{eqGS} on a normal affine
neighbourhood from Proposition~\ref{eq:d01-transfer}.
The finite index on values is one by divisibility. To localize
the intersection, a fraction integral on the generic fibre
near the centre can first be made regular there by multiplying
by an element outside the centre prime. Only finitely many
special components remain. For each missing the centre,
multiply by a high power of an element in its prime outside
the centre. This gives the displayed intersection.

Keep \(W\) fixed, with its Gauss valuation. Use the monic
presentation of Lemma~\ref{eq:branches}. In its equation set
\(X=(X_0,\ldots,X_r),Y\) equal to zero and lift the old
simple residue root to \(\theta_0\in\Omega^\circ\).
Solving formally with this constant and then eliminating
\(X_0\cdots X_r=\pi\) gives for \(f\) the expansion
\[
        \sum_{\min a_i=0,J} c_{a,J} X^aY^J,\qquad
        c_{a,J}=\sum_{m\ge0}\pi^m d_{a+m\mathbf1,J}.
\]
Here \(d\) are the original integral coefficients. Unit
denominators have unit constant. The formula kills multiples
of the product relation by telescoping, and subtracting the
displayed expression gives a multiple by division of
\((\prod X_i)^m-\pi^m\), converging on each coefficient.
Evaluation at the given point recovers \(f\).

For \(t_i>0,\ \sum t_i=-\log|\pi|\) and \(s_j>0\) take
the maximum of \(|c_{a,J}|\exp(-a\cdot t-J\cdot s)\).
This is multiplicative. After eliminating \(X_0\) the
maximal terms multiply in a Laurent polynomial domain over
the graded coefficient field, with distinct Laurent exponents
for distinct \(a\). Only finitely many terms exceed any
positive threshold locally. At vertex \(i\), letting
\(s\to0\), the limit is \(\sup_{a,J}|c_{a,J}||\pi|^{a_i}\).
Each term gives a lower bound in the limit, while the interior
norm is at most this supremum to the power \(t_i/(-\log|\pi|)\).
It is a maximum in \(|k^\times|\). Indeed all \(d\)'s lie
in one finitely generated subring of \(k(W,\theta_0)^\circ\)
over the prime ring, using the recursion and the finitely
many inverse constants. Truncate the diagonal sums modulo
\(\pi^N\) with one term surviving. The ideal generated by
the truncated terms times \(\pi^{a_i}\) in this Noetherian
subring is generated by finitely many of them. Their norms
are ground norms by algebraicity and divisibility. The same
argument gives attainment of \(m_a=\sup_J|c_{a,J}|\) for
each nonzero list.

The limiting norm has centre \(\mathfrak p_i\). Reduction of
the terms with \(a_i=0\) is expansion on that component at
the chosen residual point. It is injective there, since the
completed smooth local ring is the power series ring on the
remaining branches and \(Y\) over the finite separable
residue extension of \(\kappa(\bar W)\), by the same simple
root lifting. Thus vanishing of that reduction is membership
in \(\mathfrak p_i\), and attainment gives strict inequality.
This identifies the norm with the component valuation.

For \(fg=\pi^N\) with \(f,g\in R\) the leading Laurent
polynomials multiply to a scalar. Thus each has just one
term, free of \(Y\), and its normalized exponent is locally
constant, hence constant on the connected weight domain.
For the term \(cX^a\) of \(f\), choose
\(\gamma\in k^\times\) with \(|\gamma|=|c|\).
Then \(f/(\gamma x^a)\) and its inverse are integral at
every vertex and in \(R[1/\pi]\), proving the unit assertion.
This proof of the unit assertion also applies to a presented
chart at a point with support or dependent branch norms.
The vertical tests are those of the algebraic model, and a
nonzero product \(\pi^N\) suffices to detect both expansions.

Remove the unit factor from \(b=\gamma x^d\) and put
\[
     L(t)=\max_a(m_a/|\gamma|)\exp((d-a)\cdot t),
                 \qquad t^*_i=-\log|x_i|.
\]
The supremum on the ball is at least \(L(t^*)\). Fix branches
and \(W\), take the \(Y\)'s of equal ground norm approaching
one, and choose their normalized residues avoiding the leading
polynomial. Ties have distinct \(Y\)-exponents by branch
independence. All denominators remain units and the lifted
root gives the required points. Writing \(x_i=\lambda_i x'_i\)
for a rescaling, the new coefficients are \(\lambda^a c_{a,J}\)
since diagonal reduction commutes with this substitution.
The component maximum is therefore the maximum of \(L\) at
the weights
\[
         t_j^{(i)}=-\log|\lambda_j|-\delta_{ij}\log|\pi'|.
\]
It bounds the supremum from above, by dividing by a ground
scalar of that norm and using intersection on the new chart.
The weights tend to \(t^*\). There a single exponent wins
by independence, and still wins nearby by local finiteness.
If \(L(t^*)\) is a ground norm, \(d-a\) for this exponent
is constant across the branches by the same independence,
so \(L\) is constant nearby. All component maxima are ground
norms. This proves the assertions.
\end{proof}

In particular in \((A\cap M)^{-1}A\), \(A\subset R\),
the units are exactly its monomials. At norm one this
requires membership in \(R\), as well as being sufficient.
For example over an algebraic closure of \(\mathbf F_p(\pi)\)
take \(X\in\pi+\pi^2\mathbf F_p[[\pi]]\) transcendental by
countability, in a common valued extension. The chart at the
centre of \(V[X]\) has just the branch \(\pi\), with \(X\)
ordinary, since values and residues add no rank. Here \(X/\pi\)
has norm one. No scalar times a unit in this polynomial ring
localized at the centre can clear \(\pi/X\), by evaluation at
\(X=0\).

\subsection{Two tests for an action}

For a chart \(C\) use the basis and normalizers \(z_i,\nu_i\)
of Lemma~\ref{eq:branches}. We call a field full if its
\(k\)-derivations are bounded, as in the broad case of
\S\ref{eq:constant}. A chart dominates another if it contains
the old centre ring with monomial denominators and the old
branches are monomials. We may dominate finitely many charts
while adapting any finite list, by Theorem~\ref{eq:valued}.
For denominators over any \(V\)-algebra already included
with full fraction field, request as monomials one denominator
over it for each affine generator of the combined model.
A product with repetitions clears both numerator and
denominator of each expression.

Write \(e(C)\) for the infimum of the norms of the determinants
expressing \(dz_i/\nu_i\) in such bases on dominating charts.
These matrices are integral. The inverse entries are bounded
by the old operator norms, so \(e(C)>0\) for full fields.
Conversely if \(e(C)>0\) the operators have bounds \(1/e(C)\),
by adapting one field element as a monomial and using the
adjugate. One can refine to \(e(C)\) arbitrarily near one by
multiplicativity and choosing a determinant near the infimum.
Fullness is unchanged under a finite weighted Gauss adjunction
by the coefficient rule and the logarithmic variable derivatives.

\begin{lemma}\ResultNode{Lemma}\label{eq:gauss-radius}
If the increments of a formal deformation over \(k\) on
\(z_i\), divided by \(\nu_i\), have coefficient norms at a
given polyradius at most \(b<e(C)^2\), every positive coefficient
of the image of \(f\) divided by \(f\ne0\) has weighted norm
at most \(b/e(C)\).
For a shift preserving a centred model coefficientwise on
a full field, the largest radius \(r_*\) up to any cap
\(h<1\) at which the coefficient bounds are one is positive.
If \(r_*<h\) the joint supremum of the positive normalized
coefficients at \(r_*\) equals one.
\end{lemma}
\begin{proof}
On a dominating chart adapting \(f\) the old increments are
integral series in the new, by the \'etale Taylor formula and
the Laurent rule, using the inverse product for the zeroth
branch. Inverting the linear term gives the bound \(b/e(C)\)
on new increments by induction on degree since the nonlinear
contribution costs at most \((b/e(C))^2/e(C)\). The formula
for \(f\) gives the same bound. Every individual element
converges on some positive disc by fractions over the model,
so a finite coordinate test proves positivity. The inequalities
are closed coefficientwise. If the joint supremum were below
\(b<1\), choose \(C\) with \(e(C)^2>b\). Its finite list of
fractions converges on a slightly larger closed disc with
the same increment bound, by strict dominance on the model
denominators and convergence of their tails at radius below
one. This contradicts maximality below cap.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{eq:gauss-powers}
For an iterative action \(\tau=\sum D_I X^I\) on a valued
field of residue characteristic \(p\) with law \(F\), let
\(U_I=t^I\|D_I\|\) at a positive polyradius and
\[
 q=\sup_{i,a} U_{p^ae_i},\qquad
 \rho=\sup_{i,|J|+|L|>1}
       |[X^JY^L]F_i|\,t^{J+L}/t_i .
\]
For \(q,\rho\le1\) one has \(\sup_{I\ne0}U_I=q\),
with \(U_I\le q\max(q,\rho)\) off the tested indices.
When \(q=1\) some fixed axis has upper limit one on its
power indices.
\end{proposition}
\begin{proof}
Split any untested positive \(I=J+L\) into nonzero parts
without carry. In \(\tau_X\tau_Y=\tau_{F(X,Y)}\) compare
that coefficient. The linear factors give \(\binom IJ D_I\)
with unit multiplier by reduction modulo \(p\). Lower orders
contribute at most \(q\rho\) after weighting by induction,
since some factor is nonlinear and the weights telescope.
Composition costs \(q^2\). For an additive law repeated
splitting bounds \(U_I\) by the product over all digit units.
For general integral laws at common radius at most one,
\(\rho\) is bounded by this radius, likewise by the largest
radius for product laws. At \(q=1\) the last assertion
is immediate unless some tested \(U_I=1\). Compare the term
of degree \(pI\) in \(\tau_X(f^p)=(\tau_X f)^p\).
Nondiagonal products group in cycles of length \(p\), hence
contribute at most \(|p||f|^p\) after weighting. Taking the
diagonal arbitrarily close to equality gives \(U_{pI}=1\).

Both terms of the bound occur. Translation of a Gauss variable
of norm \(w\) has operator norms \(w^{-j}\), by the binomial
formula, inversion and testing its \(j\)-th power. Translate
two independent variables of norms \(t_i/q\) to obtain
\(q^2\) at the mixed index. To obtain \(q\rho\) use a
three-variable law additive in \(X_1,X_2,X_3-X_1X_2\) over
a trivially valued field of characteristic \(p\), taking
\(t_1t_2=\rho t_3\) for \(\rho>0\). Translating a variable
of norm \(t_3/q\) by \(X_3-X_1X_2\) gives that value at
\(e_1+e_2\). The first two translations can also be used
with this law. With \(\rho>1\), \(1/\rho<q<1\) this disproves
the conclusion even with integral law and all radii at most one.
\end{proof}

\subsection{From a generic parameter to the individual coefficients}

For \(L=K(a)\) with \(a\) unit Gauss write
\(B_C=R_C[a]_{\mathfrak m_C R_C[a]}\) and \(H(B_C)\)
for its local henselization. We use pointed \'etale
neighbourhoods with the prescribed residues, realized in
\(L^h\). Their local rings are normal domains, so the generic
maps are injective by flatness and algebraicity. Points lift
uniquely to the henselization. A common bound below one on
the differences between two points persists by the polynomial
difference formula at a simple root and inversion of units.

A family is an isometric automorphism of \(L^h\) over \(k(a)\)
with the generic law \eqref{fr:law} up to uniform nearness.
It extends to the completion. We allow padding with unused
parameters. A stable chart is one for which both signs take
\(R_C\) into \(H(B_C)\) and each branch to itself times
a unit there. Equivalently the family preserves \(H(B_C)\)
with those branch conditions, by the universal property.
Stability persists under branch rescaling by the same argument.

By a carried action we mean an iterative formal action \(\tau_X\)
fixing \(k\) with law \(X_i+Y_i+d_iX_iY_i\), \(d_i\)
bounded and fixed, and satisfying \(\|\tau_X f\|_1=|f|\).
On a subalgebra \(S\) of the given centre, over \(V\) and of
fraction field \(K\), suppose \(\tau S\subset S[[X]]\).
We require a series \(\zeta\in S[[X]]\) satisfying a monic
equation over \(S[X]\) whose derivative at it has a unit
coefficient in the centre, with
\(\bar\zeta=\bar n/\bar d\) for \(n,d\in S[X],\bar d\ne0\).
Each \(\tau f,\ f\in S\), is a quotient in \(S[X,\zeta]\)
with denominator having a unit coefficient. These requirements
persist on adjoining ground constants to \(S\), by multiplying
the finitely many presenting denominators.

\begin{lemma}\ResultNode{Lemma}\label{eq:gauss-recover}
A carried action gives a family at unit Gauss parameters.
If a chart dominating the given centre with monomial
denominators over \(S\) is stable for this family, then
\[
       \tau R_C\subset R_C[[X]],\qquad
              \tau(x_i)/x_i\in R_C[[X]]^\times.
\]
This applies also after adjunction of fixed Gauss variables.
\end{lemma}
\begin{proof}
Use the completed fraction field of series of bounded
coefficient norm over \(K\). The supremum is multiplicative
by taking limits of smaller Gauss norms. The element
\(\zeta\) is the simple lift at \(n/d\). Indeed the monic
equation \(G\) has \(\|G(n/d)\|<1\) on clearing \(d\),
and the divided difference at \(n/d,\zeta\) has norm one,
by clearing \(d\) and reducing coefficientwise. Hence
\(\|\zeta-n/d\|<1\). This argument only uses polynomial
data for the strict inequality.

Thus \(\tau\) maps the field into \(K(X)^h\). Acting on
coefficients and fixing \(X\) gives inverse contractions of
the bounded series ring for the action and its inverse with
argument \(-X_i/(1+d_i X_i)\). The latter change is an
isometric rational substitution. Both restrictions therefore
preserve the same field henselization by the simple lift,
and the two-parameter identity holds there at joint Gauss
arguments by the same calculation in two tuples. Indeed
replacing \(Y\) by \(X+Y+dXY\) and keeping \(X\) fixed is
an isometric formal change with integral inverse.

Put \(R=R_C,\ B=B_C\) and identify \(a\) with \(X\).
The identified simple lift lies in \(H(B)\). Set
\(D=(B[\zeta])_{\rm cen}\). This is a pointed \'etale
local stage, by the monic minimal factor and unit derivative.
Consequently \(K(X,\zeta)\cap H(B)=D\) by contraction of
principal ideals under \(D\to H(B)=H(D)\). A bounded series
\(U\) in this intersection satisfies \(LU=M\) coefficientwise
with \(L,M\in R[X,\zeta]\) and \(L\) having a unit coefficient.
Indeed the nonzero denominator residue in \(\kappa(R)(X)\)
remains nonzero upon using \(\bar\zeta=\bar n/\bar d\)
in the fraction field of \(\kappa(R)[[X]]\).

If \(bU\in R[[X]]\) for any \(0\ne b\in R\), \(U\)
is bounded at each component valuation and each height-one
valuation on \(R[1/\pi]\). There \(L\) has norm one.
Multiplicativity applied to \(LU=M\) puts every coefficient
in every such ring. By normality of the Noetherian generic
ring and Proposition~\ref{eq:components}, \(U\in R[[X]]\).
For \(f\in R\) choose a monomial \(b\in S\) with \(bf\in S\).
Apply this to \(\tau b/b,\tau(bf)/b\), which belong generically
to \(H(B)\) by stability and the Laurent rule. The first
has constant term one, giving the result by division.
Apply it once more to each branch ratio, clearing the branch.
\end{proof}

Use of the completion here matters. With \(K=k\), odd
residue characteristic and \(0<|\pi|<1\), \(Z^2=X^2+\pi\)
has simple residue root \(X\) at the generic centre. In the
uncompleted fraction field a solution would give an even
order equal to an odd order after translating \(X\) by a
square root of \(-\pi\). This translation is invertible on
bounded series over the completed coefficient field since
its constant is small.

\subsection{Detecting the endpoint on a ball}

A coordinate shift is an additive translation of an ordinary
coordinate, or multiplication by \(1+X\) in a multiplicative
one, with the compensating inverse factor on a complementary
branch where applicable. It may start on a framed ring
having extra small multiplicative coordinates outside the
product. Treat these as ordinary coordinates for the
\'etale presentation of Lemma~\ref{mx:sschart}. Thus the
indicated substitution defines the formal shift by uniqueness
of lifting, including its law. We can adjoin bounded fixed
variables and localize at their centre, or transport the
field provided the original centre remains centred.

For cap \(0<h<1\) take the largest invariant radius \(r_*\)
as in Lemma~\ref{eq:gauss-radius}. Adjoin a fixed Gauss
variable \(z\) of that norm. The shift at \(zX\) satisfies
the field bound by the polynomial Gauss rule and formal
inversion on fractions. It is carried by the original local
model with \(z\) adjoined. Indeed in the simple presentation
multiply the primitive root by a sufficiently high power of
\(1+zX\) to clear denominators in its monic equation.
The derivative stays a unit with unchanged reduction and
the root has the original constant reduction. All inversions
for the centre have unit reduction.

Call a shift tight when \(|z^i[X^i]\tau f|=|f|\ne0\) for
some \(i>0\). On any stable chart as in
Lemma~\ref{eq:gauss-recover} adapting these two nonzero
elements, the scaled shift has a \emph{witness}, a unit
positive coefficient on a ring element or in a normalized
branch series. Otherwise the Laurent rule gives constant
normalized reduction on the monomial \(f\), whereas the
specified coefficient divided by \(f\) is a norm-one
monomial, hence a unit.

\begin{proposition}\ResultNode{Proposition}\label{eq:gauss-ball}
Let \(\tau S\subset S[[X]]\) be a one-variable formal shift
on \(S\subset R_C\) with monomial denominators over \(S\),
and \(v\in R_C\) a fixed small nonzero monomial.
For \(P\in\mathcal B(C)\) a translate at \(d\in\Omega^\circ\)
is another point of the ball agreeing on prescribed fixed
elements, including \(v\), with values
\[
          f\longmapsto \sum_{i\ge0}P([X^i]\tau f)(P(v)d)^i
                    \qquad(f\in S).
\]
If every \(|d|<1\) works at all points then, after branch
rescaling, \(\tau_{vX}\) preserves the ring and the normalized
branch series are integral. Conversely these coefficient
conditions give all open translates. Under them the allowed
residues of closed translates form one set independent of
the point. It is the whole field or a finite set containing
zero, finite exactly when there is a witness. For a law
\(X+Y+\lambda XY\) over \(V\) the set is an additive subgroup.
\end{proposition}
\begin{proof}
Take affine generators and branches \(f/b\) over \(S\)
with \(b\) monomial. On every smaller disc in \(d\) the
translated denominator has norm \(|b|\) and the numerator
has norm at most \(|b|\), or exactly \(|f|\) for a branch.
By the Gauss maximum formula and passage to the limit,
for every \(i\) and every \(P\)
\[
       |P(v^i[X^i]\tau b)|\le |b|,\qquad
       |P(v^i[X^i]\tau f)|\le
         \begin{cases}|f|&\text{for a branch},\\
                       |b|&\text{otherwise}.\end{cases}
\]
Use Proposition~\ref{eq:components} to put these quotients
in one rescaled ring. A finite list suffices since one high
power \(v^N\) divided by each of the finitely many monomial
divisors handles the tails. Invert the normalized denominator,
with constant one. This proves the assertion on the generators,
then on the ring by localization. Rescaling changes no branch
ratio. Conversely evaluation of the integral series on the
open disc gives the required points.

At the closed radius, divide by the same divisors. The
quotients are integral by the coefficient conditions and the
Laurent rule, and their reductions are polynomials by
\(|v|<1\). On \(\bar d\) require the normalized denominators
and branch numerators to equal one and the other normalized
numerators to equal the original generator residues. These
are necessary and sufficient. Indeed the specified fractions
then have nonzero denominators and give a centred map by
clearing denominators in the relations. This map agrees on
all of \(S\) by clearing the same fractions in any expression
of an element using the localized generators. For any further
fixed element write it with its own monomial denominator in
\(S\). That denominator cannot vanish under the resulting
map. Evaluation of the fixed identity gives the required
value. These calculations also prove uniqueness.

All residue equations are identities exactly when all positive
coefficients in the tests vanish on reduction, by division and
the Laurent rule. Otherwise the common zeros are cut out by
the square-free part of the common divisor. Composing permitted
translations adds their residues since \(|P(v)|<1\) and
the two series converge simultaneously on \(S\). A finite
set closed under addition is a subgroup. In characteristic
\(p\) its monic polynomial is additive with nonzero linear
term, by adjoining a vector \(b\) to the subspace with
polynomial \(A\) and using \(A^p-A(b)^{p-1}A\).
\end{proof}

Every finite additive subgroup of \(\kappa\) occurs. Lift
its monic additive equation to \(A\in V[T]\) of degree
\(n\), retaining the power indices. Choose small \(\pi\)
with \(|p|<|\pi|^{n-1}\). For independent unit Gauss \(y,w\)
and an independent Gauss variable \(v\) with norm between
\(|\pi|\) and one, irrational in value modulo the ground,
take \(x=v^n(A(y/v)-w)\). Translate \(y\) fixing \(x,v\)
on \(V[v,y,x]\). The chart with branches \(v,\pi/v\)
and residue variables \(y,w\) has monomial denominators.
At scale \(v\) the increment on \(w\) reduces to \(\bar A(X)\)
since mixed terms have factors \(p/v^j\), \(1\le j<n\),
small ground multiples of \((\pi/v)^j\). Thus precisely
the given residues work. For a scale external to the original
field take \(x=\pi^n(A(y/\pi)-w)\), \(v=\pi z\) with \(z\)
independent unit Gauss, and the chart with sole branch
\(\pi\) and residue variables \(y,w,z\). Now the condition
is \(\bar A(\bar z\bar d)=0\).

\clearpage
\section{Simultaneous stabilization over valued~constants}\label{eq:gauss}

Here is the assertion to be proved. In addition to
enlarging the field for the actions we shall change its
valuation once at each step. A determinant estimate will
control the error in lifting a point at the changed valuation.

\begin{theorem}\ResultNode{Theorem}\label{eq:gauss-stable}
On a full field \(K/k\) take finitely many families and
finitely many coordinate shifts \(\alpha_l\) as above with
caps \(h_l\in(0,1)\) and capped invariant radii \(r_l\).
Given a bounded affine model, a finite monomial request and
\(g>1\), there is a weighted Gauss extension by finitely
many variables of norms in \((0,1)\) with a chart satisfying
the following conditions.
\begin{enumerate}
\item It has monomial denominators over the given model with
the variables adjoined, adapting them and the request.
\item It is stable under the families fixing the variables
and under the individual variable tori.
\item For every shift there is a new variable \(w_l\) with
\(|w_l|\le h_l,\ |w_l|<g r_l\), such that the shift at
\(w_l X\), fixing all the new variables, preserves the chart
and has integral normalized branch series. If \(|w_l|<h_l\)
there is a witness.
\end{enumerate}
The variables can be taken jointly Gauss over any specified
finite transcendence degree enlargement containing the
parameter data.
\end{theorem}

\subsection{The word over the residue field}

\begin{lemma}\ResultNode{Lemma}\label{eq:gauss-ambient}
The support, nilpotence and word conclusions of
Corollary~\ref{gl:resbound}, Theorem~\ref{fr:word},
Lemma~\ref{fr:length} and Theorem~\ref{fr:graph} hold here
for isometries fixing \(k\), with the group and parameters
on residues over \(\kappa\).
\end{lemma}
\begin{proof}
Use the Mal'cev--Neumann fields of
\cite[Propositions 3--5, Lemmas 3--4, Theorems 1--2 and
Corollaries 4--5]{frP} with real exponents, taking the
mixed version with \(p\) of value \(-\log|p|\) if necessary.
Take algebraically closed residue field \(\ell\) of
transcendence degree exceeding \(\max(\aleph_0,|k|)\) over
\(\kappa\). Realize \(k\) in the series subfield on its
own group and \(\kappa\), choosing the residue embedding
first by the residue-lifting argument of
Proposition~\ref{gl:liftres} up to full residue and then
using Poonen's Theorem 2. This embeds in \(\Omega\) since
in mixed characteristic the Witt coefficient relations on
each coset modulo \((-\log|p|)\mathbf Z\) are unchanged.
Any valued extension of finite transcendence degree embeds
over \(k\) by the same theorem and the residue degree bound.
Isometries between such subfields extend, with any compatible
residue action, by Proposition~\ref{gl:liftres}. This allows
all subsequent Gauss choices.

Automorphisms of \(\ell/\kappa\) act on coefficients. Leading
coefficient multipliers trivial on the ground value group
extend to characters of \(\mathbf R\) by divisibility of
\(\ell^\times\), adjoining one value at a time. In mixed
characteristic their Teichm\"uller lifts multiply the Witt
coefficients by a common factor on each coset above, thus
preserving the vanishing relations and acting multiplicatively.
For the subgroup fixing all leading terms use
Proposition~\ref{fr:lead} directly. Over a closed coefficient
field \(B\supset\kappa\), a series whose first coefficient
outside \(B\) has term norm \(r\) is at distance \(r\) from
the series field over \(B\), by truncation and the leading
coefficient test of Poonen's Lemma 3. Hence the truncation
and arbitrary displacements of size \(<r\) of
Corollary~\ref{fr:support} work over \(k\). This is the
only series-field input in Theorem~\ref{gl:hnil}. In its
successive quotients, displacement modulo strictly smaller
terms is additive of exponent \(p\) since \(|p|<1\).
Thus the proof there and the change of support base in
Corollary~\ref{gl:resbound} apply with the same dimension
bound.

The hypotheses on moves listed before Lemma~\ref{fr:absorb}
follow from Lemmas~\ref{fr:complete}, \ref{fr:lifts}
and \ref{fr:moves}. Their proofs use only continuity on
the Gauss completion, the generic law and the residue of
that completion. The group proofs now apply over \(\kappa\)
in the residue field \(\ell\). In particular the powers in
the equations of Theorem~\ref{fr:graph} are residue powers.
\end{proof}

A useful strengthening concerns specialization of the
residue parameters. A \(B\)-map from a \(B\)-subalgebra
\(D\subset\ell\) to \(\ell\) lifts on constant representatives
to a contraction on the ring they generate with the series
field over \(B\), including completion and inversions of
units remaining units. Indeed extend to \(D^{\rm perf}\) and
choose a vector basis over \(B\). Its lifts have the maximum
norm on sums over the series field by reduction. In mixed
characteristic use \(W(D^{\rm perf})\) and the induced Witt
map. Modulo \(p^m\) each vector is a finite linear combination
of the basis lifts over \(W(B)\), by successive subtraction
and division by \(p\), \cite[Lemma 3.3.2]{eqKW}. Before
and after specialization this approximates any finite sum
over the series field to within \(|p|^m\) times the largest
coefficient norm. Letting \(m\) increase proves contractivity
and well-definedness on relations.

Adjoin independent Gauss variables \(z_l\) of norms \(r_l\).
Include their tori and the scaled shifts at \(z_l X\) as
families. They fix the other variables. A finite Gauss
adjunction preserves corank. Indeed one variable adds a new
rational value direction unless some positive power has
old norm. In that case the first such power divided by an
old element of equal norm has transcendental residue and
generates the new residue field by reduction of fractions.
The endpoints and strictness of the old axes are unchanged
by the coefficient test on polynomials and inversion.

Assume now positive corank. On an original chart translate
one ordinary small \(y\), fixing all other coordinates,
with cap between \(|y|\) and one. Its invariant radius
\(r_0\le |y|\) is positive. At radius \(r_0\) the displacement
supremum is one by Lemma~\ref{eq:gauss-radius}, already in
arbitrarily high powers along the axis by
Proposition~\ref{eq:gauss-powers}. Adjoin a Gauss variable
\(z_0\) of norm \(r_0\) and use the shift scaled by \(z_0\).
On every nonzero argument its positive terms are individually
strict. For a valuation unit, the residue is algebraic over
the chart residue field. On that field the shift has constant
reduction by the small scale. Apply the field bound to a
lift of the residue equation to see that the shifted residue
series is algebraic over constants and hence constant.
For any other element divide a suitable power by a scalar
times a Laurent branch monomial to obtain a unit. The divisor
is fixed, so the same conclusion follows by taking powers.
Strictness persists on Gauss adjunction. These normalized
series are restricted on the closed unit disc, first on
the original centre by scaling and then on quotients since
the denominator has strictly dominant constant. The same
holds for a nontight scaled axis and its inverse, with
argument \(-X/(1+d z_l X)\) for \(d=0,1\).

This gives the distinguished additive move at every residue
parameter as in \S\ref{fr:genericsec}, since composition on
the centre is summable in both orders and changing a lift
by \(b\) changes the normalized evaluations by at most
\(|b|\). Include its family and the \(z_0\)-torus. Apply
Lemma~\ref{eq:gauss-ambient}. As in the ordinary slots of
Proposition~\ref{fr:motion}, realize the joint generic list
of length \(e\) by \(v_j/v_0\) on further Gauss variables of
a common small norm. Include their tori. In the rest of
the construction write \(K\) for this enlarged field, \(a\)
for a padded nonempty tuple of unit Gauss family parameters
and \(L=K(a)\).

\begin{proposition}\ResultNode{Proposition}\label{eq:gauss-motion}
There is a word \(A_s\) with inverse \(A_s^-\), with
\(e\ge1\) scalar slots \(s\), fixing the added variables and
\(a\). At all unit-bounded arguments it preserves every
initial form, \(A_0=1\), and at some argument its displacement
supremum is one. On points, composing from right to left,
the comparisons
\[
 \begin{array}{lll}
 A_d A_s\sim A_{s+d},  &B_l(d) A_s\sim A_s B_l(d),\\
 A_s G\sim G A_t, & A_t^-G^{-1} A_s G\sim1
 \end{array}
\]
hold at inclusion for joint unit Gauss free parameters,
where \(B_l\) is a nontight axis scaled by \(z_l\) and \(G\)
any family. In the second line use all solutions of
\[
      \Psi_G(s,t)=t^{[q]}-M s^{[q]}+
                     \sum_{p^j<q}(M_j s^{[p^j]}+N_j t^{[p^j]})=0 ,
\]
for a power \(q\) of \(p\), matrices over \(L^\circ\) with
\(|\det M|=1\), and \(s\) free. One common relative bound
\(u_0<1\) works on \(L^\times\).
\end{proposition}
\begin{proof}
Use the word of Theorem~\ref{fr:word} on each row and take
their ordered product, using the actual inverses in reverse
order for \(A^-\). The balanced occurrences cancel the
multipliers on each \(z_i\), and every letter fixes the
ordinary slots. The evaluation argument of
Proposition~\ref{fr:motion} applies since the distinguished
letter is restricted and the family letters act by isometries
on completions. In particular every bounded specialization
on a nonzero argument has the original initial form and
one scalar choice changes the near class. At zero the word
cancels exactly. The first two comparisons follow from
additivity and centrality for the strict axes. For the
third take the target and source lists after and before
\(G\), respectively. The variable tori only multiply an
ordinary slot or divide all slots by a unit \(1+a_i\), so
each list remains generic over the residue data of \(G\).
Apply Theorem~\ref{fr:graph} and lift its coefficients
individually to \(L^\circ\). Every solution is bounded
by dominance of the top powers. Its reduction gives the
required equality on classes. No additivity of the lifts
is used. As in Proposition~\ref{fr:motion}, equality of
the variable values on the two sides extends the comparison
to the enlarged field and to \(L\) by Gauss. Applying
the two inverse moves gives the last comparison. There
are finitely many roots by reduction in the separate monic
top powers. Take the maximum of the bounds including the
family laws at independent pairs.
\end{proof}

\subsection{Extending the comparisons beyond radius one}

A point at \(C\) with parameters means a local \(V\)-map
on \(B_C\) to \(\Omega^\circ\) retaining the branch norms.
We allow the induced embedding of the residue field to vary.
For \(D\) dominating \(C\) a point lifting to \(D\) has a
unique such lift by the monomial denominators. The same holds
on adjoining the parameters since they have prescribed values.
Use \(P\approx P'\) when the parameter values agree, the
residue maps agree and the coordinate differences are bounded
by \(\theta|\nu_i|\), with
\[
                  u_0<\theta<e(C)^4.
\]
Choose \(C\) meeting this inequality and any finite first
requests. It will stay fixed through the comparison.

\begin{lemma}[Comparing simple presentations]\ResultNode{Comparing simple presentations}\label{eq:gauss-section}
Over a normal local domain \(R\) take a common polynomial
open \(D=R[X,1/H]\), \(\bar H\ne0\), and an \'etale algebra
\(B\) with a specified residue section
\(B\to\kappa(R)[X,1/\bar H]\). An equality in \(B\) tested
at one evaluation to a local domain, injective on \(D\) and
reducing through this section, holds at all evaluations to
local domains reducing through the same section.
\end{lemma}
\begin{proof}
By normality the finitely many generic field factors separate
by idempotents in \(B\), as in Proposition~\ref{eq:d01-transfer}.
Exactly one maps to one under the section. Every specified
evaluation therefore uses that component. The test evaluation
is injective on it since it extends generically to a map
of its field into the target fraction field.

Normality matters. In characteristic different from two take
the local ring of \(y^2=x^2(1+x)\) at the origin and
\(Z^2=1+x\) with residue \(1\). At \(x=t\) and
\(Z=\sqrt{1+t}\) both \(y=\pm tZ\) are injective on the
base since \(1+t\) is nonsquare, but only one satisfies
\(y=xZ\).
\end{proof}

\begin{lemma}[Comparison on the completed level]\ResultNode{Comparison on the completed level}\label{eq:gauss-complete}
On a full field put a chart with auxiliary unit Gauss variables
on a common large level. Its completed local ring embeds by
evaluation. For series restricted over that completion, including
localization and completion at a polynomial denominator with unit
Gauss value, equality at one independent Gauss tuple of radii
in \((0,1]\) implies equality at every centred point with bounded
parameters where that denominator is a unit.
\end{lemma}
\begin{proof}
Using Lemma~\ref{mx:forms}, place the simple presentation on
one level with uniformizer \(\varpi\). As in
Proposition~\ref{mx:sstaylor}, complete the centre of the
polynomial ring in the residual variables over that discrete
valuation ring and take the finite unramified extension
with the chosen residue field. Denote this coefficient
ring by \(D\). Then the completed chart is
\[
       D[[X_0,\ldots,X_r,Y]]/(X_0\cdots X_r-\pi).
\]
Indeed the lift of the separable residue generator and the
actual chart equation give the two inverse presentations
by uniqueness of the simple lifts. The ring \(D\) embeds
isometrically by residue independence.

The maximal-ideal topology agrees with the evaluation
topology on the local ring. One direction follows from the
finite small generators. For the other, if evaluations tend
to zero so do all fixed Taylor coefficients for shifts of
the ordinary \(y\)'s, by Lemma~\ref{eq:gauss-radius} at
a common small polyradius. These coefficients commute with
completion and evaluation by continuity, losing at most
their order in powers of the maximal ideal. The translations
fix \(D\). Translate back by \(-y\) to get convergence to
zero for each coefficient at \(Y=0\), since the tails are
uniformly small. In the expansion of
Proposition~\ref{eq:components} for such a coefficient the
distinct branch terms have distinct norms. Thus each fixed
coefficient in \(D\) tends to zero, giving convergence in
the maximal-ideal topology since only finitely many indices
affect a given order. This proves the embedding and the
topology assertion on the completion.

For unit radii clear the denominator in polynomial approximants
to the restricted expression. If the evaluation vanishes,
the coefficient maxima of the resulting numerators tend to
zero by Gauss, hence the coefficients have orders tending
uniformly to infinity by the topology assertion. For unit
arguments \(U\) and strict arguments \(T\) expand first in
\(T\). If the denominator is \(H\), its specialization
\(H_0=H(U,0)\) is nonzero on reduction. Modulo every power
of the maximal ideal, expansion from the polynomial ring
localized at \(H\) into series in \(T\) over the localization
at \(H_0\) is injective. Clear \(H\) and use that \(H_0\)
is regular by the filtration over the residue field.
At the given Gauss tuple the expansion converges by strictness
of the \(T\)-radii, with errors from approximants tending
uniformly to zero. Gauss forces all its evaluated coefficients
to vanish, so the unit-radius test and these injections
give the assertion.

Fullness matters here. In a common valued overfield take
\(l=\overline{\mathbf F}_p,\ k=\overline{l(t)}\), and
\(y\in t l[[t]]\) transcendental over \(k\) by countability.
The ring \(V[y]_{\rm cen}\) has sole branch \(t\) and
one ordinary parameter. Differentiation in \(y\) sends
each difference from a polynomial truncation to one.
In the completed level \(l[[t,Y]]\) the series \(Y-y(t)\)
vanishes at inclusion and survives at the centred point
\(Y=0\).
\end{proof}

\begin{lemma}[Point comparisons]\ResultNode{Point comparisons}\label{eq:gauss-four}
There are six decreasing levels of liftable points above
level zero at \(C\), and numbers \(\rho_A,\rho>1\), with
the following properties.
\begin{enumerate}
\item Each signed move \(G,A_s,B_l(d)\) costs one level
and fixes the parameter values \(a\). Here
\(\|s\|\le\rho,\ |d|\le\rho_A\), and \(r_l\rho_A<1\)
for the scaled axes. Inverse pairs cancel from level two.
\item The comparisons of Proposition~\ref{eq:gauss-motion}
hold with \(\approx\) from level three, or level five for
the four-letter word. Use the constraint evaluated at the
starting point, with its coefficients in a lifted ring.
After inverse family motion the appropriate coefficients
are the inverse images at the original point.
\item There are successive refinements \(C_2,C_3,C_4\)
above level six and small ground scalars \(\lambda_2,\lambda_3,
\lambda_4\) in increasing norm with \(|\lambda_4|\rho\le1\).
Both signs of \(A_s\) evaluate from \(C_i\) to \(C_{i-1}\)
for \(2\le i\le4\), \(C_1=C\), by simple presentations in
\(\lambda_i s\) on the bounded disc. They preserve residues
and leading terms of the target branches. The family maps
and their inverses from \(C_2\) to \(C\) are given by
elements of \(H(B_{C_2})\), including their branch ratios.
Arbitrary finite additional requests at \(C_2\) may be made
after fixing \(\rho_A\).
\end{enumerate}
\end{lemma}
\begin{proof}
We first explain the presentations. For a bounded element
of \(L^h\) use a separable primitive equation \(P\) and a
nearby rational approximation \(b\). Set the unknown
equal to \(b+hZ\), dividing the equation by \(hP'(b)\).
Take \(|h|\) sufficiently small relative to the nonzero
derivative and the higher coefficients, then \(b\) sufficiently
close. This gives \(Z\) as a polynomial in \(Z\) with
strictly small coefficients, selecting its unique bounded
solution. The rational coefficients in \(a\) can all be
placed on a later chart by dividing through by a largest
denominator coefficient and adapting the finite list over
\(K\). Consequently all bounded henselian values in any
finite request are realized in a later \(H(B_D)\). This
includes old family images of affine generators, branch
ratios and inverses. Whole-ring preservation across these
two levels follows by localizing, since units and small
elements have their prescribed norm classes by isometry.

For the motions \(A_s,B_l(d)\) we need presentations over
\(K\) itself on bounded parameter discs. Their normalized
values on each nonzero field element have constant reduction
one. We detail why they admit polynomial systems with
constant residue solutions, and why these extend to a
slightly larger radius. For one scaled shift use the
shifted simple equation at the original primitive root
with scale \(z_i\). Its residual system is unchanged.
Auxiliary inverse denominators with unit constant reduction
are given by the multiplication equation. The same holds
for the inverse shift. To divide an output by a scalar of
arbitrary norm when its coefficient norm allows this,
choose small \(h\in k\) dominating the finitely many small
coefficients. Lift the constant residue solution by successive
linear corrections modulo \(h^m\), using the constant inverse
Jacobian modulo \(h\). These are polynomials in the parameters.
Choose \(m\) so \(|h|^m\) is smaller than the divisor norm.
Replacing the unknowns by the approximations plus \(h^m Z\)
and dividing by \(h^m\) keeps the reduced linear part
invertible. One further correction ensures zero reduced
constant when necessary. Divide the approximating polynomial
of the output coefficientwise, and the remainder through
its factor \(h^m\). Thus normalized values on numerators and
denominators from the shift centre give presentations on
all fractions. Their normalized denominators have reduction
one by strictness.

More explicitly these systems can always be written with
small unknowns satisfying polynomial fixed point equations
with all coefficients small. After subtracting a polynomial
approximation use a scalar factor strictly between the error
bound and one, and invert the constant linear part. The
remaining higher terms then have the small scalar factor.
In an output with prescribed constant reduction every
nonconstant term is small after this substitution, by the
coefficient bound at a unit Gauss parameter. This description
persists on extending to \(K^h\). Apply the map to the
coefficients of a simple system as in the first paragraph,
retaining their bounds and reductions, and solve with the
same residue. On the closed disc this is the continuous
extension by convergence of the successive corrections.
Ordinary slots act by actual automorphisms of \(K^h\) since
the slots were incorporated in \(K\). Composing the systems
therefore keeps this description. When inserting earlier
outputs into later systems, small coefficients stay small
and the block triangular linear part remains invertible.
One may normalize the final output by the same division
argument. This proves the assertion for the whole word,
its reverse and the extra axes.

For a finite list rescale parameters to \(U=\lambda s\),
where \(|\lambda|<1\) is sufficiently near one that all
small coefficients stay small after the finitely many
divisions by its powers. Put these data on the next chart,
including bounded quotients by small ground scalars for all
strict coefficients. All resulting identities extend on the
closed \(U\)-disc by Lemma~\ref{eq:gauss-section}, testing
at \(U=\lambda s\) for independent unit Gauss \(s\).
In particular one can use just the affine generators,
their branch ratios and any finitely many unit inverses.
The unchanged reductions ensure localization. The same
test with the quotient of two scales proves compatibility
on further charts. It also proves exact cancellation,
using the actual inverse word at the same unit Gauss
parameter. For \(G\) the corresponding test takes place
on the parameter localization and follows by uniqueness
of the pointed lifts. The constructions fix \(a\).
They compose on descending chains by substitution, as
the new parameters are ground multiples of the arguments
and the carried residues are independent of those arguments.

For precision build a chain \(D_0=C,\ldots,D_{30}\) of
such steps with each branch and small coordinate adapted
at the next. Put the constraint coefficients in \(B_{D_1}\)
and include their inverse family images at the next step.
Level \(j\) consists of points restricted from \(B_{D_{5j}}\).
All choices of parameter scales in this finite chain can
increase in norm. A word of length at most four is represented
over \(B_{D_4}\) in the common bounded variables \(\mu Z\)
for the largest scale norm used, with \(Z\) the external
arguments. For the family law use two independent parameter
tuples, placing the law coefficients already on \(D_1\).
The combined tuple is Gauss by the invertible affine change
in the second tuple. Only unit denominators have to be
inverted in that parameter localization.

We verify transfer of a comparison. For a coordinate take
\(h=|\nu_i|\), and for any affine generator take \(h=1\).
At inclusion the difference is bounded by \(u_0 h\) on
the generic tests. Approximate its presentation by a
polynomial \(P(\mu Z)\) within \(\beta h\),
\(u_0<\beta<\theta\), uniformly at all points lifting
to the next chart. Indeed at each stage the finitely many
small coefficients are bounded by fixed small ground
multiples there, using adaptation of the preceding small
coordinates. Newton correction therefore gives the required
polynomial precision. For the family law this is over the
joint parameter localization, and for the equation with
constraint the only external variables are \(s,t\).
Over the polynomial ring of the free variables reduce
in the monic top powers of \(t\). The quotient is free on
the box of exponents below \(q\), since degree decreases
and replacements on two separate top factors commute.
The coefficients of the characteristic polynomial of
multiplication by \(P\) in positions \(j\ge1\) are bounded
by \((\beta h)^j\) at the generic test. Every eigenvalue
is an evaluation at a root, by passage to a maximal ideal
of the finite algebra, including when it has nilpotents.
The Gauss test gives this bound coefficientwise. With no
constraint take the rank-one algebra.

Choose ground norms strictly between \((\beta h)^j\)
and \((\theta h)^j\), and put the coefficients divided
by these factors on \(D_5\), refining it if needed.
Monic reduction and Cayley--Hamilton persist under evaluation.
Thus for a common radius strictly above one the eigenvalue
bound becomes at most \(\theta h\), since there are finitely
many degrees to allow for. The same bound holds for the
original difference. On generators it ensures equality
on reduction, also on unit localizations. This proves the
comparisons, including transfer of the two-parameter law.
Inverse images of constraint coefficients evaluate at
the moved point by the family presentations.

Choose \(\rho_A>1\) below these radius thresholds, including
the reciprocal scales and \(1/r_l\). Construct the three
further steps with their extra requests and then choose
\(1<\rho\le\rho_A\) also below the last reciprocal scale.
The earlier extra-axis range still applies in compositions
at the six levels. This proves the lemma.
\end{proof}

\subsection{The changed valuation}

Choose \(r\in(\rho^{-1},1)\) no positive power of which
belongs to \(|K^\times|\), possible by countability. Take
\(u,s_*,c\) jointly Gauss over \(K(a)\) with norms \(r,1,1\),
the latter two tuples of length \(e\). Set \(z=s_*/u\),
\(R=1/r\). At the inclusion \(I\) evaluate \(Q=A_z I\)
on \(R_{C_3}\) by the fourth presentation, extending by
\(Q(u)=u\) and fixing \(a,c\).

\begin{proposition}\ResultNode{Proposition}\label{eq:gauss-push}
The field \(Q(K)(u)\) is full of smaller corank, and
\((a,c)\) is unit Gauss over it. Each \(G\) gives a
matching family on this field, using its two presentations
on the moved centre. There is also a family given by the
transition \(A_{c/u}\), and the individual torus on \(u\).

On this field with any further fixed Gauss variables, consider
a chart \(D\) over the image of an affine model of \(C\)
with all variables adjoined, with monomial denominators.
Require domination of the image of \(C_3\), with all its
branches and all the variables monomial. A point of its
ball, also relative to a conjugate centre, admits every
change \(\approx\) on \(C\) fixing the variables, by lifting
within that same ball.
\end{proposition}
\begin{proof}
The expansions on \(C_3\) are restricted in \(\lambda_4 z\)
over \(\widehat K\), with identity constant term. Hence
evaluation is injective by Gauss and gives the stated
extension on fractions. Indeed \(z,u,a,c\) are jointly
Gauss over \(K\) by Laurent substitution and \(Q(K)\)
lies in the closure of \(K(z)\). Residues on \(C_3\) and
initial terms of its branches persist. At radius \(R\)
the dominant terms of any one nonzero expansion have one
total degree by the choice of \(r\). Some such degree \(m\)
is positive. Otherwise all unit-disc displacements would
be bounded by \(r\) relatively, extending by fractions
to the field, contrary to Proposition~\ref{eq:gauss-motion}.
For an argument \(f\) with this positive degree, \(u^m Q(f)\)
has leading form a nonconstant homogeneous polynomial in
\(s_*\) over the graded field of \(K\). Raise to a power
and divide by a ground scalar times an image branch Laurent
monomial of the same norm, using rational spanning by the
branches. Its residue is transcendental over \(\widetilde K\).
All old independent values and residues are retained on
\(C_3\), and the value rank increases by exactly one using
the ambient Gauss field and \(u\). This proves the drop.

\emph{The determinant.}
Take any chart \(C'\) dominating \(C\) with \(e(C')\)
arbitrarily close to one. Extend its dual derivations with
bound \(1/e(C')\) to the completed Gauss extension, fixing
\(z,u\) and the other variables. The matrix of values on
the images of the coordinates of \(C\), divided by their
image normalizers, has determinant of norm at least \(e(C)\).
Indeed differentiate the expansions and take the determinant
before division. The constant term is the original determinant
and the normalizer norms are unchanged. Gauss gives the lower
bound. The logarithmic derivations of the new variables fixing
\(z\) give the remaining identity block. Inverting this fixed
matrix bounds all partials on the new field and proves fullness.

Factor through the logarithmic basis of \(D\). The factor
obtained by differentiating its coordinates has entries
bounded by \(1/e(C')\), so the other determinant \(J\)
has norm at least \(e(C)\) on letting \(e(C')\to1\).
It is a monomial on \(D\). Indeed the matrix is integral by
the Laurent formula, and its inverse has only monomial
denominators by the quotient rule on the stated model with
variables. Use Proposition~\ref{eq:components} after inverting
the product of the branches. Thus every point of the indicated
ball has the same \(|J|\). For a change \(\approx\) solve
the old-coordinate increment equations at this point by
the Taylor formula, with the variable increments zero.
The inverse linear matrix has norm at most \(1/|J|\).
On the closed ball of radius \(\theta/|J|\) the resulting
iteration contracts with factor \(\theta/|J|^2<1\).
The solution gives the prescribed point on \(C\) by unique
simple lifting in its residue class. It stays in the same
ball of \(D\).

At an isometric reference point this proves more. Use such
a \(D\) adapting any one nonzero element, available by
Theorem~\ref{eq:valued} and the denominator requests. Its
value remains nonzero with relative change at most
\(\theta/e(C)\) by the Laurent rule, also on the unit
factor by Taylor expansion. Hence the new point is an
isometry uniformly near the reference on the field.
The same argument before the push uses directly the lower
bound \(e(C)\). In either case the bound extends over fixed
Gauss parameters by taking fractions.

\emph{The matching actions.}
For the equations \(\Psi_G(s,t)=0\) with one tuple fixed
of radius \(R\), there are solutions for the other tuple,
all of norm at most \(R\), by the monic box calculation in
either order and top dominance. If the given tuple is Gauss
over the coefficients, so is each solution. Multiply the
equations by \(u^q\). The lower terms disappear on reduction
and the top powers are related by an invertible matrix,
so algebraic independence of the normalized residues
persists when the given tuple times \(u\) is unit Gauss.
Equivalently one may apply the graded polynomial maximum
test to the top powers. For unchanged residues of the
coefficients and the same fixed tuple, the other solutions
change by strictly less than \(R\), by injectivity of residue
Frobenius. These facts apply to the inverse family transforms
of the coefficients too.

Choose \(s\) solving \(\Psi_G(s,z)=0\) at \(I\), and
\(t\) solving \(\Psi_G(z,t)=0\) at \(G^{-1}I\), by the
inverse-transformed equation at \(I\). The last comparison
of Proposition~\ref{eq:gauss-motion} gives
\[
   W=A_z^-G^{-1}A_sGI\approx I,\qquad
   W'=A_t^-G^{-1}A_zGG^{-1}I\approx G^{-1}I .
\]
Each close point extends isometrically on \(K(a)\) by
the preceding argument. The corresponding Gauss parameters
remain Gauss by preservation of initial terms, since the
coefficient field closures for \(G^{\pm1}I\) are the same
as for \(I\). Thus \(A_zW,A_sGI,A_tW'\) on \(B_C\)
are conjugates of \(Q\) by ambient isometries fixing \(a\),
by Lemma~\ref{eq:gauss-ambient} and uniqueness of lifts.
Cancellation gives
\[
                  G A_z W=A_s G I,\qquad A_t W'=G^{-1}Q .
\]
The word lengths allow both cancellations from level six.
Since the expressions on \(B_C\) are in \(H(B_{C_2})\),
this proves the correct pushed norm for their images in
both signs, on all of \(B_C\) and hence on \(K(a)\)
by fractions. The values are in the new field henselization.
Their compositions are inverse there by uniqueness of the
pointed roots and exact cancellation on \(B_C\). In detail
an isometric image of an intermediate point supplies the
unique lift to the second centre by the monomial denominators,
so evaluation of the second sign computes the actual composite.
Fix \(u,c\) by Gauss extension. The family law transfers
at a joint Gauss pair by the last part of the comparison
proof and the uniform determinant bound. The law coefficients
are the \(Q\)-images of the old ones.

For the transition,
\(A_{c/u} Q\approx A_{z+c/u} I\), the latter a conjugate
of \(Q\) since \(s_*+c\) is unit Gauss. The comparison extends
to fixed \(u,a,c\), since \(s_*+c,u,a,c\) are jointly Gauss
with the indicated radii. This proves isometry of the
transition by the same determinant estimate. For the inverse,
\(A_{c/u}A_{-c/u}Q\approx Q\) and \(A_{-c/u}Q\) is also
isometric by the same argument. Apply the actual inverse
letter to the first point and cancel to get the second.
Both are conjugates of \(Q\) fixing the external parameters,
so the inverse evaluation too is isometric. The two simple
presentations therefore give inverse maps of henselizations.
Applying addition at independent \(c,c'\) and their sum,
with the same determinant bound on the field, gives the
additive law up to uniform nearness. The torus follows
immediately from Gauss independence of \(u\).
\end{proof}

\subsection{Returning a chart by specialization}

The next two facts separate the algebraic return from the
question of stability. In particular the first needs no
finiteness theorem for normalization.

\begin{lemma}\ResultNode{Lemma}\label{eq:gauss-root}
Let \(R\) be a normal local domain, \(F=\operatorname{Frac}R\),
and \(E/F\) finite inside \(\operatorname{Frac}H(R)\).
Then \(E\cap H(R)\) is a pointed local extension obtained by
adjoining one root of a monic minimal polynomial over \(R\)
with simple residue zero.
\end{lemma}
\begin{proof}
Choose one pointed \'etale local stage whose fraction field
\(J\) contains \(E\), by taking numerators and denominators
of finitely many generators. By the standard presentation
\cite[Tags \stacks{0BSK}, \stacks{00UE}]{Stacks},
\(J=F(b)\) for a root of a monic equation with derivative
invertible at the selected residue. Subtract a lift in \(R\)
of that residue. Now \(b\) reduces to zero. Its monic
minimal polynomial belongs to \(R[T]\) by normality and
has zero as a simple residue root.

Put \(\theta=N_{J/E}(b)\). In a splitting field choose
a prime over the indicated maximal ideal in the integral
closure of \(H(R)\), using the distinguished inclusion of
\(J\). Exactly one conjugate of \(b\) reduces to zero,
all the others being units there. The factors in the norm
for the different embeddings of \(E\) partition this list.
Thus exactly one image of \(\theta\) reduces to zero.
It follows both that \(\theta\) is primitive over \(F\)
and that its monic minimal equation, again over \(R\), has
simple residue zero. The chosen root is in \(H(R)\) by
normality, and the corresponding localization of
\(R[\theta]\) has henselization \(H(R)\). Contract fractions
by faithful flatness.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{eq:gauss-back}
Let \(R_2=(A_2)_{\rm cen}\) and \(R'\) be chart rings in
fields \(E,E'\) respectively, with \(R'\) containing a
model \(A'\) with monomial denominators. Assume
\[
      A'\subset H(R_2),\qquad R_2\subset H(R'),\qquad
              \mathfrak m_2\subset\mathfrak n H(R')
\]
by the chosen local inclusions where defined, with the
branches of \(R_2\) scalar Laurent monomials in those of
\(R'\) times units of \(H(R')\). There is a chart \(R_0\)
on \(E\) dominating \(R_2\) with monomial denominators over
\(A_2\), with \(H(R_0)=H(R')\) and corresponding branches
differing by units there.
\end{lemma}
\begin{proof}
The compositum \(J=EE'\) is finite over both fields by the
inclusions. Write
\[
 B=J\cap H(R_2)=(R_2[\theta])_{\rm cen},\qquad
 D=J\cap H(R')=(R'[\xi])_{\rm cen}
\]
by Lemma~\ref{eq:gauss-root}, scaling \(\theta\) by a unit
denominator to put its monic equation over \(A_2\).
Both are charts by Lemma~\ref{eq:rootcentre}, with
\(A'\subset B\subset D\). Localize \(A_2[\theta]\)
at its \(D\)-monomials. This localizes \(B\), since it
inverts all its initial norm-one denominators. It contains
\(R'\) by the denominators over \(A'\) and then \(\xi\)
by normality. It contains \(D\) since every \(D\)-monomial
in the localization is already invertible there. Now the
constant coefficient of the minimal equation of \(\theta\)
belongs to \(\mathfrak n H(R')\), hence to \(\mathfrak n D\)
by division by one ground scalar. Lemma~\ref{eq:rootcentre}
gives \(R_0=E\cap D\) with \(D=(R_0[\theta])_{\rm cen}\).
The branch ratios lie in \(D^\times\) by intersection.
Thus domination and the denominators follow by that same
lemma, and both henselizations equal \(H(D)\).
\end{proof}

The chart balls in the last lemma identify on this common
ring. In fact every point extends uniquely to the local
henselization, and multiplying a branch by a unit preserves
its strict relative displacement since the unit retains
its nonzero residue.

Adjoin a further tuple \(b\) of small Gauss variables,
jointly over the previous data. Write \(v=(u,b)\),
\(E=K(v)\). Suppose \(D\) as in
Proposition~\ref{eq:gauss-push} on \(Q(E)\) adapts the
third small coordinates, \(v,\lambda_3/u\), and is stable
for the matching families, the transition and the tori of
\(v\). Write \(A\) for a fixed affine model of \(C\)
containing its coordinates, with \(A[v]\) used for the
denominators. In this notation the image models and
field expressions are always identified abstractly with
their inverse images under \(Q\).

\begin{lemma}\ResultNode{Lemma}\label{eq:gauss-change}
For suitable \(\delta\in V^e\), specializing \(s_*\) to
\(\delta\) gives an embedding
\(\vartheta:E\to\widehat E\) fixing \(v\), via the
presentation \(A_{\delta/u} I\). The centre of the transported
affine model of \(D\) is a chart \(D'\) on \(\vartheta(E)\)
with the same branches transported. There is a chart \(C_0\)
on \(E\) above \(C_2\), with monomial denominators over
its affine model with \(v\) adjoined, whose henselization
and ball are those of \(D'\). We can impose preservation
of any further finite list of \(Q\)-norms, including finitely
many monomial and denominator tests on \(D\).
\end{lemma}
\begin{proof}
For injectivity clear denominators to a polynomial in \(u,b\)
over \(A\). At a fixed \(b\)-exponent the highest \(u\)-power
has nonzero coefficient after the substitution, since
\(A_0=1\) and positive terms lower the power. Apply the
Laurent Gauss rule and convergence. The inverse presentation
on the moved third ring recovers the original second ring
by Lemma~\ref{eq:gauss-section} and cancellation. Thus the
fields are mutually dense by root iteration. Any finite set
of \(Q\)-norms can be retained, since for finitely many
numerators and denominators one can avoid the zero sets of
their nonzero leading polynomials in \(\bar s_*\) over the
residue field of \(E\), on the infinite subfield \(\kappa\).
Normalize each polynomial by a largest coefficient.

Take a finite affine presentation of \(D\), including the
simple presentation of Lemma~\ref{eq:branches}, its derivative
and the finitely many unit denominators for passage between
the two presentations. Include generator bounds, branch
norms, small coordinates and the unit factors and quotients
in all requested monomial identities and adaptations. Include
the denominators over \(Q(A)[v]\) of each generator. These
survive on the specialized model. Thus the new centre
is still \'etale over the branch model at the new prime,
and its branches remain independent in value. They give
the correct rank, since the values of \(E\) are rationally
spanned modulo ground values by the old branches and \(v\),
all still monomials of their old norms on \(D'\).

The residue degree may drop at this specialization. Retain
the old residual tuple of \(C_3\) in the new ring. For a
basis of the lattice of \(\beta\) with \(|v^\beta|\in
|K^\times|\), choose \(h\in K\) of matching inverse norm.
A power \(h^d\) divided by an old scalar Laurent monomial
\(m\) has norm one, hence residue algebraic over the old
chart residue field. Include the unit identities of
\(m v^{d\beta}\) on \(D\). They retain their actual residues
from \(E\) since \(\vartheta\) preserves old branch initial
terms. Thus the residue of \(hv^\beta\) is algebraic over
the new centre residue field. These tests suffice for every
Gauss fraction by division by one leading term. Mutual
density therefore gives the required full residue transcendence
degree. Modulo the branches and \(\mathfrak n\) we have
a smooth local ring over \(\kappa\), by the \'etale
presentation. Choose regular parameters and a separating
residue basis there and lift them. The dimension formula
gives precisely the required numbers of ordinary and
residual entries. This constructs \(D'\).

For the lower model first form a chart \(C_2'\) on \(E\)
by a Laurent change in the independent branches of \(C_2\)
and \(v\). Take a basis of the saturated kernel of values
modulo ground values and complete it to an integral basis.
Scale the first terms to norm one, making them residual
coordinates. Their \(v\)-exponents are independent, hence so
are their residues over the old residue field by Gauss.
Scale the others just below one, supplying a complementary
branch and adapting the old branches, \(v,\lambda_2/u\)
by Lemma~\ref{eq:branches}. This gives a chart by base change
of the old \'etale presentation. On the torus the change is
invertible and localization is injective by flatness over
the new toric base. The new Laurent generators have monomial
denominators over the old affine model with \(v\).
Rescale \(D\) first to adapt their images and include
these identities among the finite tests just made.

Put \(S=H(R_{D'})\). Ensure that the third affine
generators, branch identities and small coordinate adaptations
on \(D\) are retained. Thus
\(\vartheta(R_{C_3})\subset R_{D'}\), since old unit
residues are unchanged. Evaluate the inverse from \(C_3\)
to \(C_2\) in \(S\) using \(\lambda_3\delta/u\). All its
small coefficients belong to \(\mathfrak n S\), since the
third maximal ideal is generated by the small coordinates
and small ground constants. Its simple system therefore
retains the old values modulo \(\mathfrak n S\), and all
branch ratios are units congruent to one. This yields
\(R_{C_2}\subset S,\ \mathfrak m_{C_2}\subset\mathfrak n S\).
The same holds for \(C_2'\), since each new Laurent generator
differs from its transported version by a unit congruent
to one, and the small ones were adapted. Conversely
\(\vartheta(A)[v]\subset H(R_{C_2'})\) by the positive
presentation at \(\lambda_2\delta/u\).
Lemma~\ref{eq:gauss-back} gives the desired \(C_0\).
\end{proof}

\subsection{Which points return?}

Use points on \(B_C\), recording also values for \(v\)
of their given norms. The levels and \(\approx\) include
this extra information, with equality on \(v\) in the latter.
All the preceding moves fix \(v\). An original centre is the
inclusion \(I\) with \(v\) or any ambient conjugate over
\(k(a)\). A pushed centre is \(Q\) or such a conjugate.
Write \(\mathcal B(P)\) for the relative ball of \(D\)
at a pushed centre, restricted to these data, allowing \(a\)
to vary by strictly less than one. A lift to \(D\) is unique
by monomial denominators over \(Q(A)[v]\). Thus two such balls
meeting coincide, by the ultrametric inequality. Each point
of one is of level six by restriction to the third centre,
and any point \(\approx\) to it is in the same ball by
Proposition~\ref{eq:gauss-push}.

Call \(s\) generic at \(P\) if \(P(u)s\) is unit Gauss
over the field of the point values, and a change tiny if
its norm is strictly below \(R\). Tiny changes preserve
genericity. For an original centre \(P\), \(A_sP\) at a
generic \(s\) is a pushed centre, by extending the isometry
sending \(s_*\) to \(P(u)s\). The same holds starting at a
pushed centre by the transition family. For original \(P\)
set
\[
       \mathcal D(P,s)= A_s^-\big(\mathcal B(A_sP)\big).
\]

\begin{lemma}\ResultNode{Lemma}\label{eq:gauss-disc}
These sets are independent of the generic parameter. They
lie in level five. For \(P'\) of level at least four,
\(s\) generic at \(P\), and \(s'-s\) tiny,
\[
          P'\in\mathcal D(P,s)
               \quad\Longleftrightarrow\quad
               A_{s'}P'\in\mathcal B(A_sP).
\]
\end{lemma}
\begin{proof}
First, for a pushed centre \(T\) and \(d\) generic there,
\(A_{d'}\) carries \(\mathcal B(T)\) onto
\(\mathcal B(A_dT)\) whenever \(d'-d\) is tiny.
Use the transition isometry at \(c=T(u)d\). At a point
\(T'\) of the ball put \(c=T'(u)d'\), which changes this
unit tuple by less than one since \(u\) is monomial.
Adjoining the new tuple preserves equality on reduction and
the common strict bound, by unit Gauss localization at the
anchor. The bound extends to the local henselization by the
simple root comparison. Precompose by the transition, using
stability and unit branch ratios. The resulting point uses
argument exactly \(d'\) since \(c/T'(u)=d'\), and
\(\lambda_2/u\) belongs to the ring by adaptation of
\(\lambda_3/u\). For the reverse use the inverse transition
on a target point with its own \(u\)-value times \(d'\).
The same estimate holds there and the two maps fix \(a,c,v\),
so cancellation is exact.

With \(s'=s\) the displayed test follows already at level
two by cancellation, and the level-five assertion follows
from the cost of one inverse. If \(t\) is generic at \(P\)
and \(t-s\) generic at \(A_sP\), the preceding transport
and the addition comparison give
\(\mathcal D(P,s)\subset\mathcal D(P,t)\).
Indeed apply \(A_{t-s}\) to the two points in the same
ball and absorb both addition errors there. For two generic
choices \(s_1,s_2\), choose \(P(u)t\) unit Gauss over all
the data including the two translated points. Then \(t-s_i\)
is generic at \(A_{s_i}P\), and \(s_i-t\) is generic at
\(A_tP\). For the latter, the point values at \(A_tP\)
lie in the completion of the original field of values with
\(P(u)t\) adjoined, by root iteration. The joint Gauss
calculation over that completion therefore applies. This
proves independence in both directions. Finally for a tiny
change \(s'-s\) use such a \(t\). Transport with \(t-s,t-s'\)
in the reverse implication and with \(s-t,s'-t\) in the
forward implication. Addition and absorption as above give
the two tests. Level four suffices for each word used.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{eq:gauss-return}
With the finite choices in Lemma~\ref{eq:gauss-change}
enlarged if necessary, the points of the ball of \(C_0\)
with unit parameters are exactly \(\mathcal D(I,z)\)
on restriction. After rescaling, \(C_0\) is stable for
the original families and the individual tori of \(v\).
For each point of that ball there is a corresponding point
of \(\mathcal B(Q)\) with the same values of \(v\). At the
two points the existence of a translate in their respective
balls by any \(B_l(d)\), \(|d|\le\rho_A\), is equivalent.
\end{proposition}
\begin{proof}
Denote the restricted ball of \(C_0\) by \(\mathcal U\),
allowing the indicated changes of \(a\). Both \(a\) and
\(s_*\) are jointly Gauss over \(\widehat E\); the common
henselian ring of Lemma~\ref{eq:gauss-change} lies there.
Thus extension to the parameter localization is legitimate.
Put
\[
   \lambda(P)=\delta/P(u),\qquad
   F(P)=A_{\lambda(P)}P,\qquad d_0=z-\delta/u .
\]
By the two presentations used in that lemma \(F(\mathcal U)\)
is the ball of the transported model \(D'\), restricted on
the transported first ring, with the same parameters and
variable values. Indeed evaluating the positive presentation
agrees there with restriction to \(\vartheta(A)\), while
evaluating the inverse recovers the original restriction.
Both point sets lie in level six by their respective lifts
to the second centre. The parameter \(\lambda(P)\) stays fixed
under both moves, and differs from \(\lambda(I)\) by a tiny
amount whenever \(P(u)\) differs from \(u\) by less than \(r\).

\emph{Comparison at the specialized centre.}
We claim
\[
                    A_{d_0}F(\mathcal U)=\mathcal B(Q).
\]
Here one must verify surjectivity as well as pointwise
inclusion. At its anchor \(A_{d_0}F(I)\approx Q\) by
addition. In the transition on \(D\) the unit argument now
has value \(u d_0=s_*-\delta\), unit Gauss over
\(\vartheta(E)(a)\). Choose a finite affine presentation of
\(D\), including its branches, \(v\), the third generators
and the monomial denominator tests over \(Q(A)[v]\).
Use pointed systems for the transition on these generators
and for its inverse, including the branch ratios, their
inverses, and the equality with the indicated moves on the
first ring. Include also the inverse identities on the
generators. There is a finite list of unit tests in this
description. Indeed a finite set of elements and equalities
in a henselization occurs on one pointed \'etale stage.
For a composite, start with the inverse expressions and
include images of all their coefficients and inverted
denominators under the forward map, with reciprocals of
the unit images. The linear determinant and the selected
residue equations are included. Affine relations may be
tested on a finite generating list by finite presentation
as in Lemma~\ref{mx:forms}.

All these systems and identities can be evaluated at the
transported centre. For each coefficient in the localization
retain its finite expression over the affine model with
the unit denominators. For a polynomial unit denominator in
\(a,c\) retain a coefficient of norm one and the bounds
on all the others. Retain strict inequalities for coefficients
required to vanish on reduction, including the residual
system errors after clearing denominators. These are finite
\(Q\)-norm tests before choosing \(\delta\), also for the
images of the inverse denominators just described, since
the residues of pointed outputs are given by their chosen
rational approximations. The embedding of the abstract
fraction field into \(\vartheta(E)(a,s_*-\delta)\)
preserves the polynomial identities. Simple-root evaluation
therefore realizes the prescribed identities on the indicated
opens, by Lemma~\ref{eq:gauss-section} or directly by
factoring through the finite pointed stage.

On each point \(T\) of the transported ball evaluate using
\(c=T(u)d_0\). These values differ from \(s_*-\delta\)
by less than one. Every retained unit test remains valid,
and all values on the finite model agree on reduction with
the output at the transported anchor, relatively on branches.
The output at that anchor is the lift in \(\mathcal B(Q)\)
already obtained by absorption. Indeed on the first ring
the argument is \(T(u)d_0/T(u)=d_0\) and the affine lift
is forced by the monomial denominators. Thus all the outputs
extend to points of the asserted target ball. Conversely at
any target point use its own \(u\)-value times \(d_0\) in
the inverse expressions. At the shifted anchor they recover
the transported anchor by the retained composite identities.
Their denominators stay units and the branch ratios remain
units throughout the target ball, so they give a point of
the transported ball. Applying the forward map returns the
given point by inverse cancellation on the first ring and
then uniqueness of the affine lift. This proves the claim.

Now for \(P\in\mathcal U\) the claim and approximate addition
put \(A_{\lambda(P)+d_0}P\) in \(\mathcal B(Q)\).
Since \(\lambda(P)+d_0-z\) is tiny, Lemma~\ref{eq:gauss-disc}
gives membership in the disc. Conversely a disc point has
\(|P(u)-u|<r\) since \(A_z\) fixes \(u\). By the same test
and absorption,
\(A_{d_0}A_{\lambda(P)}P\in\mathcal B(Q)\). The claimed
surjectivity and injectivity of each move from level two
now recover \(P\in\mathcal U\). Here \(\lambda\) is determined
by the unchanged external value of \(u\). This proves the
ball identification. The same argument transports to every
original conjugate fixing \(a\).

\emph{Transport by a family.}
Every original family move \(G\) and its inverse preserve
original centres, since the extensions fixing \(v\) are
isometric. On pushed centres and their balls the matching
families give the corresponding maps of balls by stability,
as in the first paragraph of Lemma~\ref{eq:gauss-disc},
now fixing the auxiliary parameters. We prove
\[
        G^{\pm1}\mathcal D(P)\subset\mathcal D(G^{\pm1}P).
\]
For the positive sign choose \(s\) generic at \(GP\).
Solve \(\Psi_G(s,t_0)=0\) at \(P\) and solve again with
the same \(s\) at a disc point \(P'\), getting \(t\).
Here \(t_0\) is generic at \(P\), since the completions
of the two fields of centre values agree. Moreover \(t-t_0\)
is tiny by the top-power test in
Proposition~\ref{eq:gauss-push}. The coefficients agree
on reduction since the disc is the ball just identified and
the coefficients belong to its second-centre localization.
Thus \(A_t P'\) is in the ball at \(A_{t_0}P\).
Apply \(G\), absorb the two comparisons with
\(A_s G\), and use the disc test at \(GP\).

For the negative sign choose \(t\) generic at \(G^{-1}P\)
and solve for \(s_0,s\) at \(P,P'\) with the inverse-transformed
coefficients. These too have identical reductions by the
second-centre presentations, and \(s-s_0\) is tiny.
Then \(A_sP'\) lies in the ball at \(A_{s_0}P\).
Compare to \(G A_t G^{-1}\) at the two points and pull
the resulting ball back by \(G^{-1}\). This places
\(A_tG^{-1}P'\) in the ball at \(A_tG^{-1}P\) as required.
The starting disc has level five, its inverse-family image
level four, so the comparisons and cancellations are valid.
For the tori of \(v\) the same proof uses their matched tori
and \(s=t\), since the shift fixes the external values and
does not use them as coefficients.

At every ball point with parameters it follows for each sign
\(h\) that on \(A[v]\) the norms of the moved values are
those at a ball point of \(C_0\), by pulling the moved disc
back by the ambient isometry giving its anchor. Images of
this algebra lie in \(H(B_{C_0})\) by the second-centre
presentations. Write each affine generator and branch
of \(C_0\) as \(m/n\) over \(A[v]\) with \(n\) monomial.
Thus on the ball \(|h(m)|,|h(n)|\le |n|\), and for a
branch also \(|h(m)|=|m|\). Apply
Proposition~\ref{eq:components} with the indicated divisors
on one pointed \'etale chart containing these finitely many
images, the unit parameters appended as residue coordinates.
It has the same branches and ordinary parameters by
Lemma~\ref{eq:rootcentre}. Every point restricts to a
permitted ball point, and after the same rescaling it maps
into the new henselization by adjoining the scaled branches.
Thus \(h(n)/n\) is a unit, the generator images belong to
the new henselization and branch ratios are units. Rescale
simultaneously for every sign, retaining the ball and any
requested monomial adaptations.

Finally for a point \(P'\) of the returned ball take the
lift of \(A_zP'\) to \(\mathcal B(Q)\). This point keeps
all values of \(v\). For an extra axis, \(B_l(d)P'\) has
level at least four. The disc test and
\(A_zB_l(d)P'\approx B_l(d)A_zP'\) give precisely equivalence
of membership in the two balls. These memberships mean
existence of translates, by extension from the carrier to
the first ring via its monomial denominators and uniqueness
of the evaluated simple presentations on the second ring.
\end{proof}

\subsection{Finishing the induction}

\begin{proof}[Proof of Theorem~\ref{eq:gauss-stable}]\SeparateProof{eq:gauss-stable}
Induct on corank, beginning with the variables \(z_l\),
their tori and the families of the scaled shifts. Include
the carriers in the model requests by the denominator
argument before Lemma~\ref{eq:gauss-radius}. Include the
two nonzero elements in a tightness test for every tight
axis.

At corank zero start with a chart from Theorem~\ref{eq:valued}.
Every finite list can now be adapted by branch rescaling
alone. Indeed there are no ordinary small variables.
In the normal expansion in Proposition~\ref{eq:components}
the unique leading term at the actual branch norms gives
a scalar Laurent divisor of the same norm, since its
coefficient has ground norm. Division by it gives ball
bound one by the formula there, hence a unit after rescaling.
Use fractions. Thus \(e(C)=1\), since all logarithmic
operators have norm at most one on every such monomial,
and rescaling keeps the operators unchanged. A nontight
axis below cap is impossible. On each of the finitely
many coordinates its normalized positive series has maximum
strictly below one by restrictedness at \(r_l\).
Lemma~\ref{eq:gauss-radius} contradicts maximality.
Put all family generator images and branch ratios for
both signs on one rescaling by the finite simple presentation
argument of Lemma~\ref{eq:gauss-four}, since the old ratios
are also the new ratios. Lemma~\ref{eq:gauss-recover}
and the tightness test give the assertions with \(w_l=z_l\).

For positive corank take the extra variables and word
constructed above. Require all new variables and the
previous model tests already in the first request.
After choosing \(\rho_A\) take
\(1<\gamma,\ \gamma^2<\min(g,\rho_A)\). For each
\(r_l<h_l\) choose \(r_l<t_l<\min(h_l,\gamma r_l)\)
and include in the second request the two nonzero elements
of an inequality failing at \(t_l\). Since they become
monomials, the push retains these norms. Use
Proposition~\ref{eq:gauss-push}. Transport each nontight
unscaled shift by \(Q\), fixing \(u\). Its original carrier
is still centred on its original ring, by domination and
retention of the residues there. Its new capped radius
\(r_l'\) is below \(\gamma r_l\) by the failed test or by
the cap.

On \(Q(K)(u)\) adjoin one fresh Gauss variable of the
same norm as \(u\), and include its torus. Apply induction
with factor \(\gamma\) to these transported shifts and
the matching families, transition and tori. Require the
pushed third affine model with all its small coordinates
adapted, together with \(u,\lambda_3/u\) and the fresh
variable. Clear the additional generators over the pushed
first model as before, so the denominators of
Proposition~\ref{eq:gauss-push} hold. Write \(b\) for
the fresh variable followed by the inductive variables,
chosen jointly Gauss over all preceding data. For each
nontight index the resulting \(w_l\) belongs to \(b\) with
\[
           |w_l|\le h_l,\qquad
    |w_l|<\gamma r_l'<\gamma^2r_l<\min(g,\rho_A)r_l .
\]
Return by Proposition~\ref{eq:gauss-return}, adapting
also the second request. For tight axes take \(w_l=z_l\)
and use Lemma~\ref{eq:gauss-recover} as before.

For each other axis let \(P,P_1\) be corresponding ball
points before and after the push. At \(|d|\le1\) put
\[
             t=P(w_l)d/P(z_l),\qquad
             d_1=P_1(Q z_l)d/P(z_l).
\]
Then \(|t|\le\rho_A,\ |d_1|=|d|\).
The comparison for \(B_l(t)\) tests exactly the two
translations at scales \(w_l\) with arguments \(d,d_1\).
Indeed the carrier arguments are \(P(z_l)t=P(w_l)d\)
and \(P_1(Qz_l)t=P_1(w_l)d_1\), both strictly small.
The formal series converge there and agree with the simple
presentations by uniqueness. Equality on the carrier and
fixed variables extends to the first ring by clearing its
monomial denominators and inverting the unit denominators.
Conversely the first ring contains the carrier with the
specified centre. Thus all open translates exist. At the
closed endpoint the returned residue set is the pushed one
multiplied by \(\overline{Qz_l/z_l}^{\,-1}\), since the
monomials on both charts retain their initial forms on
the respective balls. Below cap the pushed set is finite
by the inductive witness. Proposition~\ref{eq:gauss-ball}
now gives the required ring assertions and witnesses on
a common rescaling. Stability and earlier witnesses persist
since branch ratios are unchanged and units stay units.
This completes the induction.
\end{proof}

\begin{corollary}[Charts after Gauss extension]\ResultNode{Charts after Gauss extension}\label{eq:gauss-chart}
Over the valued constants of \S\ref{mx:ssmodels} in positive
residue characteristic, let a point of full domain on an
affine model be invariant under a positive-radius translating
\'etale ball. Prescribe finitely many carried actions,
including any required coordinate tori, finitely many
coordinate shifts with caps \(h_l<1\), a finite monomial
request and a factor \(g>1\). There is a list of Gauss
radii in \((0,1)\) such that in every realization the
extended field has a chart with monomial denominators over
the affine model with these variables adjoined, adapting
the request and the variables. All actions fixing the new
variables and each new variable torus preserve the ring
and the normalized branches coefficientwise. The scaled
shifts satisfy the same conditions with designated variables
of norms \(\le h_l\) and \(<gt\) for every positive radius
of failure \(t\) of that shift. Below cap there is always
a witness. Any further finite list of products of the
resulting monomials and integral powers of the variables
can be adapted without changing the radii.
\end{corollary}
\begin{proof}
The first coefficients of the invariant ball bound a basis
of derivations, by the separating coordinate tuple and its
nonzero normalizers. Use Lemma~\ref{eq:gauss-recover}
for each action and then Theorem~\ref{eq:gauss-stable}.
For each carrier \(S\) request as monomials denominators
over \(S\) of the affine generators. The entire carrier
belongs to the new ring since the old centre does. Their
products clear all expressions over the affine model with
the variables adjoined, including the monomial denominators.
Thus the converse part of Lemma~\ref{eq:gauss-recover}
applies. For each new torus use the polynomial model itself.
Downward closure gives \(r_l\le t\). Ordered Gauss generators
of the same norms give isometric rational fields, and the
formal maps fixing them are determined by the original
field maps and inversion. Finally use Lemma~\ref{eq:branches}.
\end{proof}
\clearpage
\section{From a field valuation to its whole class}\label{fr:ss}
We return to \cite[\S6.2]{SS}. A field valuation in a frame
may have unbounded derivations. The chart in Corollary
\ref{eq:gauss-chart} needs an invariant ball of positive radius
in a full set of directions. We first obtain such a ball along
the directions moved by a finite list of actions. Then we enlarge
it to all directions by changing the valuation and finally recover
a chart at the original valuation. In the next section we shall
also have to recover \emph{unit coefficients} at that last step.

\subsection{The relative ball}

Let \(K/k\) be a finitely generated field extension as in
\S\ref{eq:constant}. A centred deformation \(\tau\) is a
\(k\)-map to \(K[[X]]\) with constant map the identity.
Invariance of the valuation at radius \(r\) means
\(\|\tau f\|_r=|f|\) on \(K\), using the coefficient supremum
as in Lemma~\ref{gl:ball}.

\begin{lemma}[A separating word]\ResultNode{A separating word}\label{fr:ssword}
For a finite list of centred deformations with fixed field \(M\)
there is a bounded separating basis \(q,y\) over \(k\) with
\(q\) fixed, \(d=\# y=\operatorname{trdeg}_M K\), and a word
\(\omega\) of length at most \(d\) whose images of \(y\) are
algebraically independent over \(K\). This bound is sharp.

If the deformations are algebraic over the rational parameter
fields and preserve the valuation at radius one, additive
translation \(B\) of \(q,y\), restricted to the \(y\)-variables,
preserves the valuation at some positive radius.
\end{lemma}
\begin{proof}
Take a transcendence basis of \(M/k\) and extend it to one of
\(K/k\). The finite degree at the top bounds all finite algebraic
degrees over the first rational field inside \(M\), so \(M/k\)
is finitely generated. In characteristic \(p\) its \(p\)-basis
remains independent in \(K\). Otherwise normalize a shortest
dependence of reduced monomials over \(K^p\) to have one coefficient
one. Apply any deformation. Each positive coefficient gives
a shorter dependence, since coefficients of deformed \(p\)-th
powers are \(p\)-th powers. Hence every entry is fixed, as is
its root. This contradicts independence in \(M\).
Thus in either characteristic a separating basis \(q\) of
\(M/k\) extends to one \(q,y\) of \(K/k\).
Invert entries of norm above one.

Starting with the empty word, apply new letters to coefficients
in fresh variables. The prime of relations over \(K\) of the
current image of \(y\) can only decrease, by specialization to
zero. If it stays equal for every choice of next letter, write
its bounded-degree relations in reduced echelon form. After
applying a letter these rows still give a basis of the relations
over the fraction field of the new series variables. Indeed a
finite coefficient minor of the complementary monomials witnessing
independence in the old variables stays nonzero, and the rows
retain their pivots. By uniqueness they are unchanged. Thus in
every degree the entries belong to \(M\), and specialization of
the whole word excludes any nonzero relation. Consequently
each step can raise dimension until it reaches \(d\). Separate
translations on \(d\) independent unit Gauss variables require
all \(d\) letters. The fixed field is \(k\), and a shorter word
introduces fewer than \(d\) independent parameters.

Write \(X\) for the word variables. The extension
\(E=K(X,\omega K)/K(X)\) is finite separable. For separability in
characteristic \(p\), a \(p\)-basis of \(K\) together with \(X\)
remains \(p\)-independent in \(\operatorname{Frac}K[[X]]\) by
clearing a \(p\)-th power denominator and comparing exponents
modulo \(p\). An inseparable minimal equation would split into
lower degree equations on expansion in this basis.
Algebraicity follows at each composition by applying the next
letter to the equations and using a finite generating set.
The word embeds \(K\) isometrically in the field of fractions
of bounded series with coefficient supremum norm, by iteration.
There translation of \(X\) by independent \(Z\) has every Hasse
coefficient bounded by the input norm, by the binomial rule and
normalized formal inversion.

Complete \(\omega y\) by entries of \(X\) to a transcendence
basis of \(E/K\). Keeping those entries fixed, translate
\(\omega y\) by \(T^{[Q]}=(T_i^Q)_i\), with \(Q=1\) in
characteristic zero and otherwise a \(p\)-power making \(E^Q\)
separable over the basis field after adjoining that field.
This lifts at the given constant embedding into a complete
algebraically closed extension. Indeed translate first by \(U\)
on the separable part. Simple root lifting gives convergent
series near zero, by scaling the increments until the nonlinear
terms and the constant error after division by the derivative
are strictly contractive. Substitute \(U=T^{[Q]}\) and take
\(Q\)-th roots of the images of \(Q\)-th powers coefficientwise,
dividing exponents by \(Q\). This respects the field operations.
All displacements of \(X\) have zero constant and norm at most
one at some common radius \(t>0\). Substitute these displacements
in the bounded Hasse expansion. On \(E\) both deformations agree
by separability over \(K(X)\) and equality of constant terms.
On \(\omega K\) the result equals \(\omega\) applied to the
coefficients of \(B(0,T^{[Q]})\), by agreement on \(q,y\)
and separability again. Isometry now gives radius \(t^Q\).
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{fr:ssprimary}
In characteristic \(p\), writing \(D_I\) for the coefficients
of relative additive translation, the precise radius is
\[
 \left(\lim_{m\to\infty}\max_i\|D_{p^m e_i}\|^{1/p^m}\right)^{-1},
 \qquad \|D\|=\sup_{f\ne0}|Df|/|f|.
\]
Use the empty maximum zero and reciprocal conventions at zero
and infinity. Every finite positive endpoint is included.
\end{corollary}
\begin{proof}
The tested numbers increase weakly, by applying the next operator
to \(f^p\). At any radius the tested inequalities suffice by
Proposition~\ref{eq:gauss-powers} for the additive law.
\end{proof}

\begin{example}\ResultNode{Example}\label{fr:ssgaps}
On the Gauss variable \(x\) with \(0<|c|\le\lambda=|x|<1\)
in characteristic \(p\), consider
\[
 y=g(x),\qquad g(X)=\sum_{n\ge1}X^{a_n},\qquad a_n=p^{M+n!},
                   \qquad M\ge0 .
\]
This defines a valuation of the rational field \(k(x,y)\).
For a polynomial relation \(P\) the truncations \(g_n\) would
give order at least \(a_{n+1}\) in degree at most
\(\deg_X P+a_n\deg_Y P\). This forces infinitely many distinct
roots over \(k(X)\), by the Gauss test on convergent series.
Translate \(x\) alone. Up to order \(a_1-1\) the bounds
\(\|D_j\|\le\lambda^{-j}\) follow by substituting \(g_n\)
in polynomials, since its translation has no lower increments,
then taking limits and inverting truncated series. But
\(D_{a_1}(y-g_n(x))=-1\) while the input tends to zero.
Thus no prescribed finite truncation suffices.

For the same valuation translate by \((cT,g(cT))\).
This additive action preserves \(V[x,y]\) and is defined at
a discrete level for \(c\) in that level. It preserves the
valuation at one by translating the truncated graphs and
passing to each coefficient limit, then to fractions. The
fixed field is \(k\) since \(T,g(cT)\) are independent even
over \(K\), by the degree argument. Yet every bounded
derivation kills \(y\) by continuity on \(g_n(x)\), though
\(dy\ne0\). A full invariant ball in any separating basis
would bound all first derivatives. Here algebraicity of the
deformation in Lemma~\ref{fr:ssword} is essential.
\end{example}

\subsection{An invariant valuation near the given one}

Fix a full-domain word representative \(\eta\) on a stable
model and write \(R_0\) for its centre ring.
By Lemmas~\ref{mx:ssstable} and~\ref{mx:ssgauss} each member
through the centre preserves the valuation at radius one.
Indeed a repeated block can be moved into its old place and
combined there by integral substitution. Extend from rings
to fractions by normalized inversion. If a nontorus radius
is a unit we already have log coordinates. Otherwise the
following is the input for Corollary~\ref{eq:gauss-chart}.

\begin{lemma}\ResultNode{Lemma}\label{fr:sscarrier}
Take one member per block and add the individual tori for
a basis of the occurring weight lattice. Each has a carrier
\(S\subset R_0\) of full fraction field, preserved
coefficientwise, with a simple algebraic presentation over
the parameter ring, unit coefficients in the denominator
and derivative, and rational reduction at the centre.
All data are defined on a common form.
\end{lemma}
\begin{proof}
For a nontorus block take an affine carrier through the centre
and its two-arrow algebra \(B\). Reducing its series at the
centre gives a prime containing the radius. At this prime use
a standard \'etale presentation over the constant arrow
\cite[Tags \stacks{00UE}, \stacks{034F}]{Stacks}.
Its monic generator belongs to \(B\), since it is integral
over the parameter ring and \(B\) is a normal domain.
The derivative and denominators needed for the moving arrow
avoid the prime, hence have unit coefficients. By the residue
hypothesis the generator reduces to a rational function of
the variables over the centre residue field. Clearing this
fraction gives the required congruence. Apply
Lemma~\ref{mx:ssseries} for the form. For the tori take a
homogeneous affine carrier. On a finite sum the torus
coefficient maximum equals the largest component norm by
independence of reduced Laurent characters at one after
normalization. Hence the individual tori also preserve the
valuation, and powers of \(1+X\) give the denominators.
These presentation arguments work at a proper support as
well, using fractions only when the denominator is nonzero
on the support.
\end{proof}

\begin{proposition}[Preparation and change of valuation]\leavevmode\ResultNode{Preparation and change of valuation}\label{fr:ssprepare}\ignorespaces
Let \(A\) be a model with centre ring \(R_0\) and take a finite
list of actions as in Lemma~\ref{fr:sscarrier}.
For any finite list in \(K^\times\) there is a chart \(C\)
of \S\ref{eq:constant} adapting it, with monomial denominators
over \(A\) and each carrier. One can choose an affine model
\(A_m\) of its centre containing \(A,q,y\), a monomial
\(h\in A_m\) divisible there by each branch, and \(H=h^a\)
such that for every sufficiently small \(\mu>0\)
\[
            |f|_1=\|Bf\|_{\eta,\mu}\quad(f\in A_m)
\]
defines by fractions a field valuation with the same centre
and monomial norms on \(C\). It preserves the old actions at
one and \(B\) at \(\mu\).

Adjoin a Gauss variable \(u\) of norm \(\mu\) at both valuations.
They have the same centre on \(A_m[u/H]\). The translation
\(\psi=B(uX)\) fixing \(u\) has a simple presentation there
and scales \(h,u/H\) by unit series. Together with the old
actions fixing \(u\) and the torus of \(u\) this gives data
for Corollary~\ref{eq:gauss-chart} at the new valuation.
\end{proposition}
\begin{proof}
Use Lemma~\ref{fr:ssword} and denote its relative radius by
\(r_0>0\). Take a primitive element \(\theta\) over \(k(q,y)\)
with monic equation \(G\) over \(V[q,y]\) and \(G'(\theta)\ne0\),
multiplying first by a polynomial clearing rational denominators
and then by a small scalar. Use Theorem~\ref{eq:valued} for
\(A'=A[q,y,\theta]\), adding to the requests the derivative,
denominators of the generators of \(A\) over \(V[q,y,\theta]\),
denominators for the generators of \(A'\) over \(A\) and over
each carrier, and all nonzero old radii. A product with
repetitions clears both numerator and monomial denominator
of any chart element over each of these rings. In particular
the chart dominates \(R_0\) and contains the carriers. Choose
a normal affine model \(A_m\) of this chart containing the
listed generators and branches, by shrinking around the centre.
Each generator is a fraction over \(V[q,y,\theta]\) with
monomial denominator, by substituting in a fraction over
\(A\). Take \(h\) to be the product of such denominators,
the derivative and \emph{all} branches, whose product is
the simplex constant. Then \(h/G'(\theta)\in V[q,y,\theta]\)
and \(A_m\subset V[q,y,\theta,1/h]\).

Translate by \(H T\). Write
\(G_{HT}(\theta+Y)=\sum_{i=0}^d c_iY^i\), with \(G_{HT}\)
the translated polynomial, \(c_d=1\),
\(c_0\in H(T)A_m[T]\) and \(c_1(0)=b=G'(\theta)\).
For the selected increment \(Y\), put
\(Z=(\sum_{i\ge1}c_iY^{i-1})/b\). This series has constant
one and satisfies
\[
       Z^d=\sum_{i=1}^d c_i(-c_0)^{i-1} b^{-i} Z^{d-i}.
\]
All coefficients are integral for \(a\ge2\), since \(b\mid h\).
The root one is simple at \(T=0\), and
\(Y=-c_0/(bZ)\) lies in \(h^{a-1}(T)A_m[[T]]\).
Polynomial increments have the same divisibility.
For a generator \(P/h^n\) divide the translated denominator
by \(h^n\) to obtain a unit, and use \(a-1\ge n\) on the
numerator increment. Taking \(a\) larger on this finite
list, including \(h\) and the branches, makes the normalized
increments integral also for \(h\) and each branch since
each divides \(h\). Thus \(B(HT)\) preserves \(A_m\).

Put \(w=u/H\), \(T=wX\). The monic equation reduces modulo
\(w\) to \(Z^{d-1}(Z-1)=0\) with selected root one.
The same expressions after clearing powers of \(Z\) have
unit denominator coefficient, including the formula for
\(w\) using the inverse of the normalized transform of \(h^a\).
All coefficients lie in one form by the root recursion.
The positive degree \(d'\) terms have the factor \(w^{d'}\)
in the enlarged ring \(A_m[w]\).

For \(0<\mu<|H|^2\) the positive weighted terms on \(A_m\)
are bounded by \((\mu/|H|)^d\) in degree \(d\), also on
its centre localization by unit inversion. Thus the indicated
norm is multiplicative, nonvanishing and attained on \(A_m\).
It keeps the centre and the branch norms. Additivity gives
invariance at \(\mu\) by composing two translations, first
on the model and then on fractions. For an old action \(\tau_X\)
consider the differences
\[
          \Delta_j=B_Z(\tau_X y_j)-\tau_X y_j .
\]
Their norms at \((\mu,1)\) tend to zero. Indeed write
\(y_j=f/b'\) over its carrier. On each coefficient of
\(\tau_X f,\tau_X b'\) the difference is bounded by
\(\mu/|H|\), and \(\tau_X b'\) has constant of maximal
norm \(|b'|\), hence inverse norm \(1/|b'|\).
The same holds after \(B_Z\) for small enough \(\mu\).
Choose \(\mu\le r_0\) with \(\|\Delta_j\|\le r_0\)
simultaneously over the list. The identity
\[
 B_Z(\tau_X f)=
       [\,\tau_X(B_{U,T} f)\,]_{U=Z_q,\ T=\Delta}
\]
holds on \(q,y\) and hence by separability. On the carrier,
\(B_{U,T} f\) has bound \(|f|_1\) at \((\mu,r_0)\), by
expanding first in \(q\) and using relative invariance on
each coefficient. Applying \(\tau_X\) preserves the bound.
The left side therefore gives the required coefficient
bounds for \(\tau_X f\) at the new valuation. Extend by
fractions. The old radii remain bounded by adaptation.

Finally \(w\) is small at both lifts, so the centres coincide.
The independent torus and \(B\) give a positive invariant
ball at the new lift by the polynomial maximum and inversion.
The old carriers extend by \(u\), and \(A_m[u]\) carries
the \(u\)-torus. The invariant field for the weight tori is
unchanged. At either choice of realization of the Gauss field
we have, for every \(f\in K(u)\) with bounded image at the
original lift,
\[
              |f|_1^u=\|\psi f\|_{\eta^u,1}.
\]
For polynomials over \(A_m\) each translation exponent adds
the same degree to the distinct powers of \(u\). For fractions
clear a polynomial denominator and apply multiplicativity
to bounded series. This argument needs no bounded inverse
of the translated denominator. It persists after further
independent Gauss extensions.
\end{proof}

\begin{example}[Two uniformity issues]\ResultNode{Two uniformity issues}\label{fr:ssuniform}
The localization in \cite[\S6.2]{SS} matters. In the algebraic
closure of a discretely valued ground, take
\(V[x,\pi/x]\) with \(|x|=|\pi|^\lambda\) for irrational
\(0<\lambda<1\). A bounded smooth enlargement near the centre
would give at a discrete level a smooth local algebra containing
both factors of \(\pi\). Its level parameter is prime since
the special local ring is regular. Each factor would therefore
be a power of that parameter times a unit, contrary to the
irrational order. Also the exponent clearing a fraction by
\(h\) can depend on the fraction, as the powers of \(y/x\)
over \(k[x,y]\) show.

Uniform control of the coefficients on a carrier is used
in the estimate for \(\Delta\). Take
\(k=\overline{\mathbf F_p(\pi)}\) and bounded
\(q\in\widehat k\setminus k\), possible by countability.
Choose \(c_i,d_i\in k\) with \(|q-c_i|=|d_i|\to0\),
\(d_i\ne0\). On \(k(q,Y)\) with \(Y\) unit Gauss the
additive action fixing \(q\) and translating \(Y\) by
\(\sum_{i\ge1}((q-c_i)/d_i)X^{p^i}\) preserves the norm
at one by the polynomial estimate and inversion. Ordinary
translation of \(Y\) does too. After translation push in
both coordinates at any \(0<\mu<1\), the new norm of \(Y\)
is one but these coefficients have norms
\(\max(|d_i|,\mu)/|d_i|\), unbounded in \(i\).
\end{example}

\subsection{Descent through the translated centre}

A simplex at a point will mean the \'etale chart of
Proposition~\ref{eq:d01-transfer} with ordinary and residue
coordinates of the indicated total length. In this usage
there is no independence requirement on the branch values
at an arbitrary centre. A boundary section is a nonzero
divisor of a power of \(\pi\).

\begin{lemma}[Generic translate]\ResultNode{Generic translate}\label{fr:ssgen}
Let \(Z\) be a normal vertical local model and
\(D=Z_{\mathfrak q}\) a vertical localization with a simplex.
Suppose \(\psi\) preserves both rings, is defined over a form,
and
\[
    f\notin\mathfrak q
       \ \Longleftrightarrow\
     \psi f\text{ has a unit coefficient in } Z\qquad(f\in Z).
\]
Then \(Z\) has the same simplex with corresponding branches
associated in \(D\). If \(L\in Z\) is scaled by a unit series
and is monomial in \(D\) and belongs to \(\mathfrak nD\),
then \(D\cap Z[1/L]=Z\). The integral chart monomials in
\(Z\) are precisely divisors of powers of \(L\).
\end{lemma}
\begin{proof}
Here the two arrows in Proposition~\ref{mx:ssclass} need not
be given. Instead at a sufficiently large discrete level \(E\)
use
\[
 Z_E\longrightarrow
 T=Z_E[[X]]_{\mathfrak m_{Z_E}Z_E[[X]]}
                    \longleftarrow D_E=(Z_E)_{\mathfrak q_E},
\]
with ordinary inclusion and \(\psi\), respectively. They
are flat local by flat completion, the degree-recursive
automorphism acting on coefficients and the unit coefficient
test. A finite ideal preserved coefficientwise has the same
extension by both maps. Indeed descend generators and contract
membership by Lemma~\ref{mx:forms}, then use the automorphism
and its degree-recursive inverse. Thus such ideals contract
from \(D\) and have unchanged minimal numbers of generators,
by the faithful flatness comparison in
Proposition~\ref{mx:ssclass}. This applies to every power
of \(L\) and \(\pi\), proving both intersections.

The closed fibre of the twisted map is regular. Before
localization undo the automorphism. The fibre is a localization
of \((Z_E/\mathfrak q_E)[[X]]\) at a prime over its generic
point. The residue algebra is essentially of finite type
over the perfect field \(\kappa\), hence smooth at the
generic point. In a polynomial presentation localized there
choose generators of the relation ideal with a full Jacobian
minor. They still generate at the indicated prime of the
series ring, since the ideal is finitely generated and all
clearing factors are inverted there. Their classes remain
independent modulo the square of the prime by the same
derivatives. The ambient polynomial local algebra with series
adjoined is regular, giving the assertion.

Now repeat the branch contraction in
Proposition~\ref{mx:ssclass}. Each branch ideal is preserved
by the complementary factor test of Lemma~\ref{mx:ssstable},
and its contraction is finite by Proposition~\ref{mx:formfinite}.
The generators \(x'_i\) of the contractions have product
equal to the simplex constant up to a unit by contracting
both preserved ideals. Absorb the unit in one branch.
The quotient by these branches and a level parameter is
regular by ascent from \(D_E\) along the twisted map and
descent to \(Z_E\) along the ordinary one. It is also
\(Z/(\mathfrak n,x')\). As in Proposition~\ref{mx:ssclass},
localization preserves the fraction field of this stratum,
so regular parameters and a separating residue basis give
exactly the required remaining coordinates.

Finally \(L\) and the simplex constant divide powers of each
other on \(D\), hence on \(Z\) by contraction. A divisor
of such a power is monomial in \(D\) by the simplex unit
calculation of Proposition~\ref{eq:components}. Replace
branches by \(x'_i\). The remaining unit and its inverse
belong to \(D\cap Z[1/L]\). Conversely an integral monomial
becomes a unit after inverting \(L\), proving the last assertion.
\end{proof}

\begin{proposition}[The denominator ideal]\ResultNode{The denominator ideal}\label{fr:ssden}
Let \(R\) be a normal local model with a centred seminorm
\(\eta\). Let \(\psi\) preserve \(R\) over a form and scale
\(L\ne0\) by a unit. Assume \(|L|_\eta>0\) and
\(|f|_1=\|\psi f\|_{\eta,1}\) on \(R\) for a field valuation
with simplex centre \(D\) over \(R\). Suppose \(D\) has
monomial denominators over \(R\), is preserved by \(\psi\)
and contains \(L\) as a monomial in \(\mathfrak n D\).
Then there is a centre \(Z\) at \(\eta\) with monomial
denominators over \(R\), related to \(D\) as in
Lemma~\ref{fr:ssgen}. Any deformation preserving \(D\)
with unit branch scaling and carrying \(R\) coefficientwise
into \(Z[1/L]\) preserves \(Z\) with unit branch scaling.
\end{proposition}
\begin{proof}
Let \(d\in R\) be a product of monomial denominators clearing
affine generators of \(D\). The ideal \(I=dD\cap R\) is
finite by Proposition~\ref{mx:formfinite}. It contains
\(L^N\) for large \(N\) since \(d\) divides a small ground
constant in \(D\). It is preserved by \(\psi\) since
\(\psi d/d\) is a unit series there. A generator \(j\)
of maximal \(\eta\)-norm on a finite list satisfies
\[
      0< |j|_\eta\le |j|_1\le |d|_1\le |j|_\eta .
\]
The last bound uses the coefficients of \(\psi d\) in \(I\).
Thus \(j/d\) is a unit in \(D\).
Normalize \(R[I/j]\) to \(N'\). This ring lies in \(D\)
and in \(R[1/j]\), and both valuations are bounded there.
Localization at the pushed centre recovers \(D\), by
inverting \(d/j\) to recover the affine generators and
then inverting the unit denominators. The action preserves
\(N'\) by the ratio and normalization argument of
Lemma~\ref{mx:ssstable}. Hence \(|f|_1=\|\psi f\|_{\eta,1}\)
on \(N'\), by multiplying by a power of \(j\) and using
multiplicativity on bounded series. This works at proper
support because \(j\) does not vanish there.

It follows that the pushed centre generalizes the original
centre \(Z\) on \(N'\). Equality of norms extends by unit
localization, and norm one of a series is detected by a
unit coefficient by Proposition~\ref{mx:formfinite}.
Apply Lemma~\ref{fr:ssgen}. As \(j\) divides \(L^N\)
on \(Z\), clearing powers of \(j\) and unit denominators
gives the claimed denominators over \(R\).
Thus the additional deformation takes \(Z\) coefficientwise
into \(Z[1/L]\), by formal inversion, and also into \(D\).
Intersect. For normalized branch images use the same
intersection, since branches are invertible in \(Z[1/L]\)
and associated to the corresponding ones in \(D\).
\end{proof}

\begin{corollary}[Realization]\ResultNode{Realization}\label{fr:ssrealize}
Over the centre \(R\) on a stable model, a simplex with
monomial denominators preserved by one word member by member
is the exact centre of a stable model, provided the centre
and the proposed simplex are taken at the same point.
\end{corollary}
\begin{proof}
Use the ideal \(I\) above with \(L=\pi\) and identity
translation. One can use \(d\) itself for the ratio, since
\(I\subset dD\), and \(d\) has positive norm because it
divides a power of \(\pi\) in the simplex. Thus the
identity calculation works even for a seminorm on \(D\).
All members preserve \(I\) as above, including alternate
choices by substitution. Spread its generators to a
neighbourhood, extend the ideal by closure and add the
power of \(\pi\) already present. Take the least word
enlargement of Lemma~\ref{mx:ssgauss}. This leaves the
stalk unchanged and gives a coherent strictly stable ideal.
Compose by Lemma~\ref{mx:ssstable}.
\end{proof}

\subsection{One fixed slice}

\begin{proposition}\ResultNode{Proposition}\label{fr:ssslice}
Let \(\eta\) be a full-domain representative and \(J\) a
stable ideal. Either \(X_J\) is good at its centre or one
can add a cube of common integral length \(N>0\) and fix
interior radii so that a stable model is good at the
Gauss lift and makes the pullback of \(J\) principal there.
\end{proposition}
\begin{proof}
Use Lemma~\ref{fr:sscarrier} on \(X_J\) and
Proposition~\ref{fr:ssprepare} with \(\pi\) among the
requests. At the pushed Gauss lift use
Corollary~\ref{eq:gauss-chart} with no additional axes,
requesting \(u\) and every branch of \(C\). Write
\(v_0=u,v_1,\ldots,v_t\) for all added variables of
radii \(c_i\). Choose \(N\) so \(e^{-N}<c_i<1\).
The two lifts have the same centre on
\[
       R=(R_C[u/H,v_1,\ldots,v_t])_{\rm cen}.
\]
This normal polynomial centre is preserved by \(\psi\)
and the norm identity of Proposition~\ref{fr:ssprepare}
holds there. In the output simplex adapt
\[
       L=h(u/H)\prod_{i=1}^t v_i,\qquad
       \pi^N/v_i\quad(0\le i\le t)
\]
by Lemma~\ref{eq:branches}. These are monomials by the
requests. Branch rescaling leaves the normalized images
unchanged, \(L\) is in \(\mathfrak n D\) for the resulting
ring \(D\), and \(\psi\) scales it by a unit on \(R\).

Proposition~\ref{fr:ssden} gives \(Z\) at the original lift.
Every old branch and \(v_i\) for \(i>0\) divides \(L\) there,
and
\[
         L^{a+1}/u=h(u/H)^a(\textstyle\prod_{i>0}v_i)^{a+1}.
\]
Hence all \(\pi^N/v_i\) belong to \(D\cap Z[1/L]=Z\).
The old maps carry \(R\) coefficientwise into \(Z[1/L]\)
by the monomial denominators over the carriers and inversion
of the corresponding series, including that of \(H\).
The variable tori do so directly. Thus they preserve \(Z\).

On the cube the normalized pullback of the \(J\)-model
has centre given by normalizing \(R_0[v_i,\pi^N/v_i]_i\)
and localizing. Indeed ratio charts and variables can be
adjoined in either order before normalization by transitivity
of integrality. This ring is dominated by \(Z\), with monomial
denominators. To compose denominators use the fact that
localizing \(R_0[v]\) at its \(Z\)-monomials inverts every
\(Z\)-monomial in that localization, by clearing its own
denominator. Thus all old chart fractions, \(u/H\), unit
localizations and final monomial denominators are allowed.
Apply Corollary~\ref{fr:ssrealize} over this model.

In fact the radii precede any finite further requests for
Laurent products of the old monomials and variables. Adapt
the products afterwards by the same rescaling of \(D\).
For a finite nonempty list of small nonzero \(p_0\in K\)
adapted initially, choose \(N\) with \(|p_0|^N<c_i\)
simultaneously and include \(p_0^N/v_i\) above. These
quotients are again in \(Z\), and \(p_0\in\mathfrak nZ\).
This assertion before realization is independent of the
chosen rational extension by the Gauss maximum on polynomials.
\end{proof}

\begin{theorem}[Control at a field representative]\ResultNode{Control at a field representative}\label{fr:gauss-p8}
For a frame with codimension bound \(m\), a stable ideal
\(J\) and a class with full-domain representative, one
stable ideal controls \(J\) on a neighbourhood of the class.
\end{theorem}
\begin{proof}
In the first case of Proposition~\ref{fr:ssslice} the
\(J\)-model controls \(J\) on the class by
Proposition~\ref{mx:ssclass}. In the second, the representative
at any lift of the class with the fixed radii is the given
Gauss lift. Indeed the independent torus factors extract
the Laurent terms, and the old members act on the coefficients,
as in Lemma~\ref{mx:ssgauss}. Thus even starting at a point
with kernel the same control holds on the entire slice.

Keep a maximal subset of the log radii independent together
with \(-1\) over \(\mathbf Q\). Each remaining logarithm
is given by a ratio of norms of two monomials in retained
variables and \(\pi\), taking logarithms and dividing by a
positive integer. Remove these dependent radii by the graph
slices of \ref{mx:ssslices}. The interval conditions hold
on the retained lifts by construction. For the remaining
independent levels apply Theorem~\ref{mx:nearbound} and
the constant slices of \ref{mx:ssslices}. The codimension
bound persists by Lemma~\ref{mx:ssgauss}. Even if neighbourhood
refinement is restricted by the rank test, the retained
variable ideals and \((\pi)\) give exactly the required
independent values, since they are controlled on every
good model. The empty slice needs no reduction.
Theorem~\ref{mx:nearbound} on the original frame now gives
the same controlling ideal on a neighbourhood of every
point of the class.
\end{proof}

\clearpage
\section{One refinement as the radii vary}\label{fr:ssradii}

Take a stable ideal \(\Xi\) on the cube in \(i\) variables
\(\mu_b\) of length one and a stable base target \(J_0\).
Fix a base representative \(\eta\) and a nonempty compact
\(Q\subset(e^{-1},1)^i\). Suppose the Gauss lifts \(\zeta_r\)
have good \(\Xi\)-centre for \(r\in Q\). This time we allow
\(\eta\) to have proper support. The aim in \cite[\S7]{SS}
is to add variables at fixed interior radii and find a
stable \(W\) on the joint cube. It should be good and control
\(J_0\) above the class at all interior old levels, and
satisfy the exact radius formula of
Proposition~\ref{gl:radius} relative to the pullback \(t\)
of \(\Xi\) at levels in \(Q\). In particular its centre
must dominate the \(t\)-centre there. We distinguish a
single invariant unit ball from uniform motion on \(Q\).

\subsection{Testing the whole tube}

\begin{lemma}\ResultNode{Lemma}\label{fr:sstrans}
The two radius tests of Proposition~\ref{gl:radius} work
over \(V\), using the cleared ideals of Lemma~\ref{mx:sscoeff}
for the first. The exact radius formula descends from a
representative to any member of its class. On the cube the
representative is the simultaneous Gauss lift with the
prescribed radii.
\end{lemma}
\begin{proof}
Lemma~\ref{gl:ball} uses only the normalized ratio description,
finite norms before the integral equation test, and normalized
inversion. All hold here by Lemma~\ref{mx:ssstable}. We take
coefficients in the support ring and evaluate in its residue
field. For a tuple of weights set zero-weight variables to
zero first, then shrink positive weights by a common factor
and pass to the increasing limit as there. Composition of
bounded series of zero inner constant respects the weights
by finite convolution at each index. In a double expansion,
outer coefficient bounds preserve all inner bounds. Shrinking
a block by \(c\le1\) gains a factor \(c\) on terms involving
that block. These facts allow arbitrary rescaling, also of
individual axes. For the first radius test a common clearing
factor multiplies both sides of each inequality. For the
second a unit coefficient in a normalized branch image or
in the image of a ring element gives the same strict violation
above the scale. Changes of Taylor variables work by the
same integral inverse substitution.

Write \(D,Z\) for the upper centres of the representative
and original point. Goodness and principality of \(t\)
descend by Proposition~\ref{mx:ssclass}, so the ratio chart
gives domination. Contract divisors of powers of \(\pi\)
at \(D\) to obtain associated sections at \(Z\) as in that
proposition. Every point centred at \(Z\) has representative
centred at \(D\), by the unit coefficient description of the
word prime. The word does not change the norms of the lifted
sections, and the stable twists of Lemma~\ref{mx:sscoeff}
give equality of the Taylor profiles at \emph{all} radii.
This proves the required universal assertion on the tube.

For the cube the independent tori extract the terms with
their old word coefficient norms. Before localization the
normalization lies in the Laurent ring over the normal base
by inverting the variables. All variables are nonzero on
the support, so this calculation determines the lifted
seminorm there and on every centre localization. More
generally a polynomial maximum at positive radii has
kernel the extension of the old kernel, by the coefficient
test, and determines its support localization by division.
Successive maxima commute. A map fixing the variables
preserves this norm exactly when its restriction does.
The individual tori preserve it by substitution and their
evaluated maps are determined on the base and the variables
by rational generation. These preservation tests for
polynomials still hold at zero radii by first reducing
modulo the zero variables.
\end{proof}

\begin{proposition}[A fixed unit ball]\ResultNode{A fixed unit ball}\label{fr:ssfixed}
If some \(\zeta_{r_0}\) is invariant under the unit log
Taylor ball at its \(\Xi\)-centre, one added copy of the
old tuple at \(r_0\) suffices.
\end{proposition}
\begin{proof}
Pull the renamed \(\Xi\) on that copy to the joint cube.
The extra multiplicative translations give the full product
ball, including at faces by the lattice calculation of
Lemma~\ref{mx:ssstable}. The polynomial maximum and
normalized inversion give invariance on the product.
Thus the model and its log refinements control every
stable ideal at all the indicated lifts. By
Lemma~\ref{mx:ssprincipal} make \(t\) principal there by
a stable log refinement \(W_1\), replacing its ideal by
its strict integral closure. Apply Lemma~\ref{mx:sscoeff}
to \(W_1\) on \(t\), with truncation \(h\), twists \(H_i\)
and exponent \(d\). For \(L=\operatorname{lcm}(1,\ldots,h)\)
use \(L=1\) when \(h=0\). Set
\[
     A_i=(W_1t^d)^{L/i},\qquad B_i=H_i^{L/i}\quad(i>0),
             \qquad A_0=B_0=(1).
\]
Make \(J_0\), these ideals and all \(A_iB_j+A_jB_i\)
principal by one more stable log refinement, applying
Lemma~\ref{mx:ssprincipal} to the product. At \(r\in Q\)
the centre dominates the good \(t\)-centre. The ball test
for \(W_1\) is unchanged by the last refinement, and the
least quotient \(A_i/B_i\) gives the formula by
Lemma~\ref{fr:sstrans}.
\end{proof}

\subsection{Homogeneous simplices}

\begin{lemma}\ResultNode{Lemma}\label{fr:sspieces}
For any stable model ideal \(s\) on the old cube one has
\[
            P\overline s=\sum_d J_d\mu^d,
   \qquad P=(\textstyle\prod_b\mu_b)^N ,
\]
with a finite list of nonnegative exponents and stable
base ideals. There are finitely many centres of the lifts
\(\zeta_r\) on this model and at a good one the coordinates
can be chosen homogeneous.
\end{lemma}
\begin{proof}
Take finite homogeneous generators of the strict closure
over finitely many homogeneous base affines. The Laurent
embedding in Lemma~\ref{fr:sstrans} allows one common \(N\)
clearing all negative exponents. At each shifted exponent
take all base coefficients \(g\) with \(g\mu^d\in P\overline s\).
This kernel condition localizes. It gives a finite ideal
by taking the kernel into the quotient cube algebra at
one Noetherian level and extending by flatness. It contains
a power of \(\pi\) because the variables divide \(\pi\).
The old actions fix the variables and preserve these
ideals, as does the base grading. The equality follows
on the chosen generators.

Every support is the same Laurent extension on the generic
fibre. On each homogeneous affine meeting it the generators
are \(g\mu^n\) with \(g\) in the base field, by the independent
characters. The coefficients are defined in the base
support ring, as one sees by taking a denominator avoiding
the extended support prime and comparing a coefficient
avoiding the base prime. Their norms are \(a r^n\) with
\(a\ge0\) independent of \(r\). The centre is determined
by which generators have norm one. Indeed only products of
these contribute on reduction. Within a fixed weight collect
their base coefficients first. The common variable factor
has norm determined by any surviving product. After this
collection distinct weights cannot cancel by the maximum
rule. This proves finiteness and also shows continuity of
ideal norms on the initial cube as maxima of finitely many
weighted terms.

The centre prime is homogeneous by word invariance. A boundary
section has a homogeneous associate. Clear a unit denominator,
then extract homogeneous components of the numerator using
torus preservation of its principal ideal. One must generate
it locally. Replace each character by a quotient of the new
associates, retaining all term inequalities and strictness.
Choose ordinary parameters from homogeneous generators on
the regular stratum by cotangent independence, and a separating
residue basis by selecting independent differentials among
the homogeneous affine generators over the perfect residue
ground. Lemma~\ref{mx:sschart} gives the resulting chart.
\end{proof}

\begin{lemma}[Local cells]\ResultNode{Local cells}\label{fr:sscells}
If there is no invariant unit ball, there are
\(0<m_0<1<D\) with \(m_0D^3<1\), finitely many
\(r_\gamma\in Q\), stable models \(s_\gamma\) over \(\Xi\)
and homogeneous simplices \(C_\gamma\) at their selected
centres. Each is a log modification at that centre and
some coordinate axis moves \(\zeta_{r_\gamma}\) at
\(m_0\). For each \(r\in Q\) there is a \(\gamma\)
giving the same centre on \(s_\gamma\) and
\[
          D^{-1}\le(r/r_\gamma)^{e_{\gamma l}}\le D
                    \quad\text{for all axes }l.
\]
Here \(e_{\gamma l}\) is the variable weight for an additive
axis, including a residue coordinate, and zero for a
multiplicative one.
\end{lemma}
\begin{proof}
A violating local coefficient at one still violates at
some smaller radius. Such a test on the centre ring suffices
by inversion on the support localization. To make the
violation open in \(Q\), adjoin a high power of \(\pi\)
to the tested section, small enough to retain strictness,
extend the ideal by closure and take its word enlargement.
The latter does not change its norm at this representative
or lose the violating coefficient. Use the twist of
Lemma~\ref{mx:ssstable} to return to the cube, multiplying
the tested ideal by a power of \(\Xi\). At the centre the
factor is a boundary section so the weighted inequality
is unchanged by the complementary factor test. The violated
truncation is now a strict comparison of continuous ideal
norms by Lemma~\ref{mx:sscoeff}. Compactness gives a
common \(m_0<1\), then take \(D\) sufficiently close to one.

For each of the finitely many old centres cover its full
dimensional rational log polytope of vertex rows, in units
of a discrete level, by finitely many rational simplices
which are standard up to a lattice basis change, translation
and common rational dilation. To see this, at a point in
the relative interior of a face split off the saturated
parallel lattice. In the complementary lattice the active
inequalities give a pointed full cone. Triangulate and
subdivide into determinant-one cones by the parallelepiped
argument of Lemma~\ref{gl:adapt}. At a nearby rational origin
on the face take a rational box in the parallel directions
containing the chosen point in relative interior and small
nonnegative boxes in the cone bases. Inactive inequalities
remain satisfied. Subdivide the boxes into equal rational
cubes and order coordinates in each cube. This covers a
relative neighbourhood. Compactness finishes, with no
compatibility required on overlaps.

For each simplex write its facet conditions as bounds by
one on character terms with ground factors, available by
divisibility. In the local chart clear the terms by a common
power \(b\) of \(\pi\), and take the ideal generated by \(b\)
and the cleared terms. These are boundary sections, so
Corollary~\ref{fr:ssrealize}'s extension argument retains
this ideal at the centre, also for proper support. Compose
with \(\Xi\). On the normalized \(b\)-chart the extra
terms impose exactly the simplex inequalities by saturation,
and all selected lifts satisfying them lie there. On a face
the unit characters pass to ordinary and residue directions
as in Lemma~\ref{mx:ssstable}. The face is again standard
in its lattice. This gives semistable centres without a
global subdivision. Choose homogeneous coordinates there by
Lemma~\ref{fr:sspieces}, using the complementary branch
from the simplex product. The motion at \(m_0\) persists
by invertible substitution. Some axis moves, since
the joint translation is the product of the commuting
coordinate translations by separability. Finally stratify
the selected subsets by their finitely many centres and
take a finite net inside each nonempty subset. Uniform
continuity of the finite list of weight ratios on \(Q\)
gives the claimed inequalities.
\end{proof}

\subsection{A shared centre and the loss of visibility}

Take a distinct copy \(v_\gamma\) of the old tuple at
each \(r_\gamma\). Write \(\eta_*\) for their simultaneous
Gauss lift. On the copies take the product of all renamed
\(s_\gamma\), the base target \(J_0\) and the coefficient
ideals of Lemma~\ref{fr:sspieces} for \emph{every} \(s_\gamma\).
Write \(R\) for the centre at \(\eta_*\) on this stable model.
Each factor is principal there.

\begin{lemma}\ResultNode{Lemma}\label{fr:sscopies}
The ring \(R\) dominates each renamed simplex with all
other copies adjoined as extra multiplicative coordinates
and localized at the centre. Denote these extended charts
by \(\sigma_\gamma\). All full coordinate translations of
these charts preserve \(R\) after scaling by a common
\(h=\pi^M\), \(M>0\), and \(h/x\in R\) for each multiplicative
coordinate \(x\). A word and the individual weight tori
preserve the centres, the charts and the point \(\eta_*\),
and have the presentations of Lemma~\ref{fr:sscarrier}.
\end{lemma}
\begin{proof}
An extra variable is small and nonzero on the support.
In the polynomial extension the centre ideal is generated
by the old maximal ideal and these variables by reduction
of the constant term. Treat them first as ordinary parameters.
They are prime by Lemma~\ref{mx:sschart}, so any factor of
a power of \(\pi\) times a product of these variables is
monomial by removing their prime powers and applying
Proposition~\ref{eq:components}. Conversely integral monomials
divide powers of the product including \(\pi\).
The full coordinate maps lift uniquely in the simple-root
presentation, scaling these extra variables multiplicatively.

From any such chart adjoin the complementary cube fractions
for the other copies, then take normalized ratios for the
remaining factors. The order of adjoining ratios and free
variables before normalization does not matter. Every
denominator divides some power of \(\pi\) on \(R\).
Normality of the starting chart puts the normalization
of each ratio ring inside the old ring with its denominator
inverted. By finiteness and clearing earlier denominators,
\(R\) is thus obtained by adjoining finitely many fractions
\(a/j^b\) and localizing, where \(j\mid\pi^N\) in \(R\)
for some \(N\). Intermediate unit denominators remain units.
Choose \(M\) large enough to clear \(j^b\) on numerator
increments and \(j\) on normalized denominator increments.
The old branches divide powers of \(\pi\) already on
their simplex. This gives the assertions on \(h\), using
the \emph{ground} choice of \(\pi\).

The lifted word preserves the individual simplex rings by
Lemma~\ref{mx:ssstable} and the old families fix the extra
variables. Individual tori preserve the homogeneous charts
and the representative by Laurent extraction. No nontorus
member has unit radius at these centres, since at the
corresponding point over \(\eta\) the log submersion with
the torus would then imply invariance of a full unit ball
by integral substitution, contrary to the motion. Thus the
simple presentations follow from Lemma~\ref{fr:sscarrier}.
\end{proof}

Call an axis \emph{visible} at a centre if after the specified
scaling it has a positive unit coefficient on a ring element
or on the image of a boundary section divided by the section.

\begin{lemma}[Descending a witness]\ResultNode{Descending a witness}\label{fr:ssvisible}
Let \(q\) be the full translation of any one of the charts
and \(\alpha\) an axis of any of them. Extend them to fix
new variables including \(u,v\). Suppose their rescalings
\(\varphi=q(uX),\ \beta=\alpha(vY)\) preserve a normal
centre \(Z\supset R\) and scale boundary sections by units.
Suppose \(D\) is the generic translate of \(Z\) by \(\varphi\)
in Lemma~\ref{fr:ssgen}, and
\[
              u/h\in Z,\qquad v/h^2\in\mathfrak m_Z .
\]
A witness for \(\beta\) at \(D\) descends to \(Z\), provided
a tested boundary section at \(D\) is associated to one
from \(Z\).
\end{lemma}
\begin{proof}
There is a substitution \(X\mapsto g\), zero at \(X=0\),
with
\[
       \varphi\beta(f)=(\beta\varphi(f))_{X=g},
          \qquad g\equiv X\bmod\mathfrak m_Z.
\]
For additive coordinate \(x_i\) put \(E_i=\beta(x_i)-x_i\)
and take \(g_i-X_i=(\varphi E_i-E_i)/u\). For a
multiplicative coordinate put \(E_i=\beta(x_i)/x_i-1\)
and multiply that correction by \((1+uX_i)/(1+E_i)\).
These formulas give equality on a separating basis and
hence on the field. In the second case \(x_i,h/x_i\)
are in \(R\), and their transforms by \(\alpha(hY)\)
multiply to \(h\). Thus the normalized images are integral
by the complementary factor argument of
Lemma~\ref{mx:ssstable}. In both cases the coefficient
of \(Y^n\), \(n>0\), in \(E_i\) lies in \((v/h)^nR\).
Since \(q(hX)\) preserves \(R\), the positive \(X\)-degree
\(d\) in the correction before the unit factor belongs to
\[
       (u/h)^{d-1}(v/h^2)^n h^{n-1} R
                              \subset\mathfrak m_Z .
\]
This proves the congruence.

In the absence of a witness at \(Z\), the right side reduces
to \(\varphi(f)\) for \(f\in Z\). Thus each positive
coefficient of \(\beta(f)\) belongs to \(\mathfrak m_D\)
by the unit coefficient test. On dividing the identity
for a boundary section \(b\) by \(b\), the left side is
\(\varphi(\beta(b)/b)\varphi(b)/b\). The right side
reduces to \(\varphi(b)/b\), which cancels. The same
conclusion follows for normalized images. It persists
on localization and multiplication by units of \(D\).
\end{proof}

\begin{example}[Sharpness of the square]\ResultNode{Sharpness of the square}\label{fr:sssquare}
Even for two copies with all coefficient ideals principal
one cannot allow \(v/h^2\) to be a unit in this lemma.
Choose \(\tau^4=\pi\). On \(V[x,z,y]\) with no actions
and trivial grading use the point \(x=z=y=0\) over \(k\).
On the cube \(\mu\nu=\pi\) take
\[
 \Xi=(x,\mu^2,\tau^6)(z,\mu^2,\tau^6)(y,\nu^2,\tau^6).
\]
For \(a=1,3\) use \(s_a=\Xi(\mu,\tau^a)\) at
\(|\mu|=|\tau|^a\). On that copy
\(T_a=\mu_a/\tau^a\) is a unit with transcendental
residue. Already on the normalized \(\Xi\)-chart the
tie in the last factor for \(a=1\), the first for \(a=3\),
gives \(T_a^{\pm2}\), hence \(T_a^{\pm1}\).
Taking the largest displayed term in each factor as
denominator gives polynomial centres with ordinary coordinates
\[
 \begin{array}{c|ccc}
  1&x/\tau^2&z/\tau^2&y/\tau^6\\
  3&x/\tau^6&z/\tau^6&y/\tau^2-xz/\tau^{12}.
 \end{array}
\]
The last change is triangular. Each coordinate list is
homogeneous and moves the point at every positive radius.

Put \(X=x/\tau^6,\ H=z/\tau^6,\ Y=y/\tau^6\).
The joint ratio centre is the localization of
\(V[T_1^{\pm1},T_3^{\pm1},X,H,Y]\) at
\((\mathfrak n,X,H,Y)\). The coefficient ideals make no
further change. Indeed substituting
\((x,z,y)=\tau^6(c_1,c_2,c_3)\), \(c_i\in V\), gives
the pure cube ideal at zero, contained in the original
ideal by the third generator of each factor. Specializing
an integral equation for \(g\mu^d\in P\overline{s_a}\)
thus keeps every such evaluation of \(g\) in \(J_d\).
Interpolation at distinct residues puts every scalar
coefficient of \(g(\tau^6 X,\tau^6 H,\tau^6 Y)\)
in \(J_d\). The largest of these on a finite generating
list generates the extended ideal.

With \(h=\pi\) the triples are
\((hX,hH,Y)\) and \((X,H,hY-XH)\).
Both full translations scaled by \(h\) preserve the joint
ring, since the product \(XH\) changes by a multiple of \(h\)
under the second translation. Use the first translation
for \(q\), the second \(H\)-axis for \(\alpha\).
Take Gauss variables \(u,v\) with norms \(|\tau|^6,|\tau|^8\).
Put \(U=u/\tau^6,\ V'=v/\tau^8\) and
\[
          A=x/\tau^8,\quad B=z/\tau^8,\quad C=y/\tau^{12}.
\]
Let \(Z\) be the polynomial centre in
\(A,B,C,T_1,T_3,U,V'\) at \((\mathfrak n,A,B,C)\).
It dominates the joint centre and
\(u/h=\tau^2U,\ v/h^2=V'\).
The map \(\varphi\) adds independent parameters times \(U\)
to \(A,B,C\), translates \(T_1\) by \(u\) times a parameter
and scales \(T_3\) multiplicatively at that scale.
The map \(\beta\) fixes all other entries and sends
\[
        B\mapsto B+\tau^6 V' L,\qquad C\mapsto C+V'A L .
\]
It reduces to the identity at \(Z\). All boundary sections
are ground constants times units by the simplex unit test,
so no relative witness occurs either. Reduction after
\(\varphi\) embeds \(Z/\mathfrak n Z\) in the residue
series ring by independence of the translated variables.
Thus \(D=Z_{\mathfrak n Z}\) is the generic translate,
where \(V'A\) is a unit.
\end{example}

\subsection{Simultaneous directions on the copies}

\begin{proposition}\ResultNode{Proposition}\label{fr:ssdirections}
Add finitely many further variables at fixed interior radii,
of sufficiently large integral lengths. There is one stable
model \(I\) over the copies and further variables with simplex
centre \(Z\) dominating \(R\). For each original axis
\(l\) of \(C_\gamma\) on its copy there is a new variable
\(w_{\gamma l}\) of radius \(c_{\gamma l}\) rescaling it
to preserve \(Z\) with unit scaling of boundary sections.
For every \(\gamma\) some visible original axis \(l\)
satisfies
\[
        D c_{\gamma l}\le1,\qquad
        D^2c_{\gamma l}\le c_{\gamma l'}
                     \quad(l'\text{ nonvisible}).
\]
\end{proposition}
\begin{proof}
Fix the full translation \(q\) of one \(\sigma_\gamma\).
If a positive radius gives invariance of \(\eta_*\), then
the support is full. In fact the translated separating
basis evaluated at the support has algebraically independent
images over the valued support field, since the multiplicative
coordinates have nonzero values. No nonzero element of
the chart can thus have zero series, by an algebraic
equation with nonzero constant coefficient over this basis.
Invariance gives the assertion. Apply
Corollary~\ref{eq:gauss-chart} to a finite affine model of
\(R\) with the presentations of Lemma~\ref{fr:sscopies},
taking all original axes, factor \(g>1\) near one and
cap \(a=g m_0 D^2<1\). Each chart has a moving axis at
\(m_0\), so gets an axis of radius \(<g m_0\).
All axes of radii \(<a\) have witnesses.

Otherwise no extended chart admits a positive invariant
radius. Indeed if one did, support would be full and
\(q\) could be expressed by substitution in its translation
using ordinary and relative increments. By the common
scale \(h\) the degree \(d>0\) terms have norms bounded
by \(|h|^{-d-1}\), so a small enough radius would work.
Take
\[
        0<a<\min(1/D,|h|^2),\qquad
        0<t<a/(2D^2).
\]
For each chart some original axis fails at \(t\), as
unused copies have invariant tori. Choose a violating
coefficient on its chart ring, possible by the inversion
test on the support localization.

Push by \(q\) at \(0<\mu<|h|\), putting
\[
                 |f|_+=\|q f\|_{\eta_*,\mu}\qquad(f\in R).
\]
The expression makes sense on the support since the
common scale is a nonzero ground constant. It has positive
degree terms bounded by \((\mu/|h|)^d\) in degree \(d\).
It is a field norm by multiplicativity and the translated
basis argument, which works on all of \(R\) by algebraicity.
It has the same centre and tends pointwise on \(R\) to
\(\eta_*\). Choose \(\mu\) small enough to retain every
selected strict failure since the tested coefficients are
in \(R\). The new valuation is invariant for \(q\) at
\(\mu\) by the additive and multiplicative laws. It is
invariant for each old member \(p\) at one. In fact on
the chart for \(q\) express \(q p\) by substitution in
\(p q\). On an additive coordinate use \(q(p x)-p x\),
on a multiplicative one use \(q(p x)/(p x)-1\).
These series are integral by preservation and unit scaling,
and vanish at zero in the \(q\)-variables. Thus the
substitution has bound \(\mu\) at weights \((\mu,1)\).
The member applied outside \(q\) has bound one at the
old point, which proves the claim there and hence by
inversion on the new field.

Adjoin \(u\) of Gauss norm \(\mu\), with its own torus,
and include \(\varphi=q(uX)\) fixing \(u\). This action
has the group laws with parameter \(u\), and the new
lift has a positive invariant ball by the maximum rule.
It has a simple presentation on the extended chart
\(\sigma_\gamma.R[u]\) for \(q\). In the monic
presentation of Lemma~\ref{eq:branches} the translated
coefficients use inverse factors \(1+uX_i\) for the
complementary branch. Multiply the translated generator
by a product of these factors clearing the coefficients
of its equation. The resulting monic equation has derivative
a unit at the constant term, and its selected solution
reduces to the old generator since \(u\) is small.
The root recursion gives the common form. Extend old
carriers by fixation of \(u\), retaining the same simple
generator and taking products of denominators, whose
reductions remain nonzero. The old radii stay bounded
since they belong to \(R\). The \(u\)-torus acts on
\(u/h\) by \(1+X\) and has a rational presentation.
All carriers lie in the centre on \(R[u/h]\). Thus
Corollary~\ref{eq:gauss-chart} applies, with \(u\) an
extra multiplicative coordinate, factor \(2\) and cap \(a\).
The chosen failures persist by restriction. Hence every
chart gets an original axis of radius \(<2t\), and
again every radius below \(a\) has a witness.

Write \(v\) collectively for the further variables delivered
by the chart theorem, including all \(w_{\gamma l}\).
In the pushed case request \(u\) as a monomial and take
\(S=(R[u/h,v])_{\rm cen}\). In the first case omit \(u/h\)
and use the identity for \(\varphi\).
The two lifts have the same centre on \(S\). The pushed
norm there is the unit \(\varphi\)-norm at the original
lift, by the common degree shift on the Gauss variable
as in Proposition~\ref{fr:ssprepare}. This calculation
on polynomials and unit localizations allows proper support.
In the output chart adapt \(\pi^{N_b}/b\) for each added
variable \(b\), including \(u\) when present, choosing
\(e^{-N_b}<|b|<1\). In the pushed case also adapt all
\(w_{\gamma l}/h^2\), small by the cap. Rescaling branches
by ground factors retains normalized witnesses and monomial
denominators over \(S\).

Use Proposition~\ref{fr:ssden} with \(L=\pi\) to obtain
\(Z\). Each \(b\) divides \(\pi^{N_b}\) in \(Z\), since
the principal ideal \(bZ\) is preserved by \(\varphi\)
and contracts from the translated centre. The small
\(w_{\gamma l}/h^2\) lie in \(Z\) by intersection and
are nonunits by their norms. The old members and variable
tori preserve \(S\), and the rescaled axes take \(S\)
coefficientwise into \(Z[1/\pi]\) by the common scale.
Thus all preserve \(Z\) with unit scaling of boundary
sections. In the pushed case Lemma~\ref{fr:ssvisible}
retains the witnesses. In the unpushed case the chart
was unchanged. Nonvisible radii are therefore at least
\(a\), and the displayed inequalities follow from the
strict bounds on the chosen moving axes.

Finally include the stable comparison \((u,\pi^M)\)
when \(u\) occurs. The centre on the enlarged cube over
\(R\) is then obtained by adjoining \(\pi^{N_b}/b\)
to \(S\), normalizing and localizing. It is dominated
by \(Z\) with monomial denominators over it.
Corollary~\ref{fr:ssrealize} gives the required \(I\).
\end{proof}

\begin{theorem}[Local cube refinement]\ResultNode{Local cube refinement}\label{fr:gauss-system}
For every finite degree-zero bound \(n\), with the prescribed
cube embeddings and lengths, there is a single stable ideal
\(W\) as required at the beginning of \S\ref{fr:ssradii}.
This gives the local cube operation of Proposition~\ref{gl:fill}
over \(V\).
\end{theorem}
\begin{proof}
It remains to combine the cells in the moving case.
Write \(u\) for \emph{all} added variables, including the
copies \(v_\gamma\). For each cell and original axis put
\[
        V_{\gamma l}=w_{\gamma l}(\mu/v_\gamma)^{e_{\gamma l}}.
\]
Take the product \(O\) of pairwise comparison ideals of
these and \(1\), clearing the whole list by one coordinate
monomial. On the joint cube use the pullback \(W_0\) of \(I\)
and pullbacks \(t_\gamma\) of \(s_\gamma\), and put
\[
          W=W_0\,O\prod_\gamma(P_\gamma t_\gamma)
\]
where \(P_\gamma\) comes from Lemma~\ref{fr:sspieces}.
Over the selected centre of \(I\), every \(P_\gamma t_\gamma\)
has the integral closure of a monomial ideal by simultaneous
principality of all the coefficient ideals. Thus on the
whole open old box the construction is a log modification
of the good \(W_0\)-centre, retaining principality of \(J_0\).
Here all ratios are normalized as in Lemma~\ref{mx:ssstable}.

For \(r\in Q\) select a covering \(\gamma\). The \(W\)-centre
dominates the \(t_\gamma\)-centre, a log modification of
the \(t\)-centre, since adjoining cube pairs commutes with
adjoining the local monomial ratios before normalization.
Its Taylor variables can therefore be taken from
\(C_\gamma\) and the extra multiplicative axes, by invertible
substitution even at a face. Apply the comparison calculation
of Proposition~\ref{gl:product} to this cell.
Indeed \(|V_{\gamma l}|\) lies between \(c_{\gamma l}/D\)
and \(D c_{\gamma l}\). Hence a visible axis minimizes
including \(1\), and the minimum \(V_0\) and every
\(V_0/V_{\gamma l}\) are regular by the comparisons.
For clarity, the homogeneity identity in that proof is
now obtained on the separating basis by conjugation with
the independent variable torus, then extended by separability.
For the translation \(\Phi\) scaled by \(V_{\gamma l}\)
and copied translation \(\Psi\) scaled by \(w_{\gamma l}\)
it reads
\[
 \Phi(\mu_b)/\mu_b=M_b=\Psi(v_{\gamma,b})/v_{\gamma,b},
 \qquad
 \Phi(fu^j)=\Psi(fu^j)\prod_b M_b^{-j_{\gamma,b}}
\]
for \(f\) from the base field. The normalized unit assertions
on the centre and its refinements use Lemma~\ref{mx:ssstable},
and homogeneous associates for the boundary test use
Lemma~\ref{fr:sspieces}. Consequently a nonconstant reduction
of an \(M_b\) witnesses visibility on \(\mu_b\), or else the
reduced images on the copied centre, including normalized
boundary images, agree. The mixed coefficients at scale
\(V_0\) are integral by the successive division by normalized
scale images in Proposition~\ref{gl:product}, and restriction
to the minimizing axis retains its unit witness.
Lemma~\ref{fr:sstrans} gives the exact formula with
\(a=V_0,\ b=1,\ L=1\).

For an arbitrary base point use its representative and take
\(Q\) to be the coordinatewise exponential of the specified
compact logarithm set. The hypothesis of control of the unit
ideal gives the initial good centres by Proposition~\ref{mx:ssclass}.
Use Proposition~\ref{fr:ssfixed} if a unit ball is invariant,
and the moving construction otherwise. Realize the added
variables at distinct available indices of their chosen
lengths. The field identifications fixing the base and
renaming the variables preserve the maximum norm, the
actions and normalized ratios. The new logarithms are
interior and may be set to zero off the chosen list.
The degree-zero field has not changed since each additional
variable adds one independent weight. Control descends on
the entire specified box by Proposition~\ref{mx:ssclass},
and the formula descends on its compact subset by
Lemma~\ref{fr:sstrans}. The argument includes an empty
old tuple.
\end{proof}
\clearpage
\section{Relative control and the finite extension at one place}\label{mx:sssector}

\begin{theorem}[Closed sectors]\ResultNode{Closed sectors}\label{mx:ssall}
On any valued frame of \S\ref{mx:ssframes} take stable
\(J,A,B,s\), and \(0<d'\le d\). If \(s\) controls
\(J,A,B\) near \(\{|A|\le d|B|\}\), a stable model
controls \(J\) on the whole normalized tube and agrees
with \(s\) up to equivalence near \(\{|A|\le d'|B|\}\).
\end{theorem}
\begin{proof}
We prove \(\mathcal R(n,m)\) of \S\ref{mx:sswall} by
lexicographic induction on the invariant transcendence
degree \(n\), the codimension bound \(m\) and the grading
rank \(j\). That is, for each \(n,m\) prove the assertion
rank by rank. The smaller bound at fixed \(n\), if used,
is already available in \emph{every} rank. This matters
because appending the ball action increases the rank
while decreasing the bound. There is no rank induction
hypothesis needed for arbitrary extensions of the starting
frame by cube variables.

Take the compact spaces of Lemma~\ref{mx:ssgauss},
using intervals of length one in the ordinary cubes,
and arbitrary positive integral lengths in auxiliary
cubes. Use \((\log|I|)/M\) for stable \(I\) and positive
integers \(M\) as log functions. Products, sums and
clearing denominators give the required lattice operations.
The constants are supplied by powers of \(\pi\).
The dimension bound on the starting space is \(n+j+1\)
by the computation following Lemma~\ref{mx:ssgauss}.
Control and gluing are given by Lemma~\ref{mx:ssprincipal}.
In particular for the level-fibre rule in
\S\ref{gl:patchsection}, evaluate at the full Taylor
Gauss point. It has the given level since both entries
are controlled, and equality with a controlled function
on that fibre forces its norm test at the Gauss point.
Graph slicing follows from Proposition~\ref{mx:ssslices}
with the same denominator as in the presented difference.
The finite family operation follows from
Proposition~\ref{mx:ssfamily}, since all starting cubes
retain \(n,m\) and meet its induction premise.

For local filling use Proposition~\ref{gl:fill} with
shift zero. Its first operation is
Theorem~\ref{fr:gauss-system}, using
Corollary~\ref{eq:gauss-chart} on the finitely generated
valued fields occurring in the cube construction.
All have the same nontrivially valued ground \(k\).
By Lemma~\ref{fr:sstrans} the relation provided is
domination with the root test over the entire centred
tube, exactly the hypothesis of
Proposition~\ref{mx:ssinterp}. The cube consequence of
that proposition is the second operation.
Theorem~\ref{mx:nearbound} gives the third on every
extension, even without a restriction on the independent
values. In particular this use of local filling requires
no conclusion of the present induction in higher ranks.

Finally, each class has a single good model nearby.
For its word representative apply
Theorem~\ref{fr:gauss-p8} when the kernel is zero.
Otherwise the support is proper and
Proposition~\ref{mx:ssproper} applies by the two smaller
cases of the lexicographic induction. Here only the
starting frame, without auxiliary variables, needs
the assertion about individual classes.
Now apply Theorem~\ref{gl:patch} to the whole tube,
with no prescribed independent levels, test \(\log|J|\)
and level \(\log|A|-\log|B|\). This proves the result
for \(d'<d\), completing the induction. Every frame has
some initial bound by Lemma~\ref{mx:ssgauss}. If \(d'=d\),
increase \(d\) slightly first, using the positive minimum
of \(|A|/|B|-d\) on the compact complement of the given
control neighbourhood when that complement is nonempty.
\end{proof}

\begin{theorem}[Semistable modification at one place]\ResultNode{Semistable modification at one place}\label{mx:traitexist}
Let \(X\) be separated, flat and of finite type over a
discrete valuation ring with fraction field \(F\).
Suppose the generic fibre is smooth. For a fixed extension
of the valuation to an algebraic closure of \(F\), there
is a finite subextension \(D/F\) such that over its
valuation ring \(V_D\) a single ordinary blowup of a
vertical ideal gives the standard charts
\eqref{mx:chart}. The generic fibre is unchanged.
\end{theorem}
\begin{proof}
In residue characteristic zero this is
Theorem~\ref{mx:zeroSS}. In positive residue characteristic
take the normalized components over \(V\) from
Lemma~\ref{mx:sscomponents}. On each use the trivial
grading with no further families. This is a frame since
the generic fibre is smooth, the fixed power boundary
is principal, and the identity action is defined on
any form. In Theorem~\ref{mx:ssall} take
\(J=A=B=s=(1)\), \(0<d'<d<1\).
The reference condition is empty. We get a good stable
model on the whole normalized tube. Every vertical
point of the normalized blowup is such a centre by
Proposition~\ref{mx:formtest}, and the generic fibre
retains its smooth charts. Thus on each component we
have log coordinates everywhere by a single normalized
vertical blowup.

Apply Corollary~\ref{mx:logreturn} simultaneously to
the finitely many components. It makes the common
height modification on a large level, descends the
finite data to a small level inside it and gives the
ordinary blowup on the base change of \(X\) itself.
In particular the parameter of the charts is a
uniformizer of that small level, and the choice of
place throughout is the original one.
\end{proof}
\sectionbreakifneeded
\section{Separable covers and controlled ramification}\label{gl:ssfinal}
The existence theorem of \S\ref{mx:sssector} supplies the first
model. The precision and approximation results of
\S\ref{mx:separables} now allow the field to be changed while
retaining a single ordinary blowup.

\begin{theorem}[Separable semistable modification]\ResultNode{Separable semistable modification}\label{mx:trait}
Let \(X\) be flat, separated and of finite type over any
discrete valuation ring with fraction field \(F\), with smooth
generic fibre. After a finite separable extension of \(F\)
and localization of the integral closure at one place, a
single ordinary blowup of a vertical ideal has standard charts
\eqref{mx:chart}. It is proper over the base-changed \(X\)
and an isomorphism on the whole generic fibre. Given a solution
over any finite extension, one can retain its ramification
and residue field, preserve the base and centre to any
prescribed order and take the new degree dividing the old.
\end{theorem}
\begin{proof}
Use the existence theorem \ref{mx:traitexist} over a finite
extension at one place. Starting with that or any such
solution, apply Proposition~\ref{mx:approximation} to the
maximum of the desired order and the order required by
Corollary~\ref{mx:near}. The two pullbacks of \(X\) agree to
this order because the base identification respects the
original valuation ring. The corollary gives the charts,
and the transported centre includes a power of the new
parameter. The blowup is projective locally over its target,
hence proper.
\end{proof}

This gives the separable extension in the discrete scheme
question discussed by Temkin \cite[\S1.1.1, p.~1]{mxTemkin}.
His Conjecture 3.2.11 concerns formal schemes over general
complete real-valued fields. We use discreteness in the
approximation argument as well as in the existence step.

\subsection{Ramification after a solution}

Hartl \cite[Proposition 2.2 and Remark 2.2.1, pp.~219--221]{mxHartl}
repairs a ramified base change by successive blowups of
components. For simultaneous extensions we give a single
ideal on the base change using only the old components.

\begin{proposition}[The interval ideal]\ResultNode{The interval ideal}\label{mx:interval}
Let \(Y/B\) have standard charts, with the flatness and
finiteness hypotheses of Theorem~\ref{mx:precision}. For
an extension to a dominating discrete valuation ring \(B'\)
of ramification index \(e\), with parameter \(t\), order
the components of the special fibre over \(B\). Let \(I_i\)
be their ideals extended to \(Y_{B'}\). Then the ordinary
blowup of
\[
      \prod_{0\le i<j\le m}\ \prod_{0<a<e}
                 (I_{i+1}\cdots I_j+(t^a))
\]
has standard charts over \(B'\).
\end{proposition}
\begin{proof}
At a special point the local components are the coordinate
divisors through the point, since each of their local rings
is regular. Absorb invertible factors into one vanishing
factor and keep them as free coordinates. After base change
and a unit rescaling, work on the model
\(x_1\cdots x_r=t^e\), in the induced order, since blowup
commutes with \'etale pullback. Missing components give
units or repeated comparisons. Free variables can be carried
along. This algebra is \(t\)-torsion free by reduction of the
defining equation modulo \(t\), hence a domain by localization.

Set \(X_i=x_1\cdots x_i\), including \(X_0=1\). Assign real
weights \(0=p_0<p_1<\cdots<p_r=e\) to the prefixes, with
interior weights nonintegral and with distinct fractional
parts. Give \(t\) weight one. In every comparison
\((X_j/X_i,t^a)\) use the lighter term. The chart whose
denominator is the product of these choices adjoins exactly
the ratios of heavier to lighter terms. One recovers each
ratio by changing just one choice in the numerator.

These charts cover. Dominate the local ring of a point
above the special fibre by a valuation ring of the function
field and write \(T=v(t)>0\). The ordered values \(v(X_i)\)
lie between \(0\) and \(eT\). Write each interior value as
\(b_iT+w_i\), \(0\le b_i<e\) integral and \(0\le w_i<T\),
using \(b_i=e-1,w_i=T\) at \(eT\). Take \(p_i\) with these
integer parts, ordering the fractions strictly as the
\(w_i\), breaking ties by index. This preserves the order
of the prefixes and every strict comparison with \(aT\)
of a difference of two prefix values, including either
endpoint. The chosen denominator has minimal valuation.
Some generating product generates the invertible ideal
at our point. The ratio of the chosen denominator to that
generator belongs to the local ring and has value zero,
so is a unit. On the generic open all terms are units.

In the chart, sort the \(X_i/t^{b_i}\), \(0<i<r\), by
increasing fractional part and insert \(1,t\) at the ends.
The quotients \(U_1,\ldots,U_r\) of later by earlier among
successive entries belong to the ring. They are interval
products divided by \(t^a\) or inverses, oriented by the
comparison. At the extreme integer differences \(0,e\)
they reduce to interval products or complementary products.
Their product is \(t\). Conversely all \(x_i\) and adjoined
ratios are Laurent monomials in the \(U_j\) by telescoping.
Every positive assignment of weights to the \(U_j\) summing
to one is possible, by using its partial sums as the ordered
fractions with the same integer parts. Thus each of these
Laurent monomials has nonnegative weight on this simplex.
Taking limits at the vertices shows every exponent is
nonnegative. The resulting chart has exactly the relation
\(\prod U_j=t\), since the monomial formulas are inverse
after inverting \(t\) and the standard ring is torsion free.
\end{proof}

\subsection{Curves with a prescribed smooth open}

Let \(S\) be regular, integral, separated of finite type
of dimension at most one over an algebraically closed field
\(k\) of characteristic \(p>0\), \(F=k(S)\). A family
\(X/S\) will be flat, separated of finite type and smooth
over a specified nonempty open \(U_0\). A solution consists
of a finite surjection from a regular integral \(S'\) and
one ordinary blowup on \(X_{S'}\) with coherent centre ideal
equal to the unit ideal over the preimage of \(U_0\). We
require regular semistability, meaning regularity and, over
each closed point of height one, a local equation for the
parameter by a product of distinct regular parameters times
a unit.

\begin{lemma}[Local solutions and their centres]\ResultNode{Local solutions and their centres}\label{mx:curvelocal}
A solution exists. For any such cover, if one prescribes
vertical ideals on the localized families at the points over
\(S\setminus U_0\) giving regular semistability, the global
ideal with the required restrictions and support is unique.
Every solution has standard charts locally over the base.
\end{lemma}
\begin{proof}
For the last statement take a closed point over a point \(s\)
of height one, extend the parameter to a function on an open
neighbourhood of \(s\), and absorb the unit into a vanishing
factor. Complete these factors to a regular system of
parameters. Representing them by local functions gives
a map to \eqref{mx:chart} over that neighbourhood. The two
residue fields are \(k\), and the local map takes a regular
system of parameters to one. Its map on completions is
therefore an isomorphism, by the polynomial description of
both associated graded rings. Faithful flatness of completion
gives flatness, and the identical residue fields and generation
of the maximal ideal give \'etaleness by
\cite[Tag \stacks{02GU}]{Stacks}. The resulting opens cover
the entire fibre since the fibre is of finite type over \(k\).
Use smoothness elsewhere.

For existence use Theorem~\ref{mx:trait} at each of the
finitely many bad points. Take the normalization in a common
finite Galois extension containing the chosen fields, finite
by \cite[Tag \stacks{032L}]{Stacks} since the base is normal
Noetherian. It is regular in dimension one. Above each bad
point extend the chosen place. Ordinary blowup pulls back
under this flat extension of valuation rings. Repair the
ramification by Proposition~\ref{mx:interval} and combine
the two blowups by Lemma~\ref{gl:calculus} with vertical
support. Move the result to the other places over the same
point by conjugation \cite[Theorem 3.24, p.~34]{mxMarker}.

To glue any such prescribed ideals, note that each contains
a power of the local parameter. It therefore defines a closed
subscheme on a finite thickening of a special fibre. This
thickening is unchanged by localization at the base point.
The subscheme is already closed in \(X_{S'}\), so its ideal
extends the chosen ideal by the unit ideal elsewhere.
The different extensions are pairwise comaximal. Their product
is their intersection even after extending the ideals by any
base change. These restrictions determine the stalks
everywhere. Base localization commutes with the blowup, so
this proves the assertion. If there are no bad points, use
the identity with the unit ideal.
\end{proof}

Here the passage to a Galois cover may have increased the
degree. To preserve it we use a common separable perturbation
of the purely inseparable parts of all the original covers.

\begin{theorem}[Separable covers of the same degrees]\ResultNode{Separable covers of the same degrees}\label{mx:separable}
Given any solution over a field \(E\), its cover can be
replaced by a separable one of the same degree containing
the maximal separable subfield of \(E/F\). One may preserve
the places above \(S\setminus U_0\) and their ramification,
the base thickenings over \(S\) and the images of the centre
ideals there to any prescribed orders. This applies
simultaneously to finitely many families on that cover,
each with its own smooth open.

More generally for finitely many given covers with fields
\(E_i\), write \(L_i\) for the maximal separable subfields,
\(H\) for the compositum of their normal closures,
\(q_i=[E_i:L_i]\) and \(Q=\max_i q_i\). All replacements
can be taken in \(HG\), with \(G/F\) elementary abelian of
degree \(Q\) and linearly disjoint from \(H\). When the
union \(W\) of the specified bad sets is nonempty,
\(G/F\) can be chosen \'etale away from \(W\).
\end{theorem}
\begin{proof}
The assertion is immediate in dimension zero or if \(Q=1\).
Otherwise enlarge an empty \(W\) to a singleton. Choose
\(t\in F\) of order one at every point of \(W\). Indeed
a common affine open exists by taking a hyperplane complement
in a projective compactification, avoiding the finite set,
and deleting the remaining finitely many unwanted points
by one principal open. Prescribe local parameters modulo
squares by the Chinese remainder theorem.

For any \(L=L_i,H\), the element \(t\) has no \(p\)-th
root in \(L\) by separability and its order in \(F\).
For a \(p\)-power \(q\), \([L:L^q]=q\) by comparing
degrees over \(k(t^q)\) via \(k(t)\) and \(L^q\), since
\(L/k(t)\) is finite and \(k\) perfect. Thus
\(L^{1/q}=L(t^{1/q})\), and \(E_i=L_i^{1/q_i}\) by
degree and pure inseparability.

On the smooth projective compactification let \(D\) be the
pole divisor of \(t\). For all large \(N\) choose \(a\)
with poles of order \(N\) exactly at \(W\), and zeros
at least \(D\). Indeed the compactification exists by
\cite[Tag \stacks{0H1F}]{Stacks}, and the line bundle of
\(NW-D\) is generated by its sections for degree at least
twice the genus, by \cite[Tag \stacks{0E3C}]{Stacks} on
this integral projective curve with constant field \(k\).
A section can avoid the finitely many vanishing subspaces
since \(k\) is infinite. Take \(b=1/a\) and use Ax's
perturbation \cite[\S3, p.~426]{mxAx} in the form
\[
               u^Q-b^{Q-1}u=t,\qquad G=F(u).
\]
It is Eisenstein at \(W\), with roots \(u+vb\) for
\(v\in\mathbf F_Q\subset k\). This gives the claimed
translation group. Off \(W\) the equation for \(u/b\)
is \(Y^Q-Y=t a^Q\) with regular right hand side. It gives
the normalization there by finite \'etaleness over a normal
base and equality on the generic point.

For each \(q=q_i\) or \(Q\), choose an additive subgroup
\(V\subset\mathbf F_Q\) of order \(Q/q\). Put
\[
                  u_q=\prod_{v\in V}(u+vb).
\]
Invariance under \(V\) gives \([F(u_q):F]\le q\).
At every listed valuation \(u\) has order \(1/Q\) for
the original normalization, and
\((u-t^{1/Q})^Q=b^{Q-1}u\). Thus \(u_q\to t^{1/q}\)
as \(N\to\infty\), uniformly in the choice of prolongation.

At a place of \(L_i\) over \(W\) take \(q=q_i\) and
express the \(q\)-th root \(z\) of a local parameter as
a polynomial in \(t^{1/q}\) over \(L_i\). Replacing the
argument by \(u_q\) gives \(z'\to z\). Its order is
eventually \(1/q\) with respect to \(L_i\). Thus the
degree and ramification of \(L_i(u_q)/L_i\) are both
\(q\). The first \(q\) powers starting at one have distinct
value classes, so all linear combinations have the same
norm for every prolongation. This proves uniqueness of the
place and gives an integral basis on both sides. Their
truncations agree over the old base to prescribed order
\(M\) as soon as \(z-z'\) has order at least \(M/q\),
by comparing images in the common closure. The calculation
for \(H,Q\) gives \([HG:H]=Q\). In fact the composita of all
conjugates before and after replacement are \(H(t^{1/Q})\)
and \(HG\) respectively, both of degree \(Q[H:F]\) over \(F\).

Use the normalizations in \(L_i(u_{q_i})\), finite by
\cite[Tag \stacks{032L}]{Stacks}. The old finite normal
covers were the normalizations in their respective fields.
Choose \(M\) for the prescribed orders and
Corollary~\ref{mx:near}, then \(N\) for all these finitely
many places. Lemma~\ref{mx:curvelocal} supplies the old
charts and glues the transferred ideals, using only each
family's prescribed bad set.
\end{proof}

\subsection{A common Galois group}

\begin{corollary}\ResultNode{Corollary}\label{mx:galois}
For the trait of Theorem~\ref{mx:trait} or the curve of
Lemma~\ref{mx:curvelocal}, finitely many families over the
same base admit solutions by one ordinary blowup each over
the \emph{entire} normalization in one finite Galois extension.
The prescribed smooth opens are retained on the curve.
Given solutions over \(E_i/F\), with \(L_i,H\) as in
Theorem~\ref{mx:separable}, the group can be taken to be
the direct product of \(\operatorname{Gal}(H/F)\) with an
elementary abelian group. Its latter factor has order \(Q\)
on a curve, one on a trait in characteristic zero, and at
most
\[
           \prod_i\big(e(E_i/L_i)f(E_i/L_i)\big)^{
                            [\widehat L_i:\widehat F]}
\]
on a trait in characteristic \(p>0\), using the specified
places. Degrees and ramification may increase. No invariance
of the centres is asserted.
\end{corollary}
\begin{proof}
For curves use \(HG\) of Theorem~\ref{mx:separable}, then
pull back the solutions, repair by Proposition~\ref{mx:interval}
and compose by Lemma~\ref{gl:calculus} as in
Lemma~\ref{mx:curvelocal}. For traits of characteristic zero
use \(H\), extending the specified places of the individual
solutions and using the same procedure, followed by
conjugation and gluing.

For the remaining traits put \(K=\widehat F\), realizing
the chosen completions in one valued algebraic closure,
and \(J=KH\). This is Galois over \(K\) as a splitting
field of separable polynomials. It is complete and contains
each \(\widehat L_i\). Also \(H\) is dense in \(J\) by
approximating coefficients in \(K\). Let \(P/J\) be
generated by all \(K\)-conjugates of the \(\widehat E_i\).
It is purely inseparable, with degree bounded by the displayed
product. Indeed each embedding of \(\widehat L_i\) extends
uniquely across the purely inseparable completion extension
of degree \(e(E_i/L_i)f(E_i/L_i)\), by the discrete degree
calculation above. The group \(\Delta=\operatorname{Gal}(J/K)\)
acts on \(P\), since its extensions permute the conjugate
fields and agree on purely inseparable elements over \(J\).
For \(D=P^\Delta\) we have
\[
             D/K\text{ purely inseparable},\qquad
                  JD=P,\qquad [D:K]=[P:J].
\]
Indeed a sufficiently large \(p\)-power of each invariant
belongs to \(J^\Delta\), and the fixed-field theorem
\cite[Lemma 9.21.6, Tag \stacks{09DU}]{Stacks} gives
\([P:D]=|\Delta|\), already the number of distinct restrictions
to \(JD\).

Pull the solutions up to \(P\), repairing and composing as
above. Apply \eqref{mx:conjapprox} to \(D\) with \(L=F\)
and \(L_0=K\). This gives elementary abelian \(A_n/F\)
of degree \([D:K]\). Density of \(H\) in \(J\) and finite
sums of products give approximants in \(HA_n\) to every
element of \(P\). For large \(n\), approximating a uniformizer
and lifts of a residue basis gives
\[
        [P:J]=e(P/H)f(P/H)\le[HA_n:H]\le[A_n:F]=[P:J].
\]
Thus the group is the direct product. The same approximations
give agreement to any prescribed finite order over the
original trait as at the end of Proposition~\ref{mx:approximation}.
Use Corollary~\ref{mx:near} with one sufficiently large \(n\).
The normalization is finite by \cite[Tag \stacks{032L}]{Stacks}.
Conjugation carries each solution to all places, and the
same thickening argument as in Lemma~\ref{mx:curvelocal}
glues the ideals.
\end{proof}
\clearpage
\section{Which powers descend with a modification?}\label{mx:ssrees}

In the simultaneous construction one first chooses a large
level carrying the modification, then returns to a finite
extension of the original ground. We examine the necessity
of these choices. There are two issues. Extension of constants
can change a normalized chart, and even on a fixed level
composition need not give a centre in small degree. The
first issue has a test at the generic points of the special
fibre. For the second we shall compare two asymptotic degrees.

\subsection{The normality test}

Return to \S\ref{mx:ssmodels}, allowing arbitrary residue
fields \(\kappa_D\subseteq\kappa_E\) for a discrete level
\(D\) and any \(D\subseteq E\subseteq k\). Write \(t\) for
the parameter at \(D\), \(\Gamma_E\) for the value group,
and \(B_E=V_E[B]\) for a normal finite type \(V_D\)-domain
\(B\) with fraction field a form \(K_D\). These are scalar
tensors by Lemma~\ref{mx:forms}.

\begin{theorem}\ResultNode{Theorem}\label{mx:ssnormal}
Normality of \(B_E\) is equivalent to normality of its generic
fibre and the following test.
\begin{enumerate}
\item For discrete \(E\), with parameter \(u\), the local
rings of \(B_E/u^2 B_E\) at the generic points of the
special fibre have principal maximal ideals.
\item For nondiscrete \(E\), the special fibre
\((B/tB)\otimes_{\kappa_D}\kappa_E\) is reduced.
\end{enumerate}
If \(\Gamma_E\ne\Gamma_D\), reducedness of \(B/tB\)
is always necessary. When \(\kappa_E/\kappa_D\) is
separable the test amounts to
\[
       \Gamma_E=\Gamma_D\quad\text{or}\quad
                         B/tB\ \text{reduced}.
\]
\end{theorem}
\begin{proof}
For discrete \(E\) the map \(B\to B_E\) is flat with
zero-dimensional fibres by algebraicity on both fibres.
Heights are preserved. By Serre's criterion
\cite[Tag \stacks{031S}]{Stacks} the local rings of \(B\)
of height at least two admit regular sequences of length
two. These remain regular at the points over them by
flatness. Thus only the height-one test remains, and
the generic points over \(u=0\) are precisely the remaining
height-one points when the generic fibre is normal.
The local domains there are regular exactly when the
maximal ideals are principal modulo \(u^2\), by Nakayama.

For all \(E\), reduced special fibre and normal generic
fibre suffice. The least-denominator proof of
Lemma~\ref{mx:sscomponents} applies for discrete \(E\).
Otherwise write an integral fraction in the generic
ring with denominator a power of \(t\), and take its
numerator and equation at a finite subextension of \(E/D\).
Reduction there embeds in the given reduced fibre.
The least-denominator argument at this discrete level
again proves membership. Conversely a nonzero square-zero
class in the special fibre has a lift \(b\) with
\(b^2\in c B_E\) for some constant of positive value, by
taking a minimum over finitely many coefficients. In a
nondiscrete group one can divide \(b\) by a constant of
positive value at most half that of \(c\). The quotient
is integral and cannot belong to \(B_E\).
The same argument starting with \(b\) in \(B\) and
\(c=t\) applies whenever the group grows, by taking a
nonintegral value in units of \(v(t)\), reducing modulo
one and taking the smaller distance to the endpoints.

Finally a separable algebraic residue extension preserves
reducedness, by taking unions of finite \'etale extensions.
If the group stays fixed, \(u=t\). At the generic points
of the original special fibre the maximal ideals of the
ambient local rings are principal. Their extensions still
generate the maximal ideals upstairs since the residual
field tensors at these primes are reduced of dimension
zero. This proves the last assertion.
\end{proof}

\begin{corollary}[A vertical centre]\ResultNode{A vertical centre}\label{mx:sspoint}
Suppose \(\kappa_D=\kappa\). At a vertical prime of \(B\)
with local ring \(S\), put \(U\) equal to the localization
of \(V[S]\) at the prime over the closed point. The following
conditions are equivalent.
\begin{enumerate}
\item A point on the normalization above the prime is
defined over the form, in the sense that its local ring
is generated by the contracted ring and \(V\), followed
by localization at its centre.
\item \(U\) is normal.
\item \(S/tS\) is reduced and \(U[1/t]\) is normal.
\end{enumerate}
If the extended generic chart is normal, normality of
\(V[B]\) can be tested by order one of \(t\) at every
vertical prime divisor of \(B\), or just by normality of
\(B[\sqrt t]\).
\end{corollary}
\begin{proof}
The contracted local ring is \(S\) by
Proposition~\ref{mx:ratios}. Hence the first condition
says that \(U\) itself is a local ring of the normalization.
The nondiscrete proof just given applies to \(U\).
Indeed the reduction at the upper prime is \(S/tS\),
and one descends numerator, denominators inverted at
that prime and equation to a finite level and its
corresponding localization. The same least-denominator
argument applies there. Globally \(B/tB\) is reduced
exactly under the stated order condition by intersection
of the height-one localizations of \(B\). The quadratic
extension has unchanged residues, double group index
and valuation ring \(V_D[\sqrt t]\) by the two distinct
value classes. Its generic chart is normal by faithful
flat descent. Apply Theorem~\ref{mx:ssnormal}.
\end{proof}

For example \(V_D[x,y]/(x^2y-t)\) is regular, since at
points of the closed fibre the equation has a nonzero
linear part in the regular ambient local ring. Above
\(x=0\) the nonzero class of \(xy\) modulo \(t\) has
square zero, since \(xy/t=1/x\) is missing. Elsewhere
the vertical points are defined over the form.

\begin{proposition}[Testing all charts at once]\ResultNode{Testing all charts at once}\label{mx:sslayer}
Still with common residue field, an intermediate \(E\)
detects normality over \(V\) on every chart if and only if
\[
\begin{cases}
 \Gamma_E\ne\Gamma_D,&\operatorname{char}D=0,\\
 D^{1/p}\subseteq E,&\operatorname{char}D=p>0 .
\end{cases}
\]
The same conditions characterize detection of normality
of \(U\) by \(V_E[S]\), with or without localization at
the upper prime. Thus the quadratic test works in fraction
characteristic zero without a hypothesis on the extended
generic fibre.
\end{proposition}
\begin{proof}
In characteristic zero generic normality persists by
perfection \cite[Tag \stacks{037Z}]{Stacks}, and the preceding
criterion and example settle both claims. In characteristic
\(p\) write \(D_i=D^{1/p^i}\). For \(T=B\) or \(S\) the ring
\(T_1=V_{D_1}[T]\) is integral and radicial over \(T\).
In the local case it is already local. Thus normality on
any of the indicated upper rings with \(D_1\subseteq E\)
descends to \(T_1\) by faithful flatness. This includes
\(U\) for the test over \(V\). Normality of \(T_1\)
implies reducedness of \(T/tT\) by the division test
above.

We claim it also implies geometric normality of \(A=T[1/t]\).
Induct on \(i\) for \(A_i=D_i\otimes_D A\). An integral
fraction \(z\) at step \(i>1\) has \(z^p\in A_{i-1}\)
by induction. Write \(z=\sum c_jz_j\) in a basis
\((c_j)\) of \(D_i/D_1\) with \(z_j\in\operatorname{Frac}A_1\),
using the field tensor identity. The \(c_j^p\) are a basis
of \(D_{i-1}/D\) and \(z_j^p\in K_D\). Comparison gives
\(z_j^p\in A\), hence \(z_j\in A_1\). This proves normality
over the perfect closure by finite expression of any
integral equation. Apply \cite[Tag \stacks{037Z}]{Stacks}
again. Consequently \(V[T]\) is normal by the
least-denominator argument, which applies also to a
localization of the original algebra. Normality descends
to every intermediate ring. This proves sufficiency in
both versions.

For necessity let \(\beta=c^{1/p}\notin E\), scaling so that
\(c\in tV_D\). Consider
\[
            B=V_D[x,h,z]/(x^p z-h^p+c).
\]
The equation is primitive linear in \(z\), with fraction
field \(D(x,h)\). At each finite level in \(E\) the
hypersurface is normal by Serre's criterion. Indeed it
is Cohen--Macaulay, the divisor \(x=0\) is prime by
irreducibility of \(h^p-c\), and one can eliminate \(z\)
off that divisor. Take unions. Over \(V\), however,
\(w=(h-\beta)/x\) has \(w^p=z\) and is missing even at
the prime over \((t,x,h,z)\). The normalization is
\(V[x,w]\), a normal polynomial ring. In its reduction
at \(x=0\) the old local ring maps into \(\kappa(w^p)\),
which does not contain \(w\).
\end{proof}

In characteristic two, taking \(c=t\) gives the first
chart of the blowup of \((x^2,h^2-t)\). The other chart
has equation \((h^2-t)b=x^2\). It too is normal, since
off \(h^2=t\) it is smooth and at the sole remaining
prime divisor \((x,h^2-t)\) the parameter is \(x\).
Both special fibres are integral by primitivity in the
ratio variable. Thus even reduced special fibre on the
entire normalized blowup cannot replace control of the
generic fibre when extending it. Taking \(p=3,\ c=t\)
also shows how the quadratic test alone can miss this
failure. In \cite[Appendix A.3(iv), \S12.4]{SS} the
vertical cosupport condition ensures the needed generic
normality.

\subsection{Normal powers at a fixed level}

\begin{theorem}\ResultNode{Theorem}\label{mx:sspowers}
For \(B\) as above with \(V[B]\) normal take an ideal
\(I\subset B\) containing a power of \(t\), and write
\(I_E=IB_E\). The following conditions are equivalent.
\begin{enumerate}
\item \(\overline{I^n}B_E=\overline{I_E^n}\)
for every \(n\ge1\).
\item The equality holds for arbitrarily large \(n\).
\item The normalized blowup commutes with extension to
\(V_E\).
\item The special fibre test of Theorem~\ref{mx:ssnormal}
holds on the normalized blowup.
\end{enumerate}
If they fail for \(E\), equality fails in every sufficiently
large degree over every intermediate field containing some
fixed finite subextension of \(E/D\). For extensions
of separable residue field with larger value group the
same test and the same degree bound work simultaneously.
They can be obtained on the original special fibre.
\end{theorem}
\begin{proof}
Use a fixed list of nonzero generators \(g\). The normalized
ratio algebras \(H_g\) satisfy
\[
 H_g=\bigcup_{n\ge0}g^{-n}\overline{I^n},\qquad
                 \overline{I^n}=\bigcap_g g^n H_g .
\]
For the first formula divide integral equations by powers
of \(g\) in one direction and clear all their coefficients
of index \(i\) by \(g^{ni}\) in the other, choosing \(n\)
large enough. For the second, every valuation overring
of \(B\) contains \(H_g\) for \(g\) of least value, so
Proposition~\ref{mx:formtest} applies. Both formulas
also hold over \(V_E\), since \(B_E\) is normal by descent.

The unions are increasing, so the second condition
identifies the extended charts with the normalized charts
upstairs. This is equivalent to the third condition by
restriction over the ordinary ratio charts. Conversely
that identification gives the first condition since the
finite intersection commutes with flat extension.
The algebras \(H_g\) are of finite type by
Proposition~\ref{mx:ratios}. Their extended generic charts
are normal since the centre is vertical, proving the
last equivalence.

If a fraction \(f/g^d\) from the upper union is missing
from \(V_E[H_g]\), capture \(f\) and its monic equation
for membership in the closed power at a finite extension
in \(E\). The fraction remains missing at every level
containing this extension by faithful flatness. Multiplying
numerator and denominator by \(g^a\) now proves failure
in degree \(d+a\) for every \(a\ge0\).

For the uniform assertion the sole obstruction is a
nonzero square-zero class in some \(H_g/tH_g\). Write
a representative \(b=f/g^d\), increasing \(d\) so that
\(f^2/t\in\overline{I^{2d}}\) by the union formula for
\(b^2/t\). For any larger group choose \(0<2v(c)\le v(t)\)
in it. Then \(f/c\in\overline{I_E^d}\) by squaring and
the valuative criterion. It is missing from
\(\overline{I^d}B_E\), since \(b/c\notin V_E[H_g]\)
by reduction. This \(d\) works for every such extension.
\end{proof}

In particular when the normalized blowup over \(V\)
and its centre are already given on one fixed form,
the normalized ratio charts are defined there by
Proposition~\ref{mx:ratios}. Their special fibres over
that form are geometrically reduced by
Theorem~\ref{mx:ssnormal} applied over \(k\). Thus all
closed powers commute with \emph{every} intermediate
extension. Conversely reduced special fibre on the
normalized blowup on a large level suffices for the
comparison with \(V\), including the local assertion
of Corollary~\ref{mx:sspoint}.

\begin{example}\ResultNode{Example}\label{mx:ssinseparable}
Let \(D=\mathbf F_p(c)((t))\) with \(c\) transcendental,
\(B=V_D[x]\) and \(I=(t^2,x^p-c)\). The two charts
\[
             x^p-c=t^2 y,\qquad (x^p-c)z=t^2
\]
have reduced special fibres and normal generic fibres,
hence are normal. Over \(E=D(c^{1/p})\), with unchanged
value group, put \(w=x-c^{1/p}\) and \(d=\lceil p/2\rceil\).
The element \(w^d/t\) is integral on the first chart
by taking its \(p\)-th power, but \(w^d\) survives
modulo \(t\). For every \(n\ge1\),
\[
             t^{2n-1}w^d\in\overline{I_E^n}
                                \setminus\overline{I^n}B_E .
\]
Its square belongs to \(I_E^{2n}\), and division by
\(t^{2n}\) excludes membership on the original chart
after extension.

Instead adjoin \(u,a\) with \(u^2=t,\ a^p=c+u\).
The group index is at least two and the residue degree
at least \(p\), so \(u\) is a parameter by the degree
bound. With \(w=x-a\) the equations become
\[
                  w^p+u=u^4 y,\qquad (w^p+u)z=u^4.
\]
The special fibres are nonreduced. At the generic
points with \(w=0\), the respective coefficients
\(1-u^3 y,\ z-u^3\) of \(u\) are units, so \(w\)
generates the maximal ideal. At \(z=0\) generically,
\(w\) is a unit and \(z\in(u^4)\). The test therefore
holds, and so do all the equalities of powers.
\end{example}

\subsection{Two contraction degrees}

Let \(X\) be a normal model with normalized blowup
\(\rho:Y\to X\) of a vertical ideal \(I\), and let \(J\)
be a vertical ideal on \(Y\). Work on a single discrete
form or over \(V\) with both models and both ideals defined
on a single form. In the second case the morphism on the
form is the normalized blowup there by
Proposition~\ref{mx:ratios}. For \(n,m\ge0\) set
\[
                 T_{n,m}=\rho_*(I^nJ^m)\subseteq\mathcal O_X .
\]
Indeed the direct image of the structure sheaf is the
structure sheaf by the valuation test. On affines the
ideal is the kernel of restriction modulo \(I^nJ^m\)
on the finite ratio cover. Thus all the contractions commute
with extension from the form. We compare the least twist
\(g(m)\) giving generation,
\[
                   T_{n,m}\mathcal O_Y=I^nJ^m ,
\]
and the least \(s(m)\) giving
\[
             T_{i+1,m}=I T_{i,m}\quad(i\ge s(m)).
\]
The comparison of generation and regularity for the
powers of an ideal on a nonsingular projective variety
in \cite[Theorem 3.2, pp.~227--229]{mxCEL} suggests looking
at the asymptotic slopes. Here generation is relative and
we can control the second degree by a finite bigraded module.

\begin{theorem}\ResultNode{Theorem}\label{mx:ssslope}
The two degrees exist, \(g(m)\le s(m)\), and
\[
     \lim_{m\to\infty} g(m)/m=\lim_{m\to\infty}s(m)/m
                        =\inf_{r>0} g(r)/r .
\]
If the infimum is attained at \(r\), both sequences
eventually increase by exactly \(g(r)\) on a step of
length \(r\). The normalized blowup of \(T_{n+1,m}\)
for \(n\ge s(m),\ m>0\) is the composite normalized
modification.
\end{theorem}
\begin{proof}
Generation in high degrees follows from relative ampleness
of \(I\mathcal O_Y\) on the discrete form, since normalization
is finite. Equivalently use the clearing of chart denominators
in Lemma~\ref{gl:calculus}. Generation persists on increasing
the twist, by multiplication. On a form affine with ring
\(A\), the graded module with pieces \(T_{n,m}(A)\) in
degree \(n\) lies in the finite normalization of the Rees
algebra of \(I\), by dropping \(J^m\) and using the
intersection formula of Theorem~\ref{mx:sspowers}.
It is finite by Noetherianity. Above the degrees of
homogeneous generators the recurrence follows by factoring
a degree-one coefficient. Take the maximum over the cover.
From recurrence until any generating degree one can
cancel the invertible powers of \(I\) on \(Y\), proving
\(g(m)\le s(m)\). In particular principalizing \(T_{n+1,m}\)
in the stated range principalizes both \(I\) and \(T_{n,m}\).
After principalizing \(I\) on a normal model, principalizing
\(T_{n,m}\) is equivalent to principalizing \(J\), proving
the assertion on the composite.

Fix \(r>0,\ c=g(r)\) and \(L=T_{c,r}\). For \(0\le j<r\)
the bigraded module
\[
 \bigoplus_{n,q\ge0} T_{n+cq,rq+j}(A)\,U^n W^q
                    \quad\text{over}\quad A[IU,LW]
\]
again lies in the normalization. At the centre of each
valuation above \(A\) use \(L\mathcal O_Y=I^cJ^r\) and
drop \(J^j\) to obtain membership of the coefficient
in \(\overline{I^nL^q}\). Multiplying its monic equation
by the appropriate power of \(U^nW^q\) gives the assertion.
The normalization is finite by Proposition~\ref{mx:ratios}
applied with two rational variables. Thus for bounds
\(d,e\) on the two degrees of generators, uniform over
charts and remainders, and \(b=rq+j\), we have
\[
 \begin{aligned}
 T_{n+cq+1,b}&=I T_{n+cq,b} &&(n\ge d,\ q\ge0),\\
 T_{n+cq+c,b+r}&=L T_{n+cq,b} &&(n\ge0,\ q\ge e).
 \end{aligned}
\]
The first gives \(s(b)\le cq+d\). Taking the upper
limit and then the infimum proves both equalities.
If \(r\) realizes the infimum, both \(g(b),s(b)\)
are at least \(cq\). By products of generating lists
\(g(b+r)\le g(b)+c\). Multiplying the recurrences
from \(s(b)\) on by \(L\) gives \(s(b+r)\le s(b)+c\)
for \(q\ge e\) by the second equality. Subtracting
\(cq\) in each class now gives eventually nonincreasing
nonnegative integers, proving stabilization.
\end{proof}

\begin{example}[The parity in a product of two ideals]\ResultNode{The parity in a product of two ideals}\label{mx:ssparity}
On the affine line over \(V_D\) take \(I=(x,t)\) and
\(Q=(x^2,t)\). The first blowup has charts \(xw=t\)
and \(V_D[x/t]\). Use \(J=(x,w)\) at the crossing and
the unit ideal on the second chart. Then \(Q\mathcal O_Y=IJ\).
All computations persist over \(V\) by the kernel formula.
Over the level \(a^2=t\) the second normalized blowup on
the node is given by adjoining \(a/x\) or \(a/w\), since
their squares are the ratios. The two rings are standard
charts, hence already normal. They stay normal over \(V\)
by Theorem~\ref{mx:ssnormal}.

A term \(x^it^j\) belongs to \(T_{n,m}\) exactly when
\[
                i+j\ge n,\qquad i+2j\ge n+m .
\]
Use the chart \(x/t\) first, then divide by \(x^n\)
at the node and measure \((x,w)\)-order. There is no
cancellation on taking initial terms for different \(i\),
since the two exponents differ by \(i-n\) and the
associated graded ring is polynomial
\cite[Tag \stacks{00NO}]{Stacks}. It follows that
\[
 T_{n,m}=
 \begin{cases}
 Q^q I^\epsilon,&n\le m,\quad m+n=2q+\epsilon,\
                        \epsilon\in\{0,1\},\\
 I^{n-m}Q^m,&n\ge m .
 \end{cases}
\]
In the first range the second inequality suffices,
giving minimal \(x\)-exponent \(\max(0,2q+\epsilon-2j)\).
From \(n=m\) on, divide a qualifying term in the next
degree by \(x\) if possible, and otherwise by \(t\).
Hence \(g(m)=s(m)=m\), since below \(m\) all terms
have order at least \(\lceil(m+n)/2\rceil>n\) on the
smooth chart. Before \(m\) an individual recurrence holds
precisely for \(m+n\) even, as the constant coefficient shows.

For \(m>0\) the normalized blowup gives the composite
precisely when both factors occur, thus for \(n>m\)
or \(n\le m\) with \(m+n\) odd and at least three.
Indeed \(J\) remains nonprincipal on the first blowup
by the two independent parameters at the node. On a
normalized \(Q\)-chart over \(V\) with \(u=x/a\) the
ideal \(I=a(u,a)\) is nonprincipal at the origin of the
special fibre, by reduction modulo small constants and
evaluation at \(u=0\). These obstructions apply on the
discrete level as well. For \(Q\) the new fraction
\(ax\) belongs to its closed extension by squaring,
although the original ideal is closed by the Gauss
test \(v(x)=v(t)/2\) and discreteness.
\end{example}

\begin{proposition}[All vertex inequalities on a segment]\ResultNode{All vertex inequalities on a segment}\label{mx:sssegment}
Extend the first model of Example~\ref{mx:ssparity} to
\(a^h=t\), \(h\ge1\), and prescribe nonnegative integral
weights \(\eta_j\) for the orders \(v_j(a)=1,\
v_j(x)=j,\ 0\le j\le h\). Suppose the successive
differences \(s_j=\eta_j-\eta_{j-1}\) decrease strictly.
On the node take \(J\) defined by all the inequalities
\(v_j\ge\eta_j\), with \(J=(a^{\eta_h})\) on the
smooth chart. For \(m\ge1\) put
\(k_j=\max(0,n+ms_j),\ k_{h+1}=0\). Then
\[
 T_{n,m}=a^{m\eta_0}\prod_{j=1}^h(x,a^j)^{k_j-k_{j+1}},
 \qquad g(m)=s(m)=m\max(0,-s_h).
\]
The full subdivision is obtained by the normalized blowup
of \(T_{n,m}\) precisely for \(n+ms_h>0\).
\end{proposition}
\begin{proof}
On Laurent exponent \(i\) the least allowed coefficient
order is \(\beta(i)=\max_j(\eta_j-ji)\). It is affine
on every closed unit interval with integral endpoints,
since its breaks are the \(s_j\). For \(i=mq+r,\ 0\le r<m\),
\[
             m\beta(i/m)=(m-r)\beta(q)+r\beta(q+1).
\]
The right side is realized by products, so the powers
use precisely the multiplied weights. At the common
open \(w=t/x\) invertible, the last inequality alone
remains, as multiplying by powers of \(w\) improves
all the earlier ones. For the contraction the least order
at exponent \(i\ge0\) becomes
\[
 \max_j(m\eta_j+j(n-i))
          =m\eta_0+\sum_{j=1}^h\max(0,k_j-i)
\]
by adding successive positive differences. In the displayed
product take \(x\) first from factors with largest index.
Exactly \(k_j\) factors have index at least \(j\), giving
these same orders.

If \(n+ms_h\ge0\), the next product gains just \(I\).
Otherwise the least order at \(i=0\) increases by less
than \(h\), and it exceeds \(m\eta_h+hn\) before the
increase. Thus the recurrence fails, as does generation
at \(x/t=0\). This proves the degree equalities.
All factors occur just under the strict inequality of the
proposition. Principalizing all of them is equivalent to
the charts
\[
 V_{D(a)}[x/a^\ell,a^{\ell+1}/x]\quad(0\le\ell<h),
 \qquad V_{D(a)}[x/a^h],
\]
by taking the last index where \(a^\ell\) divides \(x\).
If the largest occurring index is \(\ell<h\), allowing
zero for no factors, the chart obtained from the constant
term of each factor has just \(x/a^\ell\). At its special
origin \(I\) is nonprincipal as in Example~\ref{mx:ssparity}.
All arguments persist over \(V\).
\end{proof}

Thus the weights \((0,1,0)\) at height two give the
same refinement as \(J=(x,w)\) in the example, using
instead \((x,w,a)\) since \(a^2=xw\). In fact the
endpoint and midpoint inequalities pick out exactly
this maximal ideal at the node. Returning to the original
level gives the old \(T_{n,m}\), since only even orders in
\(a\) occur. Extending again misses \(ax^{m+n-1}\)
for every \(m\ge1\) and \(n\ge0\). The least coefficient
order there is one, whereas extending the contraction
requires at least two.

\begin{example}[A slope attained by no power]\ResultNode{A slope attained by no power}\label{mx:sscubic}
There is a single first blowup and a single refining
ideal given by vertex inequalities at a quadratic level
such that
\[
                 g(m)=s(m)=\lceil(4m+2)/3\rceil
                                    \quad(m\ge1).
\]
The infimum is \(4/3\). The obstruction to equality is
a degree-zero line bundle of infinite order.
\end{example}
\begin{proof}
Over an uncountable algebraically closed field \(\kappa\)
of characteristic five use the smooth cubic
\(C=(u^3+v^3+z^3=0)\) and \(L=\mathcal O_C(1)\).
It is integral since \(u^3+z^3\) has simple factors and
is no cube in \(\kappa(u,z)\). Its genus is one, and
its homogeneous coordinate ring \(S\) has
\(S_i=H^0(C,L^i)\) for \(i\ge0\), by the plane equation
sequence and \cite[Tags \stacks{0BYD}, \stacks{01XT}]{Stacks}.
We use that line bundles have Euler characteristic equal
to their degree, have vanishing \(H^1\) in positive degree
and are generated by sections in degree at least two
\cite[Tags \stacks{0AYQ}, \stacks{0E3A}, \stacks{0E3C}]{Stacks}.
Thus a degree-one bundle has one effective divisor, and
in degree zero only the trivial bundle has a nonzero
section.

Choose a line \(u=\lambda z\) cutting \(C\) in three
distinct affine points \(P_1,P_2,P_3\) with
\(L(-3P_1)\) of infinite order. Indeed \(\lambda^3\ne-1\)
gives three points, and for each \(q>0\) the solutions
of \(\mathcal O_C(3qP)=L^q\) differ in their degree-one
classes by members of a finite group by
\cite[Tag \stacks{0C1Z}]{Stacks}, including the
five-primary torsion of fixed exponent. This excludes
only countably many points. Put
\[
            (e_1,e_2,e_3)=(2,1,1),\qquad
            D'=\sum e_i P_i,\qquad \mathcal O_C(D')=L(P_1).
\]

On the affine cone use \(t=u-\lambda z\), localize
\(\kappa[t]\) at zero, and take \(I=(u,v,z)\).
Its blowup before localization is the total space
of \(L^{-1}\), with \(I\) the ideal of the zero section.
For instance with \(U=u/z,\ W=v/z,\ \rho=z\) the chart is
\[
        U^3+W^3+1=0,\qquad t=\rho(U-\lambda).
\]
The radial parameters in the three charts have the
transition ratios of the homogeneous coordinates.
The generic fibre of the cone is the cubic minus the
three points by division by \(t\), and the closed fibre
is three distinct lines. On the blowup the closed fibre
consists of the zero section and three radial lines with
ordinary crossings \(\rho w=t\), where \(w=U-\lambda\)
is an \'etale coordinate since \(3W^2\ne0\). These
domains remain normal over \(a^2=t\) and over \(V\)
by the reduced fibre test. At crossing \(j\) take
\(J=(\rho,w,a)^{e_j}\), the unit ideal elsewhere.
These are the compatible weights zero at all old
vertices and \(e_j\) at each midpoint, by
Proposition~\ref{mx:sssegment}. Its charts apply after
the \'etale change by flatness and normality.

The image of \(I^nJ^m\) in \(I^n\) restricted to the
zero section is \(L^n(-mD')\), by dividing by \(\rho^n\)
before setting \(\rho=a=0\). Relative generation thus
gives global generation of this line bundle on \(C\)
since the cone is affine. Its degree \(3n-4m\) must be
at least two. Indeed degree one cannot work and in degree
zero \(n=4q,\ m=3q\) the bundle is \(L(-3P_1)^q\).

For the reverse bound compute before localization, still
with \(a^2=t\). In \(S\oplus aS\) the contraction has
two components, indexed by \(\delta=0,1\), whose
section spaces in degree \(n+i\), \(i\ge0\), are
\[
 H^0(C,F^\delta_{n,i}),\qquad
 F^\delta_{n,i}=L^{n+i}
   \left(-\sum_j\max(me_j-\delta-i,0)P_j\right).
\]
Indeed no smaller degree than \(n\) survives division
by \(\rho^n\) at the generic point of the zero section,
using the free basis \(1,a\) over the old chart.
At a crossing,
\[
  (\rho,w,a)^\mu=(\rho,w)^\mu\oplus
                      a(\rho,w)^{\mu-1}\quad(\mu>0),
\]
so the coefficient of \(\rho^i\) after division has
precisely the stated vanishing. The calculation commutes
with localization and extension by the finite chart
kernel.

When \(3n-4m\ge2\) every displayed bundle is generated.
At \(P_j\) evaluate nonvanishing sections for each
\(0\le i\le me_j-\delta\), obtaining the monomial
generators up to units. Elsewhere on the section take
\(i=\delta=0\), and off the section use all pure
coordinate powers of degree \(n+2m\).

Finally multiplication of sections by \(H^0(L)\)
surjects onto \(H^0(LF)\) from \(H^0(F)\) in linear
span for any line bundle \(F\) of degree at least two.
For degree two use the generating pair of \(F\) and
tensor its evaluation sequence by \(L\). The kernel
\(LF^{-1}\) has positive degree. For higher degree use
two sections of \(L\) from lines meeting off \(C\),
tensoring by \(F\). Now \(FL^{-1}\) again has vanishing
\(H^1\) unless \(F=L\), when the assertion follows by
factoring plane monomials of degree two. Applying this
to every summand proves the recurrence since
\(F^\delta_{n+1,i}=L F^\delta_{n,i}\).
Theorem~\ref{mx:ssslope} now gives both equalities.
\end{proof}

\subsection{What changes for the ring of series}

The recurrence in Theorem~\ref{mx:ssslope} uses the
finite-generation direction of \cite[Proposition 5.2.5]{frHS}.
For the converse one needs the initial components finite
over the degree-zero base. For instance, with \(R=F[x]\)
over a field, the overring \(R+W F(x)[W]\) of \(R[xW]\)
satisfies multiplication by \(xW\) from degree one on,
but the first component has unbounded denominators.
Finite initial components would supply a finite generating
list by the recurrence. To extend this argument to series
it is important to normalize also the coefficient ring
and to specify the fraction field.

\begin{proposition}\ResultNode{Proposition}\label{mx:ssseriesrees}
For a Noetherian domain \(R\), an ideal \(I\), and an
indeterminate \(W\), write
\[
                  S=R[IW],\qquad T=\prod_{n\ge0} I^nW^n .
\]
Let \(\overline R,H,U\) be the normalizations of \(R,S,T\)
in their respective fraction fields. Then \(U/T\) is
module finite in the sense of ring extensions if and
only if \(H/S\) is, and in this case
\[
         U=TH=\prod_{n\ge0}\overline{I^n\overline R}\,W^n .
\]
In particular this holds for complete local \(R\).
\end{proposition}
\begin{proof}
The zero ideal is immediate. Otherwise both rings of
fractions embed in \(K((W))\), \(K=\operatorname{Frac}R\),
and \(H\subset K[W]\), \(U\subset K[[W]]\) by normality.
For \(0\ne f\in U\) a common \(0\ne b\in T\) clears
every \(f^q\) into \(T\) by module finiteness of \(T[f]\).
For the lowest terms \(\beta,\gamma\) of \(b,f\) we get
\(\beta\gamma^q\in S\) for all \(q\). Thus \(S[\gamma]\)
is a submodule of \(\beta^{-1}S\), so \(\gamma\in H\)
by Noetherianity. Subtract and repeat. Every term belongs
to \(H\), and comparison in the total leading degree of
a monic equation gives
\(H_n=\overline{I^n\overline R}\,W^n\) as in
\cite[Proposition 5.2.4]{frHS}. For the converse inclusion
use transitivity of integrality through \(\overline R S\).

Now \(T\) is Noetherian as the image of
\(R[[Y_1,\dots,Y_b]]\) under substitution of the
degree-one generators, by lifting each degree.
If \(U\) is finite, so is \(TH\), and any finite list
of homogeneous elements of \(H\) spanning \(TH\) over
\(T\) generates \(H\) over \(S\) by comparing degrees.
Conversely with homogeneous generators of \(H\) over
\(S\), sum their coefficients in expressions for the
individual terms of any series in \(\prod H_n\). The
resulting series of coefficients are in \(T\).
This proves the formula and finiteness. Complete local
Noetherian domains are excellent, so \(S\) then has
finite normalization.
\end{proof}

For the coefficient issue in the product calculation of
\cite[proof of Proposition 5.3.4]{frHS}, take
\(R=F[[x^2,x^3]]\). Even the constant \(x\) belongs
to \(U\), and one must allow constants in \(\overline R\).
For the fraction field issue take \(R=F[[x]],\ I=(x)\).
Then \(U=T\), yet for the solution \(y\in WF[[W]]\) of
\(y^2-y=W\) the series \(xy\) is integral over \(T\)
and outside its fraction field. Indeed the coefficient
in degree two is \(x\).

\begin{example}[Unbounded denominators]\ResultNode{Unbounded denominators}\label{mx:sstails}
For a discrete valuation ring \(A\) of characteristic \(p>0\)
with fraction field \(F\), parameter \(x\), let
\(z\in\widehat A\setminus F\), \(z^p\in A\). Put
\(R=A[z],\ I=xR,\ u=xW\). Both inclusions
\[
                TH\ \subsetneq\ U\ \subsetneq\ \prod H_n
\]
are strict. In fact take \(z_0=z,\ z_{n+1}=(z_n-c_n)/x\)
for any lifts \(c_n\in A\) of their successive residues.
For a subfield \(k_0\subset A\) and \(a_n\in k_0\), put
\[
       f=\sum a_n z_nu^n,\qquad P(v)=\sum a_nv^n .
\]
Then \(f\in TH\) precisely for polynomial \(P\), and
\(f\in U\) precisely for rational \(P\).
\end{example}
\begin{proof}
The normalization of \(R\) is \(B=F(z)\cap\widehat A\),
a discrete valuation ring with \(B^p\subseteq A\).
Thus \(S=R[u]\), \(T=R[[u]]\), \(H=B[u]\).
Every series in \(B[[u]]\) has \(p\)-th power in
\(A[[u]]\). Expand its coefficients on the basis
\(1,z,\ldots,z^{p-1}\) over \(F\). Membership in \(TH\)
is equivalent to clearing the coordinates into \(A[[u]]\)
by one power of \(x\). Indeed a finite list from \(B\)
has a common denominator, and conversely
\(B\cap x^{-b}R\) is a finite \(A\)-module. Membership
in \(U\) is equivalent to clearing by one nonzero series
in \(A[[u]]\), since a denominator in \(T\) can be
replaced by its \(p\)-th power.

For \(f\) only the constant coordinate and the coordinate
\(P(u/x)\) on \(z\) occur. Clearing the latter clears
the former since \(F\cap\widehat A=A\). This proves
the polynomial assertion and sufficiency of rationality.
If \(d=\sum d_j u^j\in A[[u]]\) clears \(P(u/x)\), set
\(r=\min_j(j+\operatorname{ord}_x d_j)\). For \(n>r\)
multiply the coefficient in degree \(n\) by \(x^{n-r}\)
and reduce to obtain
\[
             \sum_{j=0}^r\overline{x^{j-r}d_j}\ a_{n-j}=0 .
\]
One coefficient is nonzero. Applying a \(k_0\)-linear
functional nonzero on it yields a polynomial denominator.
Constant ones give the first strict inclusion and the
indicator of powers of two the second, by its arbitrarily
long gaps before a nonzero term.
\end{proof}

For such data even with algebraically closed residue field
take \(l=\overline{\mathbf F}_p\) and choose
\(z\in xl[[x]]\) transcendental over \(l(x)\) by
countability, following Liu \cite{mxLiu}. Use
\(F=l(x,z^p)\) and \(A=F\cap l[[x]]\). Then
\([F(z):F]=p\), and \(B=A+xB\) rules out module
finiteness by Nakayama. Thus this discrete ground
is not Nagata. Its completed generic fibre becomes
nonreduced after tensoring by \(F(z)\), violating
\cite[Tag \stacks{07GG}]{Stacks}. The same nilpotent
after scalar extension to an algebraic closure excludes
this fraction field from the form hypothesis.
Another choice, as in \cite[Tags \stacks{00PB},
\stacks{09E1}]{Stacks}, uses \(l=\mathbf F_p(c_i:i\ge0)\)
with independent \(c_i\), the ring \(A=l^p[[x]][l]\)
and \(z=\sum c_i x^i\). Indeed \(A\) is the union of
the power series rings over \(l^p(c_0,\ldots,c_n)\)
by expansion on finite field bases. Its completion is
\(l[[x]]\) and no one such field contains all \(c_i\),
by independence of their monomials of exponents below
\(p\) over \(l^p\).
\clearpage
\section{Arithmetic bounds for the ramification}\label{mx:ssarithmetic}

We return to the common height in Lemma~\ref{mx:commonheight}.
For fixed dimension one can make the height polynomial
in the largest initial multiplicity, independently of the
size of the complex. Moreover its new prime divisors can
be confined to the primes at most half the cone dimension.
The key point is to handle all descendants of a simplex
at once when they have retained its multiplicity.

Use the face and height conventions of
\S\ref{mx:ssheight}. At any common multiple \(c\) of the
primitive ray heights take compatible lattice triangulations
of the slices, induced by common weights. For the vertex
set \(T\) of a simplex write
\[
 \begin{split}
 C(T)&=\sum_{v\in T}\mathbf R_{\ge0}v,\qquad
 N_c(T)=N_c\cap\operatorname{span}_{\mathbf Q}T,\qquad
 G_c(T)=N_c(T)/\mathbf Z T,\\
 i_c(T)&=\#G_c(T),\qquad
 B(T)=\left\{\sum_{v\in T}\theta_v v:0\le\theta_v<1\right\}.
 \end{split}
\]
The lattice points in this box represent the group once
each, by fractional parts. On a face the group injects
into the group of any containing simplex, by independence
and saturation of the face lattice.

Until the last step weights can be rational. A set is
\emph{tight} if contained in the contact set of an affine
majorant. The upper boundary of the lifted convex hull,
called the roof, gives the coherent subdivision. Its
restriction to each face uses only the points on that
face. At fixed finite configurations one can always perturb
so slightly that new tight sets were tight before.
Indeed tightness of a given set is a closed polyhedral
condition on the weights by linear elimination. Generic
rational perturbations give triangulations, since tightness
of any dependent subset imposes a nonzero linear equation,
and distinct vertices in one cell have distinct classes
under the face identifications. This also gives initial
triangulations if only the ray vertices are given. Final
supporting forms can be made integral in the original
lattices by one common scaling, as in
Lemma~\ref{mx:commonheight}.

\subsection{Carrying a lattice point through a subdivision}

Select nonzero points of \(N_c\) in each original cone,
compatibly by restriction to original faces, with at most
one in the box of each simplex. Say a simplex is marked if
its box contains a selected point. A point of a box belongs
to precisely the boxes on simplices containing its positive
support. Indeed the support is the smallest simplex cone
containing that point. Thus a single point and all its
copies supply such a selection. We use the star operation
of \cite[\S8.1, pp.~41--43]{SS} with the following
transport rule.

\begin{lemma}\ResultNode{Lemma}\label{mx:ssstep}
For a selection choose a common multiple \(e\) of the
positive integers \(k=\sum\theta_v\) of its box points.
There is a coherent refinement at height \(ec\).
For every simplex \(S\) inside the cone of a maximal
parent \(T\) in the same cell,
\[
 i_{ec}(S)\ \text{divides}\
 \begin{cases}
 i_c(T)&\text{if \(T\) is unmarked},\\
 \theta_b i_c(T)&\text{for some \(\theta_b>0\) otherwise}.
 \end{cases}
\]
In the first case the quotient map by inclusion is injective.
Every other selection can be transported to the new
configuration so that children of unchanged index are
marked whenever their parent was marked by that selection.
If the selected box classes have prime order then so do
all transported box classes, including on children of
smaller index.
\end{lemma}
\begin{proof}
We give the lattice calculation first. In a marked
\(C(T)\) put \(\mu=\sum\theta_v v\) for its point and
for \(p=\sum a_v v\) put
\[
        X=\min_{\theta_v>0}a_v/\theta_v,\qquad
        Y_v=a_v-X\theta_v .
\]
On the chart attaining the minimum at \(b\), the
generators are \(\mu\) and \(T\setminus\{b\}\).
For an unmarked simplex take \(X=0\), \(Y_v=a_v\),
using the original generators. Extend \(Y\) by zeros.
These coordinates agree on faces. If a positive
coordinate of \(\mu\) is missed then \(X=0\) there
and the face is unmarked.

At height \(ec\) take the points with integral \(X,Y\).
They satisfy \(kX+\sum Y_v=e\) on the marked charts.
They include the endpoints on every ray by divisibility.
Order the old vertex classes \(1,\ldots,M\) and put
\(P_j=\sum_{v\text{ of label }\le j}Y_v\). Starting with
the old roof extended homogeneously, add successively
small positive multiples of \(X\) and
\[
       Q=-(M^2 e^2+1)X^2-\sum_{0\le i<j\le M}(P_j-P_i)^2,
\]
then perturb generically. Every resulting simplex \(S\)
lies in an old simplex cone and then in a single chart
there. Indeed interpolation on old vertices recovers
the old roof. On subtracting its linear piece a contact
on that parent must be tight for \(X\), whose linearity
domains are the stated charts, with all ray endpoints
present. Subtracting this piece as well shows that \(S\)
is tight for \(Q\) against the whole chart configuration.

Two vertices cannot differ by at least two in \(X\).
Move their \(X\)-values one step towards each other,
transferring \(k\) available residual units in the
opposite direction. The sum of the two points is
unchanged. The improvement in the first term exceeds
the entire possible loss in the second. At equal \(X\),
replace the two partial sum vectors by the floor and
ceiling of their mean. These are still nondecreasing,
with the same endpoints and forced zero increments.
For each interval the two resulting sums differ by at
most one, minimizing their squared sum. By tightness
each old pair of interval sums already differed by at
most one. The coordinate differences of the two partial
sum vectors therefore lie in an interval of length one
containing zero. At each \(X\)-level the vectors form a
chain, with successive differences zero-one vectors of
disjoint support.

Write \(L\) for the lattice generated by the chart
generators. We claim
\[
                    L\cap N_{ec}(S)=\mathbf Z S .
\]
For a combination \(\sum_{p\in S}q_p p\) on the left,
the mass \(\sum q_p\) is integral by height and all
weighted coordinate sums are integral by independence
of the chart generators. The two possible \(X\)-levels
are consecutive, so the mass on each is integral.
Within each level sum the partial sum vectors with
these coefficients by differences. After subtracting
the integral masses times the first vectors we get a
sum of successive differences multiplied by the tail
sums of the \(q_p\)'s. Every coordinate contains at
most one such tail from each level. After reversing signs
on the second level, the equations give integral
differences of two unknowns or individual integral
unknowns. In the graph of these equations, with a fixed
zero vertex for singleton equations, every component
contains zero. Otherwise assign one on a detached
component and zero elsewhere. Undoing the signs and
taking differences with zero mass on each level gives
a nontrivial linear dependence of \(S\). Integrality
along paths proves the claim.

Thus \(G_{ec}(S)\) injects into \(N_c(T)/L\).
The latter has order \(i_c(T)\) or
\(\theta_b i_c(T)\) by expansion in the replaced
column. This proves the index statements.

For transport of a second selection, include all points
\(p\in C(U)\cap N_{ec}\) such that
\[
            p-m\in\mathbf Z U
\]
for an old simplex \(U\) unmarked by the first selection
and the second selected representative \(m\in B(U)\).
One may discard points in no new box. All coefficients
of \(p\) on \(U\) are those of \(m\) plus nonnegative
integers. Replacing \(U\) by the support of \(p\) keeps
the witness and proves compatibility in both directions
on faces.

For \(p\in B(S)\) the reduced witness lies in \(T\),
so \(m\) is the unique second representative in \(B(T)\).
Moreover \(X(p)=0\), since its old support is unmarked
by the first selection. Thus it lies in the span of
the residual generators in the chosen chart. Two such
\(p\)'s differ in \(\mathbf Z T\), hence by independence
in \(L\), and therefore in \(\mathbf Z S\) by the claim.
They coincide. For the same reason if \(m\) has order
a prime \(p_0\), then \(p_0p\in L\cap N_{ec}(S)\)
and the class of the nonzero box representative \(p\)
has order \(p_0\). Finally equal indices force \(T\)
unmarked by the first selection and the injection onto
\(G_c(T)\) bijective. Lift the class of \(m\) and take
the box representative on \(S\). It has the required
witness \(U=T\).
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{mx:ssrestricted}
Let \(D\) bound the cone dimensions and put
\[
   E=\operatorname{lcm}(1,\dots,\max(1,\lfloor D/2\rfloor)).
\]
Any initial height \(a\) divisible by all primitive ray
heights admits a coherent unimodular refinement at
\(aE^j\) for some \(j\ge0\).
\end{corollary}
\begin{proof}
Before using a selection replace each box representative
on its positive support \(F\) by its complement
\(\sum_{v\in F}v-\mu\) if \(k>|F|/2\).
This preserves precisely the incident boxes and commutes
with all face maps. It makes \(k\) divide \(E\).
Cover the simplices of largest index greater than one by
a finite list of selections and use them in turn, always
transporting the unused ones. With \(e=E\) in the lemma,
a descendant of unchanged index would still be marked
at the turn of the selection covering its ancestor.
Thus the maximum drops after the list, proving the result
by iteration.
\end{proof}

The complement may be necessary \emph{after} transport.
In the orthant with sum height and lattice
\(\mathbf Z^4+\mathbf Z(3,2,1,2)/4\), use height one
and apply the unmarked chart construction with \(e=2\).
In coordinate order the child with columns
\[
       \begin{pmatrix}
       0&0&0&1\\0&1&1&0\\1&0&1&1\\1&1&0&0
       \end{pmatrix}
\]
has the old index four, by determinant two. To see it is
a child, interpolate each negative square in \(Q\)
on the unit interval of its values of the argument on
these columns. This majorizes at all integral arguments.
The contact conditions include
\(0\le P_1\le P_3-1\le P_2\le1\), already giving only
those columns. Their independence makes the contacts
persist under small perturbations. The old class has
representative \((3,6,9,6)/4\) in the new box, three
quarters of the sum of the columns. Its height ratio
is now three, and that of its complement one.

The least height can be \(\lfloor D/2\rfloor\).
For \(D=2r\), \(r\ge2\), take sum height on the
orthant with lattice
\(\mathbf Z^{2r}+\mathbf Z(\tfrac12,\ldots,\tfrac12)\).
All vertices below height \(r\) are integral in the
old coordinates, although the height kernel contains
the half-vector minus \(r\) times the first basis vector.
At height one the index is two and marking by the
half-vector gives height \(r\) in a single step.
Adding an independent ordinary ray of height one
gives the odd-dimensional example by restriction to
the old face and the same marking.

\subsection{Bounds independent of the number of cells}

We use the prime-order multiplier method of Bruns and
von Thaden \cite[Lemma 2.6, pp.~141--142]{mxBV}.
Here the excluded residues will be intervals at both
ends. The second ingredient is to group the classes so
that one round of index reduction has bounded cost.

\begin{lemma}\ResultNode{Lemma}\label{mx:ssbounds}
For \(D\ge2\) put
\[
  \delta=\frac1{4D(1+\log_2(48D))},\qquad
  \delta_*=\frac1{2D+1}.
\]
One can keep all marked simplices of a selection while
ensuring each positive coefficient lies in
\([\delta,1-\delta]\) and their sum is at most half
the support size. For classes of prime order one can
use \(\delta_*\). This latter estimate is sharp for \(D=5\)
even for an empty simplex of prime index.
\end{lemma}
\begin{proof}
Discard points in no box. For each remaining point
take fractional parts after multiplication by a random
unit modulo its order. Each original coefficient of
reduced denominator \(n>1\) becomes uniform on the unit
fractions \(j/n\) with \((j,n)=1,\ 0<j<n\), by surjectivity
of reduction on units. For prime order \(p\le2D+1\)
the stronger bound holds already. Otherwise the two
excluded ends together rule out fewer than
\(2Dp/(2D+1)<p-1\) multipliers over all coordinates.

For arbitrary order, write \(\omega(n)\) for the number of
distinct prime divisors. If \(n\le(48D)^2\), the excluded
probability for this coordinate is less than
\[
  2\delta n/\varphi(n)\le2\delta(1+\omega(n))
                          \le2\delta(1+\log_2 n)<1/D.
\]
The first inequality follows by bounding the \(i\)-th
distinct prime below by \(i+1\) and telescoping.
For larger \(n\), inclusion-exclusion gives an upper
bound
\[
      2\delta+2^{1+\omega(n)}/\varphi(n)
                       \le 2\delta+12/\sqrt n<1/D .
\]
Indeed counting multiples in either interval costs at
most one per squarefree divisor, and in
\(2^{\omega(n)}\sqrt n/\varphi(n)\) only \(2,3,5\)
can contribute factors greater than one, with product
at most \(\sqrt{30}\). The union bound suffices.
Taking the least successful positive representative,
then the complement if needed, is compatible on faces
and preserves support.

For sharpness take
\(N=\mathbf Z^5+\mathbf Z(1,9,3,4,5)/11\)
with sum height on the orthant. The sums of fractional
parts for multipliers \(1,\ldots,5\) are \(2,3,2,2,2\)
and for opposite multipliers the complements to five.
Thus the coordinate simplex contains no further lattice
point. The coordinates of any generator represent every
nonzero residue up to sign, forcing the stated bound.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{mx:sspoly}
Let \(D\ge4\), let \(I\ge1\) bound the initial indices
at height \(a\), and use \(E\) of
Corollary~\ref{mx:ssrestricted}. Put
\[
\begin{gathered}
 b=\min\{E^j:j\ge0,\ E^j\ge D\},\qquad
 J=I\prod_{s=2}^D\lceil b/s\rceil,\qquad q_s=2^{s-1},\\
 B_l=\sum_{s=l}^D\binom Ds\sum_{k=l}^s
                   \min\left\{\binom{q_s}{k}, q_s^{s-k}\right\}.
\end{gathered}
\]
One admissible height giving a refinement is
\[
          ab E^{B_4 R},\qquad
          R=\left\lceil\frac{\log J}{-\log(1-\delta_*)}
                                           \right\rceil .
\]
For \(D=4\) one can take \(b=1,\ J=I,\ B_4=1\).
With \(D\) fixed the height divided by \(a\) is bounded
by a polynomial in \(I\).
\end{theorem}
\begin{proof}
We arrange a colouring once, then group the supports of
prime-order classes afresh at the start of each round.

\paragraph{Preparation.}
Dilate by \(b\). On each old face of size \(s\) choose
the interior point whose coefficients in old vertices
are \(\lfloor b/s\rfloor\) or \(\lceil b/s\rceil\) summing
to \(b\), giving the larger entries first in a common
order. Insert by stars in descending face dimension.
Each star is realized by a small lift of the new point.
On incident simplices interpolate with the facets missing
it, and choose the lift small enough to retain all old
strict inequalities. In the other simplices the old
majorants remain strict there. This works at once on
all copies. Coning from the point of each face to its
refined facets gives chains coloured by the face sizes.
In order of entry of the vertices into a maximal chain
the new matrix is triangular with \(j\)-th diagonal
entry at most \(\lceil b/j\rceil\). The new height
lattice has relative index \(b\), so dividing the
determinant by \(b\) bounds the new index by \(J\).

\paragraph{Grouping.}
At the beginning of each round use every lattice point
of the current slice by refining at the same height \(c\).
Indeed on the full configuration take the present roof
and perturb by a small negative multiple of the sum of
squared barycentric coordinates in each simplex. The
functions agree on faces. Tangent majorants expose
each point since the old majorant is strict at outside
points, and this persists under a smaller generic
perturbation. The index does not increase, since the new
columns in parent coordinates are nonnegative of sum one,
with absolute determinant at most one by expansion.
Every nonzero box class now has support of size at least
four, since otherwise it or its complement gives a
nonvertex lattice point in a simplex.

For every inclusion-minimal simplex \(F\) of index
greater than one choose a prime-order class, consistently
over copies. This is possible by multiplication in a
finite group, and every such class has full support by
minimality. Every simplex with nonunit index contains one
of the chosen supports. Let \(P\) be the smallest
preparatory simplex carrying \(F\), with \(s=\#P\)
and \(k=\#F\). In its saturated lattice the points at
height \(c\) represent \(q_s\) classes modulo twice the
lattice, since the height occurs and the height kernel
has rank \(s-1\). Label these by \(\mathbf F_{q_s}\)
compatibly across copies of \(P\). The vertices in a
given current simplex lying in \(C(P)\) have distinct
labels, since otherwise a midpoint is a lattice point.

Use the colour set of \(P\), the number \(k\), and the
following information on the label set \(A\) of \(F\).
Retain \(A\) itself or the first \(s-k\) coefficients
after the leading term of
\(\prod_{\alpha\in A}(Z-\alpha)\), choosing the smaller
count in \(B_4\). This identifies the support in each
current simplex. Indeed the colours specify \(P\) inside
a containing preparatory simplex. Two candidate supports
there have union of size at most \(s\) by independence.
In the coefficient case \(2k>s\), since otherwise the
set itself costs no more. The polynomials therefore
have at least \(2k-s\) common roots and their difference
has degree less than \(2k-s\). They coincide. The
resulting groups give at most \(B_4\) selections, since
there is at most one chosen support per group in any
simplex and the data restrict to all faces.

\paragraph{Decrease.}
Apply Lemma~\ref{mx:ssstep} once per selection, with
\(e=E\), transporting those still unused and applying
Lemma~\ref{mx:ssbounds} immediately before each use.
Prime order persists. The marked indices decrease by
a factor at most \(1-\delta_*\). Any strict decrease
for an unmarked parent at least halves its index by
divisibility. A chain of unchanged indices greater than
one through a round is impossible by transport. Thus
a maximum \(H\) becomes at most \(\max(1,(1-\delta_*)H)\).
The stated number of rounds suffices. Apply
Proposition~\ref{mx:moreheight} for any unused factors.
This proves also the polynomial claim by the logarithmic
bound on \(R\). One could likewise use the smaller
\(\delta\) in the formula. In dimension four each
support of size at least four is already full dimensional,
so just one selection works without preparation.
\end{proof}

\subsection{Lengths of rays and the number of rounds}

For a simplicial cone with primitive ray generators let
its multiplicity be their index in the saturated span
lattice and its basic simplex the hull of these generators
with zero. A determinant calculation with inserted
\emph{columns} can overstate the multiplicity. This
affects the exact division claim of
\cite[Lemma 5.2, pp.~7--9]{mxVT}.

\begin{example}\ResultNode{Example}\label{mx:sscolumns}
Every planar cone of multiplicity two is subdivided
unimodularly by the midpoint of its generators. Indeed
primitive vectors of even determinant agree modulo two,
and the new determinants are one in absolute value.
Nevertheless the cone on \((1,0),(3,4)\) has no subdivision
into cones all of multiplicity two. Such a subdivision
would force every primitive generator to have odd first
and even second coordinate, by applying the parity
calculation along the ordered rays. Halving second
coordinates gives a unimodular subdivision on
\((1,0),(3,2)\). The lattice point \((2,1)\) is
indecomposable there, since first coordinates over
second coordinates zero and one for nonzero points
are at least one and two respectively. It must therefore
be a generator, contradicting parity.
\end{example}

The determinant of the lifted columns must be divided by
the product of their contents. We shall need only
divisibility, and will subdivide all incident cells together.
Independent choices of shorter rays do not give this
compatibility. For example one can subdivide the cone on
\(e_1,e_2,e_3\) along \(e_1+e_2\) while leaving the one on
\(e_1,e_2,-e_3\) unchanged. Both results are unimodular
and all lengths are at most two but they disagree on
the common face.

\begin{proposition}\ResultNode{Proposition}\label{mx:ssshort}
A finite compatible simplicial complex of cones of
dimension at most \(D\ge2\) and multiplicities at most
\(I\) has a compatible unimodular refinement with all
primitive rays in each old cone lying in \(D I^\lambda\)
times its basic simplex. One may take either
\[
\begin{aligned}
 \lambda&=\frac{\log(1+\alpha)}{-\log\alpha},
             \quad \alpha=\frac D{D+1},
 \qquad\text{or}\\
 \lambda&=(\log 2)\max\left\{\frac{D+1}{2},
                       \frac D{\log(D+1)},\frac2{\log 2}\right\}.
\end{aligned}
\]
One may preserve coherence when given.
\end{proposition}
\begin{proof}
At each stage pick a minimal simplex of nonunit index and
a box representative of prime order \(p\), as before,
now in the ordinary lattice. Use a multiplier keeping
each positive coefficient at most \(\alpha\). For \(p\le D+1\)
this is automatic, and otherwise the number excluded
is less than \(Dp/(D+1)<p-1\). Insert the ray by stars in
all incident cones and copies. This respects every face
and preserves coherence by a small lift as in the preceding
proof. In each affected cone a new primitive column
multiplies the determinant by at most \(\alpha\), by
expansion. Each branch therefore has at most
\(\log I/(-\log\alpha)\) changes. There are finitely
many branches by finite branching. Measure length by
coordinate sum in any old cone. The sum of lengths on a
full descendant starts at most \(D\) and increases at
each step by a factor at most \(1+\alpha\), proving the
first bound also on the induced refinements of faces.

For the second one, following the use of an additive
function in \cite[\S4]{mxVT}, set for \(H\ge2\) and
\(A\ge(H-1)/\log H\)
\[
    W(n)=\sum_{p\mid n}v_p(n)w(p),\qquad
    w(p)=
    \begin{cases}p-1,&p\le H,\\ A\log p,&p>H.\end{cases}
\]
Here \(W(n)\le A\log n\) by monotonicity of
\((x-1)/\log x\). For \(f\le H\) we have \(W(f)\le f-1\)
by factoring, and passage to any proper divisor reduces
the weight by at least one. Seek numerators \(1\le f<p\)
with \(W(f)\le w(p)-1\). All work for \(p\le H\).
Otherwise failure requires \(p-f<p/A\), by the bound
on \(W(f)\) and \(\log(p/f)\ge(p-f)/p\). Any factor
\(q\) prime with \(q\le H,\ A\log q\ge q\) saves at
least one, hence suffices.

Take \(H=D+1\) and \(A\) the displayed maximum.
For \(p>H\) all even numerators work. A bad odd one
has even difference from \(p\) less than \(2p/(D+1)\).
Thus fewer than \(p/(D+1)\) multipliers are excluded
per coordinate. For index \(n\) in any incident cell
one has \(p\mid n\), and each new index divides \(nf/p\)
for the omitted coordinate \(f/p\), including the
division by content. The weight thus decreases by at
least one. There are at most \(A\log I\) changes, and
the length sum increases by at most two as a factor
at each. This proves the second bound.
\end{proof}

For \(d=D,\ I\ge2\) this also proves the estimate
\[
    \frac d4 I^{\gamma d+2\log_2 d+\kappa},\qquad
    \gamma=\tfrac12\log_2(3/2)\cdot1.25506\log_2 e,\quad
    \kappa=\tfrac32\log_2(3/2)
\]
of \cite[Corollary 5.3]{mxVT} on the Hilbert bases
of the resulting cones. The first estimate on p.~10
there, increasing the exponent of \(d^2/64\), reverses
for \(2\le d<8\) whenever the increase is strict. One can
instead compare the exponents directly. Indeed \(\gamma>1/2\) and
\(\kappa>3/4\), using \(2^{11}<(3/2)^{19}\) and
\(\log 2<7/10\). The second exponent in the proposition
is at most \(d/2\) for \(d\ge4\), and two for \(d=3\).
For \(d=2\) the first exponent is less than \(3/2\).
In each case the saving of at least two absorbs the
factor four. The Hilbert basis of each unimodular cone
is its primitive generating list.

\begin{theorem}\ResultNode{Theorem}\label{mx:ssround}
For \(D\ge4\) take a squarefree \(Q\ge2\) and set
\[
 \begin{split}
  \eta&=\varphi(Q)/Q,\qquad H=4D(\varphi(Q)+1),\\
  A&=\max\left\{\frac{H-1}{\log H},4D\eta,
                      \max_{q\mid Q,\ q\ \mathrm{prime}}
                                        \frac q{\log q}\right\}.
 \end{split}
\]
Assume every prime divisor of \(Q\) is at most \(H\).
In Proposition~\ref{mx:ssshort} one may take
\(\lambda=A\log 2\). In Theorem~\ref{mx:sspoly}, with
the general preparation, one may take height
\(ab E^{B_2\lfloor A\log J\rfloor}\). There are choices
with \(A=o(D)\).
\end{theorem}
\begin{proof}
For \(p>H\) the bad numerators of the preceding proof
are prime to \(Q\) and in an interval of length \(p/A\).
Counting in each reduced class bounds their number
by \(\eta p/A+\varphi(Q)\). Require both \(f\) and \(p-f\)
to work in each coordinate. This excludes at most
\[
       2D(\eta p/A+\varphi(Q))\le p/2+2D\varphi(Q)<p-1
\]
multipliers. Thus the ray argument applies.

For common heights we must control \(W\) also between
rounds. At the beginning of each round insert only
those edge midpoints that are lattice points, by
successive coherent stars on all copies. This terminates
by finite branching since the affected full indices are
halved and face indices divide full indices. The maximum
weight cannot increase. Now the parity labels in each
carrier are distinct on each simplex and the grouping
proof applies, allowing support sizes from two on.
A singleton is impossible by integrality of the height
ratio. Use the minimal singular faces as before and
transport prime orders. Just before each step use the
multiplier above, then take the complement if necessary.
By Lemma~\ref{mx:ssstep} every marked index \(n\) becomes
a divisor of \(nf/p\) for one of these numerators.
Thus its weight drops by at least one. For unmarked
indices every strict drop has the same effect.
Transport rules out a whole round of unchanged index
above one. The maximum weight starts at most \(A\log J\)
and drops by at least one while positive. This proves
the height bound by Proposition~\ref{mx:moreheight}.

Finally take \(Q\) the product of primes up to \(m\).
Then \(\eta^{-1}\ge\sum_{j=1}^m1/j\) by the geometric
series product. For fixed \(m\) the first and last
entries in \(A\), divided by \(D\), tend to zero.
Minimize over \(2\le m\le D\) to conclude. The
sublinear estimate here is for the coefficient of
\(\log J\) in the number of rounds. It leaves the
grouping cost \(B_2\) and the height factor \(E\)
per step.
\end{proof}

\subsection{A single degree for the remaining places}

Return to the curve of Lemma~\ref{mx:curvelocal}. There
is a useful variant if log models have already been
obtained separately at the bad points and a splitting
field has been chosen. The preliminary extensions here
may include inseparable ones.

At each bad point \(s_i\) retain the first log models
before the monomial refinement of Theorem~\ref{mx:traitexist}.
Take a finite level \(A_i/F\) carrying them and their
charts, first modifications and component data in an
algebraic closure at the chosen place. This is possible
by Lemma~\ref{mx:forms}, since all residue fields are
already the algebraically closed ground field of the
curve and the level can include the parameter of the
large form. Write \(\mathcal H(A_i)\) for the set of
admissible heights for these retained complexes.
Fix a common finite normal extension \(D/F\) containing
the chosen fields up to embedding, for instance a
splitting field of defining equations for their generators.
For each \(F\)-embedding \(\tau\) of \(D\) into the
chosen closure at \(s_i\), its image contains \(A_i\).
Write \(e_{i\tau}\) for the index of value groups of
\(\tau D/A_i\).

\begin{corollary}\ResultNode{Corollary}\label{mx:ssdegrees}
For a nonempty list one can finish over a separable
extension of \(D\) of any degree \(c>0\) such that
\[
                 c e_{i\tau}\in\mathcal H(A_i)
                            \quad\text{for all } i,\tau .
\]
It can be totally ramified at every listed place.
Over every further finite extension one still obtains
a solution, allowing the centres to change. For any
chosen \(c_i\in\mathcal H(A_i)\) one may take
\[
                c=\operatorname{lcm}_{i,\tau}
                       \frac{c_i}{\gcd(c_i,e_{i\tau})}.
\]
At bounded cone dimension \(d\) this last degree can
be chosen polynomial in the largest starting index,
with prime factors at most \(\lfloor d/2\rfloor\),
independently of the number of places.
\end{corollary}
\begin{proof}
Under a further extension to \(L\) of index \(e\) the
monomials modulo units in \S\ref{mx:ssheight} change by
\((b,\nu)\mapsto(eb,\nu)\), and the order rows
\((1,\lambda_s)\) become \((1,e\lambda_s)\).
The dual map sends \((t,x)\) to \((et,x)\), identifying
the new lattice with \(N_e\) and the new height with
\(\ell/e\). These maps respect the strata by the common
residue algebra and respect faces since they arise
from the actual monomials. Thus the new slice of height
\(m\) and its lattice are the old ones at height \(em\).
Supporting forms restrict integrally, and in reverse one
can multiply all weights by \(e\), extending a form
\(f\) by \(v\mapsto f(ev)\). Hence
\[
             \mathcal H(L)=\{m>0: em\in\mathcal H(A_i)\}.
\]

For \(c>1\) choose \(h\in D\) of order one at all the
listed places on the normalization, by prescribing local
parameters modulo their squares on a common affine open
as in Theorem~\ref{mx:separable}. Take a root of
\(Z^c+hZ-h\). The polynomial is Eisenstein at every such
place and has nonzero derivative. The root has value
\(1/c\) in units of the old parameter by its equation.
Its first \(c\) powers have distinct value classes, forcing
the valuation of each linear combination and thus unique
total ramification. For \(c=1\) keep \(D\).
Every further place can be embedded into the chosen
closure at its ground point by conjugacy of prolongations.
The total index over \(A_i\) is a multiple of \(ce_{i\tau}\),
so height one is admissible there by
Proposition~\ref{mx:moreheight}. Apply
Theorem~\ref{mx:refine} with height one using the actual
new parameter. Compose by Theorem~\ref{mx:ssslope},
descend through the normalization by
Proposition~\ref{mx:actual} and glue as in
Lemma~\ref{mx:curvelocal}. For an empty list the identity
already works.

The least common multiple follows from the same
divisibility. The original primitive heights are one,
so apply Theorem~\ref{mx:sspoly} or
Corollary~\ref{mx:ssrestricted} to the disjoint union
at height one to obtain a common \(c_i\) of the stated
size. The least \(c\) satisfying the simultaneous test
for these fixed complexes is also computable. Up to
this bound enumerate the finite lattice point sets and
their triangulations, checking rational polyhedral
coverage, incidence and indices. The weight and support
conditions are linear, with strict gaps replaceable
by lower bounds one by common scaling. Rational feasibility
then suffices by clearing denominators.
\end{proof}
\subsection*{From the local charts to the four semistable conclusions}
\phantomsection\label{eq:traitends}

We give the specializations to \cite[\S2.2.3, Theorems D--G]{glOverview}
in order, corresponding to \cite[Theorems A, B, 2.1 and 8.1]{SS}.

\paragraph{D. One place of a finite extension.}\label{eq:traitendsD}
For a flat separated scheme of finite type over an arbitrary
discrete valuation ring with smooth generic fibre, take the
extension of Theorem~\ref{mx:trait}. The place gives a maximal
ideal of the integral closure over the original closed point.
The localization is a valuation ring with discrete value group
by finite index, as in \S\ref{mx:ssmodels}. In the Zariski
charts \eqref{mx:chart} the vanishing factors at any special
point form a nonempty part of a regular system of parameters.
The other factors and any change of uniformizer contribute a
unit. On the smooth generic fibre one factor suffices, since
setting \(x_0=\varpi\) gives affine space and its generic fibre
is open. Thus both local standardness and regular semistability
hold. Properness concerns the ordinary blowup over the
base-changed scheme. Its vertical ideal leaves the whole
generic fibre unchanged.

\paragraph{E. A common open on the cover.}\label{eq:traitendsE}
For a flat separated family of finite type over an integral
regular separated scheme of finite type of dimension at most
one over an algebraically closed field of characteristic
\(p>0\), choose any nonempty open \(U_0\) over which the
family is smooth. Lemma~\ref{mx:curvelocal} gives the finite
surjection \(q\) with regular integral source, regular
semistability and one coherent ideal. Its blowup is proper
over the pullback and an isomorphism above the nonempty open
\(q^{-1}U_0\). In dimension zero the identity and the unit
ideal suffice.

\paragraph{F. Relative rank and the ground field.}\label{eq:traitendsF}
Let \(v\) be the given real multiplicative valuation on
\(L/C\) extending the nontrivial valuation of the algebraically
closed field \(C\) with countable value set. Assume \(|p|<1\)
for a prime \(p\). Equivalently the residue characteristic
is \(p\), allowing \(\operatorname{char}C=p\). Essential finite type
here means finite generation as a field, by taking fractions
of the generating algebra. Embed \(L\) isometrically by
Proposition~\ref{eq:reserve}, using the restriction for \(C\).
All chart elements and rings in \S\ref{eq:constant} lie in
the image of \(L\) and transport back along this embedding.
Neither completeness nor countability of \(C\) is needed.
It is the values in \(L\) that form a countable set by the
finite dimensional argument of \S\ref{eq:constant}.

The dimension of
\((v(L^\times)/|C^\times|)\otimes_{\mathbf Z}\mathbf Q\)
is the largest size \(r\) of a list of values multiplicatively
independent modulo \(|C^\times|\). Indeed the classes span,
and a rational relation yields an integral one by clearing
denominators and killing torsion. The residual test
\(v(P(W))=1\) for all integral polynomials with a unit
coefficient first forces each \(W_l\) to be a unit by testing
the variables. Reduction and lifting of coefficients then
identify the test with algebraic independence of the residues.
The maximum size \(s\) is the residue transcendence degree.
By the joint Gauss test \cite[Lemma 2.5]{eqK} the two lists
together are algebraically independent over \(C\). Completing
to a transcendence basis gives \(r+s+c\) elements with
\(c\ge0\), before any choice of model or functions.

For any finite type \(O_C\)-subalgebra \(A\subset O_v\) of
fraction field \(L\) and finite \(\Psi\subset L^\times\),
Theorem~\ref{eq:valued} and Proposition~\ref{eq:d01-transfer}
give the \'etale model \(E\subset O_v\) and its localization
\(R\) at the elements of value one. There are \(r+1\) small
product coordinates, \(c\) small free coordinates and \(s\)
residue coordinates. Since \(x_0=\varpi/\prod_{i=1}^r x_i\),
the monomials use just \(x_1,\ldots,x_r\) with integral
exponents, a scalar in \(C^\times\) and a unit of \(R\).
Every member of \(\Psi\) is such a monomial, in \(R\) if
bounded and in \(\varepsilon R\) for some small ground scalar
if small, since the ideals \(\varepsilon R\) are nested.

\begin{example}[The scope of a single denominator]\ResultNode{The scope of a single denominator}\label{eq:traitendsdenom}
For each \(g\in R\) the theorem gives \(g=a/b\) in \(L\)
with \(a,b\in A\) and \(b\) monomial. The single-denominator
interpretation in \cite[\S7.1, p.~57]{glOverview} holds for
an affine model. Invert finitely many elements of value one
in \(E\) so that it contains the generators of \(A\). This
preserves \'etaleness and \(R\). Write \(E=A[z_1,\ldots,z_m]\)
and multiply the monomial denominators of the \(z_i\) to get
one monomial \(b\in A\) with \(a_i=bz_i\in A\). Then
\(E\subset A[1/b]\) is the \(b\)-chart of the blowup of
\((b,a_1,\ldots,a_m)\), and \(R\) is its stalk at the centre.

The stalk itself need not lie in any such \(A[1/b]\).
Give \(L=C(T)\) the unit Gauss valuation and take \(A=O_C[T]\).
Here \(E=A\) works for the empty list, with \(W_1=T\),
\(r=c=0\) and \(x_0=\varpi\). Every centre ring containing
\(A\) inverts \(T-a\) for all \(a\in O_C\), since these have
value one. A common nonzero \(b\in A\) would be divisible by
every \(T-a\) in \(C[T]\), which is impossible.
\end{example}

\paragraph{G. The sign and the faces of the support.}\label{eq:traitendsG}
Take the finite generator sets and saturated face maps of
\cite[\S8.4.1]{glOverview}, with a unique source for every
nonempty face. Integral forms detect all faces since one can
approximate a supporting form rationally subject to its zero
equalities and clear denominators. Height and composition
identities on generators extend to their spans. Thus
Lemma~\ref{mx:commonheight} and the discussion following it
apply even in larger ambient lattices.

At the common height \(h\) take all subsets of the maximal
vertex sets. Normalizing nonzero rational vectors to the slice
gives coverage and the intersection rule for cones. Every
simplex maps to a simplex under a face inclusion and every
simplex lying in that face comes from it, since the induced
triangulations agree. If \(h\mid\ell(x)\) for an ambient
lattice vector \(x\) and \(ax\in\mathbf Z S\) for a simplex
\(S\) and a nonzero integer \(a\), then \(x\) lies in the
span lattice and belongs to \(N_h\). The independent set
\(S\) is part of a basis there, so \(x\in\mathbf Z S\).

On each original cone the function
\(f=\min_{S\ {\rm maximal}}m_S\) agrees on the cone of
\(S\) with \(m_S\), since every other form majorizes the
weights on its vertices. Strict inequality off \(S\) at
all other vertices gives precisely the required domains of
linearity. This is the strictly concave convention, with
\(-f\) giving the convex one. Common vertex weights give
agreement on faces. The integer weight lists can be extended
by zero away from the vertices. On a zero cone use only the
empty simplex and the zero form, taking \(h=1\) if there are
no nonzero cones.

\clearpage
\routegroup{Foliations in characteristic zero}
\section{Where the lifted fields are regular}\label{gl:foliation}

Resolving the ambient space can create poles of a vector field.
For instance \(\partial_x\) on the affine plane takes \(y/x\)
to \(-(y/x)/x\) on the \(x\)-chart of the blowup of the origin.
In the other direction the divisor of a resolution can have
several branches even when the original equation is irreducible.
For a modification carrying a foliation we shall need to lift
fields and to control the linear action at their zeros.
These are distinct requirements.

Let \(k\) have characteristic zero. On an integral variety with
function field \(K\) a rational foliation is an involutive
\(K\)-subspace \(F\subseteq\operatorname{Der}_k K\). On a model
with boundary equations \(b_i\), take its regular fields preserving
each ideal \((b_i)\). On a finite extension \(L/K\) take the
\(L\)-span of the extended fields first. Implicit differentiation
of a separable equation gives the unique extensions and uniqueness
respects brackets. The regular logarithmic module is coherent.
Indeed membership in the rational subspace is given by finitely
many linear equations after clearing denominators in a presentation
of differentials. Tangency adds kernels of maps to the quotients
by \((b_i)\). All these operations localize.

Let \(T\) be any coherent involutive subsheaf of the regular
derivations. In a local ring \((R,\mathfrak m,\kappa)\) set
\[
 S=\{D\in T:D(R)\subseteq\mathfrak m\}/\mathfrak mT,\qquad
 N=\{f\in\mathfrak m:T(f)\subseteq\mathfrak m\}/\mathfrak m^2 .
\]
In testing \(D\), units matter at nonclosed points.
The Lie algebra \(S\) acts on \(N\) by
\(\alpha(D)f=Df\bmod\mathfrak m^2\). Indeed
\(E(Df)=[E,D]f+D(Ef)\in\mathfrak m\) for \(E\in T\),
and the ambiguity from \(\mathfrak mT\) vanishes modulo
\(\mathfrak m^2\). The condition of \emph{strong goodness}
\cite[Definition 2.1]{glFol} says that no nonzero element of
\(S_{\bar\kappa}\) acts nilpotently. Both dimensions in this
test can jump.

\begin{theorem}[Reduction of a rational foliation, {\cite[Theorem A]{glFol}}]\ResultNode{Reduction of a rational foliation}
\label{gl:folgoal}
Let \(X\) be smooth, integral and proper over an algebraically
closed field of characteristic zero, \(F\) of rank \(\rho\),
and \(Z\subsetneq X\) closed. Suppose the regular fields
of \(F\) form a locally free strongly good module on
\(U=X\setminus Z\). There is a proper modification \(W\to X\)
unchanged over \(U\), with dense inverse image of \(U\), and
a finite affine cover by \(\operatorname{Spec}B^G\) as follows.
\begin{enumerate}
\item \(B\) is a smooth affine domain over the ground field.
The finite abelian group \(G\) acts faithfully. The inverse
image of \(Z\) on \(\operatorname{Spec} B\) is the union of
divisors with equations \(x_j\) whose vanishing members at
each closed point extend to parameters. The group preserves
each ideal \((x_j)\) and acts freely off this union.
\item The logarithmic module of the extended foliation on
\(B\) is free of rank \(\rho\) and strongly good at every
closed point.
\item Two points on smooth covers over the same point of
\(W\) admit a common pointed affine \'etale neighbourhood of
finite type over the ground field, with equal maps to \(W\).
\end{enumerate}
\end{theorem}

Smoothness is required on the covers. On the quotient a
modification suffices. The central issue is compatibility.
Local choices of roots must be compared above all the points
where two charts meet. The logarithmic coefficient bound will
allow additional roots without losing the comparison of
tangent lattices. Strong goodness controls nilpotence, leaving
resonances unrestricted.

\subsection{Which centres lift the fields?}

\begin{proposition}[Regular functoriality and derivations]\ResultNode{Regular functoriality and derivations}\label{gl:vectors}
A normal integral variety admits a projective resolution by blowups
unchanged over its regular locus, lifting every local \(k\)-derivation
uniquely through each stage. On the regular result one can principalize
a nonzero coherent ideal without changing its unit locus. In this
second tower every local derivation preserving the ideal lifts
uniquely and is logarithmic along the final divisor. Both towers
respect automorphisms of the data and \'etale restriction, omitting
empty centres. The reduced support is the union of a list of
regular Cartier divisors with strict crossings whose entries are
preserved by the lifted automorphisms.
\end{proposition}
\begin{proof}
For the first tower use Temkin \cite[Theorem 1.2.1]{TemkinN}.
The input is excellent, generically reduced and over \(\mathbf Q\).
For the second use \cite[Theorems 1.1.6 and 1.1.11]{TemkinE}.
Explicitly blow up the ideal first and apply the boundary theorem
to its invertible transform as a single ordered entry. The later
centres lie over its support. The complete transform appends each
new exceptional divisor to the principal transforms of the list
\cite[\S2.2.6]{TemkinE}. No entry contains an ambient component,
so semi-regularity gives the indicated list. Its ordering is
preserved. An entry can have several disjoint components which
are permuted. For \'etale restriction, containment of a component
of a regular centre in an old divisor can be tested on its
nonempty open image in that component downstairs, so the principal
transforms agree.

To use regular functoriality on an affine open \(\operatorname{Spec}A\)
of either input, consider
\[
 A\longrightarrow A[[t]],\qquad
 \Phi(a)=\sum_{j\ge0}\frac{D^j a}{j!}t^j,\qquad \Phi(t)=t .
\]
The arrow denotes constant inclusion. It is regular by smoothness
of \(A\to A[t]\) and regularity of completion for the excellent
ring \(A[t]\) (\cite{Stacks}, \stacks{0AH2}). It is faithfully
flat by the retraction at zero. The operator \(\Phi\) is an
automorphism by Leibniz, with inverse obtained from \(-D\).
It preserves the extended ideal if \(D\) preserves the given
ideal, by finite generation. Both functoriality statements thus
identify the base-changed tower with a tower on which \(\Phi\)
lifts preserving each centre. No stage disappears.

Only now reduce modulo \(t^2\). On the special fibre the lift is
the identity, inductively by its construction on the Rees algebra.
Over the dual numbers each stage is the product of the original
stage with the dual numbers. The lifted map \(1+tD_j\) therefore
gives a derivation tangent to the centre \(I_j\) by comparing
coefficients. For a pivot \(a\in I_j\setminus0\) its successor
necessarily satisfies
\[
             D_{j+1}(b/a)=D_j(b)/a-(b/a)D_j(a)/a .
\]
Both quotients are regular on that chart. Agreement in the
function field proves uniqueness and gluing. The transformed
original ideal remains stable. At a branch of multiplicity \(m\),
localize at its generic point and differentiate a generator
\(u x^m\). Since \(m\) is a unit, \(D(x)\in(x)\) there and
therefore in the original local ring by primality.
\end{proof}

For a finite group acting on the data over an affine base, every orbit on this tower lies in
an invariant affine open trivializing any prescribed finite
list of invertible ideals. In a projective embedding avoid
the orbit by a hyperplane, possible over the infinite field
\(k\). Trivialize over the semilocal ring of the orbit and
shrink to a principal neighbourhood. Intersect the finitely
many translates under the given finite group. Separatedness
keeps their intersection affine.

\subsection{An incidence of fixed degree}

\begin{theorem}[Openness across ranks]\ResultNode{Openness across ranks}\label{gl:folopen}
The locus of regular points where \(T\) is free and strongly
good is open, hence stable under generalization.
\end{theorem}
\begin{proof}
On the regular free open take frames \(df_j\) of the differentials
and \(E_i\) of \(T\). Indeed the regular locus is smooth in
characteristic zero and the free locus of a coherent module is open.
At a point let \(W=\Omega_{R/k}\otimes\kappa\), \(n=\dim W\),
\(V=T/\mathfrak mT\). Identify
\(C=\mathfrak m/\mathfrak m^2\) with its image in \(W\).
The conormal map is injective by the dimension formula
(\cite{Stacks}, \stacks{00P0}, \stacks{00P1}), since the quotient
has dimension \(\operatorname{trdeg}_k\kappa\) by separability.
For evaluation \(a:W\to V^*\) put \(P=\ker a\). Then
\(S=\ker a^t\) and \(N=P\cap C\).

Use homogeneous coordinates \(z_i\) on the lines in \(V\). Form
two matrices of fixed sizes with regular entries
\[
 A(df_j)=\sum z_i d(E_i f_j),\qquad
 B(E_j)=\sum z_i [E_i,E_j].
\]
On \(a^tz=0\) the formulas on arbitrary differentials and fields
give the same fibre maps. Terms differentiating a scalar vanish
by that equation. Commuting the derivations gives
\(aA=-B^t a\). Lift the \(z_i\) to \(u_i\in R\) and set
\(D=\sum u_i E_i\). On \(df\) the difference of \(A\) from
\(d(Df)\) is \(-\sum\overline{E_i f}\,du_i\), which vanishes
in combination on \(P\). Hence \(A(P)\subseteq N\),
\(A|_N=\alpha(z)\). Similarly the terms \(E(u_i)E_i\) in
the bracket correction vanish for singular \(E\), so
\(B|_S=\operatorname{ad}_z\). These identities extend by
linearity to geometric points. Comparing on \(W/P=\operatorname{im}a\)
and \(V^*/\operatorname{im}a=S^*\) gives, for
\(\chi_M=\det(t-M)\),
\[
 \chi_A\chi_{-\operatorname{ad}_z}
           =t^{\dim P-\dim N}\chi_{\alpha(z)}\chi_{-B}.
\]
Consequently failure implies the existence of a geometric line
satisfying
\[
                 a^t z=0,\qquad \chi_A\mid t^n\chi_{-B}.
\]

For the converse suppose the point strongly good. Then \(S\)
is abelian. To see this identify its geometric fibre with its
faithful image. An eigenvector \(Y\) of \([X,-]\) with nonzero
eigenvalue translates the generalized eigenspaces of \(X\)
by that eigenvalue. Iteration leaves the finite spectrum, so
\(Y\) is nilpotent, impossible. Thus \([X,-]\) is nilpotent.
If nonzero it gives \(0\ne H=[X,Z]\) commuting with \(X\).
All traces of \(H^j=[X,ZH^{j-1}]\), \(j>0\), vanish, again
forcing nilpotence. Now \(\chi_{-\operatorname{ad}_z}=t^{\dim S}\),
so the divisibility and the displayed identity force
\(\chi_{\alpha(z)}\mid t^{n+\dim S}\), a contradiction.

The coefficients of the remainder on monic division are
homogeneous in \(z\), since \(t,z_i\) have weight one. The
incidence is closed in the projective bundle and its image
is closed by \cite[\stacks{01NH}(4)]{Stacks}. Nonempty fibres
are detected by geometric points (\stacks{00FV} on affine charts).
For \(V=0\) the incidence is empty.
\end{proof}

\begin{corollary}[One open below all the sheets]\ResultNode{One open below all the sheets}\label{gl:folspread}
Let \(A\) be a normal affine \(k\)-domain with fraction field \(K\).
At \(\mathfrak p\) prescribe nonzero \(G_i\in A_{\mathfrak p}\)
and roots \(b_i^m=G_i\). Normalize \(A\) in \(K(b_i,\mu_m)\).
Suppose at every point above \(\mathfrak p\) the local ring is
regular, the \(b_i\) extend to parameters and the logarithmic module
of \(F\) is free and strongly good. These properties hold above
a principal neighbourhood of \(\mathfrak p\), using the vanishing
entries at each point. At specializations of \(\mathfrak p\)
in that neighbourhood all entries still vanish.
\end{corollary}
\begin{proof}
The extension is finite separable, so the normalization is finite
by \cite[\stacks{032L}]{Stacks}. Clear a common denominator to make
the \(G_i\) regular. Integrality now gives the \(b_i\) upstairs.
By Theorem~\ref{gl:folopen} and the minors testing independence of
\(db_i\) for each vanishing sublist, the required locus upstairs
is open. Indeed the failure for a specified subset is closed
where those entries vanish. Delete the image under the finite map of the
closed complement and shrink to \(D(h)\) about \(\mathfrak p\).
All \(G_i\) lie in \(\mathfrak p A_h\), giving the last assertion.
For a valuation centred at \(\mathfrak p\) it now suffices to require
membership of the algebra generators and \(h^{-1}\), and to exclude
the inverses of nonzero generators of \(\mathfrak p\). These finite
tests put every new centre in \(D(h)\cap V(\mathfrak p)\).
\end{proof}
\sectionbreakifneeded
\section{Splitting both normal connections}\label{gl:splitsection}

In the reduction at a place one must separate the directions
with distinct leading eigenvalues while retaining the action
of \emph{every} field. Flatness relates the unwanted matrix
entries to the adjoint action. The issue in
\cite[\S4.2]{glFol} is the endpoint. The normalized derivation
there decreases every nonzero norm strictly, yet its operator
norm may be one. We first prove the convergence statement that
allows the separation at that endpoint.

Let \(L/k\) be finitely generated, with a nontrivial real valuation
\(v=-\log|\cdot|\) trivial on \(k\), still in characteristic zero.
Fix a valued algebraic closure \(A\) and put \(\Omega=\widehat A\),
algebraically closed by \cite[Theorem 1.1]{glCompletion}.
Choose \(x_i\in L^\times\) with values a rational basis of
\(\Gamma=\mathbf Q v(L^\times)\), and units \(t_j\) lifting a
transcendence basis of the residue field. Write \(C\subset E\)
for the algebraic closures in \(A\) of \(k(t)\) and \(k(t,x)\).
The lists are finite by algebraic independence. Indeed, terms
with distinct exponents in \(x\) have distinct values for
nonzero coefficients in \(k(t)\), all of value zero.
The valued extension \(\Omega/E\) is immediate, with value
group \(\Gamma\) and residue field \(C\). Algebraic extensions
add only torsion to the value quotient and algebraic residues,
and completion leaves initial terms unchanged. Roots of the
\(x_i\) realize all the values, and reduction embeds the
trivially valued algebraically closed field \(C\) onto the residue
field.

We use bounded \(k\)-derivations on \(\Omega\) with operator norm.
A \emph{level} of \(D\) is an \(s\in\Gamma\) with
\[
       s\le-\log\|D\|,\qquad s<-\log\|D|_E\|
       \qquad(-\log 0=+\infty).
\]
Take \(p\in E^\times\) of value \(s\). Thus
\(\delta=p^{-1}D\) has norm at most one and norm below one
on \(E\). For \(f\ne0\) match its initial term with an element
of \(E\) to see that \(|\delta f|<|f|\).

\subsection{The endpoint}

\begin{lemma}\ResultNode{Lemma}\label{gl:foltower}
There is a derivation \(V\) killing \(E\), with
\(\|\delta-V\|<1\), and a tower
\(E=M_0\subset\cdots\subset M_m\subseteq A\) ending in a
dense subfield of \(\Omega\). Each \(M_i\) is the algebraic
closure of \(M_{i-1}(y_i)\) in \(A\), with \(y_i\) at positive
distance from \(M_{i-1}\) and \(Vy_i\in M_{i-1}\).
Both \(V^n f\) and \(\delta^n f\) tend to zero for every \(f\).
\end{lemma}

\begin{proof}
Every closed intermediate field containing \(E\) is algebraically
closed. In a finite Galois extension inside \(\Omega\) the
automorphisms are isometries by completeness and
\cite[Theorem 6.4]{glAbs}. A nonzero element of trace zero
would have the same initial term as an element of \(E\).
Its conjugates then have the same initial term, as does their
average since the group order is a unit. Subtracting the average
from an arbitrary element now proves triviality.

Consequently a bounded derivation from an algebraically closed
\(E\subseteq M\subseteq A\) to \(\Omega\) extends to \(\Omega\)
with any prescribed multiplicative loss \(c>1\). If \(M\) is
not dense, take \(y\in A\) at distance \(R>0\) from \(M\)
and \(a\in M\) with \(|y-a|<c_1R\), \(c_1>1\). Prescribe
\(Uy=Ua\). Then
\[
 |U(y-b)|\le\|U|_M\|\,|a-b|
              \le c_1\|U|_M\|\,|y-b| \qquad(b\in M).
\]
The bound extends to \(M(y)\) by factorization into linear
factors, then to its algebraic closure in \(A\) by continuity
and the preceding paragraph. Each step increases transcendence
degree, so the losses can be chosen with product at most \(c\).

Subtract such an extension of \(\delta|_E\) of norm below one.
Call the resulting derivation \(V\). We shall change it further
by operators of norm below one, always preserving its restriction
to the field \(M\) already reached. On \(M\) we have
\(V(M)\subset M\) and \(V^n f\to0\), true initially for \(E\).
Everywhere \(|Vf|<|f|\) for \(f\ne0\).

Suppose \(M\) is not dense. Set \(r(f)=\operatorname{dist}(f,M)\).
The induced operator on
\[
         Q_R=\{f:r(f)\le R\}/\{f:r(f)<R\},\qquad R>0,
\]
is nilpotent. To see finite dimensionality over \(C\), take
the space \(W\) of bounded derivations killing \(M\). Its
dimension over \(\Omega\) is finite by restriction to a
transcendence basis of \(A/M\), separability and density.
In the normed dual one has
\[
           \|df\|=r(f),\qquad df(U)=Uf .
\]
Subtraction of constants gives the upper bound. For \(f\in A\)
with \(r(f)>0\), assigning \(Uf=1\) defines a derivation on
\(M(f)\) of norm at most \(1/r(f)\) by the linear factor test.
Extend with arbitrarily small loss and use density for general
\(f\). Independent classes in \(Q_R\) thus give independent
differentials over \(\Omega\). In a relation normalize the
largest coefficient to have norm one, then replace each
coefficient by its residue lift in \(C\). The resulting sum has
norm below \(R\), contradicting independence. This works even
if \(R\) is outside the norm group.

For every \(\lambda\in C^\times\), \(V-\lambda\) is an
isometry by strictness, and carries \(\widehat M\) onto itself
by the geometric series, convergent on each element by the
induction hypothesis and \(\|V\|\le1\). It preserves \(r\).
Thus \(V\) has no nonzero eigenvalue on \(Q_R\), proving
nilpotence.

Choose \(R=r(f)>0\) and lift a nonzero kernel vector to
\(y\in A\) by density. Take \(b\in M\) with \(|Vy-b|<R\).
The derivation zero on \(M\) sending \(y\) to \(b-Vy\)
has norm at most \(|b-Vy|/R\) by the same factor test.
Extend with norm below one and add to \(V\). Now \(Vy=b\).
The Taylor series \(\sum V^n(h)T^n/n!\) has coefficients
tending to zero for \(h\in M\) and \(h=y\). This property
persists under field operations. Indeed the Taylor map is
multiplicative and the positive coefficients are bounded by
\(|Vh|<|h|\) for \(h\ne0\), so inversion is possible in the
unit Tate algebra. Here \(|n!|=1\). The convergence passes
to the closure by \(\|V\|\le1\), and the algebraic closure
of \(M(y)\) in \(A\) is stable by implicit differentiation.
This gives the step. Finite transcendence degree again forces
termination.

Finally if \(P,F\) are nonexpanding additive operators on any
ultrametric normed space, \(P^n z\to0\) for each \(z\), and
\(\|F-P\|=q<1\), then \(F^n z\to0\). Telescoping gives
\(\|F^n-P^n\|\le q\). Apply this to \(F^m z\) and let first
\(n\), then \(m\), tend to infinity. The limiting norm is at
most \(q\) times itself. Apply this observation to \(V,\delta\).
\end{proof}

\subsection{Separation for one field}

Call a matrix integral if its maximum entry norm is at most
one, and small if this norm is below one. Connections act on
rows by \(w\mapsto\delta w+wB\).

\begin{lemma}[A differential Sylvester equation]\ResultNode{A differential Sylvester equation}\label{gl:folsyl}
For integral matrices \(H,J\) with disjoint residue spectra,
\[
                  X\longmapsto\delta X+XJ-HX
\]
is a surjective isometry. A decomposition of the reduction
of an integral connection into two invariant blocks of disjoint
spectra lifts uniquely to a splitting of the lattice into
invariant summands.
\end{lemma}
\begin{proof}
Lift the two reductions to \(C\) and denote the resulting
ordinary Sylvester operator by \(S\). An intertwiner is zero
by coprimality of the characteristic polynomials. Thus \(S\)
and its inverse are integral. Since \(V\) in Lemma~\ref{gl:foltower}
kills \(C\), one has \((S^{-1}V)^nX=S^{-n}V^nX\to0\).
The geometric series gives a nonexpanding inverse for \(S+V\).
This operator is isometric by strictness. The desired operator
differs by one of norm below one, so a second, uniformly
convergent geometric series gives the assertion.

Lift an adapted residue basis. Its change matrix has small
derivative, so the resulting matrix has the form
\(\left(\begin{smallmatrix}H&U\\W&J\end{smallmatrix}\right)\)
with \(U,W\) small. Stability of the graph \((w,wX)\) says
\[
                  \delta X+XJ-HX=-U+XWX .
\]
Apply the inverse isometry to the right side. On the unit
ball this is a contraction of constant at most \(\|W\|\)
with small image. Its fixed point and the one obtained by
interchanging the blocks give complementary graphs since
their bases together reduce to the identity. Any lattice
splitting lifting the given one has this form, by invertibility
of each diagonal projection modulo the maximal ideal.
\end{proof}

\subsection{Control of the other fields}

Let \(\mathfrak a\) be a finite dimensional Lie algebroid
over \(\Omega/k\), with anchor \(g\mapsto D_g\) taking values
in the bounded derivations. Thus the anchor respects brackets
and \([g,fh]=f[g,h]+D_g(f)h\). A flat module is a finite
dimensional space with connections \(\nabla_g\), linear in
\(g\), with scalar derivation \(D_g\) and
\([\nabla_g,\nabla_h]=\nabla_{[g,h]}\).
Let \(b_j\) be scalar cocycles, that is, linear forms with
\[
       b_j([g,h])=D_g b_j(h)-D_h b_j(g).
\]
Set \(I=\ker(D_\bullet)\cap\bigcap\ker b_j\).

\begin{lemma}[The adjoint action]\ResultNode{The adjoint action}\label{gl:foladj}
Suppose some flat module admits no nonzero element of \(I\)
acting nilpotently. At any level \(s=v(p)\) of \(D_g\)
there is a basis \(h_j\) of \(\mathfrak a\) in which
\(p^{-1}[g,h_j]=\sum_i c_{ji}h_i\) with all \(|c_{ji}|<1\).
\end{lemma}

\begin{proof}
Having a small connection matrix for \(\delta=p^{-1}D_g\)
passes to stable subspaces. Normalize a basis of the subspace
on a full minor of largest norm. The rows are integral by the
minor ratios, with small derivatives, and their identity columns
read off the new coefficients. The property also passes to
extensions. Multiply the lifts of a quotient basis by one
sufficiently small scalar. This shrinks the cross terms and
adds only a small logarithmic derivative to the diagonal.

First consider all bounded derivations \(T\), with their
operator norm. Put \(a=p^{-1}\), \(\ell(T)=T(a)/a\). The
connection on this space and its approximation are
\[
 \begin{aligned}
 F(T)&=a[D_g,T]=[\delta,T]+\ell(T)\delta,\\
 P(T)&=K(T)+\ell(T)V,\qquad K(T)=[V,T].
 \end{aligned}
\]
The term involving \(\ell\) is essential when \(T\) moves the
scale. Both operators are nonexpanding and
\(\|F-P\|\le \|\delta-V\|<1\). Since \(Va=0\),
\(\ell(KT)=V\ell(T)\) and \(\ell(V)=0\). Consequently
\[
 \begin{aligned}
 P^n(T)&=K^n(T)+nV^{n-1}(\ell(T))V,\\
 K^n(T)f&=\sum_{j=0}^n(-1)^j\binom nj V^{n-j} T(V^jf).
 \end{aligned}
\]
The large \(j\) terms are uniformly small and each fixed
\(j\) term tends to zero by Lemma~\ref{gl:foltower}. Evaluation
on a transcendence basis of \(L/k\) is injective, so this
implies convergence in norm by finite dimensionality over the
complete field. The perturbation argument of that lemma gives
\(F^n(T)\to0\).

The valuation-ring span of the forward orbits of a basis,
including the basis, is therefore a lattice. Indeed all tails
lie in the original unit lattice, and a finite generating
list contains a basis spanning the same module by the maximal
minor argument. The lattice is \(F\)-stable by the connection
rule. The reduction is linear and nilpotent by convergence on
the generators. Lift a basis making it strictly upper triangular
in column convention. Multiply the \(j\)-th lift by \(u^j\),
where \(u\in E\) has norm below one sufficiently close to one,
possible by divisibility. Entries above the diagonal become
small, those below stay small, and the diagonal acquires only
\(j\delta(u)/u\). This proves the bound on the anchor image
by restriction.

On the kernel of the anchor modulo \(I\), the forms \(b_j\)
embed the connection into copies of \(\delta\). On \(I\) the
given representation \(\rho\) is faithful with no nonzero
nilpotent. Its image commutes by the trace argument in the
proof of Theorem~\ref{gl:folopen}. The simultaneous generalized
weights \(\chi\) therefore separate \(I\), since a commuting
sum of nilpotents is nilpotent. Take the trace in each weight
block of \([\nabla_g,\rho(h)]=\rho([g,h])\). The matrix
commutator has zero trace there since \(\rho(h)\) is block
diagonal. Dividing by the block dimension gives
\(\chi([g,h])=D_g\chi(h)\). This embeds the scaled connection
on \(I\) into copies of \(\delta\) as well. Apply the two
extension steps.
\end{proof}

\subsection{A splitting independent of direction}

A module of dimension \(q>0\) \emph{detects} a level \(s\) of
\(D_g\ne0\) if there is a cyclic basis
\(e,\nabla_g e,\ldots,\nabla_g^{q-1}e\) with
\[
 \nabla_g^q e=-\sum_{j<q}a_j\nabla_g^j e,\qquad
             \min_{j<q}\frac{v(a_j)}{q-j}=s .
\]
For \(D_g=0\) use the minimum value of the eigenvalues instead.

\begin{theorem}\ResultNode{Theorem}\label{gl:folsplit}
Under the hypothesis of Lemma~\ref{gl:foladj}, every flat
module splits into flat summands such that on each summand,
in a suitable basis, subtracting its normalized trace gives a
module detecting no level of any nonzero direction.
\end{theorem}
\begin{proof}
For a positive dimensional piece in any basis write \(B(g)\)
for its connection matrix. Taking traces in the flatness
equation makes \(\beta(g)=\operatorname{tr}(B(g))/q\) a
scalar cocycle, so \(\nabla'=\nabla-\beta\) is flat.
If this twist detects \(s=v(p)\), use the rows
\(p^{-j}(\nabla'_g)^j e\), \(0\le j<q\). For
\(p^{-1}\nabla'_g\) the reduction is a companion matrix.
Indeed the diagonal corrections \(-j\delta(p)/p\) are small
and the coefficients \(-a_j p^{j-q}\) are integral with at
least one unit. Thus there is a nonzero residue eigenvalue.
In the zero anchor case a Jordan basis for the scaled action
gives this conclusion directly. Under a change of rows \(P\)
the scaled trace changes by \(\delta(\det P)/\det P\).
Its reduction is therefore still zero. In residue characteristic
zero this forces at least two different eigenvalues.

Partition the spectrum in two and apply Lemma~\ref{gl:folsyl}
to obtain blocks \(H,J\) of the scaled action. With the basis
of Lemma~\ref{gl:foladj} let \(X_j\) denote the upper right
block for \(\nabla'_{h_j}\). Flatness, divided by \(p\), gives
\[
             \delta X_j+X_j J-HX_j=\sum_i c_{ji}X_i ,
\]
since differentiating the block diagonal matrix in another
direction gives zero in this block. Choose a block of maximal
norm. The isometry on the left and strict bound on the right
force that norm to vanish. Interchange the blocks for the
opposite entries. Both summands are stable for every field,
also before the scalar twist. Repeat with each summand's own
trace. Dimension decreases strictly.
\end{proof}

\begin{corollary}[The two normal spaces]\ResultNode{The two normal spaces}\label{gl:folnormal}
Let \(B\) be a regular local ring essentially of finite type
over \(k\), with maximal ideal \(\mathfrak m\), residue field
\(L\), and boundary parameters \(b_h\). Suppose the free
logarithmic module \(T\) is strongly good, preserves
\(\mathfrak m\), and acts on \(L\) by derivations extending
boundedly to \(\Omega\). Put \(\mathfrak a=(T/\mathfrak mT)
\otimes_L\Omega\). The conclusion of Theorem~\ref{gl:folsplit}
holds simultaneously on
\[
 N_1=\bigl(\operatorname{Der}^{\rm bd}_k(\Omega)\bigr)^\perp
       \subseteq\operatorname{Der}_k(A,\Omega)^*,
 \qquad
 N_2=\frac{\mathfrak m}{\mathfrak m^2+(b_h)_h}\otimes_L\Omega .
\]
Here bounded fields are identified with their restrictions.
\end{corollary}
\begin{proof}
Extend the residue bracket by the connection rule and use the
bounded extensions as anchor. They are unique by separability
and density, so brackets agree. The Jacobi identity follows
on the residue basis and then by the anchor identity. The
residues of \(X(b_h)/b_h\) give the scalar cocycles by the
quotient rule. On \(N_2\) both ideals in the denominator
are stable and the commutator gives flatness.

For a residue field \(D\) from \(T\), its extension carries
\(A\) into \(A\) by separability. On the dual defining \(N_1\)
use
\[
 (\mathcal L_D\omega)(Z)=D(\omega(Z))-\omega(DZ-ZD).
\]
The commutator preserves bounded fields, so the annihilator
is stable. Extend linearly in the chosen residue basis.
Multiplying \(D\) by \(f\in A\) adds the term
\(Z(f)\omega(D)=0\) to \(f\mathcal L_D\omega\).
The commutator identity for Lie derivatives therefore gives
flatness first on the residue basis and then throughout.

Finally the kernel defining \(I\) is defined over \(L\),
since the anchor can be tested on a transcendence basis.
Its action on the full cotangent space is triangular with
zero boundary block and remaining block on \(N_2\). Here
every field preserves \(\mathfrak m\), so the full cotangent
space enters the test of strong goodness. A nonzero nilpotent
combination on \(N_2\) would give one there. Existence over
\(\Omega\) implies existence over \(\overline L\) by setting
one nonzero coefficient to one and the appropriate matrix
power to zero. This contradicts the hypothesis. Use
Theorem~\ref{gl:folsplit} on each module with this same
witness \(N_2\).
\end{proof}
\subsection{What is intrinsic in the splitting?}

The splitting process makes two arbitrary choices. One can
choose the direction in which to split, then group its residue
eigenvalues in many ways. A test on single vectors removes
both ambiguities.

\begin{lemma}[Decay on a subspace]\ResultNode{Decay on a subspace}\label{gl:folslope}
Let \(T\) be a connection along \(D\), \(s=v(p)\) a level as
above. The following are equivalent.
\begin{enumerate}
\item In some basis \(p^{-1}T\) has small matrix.
\item For every vector \(w\), \((p^{-1}T)^n w\to0\).
\item No nonzero \(T\)-stable subspace detects a level \(t\le s\).
\end{enumerate}
In the last condition it suffices to test the whole space.
\end{lemma}
\begin{proof}
The first condition gives the second by the perturbation
argument of Lemma~\ref{gl:foltower} applied to entrywise
\(\delta\). If a subspace detects \(t\le s\), choose
\(p_t\in E^\times\) of value \(t\). In the scaled cyclic
or Jordan basis of Theorem~\ref{gl:folsplit} for that subspace
\(G=p_t^{-1}T\) is integral with a nonzero residue eigenvalue.
Lift an eigenvector to \(w\), put \(c=p_t/p\), and set
\(w_n=c^{-n}(p^{-1}T)^n w\). Then
\[
       w_{n+1}=G w_n+n\frac{D(c)}{p_t c}\,w_n .
\]
The correction is small, and the scalar derivation of \(G\)
vanishes on reduction. Hence \(\|w_n\|=1\) throughout.
Since \(|c|\ge1\) this excludes decay.

For the converse assume positive rank \(q\) and test only the
whole space. If \(D\ne0\), take \(u\) with \(Du\ne0\) and
apply Katz \cite[Theorem 2, p.~65]{glKatz} to \(T/(Du)\),
whose derivation takes \(u\) to one. The field has characteristic
zero and contains infinitely many constants, so one of the
\(q(q-1)+1\) prescribed shifts gives a cyclic vector. Returning
to \(T\) is triangular on iterates with nonzero diagonal.
The minimum slope of this cyclic relation exceeds \(s\),
since any finite slope at most \(s\) belongs to \(\Gamma\)
and is a level. Choose a frame scalar of value \(\gamma\)
strictly between \(s\) and the slope and divide the \(j\)-th
iterate by its \(j\)-th power. Before division by \(p\) the
forward entries have value \(\gamma\), the relation contributes
values \(v(a_j)-(q-1-j)\gamma>\gamma\), and the diagonal
corrections have value above \(s\). For \(D=0\) rescale the
Jordan chains, since every eigenvalue already has value above
\(s\).
\end{proof}

\begin{theorem}[The canonical classes]\ResultNode{The canonical classes}\label{gl:folclasses}
Identify scalar cocycles \(\lambda,\mu\) when
\(v(\lambda(g)-\mu(g))>s\) for every \(g\) and every level
\(s\) of its anchor. On modules admitting the splitting of
Theorem~\ref{gl:folsplit} the class of \(\lambda\) cuts out
precisely the vectors \(w\) satisfying
\[
         \bigl(p^{-1}(\nabla_g-\lambda(g))\bigr)^n w\to0
          \qquad(g,\ s,\ v(p)=s,\ p\in E^\times).
\]
These subspaces form a canonical direct sum with finite support.
Projection to a class is exact. Tensor products add classes,
duality negates them, and a short exact sequence of such
modules with disjoint supports at the ends splits uniquely.
\end{theorem}
\begin{proof}
On a summand of trace \(\beta\), for each fixed test choose
a basis by Lemma~\ref{gl:folslope} after subtracting \(\beta\).
The operator in the display is entrywise \(\delta\) plus
a small matrix and the scalar \(c=(\beta(g)-\lambda(g))/p\).
For \(|c|<1\) it gives decay. Otherwise it multiplies every
norm by \(|c|\), since each of the other terms strictly
decreases nonzero norms. Project onto the finitely many
summands to get the formula.

Horizontal maps preserve the test, and taking the corresponding
component of a lift proves surjectivity on components. After
subtracting the predicted scalar, tensor product matrices are
sums of small matrices and dual matrices are negative transposes.
The trace changes in the same way. This proves the two rules.
For disjoint supports each component of the middle term maps
isomorphically to, or receives an isomorphism from, the
corresponding end component. The resulting splitting is unique
since there is no horizontal map between distinct classes.
\end{proof}

\subsection{Testing the kernel of the anchor}

We may now dispense with the forms \(b_j\) and the auxiliary
representation. Put \(\mathfrak k=\ker(D_\bullet)\), and
write \(K_M,U_M\) for the kernel and image of
\[
              \mathfrak k\longrightarrow\operatorname{End} M,
              \qquad h\longmapsto\nabla_h .
\]
The first is an algebroid ideal and the second has the
commutator connection by flatness.

\begin{theorem}\ResultNode{Theorem}\label{gl:anchor}
A flat module \(M\) has the splitting of
Theorem~\ref{gl:folsplit} if and only if \(U_M\) detects no
level in any direction. Equivalently, on \(U_M\) all the
operators \(p^{-1}[\nabla_g,-]\) at the indicated levels have
powers tending pointwise to zero. In that case every module
\(N\) with \(K_M\subseteq K_N\) has the splitting too.
A single finite sum of modules tests the assertion for all
modules.
\end{theorem}
\begin{proof}
The two tests agree by Lemma~\ref{gl:folslope}. Given a
splitting, the scalar twists disappear on the endomorphisms
of the individual pieces. Thus the scaled commutator has
small matrix on their direct sum in adapted bases. The decay
restricts to \(U_M\).

Conversely work in \(\mathfrak a/K_M\). Its anchor kernel
is \(U_M\) with precisely the stipulated connection, so the
lemma gives a small matrix there. On the anchor image the
proof of Lemma~\ref{gl:foladj} used only bounded derivations.
The extension step there gives the adjoint bound on the
quotient. This was the sole input about the algebroid in the
splitting induction. Apply it to any \(N\) as stated, including
\(M\), and pull back the cocycles. For the last assertion
choose a finite sum minimizing \(\dim K_M\). Adjoining any
\(N\) replaces \(K_M\) by \(K_M\cap K_N\), hence \(K_M\subseteq K_N\).
\end{proof}

For example, take the strictly upper triangular three by three
matrices with zero anchor. On the defining module the commutators
are nilpotent by the binomial formula. Its faithfulness gives
the splitting on all modules. Yet every scalar cocycle vanishes
on \(E_{13}=[E_{12},E_{23}]\), which acts nilpotently in every
representation by the central commutator trace argument of
Theorem~\ref{gl:folopen}. Thus the auxiliary hypothesis of
Lemma~\ref{gl:foladj} is genuinely stronger.
\sectionbreakifneeded
\section{Descending the direction or the~common~lattice}\label{gl:folterminal}

Return to the two modules of Corollary~\ref{gl:folnormal}.
We shall either produce a transverse direction defined over
the residue field or make all of the normal matrices integral
in one choice of coordinates. The latter requires an actual
finitely generated lattice even when the value group is dense.

Use the normalized traces \(\beta_a\) of both splittings and
the boundary cocycles \(b_j\). Write
\[
\begin{aligned}
 \phi(g)&=-\log\|D_g\|,\qquad
 \phi_{\rm fr}(g)=-\log\|D_g|_E\|,\\
 \eta(g)&=\min\{\phi_{\rm fr}(g),\min_j v(b_j(g))\},\\
 \tau(g)&=\min\{\eta(g),\min_a v(\beta_a(g))\}.
\end{aligned}
\]
Empty minima are \(+\infty\). The frame norm is the maximum
of \(|D_g x_i/x_i|\) and \(|D_g t_j|\). Indeed this bounds
the derivative relative to the argument on \(C\) by separability,
since the coordinate derivatives in the \(t_j\) preserve
\(C\) with its trivial valuation. On sums of rational-power
monomials in the \(x_i\) use the distinct values and logarithmic
differentiation. Their fraction field over \(C\) has all initial
terms, so its closure contains \(E\) by the averaging proof of
Lemma~\ref{gl:foltower}. Evaluation gives equality. Thus \(\tau\)
is a minimum of values of finitely many linear forms.

\begin{proposition}[Two matrix tests]\ResultNode{Two matrix tests}\label{gl:folgauge}
Fix \(g\), and put \(\phi=\phi(g)\).
\begin{enumerate}
\item One has \(\phi<\tau(g)\) precisely when
\(\phi<\eta(g)\) and both modules admit bases in which
the entries of the connection along \(g\) have values above
\(\phi\). Every cyclic slope on a nonzero stable subspace
then exceeds \(\phi\).
\item For \(a\in\Gamma\), \(a\le\phi\), one has \(a\le\tau(g)\)
precisely when \(a\le\eta(g)\) and both matrices can be made
to have entries of value at least \(a\).
\end{enumerate}
In each test the new vectors can have integral coordinates
in a prescribed basis. Their determinant need only be nonzero.
\end{proposition}
\begin{proof}
In the strict case \(D_g\ne0\). Every finite cyclic slope
of a twisted piece is in \(\Gamma\), hence would be a
detected level if at most \(\phi\). In the rescaling of
Lemma~\ref{gl:folslope} choose the value strictly between
\(\phi\) and the minimum of the frame order and the finitely
many slopes. This works even when \(\phi\notin\Gamma\).
Add back the scalar traces. In the weak case a slope below
\(a\) would be detected, so use the rescaling at \(a\).
For zero anchor the twists are nilpotent and the Jordan chains
can be scaled directly.

Conversely the maximal minor construction of
Lemma~\ref{gl:foladj} restricts the bounds to each piece.
The determinant correction preserves them on changing back
to its trace basis. Indeed \(v(D_g f/f)\ge\phi\) for
\(f\ne0\), strictly if \(\phi<\phi_{\rm fr}(g)\) by matching
initial terms. This also permits common multiplication of
all basis vectors by a scalar to clear denominators. For
the last slope assertion apply Lemma~\ref{gl:folslope} at
each possible finite offending slope.
\end{proof}

\subsection{Projections with controlled norms}

Assume a finite abelian grading on the local data, with
residue field in degree zero, and homogeneous bases of the
boundary and the logarithmic module. We use the characters
over \(\Omega\) and the group of isometric \(L\)-automorphisms
of \(A\), extended continuously. The first normal space
can be given fixed coordinates for the latter action. In
coordinates on a transcendence basis of \(L/k\), the subspace
of bounded derivations is invariant, so its annihilator has
a unique reduced echelon basis fixed by the group. Give this
space degree zero. For the second space use a homogeneous
cotangent basis over \(L\). Residue derivations commute with
the group by uniqueness and continuity. Nonzero degree fields
have zero anchor and zero residual boundary coefficients,
and shift degrees by their own degree on the second module.
Characters take values in roots of unity, killed by all
derivations. Thus the connections are equivariant, and
\(\phi,\eta\) invariant. Proposition~\ref{gl:folgauge} makes
the strict test invariant and, when it never holds, makes
\(\tau\) invariant too.

\begin{lemma}\ResultNode{Lemma}\label{gl:foldesc}
If \(\phi(g)<\tau(g)\) somewhere, it holds for a vector of
degree zero with coordinates in \(L\). In any such graded
coordinate space a free full lattice over \(\Omega^\circ\)
preserved by both groups has a basis of homogeneous vectors
over \(L\) scaled individually by frame monomials.
\end{lemma}
\begin{proof}
Put \(P=\widehat L\). For a finite extension \(Q/P\) inside
\(\Omega\), all embeddings over \(P\) are isometric by
\cite[Theorem 6.4]{glAbs} and extend to the algebraic
closure of \(P\), hence restrict to the indicated group on
\(A\). For \(u\in Q^\times\) the projection
\(x\mapsto u\operatorname{Tr}(x/u)/[Q:P]\) and its complement
are contractive. Choosing \(u\) successively in the remaining
kernel gives an orthogonal basis \(u_i\), since each new
projection stays in the previous kernel there. The trace
pairing is perfect by separability. For the dual basis
\(u_i^*\), evaluate the coordinate projection at \(1/u_i^*\)
to get \(|u_i u_i^*|\le1\). Thus in
\[
        z=\sum_i z_i,\qquad z_i=u_i\operatorname{Tr}(u_i^*z)
         =\sum_\sigma u_i\sigma(u_i^*)\sigma(z)
\]
each \(z_i\) is an integral combination of conjugates.
This is the reason for choosing the trace projections before
descending either object.

Average a strict vector over the characters. Its anchor is
unchanged, and the common strict bound survives since
\(\tau\) is given by finitely many forms. The average has
degree zero by character orthogonality. Strictness is open,
since the anchor is a continuous linear map to the normed
space of bounded derivations. Approximate by a vector \(z\)
over \(A\) of degree zero and take \(Q\) containing its
coordinates. Then \(\tau(z_i)>\phi(z)\) for every \(i\).
Some \(i\) has \(\phi(z_i)\le\phi(z)\) by the sum formula.
Divide \(z_i\) by \(u_i\) and approximate over \(L\).

For a lattice, homogeneous projections preserve it by
weighted character averaging. Approximate homogeneous
generators of its reduction by vectors over \(A\) of the
same degrees retaining those reductions. The displayed
formula writes them as sums of lattice elements \(u_i w_i\)
with \(w_i\) over \(P\). Approximate each \(w_i\) over
\(L\), keeping the reduction after scaling, and replace
\(u_i\) by a frame monomial of the same value. This only
rescales the reduction by a nonzero factor. Choose a basis
among the resulting reductions and use the unit determinant
test.
\end{proof}

\begin{theorem}[A common integral frame]\ResultNode{A common integral frame}\label{gl:folbasis}
Assume \(\tau(g)\le\phi(g)\) for every \(g\). There is a
homogeneous basis \(g_1,\ldots,g_r\) with integral brackets
and
\[
             \tau\Bigl(\sum w_jg_j\Bigr)=\min_j v(w_j).
\]
Both normal modules have homogeneous bases making the actions
of all \(g_j\) integral simultaneously. All three bases can
be chosen over \(L\) up to individual frame monomials.
On a module of rank \(q>0\) at most \(q^{r+1}\) word values
generate the smallest stable lattice containing the coordinate
lattice.
\end{theorem}
\begin{proof}
If \(\tau(g)=+\infty\), then \(g\in I\) and all traces vanish.
A nonzero eigenvalue on a piece of \(N_2\) would give a
detected level at zero anchor. Thus \(g\) acts nilpotently
and vanishes. The forms defining \(\tau\) embed the algebroid
in a coordinate space. Normalizing on a largest minor shows
that \(\Lambda=\{\tau\ge0\}\) is a lattice with the displayed
formula in any lattice basis. Apply Lemma~\ref{gl:foldesc}.
For \(g,h\in\Lambda\), both anchors and their commutator are
nonexpanding. The cocycle identities give integrality of all
boundary and trace values on \([g,h]\), proving bracket closure.

Put \(T_j=\nabla_{g_j}\). Individually they have integral
matrices by Proposition~\ref{gl:folgauge}. The first monic
relation on the iterates of any nonzero vector under \(T_j\)
has degree at most \(q\) and integral coefficients. Indeed
a negative slope would be a level excluded on the cyclic
subspace by Lemma~\ref{gl:folslope} at that slope. For zero
anchor use the characteristic polynomial on the cyclic space,
since all eigenvalues are integral.

Take the integral span of all words applied to the \(q\)
original basis vectors. It is stable by Leibniz. Order a
word by interchanging adjacent operators. Every commutator
is an integral combination of single operators by flatness.
Moving its coefficients through a prefix introduces only
integral coefficients in shorter terms. In an ordered word
reduce any block \(T_j^q\) on the vector supplied by the
suffix using its monic relation. The earlier iterates span
a stable integral module, so the prefix again yields shorter
terms. Induction on length and then inversion number leaves
only
\[
          T_1^{a_1}\cdots T_r^{a_r},\qquad 0\le a_i<q .
\]
A largest determinant among the resulting generators gives
a lattice basis. This lattice is the smallest one containing
the coordinate lattice stable under \(\Lambda\), so both
symmetries preserve it. Apply Lemma~\ref{gl:foldesc} once
on each module.
\end{proof}
\sectionbreakifneeded
\section{The coefficient bound on a good chart}\label{gl:coeffsec}

We next need the implication in \cite[\S5.1]{glFol} from a
condition on first jets to a condition on all divisors over a
chart. The question is whether coefficients with poles can
cancel in a linear combination of vector fields which preserves
valuation. We will extract each singular coefficient by logarithmic
evaluation, without requiring the linear parts to be diagonal.

Throughout this section \(k\) is algebraically closed of
characteristic zero. Let \(H\) be a formal power series ring
over \(k\) in finitely many variables.

\begin{theorem}[Simultaneous transverse weights]\ResultNode{Simultaneous transverse weights}\label{gl:normalfol}
Let \(T\subseteq\operatorname{Der}_k H\) be finite free,
involutive and strongly good at the origin. In some coordinates
\(y_1,\ldots,y_a,z_1,\ldots,z_c\) it has a basis consisting of
the \(\partial_{y_b}\) and the extensions, killing \(y\), of
fields on \(R=k[[z]]\) of the form
\[
             Z_j=S_j+N_j,\qquad
 S_j=\sum_{i=1}^c w_{ji}z_i\partial_{z_i},\qquad 1\le j\le q .
\]
The weight matrix has row rank \(q\). Each \(N_j\) commutes
with every \(S_\ell\) and preserves \(\mathfrak n=(z)\).
Every product of \((c-1)d+1\) of the \(N_j\) raises order
from \(d\) to at least \(d+1\) for \(d\ge1,\ c>0\).
If \(T\) preserves each ideal of a partial parameter system,
the corresponding parameters can be retained among the \(z_i\)
up to units.
\end{theorem}

\begin{proof}
First straighten an ordinary direction as in
\cite[Lemma 3.3]{glFol}. A field nonzero at the origin has
unit derivative on a parameter \(y\) outside the prescribed
list. Normalize to \(U(y)=1\). The map
\[
                 f\longmapsto \sum_{j\ge0}
                         \frac{(-y)^j}{j!}U^j f
\]
is multiplicative by Leibniz, is the identity modulo \(y\)
and has image \(\ker U\) by cancellation of consecutive
terms. It kills \(y\), hence identifies \(H/(y)\) with
\(\ker U\). Project the remaining parameters by this map.
Each prescribed generator is multiplied by a unit congruent
to one modulo \(y\). The new parameters and \(y\) are
coordinates by the formal inverse function criterion.

The complement of \(HU\) killing \(y\) is free and stable
under \([U,-]\). Use the same series with this operator
on a basis of the complement. It gives a basis commuting
with \(U\), unchanged modulo \(y\). The coefficients in
the other coordinate directions and the coefficients of
the brackets are then in \(\ker U\). Thus the complement
comes from a free involutive module on that slice. Repeating
gives the ordinary factors and a singular module \(M\) on
\(R\). The original isotropy identifies with \(M/\mathfrak nM\)
acting on \(\mathfrak n/\mathfrak n^2\), since these are
exactly the transverse cotangent classes. By the trace
argument of Theorem~\ref{gl:folopen} this action is faithful
and abelian. In particular \([M,M]\subseteq\mathfrak nM\).

For \(X\in M\) take the semisimple part \(S_X\) on each
jet \(R/\mathfrak n^l\). Products of generalized eigenvectors
lie in the generalized weight space for the sum by Leibniz.
Thus multiplication by the weight on each such space gives
a derivation. These operators commute with truncation and
preserve all the specified ideals, since on each jet they
are polynomials in \(X\).

We claim that any \(Y\in M\) can be replaced within
\(Y+\mathfrak nM\) by a field commuting with \(S_X\).
Project \(Y\) on each jet to the generalized zero space of
\(\operatorname{ad} X\). Its semisimple part is
\(\operatorname{ad} S_X\), as one sees on matrix units
and by nilpotence of commutation with the nilpotent part.
The projection is polynomial in \(\operatorname{ad} X\)
with constant term one, so the projected derivation is
represented by an element of \(Y+\mathfrak nM\).
Projections agree under truncation on derivations preserving
the maximal ideal, because truncation there intertwines the
adjoint actions. The limit lies in the same coset by Krull
intersection on the finite quotient of the derivation module
by \(\mathfrak nM\) \cite[\stacks{00IP}]{Stacks}.
Any previous commutation shared by \(X,Y\) with a derivation
preserving the maximal ideal survives these operations.

Starting with a basis modulo \(\mathfrak nM\), lift the
\(j\)-th member to \(X_j\) commuting with all earlier
\(S_{X_i}\) by these projections, and put \(S_j=S_{X_j}\).
The \(S_j\) commute pairwise. Project all basis lifts once
more through every projection. The resulting \(Z_j\) have
unchanged linear parts, commute with all \(S_i\), and form
a basis by Nakayama. Lift a joint eigenbasis of the cotangent
space to coordinates by the compatible weight projections
on jets, starting with the prescribed generators on their
invariant lines. Their ideals and linear terms are preserved.

The linear parts of \(N_j=Z_j-S_j\) are the commuting
nilpotent parts of the initial action. Triangularize them
strictly by successive common kernel vectors. A dependence
among the weight rows would give a nonzero isotropy vector
with nilpotent action. On degree \(d\), index the triangular
basis so each application lowers the sum of monomial indices.
This sum ranges from \(d\) to \(cd\), giving the asserted
bound.
\end{proof}

\begin{remark}[The logarithmic wedge]\ResultNode{The logarithmic wedge}\label{gl:logwedge}
For the comparison with Belotto da Silva and Spicer
\cite[Lemmas 5.14--5.15]{glBS}, the absence of nonzero
nilpotents is essential to the rank bound. The identity
and a single nonzero square-zero matrix on \(k^2\) span
a two-dimensional commuting space with only one invariant
line. Even with the rank bound one needs generalized weights.
For \(x=0\) the logarithmic field
\[
         x\partial_x+(y+z)\partial_y+z\partial_z
\]
has an invertible linear part with a Jordan block which
survives coordinate changes and unit rescaling at the origin.
An ordinary field \(\partial_y\) need not vanish there at all.

The wedge conclusion follows directly for a free basis at
strongly good points. At a general point of a boundary
component \(x=0\), dependence of the logarithmic columns
along the component would give, by an invertible minor of
maximal rank, a combination with a unit coefficient in
\(xT_X(-\log(x=0))\). This field vanishes at the point.
Its linear part maps into the line of \(x\) and kills that
line. Thus a nonzero isotropy vector acts with square zero
on the transverse cotangent space, impossible. This argument
does not require saturation.
\end{remark}

\begin{proposition}[Logarithmic tests]\ResultNode{Logarithmic tests}\label{gl:folcoeff}
Fix any real valuation centred at the maximal ideal of \(H\),
on a field containing \(H\). There are transverse series
\(h_i\ne0\), independent of \(D\), for which
\[
 D=\sum_b d_b\partial_{y_b}+\sum_j c_j Z_j
 \quad\Longrightarrow\quad
 d_b=Dy_b,\qquad
 \min_j v(c_j)=\min_i v(Dh_i/h_i)
\]
for arbitrary coefficients in the valued field. Just \(q\)
of the logarithmic tests suffice.
\end{proposition}
\begin{proof}
Start at each \(z_i\) and apply an \(N_j\) which does not
increase its value as long as possible. The joint weight
is unchanged. If \(\epsilon=\min v(z_i)\) and
\((l+1)\epsilon>v(z_i)\), then
\(\sum_{d=1}^l((c-1)d+1)\) applications would force order
at least \(l+1\), impossible. At termination the logarithmic
derivatives \(Z_jh_i/h_i\) reduce to \(w_{ji}\).
An invertible minor of the weight matrix therefore gives
an invertible matrix over the valuation ring. It and its
inverse preserve the minimum valuation. The rank zero case
uses the empty minimum.
\end{proof}

\subsection{The centre of the valuation}

Let \(L\) be the function field of a variety over \(k\) of
dimension \(n\). A divisorial valuation \(v\) will be normalized
to have group \(\mathbf Z\), trivial on \(k^\times\), with
residue transcendence degree \(n-1\). Write \(t\in L\) for
a uniformizer. Its valuation ring occurs as a local ring of
a normal model over any affine neighbourhood of its centre.
Indeed adjoin \(t\), lifts of a residue transcendence basis
and any finite list of integral elements, then normalize.
Finiteness follows by Noether normalization and separability
\cite[\stacks{00OY}, \stacks{032L}]{Stacks}. The centre
has height one by the dimension formula. Its local ring is
a discrete valuation ring \cite[\stacks{00PD}]{Stacks},
hence equals the dominating valuation ring in the same field.

\begin{lemma}[Completion and specialization]\ResultNode{Completion and specialization}\label{gl:folspec}
At a regular centre \(\xi\) the valuation extends uniquely
to the fraction field of the completed local ring, centred at
its maximal ideal. On the local ring one has
\[
           \operatorname{ord}_\xi\le v
                        \le A_X(v)\operatorname{ord}_\xi ,
\]
with \(A_X(v)\) the log discrepancy on a regular neighbourhood.

If \(\xi\) is nonclosed and \(v(Df)\ge v(f)\) on \(L\)
for a rational \(k\)-derivation \(D\), fix any finite list of
\(v\)-units and integer \(N\ge1\). There is a normalized
divisorial \(v'\) centred at a closed specialization in any
specified neighbourhood, retaining all these units and satisfying
\[
            v'(t)=N,\qquad v'(Df)\ge v'(f)-1 .
\]
\end{lemma}
\begin{proof}
For completion use Jonsson and Musta\c{t}\u{a}
\cite[Proposition 5.10 and Corollary 5.11, p.~2183]{glJM}.
The regular neighbourhood is of finite type in characteristic
zero, a divisorial valuation has finite log discrepancy and
\(v(\mathfrak m_\xi)\ge1\). This proves the first assertion,
also over any characteristic-zero field.

On the normal model above adjoin the specified units and their
inverses in the construction. At the divisorial centre the
field \(D\) is regular, as is \(D(t)/t\). Shrink around that
centre to make the model smooth, the divisor smooth with
equation \(t\), and both regularity assertions valid, testing
\(D\) on the affine generators. At a closed point of this
divisor complete \(t\) to parameters \(t,x_1,\ldots,x_{n-1}\).
Its image is closed since \(k\) is algebraically closed.
Here \(n\ge2\) since the original centre is nonclosed.
Take least monomial weight on the completed power series
ring with weights \(N,1,\ldots,1\) and restrict to \(L\).
Initial polynomials multiply, \(x_1\) has value one, and
\(t/x_1^N,x_2/x_1,\ldots,x_{n-1}/x_1\) have independent
residues by distinctness of the cleared monomials. Thus
\(v'\) is divisorial. The \(t\) derivative is logarithmic,
and each other derivative loses at most one. The same holds
on fractions.
\end{proof}

\begin{theorem}[The divisorial lattice]\ResultNode{The divisorial lattice}\label{gl:foldiv}
Let \(T\) be a coherent involutive module of regular fields,
free and strongly good at a regular centre \(\xi\) of \(v\).
In any local basis write \(D=\sum c_i E_i\) in its generic
span. Then
\[
              \min_i v(c_i)\ \ge\
              \inf_{f\in L^\times}\bigl(v(Df)-v(f)\bigr).
\]
At a closed centre a fixed list of \(\operatorname{rank}T\)
local functions suffices to recover the left side, independently
of \(D\), as the minimum of ordinary and logarithmic evaluations
as in Proposition~\ref{gl:folcoeff}.
\end{theorem}
\begin{proof}
For \(D\ne0\) the infimum is finite. Clear a common power
\(t^a\) of the poles of \(D\) on generators of the divisorial
model, so \(t^aD\) preserves \(\mathcal O_v\). Testing \(t^m u\)
with \(u\) a unit gives loss at most \(a+1\).
Scale \(D\) by a power of \(t\) to reduce to the nondecreasing
case. The zero field is immediate.

At a closed centre the completion is a power series ring
over \(k\) by the parameter expansion and
\cite[\stacks{00NO}]{Stacks}. A nonzero minor on parameter
values stays nonzero there, so the basis fields remain
independent. The first jets and evaluation are unchanged,
hence so is strong goodness. The valuation inequality passes
to series by Lemma~\ref{gl:folspec}. Indeed the images under
each \(E_i\) of errors of order \(l\) have order at least
\(l-1\), and multiplication by the fixed \(c_i\) adds their
fixed values. Apply Proposition~\ref{gl:folcoeff}. Both the
ordinary evaluations and the selected logarithmic evaluations
are integral. Their matrix on the split basis is invertible
over the valuation ring, hence also on the original basis.
Approximate the fixed formal test functions by local functions,
keeping the denominators nonzero and the matrix unchanged on
reduction by the same continuity estimate. This proves the
finite test before any scaling of the input.

At a nonclosed centre spread the basis and the good conditions
by Theorem~\ref{gl:folopen}. If a coefficient is \(ut^{-b}\)
with \(b\ge1\) and \(u\) a unit of \(\mathcal O_v\), apply
Lemma~\ref{gl:folspec} in this open with \(N=2\), keeping \(u\).
Multiply the field by a uniformizer of \(v'\). It now preserves
the valuation inequality there, but the coefficient has value
\(1-2b<0\), contradicting the closed case.
\end{proof}

In particular, on a normal affine chart \(\operatorname{Spec}C\)
with boundary equation \(f\) put
\[
 \begin{aligned}
 T(C,f)&=\{D\in F_L:D(C)\subseteq C,\ Df\in fC\},\\
 \mathcal L_v&=\{D\in F_L:D\mathcal O_v\subseteq\mathcal O_v,\
                                      D(t)\in t\mathcal O_v\}.
 \end{aligned}
\]
The first module spans \(F_L\) by clearing denominators
and multiplying by \(f\). The second tests precisely
nondecrease of \(v\) by writing every element as a unit
times a power of \(t\). At a good regular free centre
all local denominators are valuation units. Hence
\[
                  \mathcal L_v\subseteq\mathcal O_v T(C,f),
\]
the comparison required in \cite[(5.1)]{glFol}.
\sectionbreakifneeded
\section{One logarithmic basis for many valuations}\label{gl:logtests}

Two extensions of the coefficient calculation serve different
purposes. Passing to new boundary roots requires the precise
lattice under ramification. To choose a commuting frame one
would like to read that lattice from the same few functions
for many valuations. The latter is possible even for families
of arbitrary rank monomial valuations. The restriction on the
family is necessary.

Let \(L/k\) be a function field in characteristic zero,
\(F_L\) a rational foliation of rank \(r\), and \(R\subset L\)
any domain with fraction field \(L\). For a valuation \(v\)
trivial on \(k\) write
\[
   \delta_v(D)=\inf_{f\ne0} v(Df/f),\qquad
   \mathcal L_v=\{D\in F_L:v(Df)\ge v(f)\text{ for all }f\}.
\]
We use the infimum only when it is attained, with \(+\infty\)
for the zero derivation.

\begin{lemma}[Ramification]\ResultNode{Ramification}\label{gl:follattice}
Let \(w\) be divisorial on a finite extension \(M/L\),
\(w|_L=e v\) with \(v\) normalized. Then \(v\) is divisorial,
\(\mathcal L_w=\mathcal O_w\mathcal L_v\) in \(F_M\), and
\(\delta_w(D)=e\,\delta_v(D)\) on \(F_L\).
\end{lemma}
\begin{proof}
Restriction preserves rational rank and residue transcendence
degree by algebraicity. For uniformizers \(t,s\) below and
above, and units \(y_i\) lifting a residue transcendence basis
below, the two lists \(dt,dy_i\) and \(ds,dy_i\) are bases of
regular differentials over the respective valuation rings.
Use the smooth divisorial models of \S\ref{gl:coeffsec} and
the conormal injection with separable residue fields.
Consequently the integral logarithmic coordinates
\(D(t)/t,D(y_i)\) test nondecrease of \(v\). The order
is the minimum value of these coordinates by scaling and
testing the entries themselves. Upstairs, for \(t=u s^e\),
\[
                   dt/t=e\,ds/s+du/u .
\]
The last term has \(ds/s\)-coefficient in \((s)\), so this
change is invertible over \(\mathcal O_w\). This proves the
order formula. The integral solutions of the linear equations
defining \(F_L\) in these coordinates extend by flatness,
since \(\mathcal O_w\) is torsion free over \(\mathcal O_v\)
\cite[\stacks{0539}]{Stacks}.
\end{proof}

\begin{proposition}[Refinement of a cover]\ResultNode{Refinement of a cover}\label{gl:folrefine}
On a normal affine variety with ring \(C\), fraction field
\(L\) and nonzero \(f\in C\), suppose \(T(C,f)\) is projective
and \(\mathcal L_v\subseteq\mathcal O_v T(C,f)\) for each
divisorial \(v\) centred on \(V(f)\). Normalize \(C\) in
\(M/L\) finite, obtaining \(C'\) \'etale off \(V(f)\).
Then both conditions persist, with
\(T(C',f)=C'\otimes_C T(C,f)\). Under a finite \'etale cover
the conditions also descend.
\end{proposition}
\begin{proof}
On the \'etale locus this equality follows by flat base change
of the kernel conditions defining the logarithmic module,
since differentials pull back. At a height-one prime over
\(f=0\) the prime below has height one. In either local
ring \(f=t^b u\) in a uniformizer and unit, \(b>0\), so the
logarithmic condition is preservation of the valuation by
\(bD(t)/t=D(f)/f-D(u)/u\). Lemma~\ref{gl:follattice} gives
the equality there. Intersect in the generic space by
\cite[\stacks{031T}]{Stacks}. For the left side apply this
on generators and on \(D(f)/f\). For the right side take a
finite free module with the indicated projective summand
and project. At a higher codimension centre the same lemma
carries the prescribed inclusion upstairs. For \'etale
descent use faithful flatness for projectivity, extend \(v\)
by localizing the normalization of its valuation ring at a
prime over its maximal ideal, and test the coefficients
of the downstairs fields in a downstairs local basis. They
are integral since they are integral upstairs.
\end{proof}

\subsection{The simultaneous choice}

Call a valuation monomial on a transcendence basis \(t\)
if every nonzero polynomial in \(t\) has the minimum value
of its terms. There is no restriction on the ordered value
group. For real valuations Temkin
\cite[Theorem 5.7.8(i)--(iii)]{eqMet} obtains an orthonormal
logarithmic differential basis from monomiality and vanishing
of relative logarithmic differentials. The following construction
works on the dual side and imposes the same tests over many
bases.

\begin{theorem}\ResultNode{Theorem}\label{gl:manytests}
Fix a finite nonempty list of transcendence bases of \(L/k\).
There exist \(h_1,\ldots,h_r\in R\setminus\{0\}\) and commuting
\(H_i\in F_L\) with \(H_i h_j=\delta_{ij}h_j\), such that
on any algebraic extension \(M/L\) and for any valuation \(w\)
monomial on at least one of these bases,
\[
      \delta_w(D)=\min_j w(Dh_j/h_j)\quad(D\in F_M),\qquad
      \mathcal L_w=\bigoplus_i\mathcal O_w H_i .
\]
The number of tests is minimal. In particular one such list
of \(r\) tests works simultaneously at any finite nonempty
set of divisorial valuations and all their prolongations.
\end{theorem}
\begin{proof}
An Euler field \(t_i\partial_{t_i}\) on \(Q=k(t)\) preserves
a monomial valuation by termwise differentiation. We first
show that any preserving field remains so under algebraic
extension. In a valued algebraic closure take the fraction
field \(P\) of the henselization of the valuation ring. By
\cite[\stacks{04GN}, \stacks{0ASF}, Lemma 15.125.6]{Stacks}
that ring is a filtered union in the sense of colimits of
\'etale algebras and is a valuation ring with the same value
group. The field extends as a ring derivation by formal
\'etaleness applied to dual numbers. Each element of
\(P^\times\) is an old element times a new unit, so its
logarithmic derivative is integral.

On a finite extension \(U/P\) the projection
\(a\mapsto b\operatorname{Tr}(a/b)/[U:P]\) does not decrease
value, by uniqueness of prolongation and residue characteristic
zero. The proof of Lemma~\ref{gl:foldesc} therefore gives an
orthogonal basis \(b_j\) for any rank. If the extended
derivation decreased a value, then
\(\min_j w(Db_j/b_j)<0\) by the basis and Leibniz. Divide by
a minimizing \(Db_j/b_j\). This produces a derivation preserving
values weakly, strictly increasing them on \(P^\times\) and
fixing \(b_j\) under differentiation. It induces a nonzero
degree-zero derivation on the associated graded domain,
zero on the graded base. But the ordinary fraction fields
of these graded domains form an algebraic extension. Keeping
the least terms of a polynomial relation gives a nontrivial
relation on each initial form. Separability in characteristic
zero gives a contradiction. Composita with \(P\) prove the
assertion.

Thus for any field \(D\) on \(M/k\) its order is the minimum
of \(w(Dt_i/t_i)\), by expanding in the extended Euler fields.
Write every listed \(t_i\) as a fraction in \(R\) and collect
all nonzero numerators and denominators as \(g_1,\ldots,g_l\).
The minimum is unchanged for this list since differences of
its logarithmic evaluations recover the original ones.
In an \(L\)-basis \(E_i\) of \(F_L\) form the rank \(r\)
matrix \(B=(E_i g_j/g_j)\). Assume \(r>0\), the empty case
being immediate. For an \(l\)-by-\(r\) variable matrix \(X\)
put
\[
                 \Phi(X)=\det(BX),\qquad
                 \Psi_t(X)=N_{L/k(t)}\Phi(X).
\]
The coefficients of \(\Phi\) are ordered maximal minors of
\(B\), including every such minor up to sign. In the norm,
take the product over the embeddings with \(X\) fixed.

After clearing denominators of \(\Psi_t\), collect by
\(t\)-monomials. Retain the nonzero coefficient polynomials
in \(X\) at the vertices of their exponent hull. Put \(b_t\)
equal to the number retained. Choose an integer matrix \(P_0\)
on which none of them vanishes, simultaneously, with entries
between zero and \(\sum_t b_t[L:k(t)]\). Indeed \(\Phi\)
has degree at most one in each variable, so this bounds the
individual degrees of their product. Apply the univariate
root bound successively. For every valuation monomial on \(t\)
the minimum coefficient value of \(\Psi_t\) survives evaluation.
Each exponent is a rational convex combination of vertices,
and clearing denominators gives the lower bound even in a
nonarchimedean ordered group.

Prolong the valuation to the algebraic closure. Minimum
coefficient values add under polynomial multiplication by
reduction after division by a least coefficient. Evaluation
cannot decrease any factor's value, so equality for the
product forces equality for \(\Phi\). Thus \(A=BP_0\) has
determinant of least possible minor value. Cramer's rule
makes \(A^{-1}B\) integral, since its numerators are integral
linear combinations of maximal minors. Hence the minimum
entry values of \(cA\) and \(cB\) agree for every row \(c\)
over \(M\). Set \(h_j=\prod_i g_i^{(P_0)_{ij}}\).
The rows of \(A^{-1}\) give the required fields. Their
brackets kill the \(h_j\) and belong to the foliation,
so vanish by invertibility. The evaluations now give exactly
the coefficients, and fewer tests have a common nonzero kernel.
For a divisorial valuation take a uniformizer and lifts of a
residue transcendence basis. These form a monomial basis by
\cite[Lemma 2.5]{eqK}.
\end{proof}

At a centre of Theorem~\ref{gl:foldiv} take \(R\) to be
the local ring. The inverse evaluation matrix in a local
basis is integral at \(v\), by applying the theorem to the
\(H_i\). The comparison of lattices there can be strict.
At \(\operatorname{ord}_x\) on \(k(x)\) the field
\(\partial_x\) generates the regular tangent sheaf, while
the preserving lattice has basis \(x\partial_x\).

\begin{corollary}[Exactly when finitely many tests suffice]\ResultNode{Exactly when finitely many tests suffice}\label{gl:alltests}
For a nonempty family of valuations on \(L/k\) the following
conditions are equivalent for the full tangent space.
\begin{enumerate}
\item A finite list of logarithmic evaluations detects
preservation at every member of the family.
\item There is a finite list of transcendence bases such that
each valuation is monomial on one of them.
\item The family is monomial on a single transcendence basis
in \(R\).
\end{enumerate}
For a finite family these say exactly that every member is
Abhyankar.
\end{corollary}
\begin{proof}
Whenever the \(H_i\) preserve the valuation and act as in
Theorem~\ref{gl:manytests}, sums of distinct Laurent monomials
in the \(h_j\) over their common constants have the minimum
term value. To isolate exponent \(\alpha\), for each other
exponent \(\beta\) choose \(i\) with \(\alpha_i\ne\beta_i\)
and apply the product of
\[
                         (H_i-\beta_i)/(\alpha_i-\beta_i).
\]
Each factor is nondecreasing on values, and the product
extracts just that term. In particular the \(h_j\) are
algebraically independent.

Given (1), the tests have full rank if any valuation is
nontrivial. Otherwise for \(D\ne0\) in their common kernel,
\(Da\ne0,\ v(u)<0\), the field \(uaD/(Da)\) passes the
tests but decreases the value of \(a\). For each nontrivial
valuation take a full minor of least value. Its logarithmic
dual fields pass every test by Cramer's rule, hence preserve
the valuation. Apply the preceding projection. Only finitely
many minors occur, and trivial valuations work on any basis.
This gives (2). Theorem~\ref{gl:manytests} and the projection
give (3), which implies (1) by the Euler calculation.

For a monomial basis a lattice basis of the integer relations
among its values gives Laurent monomials of value zero with
algebraically independent residues. Their number plus the
rational rank of the values is the full transcendence degree.
Apply the Abhyankar inequality. Conversely choose independent
values and independent residues in that total number for
each Abhyankar valuation and use Kuhlmann
\cite[(1.2), Lemma 2.5 and Corollary 2.6]{eqK}.
\end{proof}

\begin{example}\ResultNode{Example}\label{gl:nolist}
For \(R=k[x,y]_{(x,y)}\) even the strongly good line
\(R\partial_y\) admits no finite list computing the orders
for all divisorial valuations centred there. For the
numerators and denominators of any proposed list choose
\(a\in k\) such that all their lowest forms are nonzero at
\((1,a)\). Give \(x,y-ax\) weights \(1,N\), \(N>1\).
The residue of \((y-ax)/x^N\) is transcendental. The listed
polynomials keep their ordinary orders, so their logarithmic
derivatives have a uniform lower bound. But
\(\delta_v(\partial_y)=-N\), attained on \(y-ax\).
\end{example}

\subsection{Why the commutation argument needs denominators}

Singer \cite[Lemma 2.2, pp.~2--3]{glSinger}, following
Cassidy, obtains commuting independent combinations over
a field. The distinction between a field and the domains
allowed by the axioms on p.~2 is material. Localizing at
one element always suffices for a finite independent
involutive family. Choose elements of the domain giving
a nonsingular evaluation matrix over its fraction field
and invert the determinant. Such a matrix exists by
independence after clearing denominators. The dual fields
have constant evaluations and commute by involutivity.
This also explains why applications after passage to the
fraction field and the extension of already commuting
combinations in \cite[Corollary 2.4]{glSinger} are unaffected.

\begin{example}\ResultNode{Example}\label{gl:domain}
On \(A=\mathbf Q[x_{ij}:i,j\ge0]\) take
\[
 D_1 x_{ij}=x_{i+1,j}+j x_{ij},\qquad
 D_2 x_{ij}=x_{i,j+1}.
\]
They satisfy \([D_1,D_2]=D_2\) and are independent by
evaluation on \(x_{00},x_{10}\). They have no two independent
commuting combinations over \(A\).
\end{example}
\begin{proof}
If the rows of \(M\) gave such combinations, each column
\((a,b)^{\mathsf t}\) of \(N=M^{-1}\) would satisfy
\(D_1b-D_2a=b\). Indeed the form taking \(D_1,D_2\) to
\(a,b\) has constant evaluations on the new fields, so its
exterior derivative, bilinear by Leibniz, vanishes.

Suppose \(N\) nonconstant. For maximal occurring order
\(n=i+j\), write \(z_i=x_{i,n-i}\). Comparing independent
variables of order \(n+1\), with subscripts denoting partials
in \(z_i\), gives
\[
             a_0=b_n=0,\qquad a_i=b_{i-1}\quad(1\le i\le n).
\]
Thus \(a_{ij}=a_{i-1,j+1}\) for \(i>0,j<n\), and both
edges \(i=0,j=n\) give zero. All second partials of both
entries vanish. Over the lower order field \(N\) is affine
in \(z\), by characteristic zero. Its determinant is a unit
in this polynomial ring since \(M\) is polynomial. Write
\(N=(1+\sum z_i S_i)N_0\) with \(N_0\) invertible. Each
\(S_i\) has trace and determinant zero. The first row of
\(S_0\) and second of \(S_n\) vanish, and the first row
of \(S_{i+1}\) is the second of \(S_i\). The first nonzero
\(S_i\) therefore has second row \((u,0)\), \(u\ne0\),
and \(i<n\). Then \(\det S_{i+1}=-u^2\), impossible.
A constant \(N\) would have zero second row by the differential
equation, also impossible.
\end{proof}
\par\medskip
\section{Choosing roots at a centre}\label{gl:kummer}

For the local problem let \(k\) be any field of characteristic
zero, \(K/k\) a function field with rational foliation \(F\).
Fix an algebraic closure. At a normal local model \(O\)
essentially of finite type over \(k\) with fraction field \(K\)
call \(b_i^m=G_i\in O\setminus\{0\}\) \emph{good Kummer data}
if at every maximal ideal of the normalization in \(K(b,\mu_m)\)
the ring is regular, the \(b_i\) extend to parameters, and
the logarithmic module along them is free and strongly good.

For a valuation with ring \(V\subset K\) containing an affine
model \(A_0\), we seek a normal finitely generated
\(A_0\subseteq A\subseteq V\) carrying such data at the centre.
This is the local uniformization problem of
\cite[Theorem 3.1]{glFol}. Its induction moves a good centre
using a real valuation of the residue field. To make that
move one first wants the residue field on the root cover
to be the original one. Removing an unramified extension
by simply discarding some of the roots can destroy the
parameter condition.

\begin{lemma}[Unit multiples]\ResultNode{Unit multiples}\label{gl:folunit}
Replacing \(G_i\) by \(v_iG_i\), with \(v_i\in O^\times\),
one can choose new roots \(b'_i\) such that the normalization
in \(K(b')\) is local with unchanged residue field.
The assertion about locality and residue needs only the
root equations, even without regularity or a foliation.
Goodness, when present, persists, as does any expression of an element of
\(K^\times\) as a unit times a monomial in the roots, with
the same exponents. Regularity and the parameter assertion
on the old cover need only be tested at one maximal ideal.
\end{lemma}
\begin{proof}
Write \(L=K(b,\mu_m)\), \(G=\operatorname{Gal}(L/K)\),
and \(B\) for the normalization. It is finite by
\cite[\stacks{032L}]{Stacks}. At a maximal ideal take the
decomposition group \(D\) and inertia \(I\). We use
\cite[\stacks{0BRE}, Lemmas 15.112.8--11]{Stacks} for the
finite Galois normalizations of this normal domain. Primes
above the closed point are conjugate, \(D/I\) gives the full
residue Galois group by characteristic zero, and inertia
surjects in Galois towers at compatible primes. Inertia fixes
\(\mu_m\), since the roots remain distinct on reduction.
It therefore embeds into \(\mu_m^r\) by the ratios \(g(b_i)/b_i\).

Let \(\Lambda\subseteq\mathbf Z^r\) annihilate that subgroup.
An exponent \(a\in\Lambda\) gives a unit with the same
transformation law as \(b^a\). In fact set
\[
 u=b^a\operatorname{Tr}_{L/K}(c/b^a)
       =\sum_{g\in G}\frac{b^a}{g(b^a)}g(c),\qquad c\in B .
\]
This sum is integral even for signed exponents. Prescribe
the residue of \(c\) to be zero away from the chosen point.
There only \(D\) contributes, with coefficients constant on
\(gI\). The induced map on the remaining residue is \(|I|\)
times a linear combination of distinct automorphisms with
nonzero coefficients, so is nonzero by
\cite[\stacks{0CKL}]{Stacks}. Choose that residue by Chinese
remaindering. The transformation law and transitivity make
\(u\) a unit everywhere.

Choose a Smith basis \(e_j\) of \(\mathbf Z^r\) with
\(\Lambda=\bigoplus_j\mathbf Z d_j e_j\), \(d_j\mid m\).
Using the preceding units for \(d_j e_j\), choose
\[
            p_j^{d_j}=b^{d_j e_j}/u_j\in K,\qquad
                         (b')^{e_j}=p_j .
\]
The inverse unimodular substitution defines the \(b'_i\).
Since \((p_j/b^{e_j})^m=u_j^{-m/d_j}\) is invariant and
a unit, \((b'_i/b_i)^m\in O^\times\) by normality.

Put \(K'=K(b')\), \(C=K(\mu_m)\), \(L'=K'C\).
Inertia in \(LL'\) fixes every ratio \(b'_i/b_i\), since
its conjugates are units with distinct residues. Hence the
new inertia \(I'\) realizes every old tuple. Character duality
for \((\mathbf Z/m)^r\) gives
\[
    |I|\le |I'|\le [L':C]\le[K':K]
       \le\prod_j d_j=[\mathbf Z^r:\Lambda]=|I|.
\]
Consequently \(I'=\operatorname{Gal}(L'/C)\) is normal and
\(G'=\operatorname{Gal}(L'/K)=H I'\) with
\(H=\operatorname{Gal}(L'/K')\). Thus \(H\) acts transitively
on primes over the closed point. They contract to one prime
in \(K'\), whose residue embeds into the fixed field of
\((D'\cap H)I'=D'\) on the upper residue field. This fixed
field is the original residue field.

The normalization in \(LL'\) is finite \'etale over each
of the three normalizations in \(L,L',K'\). Only roots of
units are adjoined. Their algebras are finite \'etale and
normal by \cite[\stacks{033C}]{Stacks}, so one takes the
component picked out by the field. At corresponding points
the maximal ideal extends to the maximal ideal, dimensions
agree and the cotangent spaces extend by scalars. Thus
regularity and the parameter condition agree. Logarithmic
modules commute with this base change by the kernel
description in \S\ref{gl:foliation}. So do evaluation and
the isotropy action, since the residue extension is separable.
Freeness descends by faithful flatness, and strong goodness is
geometric. The ratios of corresponding roots are units on
the common cover, giving the same logarithmic conditions and
monomial tests. Test both a ratio and its inverse to descend
the unit assertion. The same argument permits deletion of
roots of units.
\end{proof}

\begin{corollary}[The grading before adjoining constants]\ResultNode{The grading before adjoining constants}\label{gl:folgrading}
For good data with normalization \(B\) in \(K(b)\) local of
unchanged residue field, the classes of \(b^a\) modulo
\(K^\times\) grade \(B\), its maximal ideal and its logarithmic
module. The residue is in degree zero. There are homogeneous
parameters completing \(b\), and a homogeneous basis of the
module.
\end{corollary}
\begin{proof}
The fields \(K(b)\) and \(K(\mu_m)\) are linearly disjoint.
Indeed their intersection is a constant extension of \(K\)
from a subfield of \(k_0(\mu_m)\), with \(k_0\) the relative
algebraic closure of \(k\) in \(K\). Here \(k_0\subset O\)
by normality, and \(K\) is disjoint from the Galois extension
\(k_0(\mu_m)/k_0\). The intermediate normalization is therefore
finite \'etale by extension of constants, with one closed point
and unchanged residue by lying over. Its rank is one.

After adjoining the roots of unity, distinct monomial classes
thus have distinct characters, since an invariant quotient
belongs to the intersection. They are independent and span
by reducing exponents modulo \(m\). Character projections
preserve the normalization and the radical of its closed
fibre. Contracting gives the grading downstairs. The residue
is unchanged, hence in degree zero. Projecting derivations
to each degree shift preserves logarithmic tangency and
membership in \(F_{K(b)}\), since rational fields from \(K\)
have degree zero by the power equations. Choose homogeneous
bases modulo the maximal ideal and lift.
\end{proof}
\sectionbreakifneeded
\section{A place on the residue field}\label{gl:folplace}

Keep \(K/k,F\) as in \S\ref{gl:kummer}. Let \(A\) be a
normal affine model, \(\mathfrak q\) a prime, and suppose
\(O=A_{\mathfrak q}\) has good Kummer data chosen as in
Lemma~\ref{gl:folunit}. Denote by \(B\) its local normalization
in \(K(b)\) and by \(L\) the common residue field. Fix a
nontrivial real valuation \(v\) of \(L/k\) nonnegative on
\(A/\mathfrak q\). The resulting place of \(A\) takes values
in \(\Omega\), the completed valued algebraic closure of \(L\).
The task is to move the good chart to the centre of this place.
We shall retain arbitrary finite lists
\[
   P\subset A\setminus\mathfrak q,\quad
   Q\subset\mathfrak q,\quad
   \Delta\subset\Gamma_{>0},\qquad \Gamma=\mathbf Qv(L^\times).
\]
The first list will become monomials times units, the second
will be divisible by the product of the new value parameters,
and every member of the third will be strictly positive in
every value coordinate. These are the three prescriptions of
\cite[\S3.1]{glFol}.

\subsection{Algebraic centres and separated conjugates}

Take the frame \(x,t\) of \S\ref{gl:splitsection} in \(L\),
with \(v(x_i)>0\). Choose multiplicative representatives
\(x^\gamma\) for \(\gamma\in\Gamma\) by compatible factorial
roots. Inside \(L^a\) set \(P_0=E\), and choose successively
\(z_i\in L\) outside the metric closure of \(P_{i-1}\),
putting \(P_i=P_{i-1}(z_i)^a\) there. This stops after \(h\)
steps by transcendence degree. By Lemma~\ref{gl:foltower}
the last field is dense in \(\Omega\). Complete the list to
a transcendence basis \(y=(x,t,z,d)\) of \(L/k\).
For \(1\le i\le h\) the number
\[
             \delta_i=\sup_{a\in P_{i-1}}v(z_i-a)
\]
is finite and unattained, since the initial term of any
difference can be matched in \(E\).

\begin{lemma}\ResultNode{Lemma}\label{gl:folcentres}
Given finitely many nonzero elements of \(L^a\) and positive
values in \(\Gamma\), there is a Henselian chart
\[
   R_0=(\kappa[x',u]_{(x',u)})^h\subset L^a,\qquad
   x'_j=x^{\gamma_j},
\]
\[
   u_i=(z_i-c_i)/x^{\rho_i},\quad
   u_{h+j}=(d_j-c_{h+j})/x^M .
\]
Here \(\kappa/k(t)\) is finite, the \(\gamma_j>0\) form a
rational basis of \(\Gamma\), and all parameters have
positive value. The centres lie in \(P_{i-1}\) and \(P_h\),
respectively. One may take \(\rho_i\in\Gamma\) as close
to \(\delta_i\) from below as desired, and any sufficiently
large common \(M\in\Gamma\).

Every prescribed \(a\) is \(x^{v(a)}\) times a unit, with
the monomial Laurent in \(x'\), ordinary for \(v(a)\ge0\).
Each prescribed positive value has strictly positive integral
coordinates. For a nonzero centre take its primitive irreducible
polynomial in the preceding independent variables, using only
\(x,t,z\) for a \(d\)-centre. Its roots lie in
\(R_0[1/\prod x'_j]\). The leading coefficient and all
nonzero root differences are Laurent monomials times units,
each difference comparable by divisibility with the scale.
The differences from the selected root have value at most
the exponent of that scale.
\end{lemma}
\begin{proof}
Make the choices from the last block back towards the frame.
After treating a block one may still impose finitely many
conditions on elements of the preceding field. Exponent
inequalities will be imposed last.

At a block \(Z\) over \(P_*\), prescriptions algebraic
over \(P_*(Z)\) reduce to rational ones. Divide the desired
element by its initial monomial, obtaining a unit \(f\)
with separable minimal polynomial \(H\). The closure of
\(P_*(Z)\) contains \(f\) by the averaging argument of
Lemma~\ref{gl:foltower}. Take \(s\in\Gamma\) large positive
and then \(r\in P_*(Z)\) sufficiently close to \(f\) that
\(v(f-r)>s\) and
\[
              H(r+x^s W)/(x^s H'(r))
\]
has linear coefficient one and other coefficients of positive
value or zero. This is possible since the higher Taylor
coefficients stay bounded and \(H'(f)\ne0\). Prescribe
\(r\) and the nonzero coefficients. Simple-root lifting and
uniqueness \cite[\stacks{04GE}, Lemmas 10.153.2--3]{Stacks}
now recover \((f-r)/x^s\) and hence the desired unit. At
the bottom use the same argument over the field generated
by \(C\) and the frame monomials, which also has all
initial terms.

For \(Z=z_i\) factor every rational request over \(P_{i-1}\).
Choose \(\rho_i<\delta_i\) above all finitely many
\(v(z_i-a)\) for the roots and poles, then choose \(c_i\)
with \(v(z_i-c_i)>\rho_i\). Each \(z_i-a\) is
\((c_i-a)+x^{\rho_i}u_i\). Prescribe \(c_i-a\) below
and require the positive difference \(\rho_i-v(c_i-a)\)
to be a positive monomial exponent. For \(Z=d\), take
approximations \(c\) over \(P_h\) with \(v(d_j-c_j)>M\).
For all sufficiently large \(M\) each requested numerator
or denominator \(G\) has \(v(G(c))=v(G(d))\), and all
nonconstant coefficients of \(G(c+x^M u)\) have strictly
larger value, by boundedness of the unscaled Taylor coefficients.
Prescribe those coefficients below and the positive differences
at the bottom.

For each centre choose an approximant of least degree over
the rational field in the preceding coordinates among those
satisfying its strict approximation. If a conjugate were closer
than the scale, take \(s\) strictly between those two values,
avoiding all the finitely many differences from the centre.
Substitute \(c+x^s W\) in the minimal polynomial and divide
by a least coefficient in valuation. By factoring, its reduction
is a nonzero multiple of \(W^j\) with \(j\ge2\).
The derivative reduces to a nonzero multiple of \(W^{j-1}\)
and therefore has a root of positive value, as seen by
normalizing its linear factors. This gives an approximant
of smaller degree, a contradiction. Send the leading
coefficient, all roots and nonzero differences to the lower
list. Send all nonzero absolute differences of their values
from the scale exponent to the monomial list.

At the frame, factor out the least term in each finite sum
of distinct frame monomials over \(C\). Add all positive
differences to the list, including the absolute values of
all nonzero exponents required. Apply the positive cone
construction of Lemma~\ref{gl:adapt} to the lattice generated
by these exponents and the frame values. Equivalently enclose
the finitely many directions in the interior of a simplex
in the affine hyperplane of value one, with vertices on
rational rays, and divide the resulting rational basis by
a common integer. All requested positive coordinates become
strictly positive integers. Choose a common power of \(x'\)
Laurent in \(x\), divisible by \(m\), and enlarge \(\kappa\)
for a primitive root of unity of that order and the finitely
many constants.

The successive affine changes over algebraic extensions of
preceding fields preserve independence. All new parameters
have positive value, so the map extends to the henselization
in the algebraically closed valued field. It is injective
since the source is a domain algebraic on fraction fields
and the polynomial parameters are independent. Earlier
henselizations map to the later ones by the local universal
property, proving the prescriptions.
\end{proof}

\subsection{Making room for the old parameters}

Lift \(y\) to units of \(O\) and complete \(b\) to
homogeneous parameters \(n=(b,n')\) of \(B\) by
Corollary~\ref{gl:folgrading}. Use the same symbols for
the lifts and write bars for residues.

\begin{proposition}[The three prescriptions]\ResultNode{The three prescriptions}\label{gl:follists}
One can take a chart containing \(A,b\) in the fixed
algebraic closure of \(K\), with its map extending the place,
of the form
\[
 R=(\kappa[x',u,N]_{(x',u,N)})^h,\qquad
                 N_i=x^{-a_i} n_i .
\]
The scales \(a_i\in\Gamma\) can be chosen independently
above any sufficiently large common threshold. The first
entries of \(N\) are the new boundary parameters \(\sigma\)
beside \(x'\). All three prescriptions hold. The map to
\(\Omega\) has kernel \((N)\) and inverse image of the open
unit ball equal to the maximal ideal. At \((N)\) the map
from \(B\) is flat, with extended maximal ideal and separable
algebraic residue extension. The logarithmic module there
is free and strongly good.

More precisely, for a finite list \(f\in B\) fixed before
the choice of tower, one can require
\[
                    f-\bar f\in x^C(N)R
\]
for any large \(C\in\Gamma\) chosen after its radii.
The comparison is made in the fraction field.
\end{proposition}
\begin{proof}
The ring \(B\) is essentially \'etale over
\(k(y)[n]_{(n)}\). Indeed the parameter derivatives are
independent and the residue extension is finite separable.
Equivalently the map is flat by miracle flatness
\cite[\stacks{00R4}]{Stacks}, since both regular rings have
the same dimension and the fibre is a field, so the local
criterion \cite[\stacks{02GU}]{Stacks} applies. Use an
\'etale presentation \(H(n,T)=0\) with \(T\) of residue
\(\alpha\) and \(H_T(0,\alpha)\) invertible.

Substitute \(n_i=x^{a_i}N_i,\ T=\alpha+x^s W\), and multiply
the equations by \(x^{-s}H_T(0,\alpha)^{-1}\). At \(N=0\)
the result is \(W\) plus terms of degree at least two with
coefficients of positive value for large \(s\). Terms involving
\(N_i\) acquire a factor \(x^{a_i}\), so have positive
coefficient value for sufficiently large \(a_i\). Write each
requested \(f\) as a quotient with denominator nonzero at
\((0,\alpha)\), and normalize the denominator to constant
one. Subtract \(\bar f\) times this denominator from the
numerator. All remaining coefficients have value at least
\(C\) by first enlarging \(s\), then the \(a_i\). The same
choices give integrality of the denominator coefficients.

Only coefficients before monomial scaling enter the list of
Lemma~\ref{gl:folcentres}. Consequently all inequalities just
used become divisibilities at its last step. The identity
Jacobian gives a solution in the henselian ring, uniquely
reducing to zero, and \(W\in(N)\) by uniqueness modulo \(N\).
This proves the estimate. We have \(R/(N)=R_0\), whose fraction
field contains the required residue generators, included in
the list. At \((N)\) the old parameters are unit multiples of
the new ones. The map from \(B\) is flat by the same dimension
test, hence injective, and equality of transcendence degrees
allows the embedding in the fixed algebraic closure. The
differentials \(dy,dn\) are a basis on both sides there.
Indeed the coordinate changes are triangular by blocks with
invertible monomial exponent matrix and separable algebraic
centres in earlier coordinates. Use \'etale base change and
\cite[\stacks{00U3}, \stacks{04GN}]{Stacks} for the coefficient
field and henselization. The kernel and cotangent comparisons
of Lemma~\ref{gl:folunit} give the assertions at \((N)\).

Include generators of \(A\), \(P,Q\), denominators expressing
\(y\) in \(O\), and multipliers outside \(\mathfrak q\)
clearing integral equations of \(n\) over \(O\). Thus the
variables used for the monomials, polynomial centres and
ordinary parameters have homogeneous numerators integral over
\(A\) and denominators in \(A\) which become monomials times
units. Take \(C>0\) larger than the values of all nonzero
listed residues. Impose positive differences and \(\Delta\)
in the last monomial step. This puts \(A\) inside \(R\),
makes \(P\) monomial up to units and puts \(Q\) in \(x^C(N)R\)
with \(x^C\) divisible by every \(x'_j\). The map factors
through \(R_0\), giving the asserted kernel and centre.
\end{proof}

For \(F=0\) and for the full tangent space this suffices at
the closed point as well. In the latter case the logarithmic
basis consists of Euler fields on \(x',\sigma\), ordinary
partials in the other parameters and extended coordinate
derivatives on \(k(t)\). The last two lists have independent
evaluations, while the Euler fields act on the invariant
cotangent space by independent diagonal matrices.

\subsection{The first ordinary derivative}

Write \(\partial_j\) for the partials dual to \(y_j\),
extended to \(L^a\). They are bounded on \(P_h\).
This holds on \(E\) by the frame computation of
\S\ref{gl:folterminal}. At each further step test
\(z_i-a\), \(a\in P_{i-1}\). Its value is at most
\(\delta_i\), and
\(v(a)\ge\min(v(z_i),v(z_i-a))\), so the loss in its
derivative is uniformly bounded. Linear factorization
and passage to the closure give the assertion.

\begin{proposition}[An unbounded direction]\ResultNode{An unbounded direction}\label{gl:folunbounded}
Suppose a homogeneous basis field \(X\) moves the maximal
ideal of \(B\), or preserves it but induces a derivation of
\(L\) with no bounded extension to \(\Omega\). With the
three prescriptions retained, a Laurent monomial multiple
of \(X\) is logarithmic on a chart of
Proposition~\ref{gl:follists} and takes an ordinary parameter
to a unit. Its centre is zero or has the stated separation
from its conjugates.
\end{proposition}
\begin{proof}
Use a common exponent \(N\) for the old parameters and
write \(V_i=x^{-N}n_i\), \(\ell_a=X(x^a)/x^a\).
For \(u=x^{-\rho}(y_p-c)\) the two formulas are
\[
 \begin{aligned}
 Xu &=x^{-\rho}\bigl(Xy_p-\sum_j(\partial_j c)Xy_j\bigr)
                                -u\ell_\rho,\\
 XV_i&=x^{-N}X n_i-V_i\ell_N .
 \end{aligned}
\]
Together with \(Xt_j,Xx_i/x_i\) these test regularity and
tangency, using the logarithmic quotient for a boundary
entry. Include \(Xy_j,Xn_i,Xb_i/b_i\) in the initial
precision list, and place derivatives of the centres in
the corresponding preceding fields.

If \(X\) moves the maximal ideal, let
\(e=\min_i v(\overline{X n_i})\). A minimizing entry is
ordinary. Take \(C>\max(0,e)\), increasing it to cover
the fixed lists, and \(N\) large. For \(x^{N-e}X\) the
first term on \(V_i\) becomes \(x^{-e}Xn_i\), integral
and a unit at a minimizing entry. All other coefficient
terms have fixed lower bounds on their monomial exponents
before multiplication by \(x^{N-e}\), since the dependence
of \(\ell_N\) on \(N\) is through rational constants.
Use \(Xb_i/b_i\) on the boundary. The asserted unit survives
at the origin.

Otherwise write \(Xn_i=\sum_j A_{ij}n_j\), with a single
diagonal term on each boundary row, and prescribe the
\(A_{ij}\) as well. Let \(D\) be the residue action,
\(d_j^0=Dy_j\). The derivation \(\sum d_j^0\partial_j\)
on \(P_h\) extends continuously to \(D_0\) on \(\Omega\).
It cannot agree with \(D\) on all the \(d_i\), since it
would then agree on \(L\) by separability. Thus the dense
block is nonempty, and
\[
                       e=\min_i v(Dd_i-D_0d_i)
\]
is finite. The target multiplier is \(x^{M-e}\).

Here a lower bound on a sum does not imply divisibility
in the chart. For all sufficiently close centres \(c\)
of the dense coordinates the values of \(\partial_j c\)
are bounded below by a common \(B_0\) by boundedness on
\(P_h\). Before choosing \(M\) approximate \(d_j^0\) by
\(a_j\in P_h\) with \(v(d_j^0-a_j)>e+\max(0,-B_0)\).
Prescribe the errors at the top. For \(y_p=d_i\) put
\(b_i'=a_p-\sum_j a_j\partial_j c\) in the lower list
after choosing \(c\). This differs from \(Dd_i-D_0d_i\)
by terms of value above \(e\), since \(D_0(d_i-c)\)
has this bound for large \(M\). In
\[
 d_p^0-\sum_j d_j^0\partial_j c
     = b_i'+(d_p^0-a_p)-\sum_j (d_j^0-a_j)\partial_j c
\]
division by \(x^e\) is now legitimate term by term, with
a unit result at every minimizing index.

For the earlier \(z_i\) impose \(\rho_i>v(z_i)\) by
including \(z_i\) in the requests. Then the centres have
value \(v(z_i)\), their partials have uniform lower value
bounds, and \(\rho_i<\delta_i\). Hence \(M-e\) absorbs
all lower-coordinate losses and all frame and matrix losses
for sufficiently large \(M\). In the normal formula one uses
\(\sum A_{ij}V_j\) in place of \(x^{-N}Xn_i\).
After the radii, choose precision \(C\) making every error
on replacing residues by actual elements small in the chart,
using \(x^C(V)R\) and the finitely many multiplier bounds.
Take \(N\) large last. The term involving \(u\) vanishes on
reduction, so the unit derivative survives.
\end{proof}
\sectionbreakifneeded
\section{Which local ring does the chart dominate?}\label{gl:modelsec}

To use the place construction on a variety we must recover a
modification of the original variety. The difficulty is that even
when a coordinate is regular on the chosen sheet, its conjugates
may have poles there. We will change the coordinate by a fractional
linear transformation, using the same transformation on every
sheet. The orbit polynomials of the resulting coordinates give
one blowup ideal downstairs.

\begin{lemma}[Finite subfields of a henselian chart]\ResultNode{Finite subfields of a henselian chart}\label{gl:localinter}
Let \(P\) be a polynomial local ring over a field, \(R\) a normal
local domain ind-\'etale and local over \(P\), and let
\(\operatorname{Frac}P\subseteq E\subseteq\operatorname{Frac}R\)
with \(E/\operatorname{Frac}P\) finite. Then \(S=E\cap R\)
is the localization at the chosen prime of the normalization of
\(P\) in \(E\). The maps \(P\to S\to R\) are respectively
essentially \'etale and faithfully flat ind-\'etale. The maximal
ideals extend at each step.
\end{lemma}

\begin{proof}
The normalization \(N\) is finite by \cite[\stacks{0335}]{Stacks}
and lies in \(R\). Localize \(N\otimes_P R\) at the prime cut
out by multiplication into \(R\) followed by reduction.
This is a normal domain. Indeed it is the filtered colimit of
the corresponding local rings of \'etale \(N\)-algebras. They
are normal with flat local transition maps
\cite[\stacks{033C}, \stacks{00U7}]{Stacks}, hence embed
in the colimit, where each integral equation already occurs
at a finite stage. Multiplication onto \(R\) has zero kernel
since the kernel lies over zero and is therefore minimal by
incomparability in the finite algebra before localization.

Writing \(\mathfrak n=N\cap\mathfrak m_R\), this makes
\(N_{\mathfrak n}\to R\) local ind-\'etale, thus faithfully
flat \cite[\stacks{00HR}]{Stacks}. Contraction of principal
ideals gives \(S=N_{\mathfrak n}\). The map \(P\to N\) is
\'etale at \(\mathfrak n\) by flat base change
\cite[\stacks{00U2}, part 5]{Stacks}. Indeed the multiplication
map has finitely generated kernel, zero locally at the prime
just used. The fibre statements follow from the separable
field fibres of local \'etale maps and passage to the limit.
\end{proof}

\subsection{The centre polynomials}

Keep the place of \S\ref{gl:folplace}. Here the initial
normalization in \(K(b)\) need only be local with unchanged
residue. Suppress the prime on the value coordinates and put
\[
 P=k(t)[x,\sigma,u]_{(x,\sigma,u)},\qquad
 R=(\kappa[x,\sigma,u]_{(x,\sigma,u)})^h .
\]
As before \(t\) is algebraically independent, \(\kappa/k(t)\)
finite, \(R\) lies in the fixed algebraic closure of \(K\)
and contains \(A,b\). Its bounded map to \(\Omega\) extends
the place, with the open unit ball pulling back to the
maximal ideal. Call \(s\in A\) a \emph{denominator} if in
\(R\) it is a monomial in \(x\) times a unit. Such \(s\)
lies outside \(\mathfrak q\) since the \(x_j\) have finite
positive value.

We use the following precise rational chart conditions
in \cite[\S\S3.1, 3.3]{glFol}.
\begin{enumerate}
\item The values of \(x\) are rationally independent.
For \(M\) divisible by \(m\), with \(\mu_M\subset\kappa\),
the \(x_j^M\) are Laurent monomials in a list of elements
of \(K^\times\) of length \(\#x\). Write \(b_i=x^{e_i}\sigma_i\)
with integral exponents. Some denominator makes each \(b_i\)
integral over \(A\) upon multiplication.
\item Write \(x^{a_p}u_p=y_p-c_p\) with \(a_p\) integral
and \(y_p\) homogeneous, that is, a \(K\)-multiple of a
Laurent monomial in \(b\). Require
\[
                        c_p\ne0\ \Longrightarrow\ y_p\in K .
\]
Such a \(c_p\) satisfies a nonconstant polynomial with
coefficients polynomial over \(k\) in a finite list from \(K\).
Its leading coefficient and all differences of distinct roots
are Laurent monomials in \(x\) times units of \(R\).
For each such difference divided by \(x^{a_p}\), either
the quotient or its inverse lies in \(R\).
\item Each generator used for the powers, each \(t_j\),
each entry used for the polynomial coefficients and each
\(y_p\) has a homogeneous numerator integral over \(A\)
and a denominator as above.
\end{enumerate}
The charts of Proposition~\ref{gl:follists} have these
properties. The extra ordinary entries of \(N\) have centre
zero. The square list and the condition at nonzero centres
make explicit two points in the description on p.~8 of
\cite{glFol}. Example~\ref{gl:nonzerocentre} explains the latter.

\begin{proposition}[The model]\ResultNode{The model}\label{gl:folmodel}
Put \(E_*=K(x,\sigma)\), \(E_0=E_*(\mu_M)\), and adjoin
all roots of the centre polynomials to \(E_0\) to obtain \(E\).
Then \(E_0,E\) are finite Galois over \(K\). There is a
nonzero ideal \(J\subseteq A\) generated in \(R\) by a
denominator, such that at the centre of the place on its
normalized blowup the local ring is \(O'=K\cap R\).
Every element there has numerator in \(A\) and a denominator.

The intersections with \(R\) of \(E_*,E_0,E\) are localizations
of the normalizations of \(O'\) in these fields. The successive
maps between the three intersections are essentially \'etale.
The last is essentially \'etale over \(P\) and \(R\) is local
ind-\'etale over it. At every maximal ideal in the first two
normalizations the ring is regular and \(x,\sigma\) are part
of a regular system of parameters.

If the logarithmic foliation on \(R\) along \(x,\sigma\) is
free and strongly good, their \(M\)-th powers with these
chosen roots give good Kummer data on \(O'\).
\end{proposition}
\begin{proof}
For a coefficient \(t_j=f/s\) as above, \(f^m\) belongs to
\(K\) and hence to \(A\) by integrality. It has nonzero
image, so \(f\) is a unit over \(\mathfrak q\). Its residue
in the local normalization in \(K(b)\) comes from \(O\).
All conjugates in \(K(b,\mu_m)\) have this same residue at
any chosen prime, by contraction to the unique prime before
conjugating. Their ratios are roots of unity reducing to one,
hence one. Thus \(t_j\in K\). Both \(x^M,\sigma^M\) are
in \(K\) entrywise, giving the splitting-field assertions.
Now \(P\subset E\) and \(E\subset\operatorname{Frac}R\).
Indeed each centre is \(y_p-x^{a_p}u_p\), and the other
roots are obtained by the prescribed differences.
The local map \(P\to R\) is ind-\'etale
\cite[\stacks{00U3}, \stacks{04GN}]{Stacks}. Its fraction
extension is algebraic, so \(E/\operatorname{Frac}P\) is finite
by finite generation. Lemma~\ref{gl:localinter} applies to
\(S=E\cap R\).

\emph{A common affine chart.}
Each entry \(z\) of \(t,x,\sigma,u\) has the form \(\alpha/s\)
with \(\alpha\) in the normalization \(A_E\) and \(s\)
a denominator. To see this, the square matrix for \(x^M\)
has full rank by value independence. Its adjugate expresses
a positive power of each generator \(h\) as a Laurent monomial.
Writing \(h=f/s\) gives \(f\in A\), and \(f\) is a denominator
by unique factorization in the regular local ring, since a
power is a monomial times a unit. Thus the allowed fractions
contain \(h^{-1}\) and, by clearing powers in integral equations,
\(x_j^{\pm1}\). For each polynomial clear denominators to
give coefficients in \(A\). The new leading coefficient \(l\)
is a denominator and \(lc_p\) is integral, by the monic
equation obtained after scaling. This proves the assertion.

For \(g\in\operatorname{Gal}(E/K)\) the coordinates with
zero centre, as well as \(t,x,\sigma\), change by roots of
unity. At a nonzero centre we have
\[
       g(u_p)=\zeta\bigl(u_p+(c_p-g(c_p))/x^{a_p}\bigr)
\]
because \(y_p\in K\). By comparability each conjugate of
\(z\) belongs to \(S\) or is a Laurent monomial times a
unit with inverse in \(\mathfrak m_R\). In the latter case
factor out the polar term in the sum.

Choose \(a\in k\) avoiding the residues of all regular
conjugates of \(z\). Then \(w_z=(z-a)^{-1}\) is a unit of
\(S\) and every conjugate is regular. Moreover
\[
 d_z=\prod_g g(\alpha-as)\in A
\]
is a denominator. Each factor is a Laurent monomial times
a unit and belongs to \(A_E\subseteq R\), so its exponents
are nonnegative. The coefficients \(h\) of
\(\prod_g(Z-g(w_z))\) belong to \(K\cap R\), and
\(d_z h\in A_E\cap K=A\) by expansion. With all coordinates
included take
\[
              j=\prod_z d_z,\qquad J=(j,jh)_h,\qquad
              C=A[J/j].
\]
Thus \(JR=jR\). The normalization of \(C\) in \(E\),
localized at the chosen centre, lies in \(S\). It contains
the \(w_z\) by integrality and their inverses by locality.
It therefore contains \(P\), then its normalization in \(E\)
and finally \(S\) by the lemma.

\emph{Contraction.}
For an intermediate field \(E'\) and \(v\in S\cap E'\)
choose a unit \(b\) of \(S\) with \(b,bv\) integral over \(C\).
If \(e_i\) are the elementary symmetric functions of the
conjugates of \(b\) over \(E'\), then \(e_i,v^i e_i\)
are integral over \(C\). Some \(e_i\), \(i>0\), is a unit
in \(S\), by reduction of the equation of \(b\). Hence the
indicated localization of the normalization in \(E'\) contains
\(v^i\), then \(v\) by normality. This proves equality since
the other inclusion follows from normality of \(R\).
For \(E'=K\) this is the claimed normalized blowup chart.
Its affine normalization lies in \(A[1/j]\). Clear the same
power of \(j\) from numerator and denominator of a local
fraction to obtain the denominator assertion. In particular
the place is defined on \(O'\) with the given values and its
positive ideal is exactly the maximal ideal. The other
localizations follow by transitivity of normalization.

\emph{Removal of the centre roots.}
An inertia element \(\tau\) over \(E_0\) moving a root \(r\)
gives a unit \(w=(\tau r-r)/x^a\) of \(S\) by the difference
hypothesis. Summing its translates under \(\langle\tau\rangle\)
gives zero by telescoping, yet its residue sum is
\(\operatorname{ord}(\tau)\bar w\ne0\). Thus inertia is trivial.
On the normalization of \(E_0\cap R\) in \(E\), the homomorphisms
given by the distinct conjugations followed by the chosen
reduction are therefore distinct. Choose an element separating
them by avoidance of finitely many proper \(k\)-linear
subspaces. It generates \(E/E_0\) and its monic orbit polynomial
has unit discriminant. Its algebra is finite \'etale, hence
normal, and equals the normalization. The step adjoining roots
of unity is also \'etale by taking the chosen factor, as in
Lemma~\ref{gl:folunit}.

The maximal ideals extend to the maximal ideal of \(R\)
along these maps. Thus the associated graded rings extend
by residue field extension, descending regularity and
independence of the parameter classes. The logarithmic
module and the two fibre kernels in the goodness test
commute with this flat ind-\'etale extension by the proof
of Lemma~\ref{gl:folunit}. Here differentials pull back by
unique extension at every \'etale stage, and are finitely
presented at the starting ring, so dualization commutes too.
A generic quotient after tensoring embeds in the corresponding
quotient over \(\operatorname{Frac}R\) by localization.
Consequently freeness and strong goodness descend. Conjugacy
in \(E_0/K\) transports these conclusions to all primes over
the centre, since conjugations preserve the foliation and
scale roots by units. Lying over and the \'etale comparison
give the first normalization assertion at all its closed points.
\end{proof}

\begin{example}[A translated ramified root]\ResultNode{A translated ramified root}\label{gl:nonzerocentre}
Over algebraically closed \(k\) take the zero foliation and
\[
 A=k[x,z,w],\quad \mathfrak q=(z,w),\quad b^2=z,
\]
\[
 u=(b-w)/x,\quad P=k[x,b,u]_{(x,b,u)},\quad R=P^h .
\]
Use the \(x\)-adic place of \(k(x)\), sending \(b,u\) to
zero through \(k[[x]]\). The old normalization
\(k[x,b,w]_{(b,w)}\) has the required residue and parameter.
With \(M=m=2\), value variable \(x\), boundary variable \(b\),
centre polynomial \(Z-w\) and \(y=b\), all three conditions
hold except \(y\in K\) at the nonzero centre. The polynomial
parameter \(w\) and all needed numerators are integral.
Here \(E=K(b)=\operatorname{Frac}P\), so \(E\cap R=P\).
But the involution sends \(u\) to \(u-2b/x\), outside \(P\).
The valuation of weights \(1,2,2\) on \(x,b,u\) dominates
both \(P\) and its conjugate. They cannot both be localizations
of the normalization of \(K\cap R\) in \(E\), since their
primes would be contractions of the same valuation ideal.
This obstructs descent of a prescribed chart. It leaves the
existence assertion of \cite[Proposition 3.2]{glFol} untouched.
\end{example}

\subsection{A real valuation with zero kernel}

\begin{corollary}\ResultNode{Corollary}\label{gl:realchart}
Suppose \(A\) is an affine coordinate domain of field \(K\),
\(R\) a chart as above dominated by a real valuation, with
\(\sigma\) empty. Take \(t,y_p\in K\), \(x_j^M\in K\),
\(\mu_M\subset\kappa\), and all conjugates of each \(c_p\)
over the preceding coordinate field in \(\operatorname{Frac}R\).
For \(E\) generated over \(K\) by these conjugates,
\(x,\mu_M\), the intersection \(E\cap R\) is the localization
at the valuation centre of the normalization of \(A[t,x,u]\)
in \(E\). It is regular with parameters \(x,u\), essentially
\'etale over \(P\), with faithfully flat ind-\'etale map to \(R\).
\end{corollary}
\begin{proof}
The preceding coordinate fields lie in \(K\), so the indicated
extension is a splitting field. The two fraction-field
inclusions of Lemma~\ref{gl:localinter} follow from the
coordinate equations. The indicated local normalization
lies in \(E\cap R\) by normality and domination, contains
\(P\) by locality and hence contains \(E\cap R\) by the lemma.
One can henselize block by block, since successive unique
extensions to any henselian local target give the same
universal property.

In particular a field rescaled by an element of \(E^\times\)
which is regular on \(R\) restricts to the intersection if it
preserves \(E\). If singular there it stays singular upstairs
by vanishing of relative differentials. Its linear part
extends by scalars on cotangent spaces since terms from
differentiating coefficients multiply a parameter into the
square of the maximal ideal. Thus nonnilpotence descends.
\end{proof}

For the graph comparison in \cite[Theorem 7.4, pp.~32--33]{glFol}
one needs the comparability in condition 2 even when all
differences are Laurent monomials up to units. Take
\[
   a=x\sqrt{1+x},\qquad u=\sum_{n\ge1}x^{n!},\qquad z=a+yu
\]
with the square root congruent to one. Use the Gauss valuation
over \(k((x))\) with \(v(x)=1,v(y)=\sqrt2\).
The series is transcendental over \(k(x)\). For a fixed
nonzero polynomial \(G(x,U)\) the values on its truncations
through \(n!\) are eventually nonzero polynomials of degree
at most \(\deg_xG+n!\deg_U G\), whereas a root would force
orders at least \((n+1)!\). Thus \(x,y,u\) give independent
coordinates, and the quadratic conjugation of \(a\) extends
over \(k(x,y,z)\) with \(z\) fixed. In their henselian chart
the conjugate of \(u\) is \((yu+2a)/y\). The numerator and
denominator generate distinct prime divisors since their
linear terms are independent. Neither this fraction nor
its inverse is regular. Prescribing the positive absolute
differences of scale exponents in Lemma~\ref{gl:folcentres}
excludes precisely this problem.
\sectionbreakifneeded
\section{A transverse slice with its prescribed place}\label{gl:slicesec}

A unit derivative allows a formal product decomposition. Two
points intervene in using it for induction. The place need
not kill the transverse parameter. Also a basis of the
restricted fields need not generate the saturation on the
slice for formal reasons of rank alone. We will take the place
through a horizontal section, and prove saturation by applying
the section to brackets.

In what follows a rational chart has the conditions of
\S\ref{gl:modelsec} with the three prescriptions, values of
\(x\) spanning \(\Gamma\) over \(\mathbf Q\), and irreducible
centre polynomials over polynomial rings on independent
generators. Require the residue of the valued field \(L\)
to be algebraic over the image of the coefficient residues
in the sense that every one of its elements is algebraic
over that image in the common valuation residue field.
Include in the first list a \(g_0\) of positive finite value
and the clearing factors for the \(b_i\), and in the last
list the value of \(g_0\). This is possible since the place
is nontrivial. In Proposition~\ref{gl:follists} the residue
condition follows from the choice of \(t\).

\begin{theorem}[Transverse reduction]\ResultNode{Transverse reduction}\label{gl:folslice}
Let \(n=\operatorname{trdeg}_k K\ge2\), \(\rho=\dim F>0\).
Suppose that rational charts free and strongly good at the
closed point exist with arbitrary finite prescriptions for
\((n-1,\rho-1)\). Take one for \((n,\rho)\) with freeness
and strong goodness only required at the kernel of the place.
Assume a Laurent monomial multiple of a homogeneous field
\(X\) of the old logarithmic module on \(B\) is logarithmic
on \(R\) and takes an ordinary coordinate \(u\) to a unit.
For \(ux^r=y-c\) with \(c\ne0\) assume
\(v(c-c')\le v(x^r)\) at all other roots. Then there is a
rational chart extending this chart and its place, retaining
the prescriptions, free and strongly good at the closed point.
\end{theorem}

\begin{proof}
\emph{An algebraic equation for the slice.}
Put \(D=K\cap R\). By Proposition~\ref{gl:folmodel} and
Lemma~\ref{gl:folunit} we may replace \(x,\sigma\) by
\(a=(a_x,a_\sigma)\) differing by roots of units of \(D\),
so that the normalization \(C\) in \(K(a)\) is local with
unchanged residue. We use the lemma before knowing goodness
at the origin. The \(a_i\) are part of regular parameters
and Corollary~\ref{gl:folgrading} gives the grading of \(C\).

We can and do include the roots of units in \(R\) after
a finite coefficient extension. Adjoin their residues and
lift simple roots \cite[\stacks{04GE}]{Stacks}. Such a
separable extension gives the corresponding henselization
by the local universal property. Embed the new coefficients
over the old ones into \(\Omega\) to extend the point. Their
norm remains trivial. The map is finite \'etale, so the
assumptions at the point kernel persist. The enlarged \(R\)
is local ind-\'etale over \(C\). Indeed the two normalizations
have the common \'etale cover in the proof of
Lemma~\ref{gl:folunit}, now mapped to \(R\). An \'etale
intermediate algebra preserves ind-\'etaleness by base
change and its open diagonal. Hence \(R\cap K(a)=C\) by
faithful flatness, and \(R\cap K=D\).

If \(c=0\), write \(u=h(x,\sigma)^d\), meaning \(h\in
K^\times\) times the indicated Laurent monomial. Set \(z=ha^d\).
Otherwise, for the centre polynomial \(G\),
\[
 G(y)=\operatorname{lc}(G)\,u x^r
                \prod_{c'\ne c}(c-c'+u x^r).
\]
The factors are \(c-c'\) times units by comparability and
the assumed value bounds, including equality by independence
of values. Thus \(G(y)\in K\) is \(u x^w\) times a unit.
Take \(z=G(y)a_x^{-w}\). In either case \(z\) is homogeneous
in \(C\), a unit multiple of \(u\) in \(R\). Its class
extends those of \(a\) to part of a parameter system of \(C\).

Write \(X=b^\alpha X_0\), \(X_0\in F\), by removing its degree.
Put
\[
 U=X/X(z),\qquad W=zU=X_0/(X_0(z)/z).
\]
The given multiple of \(X\) takes \(z\) to a unit, so \(U\)
is logarithmic with \(U(z)=1\). The power equation makes
\(X_0(z)/z\) rational over \(K\), hence \(W\) preserves
degree. Thus \(U\) preserves the field \(K(a)\) and restricts
to \(C\). Form
\[
 S=C/(z),\qquad D_s=S_0,\quad K_s=\operatorname{Frac}D_s,
 \qquad R_s=R/(z).
\]
Here \(D_s\) is the image of \(D\). Inverting its nonzero
elements in the finite domain \(S\) gives a field, each
homogeneous summand one-dimensional over \(K_s\), by
division by a monomial in \(\bar a\). None of these monomials
vanishes. Thus \(S\) is the normalization in \(K_s(\bar a)\)
by regularity, and \(D_s\) is normal by the grading.
The dimension formula at the height-one prime gives
\(\operatorname{trdeg}_k K_s=n-1\). The ring \(R_s\) is
local ind-\'etale over \(S\) and is the chart with \(u\)
omitted.

\emph{Restriction and saturation.}
Write \(T\) with a ring subscript for the logarithmic module
cut out by the generic span. In the free module of logarithmic
fields it is the kernel of a finite matrix obtained by clearing
denominators of linear equations. This gives saturation and
commutation with flat passage to the above charts and their
completions. Use continuous derivations on a completion.
The differentials of the parameters and a coefficient
transcendence basis are a basis there, by differentiation
of polynomials and continuity, since an ordinary derivation
lowers order by at most one.

Evaluation on \(z\) gives \(T_C=CU\oplus Z\) with \(Z\)
killing \(z\). The complement is graded by degree shifts and
bracket closed. Its restriction
\[
             Z/zZ\longrightarrow\operatorname{Der}_k(S)
                                 (-\log\bar a)
\]
is injective. A field taking values in \((z)\) can be divided
by \(z\), retaining tangency since \(z,a\) are separate
parameters. The image has rank \(\rho-1\) by freeness over
the discrete valuation ring \(C_{(z)}\). Divide homogeneous
generators by monomials of the same degree in \(\bar a\).
The resulting fields restrict to \(K_s\), spanning a rational
foliation \(F_s\) there of rank \(\rho-1\). Indeed independence
is detected on a transcendence basis by separability, and
bracket closure after extension, given by Leibniz, descends
by linear equations.

Set \(H=\widehat R\). The ordinary projection of
Theorem~\ref{gl:normalfol} gives, by the same binomial
identity over \(k\),
\[
 \Phi(f)=\sum_{j\ge0}\frac{(-z)^j}{j!}U^jf,\quad
 H=\widehat{R_s}[[z]],\qquad U=\partial_z ,
 \qquad \Phi(a_i)/a_i\in1+zH .
\]
Here the coefficient inclusion is the section \(\Phi\)
and the expansion coefficients are \(\Phi(U^jf)/j!\).
Every truncation \(\Phi_N\) preserves \(C\) and its grading,
since \(z^jU^j=\prod_{l=0}^{j-1}(W-l)\).

Now \(HZ\) is stable under \([U,-]\), which differentiates
coefficients in these coordinates, using \(\Phi(a_i)\)
as boundary equations. Projecting with that operator gives
the constant lifts of all coefficients of a field of \(HZ\)
inside \(HZ\), by closedness of finite submodules over a
complete Noetherian local ring. Those lifts generate \(HZ\),
again by closedness. Modulo \(z\) the image is the extended
restriction of \(Z\) by flatness. It is saturated since a
divisibility among constant fields lifts to \(HZ\), where
one divides by the nonzero multiplier using saturation of
\(HT_R\), then restricts. Its generic span was just computed.
Consequently
\begin{equation}\label{gl:prodsection}
               HT_R=H\partial_z\oplus H T_{R_s},
\end{equation}
with the second factor constant in \(z\). This argument
does not assume freeness of \(T_R\) at the closed point.

\emph{Which place on the slice?}
The point extends continuously to \(\epsilon:H\to\Omega\)
since parameters have positive value. Take \(\epsilon\Phi\)
on \(R_s\). It detects the maximal ideal by reduction.
To compare the two kernels, map both rings to
\(H_{\ker\epsilon}\), using the section for \(R_s\).
These maps are faithfully flat after localizing the sources
at the contracted primes, by completion
\cite[\stacks{00MC}]{Stacks}, power series flatness and
locality. Equation~\eqref{gl:prodsection} descends freeness
at the slice kernel.

For goodness, work in the full differential fibre over \(k\)
and take the annihilator of the evaluations. At either kernel
the conormal embeds there by smoothness at a finite stage,
residue separability and ind-\'etale extension. A singular
field \(Y\) acts by \(df\mapsto d(Yf)\), preserving the
annihilator by the bracket identity. On it this depends
only on the isotropy class since the extra term for \(hY'\)
with \(h\) vanishing is evaluation against \(Y'\) times
\(dh\). Its image lies in the conormal. Hence nilpotence
on the annihilator is equivalent to nilpotence on its
intersection with the conormal, the original test space.

Both matrices may now be computed over the common residue
using continuous differentials of \(H\). The product
coordinate change and its inverse transform the evaluation
and singular linear action by the chain rule.
In \eqref{gl:prodsection} the ordinary factor contributes
no isotropy and removes exactly \(dz\) from the annihilator.
Existence of a nonzero nilpotently acting combination over
algebraic closures is invariant under field extension, by
normalizing one coefficient to one in the polynomial test.
This proves goodness at the slice kernel and, by the
ind-\'etale comparison, at its contraction to \(S\).

\emph{Data for induction.}
Write \(q_s\) for the kernel on \(D_s\). The \(\bar a_x\)
retain the values of \(x\), and the \(\bar a_\sigma\) vanish
under the point. Indeed the original kernel localization
contains and dominates \(B\) by integrality and locality,
so the \(b_i\) vanish, while \(\Phi(a_i)/a_i\) are units.
The rational value span of \(\kappa(q_s)\) contains the
basis values multiplied by \(M\), and equals \(\Gamma\)
since completion does not change values and algebraic
extension adds only rationally dependent ones.

Over \((D_s)_{q_s}\) use \(\bar a_\sigma\) as boundary roots.
First with all \(\bar a\) adjoin roots of unity and use
conjugacy from the chosen point of \(S\). The remaining
parameters stay independent after localization since their
quotient at the origin is regular of the expected codimension.
The \(\bar a_x\) are roots of units here, so may be dropped
by the \'etale comparison. Apply Lemma~\ref{gl:folunit} again
to arrange local normalization with unchanged residue, using
\[
             d_i=\eta_i\bar a_{\sigma_i},\qquad
             \eta_i^M\in (D_s)_{q_s}^\times .
\]

Present \(D_s\) as a localization of a normal affine \(A_s\)
containing all \(\bar a_i^M\), by adjoining these entries
and normalizing. Its point is bounded and nontrivial.
Choose \(e\in\Gamma\) with \(0<e<v(\epsilon(z))\), allowing
infinite upper endpoint. In addition to the usual
prescriptions for \(A_s,d\), retain the old positive values,
\(e\), the values of \(x_j\), and all nonzero
\(\lvert v(\eta_i^M)\rvert/M\). Put \(\bar a_{x_j}^M\)
and the numerators and denominators outside the kernel
expressing \(\eta_i^M\) on the monomial list.

Induction gives a chart \(Q\) with parameters \(X,s,u^s\),
coefficient field \(\ell\), and power \(M'\) divisible by
\(M\). Use the completed algebraic closure of \(\kappa(q_s)\)
inside \(\Omega\) if needed. After finite coefficient extension
and simple-root lifting, one has in its fraction field
\[
 \bar a_{x_j}\in X^{p_j}Q^\times,\qquad
 \eta_i\in X^{h_i}Q^\times,\qquad
 \bar a_{\sigma_i}\in s_i X^{l_i}Q^\times .
\]
Indeed the prescribed powers have exponents divisible by \(M\)
by value independence and the lists, zero for value zero,
and the last assertion uses the formula for \(d_i\).
All entries of \(p_j\) are positive.

We need the embedding with the \emph{given} point. The
normalization of \(A_s\) in \(K_s(\mu_M,\bar a,d)\) lies
in \(Q\) by normality. On its subalgebra normalized in
\(K_s(\bar a)\) we have the prescribed point through \(S\).
Extend it by lying over and algebraic closedness. The extension
differs from the point through \(Q\) by a Galois automorphism,
by conjugacy and the residue action
\cite[\stacks{0BRE}, Lemmas 15.112.8--11]{Stacks}.
Twist by this automorphism. It scales the roots by roots of
unity and gives \(S\to Q\) by locality, since the inverted
elements have norm one.

The residue of \(R_s\) is finite separable over that of \(S\)
by ind-\'etaleness and finite generation over \(k\).
Adjoin its residue compositum to the coefficients of \(Q\)
and lift a primitive element with the specified residue into
the henselian valuation ring of \(\Omega\). The pointed
\'etale stages now lift uniquely into \(Q\)
\cite[\stacks{04GE}, Lemma 10.153.3]{Stacks}.
The maps into the valuation ring coincide by the same
uniqueness. This gives \(\psi:R_s\to Q\), injective by
algebraicity and injectivity on \(S\). Its completion is
also injective. Indeed the absolute Jacobian has nonzero
determinant by separability of fraction extensions of the
same transcendence degree \(n-1\). It stays nonzero in
\(\widehat Q\). By the chain rule all partial derivatives
of a series in the kernel would belong to the kernel, whereas
differentiating a lowest term gives a unit in characteristic zero.

Choose \(p\) strictly positive with \(X^p\) of value \(e\).
There is now a pointed injection
\[
  \beta:H=\widehat{R_s}[[z]]\longrightarrow P'=\widehat Q[[v]],
  \qquad \beta|_{\widehat{R_s}}=\widehat\psi,\quad
                     \beta(z)=X^pv .
\]
The new variable goes to \(\epsilon(z)/\epsilon_Q(X^p)\)
of norm less than one. The composite point is \(\epsilon\)
by continuity. Thus each old \(x_j\) becomes a unit times
\(X^{p_j}\), each \(\sigma_i\) a unit times \(s_iX^{l_i}\),
by the unit comparison with \(\Phi(a_i)\).

\emph{Recovering algebraic coordinates.}
The section \(\Phi\) itself need not preserve algebraicity.
Let \(I=(\prod X_j)\). We can make errors belong to \(vI^bP'\)
for any fixed \(b\) by increasing one common truncation \(N\).
Indeed for \(f\in C\)
\[
      \beta(\Phi_N f)-\psi(\bar f)\in (X^pv)^{N+1}P'.
\]
A finite number of fixed Laurent denominators costs only
a fixed number of powers of \(I\). This also gives arbitrarily
small errors on inverting perturbed monomials times units,
by dividing through by the unperturbed element first.

For the generators defining \(X^{M'}\), coefficient transcendence
basis, polynomial parameters and each \(y_p^s\) with nonzero
centre, use rational quotients \(\bar f/\bar g\) from \(A_s\)
with \(\bar g\) monomial times a unit. This is possible by
normality and the coefficient rationality argument of
Proposition~\ref{gl:folmodel}. Lift to \(f,g\in D\) and take
\(\Phi_N f/\Phi_N g\in K\) by preservation of the grading.
Reduction modulo \(v\) after inverting \(I\) recovers the
original entries and hence preserves the required algebraic
independences. The power generators are themselves Laurent
monomials times units by the adjugate argument. In each
monomial equation take the \(M'\)-th root congruent to one
of the ratio of new and old right sides. Multiplication by
it gives \(\widetilde X_j\) algebraic over \(K\), with the
same value and parameter ideal. Lift \(\ell\) over the new
coefficient basis by a separable primitive polynomial with
the specified simple residue root. This gives a coefficient
field \(\widetilde\ell\) including \(\mu_{M'}\), since the
residues of the basis stay independent. Write the image of
\(b_i\) as \(s_iX^{b'_i}\) times a unit and take
\(\widetilde s_i=b_i/\widetilde X^{b'_i}\).

For \(u_p^s X^{r_p}=y_p^s-c_p^s\) with nonzero centre,
lift the centre polynomial on its independent parameters,
preserving irreducibility. For each old root \(a_0\)
and the lifted polynomial \(G_1\), \(G_1(a_0)\) is arbitrarily
small, and \(G_1'(a_0)\) is a fixed Laurent monomial times a
unit by the old leading coefficient and differences. Higher
Taylor coefficients have fixed lower bounds in powers of \(I\).
Take \(B'=(\prod X_j)^b\) with \(b\) large enough to clear
higher denominators in
\[
              G_1(a_0+B'T)/(B' G_1'(a_0)).
\]
Increasing \(N\) gives an integral polynomial with linear
coefficient one and arbitrarily small constant. Its simple
root in the maximal ideal is divisible by the constant
term by factoring \(T\) from the remaining terms. All roots
therefore lift with arbitrary precision in \(P'[1/\prod X_j]\).
Their differences and the leading coefficient change by unit
factors, retaining comparability. The new coordinate
\((\widetilde y_p-\widetilde c_p)/\widetilde X^{r_p}\)
differs from \(u_p^s\) by an arbitrarily small error.

For centre zero one cannot simply lift the rational coefficient
of \(y_p^s=k_p d^\alpha\), since its denominator may be
uncontrolled. Use instead
\[
    y_p^s\eta^{-\alpha}= k_p\bar a_\sigma^\alpha
                  =\bar f/\bar g,\qquad \bar f\in S,\quad
                  \bar g\in A_s .
\]
Start with the admissible quotient for \(y_p^s\) and multiply
both entries by a product of listed numerators and denominators
of \(\eta_i^M\) clearing integrality after multiplying the
numerator by \(\eta^{-\alpha}\). The numerator lies in
\(K_s(\bar a)\), hence in \(S\), and the denominator is still
monomial times a unit. Lift \(\bar f\) homogeneously in \(C\)
in the degree of \(a_\sigma^\alpha\), and \(\bar g\) in \(D\).
Take
\[
         \widetilde y_p=
         \frac{\Phi_N f}{\Phi_N g}\frac{b^\alpha}{a_\sigma^\alpha}
                        \in K b^\alpha .
\]
The first factor approximates \(k_p\bar a_\sigma^\alpha\)
up to the root of unity of the twist. The second is a unit
times an old Laurent monomial. Thus for a fixed exponent \(j_p\)
the quotient by \(\widetilde X^{j_p}\) is a unit times
\(u_p^s\) plus an arbitrarily small error. Take this quotient
as the new parameter. Finally use the old transverse numerator
\(y\) for \(c=0\), or \(G(y)\) otherwise. It is \(z\) times
a unit times an old Laurent monomial. Dividing by the
corresponding new monomial including \(X^p\), using
\(\widetilde X\), gives a unit times \(v\) with centre zero.

\emph{Returning from the product.}
The new parameters are algebraic over \(K\) and form a
cotangent basis, since the errors may be taken in \(vI\).
The polynomial local ring over \(\widetilde\ell\) on them
has completion \(P'\), by the isomorphism of associated
graded rings, which also gives independence. Its coordinate
field has transcendence degree \(n\), one more than the
slice coordinate field. The compositum with \(K\) is algebraic
over both. Rond's algebraic power series theorem
\cite[Lemma 2.29, p.~31]{glRond} applies to the field
\(\widetilde\ell\). Thus every series in \(P'\) algebraic
over \(K\) belongs to the embedded henselization \(R'\)
of this polynomial ring. In particular \(R'\) contains
\(R,A,b\), and all the required unit and divisibility
relations descend by applying the same assertion to quotients.
Embed the algebraic field in the fixed closure over
\(\operatorname{Frac}R\). The point extends the old one.
The coefficient residue condition persists since the old
coefficient residues map into the new residue. Strict
positivity of each \(p_j\) preserves the product divisibilities
and the monomial lists, and the value list was imposed on \(Q\).

It remains to check denominators over \(A\).
Proposition~\ref{gl:folmodel} supplies them for every member
of \(D\). In a rational lifted quotient the numerator over
\(A\) representing \(\Phi_N g\) is also monomial times a unit
in the new chart. In the homogeneous construction take
\(w=(\Phi_N f)b^\alpha/a_\sigma^\alpha\).
A power \(g_0^j\) clears the old Laurent factor since every
exponent of \(g_0\) is positive. Then \(w'=g_0^jw\in R\)
is originally homogeneous, so \((w')^m\in D\).
If \((w')^m=f_0/s_0\) over \(A\) as above, \(s_0w'\)
is integral over \(A\). Dividing also by \(g_0^j\Phi_N g\)
gives the required expression. The extra numerator had
such a quotient directly or by polynomial operations.

Finally the Jacobian of \(\beta\) has determinant \(X^p\)
times the nonzero slice determinant. It transports generic
fields over \(\operatorname{Frac}P'\) by the chain rule.
Restriction to \(K\) determines their extensions on the
new algebraic coordinates by separability. In
\eqref{gl:prodsection} the ordinary field becomes
\(X^{-p}\partial_v\), and each constant slice field becomes
\[
               Y_Q-\frac{Y_Q(X^p)}{X^p}\,v\partial_v
\]
where \(Y_Q\) is its rational extension, acting coefficientwise.
These formulas agree on the slice and on \(z\), hence on
the differential basis. The generic span is consequently
generated by \(\partial_v\) and the extension of \(F_s\).
The new boundary ideals in \(P'\) are exactly those of \(X,s\).
Subtract the evaluation on \(v\) times \(\partial_v\) and
intersect with regular logarithmic fields using the flat
kernel comparison for \(Q\to P'\). This gives
\[
                       P'\partial_v\oplus P'T_Q .
\]
No flatness of \(\beta\) is needed. The product passes the
isotropy test as above, and the result descends from the
faithfully flat completion of \(R'\).
\end{proof}
\sectionbreakifneeded
\section{Coordinates adapted to bounded derivations}\label{gl:boundsec}

Once the old parameters are invariant and the residue fields
act continuously, Proposition~\ref{gl:folunbounded} no longer
provides a transverse parameter. A strict discrepancy between
the full and frame orders can still supply one. If instead we
have a common integral frame, the coordinates must work for
all its members at once. We construct the finite-distance
part of the tower in both cases.

Return to \(A=L^a,\Omega,E,C,x,t\) of \S\ref{gl:splitsection}.
The order of an operator is minus the logarithm of its norm.
An order \emph{above} a threshold always means a uniform
positive margin. For algebraically closed \(E\subseteq P\subseteq A\)
write
\[
       \delta_P(f)=\sup_{c\in P}v(f-c).
\]
A block over \(P\) consists of \(z_j\in L\) of finite
breadths \(\beta_j=\delta_P(z_j)\) whose differentials on the
bounded derivations killing \(P\) satisfy
\begin{equation}\label{gl:width}
 -\log\big\|\sum a_j d_P z_j\big\|
            =\min_j(v(a_j)+\beta_j),\qquad a_j\in\Omega.
\end{equation}
For one entry this is the dual norm computation in
Lemma~\ref{gl:foltower}.

The entries are algebraically independent over \(P\) by
differentiation in characteristic zero. In any order, after
adjoining the earlier ones and taking algebraic closure,
the next breadth stays unchanged. Indeed restriction to
the common kernel of earlier differentials has norm the
infimum modulo their span. To extend a functional across
one extra vector choose a representative modulo the subspace
within a factor \(1+\epsilon\) of its distance and give it
value zero. The projection back has norm at most \(1+\epsilon\)
by the ultrametric inequality. Subspaces are closed by
finite dimensionality over a complete field
\cite[Corollary 1.7.5]{glTV}. Let the finitely many factors
tend to one and apply \eqref{gl:width}.

Putting each entry last shows that its partial derivative
on \(P(z)^a\) has order at least \(-\beta_j\), by the linear
factor argument of Lemma~\ref{gl:foltower}. Matching an
initial term in \(E\) makes the inequality pointwise strict.
Thus for \(0\ne G\in P[Z]\) and \(I\ne0\)
\[
            v((\partial^IG)(z))+I\cdot\beta>v(G(z)).
\]
For finitely many such polynomials choose
\(\rho_j\in\Gamma\) close enough to \(\beta_j\) from below
to retain the inequalities. If \(v(z_j-c_j)>\rho_j\),
\(c_j\in P\), Taylor expansion transfers these inequalities
with \(\rho\) to \(c\), with \(v(G(c))=v(G(z))\).
Thus the procedure of Lemma~\ref{gl:folcentres} applies
simultaneously to a block, including the least-degree choice
for each centre over the preceding coordinates. Earlier
entries in the same block are purely transcendental over
that field, preserving irreducibility.

\begin{lemma}[Two choices of blocks]\ResultNode{Two choices of blocks}\label{gl:thick}
There is a finite tower from \(E\) to a dense subfield
obtained by adjoining successive blocks and taking algebraic
closure in \(A\), with either of the following adaptations.
\begin{enumerate}
\item Given finitely many \(H_i=x^{h_i}D_i\) of order at
least zero, \(h_i\in\Gamma\), with \(D_i\) bounded and induced
from \(L\), at each block one has
\[
 \delta_P\Big(H_i(z_j-c_j)-\sum_l A_{ijl}(z_l-c_l)\Big)
                                     >\beta_j+\mu
\]
with \(\mu>0\) fixed for the block and
\(A_{ijl}\in C^\times x^{\beta_j-\beta_l}\) or zero,
necessarily zero if \(\beta_j-\beta_l\notin\Gamma\).
\item Given a bounded \(D\) induced from \(L\) of order
\(\phi<\phi_{\rm fr}\), the order on \(E\), start with
singletons through an entry \(w\) of breadth \(\beta\).
Before \(w\) the order is above \(\phi\). There is
\(g\in A^\times\cap\widehat L\), \(v(g)=\phi+\beta\), such
that on the field through \(w\), \(H=D/g\) differs from
\(\partial_w\) by an operator of order above
\(\theta=-\beta\). In each later block
\(\beta_{j+1}=\beta_j+\theta\) and
\[
       \delta_P\big(H(z_j-c_j)-(z_{j+1}-c_{j+1})\big)
                                      >\beta_j+\theta+\mu ,
\]
with the last forward term zero.
\end{enumerate}
Both estimates hold for every choice of centres in \(P\)
with \(v(z_j-c_j)>\beta_j-\epsilon\) for some fixed
\(\epsilon>0\) at the block.
\end{lemma}
\begin{proof}
At each stage \(P\), maintain for every operator \(H\)
in use an order bound \(\theta\) on \(\Omega\) and a
derivation \(V:P\to P\) with \((H-V)|_P\) of order above
\(\theta\). In the first case put \(\theta=0\). On \(E\)
use the lifts in \(C\) of the residues of the logarithmic
\(x\) and ordinary \(t\) coefficients. The frame norm formula
gives the strict margin.

For the second case add singleton entries of finite breadth
from \(L\) until \(D\) first has order \(\phi\) on the enlarged
field. This occurs by density and finite transcendence
degree. Call the last entry \(w\), and the field before it
\(P_-\). Approximants to elements of \(\widehat L\) in
any of these tower fields can be taken in \(\widehat L\)
by averaging the finite orbit over \(\widehat L\).
Indeed the fields are stable, the embeddings isometric by
\cite[Theorem 6.4]{glAbs}, and the orbit size a unit.
For such an approximant \(c\) close to breadth \(\beta\),
extend \(D|_{P_-}\) to \(U\) with \(Uw=Dc\). This costs
at most \(\beta-v(w-c)\) in order by testing \(w-a\)
for \(a\in P_-\) and factoring. Thus \(U\) still has
order above \(\phi\). Since \(D-U=g\partial_w\) with
\(g=D(w-c)\), and \(\partial_w\) has exact order
\(-\beta\) by testing the same differences, the assertions
at \(w\) follow. Here \(g\) lies in \(A\cap\widehat L\)
by separability and continuity.

Suppose \(P\) is not dense. For \(y\in L\) of finite
breadth \(b\), all sufficiently close \(c\in P\) satisfy
\[
                     \delta_P(H(y-c))\ge b+\theta .
\]
Compare with \(c'\) arbitrarily close to breadth \(b\).
The term \(V(c'-c)\) is in \(P\) and the defect has value
above \(b+\theta\) with fixed margin. This also proves
uniformity in all subsequent strict estimates after decreasing
their margins if necessary.

In the simultaneous case take a maximal orthogonal list
as in \eqref{gl:width}. It is nonempty and finite.
With averaged centres, approximate \(x^{-h_i}H_i(z_j-c_j)\)
in \(\widehat L\) by an element of \(L\) to value above
\(\beta_j-h_i\). Its differential has order at least that
threshold. At equality maximality gives a combination of
the list agreeing to higher order. In any failure of
orthogonality of the augmented list, the new term must
participate at the minimum. Divide by its coefficient.
Multiply back by \(x^{h_i}\), discard terms of higher order
and replace the remaining coefficients by their initial
monomials. These are killed by \(d_P\), so the dual norm
calculation gives the first assertion.

For the second case start with any \(z_0\) of finite
breadth from \(L\). For averaged \(c_j\) approximate
\(H(z_j-c_j)\) by \(z_{j+1}\in L\) to value above
\(\beta_j+\theta\). If its breadth is larger than this
threshold stop before adjoining it. At equality append it
if orthogonality persists. Otherwise after \(q\) entries
the same leading relation has some nonzero coefficients
in \(C^\times x^{(q-l)\theta}\), \(0\le l<q\), forcing
\(\theta\in\Gamma\).

The latter relation is impossible. Extend the defect on
\(P\) to \(\Omega\) with order still above \(\theta\) by
Lemma~\ref{gl:foltower} and subtract it, giving \(H'\)
preserving \(P\). This can be done before the block and
leaves all leading comparisons unchanged for sufficiently
close centres. Then \(\delta=x^{-\theta}H'\) is nonexpanding,
of norm below one on \(E\) by the strict frame bound.
For every \(\lambda\in C^\times\), \(\delta-\lambda\)
is an isometry onto \(\widehat P\) there by
Lemma~\ref{gl:folsyl} applied to the tower field, the
completion of the algebraic closure of a finitely generated
field with this frame. It preserves distance to \(P\)
on \(\Omega\). As in the proof of Lemma~\ref{gl:foltower},
\(\delta\) has no nonzero eigenvalue on the classes of
breadth at least \(\beta_0\) modulo those of larger breadth.
It acts \(C\)-linearly since derivatives on \(C\) are small,
using representatives arbitrarily near that breadth.
The classes of \(x^{-j\theta}z_j\) are independent by
\eqref{gl:width}. The action moves each to the next and
the last to the asserted nonzero combination, since the
logarithmic derivatives of the monomials are small too.
Such a companion matrix has a nonzero eigenvalue over
\(C\), a contradiction. Finite dimension forces termination.

To propagate the hypothesis to \(P(z)^a\), give \(V\) on
each \(z_j-c_j\) the indicated linear combination plus an
element of \(P\) approximating the remainder to value above
\(\beta_j+\theta+\mu\). The old defect extends killing
these differences at total cost at most
\(\sum_j(\beta_j-v(z_j-c_j))\) by the singleton estimate,
since preceding entries preserve breadth. Choose the sum
below the old margin. What remains is a combination of
the partials with coefficients of values above
\(\beta_j+\theta+\mu\), hence of order above \(\theta\).
This proves the step. Transcendence degree forces a dense
stage.
\end{proof}

\subsection{Cancellation before the centres are known}

The radii and centres of an upper block must already be
chosen when a lower centre is selected. An estimate on the
value of a new sum therefore cannot simply be added to the
upper prescriptions.

\begin{lemma}[Finite placement]\ResultNode{Finite placement}\label{gl:placement}
Fix \(P\) at a tower stage, finitely many \(f_l\in A\),
\(N\ge1\) and \(\nu>0\). For
\(r=\sum b_l f_l\), \(b_l\in P\), \(a\in\Gamma\),
assume one fixed lower bound on all \(v(b_l)-a\).
Finite prescriptions on \(A\) can be made before choosing
the \(b_l\), followed for any finite selection by prescriptions
on \(P\), then exponent conditions, to ensure
\[
    v(r)>a,\qquad\delta_P(r)>a+\nu
       \quad\Longrightarrow\quad x^{-a}r\in\mathfrak m^N
\]
in the final chart. The exponents may be chosen last.
\end{lemma}
\begin{proof}
Over \(\widehat P\) take a basis of the span of \(1,f_l\)
starting with \(1\), with entries in \(A\), in which each
term has value at least the value of the sum minus \(\nu/3\).
Use the projection estimate preceding Lemma~\ref{gl:thick}
successively, taking near-best approximants with coefficients
in \(P\) by density and product loss below \(\exp(\nu/3)\).
Approximate the expansion coefficients of each \(f_l\)
over \(P\) so that the resulting fixed error multiplied by
\(b_l\) has value above \(a+\nu\), possible by the relative
bound. Prescribe the errors and basis entries in the upper
field. Subtracting a \(P\)-approximant to \(r\) to value
above \(a+\nu\) shows that every nonconstant basis term,
after collection, has value above \(a\). Hence so does the
remaining constant term. Prescribe the collected coefficients
in \(P\), and for every nonzero product of value \(d>a\)
put \((d-a)/N\) on the positive list. Each scaled term then
lies in \(\mathfrak m^N\).
\end{proof}

\begin{proposition}[The finite coordinates]\ResultNode{The finite coordinates}\label{gl:finiteblocks}
In the first case of Lemma~\ref{gl:thick} the logarithmic
frame coefficients and the ordinary \(H_i t_l\) are regular,
and \(H_i u_j\in\mathfrak m\) on the finite blocks. In
the second case the same holds for \(x^{-\gamma}D\) with
\(\gamma\in\Gamma\) arbitrarily close to \(\phi\) from
above, except that the derivative of \(u_w\) is a unit.
One may bound \(\gamma-\phi\) further after treating
all blocks above \(w\).
\end{proposition}
\begin{proof}
Prescribe the original frame coefficients at the top.
New logarithmic coefficients are rational linear combinations.
In the second case keep \(\gamma<\phi_{\rm fr}\), so their
reductions and the ordinary frame reductions vanish.
Each earlier partial derivative is bounded on the field
where a centre is chosen, by the singleton estimates with
finite breadth. The centre values are bounded below.
Thus the derivatives of the centres are sums of fixed
derivatives of the preceding coordinates times lower-field
coefficients with uniformly bounded losses. Lemma~\ref{gl:placement}
applies with lists fixed before all chart choices.

In the first case take gaps \(\beta_j-\rho_j>0\) equal
within each class modulo \(\Gamma\) in a block. Then the
leading terms divided by \(x^{\rho_j}\) become constant
multiples of \(u_l\). The remainder has value above \(\rho_j\)
by the order and centre bounds, and a fixed extra breadth
margin by the lemma on blocks. Apply finite placement with
\(N=2\). The correction \(-u_j H_i(x^{\rho_j})/x^{\rho_j}\)
vanishes on reduction.

In the second case put
\(\gamma=v(g)-\rho_w\), \(d=\gamma-\phi=\beta-\rho_w>0\).
Above \(w\) choose small positive gaps strictly decreasing
along each block. Then \(\rho_{j+1}-\rho_j>\theta\).
The remainder has value above \(\rho_j+\theta\) and fixed
extra breadth margin. Choose \(d\) small enough to preserve
the strict inequalities and half the margins after adding
\(d\) to the thresholds. The new thresholds
\(a_j=\rho_j+\theta+d=\rho_j+\gamma-v(g)\) belong to
\(\Gamma\). Division by \(x^{a_j}\) puts the remainder
in \(\mathfrak m^2\) and the forward term in
\(x^{\rho_{j+1}-a_j}u_{j+1}\) when present. The remaining
factor \(g/x^{v(g)}\) is a prescribed unit.

At \(w\), \(D(w-c_w)-g\) has value above \(v(g)\) with
a uniform margin for sufficiently close centres, by the
operator estimate through \(w\). Its breadth is at least
its value. Finite placement leaves the same unit on
reduction. Before \(w\) the fixed excess of order above
\(\phi\) gives the margins at \(\rho_j+\gamma\) directly
for \(d\) less than half that excess. Denominator corrections
again vanish on reduction.
\end{proof}
\sectionbreakifneeded
\section{Prescribing the first normal action}\label{gl:densesec}

Let \(y\) comprise the frame \(x,t\) and the finite blocks of
Lemma~\ref{gl:thick}, \(P=k(y)^a\) the dense last field,
and complete \(y\) by \(d\in L^n\) to a transcendence basis.
The partials in \(y_l\) on \(P\) extend continuously to
bounded \(U_l\) on \(\Omega\) by the finite-block estimates.
They form a basis of bounded derivations since restriction
to the dense field determines one. Write \(\partial_q\)
for the algebraic partial in \(d_q\), fixing \(y\) and
the remaining \(d\)'s. A basis of \(N_1\) is
\[
 \omega_j=\mathrm d d_j-\sum_l (U_l d_j)\,\mathrm d y_l .
\]
Indeed these forms annihilate the \(U_l\) and are dual
to the \(\partial_q\) on their span. For bounded \(H\)
preserving \(A\), evaluation of the Lie derivative on
\(\partial_q\) gives the connection matrix
\begin{equation}\label{gl:densematrix}
      B_{jq}(H)=\partial_q(Hd_j)
                        -\sum_l(U_l d_j)\partial_q(Hy_l).
\end{equation}
The partials \(U_l\) need not preserve \(A\), but they commute
with isometric conjugations over \(\widehat L\), first by
uniqueness on \(P\), then by continuity. Their values on
\(d_j\) lie in \(\widehat L\), since any fixed element
can be approximated by elements of \(A\) followed by finite
orbit averaging. Thus for fields from \(L\) the matrices
are over \(\widehat L\). Changes of such coordinate bases
are over that field too, by evaluation on the new partials.

\begin{theorem}[Density of finite jets]\ResultNode{Density of finite jets}\label{gl:densejets}
For every \(r\ge0\) the map
\[
 J_r:L\longrightarrow\widehat L[Z_1,\ldots,Z_n]/(Z)^{r+1},
 \qquad f\longmapsto\sum_{|I|\le r}(\partial^If/I!)Z^I
\]
has dense image in the coefficient topology. Consequently
any basis change of the \(\omega_j\) over \(\widehat L\)
can be approximated arbitrarily closely by replacing \(d\)
by a new complementary list of arbitrarily large values in
\(L\), keeping \(y\). The resulting connection matrices
approximate the desired ones simultaneously for finitely
many bounded fields, also after fixed monomial row scalings.
\end{theorem}
\begin{proof}
Fix one \(d_j\). For \(a\in\Gamma\) large choose \(c\in P\)
of least degree over \(k(y)\) with \(v(d_j-c)>a\).
By Lemma~\ref{gl:folcentres} all other conjugates satisfy
\(v(c-c')\le a\). For the Newton map \(N\) of its minimal
polynomial, set \(h=x^a\) and \(S(z)=\sum_{c'\ne c}(z-c')^{-1}\).
Then
\[
       \frac{N(c+hV)-c}{h}
       =\frac{V^2hS(c+hV)}{1+VhS(c+hV)} .
\]
The series \(hS(c+hV)\) has integral coefficients. Thus the
\(m\)-th iterate in \(V\) is integral of order at least \(2^m\).
For \(0\le i\le r<2^m\) the \(i\)-th Taylor coefficient of
\(N^m(z)-c\) at \(d_j\) has value at least
\[
             (1-i)a+(2^m-i)\bigl(v(d_j-c)-a\bigr).
\]
This follows by substitution at positive valuation in the
scalar series. No continuity of \(\partial_j\) is assumed.
First enlarge \(a\), then \(m\). We obtain \(q_j=d_j-N^m(d_j)\)
in \(L\) with \(J_r(q_j)\) arbitrarily close to \(Z_j\).

The homomorphism \(J_r\) is multiplicative by Leibniz.
Approximate a target by \(\sum J_r(b_I)Z^I\), \(b_I\in L\),
in increasing order of degree. Each choice only corrects
the remaining coefficient at its own index and alters higher
terms. With those choices fixed approximate this sum by
\(J_r(\sum b_Iq^I)\). This proves density. Now prescribe
the constant and linear coefficients of each new \(d'_j\).
The Jacobian \((\partial_qd'_j)\) is exactly the required
change of normal basis, and invertibility gives independence
over \(P\) by separability. For a basis change \(T\), the
matrix \((H(T)+TB(H))T^{-1}\) varies continuously by
boundedness, giving the last assertion.
\end{proof}

\subsection{The uniform Taylor estimate}

Fix weights \(\lambda_j\in\Gamma\). With the new dense
variables again called \(d\), put
\[
   \rho_j=M-\lambda_j,\qquad
   V_j=(d_j-c_j)/x^{\rho_j},\qquad
   \Delta_j=x^{\rho_j}V_j ,
\]
where \(M\in\Gamma\) is large, \(c_j\in P\) and
\(v(d_j-c_j)>\rho_j\). The finite prescriptions of
Lemma~\ref{gl:folcentres} work unchanged since they use
only a large lower bound on the scales.

\begin{lemma}\ResultNode{Lemma}\label{gl:uniformjet}
For each fixed \(r\ge1\) and finite list \(f\in A\)
there are constants \(C_r\in\Gamma\) independent of
\(M,c\) and coefficients \(b_{f,I}\in P\) such that
\[
 \begin{aligned}
 f-\sum_{|I|\le r}b_{f,I}\Delta^I
           &\in x^{(r+1)M-C_r}(V)^{r+1},\\
 v(\partial^If/I!-b_{f,I})&\ge M-C_r \qquad(|I|\le r).
 \end{aligned}
\]
After choosing \(c\) only finite prescriptions on \(P\) and
on exponents are required.
\end{lemma}
\begin{proof}
Take \(F\in P[Z,W]\) with \(F(d,f)=0\), \(F_W(d,f)\ne0\).
Polynomial expansion gives \(v(F(c,f))\ge M-C\) and
\(F_W(c,f)\) of fixed finite value for large \(M\).
There is a root \(a_f\in P\) of \(F(c,W)\) with
\(v(f-a_f)\ge M-C'\). Unless \(f\) itself is a root,
take the logarithmic derivative \(F_W/F\) there, a sum
of reciprocals of the differences with multiplicity.
Choose \(s=M-C''\) with \(C''\) fixed sufficiently large.
Divide \(F(c+\Delta,a_f+x^s W)\) by \(x^s F_W(c,a_f)\).
The linear \(W\)-coefficient is one, the linear \(V\)
coefficients integral, and all terms of degree at least
two have positive coefficient value for large \(M\).
Impose these comparisons in the chart. Simple-root lifting
gives \((f-a_f)/x^s\in(V)\), by uniqueness at positive value
and uniqueness modulo \((V)\).

Solve \(F(c+\Delta,B)=0\) through degree \(r\) starting
with \(a_f\), dividing the negative residual at each degree
by \(F_W(c,a_f)\). These coefficients are rational expressions
in \(c,a_f\) with denominators powers of that derivative.
They have fixed lower bounds. At \(d,f\) the same expressions
give the jets by Leibniz, proving the coefficient estimate by
subtraction. The normalized residual \(F(c+\Delta,B)/F_W(c,a_f)\)
has only terms of degree at least \(r+1\) in \(\Delta\), hence
belongs to the required ideal by finite prescriptions.
The difference quotient in \(W\) between \(B\) and \(f\)
divided by \(F_W(c,a_f)\) is a unit. Indeed expansion about
\(c,a_f\) gives one plus terms involving \(\Delta,B-a_f\)
or \(f-a_f\), whose monomial factors absorb all fixed losses.
Divide by that unit.
\end{proof}

\begin{proposition}[The dense coordinates]\ResultNode{The dense coordinates}\label{gl:densechart}
In the simultaneous case of Proposition~\ref{gl:finiteblocks},
suppose a basis over \(\widehat L\) scaled in row \(j\)
by \(x^{\lambda_j}\) gives integral matrices \(B^{\rm ad}\)
on \(N_1\) for each field \(X=H_i\). The chart can be
chosen with all \(X\) regular logarithmic and preserving
the maximal ideal, and
\begin{equation}\label{gl:denseaction}
 XV_j\equiv\sum_q\overline{\bigl(B^{\rm ad}(X)
              -\ell_M(X)\operatorname{Id}\bigr)_{jq}} V_q
                                 \pmod{\mathfrak m^2},
 \qquad \ell_a(X)=X(x^a)/x^a .
\end{equation}
Read residues in the valuation residue field. In the strict
case assume the same type of basis for \(D\) with all entries
of value above \(\phi\). The formula holds for
\(X=x^{-\gamma}D\), retaining the unit derivative on \(u_w\)
in place of preservation of the maximal ideal. The choice of
\(\gamma\) may still approach \(\phi\) from above. In both
cases the least-degree centre conditions are retained.
\end{proposition}
\begin{proof}
Omit the argument for an empty dense block. Apply
Theorem~\ref{gl:densejets} preserving the matrix residues
in the first case and a fixed strict margin in the second.
Write \(X=x^{-\gamma}H\), taking \(\gamma=0\) in the first
case and \(H=D\) in the second. Under row scaling the matrix
of \(H\) is
\[
 \big(x^{\lambda_j-\lambda_q}B_{jq}(H)
                   +\delta_{jq}\ell_{\lambda_j}(H)\big)_{jq}.
\]
By the frame bound the first summands are integral or have
value above \(\phi\), respectively.

Use Lemma~\ref{gl:uniformjet} at order one on \(Hd_j,Hy_l\)
and form
\[
        G_j=Hd_j-\sum_l(U_l c_j)Hy_l=H(d_j-c_j).
\]
Its linear coefficients before scaling differ from
\eqref{gl:densematrix} by terms of value at least \(M-C\)
uniformly, by boundedness of the \(U_l\) and \(U_l c_j\in P\).
Prescribe these factors below. The remainder is still in
\(x^{2M-C'}(V)^2\) for fixed \(C'\). Division by
\(x^{\rho_j+\gamma}\) therefore gives linear coefficients
with the required residues before the logarithmic correction,
and a remainder in \(\mathfrak m^2\) for large \(M\),
uniformly for the small allowed deviations of \(\gamma\).

The constant term after division has positive value.
Indeed \(v(G_j)>\rho_j+\gamma\), imposing in the strict case
\[
           \gamma-\phi<\min_j\bigl(v(d_j-c_j)-\rho_j\bigr)
\]
\emph{after} choosing the dense centres. All other terms
have positive value at the point. Prescribe the unscaled
constant below and half its positive excess at the exponent
step to put the normalized constant in \(\mathfrak m^2\).
The correction \(-\ell_{\rho_j}(X)V_j\) gives
\eqref{gl:denseaction}. The finite-block requirements were
fixed at the top before \(M\), and all further constraints
on \(\gamma\) are allowed by Proposition~\ref{gl:finiteblocks}.
Regularity on all coordinates gives a regular field by the
separable coefficient extension and henselization.
\end{proof}

Theorem~\ref{gl:folbasis} provides precisely the simultaneous
basis used here. For the strict vector of
Lemma~\ref{gl:foldesc}, take a cyclic basis over \(\widehat L\)
for the nonzero anchor \(D\) using \cite[Theorem 2]{glKatz}
as in Proposition~\ref{gl:folgauge}. This is possible by
\eqref{gl:densematrix}. Its slope exceeds \(\phi\).
Choose \(s_0\in\Gamma\) between \(\phi\) and both the slope
and the frame order. Scaling the \(j\)-th iterate by
\(x^{-js_0}\) gives forward entries of value \(s_0\),
last-row entries above \(s_0\) before diagonal correction,
and diagonal corrections above \(s_0\). Thus the strict
hypothesis holds, with no choice needed on the zero module.

\subsection{A single rational line}

\begin{theorem}\ResultNode{Theorem}\label{gl:linechart}
For \(0\ne D_*\in\operatorname{Der}_k L\), take \(a\) a
frame coefficient of maximum norm, or \(1\) if all vanish.
There is a chart with \(a\) a Laurent monomial times a unit
and \(\gamma\in\Gamma\) in its lattice for which
\(x^{-\gamma}D_*/a\) is logarithmic along the value
parameters and nonsingular or has nonnilpotent linear part.
The unshifted entries may be fixed first. At each stage
one may prescribe finitely many integral elements of its
field in its own chart, coefficient constants from \(C\),
exponents in the lattice and positive exponents as monomials
in the maximal ideal, depending on all higher choices.
At the bottom the lists may also depend on \(\gamma\).
\end{theorem}
\begin{proof}
The zero-coefficient convention in \cite[\S7.4]{glFol}
is necessary. On the factorial-series field \(k(x,u)\)
of \S\ref{gl:modelsec} with the restricted \(x\)-adic
valuation, \(x\) alone is a frame and \(\partial_u x=0\).

Put \(D=D_*/a\) and prescribe \(a\) at the top. If unbounded,
the dense calculation of Proposition~\ref{gl:folunbounded}
with no old normal parameters gives a unit derivative with
\(\gamma=e-M\) in its notation. Otherwise let
\(b=\phi_{\rm fr}\in\{0,+\infty\}\). Take a cyclic basis
of \(N_1\) as above and let \(s\) be its slope, infinite
on the zero module. This can be done before fixing the
tower since changes of coordinates are over \(\widehat L\).
For a relation \(\nabla_D^n e=-\sum_{j<n}\alpha_j\nabla_D^j e\),
scale the iterates by \(x^{-js_0}\), \(s_0\le s\).
For \(x^{-s_0}D\) the forward entries are one, the last
row entries \(-x^{-(n-j)s_0}\alpha_j\) before the diagonal
corrections \(-j\ell_{s_0}(x^{-s_0}D)\).

If \(s<\phi\) or \(s=\phi<b\), take \(\gamma=s_0=s\).
The simultaneous construction applies to that one rescaled
field. All logarithmic corrections vanish on reduction.
A last row entry survives since the slope is attained, so
the companion matrix on the stable dense subspace has a
nonzero characteristic coefficient below the leading term.
If \(\phi=b\le s\), use \(\gamma=s_0=0\). A unit derivative
of a \(t_l\) suffices. Otherwise the invertible rational
change of monomial basis retains some nonzero logarithmic
residue, giving a nonzero cotangent eigenvalue. Finally
if \(\phi<\min(s,b)\), choose \(s_0\) strictly between
these bounds and use the strict case of
Proposition~\ref{gl:densechart}. All three constructions
use the descending order of prescriptions just proved.
\end{proof}
\sectionbreakifneeded
\section{Saturation of a candidate basis}\label{gl:satsec}

A list of independent logarithmic fields can be involutive
and still generate a proper submodule of the regular fields
in its span. The two kinds of height-one primes in a rational
chart admit different tests. Away from the value parameters
we recover the old coefficient equations. Along a value
parameter a pole would give a nonzero isotropy class acting
trivially.

\begin{theorem}\ResultNode{Theorem}\label{gl:folsat}
Return to the affine model \(A\) and place of
\S\ref{gl:folplace}, with \(X_i\) a basis of the logarithmic
module on \(B\). One additional \(s\in A\setminus\mathfrak q\)
on the monomial list suffices for the following implication
on any rational chart. Suppose \(Y=HX\) with
\(H\in\operatorname{GL}_\rho(R[1/\prod x_j])\), the \(Y_i\)
are logarithmic along \(x,\sigma\), and their \(R\)-span is
involutive and strongly good at the origin. They then form
a basis of the full logarithmic module of the foliation on
\(R\).
\end{theorem}
\begin{proof}
The \(X_i\) span generically by clearing denominators, and
independence persists on separable algebraic extension.
For a regular logarithmic field \(Z\) in their generic span,
test the unique coefficients in the \(Y_i\) at height one,
using normality \cite[\stacks{031T}]{Stacks}.

Let \(C\) be the finite normalization of \(A\) in \(K(b)\),
contained in \(R\), and take \(s_0\notin\mathfrak q\) putting
\(b\) in \(C[1/s_0]\). Test a rational field by its values
on algebra generators of that ring together with the
logarithmic evaluations on \(b\). These tests persist upon
localization by the quotient rule. The columns for \(X_i\)
are independent and regular after inverting another factor
outside \(\mathfrak q\). The integral solutions of the
cleared equations of their generic span are a finite module
and agree with the column span after passage to \(B\).
Kill the finite quotient by one more such factor. Let \(s\)
be the product.

For a height-one prime \(\mathfrak p\) avoiding all \(x_j\),
write \(\mathfrak r\) for its contraction to \(C[1/s]\).
Then
\(\operatorname{trdeg}_k\kappa(\mathfrak p)
=\operatorname{trdeg}_k K-1\).
Indeed the contraction to the polynomial local ring has
height at most one by flatness and is nonzero by algebraicity
of the generic extension, and the residue extension is
algebraic by ind-\'etaleness. Moreover \(\kappa(\mathfrak p)\)
is algebraic over \(\kappa(\mathfrak r)\). Each admissible
quotient reduces algebraically since its denominator is
invertible there. This gives the coefficient basis and the
power generators, the latter units at \(\mathfrak p\) by
the square matrix argument of Proposition~\ref{gl:folmodel}.
The power equations now give \(x,\sigma\). Each centre
is regular there by its equation with \(u\), and reduces
algebraically since its polynomial leading coefficient is a
unit there. This gives \(u\) and hence the assertion.
The dimension formula yields \(\operatorname{ht}\mathfrak r\le1\).

Thus \(R_{\mathfrak p}\) is flat over the field or discrete
valuation ring \(C_{\mathfrak r}\) by torsion freeness.
The column kernel comparison persists by flatness. The
tests on \(Z\) are regular there, including the logarithmic
tests by \(b_i=\sigma_i x^{e_i}\). So its coefficients
in the \(X_i\), then in the \(Y_i\), are regular there.

For \(\mathfrak p=(x_*)\) a pole would give
\[
          x_*^b hZ=\sum_j a_jY_j,\qquad b\ge1,\quad
          h\notin(x_*),\qquad a_j\in R,\quad
          a_{j_0}\notin(x_*) .
\]
Descend this identity to a pointed local \'etale stage
of the henselization. It suffices to descend values on the
parameters and coefficient transcendence basis, their
logarithmic quotients, the bracket coefficients and the
finite relations on those differential generators.
The descended span is still free by independence upstairs,
involutive, and strongly good at the origin, since evaluation,
residue and the action on first jets agree. Spread the
fields and relations on a smooth affine neighbourhood.
By Theorem~\ref{gl:folopen} the span is strongly good at
\((x_*)\) there. The right side gives a nonzero fibre class.
Its values lie in \((x_*)\) and its value on \(x_*\) in
\((x_*^2)\) by logarithmicity of \(Z\). This yields a
nonzero isotropy class acting by zero on the entire cotangent
line, a contradiction.
\end{proof}

The matrix condition is finite in the applications. Lift
an invertible residue matrix over \(L\) to \(O\) and include
denominators for it and its inverse. After inverting the
value parameters these matrices and every monomial row
scaling are invertible.

\begin{lemma}[Taylor test over a transcendental residue]\ResultNode{Taylor test over a transcendental residue}\label{gl:taysat}
The monomial-prime argument also works with the formal
coefficient test of Proposition~\ref{gl:folcoeff}, even
when the fields act nontrivially on the coefficients.
\end{lemma}
\begin{proof}
Write \(z=(x,\sigma,u)\). With \(k'=\overline\kappa\) use
\[
     R\longrightarrow k'[[Z,T]],\qquad
                  z_i\mapsto Z_i,\qquad t_j\mapsto t_j+T_j .
\]
Lift a separable primitive coefficient root and then extend
by henselization. Setting \(T=0\) gives the completion
embedding after extending coefficients. Thus the map is
injective and detects divisibility by \(x_*\) by faithful
flatness. Extend each field by its given values on \(z,t\)
as values on \(Z,T\), killing \(k'\). The extensions agree
on the image by unique \'etale lifting and respect brackets
by checking the coordinates.

The evaluation matrix extends by scalars. Inside the new
annihilator of evaluations the old invariant cotangent
space is the intersection with the \(Z\)-span. It is stable
with its old action, since a singular combination takes the
\(z_i\) into \((z)\), giving no pure \(T\) linear term.
A lifted basis of residue relations spans all new relations.
Thus the extended free span is strongly good. Specializing
\(T=0\) at the start could have lost coefficient directions.

In the displayed pole identity choose a nonzero term of
degree \(d\) independent of \(Z_*\) in the image of
\(a_{j_0}\). Give \(Z_*\) weight \(d+2\), all others weight
one. Least weight is a valuation by multiplication of
initial polynomials. The logarithmic field \(hZ\) loses at
most one in this valuation since every ordinary variable
has weight one. Multiply by one such variable if present,
and by one otherwise. This gives a nondecreasing field
with coefficient of value at most \(1+d-b(d+2)<0\),
contradicting Proposition~\ref{gl:folcoeff} and the ordinary
evaluations in its split basis.
\end{proof}
\sectionbreakifneeded
\section{Lifting both normal actions}\label{gl:liftsec}

The common lattice of Theorem~\ref{gl:folbasis} controls
a bracket after cancellation, and the two normal matrices
modulo different ideals. The outstanding question is whether
one choice of parameters retains all three controls.
Separate the old boundary from the other old parameters by
one more large power of a monomial.

\begin{theorem}\ResultNode{Theorem}\label{gl:follift}
In the setting of \S\ref{gl:folplace} let the homogeneous
basis \(X\) on \(B\) preserve its maximal ideal and have
bounded residue actions. Keep the three prescriptions of
Proposition~\ref{gl:follists}, including goodness at the
kernel. Then the following assertions hold.
\begin{enumerate}
\item If \(\phi(g)<\tau(g)\) for some \(g\), a degree-zero
field on \(B\) times a Laurent monomial is logarithmic on
such a chart and takes an ordinary parameter to a unit.
Its centre satisfies Lemma~\ref{gl:folcentres}.
\item Otherwise the chart admits logarithmic fields
\(Y=HX\) with \(H\) invertible after inverting \(\prod x'_j\).
They preserve the maximal ideal and their free span is
involutive and strongly good at the origin.
\end{enumerate}
\end{theorem}
\begin{proof}
Use Corollary~\ref{gl:folnormal}. Write bars for passage from
\(B\) to \(L\), and \(\operatorname{res}\) for reduction by
the valuation. Keeping the two operations separate is
essential even for a single entry.

\paragraph{The directions.}
In the second case take \(g_i=x^{h_i}z_i\) from
Theorem~\ref{gl:folbasis}. Lift the coefficients of \(z_i\)
from \(L\) to \(O\) in the given basis. The resulting
\(Z_i\) are homogeneous and form a basis by the determinant
test. With \(D_i\) their residue actions put
\[
 Y_i=x^{h_i}Z_i,\qquad H_i=x^{h_i}D_i.
\]
The first monomial uses the lifted frame. Lift the unscaled
vectors of the second normal basis to homogeneous parameters
\(n_j\) completing \(b\), using graded projection. Denote
the scaled classes by \(x^{\lambda_j}\bar n_j\), here taking
the class in the normal quotient.

In the first case lift the degree-zero direction supplied
by Lemma~\ref{gl:foldesc} to \(Z\) in the same way. Its
anchor \(D\) is nonzero. Use a cyclic basis over \(L\)
on each nonempty homogeneous component of the second
normal space \cite[Theorem 2]{glKatz}. For each relation
\(\nabla^q e=-\sum_{j<q}a_j\nabla^j e\),
Proposition~\ref{gl:folgauge} gives
\[
                  v(a_j)>(q-j)\phi(D).
\]
Take these unscaled iterates for the parameter lifts.
In Proposition~\ref{gl:densechart} take \(\gamma>\phi(D)\)
below all the slopes \(v(a_j)/(q-j)\) and below \(\eta\).
Use \(h=-\gamma,\ \lambda_j=-j\gamma\) in each block,
numbering from zero. Thus the unscaled parameters have
already been fixed when \(\gamma\) is chosen.

Use the index \(i\) also for this single direction.
Choose matrices over \(B\) such that
\[
 Z_i n_j=\sum_l C^i_{jl}n_l+\sum_a P^i_{ja}b_a,
 \qquad Z_i b_a=Q^i_a b_a .
\]
In both cases \(x^{h_i}\bar Q^i_a\) and the following
matrices have integral entries.
\[
 B^i_{jl}=x^{h_i+\lambda_j-\lambda_l}\bar C^i_{jl}
                   +\delta_{jl}\ell_{\lambda_j}(H_i).
\]
Indeed these are the boundary forms and scaled second
actions. For the cyclic basis the first summand is one
in forward positions and \(-x^{-(q-l)\gamma}a_l\)
in the last row. The frame bound controls each diagonal
correction separately.

\paragraph{The finite data.}
Use Lemma~\ref{gl:thick} and Proposition~\ref{gl:densechart}
to fix the unshifted basis \(y\), including the changed
dense variables. In the strict case the choice uses the
first normal slope before \(\gamma\). Lift \(y\) to \(O\).
List the entries of \(C,P,Q\), all \(Z_i y_j\), and in
the simultaneous case the transition from \(X\) to \(Z\)
and its inverse. In this latter case write
\([Z_i,Z_j]=\sum_l c^l_{ij} Z_l\) and list also
\[
 W^l_{ij}=c^l_{ij}+\delta_{jl}\ell_{h_j}(Z_i)
                         -\delta_{il}\ell_{h_i}(Z_j).
\]
These are in \(B\) since the frame elements are units there.
Integral brackets give
\(v(x^{h_i+h_j-h_l}\bar W^l_{ij})\ge0\).
It is the sum that must be placed, since the individual
terms can have smaller values.

Use Proposition~\ref{gl:follists} with these data.
Place each nonzero residue and, as the centres are chosen,
place their partial derivatives in the preceding fields.
After Propositions~\ref{gl:finiteblocks} and
\ref{gl:densechart} fix all radii, centres and row weights.
Leave the monomial basis open. Write
\[
 V_j=x^{\lambda_j-M}n_j,\qquad
 \sigma_a=x^{-2M}b_a,\qquad J=(V,\sigma).
\]
For each listed \(f\) we have \(f-\bar f\in x^c JR\)
at any fixed large precision \(c\), by then taking \(M\)
large enough for all \(M-\lambda_j,2M\).
Impose all comparisons below on the final monomial basis,
including membership of the exponents in its lattice.
A strictly positive difference gives a factor in the
maximal ideal \(\mathfrak n\). Thus each of finitely
many Laurent multiples of the error lies in
\(\mathfrak n J\) if \(c\) exceeds the denominator costs.
We verify that those costs are independent of \(M\).

\paragraph{The calculation on the chart.}
For \(u=x^{-\rho}(y_p-c_0)\) one has
\[
 Y_i u=x^{h_i-\rho}
       \left(Z_i y_p-\sum_s(\partial_s c_0)Z_i y_s\right)
                    -u\ell_\rho(Y_i).
\]
Only fixed radii and the placed partials introduce losses.
Each monomial logarithmic derivative is a rational linear
combination of those on the original frame. This includes
\(x'\) and \(x^M\), so only the original frame denominators
occur. Consequently the actions on \(u,t\) and logarithmic
actions on \(x'\) agree with the residue-chart actions
modulo \(\mathfrak n J\). The unit derivative survives in
the strict case. In the other case all ordinary parameters
of that chart stay in \(\mathfrak n\) under differentiation,
with the entire linear action \eqref{gl:denseaction}
unchanged since \(\mathfrak n J\subseteq\mathfrak n^2\).

The remaining formulas are
\[
\begin{aligned}
 Y_i\sigma_a/\sigma_a&=x^{h_i}Q^i_a-\ell_{2M}(Y_i),\\
 Y_iV_j&=\sum_l x^{h_i+\lambda_j-\lambda_l} C^i_{jl}V_l
          -\ell_{M-\lambda_j}(Y_i)V_j\\
 &\hspace{1cm}+\sum_a x^{M+h_i+\lambda_j} P^i_{ja}\sigma_a .
\end{aligned}
\]
The residue bounds on \(Q,C\) give regularity of the
placed terms and all multipliers of their errors are fixed.
Choose \(M\) also making \(M+h_i+\lambda_j\) positive
both alone and after adding any finite
\(v(\bar P^i_{ja})\). The last coefficients then lie in
\(\mathfrak n\). This suffices by separability of the
coefficient field over \(k(t)\) and the differential
basis on the henselization. It proves the first assertion.

In the second case the bracket coefficient at \(Y_l\)
is exactly \(x^{h_i+h_j-h_l}W^l_{ij}\). Its exponent is
fixed, so the same argument puts it in \(R\). The transition
and its inverse are regular with the monomials inverted.
This gives freeness and involutivity.

\paragraph{Geometric isotropy.}
All \(Y_i\) preserve \(\mathfrak n\). Consider a nonzero
singular combination over the algebraic closure of the
residue field of \(R\), embedded in the valuation residue.
Lift its coefficients to \(w_i\) in the algebraic closure
of \(k(t)\) inside \(L^a\), which has trivial valuation.
Then \(g=\sum_iw_i g_i\) satisfies \(\tau(g)=0\)
and hence \(\phi(g)\ge0\). The entire cotangent space
is invariant. In the order \(x',\sigma\), dense variables,
\(V\), remaining ordinary parameters, the computed rows
give a block triangular matrix. Its first diagonal blocks
are the reductions of
\[
\begin{gathered}
 \ell_{v(x'_j)}(D_g),\qquad b_a(g)-\ell_{2M}(D_g),\\
 B_1^{\rm ad}(g)-\ell_{M_d}(D_g)\operatorname{Id},
 \qquad B_2^{\rm ad}(g)-\ell_M(D_g)\operatorname{Id}.
\end{gathered}
\]
Here \(M_d\) is the common dense scale, and the second
adapted matrices are the \(B^i\) above. The first adapted
matrices are unchanged on reduction by the precision in
Proposition~\ref{gl:densechart}. No assertion on the last
diagonal block is needed.

Singularity implies \(\operatorname{res}(D_g t_j)=0\).
If the frame order vanishes, some monomial diagonal survives
by the frame norm formula and invertibility of the rational
exponent matrix. For positive frame order all monomial
corrections vanish on reduction, so any boundary unit
suffices. There remains \(\eta(g)>0\). Some normalized
trace on a stable piece has value zero. Also
\(v(D_g f)>v(f)\) for \(f\ne0\), by matching its initial
term in the frame field and using \(\phi(g)\ge0\).

Intersect that piece with the adapted lattice of its
normal module, as in \cite[Lemma 4.2]{glFol}.
Normalization on a largest minor gives a basis of
the intersection with independent reductions. The
intersection is stable by integrality on the ambient
lattice. The change of trace is a logarithmic derivative
of a determinant and so has positive value. Hence the
trace on reduction is nonzero since the dimension is a
unit. The reduced inclusion intertwines the actions
because \(D_g\) induces zero on the residue. Thus the
ambient block cannot be nilpotent. This proves strong
goodness.
\end{proof}
\sectionbreakifneeded
\section{The modification at a place}\label{gl:placereturn}

\begin{theorem}[Prescribed rational charts]\ResultNode{Prescribed rational charts}\label{gl:goodplace}
Let \(A,\mathfrak q,K,F,L,B\) and the nontrivial place be
as in \S\ref{gl:folplace}. For every \(P,Q,\Delta\) there
is a rational chart as in \S\ref{gl:slicesec} satisfying the
three prescriptions whose full logarithmic module is free
and strongly good at the closed point. On a normalized
blowup of \(\operatorname{Spec}A\) the local ring at the
centre is \(K\cap R\). It has good Kummer data given by
common powers of \(x',\sigma\). The ideal of the blowup
is generated in \(R\) by a monomial times a unit.
\end{theorem}
\begin{proof}
We prove the chart assertion of \cite[Proposition 3.2]{glFol}
simultaneously for all ranks by induction on the transcendence
degree \(n\) of \(K/k\). Nontriviality forces \(n>0\).
Use the enlarged lists of \S\ref{gl:slicesec}. In ranks
zero and \(n\) apply Proposition~\ref{gl:follists} and the
Euler calculation following it. This includes \(n=1\).

In intermediate rank add the element of Theorem~\ref{gl:folsat}
to \(P\) before choosing a chart. If one homogeneous basis
field moves the maximal ideal or induces an unbounded
residue action, Proposition~\ref{gl:folunbounded} gives
a unit derivative. Otherwise apply Theorem~\ref{gl:follift}.
Its second case gives a basis of the full module by
Theorem~\ref{gl:folsat}. Its first case again supplies a
unit derivative.

In both derivative cases the underlying field is homogeneous,
its scalar lies in the monomial lattice, and the centre of
the distinguished coordinate is zero or satisfies the
conjugate separation bound. Goodness holds at the kernel
by Proposition~\ref{gl:follists}. Thus Theorem~\ref{gl:folslice}
applies with the inductive assertion in dimension \(n-1\)
and rank \(\dim F-1\), including the freedom to enlarge
all three lists. It gives the required assertion at the
closed point.

The \(t_j\) give the coefficient residue condition initially,
and the slice comparison retains it. For the descent, the
power matrix is square with independent value rows. A
nonzero centre has numerator in \(K\) by the lifts to
\(O\), or by the rational lifts in the slice argument.
The clearing factors have been retained throughout.
Proposition~\ref{gl:folmodel} now applies at every maximal
ideal of the normalization with roots of unity and gives
all the remaining assertions.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{gl:placeorders}
For \(N\ge1\) the exponents for \(P,\Delta\) may all be
required to belong to \(N\mathbf Z\), retaining strict
positivity in every coordinate for \(\Delta\). One can
also require \(\mathfrak qR\subseteq(\prod_j x'_j)^N R\).
\end{corollary}
\begin{proof}
Choose \(g\in A\) of finite positive value. Normalize
\(A[\mathfrak q/g^N]\) in \(K\), obtaining \(A'\).
This is finite over the ratio chart
\cite[\stacks{0804}, \stacks{0335}]{Stacks} and unchanged
from \(A\) after inverting \(g\). The place restricts from
\(A[1/g]\), is bounded on \(A'\) by integrality and has
unchanged support local ring. Include \(g\) and the old
clearing factors in \(P\). Request every member of
\(\Delta\) divided by \(N\), together with the positive
values on the enlarged \(P\) divided by \(N\).
Theorem~\ref{gl:goodplace} over \(A'\) gives the exponent
conditions by rational independence, with zero vector for
units. Now \(\mathfrak q R\subseteq g^N R\) and \(g\)
is divisible by the whole product.

To descend directly to \(A\), clear powers of \(g\) in the
chart fractions. For a numerator integral over \(A'\) clear
its monic equation over \(A[1/g]\) to make \(g^j\) times
it integral over \(A\). Increasing \(j\) puts the corresponding
multiple of the denominator in \(A\), still monomial up
to a unit. Degrees are unchanged. Apply
Proposition~\ref{gl:folmodel} over \(A\).
\end{proof}

\begin{theorem}[Uniformization in arbitrary rank]\ResultNode{Uniformization in arbitrary rank}\label{gl:folLU}
For a finitely generated \(k\)-domain \(A_0\) with fraction
field \(K\), finitely many normal affine models containing
\(A_0\), each with fixed Kummer data, suffice for all
valuation rings \(V\) containing \(A_0\). Some such model
lies in \(V\) and its data are good at the centre.
\end{theorem}
\begin{proof}
Start with the normalization \(A\) of \(A_0\) and \(O=K\).
Maintain \(A_0\subseteq A\subseteq V\), \(O\) a localization
at a prime of \(A\) with good data and
\(\mathfrak m_O\subseteq\mathfrak m_V\). If the two
maximal ideals have the same contraction we are done.

Otherwise the image of \(O\cap V\) in \(\kappa(O)\) is a
proper valuation ring. Lift a nonzero class to a unit of
\(O\) and test the lift or its inverse in \(V\).
A member of \(A\cap\mathfrak m_V\) invertible in \(O\)
cannot have its residue inverse in the image since
\(1+\mathfrak m_O\subset V^\times\).
The residue field is finitely generated over the trivially
valued \(k\). Abhyankar's inequality bounds the rational
rank, hence the length of every finite chain of convex
subgroups by the independent elements in its successive
differences \cite[Corollary 2.3.10 and proof of Lemma 2.2.9]{glTV}.
Quotient by the largest proper convex subgroup. This gives
a real valuation by \cite[Lemmas 2.4.8 and 2.2.7]{glTV}.
It is positive on the image of some \(g\in A\) since that
image ring generates \(\kappa(O)\) as a field. Positive
value on \(O\), including infinite value, implies membership
in \(\mathfrak m_V\).

Use Lemma~\ref{gl:folunit} and Theorem~\ref{gl:goodplace}
with \(g\) prescribed. The new centre has good local ring
\(O'\) containing \(A\). Its support localization is \(O\).
Indeed the modification is unchanged at the support since
the blowup ideal has finite value and \(A\) is normal.
Thus \(O'\subset O\), \(\mathfrak m_{O'}\subseteq\mathfrak m_V\)
and \(g\in\mathfrak m_{O'}\setminus\mathfrak m_O\).
In particular \(\dim O'>\dim O\).

Choose affine generators \(a_j\) for a neighbourhood of this
centre over \(A\), including \(1\). A member \(c\) of least
\(V\)-value is a unit in \(O'\), since that value is at most
zero. Normalize \(A[a_j/c]\) in \(K\). It lies in
\(V\cap O'\) by normality. Localization at the new centre
recovers \(c\) from \(1/c\), hence all \(a_j\) and then
\(O'\). This local assertion suffices in
\cite[\S3.3]{glFol}. For instance for \(k[t]\) at
\((t)\) with \(1,t,t+1\) one can choose \(c=t+1\).
The ratio algebra already contains \(1/(t+1)\), which the
old affine algebra lacks. The dimension increase terminates
since all dimensions are bounded by \(\operatorname{trdeg}_k K\).

Finally valuation rings containing \(A_0\) form a closed
subset of \(\{0,1\}^K\) by the finite membership conditions
for rings and the alternative for each inverse.
Corollary~\ref{gl:folspread} gives a neighbourhood of each
such ring on which the same data work. Compactness gives
the assertion.
\end{proof}
\sectionbreakifneeded
\section{Keeping the old roots on a common model}\label{gl:folframe}

We now work over the algebraically closed field of
Theorem~\ref{gl:folgoal}. The local assertion just proved
allows a change of every root by a root of a unit.
Those units need not remain units at the next centre.
The transition from one chart to the next must therefore
remember the quotients of the roots. We record a quotient
by a Cartier divisor and an integer, so that a change of
its local equation costs only an \'etale extension.

Let \(M\to X\) be a normalized blowup supported over \(Z\)
on which the ideal \(\mathfrak a\) of \(Z\) is invertible.
A frame consists of a point \(\xi\) and fixed roots
\(n_i^m=G_i\in K^\times\) on an adapted open \(V_\xi\)
containing it. The radicands are regular there and the
normalization in \(K(n)\) is regular. At every point
upstairs the vanishing roots extend to parameters and the
logarithmic module is free and strongly good. Their union
of zero sets is the support of the boundary
\(\mathfrak a\), and for each root its prime divisors form
one Galois orbit. All roots vanish over \(\xi\). For the
empty frame of roots take \(V_\xi=X\setminus Z\) under the
given isomorphism. Put
\[
 Y=\overline{\{\xi\}}\setminus V_\xi,\qquad
                    \mathfrak b=I_{Y_{\rm red}}.
\]
Then \(Y\) lies over \(Z\). A frame modification is a
normalized blowup with ideal a unit off \(Y\).
Such operations compose, including after replacing \(Y\)
upstairs by a closed subset of its inverse image. Indeed
Lemma~\ref{gl:normal} expresses each as an ordinary blowup
with the same support, and Lemma~\ref{gl:calculus} gives
one ordinary blowup with the required support. Its source
is already normal.

A \emph{list} on an open of a frame modification consists
of Cartier divisors \(D_a\) supported over \(Y\), with
positive orders \(e_a\). Away from the inverse image of
\(Y\) require the open to lie in \(V_\xi\). Locally take
the normalization \(C\) in the field of the fixed roots
and \(h_a^{1/e_a}\), where \(h_a\) are local equations
of \(D_a\), possibly rational. With \(f\) generating the
pullback of \(\mathfrak a\), call the list good if
\[
 T(C,f)\ \text{is projective},\qquad
 \mathcal L_v\subseteq\mathcal O_v T(C,f)
 \quad\text{for divisorial \(v\) centred on \(V(f)\)} .
\]
Here \(T(C,f)\) consists of the regular fields in the
extended foliation preserving \((f)\). Replacing equations
gives a common finite \'etale cover by adjoining roots of
unit ratios. Indeed these are separable unit equations
with invertible derivative, and the required field selects
a component over a normal ring. Proposition~\ref{gl:folrefine}
thus makes goodness independent of the equations. It also
allows adjoining further entries, since all root extensions
are \'etale off the original boundary.

The empty list on the adapted open is good. Logarithmicity
along a unit times a product of powers of distinct parameters
is tangency to each factor, by localization at that prime
and characteristic zero. Apply Theorem~\ref{gl:foldiv}.
Thus lists on an open may always be extended by zero to
its union with \(V_\xi\), since the divisors vanish on
the overlap.

\begin{theorem}[The new frame]\ResultNode{The new frame}\label{gl:newframe}
Take a real seminorm point \(w\) supported at
\(s\in\overline{\{\xi\}}\cap V_\xi\), centred at \(c\in Y\),
normalized by \(v_w(\mathfrak b)=1\).
There is a frame modification with centre \(y\) of \(w\)
strictly specializing from the unchanged lift of \(\xi\).
At \(y\) there is an adapted open \(V_y\) with roots
\[
 x_\ell^{m_1}=P_\ell,\qquad \sigma_i^{m_1}=H_i
 \quad(i\in I),
\]
where \(I\) indexes the old roots vanishing at \(s\).
Off the inverse image of \(Y\) this open maps to \(V_\xi\)
and both families below are units there.
\[
              P_\ell,\qquad Q_i=H_i^m/G_i^{m_1}.
\]
The chart at \(y\) retains arbitrary finite prescriptions
of Theorem~\ref{gl:goodplace} and
\(\mathfrak b_cR\subseteq(\prod x_\ell)R\).
\end{theorem}

\begin{proof}
Work on a normal affine \(A\) about \(c\) with boundary
equation \(f\). Write \(\mathfrak q\) for the prime of \(s\).
Discard the unit roots there by \'etale comparison.
In the normalization at \(s\), \(f\) is a unit times
\(\prod_{i\in I}n_i^{a_i}\) with \(a_i>0\), by testing
height-one primes and using conjugacy. Replace \(n_i\)
by \(n'_i\) with \((n'_i)^m=v_iG_i\),
\(v_i\in A_{\mathfrak q}^\times\), by Lemma~\ref{gl:folunit}.
Then
\[
                 h=f^m/\prod_{i\in I}(v_i G_i)^{a_i}
                           \in A_{\mathfrak q}^\times
\]
by normality, testing both \(h\) and its inverse upstairs.

For generators \(b\) of \(\mathfrak b\) in \(\mathfrak q\)
request divisibility by \(\prod x_\ell\). For every other
generator request both monomiality up to a unit and strict
positivity in every coordinate for its value. There is at
least one of the latter by the choice of \(s,c\).
Choose \(g\notin\mathfrak q\) with \(D(g)\subseteq V_\xi\).
Request monomiality also for \(g\) and the numerators and
denominators of \(h,v_i\), chosen outside \(\mathfrak q\).
Apply Theorem~\ref{gl:goodplace}. Independence of the values
identifies the exponents in the two requests for each \(b\).
This proves divisibility for all \(b\), including after
localization at \(c\), since functions inverted there have
value zero and go to units.

Write \(n'_i=\sigma_i x^{M_i}\) on the chart. Thus
\(f^m=h\prod_i(\sigma_i x^{M_i})^{ma_i}\).
Since \(f\in\mathfrak b\), the orders of \(f^m\) at all
\(x_\ell\) are positive multiples of \(m\). Divide \(f\)
by the resulting monomial with orders divided by \(m\).
The quotient is a unit by normality. This equality of
principal ideals descends to the selected Kummer localization
by faithful flatness in Proposition~\ref{gl:folmodel},
then holds at every point above the centre by conjugacy.

\paragraph{Support of the ideal.}
Write \(O=R\cap K\). Choose a generator \(j\) of the
blowup ideal \(J\) among a generating list that generates
\(JR\), say \(j=u x^\nu\). Take \(d\ge1\) at least every
\(\nu_\ell\). Then
\[
      \mathfrak b^d R\subseteq jR,\qquad
      (J+\mathfrak b^d)/j\subset O.
\]
Extend \(J\) by Lemma~\ref{gl:extension} and add
\(\mathfrak b^d\) globally. The normalized ratio chart
for \(j\) now lies between the old normalized chart and
its localization \(O\), so localizing at the contraction
of the maximal ideal gives exactly \(O\) again. This is
the centre since \(j\) has finite value. Every element
of \(O\) has a denominator in \(A\) monomial up to a unit
in \(R\). In fact clear a common power of \(j\) in the
monic equations for its numerator and localizing denominator
over the ratio chart. The resulting elements belong to
\(A\) by normality and the localizing denominator was a
unit in \(R\).

Spread the good data and the boundary identity by
Corollary~\ref{gl:folspread}, shrinking below the finite
normalization. For each root delete the images of all
branches missing the fibre. The remaining branches are
conjugate since each point of the fibre lies on exactly
one branch for that parameter and the points are conjugate.
This gives adaptation. The centre specializes from the lift
of \(s\) by the valuation ring map, hence from the lift of
\(\xi\), strictly since it lies over \(Y\).

\paragraph{The unit test.}
For \(a=g\) or a chosen numerator or denominator for \(v_i\)
write \(a=u_a x^{e(a)}\). Take \(E_a=1+\sum_\ell e(a)_\ell\).
For each generator \(b\) the ratios
\[
             b^{m_1}/P_\ell,\qquad b^{m_1 E_a}/a^{m_1}
\]
belong to \(R\cap K\). Shrink \(V_y\) to make them regular.
Off the inverse image of \(Y\) some \(b\) is a unit, hence
so are all \(P_\ell,a\). This gives the assertion for the
image by \(g\) and for the quotients by
\(Q_i=v_i^{m_1}\prod_\ell P_\ell^{-m M_{i\ell}}\).
\end{proof}

The supported construction itself works over any
characteristic-zero field. It needs only the local
monomial expression for \(f\), the local root normalization
with unchanged residue, and a reduced closed set in the
boundary missing the support and containing the centre.
Normalize with roots of unity when using conjugacy.

\begin{corollary}[Transport of a list]\ResultNode{Transport of a list}\label{gl:foltransfer}
A modification for the new frame is a modification for the
old one. On its listed open retain the inner list and append
\[
       (\operatorname{div}P_\ell,m_1),\qquad
       (\operatorname{div}Q_i,mm_1).
\]
Together with the original fixed roots this gives a good
outer list whenever the inner list was good.
\end{corollary}
\begin{proof}
The closure of \(y\) maps into \(Y\), so composition applies
and the unit test in Theorem~\ref{gl:newframe} gives the
required support and open condition. The outer field with
the appended roots contains the inner one. The first entries
give \(x_\ell\), and
\((\sigma_i/n_i)^{mm_1}=Q_i\) recovers \(\sigma_i\)
using \(n_i\). All choices differ by constants. Off the
original boundary the outer fixed roots and the additional
roots are roots of units. The larger normalization is
therefore \'etale there over the smaller one. Apply
Proposition~\ref{gl:folrefine}.
\end{proof}
\sectionbreakifneeded
\section{Extending a modification across a good open}\label{gl:folinv}

Suppose an ideal on one open prescribes the next blowup.
On a second open the fields already have the required
divisorial bounds. We can protect these bounds if the
ideal is invariant on the common part, even when invariance
is known only after normalization in a root field.
The extension will use a single power for all charts.

We use the homogeneous formula of Lemma~\ref{gl:normal}.
In a normal affine domain \(A\), write \(\bar I\) for
integral closure. The degree \(d\) in the normalization of
\(A[IT]\) gives \(\overline{I^d}\). Hence
\[
 \overline{(\bar I)^d}=\overline{I^d},
 \qquad \overline{(IC)^d}\cap A=\overline{I^d}
\]
for a finite extension of domains \(A\subset C\), by
integrality of the respective Rees ring extensions.
Integral closure of ideals commutes with \'etale change.
Indeed flatness extends the Rees ring inside the polynomial
ring, and the extended normalization is normal by
\cite[\stacks{033C}]{Stacks}, finite and birational on each
component. Positive powers and integral closure leave the
normalized blowup unchanged by Lemma~\ref{gl:normal}, using
one sufficiently large common exponent.

Seidenberg's theorem \cite[p.~168]{glSeid} applies to all
these affine rings. They contain \(\mathbf Q\) and are
Noetherian, so quasi-integral elements of their fraction
fields are integral. A derivation preserving \(I\) preserves
\(A[IT]\) with \(D(T)=0\), hence preserves the normalization
and therefore every \(\overline{I^d}\).

\begin{lemma}[Invariant modification]\ResultNode{Invariant modification}\label{gl:invbl}
Let an open carry a good list. Suppose \(I\) is supported
over \(Y\) and on its normalized root charts \(C\) the
fields of \(T(C,f)\) preserve \(\overline{IC}\). Then the
list pulls back to a good list on the normalized blowup
of \(I\). Preservation may be checked locally on any good
finite normal cover of an \'etale neighbourhood, \'etale
off the boundary.
\end{lemma}
\begin{proof}
Two such covers admit a common refinement by normalization
in a compositum. Off the boundary use a component of the
\'etale fibre product. By Proposition~\ref{gl:folrefine}
the fields from either side generate on the refinement.
Thus preservation on one side gives preservation of its
extended ideal there by Leibniz, then of its integral closure
by Seidenberg. Contract to the other side. For an \'etale
change downstairs the pulled-back root covers are normal,
and the kernel defining the logarithmic module commutes
with flat \'etale change. Lemma~\ref{gl:follattice} carries
the bound to each component, since the extension of function
fields is finite. At each point upstairs over the given point
there is a point after base change, by nonvanishing of the
tensor product of residue fields. Local faithful flatness and
the \'etale formula for integral closure descend preservation.

The new root chart is the normalized blowup of \(IC\).
Indeed \(C[I/a]\) is integral over \(A[I/a]\) for the same
denominator \(a\), and we normalize both in the same field.
Use \(J=\overline{IC}\) as centre upstairs. On each ordinary
chart the identity
\[
                D(x/b)=D(x)/b-(x/b)D(b)/b,\qquad x,b\in J
\]
lifts every old logarithmic field, and Seidenberg lifts
it to the normalization. It remains logarithmic along \(f\).

In a local basis of the old module, test coefficients of a
new logarithmic field at height one. Off \(V(f)\) the map
is unchanged. Over \(V(f)\) the field preserves the discrete
valuation, by writing \(f\) as a unit times a positive power
of the uniformizer. The old bound gives integral coefficients
there too. By \cite[\stacks{031T}]{Stacks} they are regular.
We obtain the full pullback module. Its divisorial bound
follows at once by taking the old centre of each valuation.
\end{proof}

\begin{lemma}[One exponent on all overlaps]\ResultNode{One exponent on all overlaps}\label{gl:invext}
On a frame modification let \(V\) carry a good list and
let \(I\) be supported over \(Y\) on another open \(W\).
Assume the preservation condition of Lemma~\ref{gl:invbl}
on \(V\cap W\). For some \(d>0\) there is a global ideal
supported over \(Y\) restricting to \(\overline{I^d}\)
on \(W\) whose normalized blowup retains the good list by
pullback over \(V\).
\end{lemma}
\begin{proof}
On finitely many trivializing affines \(A\) of \(V\)
with normalized covers \(C\) take in \(C\) the schematic
closure ideal \(J\) from \(\overline{IC}\) over \(W\),
as in Lemma~\ref{gl:extension}. This ideal is invariant
under the Galois group \(G\) and all the logarithmic
fields, by restriction. It contains a power of
\(\mathfrak b\). On common refinements these ideals agree.
Indeed the refinements are finite \'etale over both sides.
Integral closure commutes with this change, and schematic
closure does also since its kernel can be tested on a
finite collection of principal opens and the change is flat.

Take \(d\) divisible by all integers from one to the largest
group order. The ideals \(A_*=\overline{J^d}\cap A\)
glue by faithful flatness on the common refinements.
On \(V\cap W\) we get exactly \(\overline{I^d}\) by
contraction. Extend from \(V\cup W\) by schematic closure,
which retains a power of \(\mathfrak b\). For empty \(V\)
simply use \(d=1\).

The point of the common exponent is the equality
\[
                        \overline{A_* C}=\overline{J^d}.
\]
For \(b\in J\) the coefficient \(a_i\) of degree
\(|G|-i\) in its orbit polynomial lies in \(A\cap J^i\).
Thus \(a_i^{d/i}\in A_*\) for \(i>0\), making \(a_iT^i\)
integral over \(C[A_*T^d]\). The orbit equation scaled
by \(T\) makes \(bT\) integral over this ring. Taking
degree \(d\) gives \(J^d\subseteq\overline{A_*C}\).
The other inclusion follows by definition. Seidenberg's
theorem now gives the preservation required in
Lemma~\ref{gl:invbl}.
\end{proof}
\sectionbreakifneeded
\section{Improvement with a~free~module~of~derivations}\label{gl:contacts}

Consider a good list on \(U\), a frame modification
\(W\to U\), and the pulled-back list augmented by further
effective entries. Goodness may fail on \(W\).
We want to restore it without sacrificing the invariant
ideal condition of Lemma~\ref{gl:invbl} wherever the
augmented list is already good. To measure the defect
we shall present the new chart over the old one by equations.

\subsection{The contact filtration}

Let \(A\) be a Noetherian \(k\)-algebra and \(E\) a finite
free module acting by derivations, with image closed under
brackets. The ambient ring may be singular, and the action
need not be injective. Use a finitely generated filtration
\(C\), with \(C_c\) generated by products of its generators
\((g,b)\) of total weight at least \(c\), where
\(b\in\mathbf Q_{>0}\) and \(C_c=A\) for \(c\le0\).
A field has degree at most \(d\ge0\) if it takes \(C_c\)
into \(C_{c-d}\) for all \(c\). For \(G\subset E\) the
least enlargement giving these bounds to \(G\) is generated by
\[
             (Z_1\cdots Z_m g,b-md),\qquad
              Z_j\in G,\quad m\ge0,\quad md<b .
\]
Indeed each term is forced and the Leibniz rule suffices
on generators. One need only use generators of \(G\),
since differentiating coefficients leaves shorter words.
For \(d=0\) Noetherianity gives finite generation at the
finitely many generator weights.

At a prime \(P\) call a filtration proper if its positive
ideals are contained in \(P\). Otherwise all levels become
units there by taking powers. For proper \(C\) the least
degree keeping this enlargement proper is
\begin{equation}\label{gl:contactformula}
 d=\max\bigl(\{0\}\cup
  \{b/m:m>0,\ Z_1\cdots Z_m g\notin P\}\bigr).
\end{equation}
Only the shortest successful word on each generator matters.
For positive finite order \(a\) in
\cite[Definitions 4.3.2, 4.5.1 and 4.5.3]{glABTW},
this is the reciprocal degree \(1/a\), with coefficient
weight \(b-m/a\). Here we keep the generated ideals before
integral closure and must compare them for different
successive kernels of evaluation.

Start at \(P\supset R\) for an ideal \(R\) in weight one.
Write \(C^0\) for this filtration. After contacts
\(x_1,\ldots,x_i\) let \(G_i\) consist of the fields
killing them all. Enlarge \(C^i\) for \(G_i\) at the
degree \(\lambda_{i+1}\) of \eqref{gl:contactformula},
obtaining \(C^{i+1}\). Stop after this enlargement if the
degree is zero. Otherwise the maximizing word with its
outermost field removed supplies a contact
\(x_{i+1}\in C^{i+1}_{\lambda_{i+1}}\) whose derivative
by a member of \(G_i\) is a unit at \(P\).
Thus evaluations have full row rank. Locally choose a
basis \(Y_j,\beta_a\) dual on the contacts and spanning
the kernel respectively. There are at most
\(\operatorname{rank}E\) contacts.

\begin{lemma}\ResultNode{Lemma}\label{gl:contact}
The degree sequence padded by zeros and the terminal
filtration at \(P\) are intrinsic. The degrees decrease
weakly from at most one. The bounds \(\lambda_j\) for
\(G_{j-1}\) persist through all later enlargements.
Each field in \(E\) preserving \(R\) preserves every
level of every enlargement.
\end{lemma}
\begin{proof}
Degree one works initially. At a new step the preceding
bound works on the smaller kernel. For \(Z\in G_i\),
\([Y_j,Z]\) kills the contacts, so commuting \(Y_j\)
through a word in \(G_i\) leaves words of the same length
there. The term with \(Y_j\) acting first loses at most
\(\lambda_j\) before the word acts. This preserves its
bound. Decomposition in the adapted basis gives the
earlier kernel bounds.

If \(\Theta\) preserves \(C^i\), the component of
\([\Theta,Z]\) at \(Y_j\) is \(-Z(\Theta x_j)\), of
weight at least \(\lambda_j-d\) in the new filtration,
where \(d=\lambda_{i+1}\). The commutator thus has degree
at most \(d\), including its component in \(G_i\).
Commuting \(\Theta\) through the generating words proves
preservation, also for \(d=0\).

Compare two choices agreeing in degrees and filtration
through step \(i\), writing primes for the second contacts.
In the first enlargement \(H\) at degree \(d\), put
\(J=\{j\le i:\lambda_j>d\}\).
All basis fields except \(Y_j\) for \(j\in J\) have degree
at most \(d\), so evaluate to zero modulo \(P\) on
\(x'_l\) for \(l\in J\). The matrix
\(M=(Y_jx'_l)_{l,j\in J}\) is therefore invertible.
Its entries have weights at least \(\lambda_l-\lambda_j\).
Cofactors give \((M^{-1})_{jl}\in H_{\lambda_j-\lambda_l}\).
Solving these rows for a field of \(G'_i\) puts its
\(Y_j\)-coefficients in \(H_{\lambda_j-d}\).
Thus \(G'_i\) has degree at most \(d\) on \(H\), also
when \(J\) is empty. Minimality and symmetry give equal
next degrees and then equal enlargements by mutual
containment.
\end{proof}

In lexicographic order no infinite strict increase is
possible. With the preceding degrees fixed the available
positive weights lie in \((0,1]\) with bounded denominator.
For finitely many such \(b\) there is no infinite strict
increase among the \(b/m\). Apply this successively in
each coordinate.

Near \(P\) retain the chosen contacts and unit witnesses.
At a first disagreement the new degree is larger, since
the old witnessing word remains a unit. Then a word of
positive weight in the old enlargement is a unit, so the
old terminal filtration is trivial there. At equality it
gives the intrinsic terminal filtration. The assertions
are simultaneous on an open since the evaluations split
there and the word construction commutes with localization.
It also commutes with local \'etale changes and completion.
The fields extend continuously, losing at most one
maximal-ideal power, the adapted bases extend and the same
words pass the residue tests.

\subsection{The change of scale}

Near a point of minimum sequence fix contacts \(x_i\) and
the terminal filtration \(C\). Clear all denominators by \(N\)
and put \(a_i=N\lambda_i\). Take an integer \(e>0\)
with every terminal generator weight \(Nb\) after scaling
dividing \(Ne\). For \(F\in C_e\) put
\[
 \begin{aligned}
 A'&=A[t,g/t^{Nb}:(g,b)\text{ a terminal generator}]
                   \subseteq (A[t]/(t^{Ne}-F))[1/t],\\
 R'&=(g/t^N:g\in R),\qquad
 E'=\langle t^{a_i}Y_i,\ \beta_j\rangle .
 \end{aligned}
\]
Use the image of \(A\) in the localization, allowing zero
divisors, and the free module on the indicated symbols.
The derivations extend after inversion by the root equation.
By products \(g/t^l\in A'\) whenever \(g\in C_{l/N}\)
and \(l\ge0\).

\begin{lemma}\ResultNode{Lemma}\label{gl:improve}
The new fields act on \(A'\), preserve \((t)\) and close
under brackets. Any old field preserving \(R\) lifts in
this module and preserves \(R'\). The sequence strictly
increases at each point of \(V(R')\) over the minimum.
\end{lemma}
\begin{proof}
For \(Y\in E\) of degree at most \(a/N\), \(a\ge0\)
integral, put \(D=t^aY\). Then
\[
 \ell=D(t)/t=\frac{t^aYF}{Ne\,t^{Ne}},\qquad
 D(g/t^l)=t^{a-l}Yg-l(g/t^l)\ell .
\]
Both are regular for \(g\in C_{l/N}\).
The component at \(t^{a_i}Y_i\) is \(t^{a-a_i}Yx_i\),
also regular. Consequently these \(D\) generate the same
module of actions for every adapted basis, even after
completion of the old ring. Unscaled brackets kill all
contacts, hence belong to the kernel span. Scaling adds
only logarithmic coefficients by the product rule.
For a field preserving \(R\), Lemma~\ref{gl:contact}
allows \(a=0\), so the formula for \(l=N\) applies.

Use the witness in \cite[Lemma 6.5.3 and Theorem 6.6.1,
Case 1]{glABTW} successively. Suppose the new sequence
were at most the old one. Write \(H^i\) for the successive
filtrations upstairs. As long as degrees have agreed we
shall use \(u_j=x_j/t^{a_j}\) for contacts and maintain
\[
                  g\in C^i_{l/N}\ \Longrightarrow\
                       g/t^l\in H^i_{l/N}\quad(l\ge0).
\]
This holds initially by products. At step \(i\) let
\(d'\le d\) be the next new and old degrees respectively.
For \(Z\in G_i\) put \(D=t^{Nd}Z\). The terminal bounds
put \(D\) in the new module. Its values on the previous
\(u_j\) are \(-a_j u_j D(t)/t\), of weights at least
\(\lambda_j\). Thus the components along their duals
have degree at most zero in \(H^{i+1}\). The remainder
kills the contacts, so \(D\) has degree at most \(d'\).

For a generator \((g,b)\) of \(C^i\) a word of length
\(m\) in \(G_i\) applied to \(g\), divided by
\(t^{N(b-md)}\), therefore belongs to \(H^{i+1}_{b-md'}\)
as long as \(b-md\ge0\). This follows at each letter
by moving the logarithmic term in the formula for \(D\)
to the left. If \(d'<d\), a maximizing word with \(b=md\)
puts a unit in strictly positive weight. Thus \(d'=d\)
and products give the inclusion for \(i+1\).

For \(d>0\) the next \(u_{i+1}\) has positive weight.
The field \(t^{a_{i+1}}Y_{i+1}\) evaluates to one on it
and to zero on the earlier \(u_j\) modulo the maximal ideal.
Subtract its components along the earlier duals. This
supplies the next contact. At \(d=0\) the inclusion instead
gives \(1=F/t^{Ne}\in H^{i+1}_e\), a contradiction.
\end{proof}
\sectionbreakifneeded
\section{Resolving over one open with a list}\label{gl:resolvesec}

\begin{theorem}\ResultNode{Theorem}\label{gl:folresolve}
Let \(U\) carry a good list. On a normalized blowup
\(W\to U\) supported over \(Y\) take its pullback with
any extra effective list supported over \(Y\).
There is a further normalized blowup of an ideal \(I\)
supported over \(Y\) on which this entire list, pulled
back and enlarged by effective entries, is good.
Where the entire list was already good on \(W\), every
normalized root chart \(B_0\) of that list satisfies
\[
                   T(B_0,f)\,\overline{I B_0}
                               \subseteq\overline{I B_0}.
\]
The initial list on \(U\) may have signed entries.
\end{theorem}

The proof has three parts. We make the local contact
filtrations descend to one ideal. At termination we recover
the full module on the new charts. Finally we verify the
displayed inclusion on the old charts. The last assertion
is what allows a second application on an overlapping open.

\subsection{Comparing presentations}

Choose a normalized chart \(C_0\) of the good list on
\(U\) with \(T(C_0,f)\) free of rank \(r=\dim F\).
One can shrink downstairs to do this. Over a local base
the finite algebra is semilocal and a projective module of
constant rank has a basis there by lifting residue bases
simultaneously. Clear denominators in both directions of
the isomorphism. Use corresponding equations on \(W\),
and denote by \(B_0\) the normalized chart of the entire
list. By normality \(C_0\) maps to \(B_0\). The extension
is generically finite separable and \'etale off \(Y\)
since the extra entries are unit equations there.

Use the same number \(n\) of variables in a finite system
of presentations, adding zero generators. Start with
\[
 \begin{gathered}
 A_0=C_0[X_1,\ldots,X_n]\twoheadrightarrow B_0,\qquad
 R_0=\ker(A_0\to B_0),\\
 E_0=(A_0\otimes_{C_0}T(C_0,f))
                          \oplus\bigoplus_j A_0\partial_{X_j}.
 \end{gathered}
\]
Take the first summand's basis to kill the variables.
At a later stage we keep maps \(A\to B\) with kernel
\(\mathfrak p\supseteq R\), where \(A,R,E\) are obtained
by the changes of \S\ref{gl:contacts}, including localizations.
The \(B\)'s give \'etale patches of the current normalized
root charts. Require \(B\) to be \'etale over the
normalization of the image \(A_*\) in
\(\operatorname{Frac}(A_*)\). We do not require surjectivity.
Each scaling radical has nonzero image and is a unit away
from \(Y\). After inverting all of them the ambient map
is \'etale over \(A_0\) with the extended equations and
action.

At closed points over a common base point identify completed
patches over the completed base. We require that \emph{every}
such identification admit an isomorphism of the completed
ambient presentations respecting the maps, the ideals and
the modules of actions. This includes automorphisms of one
patch.

To see why the patches identify, complete the finite
normalization at the base point. It splits as the product
of its local completions by the Chinese remainder theorem.
The factors are normal domains by excellence
\cite[\stacks{07QW}, \stacks{0C23}]{Stacks}.
Every nonzero base element acts injectively by flatness of
completion. After clearing denominators the module generators
are polynomials in the roots, so each factor is the normalization
of the complete base in the field generated by the chosen
roots, including in the signed case. Ratios of corresponding
equations are units with all roots in the complete base by
Hensel's lemma. Hence the fields agree in an algebraic
closure. The additional \'etale changes induce isomorphisms on
completions by \cite[Lemma 41.11.3, \stacks{0257}]{Stacks}
since the residue fields are \(k\).

Initially the specified identification also identifies the
completed lower charts compatibly. Indeed the images of the
two sets of lower roots in the common upper fraction field
select a compositum of the original lower fields, since
nonzero elements of \(K\) remain nonzero. Its normalization
over the lower overlap maps to the common upper completion
by normality. At the selected point its two \'etale maps
identify the lower completions and their logarithmic modules.
This argument uses no flatness of \(W\to U\).

With \(H\) that common lower completion, we have two
surjections from \(H[[X_1,\ldots,X_n]]\) onto the same
complete local ring \(B^\wedge\), centring variables by
constants. Identify the variable spaces by a linear
isomorphism commuting with the surjections to
\(\mathfrak m_{B^\wedge}/(\mathfrak m_{B^\wedge}^2+
\mathfrak m_H B^\wedge)\). Lift the images of the variables
through the other map, correcting by kernel elements to get
this relative linear part. This is possible since the image
of the kernel on relative cotangents is the kernel of the
induced map. Substitution is invertible by successive
approximation and identifies the ideals. It identifies the
actions as well, since two lifts of a lower field differ by
a vertical field and all continuous vertical fields occur.

\subsection{A single step on the base}

Call a point finished when its first \(n\) degrees are one.
Initially this holds off \(Y\), since the relative conormal
sequence and vanishing of \(\Omega_{B_0/C_0}\) give
\(n\) independent rows of vertical partials of the equations.
Take such equations as contacts successively. Enlargement
at degree one does not change the filtration of an ideal
in weight one.

If there are unfinished points, take the least sequence
on the images of the patches in the ambient rings.
This exists by quasi-compactness and the open lower bounds
of \S\ref{gl:contacts}. It is attained at closed points,
below every finished sequence. Use the terminal filtration
near minimum points and the trivial filtration elsewhere.
After extension to the patches these agree on overlaps
by completed agreement and Lemma~\ref{gl:contact}.
Indeed equality of coherent ideals can be tested on
completions at closed points by faithful flatness
\cite[\stacks{00MC}]{Stacks} and the Jacobson property.

Choose \(N,e\) simultaneously on a finite subcover and
put \(J=C_e B\), taking \(J=B\) on trivial patches.
The same agreement on \'etale fibre products descends
these ideals to the normalized root charts by
\cite[\stacks{023T}]{Stacks}, applied also to the inclusions.
They are Galois invariant and agree on the common
normalizations. They are units off \(Y\). The orbit
calculation of Lemma~\ref{gl:invext} gives one ideal \(I_1\)
on the base with \(\overline{I_1B}=\overline{J^d}\).
Take its normalized blowup and append the divisor of the
extended ideal with root order \(dNe\).

Before adjoining this root the normalized chart upstairs
is the normalized blowup of \(J\), by the ratio calculation
in Lemma~\ref{gl:invbl}. This commutes with \'etale change
by flatness and preservation of normality. Use a generator
\(F\) of the extended \(J\) from among the images of
\(g^{Ne/(Nb)}\) for terminal generators \((g,b)\).
These pure powers suffice since a product of weight
at least \(e\), raised to \(Ne\), supplies at least \(Ne\)
pure powers, contributing \(Nb\) copies per factor.
Thus the two ideals have the same integral closure, and
on this normal model generate the same invertible ideal.
For a local equation \(h\) of the appended divisor,
\(h/F^d\) is a unit. Hence \(t^{Ne}=F\) and the required
\(dNe\)-th root of \(h\) give a common finite \'etale
refinement of their normalizations, by the unit ratio of
the roots. On a trivial patch only a unit root is needed.

The transformed ambient ring \(A'\) maps to this new
normal patch \(B'\) with \(R'\) in the kernel. Indeed
the \(Ne/(Nb)\)-th power of \(g/t^{Nb}\) maps to an
ordinary blowup ratio. Its image ring in \(L(t)\),
\(L=\operatorname{Frac}(A_*)\), contains the ratios of
\(C_e\) to \(F\) and is integral over that ratio ring.
Its normalization is therefore the normalization of the
ratio ring in \(L(t)\). Inserting the normalization of
\(A_*\) first makes no difference. Upon \'etale pullback
to \(B\) we obtain a normal ring finite over the pulled-back
ratio chart, with generic algebra
\(\operatorname{Frac}(B)\otimes_L L(t)\), since formation
of the ratio ring commutes with this flat change.
Each component dominates the old generic point by
\'etaleness over the new normalization. Selecting the
desired field factor and making the unit-root refinements
therefore gives exactly the required \'etale relation of
\(B'\) to the normalization of the new image.

\subsection{Agreement on the next charts}

Fix any identification of two completed new patches.
As in the lower-chart comparison, the maps to this common
domain select the old compositum and compatible old
completions, since the new patches dominate the old ones
and completion is faithfully flat. Thus the old completed
ambient presentations agree. Over a point of larger sequence
the change is \'etale since the ideal is a unit there.
Over a minimum point the old completed filtrations coincide.

We may first complete the old local ring. The subalgebra
inside the localized root ring commutes with this flat
extension by its generators and the embedding. The new
completion is unchanged since each quotient by a power
of the new maximal ideal is killed by the same power of
the old one, with residue field \(k\).
Write \(t^{Ne}=F,\ s^{Ne}=F'\) for the two choices over
the common old completion. In the first ambient chart
\(F'/t^{Ne}\) is regular. Its image is a unit in the
common target since both elements generate the same
extended ideal there. Thus it is a unit at the chosen
ambient point. In the target \(s/t\) is a unit by
normality. In the first ambient completion lift its
residue to the simple root \(u\) of
\(U^{Ne}-F'/t^{Ne}\). It maps to \(s/t\) by uniqueness.

Now substitute \(s=ut\). The transformed generators change
only by unit powers. Test relations after inverting \(t\),
a nonzerodivisor by the definition of the subalgebra and
flatness of completion. Compatibility with the target gives
a local map. The reverse choice with reciprocal residue
gives its inverse, since the product of the two unit factors
is an \(Ne\)-th root of one reducing to one. The transformed
equations agree up to a unit. By the degree description in
Lemma~\ref{gl:improve} corresponding scaled actions differ
by unit powers on the old ring. They then agree after this
adjustment on the radical by differentiating its equation
after inversion, hence on every transformed generator and
by continuity on the completion. This proves the required
agreement for the next step.

Thus every minimum increases strictly by
Lemma~\ref{gl:improve}, with no change over larger
sequences. The rank remains \(r+n\). The ascending chain
argument of \S\ref{gl:contacts} implies termination.

\begin{proposition}\ResultNode{Proposition}\label{gl:finished}
On the finished patches the full logarithmic module is
locally free of rank \(r\) and satisfies the divisorial
bound. The same holds on the normalized charts.
\end{proposition}
\begin{proof}
Take the first \(n\) contacts \(z_i\), all in \(R\)
since the first \(n\) degrees are one. The kernel \(H\)
of evaluation on them is locally a free summand of rank
\(r\). At \(\mathfrak p=\ker(A\to B)\) the radicals are
invertible, so \(A_{\mathfrak p}\) is essentially \'etale
over \((A_0)_{R_0}\) with \(R A_{\mathfrak p}\) its maximal
ideal. At the original generic point we have a closed point
of affine \(n\)-space over \(\operatorname{Frac} C_0\)
with finite separable residue. Thus the conormal dimension
is \(n\), unchanged by the \'etale map. The dual evaluations
give independence of the \(z_i\), hence they generate the
maximal ideal there. Therefore \(H\) preserves
\(\mathfrak p\) by contraction, acts on \(A_*\), and extends
to \(B\) by Seidenberg and \'etaleness. Logarithmicity on
\(f\) persists because every successive action restricts
to a regular combination of the previous actions.

Over \(\operatorname{Frac}B\) all basis changes are
invertible. The projection of \(H\) to the \(r\) lower
coefficients is injective. A combination with zero projection
kills \(\operatorname{Frac}C_0\), hence its finite separable
extension \(\operatorname{Frac}B\). Testing the original
variables now kills the vertical coefficients too.
Thus the induced fields form a rational basis of the
extended foliation. Denote their free span by \(P_B\).

Let \(w\) be divisorial centred over \(V(f)\) and
\(D\in\mathcal L_w\). Along the map to the patch field,
the coefficients of \(D\) in \(E_0\) are integral at \(w\).
For the lower fields use the given bound and
Lemma~\ref{gl:follattice}, and for the vertical fields
evaluate on the integral images of the variables.
At a subsequent step pass to the adapted basis. The new
coefficient at \(t^{a_i}Y_i\) is
\[
                           D(x_i)/t^{a_i},
\]
evaluated on images. This is integral since \(D\) does
not decrease \(w\) and \(x_i/t^{a_i}\) is regular on
the next patch, including when the numerator has zero image.
The other coefficients are unchanged. The expression acts
correctly on the radical and the new fractions by implicit
differentiation. At the end evaluation on \(z_i\) vanishes,
giving \(D\in\mathcal O_wP_B\).

At height one over \(V(f)\) this puts all logarithmic
fields in the localized \(P_B\). Elsewhere the map to
the lower chart is \'etale. The same coefficient argument
works in the local ring since the lower module pulls back
and all scalings are units. Height-one intersection on
the normal patch gives equality everywhere.

Projectivity descends by faithful flatness. For the bound
at a downstairs valuation choose a patch point above the
centre. Pull back to its discrete valuation ring and take
a point above the closed point and the chosen patch point,
using the tensor product of residue fields. The local
ring is a discrete valuation ring since the old uniformizer
remains regular and generates the maximal ideal by \'etaleness.
Its fraction field is the patch field by generic localization,
with finite residue extension. Lemma~\ref{gl:follattice}
carries the test upstairs and integrality of the downstairs
coefficients follows by restriction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gl:folresolve}]\SeparateProof{gl:folresolve}
The simultaneous construction and Proposition~\ref{gl:finished}
give the good enlarged list. By the composition rule of
\S\ref{gl:folframe} the modification is a normalized blowup
of some \(I\) as stated. We prove preservation for every
such \(I\).

Locally on a starting chart \(B_0\) of the whole list, let
\(D\in T(B_0,f)\). Its lower coefficients are regular by
the same height-one argument. Over the boundary use the
divisorial bound on \(C_0\) and Lemma~\ref{gl:follattice},
elsewhere use \'etaleness. Its values on the variables
are regular too. Lift all coefficients through
\(A_0\twoheadrightarrow B_0\) to get a field preserving
\(R_0\) and inducing \(D\). Lemma~\ref{gl:improve} lifts it
through every step preserving the transformed equations.
It continues to induce the rational extension along the
patch map because the radical has nonzero image and its
derivative is forced. Thus it also preserves the actual
kernel at each stage, and extends from the image through
normalization and \'etale refinement. All charts above
the starting patch are covered in this argument. At each
step keep the restrictions of each old presentation on
the generator opens with their unit-root refinements.
The simultaneous calculation gives the same ideal there.

It follows that \(D\) lifts logarithmically to the normalized
blowup of \(I B_0\). Indeed the final further roots give
finite surjective normalizations covered by the patches.
Regularity of a rational value descends first through the
\'etale patches, then by integrality and normality through
the finite maps. Apply this also to \(D(f)/f\).
The invertible transform of \(I B_0\) is preserved there,
since every local generator has divisor supported over
\(V(f)\), so its logarithmic derivative is regular at
height one.

Its sections over the affine chart are \(\overline{I B_0}\).
One inclusion follows by dividing the equation of integral
dependence by powers of the local generator. Conversely
a section is in \(B_0\) by normality and the height-one
test, since the blowup is unchanged at the height-one
points. Every valuation ring of the fraction field containing
\(B_0\) lifts by properness, so the section belongs to
\(I B_0\) extended to each such ring. The valuative criterion
\cite[Theorem 6.8.3, p.~138]{frHS} gives the reverse
inclusion. Preservation of the sections proves the theorem.
\end{proof}
\sectionbreakifneeded
\section{From two opens to the entire model}\label{gl:unionsec}

\begin{theorem}\ResultNode{Theorem}\label{gl:foljoin}
Let \(U_i\) carry good lists on two modifications \(M_i\)
of the same frame. A frame modification dominating both
has one good list on the union of the full inverse images
of the \(U_i\).
\end{theorem}

\begin{proof}
An ideal supported over \(Y\) on an open extends by
Lemma~\ref{gl:extension}, retaining a power of
\(\mathfrak b\). Its normalized blowup thus extends the
given operation. To extend several effective divisors
from the same open extend their ideals and take the
normalized blowup of the product. This is unchanged on
that open and makes each extended factor invertible by
Lemma~\ref{gl:calculus}. The composition rule of
\S\ref{gl:folframe} applies throughout.

First make the lists effective. On each \(U_i\) apply
Theorem~\ref{gl:folresolve} to the normalized blowup of
\(\mathfrak b\) with no extra entries. Extend this composite
globally as above. The inverse image of \(Y\) now supports
an effective Cartier divisor \(B\) defined by \(\mathfrak b\).
Replace any signed \(D\) of order \(e\) by \(D+eNB\)
for \(N\) clearing the poles along \(B\). The field of
roots is unchanged with the corresponding equations.

Take the normalized blowup of the product of the two
centre ideals. On either model this is the normalized
blowup of the other ideal pulled back, by universality on
normal models making both invertible. Extend the effective
lists from their respective inverse images by the product
construction and concatenate. Apply Theorem~\ref{gl:folresolve}
over \(U_0\) to its full inverse image with this enlarged
list. Extend the modification globally and extend its new
effective divisors by the same construction, which leaves
the resolved open unchanged. Write \(V,W\) for the current
full inverse images of \(U_0,U_1\). The resulting global
list is good on \(V\) and contains on \(W\) the pullback
from \(U_1\) with effective extras.

Now apply Theorem~\ref{gl:folresolve} over \(U_1\) to
\(W\). Its comparison clause gives invariance on \(V\cap W\)
for the \emph{entire} current list. Lemma~\ref{gl:invext}
therefore extends the new operation to the whole model
while retaining goodness over \(V\). Denote the resulting
inverse images by \(V',W'\).

There are still new effective entries over \(W'\).
For one of them \((D,e)\) let \(b\) be a local equation.
On the normalized cover of \(V'\cap W'\) for the list
from \(V'\), every logarithmic field \(X\) has \(Xb/b\)
regular. At height one either \(b\) is a unit or \(f\)
vanishes and \(X\) preserves the prime valuation.
Use normality. Thus its principal ideal, already integrally
closed, satisfies Lemma~\ref{gl:invext}. The resulting
blowup preserves goodness on \(V'\) and does nothing on
\(W'\), where the centre defines \(dD\). Append the global
Cartier transform with order \(de\). Above \(W'\) a
\(de\)-th root of \(b^d\) gives exactly the field of an
\(e\)-th root of \(b\) since all roots of unity are in \(k\).
Above \(V'\) use Proposition~\ref{gl:folrefine}. Repeat
with the current list. All operations leave the whole
preimage of \(W'\) unchanged and retain the required support.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{gl:wholeframe}
Every frame admits a modification with a good list on an
open containing the closure of the lift of \(\xi\).
In particular \(X\) has a normal modification \(X_1\),
unchanged over \(X\setminus Z\), with \(\mathfrak a\)
invertible and one good list on all of \(X_1\), with no
fixed roots.
\end{theorem}
\begin{proof}
Induct on \(\dim M-\dim\mathcal O_{M,\xi}\).
For \(Y=\varnothing\) take the empty list.
Otherwise use the real seminorms of Theorem~\ref{gl:newframe},
forming the space \(\Sigma_\xi\). It is compact Hausdorff.
Indeed the topological argument of Lemma~\ref{fr:cube}
applies with the finitely generated ideal \(\mathfrak b\)
of norm \(e^{-1}\) in place of the parameter ideal.
The support condition imposes vanishing of the ideal of
\(\overline{\{\xi\}}\), hence is closed. On any modification
centres exist uniquely by properness since the support is
off \(Y\). The corresponding identification of compact
spaces is a homeomorphism. A closed subset has open tube,
the condition that its ideal have norm less than one.

Every specialization \(z\) of the lift of \(\xi\) over \(Y\)
is such a centre. On the reduced closure of the lift, blow
up the maximal ideal of the local ring at \(z\) and normalize.
The ideal is nonzero and proper. The inverse image of the
closed point is nonempty by properness and dominance, and is
an effective Cartier support. A generic point of this divisor
gives a discrete valuation of \(\kappa(\xi)\) centred at \(z\).
Rescale its positive finite value on \(\mathfrak b\) to one.

For \(w\in\Sigma_\xi\) take the inner frame at \(y\) of
Theorem~\ref{gl:newframe}. Its local dimension is strictly
larger by strict specialization on a variety of unchanged
dimension. The inductive assertion therefore gives a list
on an open containing the closure of the lift of \(y\).
That lift is still the centre of \(w\) since the inner
modification is unchanged at \(y\). Corollary~\ref{gl:foltransfer}
converts the list into an outer one. Its tube contains
the open tube of this closure, hence a neighbourhood of
\(w\). Finitely many suffice by compactness. Apply
Theorem~\ref{gl:foljoin} successively. Full inverse images
preserve tubes by uniqueness of centres, so the resulting
open contains every required specialization over \(Y\).
Extend by zero over \(V_\xi\) for the others.

Finally take the normalized blowup of \(\mathfrak a\)
at the outset, its generic point and the empty fixed data
on \(X\setminus Z\). The closure in the conclusion is the
whole model.
\end{proof}
\sectionbreakifneeded
\section{Descent to the quotient charts}\label{gl:folquot}

We have a projective logarithmic module and a divisorial
bound. Resolving its ambient variety will give free modules
on smooth charts. We first identify the condition that
recovers strong goodness there.

\begin{lemma}[The divisorial test]\ResultNode{The divisorial test}\label{gl:folnil}
At a smooth closed point over any characteristic-zero field,
a nonzero regular field \(D\) is nonsingular or has
nonnilpotent linear part if and only if
\[
                    \delta_v(D)\le0
\]
for every divisorial valuation centred there. The forward
implication holds also at a nonclosed point.
Over an algebraically closed field an involutive free
module \(T\) at a smooth closed point is strongly good
if and only if \(\mathcal L_v\subseteq\mathcal O_v T\)
for every such \(v\), taking \(\mathcal L_v\) in the generic span of \(T\).
\end{lemma}
\begin{proof}
A unit derivative gives the inequality at once. Otherwise
\(\delta_v(D)>0\) implies that \(D^N\) sends the maximal
ideal into its square for large \(N\) by the upper bound of
Lemma~\ref{gl:folspec}. This proves necessity.

For the converse choose parameters lifting a Jordan basis
for a nilpotent linear part. In dimension \(n\) give each
chain successive weights \(n+1,n+2,\ldots\), increasing
along the action. Quadratic terms have weight at least
\(2n+2\), above all the assigned weights. On the completed
ring \(D\) kills the finite separable coefficient field.
It therefore strictly raises weighted order on every
nonzero series, and on fractions by the quotient rule.
This is a valuation by multiplication of initial forms.
Its restriction is divisorial after normalization. For
weights \(a_i\) the \(n-1\) ratios \(x_j^{a_1}/x_1^{a_j}\),
\(j>1\), have independent residues by distinctness of
the cleared monomials. This proves the single-field test
of \cite[Lemma 7.2]{glFol}.

For \(T\) necessity is Theorem~\ref{gl:foldiv}.
If goodness fails, lift a nonzero nilpotent isotropy
class to \(D\). Choose parameters \(y_j\) complementary
to the invariant cotangent space \(N\), and fields
\(E_i\) with \(E_i y_j=\delta_{ij}\) by inverting the
evaluation minor. Replace \(D\) by
\(D-\sum_j (Dy_j)E_j\). This keeps its class, kills the
complement and acts nilpotently on \(N\). The preceding
valuation thus has \(\delta_v(D)\ge1\). Dividing \(D\)
by a uniformizer gives a field in \(\mathcal L_v\) with
a pole in a basis coefficient, since \(D\notin\mathfrak m T\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gl:folgoal}]\SeparateProof{gl:folgoal}
Take the model of Theorem~\ref{gl:wholeframe}. Cover it
by affines \(\operatorname{Spec}A_i\) trivializing the
boundary \((f_i)\) and the list. If \(h_{ia}\) is the
equation for order \(e_a\), normalize in
\(L_i=K(h_{ia}^{1/e_a}:a)\), obtaining \(C_i\).
These are finite abelian Galois extensions since the group
acts faithfully by constant roots of unity on the generating
roots. Off \(V(f_i)\) the cover is \'etale. As in
\S\ref{gl:resolvesec}, shrink downstairs to make
\(T(C_i,f_i)\) free, necessarily of rank \(\rho\) by
clearing denominators at the generic point.

\paragraph{The smooth covers.}
Apply Proposition~\ref{gl:vectors} to \(C_i\) and then
to the ideal \((f_i)\). Write \(Y_i\) for the result and
\(G_i=\operatorname{Gal}(L_i/K)\). It is projective over
\(A_i\), unchanged off the boundary since the original
cover is smooth there. Use the invariant affine opens
\(\operatorname{Spec} B\) of that proposition with
equations \(x_j\) for the final divisors. Each ideal is
invariant. The given basis lifts logarithmically. It gives
the whole module, by the height-one argument of
Lemma~\ref{gl:invbl} using the old divisorial bound over
the boundary and the isomorphism elsewhere.
At a closed point over the boundary every divisorial test
descends to a test centred over \(V(f_i)\) on the old
chart, with this same basis. Lemma~\ref{gl:folnil}
gives strong goodness. Off the boundary use \'etale
pullback from \(X\setminus Z\), which identifies the
completed stalks and first jets at closed points.

\paragraph{The quotients.}
By Musta\c{t}\u{a} \cite[Proposition A.1, Corollary A.3
and the construction on pp.~103--104]{glMusta} the invariant
affines give a finite surjective quotient \(Y_i\to Q_i\)
with orbit fibres and affine opens \(\operatorname{Spec} B^{G_i}\).
In particular the local ring downstairs at the image of \(p\)
is \(\mathcal O_{Y_i,p}\cap K\). A rational invariant
regular at \(p\) is regular at every conjugate, hence in
the semilocal ring over that image, whose invariants are
the localized invariant ring.
The quotient is proper over \(A_i\). It is of finite type
by the same result and universally closed by finite
surjectivity from the proper cover. Its diagonal is closed
since its inverse image under the finite surjection on
products is the finite union of action graphs. For this
geometric assertion the orbit description persists after
scalar extension by averaging \cite[Remark A.5]{glMusta}.

On a common affine below two charts take the normalization
in \(L_iL_j\). The maps to the two normalizations are finite
\'etale by the unit ratios of the local equations. The two
pullbacks of the resolved varieties coincide by
Proposition~\ref{gl:vectors}, since the boundary ideals
coincide. Write \(H=\operatorname{Gal}(L_iL_j/K)\).
The subgroup fixing \(L_i\) has quotient the pullback's
original \(Y_i\) on this open. Indeed averaging splits the
invariants on the common normalization, so commutes even
with tensoring by the affine chart ring of the resolution.
Taking the residual quotient
\cite[Proposition A.10]{glMusta} identifies \(Q_i\) and
\(Q_j\) there. The same construction with three fields
proves the cocycle identity. Thus the \(Q_i\) glue to a
proper \(W\) over \(X_1\), equal to \(X\setminus Z\)
over that open by normality. It is dense since each
quotient chart is integral with field \(K\).

\paragraph{Points on the covers.}
The action is faithful on the field and free off the
boundary. On the connected finite \'etale locus the
equalizer of a nonidentity automorphism with the identity
is open and closed and misses the generic point.
Given two points over one point of \(W\), lift the first
to the common resolved cover. Its image on the second
cover is conjugate to the prescribed second point. Compose
that projection with a conjugating element and restrict
both maps to a common affine neighbourhood of the lift
inside the inverse images of the two chosen charts.
This gives the required \'etale maps with equal composites.
\end{proof}

Each \(V(x_j)\) is saturated under the quotient by invariance
and the orbit description. Consequently distinct boundary
branches through a closed point have distinct images.
Otherwise one parameter vanishes along the branch of the
other. In the local ring the latter parameter generates a
prime, so either their classes are dependent or the two
branches are the same.

\begin{corollary}\ResultNode{Corollary}\label{gl:folbad}
On an integral proper variety over \(k\) one may take for
\(Z\) the complement of the smooth locus where the full
tangent intersection is free and strongly good, or where
it is a direct summand of the tangent module. On a smooth
variety in Theorem~\ref{gl:folgoal} it suffices to test
the hypothesis at closed points of the prescribed open.
\end{corollary}
\begin{proof}
The first open is given by Theorem~\ref{gl:folopen}.
The second is open by the splitting minors and is contained
in the first since a summand has injective fibre evaluation
against differentials. Both contain the generic point.
Resolve preserving the regular locus by
\cite[Theorem 1.2.1]{TemkinN} and apply the theorem with
the inverse image of \(Z\). Composition retains the stated
open and boundary. The last assertion follows by openness
and specialization to closed points in that open.
\end{proof}
\sectionbreakifneeded
\section{Discrepancies on the quotient and on~its~covers}\label{gl:compare}

Let \(P\) be a smooth cover in Theorem~\ref{gl:folgoal},
\(E\) its reduced boundary and \(F_L\) the extended rational
foliation. There are two saturations
\[
             \mathcal A=T_P\cap F_L,\qquad
             \mathcal T=T_P(-\log E)\cap F_L .
\]
For a prime \(D\), put \(\epsilon(D)=0\) when \(\mathcal A\)
preserves its ideal at the generic point, and \(1\) otherwise.
Write \(E^*=\sum_{D\subset E}\epsilon(D)D\).
Use the same conventions on normal models in codimension one,
and compatible rational sections of the dual determinants for
canonical divisors. Then
\[
                       K_{\mathcal T}=K_{\mathcal A}+E^* .
\]
Indeed the extra kernel along \(D\subset E\) is evaluation
on a uniformizer modulo that uniformizer, of colength
\(\epsilon(D)\). Upon marking every exceptional divisor,
the coefficient at such a divisor \(H\) of the new
logarithmic canonical divisor minus the pullback of the old
one is therefore \(a(H,\mathcal A,E^*)+\epsilon(H)\).
We use log canonicity in the sense of nonnegativity of these
log discrepancies \cite[Definition 2.1 and \S2.6]{glBS}.
On original primes the test is that the boundary coefficient
does not exceed \(\epsilon\).

\begin{theorem}\ResultNode{Theorem}\label{gl:coarse}
Over an algebraically closed field of characteristic zero the
pair \((\mathcal A,E^*)\) is log canonical. So is the ordinary
foliation \(\mathcal F_W\) on the quotient model with the
noninvariant part of its reduced boundary, or with no boundary.
This holds even for quotient charts with extra ramification
away from the marking.
\end{theorem}
\begin{proof}
On \(P\), Theorem~\ref{gl:folopen} allows any centre.
At \(H\) the new logarithmic lattice is \(\mathcal L_v\)
for its valuation. Regularity and preservation of the parameter
ideal are equivalent to nondecrease on all powers of the
parameter times units. Theorem~\ref{gl:foldiv} gives
\(\mathcal L_v\subseteq\mathcal O_v\mathcal T\).
The order of the determinant of this inclusion is the required
log discrepancy, including the indicated sign.

Work first with \(q:P\to Q=P/G\). The invariant ring is normal.
Every Weil divisor on \(Q\) is rationally Cartier. Its pullback
by ramification indices is Cartier by regularity, hence principal
near a whole finite fibre by semilocality. Multiply an equation
over \(G\) and compare prime orders to obtain an equation for
the group-order multiple downstairs. The same conclusion holds
on \(W\), even for a finite covering by \'etale quotient charts.
Take a common multiple and descend invertibility of its divisorial
sheaf. Reflexive powers commute with flat \'etale pullback by
finite presentation in both dualizations, and a basis descends
locally by the fibre dimension and faithful flatness.

Write \(B\) for the reduced boundary on \(Q\), so \(E\)
is its reduced inverse image. Foliated Riemann--Hurwitz gives
\begin{equation}\label{gl:folRH}
 K_{\mathcal A}+E^*
   =q^*(K_{\mathcal F_Q}+B^*)+R,\qquad
 R=\sum_{D\not\subset E}(e_D-1)\epsilon(D)D .
\end{equation}
Over \(\mathbf C\) apply Cascini and Spicer
\cite[Proposition 2.9, p.~9]{glCS} to the finite surjection
and the rationally Cartier canonical divisor just established.
Invariance agrees over each prime, so adding the marked
contributions cancels exactly their ramification terms.
Compare Druel's conormal calculation
\cite[Lemma 3.4, pp.~7--8]{glDruel} in intermediate ranks.

Here is the valuation proof over \(k\), also valid on the
normal models needed to compare exceptional primes. With
both primes marked, the logarithmic lattices agree by extension
of scalars by Lemma~\ref{gl:follattice}. In their fibres
take the kernel of the action on the residue field. On this
kernel \(D\mapsto\overline{D(t)/t}\) is independent of the
uniformizer \(t\), and is nonzero precisely in the transverse
case. Indeed a transverse ordinary field multiplied by \(t\)
witnesses this, and conversely a logarithmic field killing
the residue field can be divided by \(t\) and stay regular.
The kernel extends by scalars by residue separability.
For \(t=u s^e\) the functional upstairs is \(1/e\) times
the extended functional. Hence the indicators agree.
Taking determinants with both primes marked, then removing
the unmarked contributions, proves \eqref{gl:folRH}.

Subtract \(R\) from the boundary upstairs. This preserves log
canonicity since \(R\) is effective Cartier. For a prime above
\(Q\) take the normalization of its model in the finite field
extension and a prime above it. With both primes marked the
same determinant equality and \eqref{gl:folRH} multiply the
log discrepancy downstairs by the positive ramification
index. This proves descent, the application of
\cite[Lemma 2.2(1)]{glBS} over \(\mathbf C\). For an
\'etale chart through the generic centre use a prime on
the base change, with index one. Finally deleting \(B^*\)
can only increase the log discrepancies.
\end{proof}

\subsection{The analytic first-jet criterion}

\begin{proposition}\ResultNode{Proposition}\label{gl:firstjet}
For a locally free logarithmic foliation on a smooth complex
algebraic variety with normal crossings boundary, strong
goodness at closed points is precisely membership of the
analytic germs in the auxiliary class of Belotto da Silva
and Spicer. Thus it is equivalent to analytic log canonicity.
\end{proposition}
\begin{proof}
The two local rings have the same completion by Serre
\cite[\S6, Proposition 3, pp.~9--10]{glGAGA}. In particular
analytification is flat by faithfully flat completion.
The two tangent bases in local coordinates and the kernels
of cleared equations correspond. No further saturation
is needed since the targets of the equations are torsion
free. Thus evaluation, isotropy and the action on invariant
cotangents can be computed analytically.

At a point where evaluation has rank \(d\), apply Cerveau
\cite[Th\'eor\`eme 1.1, p.~266]{glCerveau} to the finitely
generated involutive module with \(d+s\) minimal generators.
It is free, so the resulting generators are a basis
\[
        \partial_{x_1},\ldots,\partial_{x_d},
              \quad D_1(y),\ldots,D_s(y),
\]
where the last fields have only \(y\)-components and vanish
at the point. Each marked branch is a product. Indeed for
its equation \(h\), the identities \(\partial_{x_i}h=a_i h\)
integrated along a segment from \(0\) to \(x\) give
\(h(x,y)=u(x,y)h(0,y)\) with \(u\) a unit. The branch
differentials in \(y\) remain independent.

The singular summand has fibre \(S\) and \(N\) has basis
\(dy_j\) in the notation of \S\ref{gl:foliation}.
The full first jet of a field of this summand acts on
cotangents by \(0\oplus\alpha(D)\). The jet factors
through the module fibre because the fields vanish.
Taking the evaluated image instead would lose the entire
summand. Since zero is nilpotent, strong goodness says
exactly that the jets span an \(s\)-dimensional space
without nonzero nilpotents. This is the test of
\cite[Definitions 5.1--5.2 and Lemma 5.4]{glBS}, in any
such splitting. Apply their Theorem 5.5, p.~24.
\end{proof}

For example, in the presence of \(\partial_x\), subtract
\(x\partial_x\) from \(x\partial_x+y^2\partial_y+z^2\partial_z\).
The resulting nonzero isotropy class acts trivially on \(dy,dz\).
The original generator's linear part on all cotangents would
miss the failure \cite[Example 5.8]{glBS}.

\begin{lemma}\ResultNode{Lemma}\label{gl:analytictest}
Analytic log canonicity at every closed point implies
algebraic log canonicity of the chart pair.
\end{lemma}
\begin{proof}
A violating divisor can be tested on a projective model
over an affine neighbourhood of its generic image. Embed
an affine open containing its generic point into affine
space over that base, take projective closure and normalize.
Normalization is finite and leaves the normal open unchanged.
Analytically the map is proper by compactness of projective
space, and bimeromorphic by density of the isomorphism
locus \cite[\S7, Proposition 5, p.~11]{glGAGA}. The analytic
local rings are normal by the common completions, normal
by excellence \cite[\stacks{07QW}, \stacks{07QU},
\stacks{0C23}]{Stacks}. Normality descends by contraction
of principal ideals under completion.

Choose a general closed point of the divisor on the smooth
locus, avoiding the other components and all zeros and poles
of the remaining unit factors of the determinant ratio.
The image is closed. Analytify over its germ. Flatness
preserves the tangent kernels as in Proposition~\ref{gl:firstjet},
the unit stays a unit and the transverse test modulo the
local parameter is unchanged. The analytic branch has the
same negative log discrepancy.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{gl:orbifold}
An arbitrary rational foliation on an integral proper complex
variety admits reduction to orbifold log canonical locally
free singularities in the local charts of
\cite[Definition 1.3 and \S2.3]{glBS}. The Galois maps
are given on the members of an atlas. There is no assertion
of a single finite Galois uniformization of the whole model.
One may preserve the opens in Theorem~\ref{gl:folgoal} and
Corollary~\ref{gl:folbad}. The coarse pair is log canonical.
\end{corollary}
\begin{proof}
Use those results and Proposition~\ref{gl:firstjet}.
The covers are Galois and free away from the marked locus.
This permits pseudoreflections over the boundary.
Analytically the quotient near an orbit is the quotient
of a germ by its stabilizer. Take disjoint translates
and use the averaging projection on the finite direct
image, which commutes with flat analytic base change.
Averaging a coordinate map against the inverse tangent
representation linearizes the stabilizer since the new
differential is the identity.

The pointed common \'etale neighbourhoods identify these
germs, their reduced boundaries and the saturated kernels
of the rational equations. The identifications conjugate
the stabilizers. Indeed the equalizers of a conjugated
element with the finitely many elements on the other side
cover the germ, so one is the whole irreducible germ.
Apply this also to the inverse. Logarithmic fields below
are precisely the invariant fields above by
Lemma~\ref{gl:follattice} at marked primes and
unramifiedness elsewhere. Extend by normality, testing
preservation of each branch by contraction from its
generic point. This gives the atlas. For the coarse pair
use Theorem~\ref{gl:coarse}.
\end{proof}

The relative reduction of \cite[Theorem 1.4]{glBS} starts
with a dominant pullback from a base of dimension at most
three or an orbifold log canonical locally free base.
Here the arbitrary-rank construction gives the atlas
without that fibration hypothesis.

Two cautions concern the group. Even the unmarked line
with its full tangent bundle admits the quotient \(z\mapsto z^2\),
so the field condition alone says nothing about freeness
off the marking. And for simultaneous sign change of \(x,y\)
on the plane, marking \(x=0\), take the full tangent space.
The logarithmic basis \(x\partial_x,\partial_y\) is strongly
good. The invariant module is free on the first vector plus
the odd polynomials on the second. This last module has
rank one and needs two generators at the vertex, since \(x,y\)
are independent modulo the positive even ideal. Local
freeness on the orbifold need not descend.

\subsection{What happens to a defining one-form?}

For a nonzero rational one-form \(\omega\), the rational
kernel is involutive exactly when \(\omega\wedge d\omega=0\).
Indeed on kernel elements \(D,H\) one has
\(d\omega(D,H)=-\omega([D,H])\), and one complementary
vector evaluates to one. This applies the reduction in
rank \(n-1\) and is invariant under rational rescaling.

\begin{proposition}\ResultNode{Proposition}\label{gl:resonance}
Over \(k\) of characteristic zero, a closed formal one-form
with coefficients in
\(A=k[[x_1,\ldots,x_n]][1/(x_1\cdots x_r)]\)
has a unique expression
\[
                       dh+\sum_{i\le r}\lambda_i\,d\log x_i
\]
with \(h\in A/k,\ \lambda_i\in k\). Strong goodness of
its kernel does not imply the nonresonance of the simple
forms of \cite[(8.1)]{glFol}, even up to formal coordinates
and a meromorphic multiplier.
\end{proposition}
\begin{proof}
Pair with the Euler fields and write \(u_{i,\alpha}\)
for the coefficients. Closedness means
\(\alpha_i u_{j,\alpha}=\alpha_j u_{i,\alpha}\).
At each nonzero exponent divide by any corresponding
nonzero integer to obtain the coefficient of \(h\).
The lower support bounds persist. At zero the last
\(n-r\) entries vanish by divisibility by their coordinates.
This proves existence and uniqueness.

For a nonzero vector of residues alone the logarithmic
kernel is free on the last ordinary partials and the Euler
fields with coefficient vectors in the kernel of the
residue row. The latter act diagonally on the first \(r\)
cotangents, faithfully, so the test imposes no arithmetic
restriction. Take \(d\log y-d\log x\) with both branches
marked. The ordinary saturated line is radial, with two
equal nonzero eigenvalues. Formal coordinate change and
meromorphic multiplication preserve the linear part up to
conjugacy and a nonzero scalar.

With one active coordinate a simple form gives a nonsingular
line. With two, the logarithmic case gives eigenvalues
\(\lambda_2,-\lambda_1\), distinct if there is no nonzero
nonnegative integral relation. For the pole case
\(d(M^{-1})+\lambda_1\,d\log x+\lambda_2\,d\log y\),
\(M=x^{a_1}y^{a_2}\) nonconstant with \(a_i\ge0\), use
\[
           x(\lambda_2 M-a_2)\partial_x
                    -y(\lambda_1 M-a_1)\partial_y .
\]
The field is primitive. A zero exponent requires a nonzero
residue there by nonresonance on the zero exponents, and
the corresponding coordinate does not divide the other
coefficient. With both exponents positive the parenthesized
terms are units. Thus the eigenvalues \(-a_2,a_1\)
cannot be equal and nonzero. The radial germ may therefore
lie in the preserved open although neither form is available.
\end{proof}
\clearpage
\routegroup{Foliations by curves}
\section{The order of the ordinary generator}\label{gl:ordinary}

Return to an arbitrary field \(k\) of characteristic zero.
Let \(0\ne D\in\operatorname{Der}_k K\) for a function field
\(K/k\). On a smooth model take the ordinary saturated
line \(KD\cap\operatorname{Der}_k\). Locally it has a
generator \(T\) unique up to a unit, by clearing denominators
in a tangent basis and dividing out the greatest common
divisor in the factorial regular local ring
\cite[\stacks{0AG0}]{Stacks}.
For example, \(x\partial_x+y\partial_y\) on the plane
lifts on \(y=xu\) to \(x\partial_x\). It still generates
the logarithmic line along the exceptional divisor.
The ordinary generator is now \(\partial_x\).
Thus we must follow the multiplier of a specified field.

Call a regular field log canonical at a point if it has
a unit value or its cotangent action there is nonnilpotent.
This condition is unchanged under multiplication by a unit.
It is open. On the zero locus of evaluations take the
characteristic polynomial of the Jacobian in smooth
coordinates. At a nonclosed point the quotient by the
cotangent space of the local ring contributes only zero
eigenvalues, since the induced action on the residue field
is zero. Thus nilpotence is closed on this locus.

\begin{theorem}[Ordinary tangent lines, {\cite[Theorem 7.1]{glFol}}]\ResultNode{Ordinary tangent lines}
\label{gl:linegoal}
For an integral proper \(k\)-variety \(X\) with function
field \(K\) there is a proper birational morphism
\(Y\to X\) unchanged over a nonempty open which, if \(X\)
is smooth, contains every log canonical closed point of
the saturated line. Finitely many \'etale maps
\(\operatorname{Spec}B_i/H_i\to Y\) cover \(Y\), where
the \(B_i\) are smooth integral affine \(k\)-algebras
with actions of finite abelian groups \(H_i\). On each
\(\operatorname{Spec}B_i\) the extended saturated line
has a generator log canonical at every closed point.
\end{theorem}

Write \(\phi_T(v)=\delta_v(T)\) for the order of
Lemma~\ref{gl:follattice}. At a prime divisor on a higher
model let \(T=cT_v\), with \(T_v\) primitive there.
For an invariant prime \(\phi_{T_v}=0\), since a unit
derivative occurs by primitivity and a logarithmic field
preserves the valuation. Otherwise the derivative of a
uniformizer is a unit and \(\phi_{T_v}=-1\).
Thus for the discrepancy \(a(v,\mathcal F)\) of the
foliated canonical divisor and the indicator \(\epsilon(v)\)
of noninvariance,
\[
 a(v,\mathcal F)=-v(c),\qquad
             \phi_T(v)=-a(v,\mathcal F)-\epsilon(v).
\]
Indeed the dual form taking \(T\) to one takes \(T_v\)
to \(c^{-1}\). Lemma~\ref{gl:folnil} now gives precisely
the discrepancy test \(a(v,\mathcal F)\ge-\epsilon(v)\)
at a closed point.

\begin{example}[An obstruction in the second jet]\ResultNode{An obstruction in the second jet}\label{gl:linejet}
In using the criterion of McQuillan and Panazzolo
\cite[Fact I.ii.4, proof on p.~6]{glMP} one can avoid
the stronger assertion about eigenfunctions modulo powers
of the maximal ideal made in its converse argument.
At the origin of \(\mathbf C^3\) take
\[
       D=(x+y)\partial_x+(y+xz)\partial_y+z^2\partial_z .
\]
Its zero is isolated and the linear part is nonnilpotent.
If \(D^q f=\lambda f\bmod\mathfrak m^3\) for \(q>0\),
a unit \(\lambda\) and \(f\) of order one, the linear
part forces \(\lambda(0)=1\) and, after scaling, \(f_1=y\).
But
\[
              D^q y=y+q xz+\binom q2 yz\bmod\mathfrak m^3 .
\]
On quadratics the \(q\)-th iterate of the linear field
minus the identity has no \(xz\) coefficient in its image,
as one sees on \(xz,yz\) and their invariant complement.
Nor does \(\lambda_1y\) have such a term. This is
impossible even formally. Lemma~\ref{gl:folnil} needed
only that iterates of some function retain order one.
\end{example}

\subsection{A signed normal multiplier}

Use the place and three lists of \S\ref{gl:folplace}.
Assume \(B\) is regular with parameters beginning with
\(b\), and \(S=b^{-c}T\) for an integral vector \(c\)
of either sign is regular, logarithmic along \(b\)
and log canonical. The rational field \(T\) comes from
\(K\).

\begin{proposition}\ResultNode{Proposition}\label{gl:linelift}
A rational chart retaining all three prescriptions admits
\(s\in\Gamma\) with \(x^s\) a Laurent monomial in the
new value parameters such that \(x^{-s}S\) is regular,
logarithmic along \(x',\sigma\), and log canonical.
\end{proposition}
\begin{proof}
The primitive logarithmic generator \(S_0\) exists by the
same factorial argument. If \(S=aS_0\) with \(a\) a nonunit,
then \(S_0\) has a unit value, since otherwise \(S\) has
zero linear part and no unit value. Thus the logarithmic
line is good. The field \(S\) is homogeneous. If it moves
the maximal ideal or has unbounded residue action then
\(a\) is a unit and Proposition~\ref{gl:folunbounded}
applies directly.

Write \(D_0\) for the bounded residue action in the
remaining cases. On \(V=\mathfrak m_B/(\mathfrak m_B^2+(b))\)
write \(A\) for the matrix of its connection, and set
\(\beta_i=\overline{S b_i/b_i}\). We seek a homogeneous
basis and weights with
\[
         x^{-s}\beta_i,\qquad
         \mathcal B_{jl}=x^{\lambda_l-\lambda_j-s}A_{jl}
                        \quad\text{integral for the valuation}.
\]

If \(D_0\ne0\), the degree of \(S\) is zero since the
residue grading is trivial. In each homogeneous piece
choose a cyclic basis by \cite[Theorem 2]{glKatz}.
For a block of length \(a\) write the last row as
\((-h_j)_{0\le j<a}\). Include all nonzero
\(h_j,\beta_i\) on the monomial list. Theorem~\ref{gl:linechart}
gives a residue chart on which \(x^{-\gamma}D_0\) is
logarithmic and log canonical. Indeed add the value of
its normalizing coefficient to the exponent and prescribe
the resulting unit and its inverse. Take
\[
 s=\min\{\gamma,\ v(\beta_i),\ v(h_j)/(a-j)
                        \text{ in all blocks}\},\qquad
                    \lambda_j=js .
\]
The forward entries are one and the last row consists of
\(-h_jx^{-(a-j)s}\). For \(s<\gamma\) either a boundary
entry is a unit or a companion block remains nonnilpotent.

If \(D_0=0\), the action on \(V\) is linear, possibly
shifting degrees. For its characteristic polynomial
\(z^q+\sum_{j<q}h_jz^j\) take
\[
            s=\min\{v(\beta_i),v(h_j)/(q-j):j<q\},
\]
with the two lists of indices independent. This is finite
since the original linear action has diagonal boundary
block \((\beta_i)\), quotient \(A\), and is nonnilpotent.
For \(q>0\) generate a lattice by
\(x^{-js}A^j e\), \(0\le j<q\), on a homogeneous basis
\(e\). Cayley--Hamilton gives stability under \(x^{-s}A\).
Choose generators on a largest absolute determinant.
Their unscaled homogeneous vectors are an \(L\)-basis,
with weights \(js\). This gives integral \(\mathcal B\)
and, unless a boundary entry survives, a nonzero lower
characteristic coefficient on reduction. If \(q=0\)
only the boundary case occurs.

Use precisely the lifting calculation of
Theorem~\ref{gl:follift} with \(h=-s\) and normal weights
\(-\lambda_j\). The unscaled normal basis and the
coefficients of \(S\) in its lifts can be fixed before the
residue chart. Only the weights depend on \(\gamma\).
Thus all nonzero residues, including the normal entries,
can be prescribed in time. The parameters are
\(U_j=x^{-M-\lambda_j}n_j,\ \sigma_i=x^{-2M}b_i\).
The errors in the tangential action lie in
\(\mathfrak n(U,\sigma)\). The mixed coefficients from
the boundary into \(U_j\) have the extra monomial
\(x^{M-\lambda_j-s}\), so vanish on reduction for large
\(M\). The quotient by \((U,\sigma)\) has action
\(x^{-s}D_0\). At \(s=\gamma\) it gives the assertion.
Otherwise all logarithmic scale corrections reduce to zero
since the quotient action is zero or has the additional
positive factor \(x^{\gamma-s}\). The surviving boundary
or normal block proves the assertion.
\end{proof}

\subsection{The order equation}

Let \(X\) be smooth integral proper, \(Z\) the reduced
non-log-canonical locus of the line, and \(W_0\) a normalized
blowup supported over \(Z\) with \(\mathcal I_Z\) invertible
on it. Denote a local generator of this ideal upstairs by
\(f\). At a point over \(Z\), good data for the ordinary
line mean roots \(b_i^m\) in the local ring such that on
the normalization with the roots and \(\mu_m\), at every
point over it, the local rings are regular, the \(b_i\)
extend to parameters and
\[
      f=u\prod b_i^{a_i},\qquad a_i>0,\qquad
      S=T/\prod b_i^{c_i},\qquad c_i\in\mathbf Z,
\]
where \(u\) is a unit and \(S\) is regular, logarithmic
along \(b\) and log canonical. Off \(Z\) take empty data.

A \emph{Cartier bound} is a rational Cartier divisor
\(\Delta\) supported over \(Z\) with
\begin{equation}\label{gl:lineorder}
           \phi_T(v)\le v(\Delta),\qquad
           \phi_T(v_E)=v_E(\Delta)
\end{equation}
for every divisorial \(v\) centred over \(Z\) and every
prime divisor \(E\) on the model over \(Z\), respectively.
Evaluate \(v(\Delta)=v(G)/N\) when \(G\) defines
\(N\Delta\). A change of \(T\) costs only a unit at the
centre. On a given normal open a bound is unique by the
height-one test.

Good data give a bound near the point. Indeed they spread
as in Corollary~\ref{gl:folspread}, using the Jacobian
test for log canonicity and retaining only the vanishing
roots at other points. The omitted factors are units,
and their adjunction is \'etale. Take \(h=b^c,\ G=h^m\).
For an extension \(w|_K=e v\), Lemma~\ref{gl:follattice}
gives
\begin{equation}\label{gl:lineextension}
               \phi_{T/h}(w)=e(\phi_T(v)-v(G)/m).
\end{equation}
The left side is nonpositive by Lemma~\ref{gl:folnil},
also at nonclosed centres. Over a prime divisor it is
nonnegative too, since the field is regular and logarithmic
on \(f\) and hence preserves the discrete valuation.
The roots are units off \(Z\). This proves the assertion.

\begin{theorem}\ResultNode{Theorem}\label{gl:linerel}
Let \(w\) be a real semivaluation on \(W_0\) with good
data for the ordinary line at its support. Let
\(\mathfrak b\) be a coherent ideal cosupported over \(Z\)
of value one. A normalized blowup supported over
\(Y=V(\mathfrak b)\) gives good data and hence a Cartier
bound near the new centre of \(w\).
\end{theorem}
\begin{proof}
Work near the centre with a single local \(T\) from \(X\).
At the support, use the change of roots in
Lemma~\ref{gl:folunit}. On the common \'etale comparison
\(S\) changes by a unit. A unit evaluation is detected
after scalar extension of differentials and the singular
linear action is extended by scalars because the maximal
ideal extends. Thus the hypotheses of
Proposition~\ref{gl:linelift} hold on the normalization
without roots of unity. The residue valuation is nontrivial
since the ideal has value one.

Use the prescriptions in the proof of
Theorem~\ref{gl:newframe} for the generators of
\(\mathfrak b\) and for numerator and denominator of
\(f^m/\prod_i(b_i^m)^{a_i}\), a unit at the support.
The chart has \(\mathfrak b R\subseteq(\prod x'_j)\).
Here \(\mathfrak b\) need not be radical. A power of \(f\)
lies in it, so \(f\) is divisible by every \(x'_j\) by
primality. The order calculation in that theorem still
gives positive exponents on \(t=(x',\sigma)\) for \(f\).
The new field is exactly \(T/h\), with
\[
          h=x^s b^c=x^s(x')^{\sum_i c_i e_i}\sigma^c,
          \qquad b_i=\sigma_i(x')^{e_i}.
\]
All exponents in this expression are integral in the new
lattice, with their signs retained. For the common power
\(N\) in Proposition~\ref{gl:folmodel}, \(h^N\) belongs
to \(K^\times\). The local ind-\'etale comparison there
descends the parameter, unit and field conditions to the
chosen Kummer localization by faithful flatness and the
first-jet test. Conjugates differ by roots of unity, giving
the result at all points over the centre. Finally use
the same addition of a power of \(\mathfrak b\) to the
extended centre ideal as in Theorem~\ref{gl:newframe}.
Only the product divisibility was used in that addition,
so the local ring is unchanged.
\end{proof}
\sectionbreakifneeded
\section{Correcting a Cartier bound after a blowup}\label{gl:linepatch}

The upper inequality in \eqref{gl:lineorder} survives
pullback. Equality may be lost on a new divisor. We
compute the correction from iterated derivatives of the
centre and show that imposing it on a second open preserves
a bound already obtained on the first.

\begin{proposition}\ResultNode{Proposition}\label{gl:linecorr}
On an open with bound \(\Delta\), let \(J\) be supported
over \(Y\subseteq V(f)\). On its normalized blowup \(W\)
there is an ideal \(I\) supported over \(Y\) whose normalized
blowup has a Cartier bound.
\end{proposition}
\begin{proof}
Take \(m\Delta\) Cartier with local equations \(G\).
On the normalization \(C\) in \(K(g,\mu_m)\), \(g^m=G\),
write \(S=T/g\). By \eqref{gl:lineextension} it has order
zero at height one over \(Z\), and nonpositive order for
every divisorial test centred over \(Z\). Off \(Z\) the
cover is \'etale and \(g\) is a unit. Consequently \(S\)
and \(S(f)/f\) are regular by normality. The same argument
applies after any further normal finite cover \'etale
off \(Z\).

For affine generators \(a\) of \(J\), let \(J_j\) on \(C\)
be generated by \(S^i a\) for \(0\le i\le j\).
Choose \(d\ge1\) with \(J_{d+1}=J_d\) on a finite such
cover and \(N\) divisible by \(mj\) for \(1\le j\le d\).
On the chart of \(W\) where \(b\) from the list generates
the ideal put
\[
 H=\bigl(1,(S^j a/b)^{N/j}:1\le j\le d,\ a\text{ in the list}\bigr),
                 \qquad I=\overline{b^N H}.
\]
These fractions are in \(K\), since \(S^j a\in g^{-j}K\)
by logarithmic differentiation of \(g^m=G\). The powers
of the numerators are regular by normality downstairs.
Thus \(b^N H\) is integral and contains the extended \(J^N\).

The ideals \(J_j\) agree on common normalizations. The
fields differ by units, so Leibniz and its reverse comparison
give the assertion including changes of generators. On
these covers \(H\) has the same closure as
\(\mathcal O+\sum_{j=1}^d(J_j/b)^{N/j}\), clearing a common
denominator for fractional ideals. Indeed raise a product
of \(N/j\) factors to power \(N\). A factor of derivative
order \(i\) contributes to \(H^i\), including \(i=0\)
by regularity of \(a/b\). The sum of orders is at most
\(N\) and \(1\in H\), placing this power in \(H^N\).
The reverse containment before closure follows on generators.
Contraction as in \S\ref{gl:folinv} gives one ideal \(I\).

On the normalized blowup \(W'\) of \(I\) the correction
is
\[
       \Delta'=\Delta_{\rm pull}
                       +N^{-1}\operatorname{div}(H\mathcal O_{W'}).
\]
Indeed the extended \(H\) is invertible and equals the
extended \(I\) divided by the extended \(J^N\). For a
divisorial \(v\) centred there over \(Z\), extend with
unchanged scale on \(K\), calling the extension \(w\).
Put \(\lambda=\phi_S(w)=\phi_T(v)-v(\Delta)\le0\).
Then \(w(S^j a/b)\ge j\lambda\) by iteration and
\(v(a)\ge v(b)\). Thus \(v(H)\ge N\lambda\), proving
the upper inequality.

For equality at a prime divisor choose the generator
\(h^N\) of the extended \(H\) at that prime with either
\(h=1\) or \(h^r=S^r c/b\) for an active generator
\(c\), \(1\le r\le d\). Adjoin \(h\) to the root field.
Set
\[
 U=S/h,\quad A_j(a)=S^j a/(b h^j),\quad
 B_1=A_1(b),\quad L_h=U(h)/h .
\]
Normalize the algebra over \(C\) generated by \(h^{-1}\)
and all \(A_j(a)\), \(0\le j\le d\). This gives the
normalization of the above chart in the enlarged field.
Indeed it contains the first ratios \(a/b\), and the next
ratios \(h^{-N},A_j(a)^{N/j}\) for \(j>0\).
Conversely the generators are integral by these powers.
Inserting the intervening finite normalizations leaves
the final integral closure unchanged.

Already before normalization, \(A_{d+1}(a)\) belongs to
the algebra by stabilization, as a combination of
\(h^{-(d+1-i)}A_i(a')\) for \(i\le d\). Now
\[
             U A_j(a)=A_{j+1}(a)-A_j(a)(B_1+jL_h).
\]
Either \(L_h=0\) for \(h=1\), or \(A_r(c)=1\) gives
\(L_h=(A_{r+1}(c)-B_1)/r\). Thus \(U\) acts on this
algebra, including \(C\) and \(h^{-1}\), and on its
normalization by \cite[p.~168]{glSeid}.
It remains logarithmic along \(f\).
At any prime divisor upstairs over our divisor this gives
nonnegative order. Equation~\eqref{gl:lineextension} yields
\(\phi_T(v)-v(\Delta)-v(H)/N\ge0\), as required.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{gl:linecompat}
On an open of \(W\) already carrying a bound \(\Delta_0\),
the closure of the extension of \(I\) to the root charts
of \(\Delta_0\) is preserved by the corresponding field
\(S_0\).
\end{lemma}
\begin{proof}
Use a common normalization for \(g,g_0\) and a common
generator \(T\). Write \(r=g/g_0,\ S_0=rS\), and now put
\(A_j(a)=r^j S^j a/b\).
At height one over \(Z\) with the scale fixed downstairs,
\[
    w(r)=v(\Delta)-v(\Delta_0)\ge0,\qquad
                           \phi_S(w)=-w(r).
\]
The equality for \(\Delta_0\) at this prime is essential.
Iteration gives regularity of the \(A_j(a)\) there.
Off \(Z\) both roots and \(b\) are units. Thus \(r,A_j(a)\)
are regular. Also \(S_0(r)/r,S_0(b)/b\) are regular since
\(S_0\) preserves the valuations at all primes of their
divisors.

Give \(r\) weight one and \(A_j(a)\) weight \(j\).
The products of weight at least \(N\) generate an ideal
with the same closure as \(r^N H\), whose generators are
\(r^N,A_j(a)^{N/j}\). Indeed the \(N\)-th power of each
product lies in \((r^N H)^N\) by counting weights.
The product ideal is preserved since
\[
 S_0 A_j(a)=A_{j+1}(a)+
              A_j(a)\bigl(jS_0(r)/r-S_0(b)/b\bigr).
\]
At \(j=d\) replace \(A_{d+1}(a)\) by a combination
of \(r^{d+1-i}A_i(a')\), \(i\le d\), by stabilization.
No factor loses weight. Preservation passes to the closure
by Seidenberg on the Rees ring. Multiplication by
\((b/r)^N\) retains it by the logarithmic derivative test.
Contract to the cover for \(g_0\).
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{gl:lineunion}
Two opens with Cartier bounds on normalized blowups
supported over \(Y\) admit one such modification
dominating both, with a bound on the union of their
full inverse images.
\end{theorem}
\begin{proof}
The extension of Lemma~\ref{gl:invext} works for a bound
\(\Delta_0\) with preservation by \(S_0\) alone. Include
roots of unity for a common order. The covers are Galois
and their common normalizations on overlaps are \'etale
by unit ratios. The orbit polynomial proof requires no
commutativity of the groups. The schematic closures remain
stable, since changes of \(S_0\) are unit multiples. On
the blowup the ratio calculation of Lemma~\ref{gl:invbl}
lifts \(S_0\), still logarithmic along \(f\).
At every new prime divisor this gives
\(\phi_T(v)\ge v(\Delta_0)\) by \eqref{gl:lineextension},
while the opposite inequality holds by hypothesis. Thus
the old bound pulls back.

On the normalized product blowup impose its map to
the first open by Proposition~\ref{gl:linecorr}. Extend
the correction ideal by schematic closure and blow up
with normalization. The full preimage of the first open
now has a bound. Over the second open the composite is
still a normalized blowup with the right support by
\S\ref{gl:folframe}. Impose that map by the same proposition.
On the overlap use Lemma~\ref{gl:linecompat} and extend
this second correction ideal by the preceding argument,
retaining the first bound. Closing a positive power does
not change the second normalized blowup. The bounds agree
on the new overlap by uniqueness, hence glue.
\end{proof}

\begin{corollary}[The global order divisor]\ResultNode{The global order divisor}\label{gl:lineglobal}
For smooth \(X\) there is a normalized blowup supported
over \(Z\) making \(\mathcal I_Z\) invertible and carrying
a Cartier bound on the whole model.
\end{corollary}
\begin{proof}
Start by blowing up \(\mathcal I_Z\) with normalization.
Apply the induction of Theorem~\ref{gl:wholeframe} to a
point with good ordinary data, initially the generic point.
The good locus is open by the spreading argument before
Theorem~\ref{gl:linerel}. Take as residual set the complement
of that locus in the closure of the point. The support
of each seminorm in the compact space of the induction
therefore has good data. Theorem~\ref{gl:linerel}
gives the new point with those data and strictly larger
local dimension. Induction supplies bounds on opens
containing its lifted closure. No list transport is needed
since the order uses \(T\) on \(X\) throughout. Apply
Theorem~\ref{gl:lineunion} to the finite subcover of
tubes. As in Theorem~\ref{gl:wholeframe}, every required
specialization over the residual set occurs as a centre.
On the remainder take the old local bounds from good
data and glue by uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gl:linegoal}]\SeparateProof{gl:linegoal}
For a smooth base fix a common \(m\) clearing
\(\Delta\) in Corollary~\ref{gl:lineglobal}.
On each root normalization in \(K(g,\mu_m)\) the field
\(S=T/g\) is regular by Proposition~\ref{gl:linecorr}'s
height-one argument. Resolve by Proposition~\ref{gl:vectors},
lifting \(S\). At every closed point over \(Z\), all
divisorial orders of the lift are nonpositive by
\eqref{gl:lineextension} and \eqref{gl:lineorder}.
Lemma~\ref{gl:folnil} gives log canonicity. Elsewhere use
the unchanged \'etale cover and unit multiplication.
If a primitive generator failed the first-jet test, every
regular multiple would fail it too. Thus the ordinary
saturation is log canonical.

Form the proper modification by the quotient argument
of \S\ref{gl:folquot}. The unit ratios give common
\'etale normalizations since the order \(m\) and roots
of unity are common. Neither averaging nor the comparison
on triples requires an abelian group. On each invariant
affine \(B\), shrink around a whole finite orbit to
trivialize the saturated line by the semilocal argument
following Proposition~\ref{gl:vectors}. For the full
group \(H\) take \(H_0=\operatorname{Gal}(K(g,\mu_m)/K(\mu_m))\),
cyclic by its action on \(g\). For a primitive root \(\zeta\),
\[
                        B^{H_0}=B^H[\zeta].
\]
Indeed the minimal polynomial of \(\zeta\) over \(K\)
has coefficients integral over \(k\), hence in \(B^H\)
by normality. Its monic complementary factor in \(z^m-1\)
also has coefficients there. This gives a finite \'etale
domain over \(B^H\), normal in the required field, proving
the equality. Its spectrum thus gives the required \'etale
quotient chart over \(Y\). Take a finite cover. For singular
\(X\) first resolve by \cite[Theorem 1.2.1]{TemkinN}
and compose, retaining the common dense open.
\end{proof}
\sectionbreakifneeded
\section{Orders at real valuations}\label{gl:linevalues}

Uniformizing a given valuation and extending a bound
from divisors to that valuation are different problems.
The first has a solution for every nontrivial real valuation.
For the second there is an exact test and it can fail
on every model.

\begin{theorem}[The projective chart]\ResultNode{The projective chart}\label{gl:lineval}
Fix a nontrivial real valuation \(v\) of \(K/k\), a
projective model \(X\) and a finite \(\Phi\subset K^\times\).
There is a finite Galois extension \(L/K\) with a normal
projective Galois-equivariant model over \(X\), regular
at the centre of a prolongation of \(v\). It has parameters
\(x',u\) there with \(v(x'_j)\) independent and spanning
\(\mathbf Q v(K^\times)\). Inertia acts faithfully on
the tuple \(x'\) by roots of unity. A unit times a Laurent
monomial in \(x'\) rescales \(D\) to a regular log canonical
field logarithmic along \(x'\). Every member of \(\Phi\)
is a unit times such a monomial.
\end{theorem}
\begin{proof}
Use Theorem~\ref{gl:linechart} with the affine generators
at the centre on \(X\) and \(\Phi\) prescribed. In
Lemma~\ref{gl:folcentres} include the roots of unity for a
common power of \(x'\) in the coefficient field. Adjoin them,
\(x'\) and the conjugates of the centres over their respective
preceding coordinate fields to \(K\). Corollary~\ref{gl:realchart}
gives the regular intersection \(S\) for this splitting
field \(L\), with its valuation, parameters and first-jet
test. The multiplier belongs to \(L\), and all unit
factorizations descend by intersection, testing inverses too.

If an inertia element fixes \(x'\), its change of
\(u_j=(y_j-c_j)/x^{\rho_j}\) is zero or a Laurent monomial
times a unit by the conjugate differences. It is regular
and in the maximal ideal, hence is divisible by some \(x'_i\).
Indeed the unit descends to \(S\) and the parameters are
independent primes. Thus the action on cotangents is unipotent
and of finite order, hence trivial. It is then trivial on
every graded piece. A first nonzero difference on any element
of the ring would be multiplied by the group element's
order under iteration, impossible in characteristic zero.
Krull intersection and \(\operatorname{Frac}S=L\) give
faithfulness.

Take the closure of the generic graph over \(X\) of
\(t,x',u\) and all Galois translates as maps to copies of
\(\mathbf P^1\), and normalize in \(L\). This is projective,
with the induced action. Each translate of \(u_j\) is, up
to a constant root of unity, its sum with a conjugate
difference divided by the scale. Either this difference
quotient is in \(S\), or its inverse is in the maximal
ideal and the inverse of the sum belongs to \(S\).
This is exactly where comparability in
Lemma~\ref{gl:folcentres} is used. The chart selected by
the valuation therefore lies in \(S\), as does its local
normalization. The reverse inclusion follows from the
localization description of Corollary~\ref{gl:realchart}.
This proves \cite[Theorem 7.4]{glFol}.
\end{proof}

\subsection{The largest possible limit from prime divisors}

Now use the smooth \(X\), \(T\) and \(Z\) of
\S\ref{gl:ordinary}. On real field valuations centred
over \(Z\) with \(v(\mathcal I_Z)=1\), use pointwise
convergence on \(K^\times\). Include the corresponding
rescalings of divisorial valuations. Put
\[
 \phi(v)=\inf_{a\in K^\times} v(Ta/a),\qquad
 \psi(v)=\inf_{\mathcal U\ni v}\sup\{\phi(w):w\in\mathcal U
                                  \text{ divisorial}\}.
\]
The infimum may be \(-\infty\). A change of the saturated
generator at the centre leaves it unchanged.

\begin{lemma}\ResultNode{Lemma}\label{gl:realloss}
The infimum of shifts of any nonzero \(k\)-derivation
is unchanged under algebraic extension with values fixed
on the ground. If all rational derivations on \(K/k\)
have a finite lower bound on their shifts, so do all
derivations on each finite extension. At every regular
local centre \(B\) essentially of finite type with that
fraction field, the prolonged valuation satisfies
\(w(a)\le C\operatorname{ord}_B(a)\) for some \(C>0\)
and every nonzero \(a\in B\). A log canonical field there
has infimum of shifts at most zero.
\end{lemma}
\begin{proof}
Restriction gives one inequality and settles \(-\infty\).
For finite infimum \(b\) scale the field by an element
of value \(c\ge-b\). The scaled field preserves the
valuation, hence all prolongations by the extension
argument in Theorem~\ref{gl:manytests}. Take \(c=-b\)
in a discrete group or use density, with trivial group
immediate. Separability gives spanning by the extended
derivations over a finite extension, proving the second
assertion.

Complete the parameter differentials to a basis over
\(B\) using smoothness and the conormal injection.
Bound the losses of the dual parameter fields by \(C\).
On initial forms they act in degree \(-1\) as partials.
Differentiating at a nonzero initial monomial of degree
\(d\) gives a unit after \(d\) derivatives in characteristic
zero. This proves the linear estimate. A positive infimum
\(\epsilon\) would exclude unit derivatives and force
an iterate of order \(>C/\epsilon\) to send the maximal
ideal into its square, as in Lemma~\ref{gl:folnil}.
\end{proof}

\begin{theorem}[The divisorial limit]\ResultNode{The divisorial limit}\label{gl:reallimit}
For every global Cartier bound on a proper normal model
unchanged off \(Z\) and with \(\mathcal I_Z\) invertible,
\[
               \psi(v)=\min\{\phi(v),v(\Delta)\}
                         =\inf_{\Delta'} v(\Delta').
\]
The last infimum runs over all such models and bounds,
or just the corrected refinements of any one bound by
Proposition~\ref{gl:linecorr}. Hence if \(\psi(v)<\phi(v)\)
all global bounds take the same smaller value there.
If every rational derivation has bounded loss at \(v\),
then \(\psi(v)=\phi(v)\). In particular this holds at real
Abhyankar valuations. For these bounded-loss valuations
the inequality \(\phi(v)\le v(\Delta)\) also holds on the
local opens constructed
in Theorems~\ref{gl:linerel} and \ref{gl:lineunion}.
\end{theorem}
\begin{proof}
Having centre in a given affine of a proper model is closed,
by nonnegativity on algebra generators and uniqueness of
centres. On a finite such closed cover the local equations
give continuity of \(v(\Delta)\), and the infimum of the
nonzero logarithmic derivative evaluations gives upper
semicontinuity of \(\phi\). Thus \(\psi\) is at most
the displayed minimum.

For the reverse inequality a bound near the centre suffices.
Assume \(\phi(v)>-\infty\). Choose an affine there with
\(\mathcal I_Z=(f)\), \(v(f)=1\), and an equation of a
multiple of \(\Delta\). In a basic neighbourhood of \(v\)
write the finitely many test functions as ratios of regular
functions. Enclose the value of each numerator and denominator
\(a\) by nonnegative rational bounds close enough that even
the closed intervals force the required comparisons.
Use strict bounds except possibly a lower bound of zero.
For each positive endpoint \(p/q\) impose the blowup
of \((a^q,f^p)\), taking the normalized blowup of the product.
At the centre of \(v\) the strictly smaller entry generates
each factor. At any generalization of that centre the
corresponding weak comparisons therefore hold after
normalizing the value of \(f\) to one.

Apply Proposition~\ref{gl:linecorr} with residual set the
whole inverse image of \(Z\). Its correction satisfies
\[
     v(\Delta')\ge\min\{\phi(v),v(\Delta)\}.
\]
Indeed \(\lambda=\phi(v)-v(\Delta)\) is the order of
\(T/g\) by Lemma~\ref{gl:realloss}. Iterating still gives
\(w(S^j a/b)\ge j\lambda\), so \(v(H)/N\ge\min(0,\lambda)\),
even when \(\lambda>0\).
Among prime components of \(f=0\) through the new centre
choose \(E\) maximizing \(c=v_E(\Delta')/v_E(f)\).
Such a component exists by the principal ideal theorem.
Then \(c\operatorname{div}(f)-\Delta'\) is effective
locally by normality, so \(c\ge v(\Delta')\).
The normalized \(v_E/v_E(f)\) is in the chosen neighbourhood
and has \(\phi=c\) by \eqref{gl:lineorder}. This proves
the reverse inequality.

Given \(a\in K^\times\) with \(Ta\ne0\), one of its
regular numerator and denominator, say \(z\), has
\(v(Tz/z)\le v(Ta/a)\). For an integer \(n>v(z)\)
impose \((z,f^n)\) on the affine. Extend globally by
Lemma~\ref{gl:extension} and add \(\mathcal I_Z^n\)
pulled back, retaining the same local ideal. At the centre
\(b=z\) is the pivot. The term of order one in the
correction gives
\[
               v(\Delta')\le v(\Delta)+w(Sz/z)=v(Tz/z).
\]
The unit generator gives \(v(\Delta')\le v(\Delta)\).
This proves the infimum formula even for \(\phi(v)=-\infty\),
since every corrected bound dominates \(\psi\).

Under the finite loss hypothesis take the valuation itself
as a point with generic support on the normalized blowup
of \(\mathcal I_Z\), using that ideal for \(\mathfrak b\).
Theorem~\ref{gl:linerel} and Lemma~\ref{gl:realloss}
give a local equation with \(v(\Delta)\ge\phi(v)\).
Apply the local lower estimate to get \(\psi(v)=\phi(v)\).

Now let \(\Delta_U\) be any bound on such an open of a
supported normalized blowup. Start with the global model of
Corollary~\ref{gl:lineglobal} and apply
Proposition~\ref{gl:linecorr} to the pullback of the ideal
defining that blowup. The resulting normal model maps to
both, by invertibility and normality. Over the preimage of
the open, its global bound \(\Delta'\) is at most the pullback
of \(\Delta_U\). Indeed at each prime divisor over \(Z\) the
first gives equality in \eqref{gl:lineorder} and the second
the upper bound. Elsewhere both vanish. Clear denominators
and use normality. Consequently
\(\phi(v)=\psi(v)\le v(\Delta')\le v(\Delta_U)\).
For an Abhyankar
valuation use Corollary~\ref{gl:alltests} and the Euler
basis of Theorem~\ref{gl:manytests}.
\end{proof}

\begin{example}[Strict loss on every model]\ResultNode{Strict loss on every model}\label{gl:realfailure}
On the complex projective plane take the rational field
given in affine coordinates by
\[
          T=x^3\partial_x+(x^2y+xy-x^3-y^2)\partial_y .
\]
Its coefficients are coprime and its only affine zero is
the origin, with zero linear part. On \(y=xu\) it becomes
\[
           T=xD,\qquad D=x^2\partial_x+(u-x-u^2)\partial_u .
\]
The exceptional divisor \(x=0\) is invariant and the
linear part at the origin has eigenvalue one. Thus \(x\)
is a multiplier with bound \(\operatorname{div}(x)\)
near this point.

The recursion \(F=x+x^2F'+F^2\) gives a unique
\(F\in x\mathbf C[[x]]\) whose coefficient of degree
\(n\) is at least \((n-1)!\). It is transcendental.
Indeed if it solved a nonzero polynomial equation,
Artin approximation \cite[Theorem 1.2, p.~4]{glRond}
would give a convergent solution agreeing past the
maximum order of contact with any other formal root.
There are only finitely many such roots. This would give
convergence of \(F\), contradicting the coefficient growth.

Substitution \(u=F\) now embeds the function field in
\(\mathbf C((x))\), with \(D\) acting as \(x^2 d/dx\).
For the restricted order \(v\) one has \(v(\mathcal I_Z)=1\)
and \(\phi(v)=2\), attained on \(x\). The local bound gives
\(\psi(v)\ge1\) by the lower estimate in the proof above.
Nearby valuations have \(w(y)>w(x)>0\), so they are
centred at this same blowup point and \(w(x)=1\)
by normalization. The local bound applies to the divisorial
ones, giving \(\psi(v)=1\). Thus every global bound has
value one here.
\end{example}
\sectionbreakifneeded
\section{When a formal decomposition survives extra directions}
\label{gl:discrete}

The kernel test has a discrete analogue. It identifies precisely
when one may use the ordinary formal decomposition for a single
derivation in the presence of additional directions that might
act trivially on the field.

Let \(O=K[[z]]\), \(F=K((z))\), in characteristic zero,
and let \(\Delta\) be a finite dimensional Lie algebroid over
\(F\) with bounded anchor. Fix a lift \(\theta\) of
\(z\,d/dz\). Call a module regular if it has a lattice stable
under this lifted Euler operator. For this one direction the
condition agrees with existence of a regulating lattice by
Kedlaya \cite[Proposition 2.2.7]{glKed}. Write \(E(r)\)
for the line with coefficient \(D_g r\) in direction \(g\).
Use \(U_M,K_M\) as in Theorem~\ref{gl:anchor}.

\begin{theorem}[The Euler test]\ResultNode{The Euler test}\label{gl:discanchor}
The following conditions on a finite flat module \(M\) are
equivalent.
\begin{enumerate}
\item After finite extension it splits for all directions
into terms \(E(r_i)\otimes R_i\), with \(R_i\) regular.
\item \(U_M\) has a lattice stable under
\([\nabla_\theta,-]\).
\end{enumerate}
Grouping equal polar parts gives the unique decomposition up
to order into nonzero pieces for which the internal Hom between
two pieces is regular exactly for equal indices. The empty sum
is allowed. If the test holds for \(M\), the decomposition
exists for every \(N\) with \(K_M\subseteq K_N\), allowing
a different finite extension. A module with regular endomorphisms
becomes regular by an exponential twist over its own field.
\end{theorem}

\begin{proof}
We use only the one-derivation case of Kedlaya
\cite[Theorem 2.3.3, pp.~21--22]{glKed}. Indeed take the
differential ring \(O\) with \(O\,d/dz\), independently of the
kernel of the original anchor. This satisfies Hypothesis 2.1.1
there. Differentiating a generator of \((z^n)\) excludes
nonzero proper differential ideals, and testing on \(z\)
gives saturation. The field of constants is \(K\).
The action is \(z^{-1}\nabla_\theta\).
We obtain the stated decomposition for this direction over a
finite extension, which can be enlarged to \(K'((z^{1/m}))\)
by \cite[Remark 2.1.4]{glKed}. Derivations extend uniquely
and remain bounded by evaluation on a finite field basis.
The Euler derivation on this field is \(m^{-1}t\,d/dt\)
for \(t=z^{1/m}\). In particular it preserves the integral
ring, and the Euler logarithmic derivative of any nonzero
scalar is integral.

Regularity is stable under subobjects, quotients, duals and
tensor products by intersection, image and the corresponding
lattice operations. It descends by intersecting a stable lattice
with the original space, since the lattice lies between two
powers of \(z\) times the coordinate lattice. A regular module
of positive rank twisted by a nonzero polar part \(r\) is
irregular. The trace of its Euler matrix changes by the rank
times \(\theta r\), while any basis change adds only an integral
logarithmic derivative. In fact no such twist has a nonzero
regular submodule, by twisting back. Thus the off-diagonal
Hom spaces between different polar parts have no nonzero
regular submodule.

Suppose \([\theta,-]\) preserves a lattice in \(\Delta\).
This remains so after the indicated extension, by Leibniz.
For two different Euler pieces \(M_i,M_j\), with projections
\(P_i,P_j\), consider
\[
 \Delta\longrightarrow\operatorname{Hom}(M_i,M_j),\qquad
        h\longmapsto P_j\nabla_h|_{M_i}.
\]
This is linear in the field sense on \(M_i\), since the
derivative term is killed by \(P_j\). It is linear in \(h\)
and intertwines the Euler connections by flatness and
horizontality of the projections for \(\theta\). Its image
is regular and therefore zero. Thus the Euler pieces are
stable for every direction. Removing \(E(r_i)\) now gives
regular \emph{flat} modules. The trace test gives the stated
Hom criterion. Between different classes a horizontal map is
zero, so projections from one such decomposition to another
identify the same pieces.

For the test as stated, the image of the anchor has a stable
lattice given by its operator unit ball. The norm is genuine
there, equivalent to a coordinate norm, so the ball is a
lattice over the discrete valuation ring. Commutation with
the Euler derivation preserves it. In \(\Delta/K_M\) lift a
basis of this lattice and adjoin a stable lattice basis of
the kernel \(U_M\). Multiply all lifts by \(z^n\) for large
\(n\) to make the cross terms integral. This adds just \(n\)
on the lifted diagonal. The preceding argument now applies
to the quotient, hence to \(M\) and all the indicated \(N\).
Conversely, in a simultaneous splitting the image of the
anchor kernel lies in the direct sum of the diagonal
endomorphism spaces. It is stable under the Euler operator,
so regularity there descends as above.

Finally a module with regular endomorphisms has only one polar
part after extension, by the Hom test for the Euler direction.
The negative part of its normalized Euler trace is basis
independent and becomes the derivative of that polar part.
Divide each negative monomial by its Euler eigenvalue.
This recovers the polar part over the original field.
Twisting by its negative and descending regularity proves the
claim. The same argument applied to the pieces of any
decomposition satisfying the Hom test shows that each has
one class and these are distinct, as used in uniqueness.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{gl:discbracket}
A stable bracket lattice in \(\Delta\) suffices for the
decomposition on every module. In particular, an injective
anchor suffices.
\end{corollary}
\begin{proof}
Use its intersection with the anchor kernel and the image
in \(U_M\). For the injective case use the operator unit ball.
\end{proof}

\begin{example}[The lift matters]\ResultNode{The lift matters}\label{gl:disclift}
Let the kernel have constant basis \(a,b\), \([a,b]=b\),
commuting with \(\theta\). On columns let \(\theta\) act by
differentiation and \(a,b\) by \(\operatorname{diag}(1,0)\)
and \(E_{12}\), respectively. These operators have the
required brackets. The constant lattice in their image passes
the test. Replacing the lift by \(\theta+z^{-1}a\) gives the
Euler coefficient \(z^{-1}\) on the line \(FE_{12}\), which
cannot be removed by an integral logarithmic derivative.
\end{example}

\begin{example}[An irregular kernel]\ResultNode{An irregular kernel}\label{gl:discfailure}
The distinction in \cite[Definition 1.1.1]{glKed} between
the stated anchor and injectivity in practice matters even
for rank two. With \(K=\mathbf Q\) take the directions
\(O\partial\oplus F f\), where \(\partial=d/dz\), \(D_f=0\)
and \([\partial,f]=z^{-2}f\). This is a semidirect product
by the connection \(\partial+z^{-2}\) on the abelian ideal.
It satisfies the Leibniz identity, local simplicity, boundedness
and saturation as above. The field rank is two, as permitted
by \cite[Hypothesis 2.1.1]{glKed}.
On columns take
\[
        \nabla_\partial=\partial+\operatorname{diag}(z^{-2},0),
        \qquad \nabla_f=E_{12}.
\]
Their commutator is \(z^{-2}E_{12}\). The single Jordan
block for \(f\) precludes any nontrivial direct splitting,
even after finite extension or exponential twist. The
endomorphism module has the irregular Euler line \(FE_{12}\)
of coefficient \(z^{-1}\), so no twist is regular either.
Adding a multiple of \(f\) to the lift does not change
this line.

In every representation with \(B=\nabla_f\), flatness gives
\(\partial\operatorname{tr}(B^j)=jz^{-2}\operatorname{tr}(B^j)\)
for \(j>0\). The logarithmic derivative test forces zero traces
and hence nilpotence. The same applies after completing the
algebraic closure because the Euler derivation is nonexpanding
on each finite extension. In particular all scalar cocycles
kill \(f\).

Even the norm bound in \cite[Proposition 2.2.8]{glKed} needs
care with a kernel. Change the bracket to \([\partial,f]=0\)
and let \(\nabla_\partial=\partial,\ \nabla_f=1\) on a line.
The standard lattice is regulating for \(z\partial\), but
\(z^{-1}f\), of operator norm zero on the field, does not
preserve it.
\end{example}

\subsection{Several directions in the polygon test}

\begin{proposition}\ResultNode{Proposition}\label{gl:kedscale}
For a complete nonarchimedean field \(F\) of residue
characteristic zero with commuting derivations of rational
type, the scale projections for one direction are horizontal
for all and commute with the other projections. The resulting
absolute scale multiset is unchanged by complete based
extension retaining the same rational parameters.
\end{proposition}
\begin{proof}
Use Kedlaya \cite[Proposition 1.6.3]{glKed} separately
for each direction. Rational type gives equality of the
nonzero operator and spectral norms, as required there.
For two different scales of \(\nabla_i\) the off-diagonal
block of \(\nabla_j\) is linear by Leibniz and commutes
with \(\nabla_i\) by flatness. Its image would have both
scales if nonzero. The same argument with a horizontal
projection in place of \(\nabla_j\) gives commutation.

Thus on a simple module each direction has a single scale.
Choose a cyclic vector \emph{for that direction} by
\cite[Lemma 1.3.3]{glKed}. The cyclic basis persists and
the polygon is unchanged over the extended field. The
one-direction theorem gives that scale on every nonzero
subquotient there. Take the maximum by
\cite[Proposition 1.5.3]{glKed}, keeping dimension as
multiplicity. Extend a composition series for the general
case. This supplies the projection and cyclicity steps in
\cite[Proposition 1.6.4 and Lemma 1.6.5]{glKed}.
\end{proof}

For the direction choice consider the \(y\)-adic field
\(\mathbf C(x)((y))\) with rational parameters \(x,y\)
and the commuting operators
\[
       \nabla_x=\partial_x+\begin{pmatrix}0&1\\ x&0\end{pmatrix},
                    \qquad \nabla_y=\partial_y .
\]
The second axis is unstable under \(\nabla_x\). A common
stable line \((1,r)\) would have \(r\in\mathbf C(x)\)
and \(r'=r^2-x\). For nonzero \(r\) of degree \(m\)
at infinity the right side has degree
\(\max(2m,1)>m-1\), and zero fails too. Yet the first
basis vector is horizontal, hence noncyclic, for \(y\).

Count widths in \cite[Definition 1.6.1]{glKed} over
\([-\deg P,0]\) only. For \(P=T\) and \(\partial=x\partial_x\)
over \(\mathbf C((x))\), both norms are one and the
terminal ray would give infinite multiplicity in dimension
one. With zero derivation assign trailing powers of \(T\)
slope \(+\infty\). Also remove the leading scalar on the
left and require monic factors of positive degree in
Lemma 1.6.2, since \( (T-x^{-1})T=2(T-x^{-1})(T/2)\).
Even with these conventions clipping slopes at the norm
cannot detect strictness there. This accounts for the
separate matrix test in Proposition~\ref{gl:folgauge}.

\clearpage
\routegroup{Principalization in large characteristic}
\section{Measuring the specialization of weights}\label{fr:lc}

The construction of \cite{LC} works without restrictions on the
imperfection of the residue fields. It uses a numerical bound on their
positive characteristics instead. A second feature is equivariance of
the final ideal in equal characteristic. The local problem behind both
features is to find a filtration which minimizes a score and is
intrinsic even under change of finite projection. We first prove the
strict comparison that gives uniqueness. A useful simplification is
to choose the degree of the auxiliary polynomial \emph{before}
applying the trace. This lets us average over a ball even when the
original equations have arbitrarily large inseparable degree.

\subsection{Projections}

Let \(A=k[[y_1,\ldots,y_n]]\). A centre \(C=(Y,w)\) consists of
regular parameters with nonnegative real weights. Write \(C(a)\)
for the ideal of terms of weight at least \(a\), \(\nu_C\) for the
minimum weight. Terms in weight-zero letters can be collected into
coefficients. The values in any bounded interval form a finite set.
For a monic system \(f_j(T)\) of degree \(\mu>0\), require
\(w_i\le1\). A centre with translations \(h_j\in A\) is admissible if
\[
 [T^{\mu-i}]f_j(T+h_j)\in C(i)\qquad(1\le i\le\mu).
\]
Equivalently, all roots of each translated polynomial have value at
least one, for any extension to an algebraic closure of the fraction
field. This follows by elementary symmetric functions in one direction
and the unique term of least value at a putative smaller root in
the other. More generally use \(C(ia)\) for the root test at \(a\).

Fix a gauge \(g=(c_0,\ldots,c_{N-1})\) of strictly decreasing positive
numbers linearly independent over \(\mathbf Q\). For \(n\le N\) put
\(\psi_g(w)=\sum_{i<n}c_iw_i^\downarrow\), where the weights are
sorted in decreasing order. This is a convex function, the maximum
over permutations. Write \(s(F)\) for the infimum over admissible
choices for the system \(F\), allowing \(+\infty\). For instance
\(T^p-y^b\) in characteristic \(p\) with \(b>p\) prime to \(p\)
has minimum \(c_0p/b\). No translation cancels the \(y^b\) term.

\begin{lemma}\ResultNode{Lemma}\label{fr:wprojection}
Let \(D\) be complete local Noetherian with infinite residue field
\(k\), admitting a finite injective local projection \(A\to D\)
inducing the identity on \(k\), torsion-free of rank \(r\). All such
finite projections are torsion-free. The minimum rank is the
multiplicity \(e(D)\). It is attained exactly when
\(Q=(y)D\) reduces the maximal ideal \(\mathfrak m\), equivalently
when the characteristic polynomials of any algebra generators admit
translations with all weights one. One can then subtract their
residues. If \(n>0\) and one conjugate of some \(u\in\mathfrak m\)
has order \(\lambda<1\) over the order valuation of \(A\), then
\[
 r-e(D)\ge(1-\lambda)^n.
\]
If the source instead has residue field \(l\subset k\) of finite
index \(f\), keeping the same parameters and taking a coefficient
field of \(D\) gives rank \(r/f\).
\end{lemma}
\begin{proof}
All associated components have dimension \(n\) by torsion freeness,
so every projection injects on them by dimension. Apply
\cite[8.3.7, 8.3.9, 11.2.6, 11.3.1]{frHS} to \(\mathfrak m\)
and to \(D\) as module over its regular source. A reduction on
\(n\) elements exists and gives a projection by completeness and
dimension. Lengths are unchanged for equal residue fields, so
\(e(Q,D)=r\), and Rees's theorem applies by completeness and
equidimensionality. For a residue extension, length over the source
is multiplied by \(f\). The same parameters give finiteness by
completeness over the new source, proving the last assertion without
requiring compatible coefficient fields.

Take characteristic polynomials on the generic algebra. Their
coefficients are integral and lie in \(A\) by normality. Over an
algebraic closure the roots are the images in all geometric factors,
counted with their local lengths. The kernel of
\(A\to\mathfrak m^t/Q^t,\ a\mapsto au^t\) lies in
\((y)^{\lceil(1-\lambda)t\rceil}\) since all images of \(D\)
have nonnegative order. Comparing leading lengths gives the asserted
bound. Thus rank equality gives the coefficient test after residue
translation. Conversely the translated generators are integral over
\(Q\) by Cayley--Hamilton and generate \(\mathfrak m\) together with
\(Q\), giving a reduction by finiteness of Rees algebras.
In dimension zero residue translation gives nilpotents directly.
\end{proof}

\subsection{The size of the prime}\label{fr:wgauge}

Use the constants of \cite[\S3.1, Proposition 3.4]{LC}
\[
 \kappa_n=\tfrac12 6^{1-n},\qquad L_n=100\cdot200^{n^2},
\]
\[
 B_n(r)=4006nr/\kappa_{n-1},\qquad M_n(r)=10^5 nL_n B_n(r)
\]
with the last two defined for \(n\ge2\). Condition \(G\) requires on
every suffix of length \(n\ge2\), renumbered from zero, that
\[
 r=c_1/c_{n-1},\qquad c_0/c_1\ge8nM_n(r),\qquad p\ge B_n(r).
\]
It passes to every segment by monotonicity. A good gauge also
satisfies \(p\ge20c_0/(\kappa_N c_{N-1})\).
For the dimension bound \(d\), put \(N=d+2\),
\(R_1=1,\ R_n=16nM_n(1)R_{n-1}^2\) and
\[
 P(d)=\left\lceil\max\left\{20R_N/\kappa_N,\
             \max_{2\le n\le N} B_n(R_{n-1})\right\}\right\rceil .
\]
Starting from 1, prepend to a list beginning at \(r\) any number
between \(8nM_n(r)r\) and twice this outside its rational span.
The new first coefficient is at most \(R_n\). This gives one gauge
good for every \(p\ge P(d)\), with \(\log P(d)=O(2^d)\) since
\(\log R_n=2\log R_{n-1}+O(n^2)\).

\subsection{The reduced filtration}

Let \(k\) have characteristic \(p>0\), \(E/k((t))\) be finite
separable, \(O\) its complete valuation ring, and
\(\xi\in\mathfrak m_O^n\). For
\[
 \Lambda=k[[t,X]],\qquad A=k[[X]],\qquad B=E[[X]],
\]
write \(\epsilon\) for expansion from \(\Lambda\) to \(B\) by
\(X\mapsto \xi+X\) and a bar for reduction modulo \(t\).
For a centre \(C=(Y,w)\) on \(B\) let \(\nu=\nu_C\),
\(W=\sum w_i,\ R=\max w_i\), and
\[
 \bar u(f)=\max_{\bar F=f}\nu(\epsilon F),\qquad
 \Delta(U)=W-\sum_i\bar u(U_i)
\]
for special parameters \(U\). For \(f\ne0\) the maximum exists,
bounded by \(R\operatorname{ord} f\) by reduction over \(O\).
The levels are ideals and values are superadditive on products.
For positive weights each finite level contains a power of the
maximal ideal. Indeed the minimal polynomial of each \(\xi_i\)
reduces to a pure power by uniqueness of the extension of the
valuation, and its expansion has positive value.

\begin{lemma}\ResultNode{Lemma}\label{fr:wtrace}
Use any special parameters \(z\), any \(q=p^e\), and an additive
\(\ell:k\to k\) satisfying \(\ell(b^qc)=b\ell(c)\). Put
\[
 [z^\alpha]\mathcal Tf=\ell([z^{q\alpha+(q-1)\mathbf1}]f).
\]
Then \(q\bar u(\mathcal Tf)\ge\bar u(f)-(q-1)W\).
The same bound holds before reduction in coordinates \(t,Z\)
lifting \(t,z\), selecting exponents \(qj\) in \(t\) for output
\(t^j\).
\end{lemma}
\begin{proof}
The latter operator \(P\) reduces to \(\mathcal T\) and satisfies
\(P(b^qF)=bP(F)\) by convolution. This rule extends across expansion.
First invert \(t\) by clearing \(q\)-power denominators. For a basis
\(e_i\) of \(E/k((t))\), \(e_i^q\) is again a basis by separability.
Extend by \(\sum e_i^q F_i\mapsto\sum e_iP(F_i)\). Expanding a
multiplier in the basis gives the same rule. The new ring is
\(O[[X]][1/t]\) by finite freeness. Conjugate by translation there,
which is defined integrally by completeness. The operator extends
to the \((X)\)-adic completion \(B\) since terms of degree at least
\(qh+n(q-1)\) are in the ideal of \(X^{q\gamma}\) with
\(|\gamma|=h\). In the \(Y\) coordinates each generator \(Y^\alpha\)
of a level contributes a factor
\(Y^{\lfloor\alpha/q\rfloor}\) in the output. Its weight proves
the bound, and applying this to attaining lifts proves the claim.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:wcap}
Put \(\beta_i=\bar u(U_i)\), \(\Delta=\Delta(U)\).
Then \(\Delta\ge0\), and for \(s\ge1\)
\[
 \bar u(\partial^{[s]}_{U_i}f)\ge
 \bar u(f)-s\beta_i-(2s-1)\Delta .
\]
The loss is also at most \(sR\). Thus a monomial valuation in \(U\)
dominating \(\bar u\) still dominates on capping each weight at
\(\min(R,\beta_i+2\Delta)\).
\end{lemma}
\begin{proof}
Take attaining lifts \(Z_i\). The recentered expansions \(G_i\)
are parameters by reduction of the linear determinant. They have
values at least \(\beta_i\), whence
\(\beta^\downarrow\le w^\downarrow\) termwise by the linear parts.
The Jacobian \(J=\partial G/\partial Y\) has entries of value at
least \(\beta_i-w_j\), and cofactors give
\(\nu((J^{-1})_{ji})\ge w_j-\beta_i-\Delta\).
Solve \(G(Y+D)=G(Y)+Te_i\), \(D=\sum_{s>0}D_sT^s\).
Then
\[
 \nu(D_{s,j})\ge w_j-s\beta_i-(2s-1)\Delta .
\]
Indeed a Taylor term of order \(h\ge2\) in row \(l\) at index \(s\)
has value at least \(\beta_l-s\beta_i-(2s-h)\Delta\) by induction,
as the \(w\)-costs of differentiation cancel. Applying \(J^{-1}\)
costs one further \(\Delta\). For any series the same computation
with \(h\ge1\) gives the claimed loss, and the crude bound \(sR\)
follows from Taylor order at most \(s\). For an expanded lift these
coefficients are expanded derivatives in \(Z_i\), by composition
first in the integral recentered coordinates over \(O\) and then in
\(Y\). Reduce to conclude. For each monomial of \(f\) differentiate
away exactly its exponents on the capped letters. The remaining
monomial survives, so its old weight plus the indicated losses
bounds \(\bar u(f)\) from above.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:wproject}
Suppose \(k\) infinite, \(n\ge2,\ w_0=R>0\).
A linear choice over \(k\) allows the presentation
\[
 Y_0=\xi_0+X_0-\widetilde c(X'),\qquad Y'=Y'(X')
 \quad (X'=(X_i)_{i>0})
\]
without changing the levels, with a special graph \(X_0-c(X')\)
attaining the maximum \(\beta_0\) of \(\bar u\) on parameters.
For any such presentation and graph of value \(\beta\) through
the origin, the reduced tail filtration satisfies
\[
 \bar u'(f(c,X'))\ge(\beta/R)\bar u(f) \quad(f\ne0).
\]
\end{lemma}
\begin{proof}
Take the first axis transverse to both the generic first parameter
and a special maximizing parameter, possible by infinitude.
Solve both graphs implicitly and restrict remaining generic
parameters to the first graph. The discarded multiples of the
first parameter preserve all levels in both directions because
\(R\) is maximal. For \(\beta>0\), solve the attaining lift of
the special graph for \(X_0=C(t,X')\). The expanded factor
\(Y_0+\widetilde c-C(t,\xi'+X')\) has value \(\beta\).
Restrict an attaining lift of \(f\) to this graph. In the generic
expansion this replaces \(Y_0\) by a tail series of zero constant
and value at least \(\beta\), retaining at least \(\beta/R\)
of every weight. Both substitutions agree by integral composition.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:wmat}
Assume \(k\) separably closed and the weights positive.
For a generic matrix \(g\) put \(L=k(g)^{\rm sep}\) and take
\(X=gX_{\rm old}\). Extension to \(L\) and this substitution carry
each reduced ideal to its extension in the new coordinates. The
new ideals are preserved by coefficient automorphisms \(\sigma\)
over \(k\) accompanied by \(X\mapsto\sigma(g)g^{-1}X\).
Any dominating centre after extension descends with the same
weights and individual reduced values.
\end{lemma}
\begin{proof}
The field \(k\) is algebraically closed in \(L\), by separability
over \(k(g)\). Thus \(k((t))\) is algebraically closed in \(L((t))\)
by successively reading the first Laurent coefficient in a polynomial
relation scaled to have nonzero reduction. Hence a primitive
polynomial for \(E\) stays irreducible, since the coefficients of
any factor are algebraic. In the old coordinates any \(k\)-linear
functional \(L\to k\) extends coefficientwise and by tensoring with
\(O\), then inverting \(t\). It commutes with expansion by convergence
in this finite free lattice, and preserves the generic levels by
\(E\)-linearity. On finite special jets all these functionals
detect membership in an extended subspace. The levels contain
powers of the maximal ideal, so this proves the assertion. The
semilinear action fixes the extended generators.

Undo the matrix. All dominating weights are positive by the same
power containment. Truncate the new parameters far enough that
the errors have weight above every parameter weight, and preserve
the jets testing each reduced value and exclusion at the next value.
In the finitely generated coefficient algebra invert the linear
determinant and a nonzero linear test for each exclusion.
Inverse substitution has coefficients in this algebra. For every
old level element the forbidden coefficients vanish there, so
every specialization preserves domination simultaneously.
Specialize into \(k\) by presenting a finite separable extension of
\(k(g)\) containing the coefficients by a primitive element,
avoiding denominators and discriminant, then taking a root.
\end{proof}

\subsection{A strict limit estimate}

\begin{example}[Equality of orders]\ResultNode{Equality of orders}\label{gl:weightequality}
Strict improvement must concern the score. A polynomial can
retain its entire order under a change of weights. For instance,
take a separably closed imperfect field \(k\), \(a\in k\setminus
k^p\), and a root \(\alpha\) of \(\alpha^p=a+t\alpha\) over
\(k((t))\). It is integral over \(k[[t]]\). Specializing
\((0,0,t\alpha)\) gives the origin, where \(x^p-(a+z)y^p\)
has order \(p\). At the moving point write
\[
           x^p-(a+z)y^p=(x-\alpha y)^p-(z-t\alpha)y^p.
\]
For weights \(1,1-1/(2p),1/2\) on \(x-\alpha y,y,z-t\alpha\)
both distinct monomials still have weight \(p\). The following
estimate specifies the quantity whose loss can be forced.
\end{example}

\begin{theorem}[Limit lemma]\ResultNode{Limit lemma}\label{fr:wlimit}
Suppose \(k\) separably closed, \(n\ge1\), all weights positive
and \(G\) satisfied. There is a centre \((U,v)\) dominating
\(\bar u\), with \(v_i\le R\) and
\[
 \psi_g(v)\le\psi_g(w)-\kappa_n c_{n-1}\Delta(U).
\]
\end{theorem}
\begin{proof}
For one letter the minimal polynomial of \(\xi\) of degree \(h\)
expands to the variable times a unit by separability. By
Weierstrass division its powers contract exactly, so the reduced
level \(a\) is \((X^{h\lceil a/R\rceil})\).
Take weight \(R/h\). For \(h=1\) the defect vanishes, and for
\(h\ge2\) the decrease is at least \(c_0R/2\).

For \(n\ge2\) use the matrix of Lemma~\ref{fr:wmat}, denoted
\(g_0\) to distinguish it from the gauge. Its inverse first column
satisfies both transversality conditions of Lemma~\ref{fr:wproject}
by genericity. Maximality persists by extension of the levels
modulo the square. Split and apply induction with the tail gauge,
giving special tail parameters \(z'\) of reduced tail values \(a_i\),
defect \(e\), and dominating weights \(b_i\) capped by
Lemma~\ref{fr:wcap}. Thus
\[
 0<b_i\le R,\quad a_i\le b_i\le a_i+2e,\quad
 \psi_{\rm tail}(b)\le\psi_{\rm tail}(w')-K e,\quad
 K=\kappa_{n-1}c_{n-1}.
\]
Use \(z_0=X_0-c(X')\) maximizing \(\bar u\) with value
\(R-\eta\). Then \(\bar u(z_i)\ge a_i\) for \(i>0\).
The weights \(R,b+\eta\) dominate. Indeed the coefficient of
\(z_0^j\) in \(f\) is a Hasse derivative restricted to the graph.
For \(h=\bar u(f)-jR>0\) its \(b\)-value is at least
\(h(R-\eta)/R\) by projection, and its order at least \(h/R\)
by the elementary order bound before restriction. Adding \(\eta\)
suffices. This finishes if \(\eta=0\).

\paragraph{A failed trial selects a term.}
Set \(D=\max(\eta,e)\), \(B_*=4006n c_1/K\),
\(M=10^5nL_nB_*\), \(m=\lfloor B_*/2\rfloor\).
Thus \(D\le nR,\ B_*/3\le m<p\).
Include \(b_0=R\). Choose \(Z=100D\cdot200^j\) for
\(0\le j\le n^2\) so that no distance between entries of \(b\)
belongs to \((Z/100,2Z]\), since each excludes at most one choice.
Group entries within \(Z/100\). Give the top group \(H\) weight
\(r=R-x\), and each lower group its maximum plus \(Z\). Choose
\(Z/(2M)<x<Z/M\) so \(r\) lies outside the rational span of the
lower weights. Denote the trial valuation by \(v\).
If it dominates we are done. The defect is at most \(\eta+e\)
and the score decreases by at least
\[
 Ke+c_0x-1.01n c_1Z\ge (K/6)(\eta+e)
\]
by \(c_0x>4n c_1Z\).

We record the slightly more general failure test with another
first graph \(z_0^*=X_0-c^*\) in place of \(z_0\), if
\(R,b+Z_a\) in these coordinates dominate for \(0\le Z_a\le Z/50\).
For any automorphism \(\tau\) preserving \(\bar u\), each monomial
of \(\tau z_i\) in the starred coordinates has dominating weight at
least \(b_i-2Z/100\). A monomial meeting \(H\) has trial weight at
least \(r\). A product of at least two low letters gains at least
\(2(Z-Z_a)\), and a single low letter must be in the same or
a higher group by the gap. Thus the trial value is at least the
assigned weight. Taking the identity shows that changing the first
graph preserves trial ideals in both directions. Applying the bounds
also to the inverse shows that every \(\tau\) preserves the trial
valuation.

If domination fails choose \(Q_0\) with \(v(Q_0)<\bar u(Q_0)\).
Its initial form \(F\) is homogeneous of some degree \(j\) in
the top letters. The semilinear symmetries of Lemma~\ref{fr:wmat}
act on these letters by linear forms in them alone, and on the
low graded ring by automorphisms. We can make \(F\) survive
restriction to the first top axis. Indeed let \(A_0\) be the linear
matrix of the starred coordinates, so \(A_0e_0=e_0\).
Prescribe \(\sigma(g_0)=g_0u\) for any \(u\in{\rm GL}_n(k)\).
The column of first-letter coefficients after undoing the
coefficient action is
\(A_0g_0u g_0^{-1}e_0\), since \(g_0u g_0^{-1}\) is fixed by
\(\sigma\). Its top part avoids the zero set of a chosen nonzero
low-monomial coefficient of \(F\) for some \(u\), by surjectivity
on all matrices over \(L\) and density over \(k\). Undoing the low
automorphism proves survival. Thus for the transformed \(Q\) the
lexicographically last term of minimum weight has monomial
\((z_0^*)^j(z')^\gamma\) with only low tail letters. Comparison gives
\[
 jr+\gamma\cdot b+Z|\gamma|\le v(Q)<\bar u(Q)
 \le jR+\gamma\cdot b+Z_a|\gamma|.
\]
In particular \(j>0,\ |\gamma|<2j/M\).

\paragraph{Preparing in degree below \(p\).}
Return to \(c^*=c,\ Z_a=\eta\). For large \(q=p^h\) set
\(A_q=\lfloor((m+1)q-1)/j\rfloor\) and trace
\[
 Q^{A_q} z_0^{(m+1)q-1-A_q j}
          \prod_{i>0} z_i^{q-1-A_q\gamma_i}.
\]
All exponents are nonnegative by \(2(m+1)<M\). The last minimum
term comes uniquely from repeating the selected term. Take \(\ell\)
nonzero on its coefficient using a basis over \(L^q\). The trace
has pure \(z_0\)-order \(m\), since a lower pure power would require
a smaller trial weight. Its reduced value by Lemma~\ref{fr:wtrace}
is at least
\[
 \frac{A_qj r+(q-1)(\sum_{i>0} a_i-W)}q
 \longrightarrow mR-e-(m+1)x .
\]
Prepare an attaining lift in \(X_0\) over the integral tail for a
sufficiently large \(q\). The resulting distinguished monic \(P\)
has degree \(m\) and \(\nu(\epsilon P)\ge m(R-\delta)\), where
\(m\delta=e+(m+2)x\). Its Hasse derivative of order \(m-1\)
divided by \(m\) reduces to a graph with value at least
\(R-m\delta\). Thus \(\eta\le m\delta\). Since
\((m+2)x\le D/100\), we have \(e>0\) and
\[
 \delta\le2e/m\le6e/B_*<R/1000.
\]

\paragraph{A majority ball and an integral graph.}
Over the completed generic and special tail fields with their
monomial valuations (using \(b\) on the special side), take roots
\(u_i\) of \(\epsilon P\) in \(Y_0\) and \(s_i\) of \(\bar P\) in
\(X_0\), in algebraic closures with multiplicity. The first have
nonnegative value, the second positive by distinguishedness.
For \(E(v)=(R-\operatorname{val}v)_+\), multiplicativity of the
Gauss valuation at weight \(R\) gives
\[
 \sum_i E(u_i)\le m\delta,\qquad
 \sum_{i,j}E(s_i-s_j)\le2m^2\delta .
\]
Indeed the monic polynomial of ordered differences has integral
tail coefficients by symmetry. Common translation cancels, so
the generic estimate from \(E(u_i-u_j)\le E(u_i)+E(u_j)\)
transfers coefficientwise by tail domination.
Choose a row of sum at most \(2m\delta\). The ball about its centre
of valuation radius \(R-8\delta\) contains at least \(3m/4\) roots
and is Galois stable, since every conjugate intersects it.
As \(m<p\), its roots are separable and their count invertible.
Their mean \(h\) belongs to the completed special field, lies
in that ball and satisfies \(\sum_iE(s_i-h)\le10m\delta\).

For a new large \(q\) write \(2q-1=Am+l,\ 0\le l<m\), and put
\(J=\bar P^A X_0^l,\ C_0=[X_0^{q-1}]J\).
Then
\[
 [T^{q-1}]J(T+h)=C_0+h^q,\qquad
 \nu_b(C_0+h^q)\ge qR-10Am\delta-lR\ge q(R-21\delta).
\]
The identity follows by Frobenius. Every contributing product
selects \(q\) translated roots, with deficit bounded by that of
the full list. Apply the tail extraction
\(\Pi(H)=\sum_\alpha \ell([z'^{q\alpha}]H)z'^\alpha\)
with \(\ell(1)=1\). It divides the lower value bound by \(q\)
and satisfies \(\Pi(B^qH)=B\Pi(H)\), so extends with the same
bound by clearing \(q\)-power denominators and completing.
Then \(c_*=-\Pi(C_0)\) is an integral series with
\(\nu_b(c_*-h)\ge R-21\delta\). In particular it vanishes at zero.
The trace in \(X_0,z'\) of \(J\prod_{i>0}z_i^{q-1}\)
is \(X_0-c_*\), giving
\[
 \bar u(X_0-c_*)\ge
 \frac{Am(R-\delta)-(q-1)(R+e)}q \ge R-e-3\delta .
\]

\paragraph{One graph for all levels.}
Put \(r_*=R-21\delta\). For \(a=\bar u(f)>0\) finite take an
attaining \(F\). Form the characteristic polynomial in \(T\)
of multiplication by \(F(t,X_0+S,X')\) modulo \(P\), using
Weierstrass division over the integral tail with \(S\) adjoined.
Give \(S\) weight \(r_*\). After generic expansion the roots are
the polynomial remainders evaluated at \(\widetilde c+u_i\),
including repetitions by the flag of successive linear factors.
Their values are at least
\[
 \bigl(1-(21\delta+E(u_i))/R\bigr)a .
\]
For a positive-value \(u_i\) evaluate the expanded division
identity. Replacing \(Y_0\) by \(u_i+S\) retains this fraction of
every monomial value when positive. For a unit root use the
nonnegative value of the remainder. At \(T\)-weight
\(a(1-21\delta/R)\) the polynomial therefore has value at least
\(ma(1-22\delta/R)\). This transfers coefficientwise in \(S,T\)
by tail domination. On the special side at least \(3m/4\) of the
roots \(f(s_i+S,X')\) have the same value as \(f(c_*+S,X')\),
by translation in the closed ball. Their total deficit below the
\(T\)-weight is at most \(ma\delta/R\). Since \(21+4/3<23\),
the weights \(r_*,b\) in \(X_0-c_*,z'\) give value at least
\((1-23\delta/R)a\).

Divide all weights by this last factor and cap at \(R\) by
Lemma~\ref{fr:wcap}. The first weight is \(R\), and tail increases
are at most \(25\delta\). The defect is at most \(2e+3\delta\).
The score decreases by at least
\[
 Ke-25n c_1\delta\ge(1-150/4006)Ke\ge(K/6)(2e+3\delta).
\]
Lemma~\ref{fr:wmat} descends this centre.
\end{proof}

\subsection{Translating monic systems}

For a system over \(\Lambda\) the roots on reduction can have one
common initial form without that form belonging to the special series
ring. We measure this obstruction before treating zero weights.

\begin{lemma}\ResultNode{Lemma}\label{fr:wtaylor}
In Lemma~\ref{fr:wcap} the Taylor operation in \(U_i\) or in a
single member of a \(p\)-basis of \(k\) admits compatible operations
on \(\Lambda,B\) with coefficient loss at index \(s\ge1\) on \(B\)
at most \(sa+(2s-1)\Delta\). Here \(a=\beta_i\) for a parameter,
\(a=0\) for a field direction. In the latter case keep \(t,Z\)
fixed. In either case every surviving special homogeneous term
at index \(s\) loses \(s\) times the weight of the translated
letter, zero in the field case.
\end{lemma}
\begin{proof}
The parameter case was proved above. For a field direction work
modulo \(\tau^{p^h}\) over \(k^{p^h}\) on the corresponding basis
monomials. Translation respects their power relations and these
maps agree on truncation. Extend coefficientwise to \(k((t))\)
and uniquely to \(\theta:E\to E[[\tau]]\) by separability with
constant term the identity. Each coefficient map is valuation
continuous by clearing the finitely many denominators through
that order on a fixed integral basis. Writing \(P_l=\epsilon Z_l
=G_l+d_l,\ d_l=P_l(0)\), apply \(\theta\) on coefficients and send
\(G_l\mapsto G_l+d_l-\theta(d_l)\). This fixes \(P_l\) and
commutes with expansion. Indeed in a fixed bidegree in \(G,\tau\)
only \(G\)-degrees at most their total enter the substitution,
and expansion tails in those degrees tend to zero since
\(d_l\in\mathfrak m_O\).
In \(Y\) the displacement \(V\) solves
\((\theta_* P_l)(Y+V)=P_l(Y)\) with \(\theta_*\) acting on
coefficients. Repeat the Jacobian computation in Lemma~\ref{fr:wcap}.
If \(r\) is the contribution of \(\theta_*\) to degree \(s\)
and \(h\) the number of factors of \(V\), those factors cost
\((2(s-r)-h)\Delta\) beyond the cancelling coordinate weights.
Here \(2r+h\ge2\) off the linear term, leaving one \(\Delta\)
for inversion. For arbitrary series \(2r+h\ge1\) without inversion.
\end{proof}

Fix a monic \(f\in\Lambda[T]\) of degree \(\mu>0\) reducing at
the special origin to \(T^\mu\), with \(f^\epsilon(T+a)\)
admissible for \(C=(Y,w)\). Then \(a(0)\in\mathfrak m_O\)
by the monic equation there. Also \(\bar f\) has ordinary order
\(\mu\) in \(X,T\). Indeed the expansion translated by \(a(0)\)
has this order by the bound \(w_i\le1\), and reduces to \(\bar f\)
over the residue extension. For \(\bar u^+\) adjoin the letter
\(T\) expanded at \(a(0)\), using the extra generic parameter
\(T-a\) of weight one, where \(T\) here denotes its expanded image.

\begin{lemma}\ResultNode{Lemma}\label{fr:wgraph}
For any special parameters \(U\) there is \(b\in (X)A\) with
\(\bar u^+(T-b)\ge1-\Delta(U)\). If all special roots are
within precision \(h>0\) of a given \(b_0\in(X)A\) in any
monomial valuation in \(U\), the same precision can be retained.
\end{lemma}
\begin{proof}
Use \(b_0=0\) in the absence of a constraint.
Write \(2q-1=N'\mu+l,\ 0\le l<\mu\) for large \(q=p^e\).
In \(y=T-b_0,U\) trace
\(y^l\bar f(T)^{N'}\prod U_i^{q-1}\) with \(\ell(1)=1\).
Only \(y\)-degrees \(2q-1,q-1\) contribute, giving \(T-b\)
with \(b(0)=0\). The second coefficient before multiplying by
the last product has value at least \(qh\) by the root bound,
so the selected terms give \(b-b_0\) of value at least \(h\).
Lemma~\ref{fr:wtrace} bounds the graph value below by
\(1-l/q-(1-1/q)\Delta\), since the polynomial contributes
\(N'\mu\). The finite list of values up to one gives the endpoint.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:wcommon}
Suppose positive weights \(v\) in \(U\) dominate \(\bar u\).
For \(Z\ge0\) write \(\lambda=\nu_{v+Z}\). There is
\(b\in (X)A\) such that all special roots \(\theta\) satisfy
\[
 \lambda(\theta-b)\ge1+Z-2\Delta/p.
\]
The loss vanishes if \(p\nmid\mu\). Whenever all distances have
value at least one the translation \(b\) works also with weights
\(\min(v_i+Z,1)\).
\end{proposition}

\begin{proof}
The monic polynomial of ordered root differences has each
codimension \(i\) coefficient of generic value and special ordinary
order at least \(i\), since common translations cancel. Thus each
reduced monomial has \(\lambda\)-value at least \(i(1+Z)\), by
domination and addition of \(Z\) times the order. All special
differences have value at least \(1+Z\). This argument works over
any common coefficient ring mapping to two valued domains when
these two coefficient bounds imply the shifted bound, and the
two systems of roots are each within precision one of a centre.
When \(p\nmid\mu\) take the mean.

Suppose the assertion fails. A best approximation \(b\) exists
since every strictly improvable precision is the weight of the
difference of two approximants, with only finitely many possibilities
below the desired bound. All roots have the same positive precision
\(t_*<1+Z-2\Delta/p\) by the difference bound and the special
origin condition. Use Lemma~\ref{fr:wgraph} to replace \(b\)
preserving this precision. Solve the attaining lift of \(T-b\)
for \(T=\gamma\) by the formal implicit function theorem.
Then \(G=f(T+\gamma)\) has generic centre \(c=a-\epsilon\gamma\)
with \(\nu(c)\ge1-\Delta\), by subtraction of the generic graph,
and \(\bar G\) has ordinary order \(\mu\).
All reduced translated roots have the same initial form \(\alpha\).
At weight \(t_*\) on \(T\) the initial polynomial is
\((T-\alpha)^\mu\) over \(k[U]\). For \(\mu=p^e l,\ p\nmid l\)
the coefficient at codimension \(p^e\) is \(-l\alpha^{p^e}\).
Take the least \(p\)-power \(q\) with \(P=\alpha^q\in k[U]\).
Then \(q\ge p\), since a polynomial initial form would improve
\(b\), and \(P\) is not a \(p\)-th power. Write \(m=\mu/q\).

Choose a Taylor operation \(\mathcal D\) of Lemma~\ref{fr:wtaylor}
with first coefficient nonzero on \(P\), using a parameter exponent
prime to \(p\) or a \(p\)-basis derivation on a coefficient.
Let \(d=v_i,o=1\) in a parameter direction, \(d=o=0\) otherwise.
Put \(h=d+Zo\). Give \(\tau\) the three weights
\[
 s_B=d+2\Delta+\varepsilon,\quad s_o=o+\varepsilon,\quad
 s_\lambda=s_B+Zs_o,\qquad\varepsilon>0.
\]
Apply the difference test to \(G\mathcal D G\), fixing \(T\).
The two coefficient bounds imply the shifted bound termwise.
The ordinary order persists by \(s_o\), and the generic estimate
holds about \(\mathcal Dc\) by the Taylor loss and \(\beta_i\le v_i\).
These centres agree to precision one, since
\[
 \nu([\tau^j]\mathcal D c)+js_B
 \ge \nu(c)+\Delta+j\varepsilon\ge1\quad(j>0).
\]
Thus at a special root \(u\) of \(\bar G\), the value of
\(\mathcal D(\bar G)(u)\) is at least \(\mu(1+Z)\), using the
Gauss valuation over the field of roots and extending to split
the second factor. All evaluated coefficients have nonnegative
value by integrality. The coefficient at index \(m\) has value
exactly \(\mu t_*-mh\). Indeed the initial contribution is
\((-[\tau]\mathcal DP)^m\) from \((\alpha^q-\mathcal DP)^m\).
Each factor vanishes at zero and all higher terms give greater
weight. Hence
\[
 \mu(1+Z)\le \mu t_*+m(2\Delta+(1+Z)\varepsilon).
\]
Sending \(\varepsilon\) to zero gives the contradiction.

Finally, for any \(H\in\Lambda[T]\), its generic Gauss value
\(r\) about \(a\) at weight one is bounded above by its reduced
Gauss value about \(b\) for \(\lambda\) if all distances have
value at least one. Indeed choose the largest minimizing index
\(j\) of \(\bar H(T+b)=\sum d_iT^i\). At each special root the
\(j\)-th Hasse derivative has value exactly \(\lambda(d_j)\)
since higher powers contribute strictly more. At every generic
root the value is at least \(r-j\). Taking the resultant with
\(f\) transfers the product bound, proving the comparison.
Apply it to derivatives of \(f\) in lifted \(U\) fixing
\(T-\widetilde b\) for any lift of \(b\) through the origin.
Every changed generic factor costs at most one by the recentered
coordinate substitution, including the graph factor. Thus total
order \(j\) leaves value at least \(\mu-j\). Differentiating away
exactly the exponents of capped letters in each reduced term proves
the cap as in Lemma~\ref{fr:wcap}.
\end{proof}

\begin{theorem}[Integral reduction]\ResultNode{Integral reduction}\label{fr:wreduce}
Let \(k\) be separably closed, \(0\le n\le N\), and \(g\) good.
Suppose the above hypotheses for each \(f_j\) of a monic system
\(F\) with common generic centre \(C\) and translations \(a_j\).
Then \(s(\bar F)\le\psi_g(w)\). At equality there are parameters
\(t,Z\) of \(\Lambda\) and integral translations
\(\widehat a_j\in\mathfrak m_\Lambda\) with
\[
 \epsilon^{-1} C(b)=(Z^\alpha:\alpha\cdot w\ge b),\qquad
 \epsilon\widehat a_j-a_j\in C(1).
\]
The recentered \(\epsilon Z_i\) give the same generic centre and
their constants vanish at positive weights. The translated
coefficient tests hold over \(\Lambda\) itself.
\end{theorem}
\begin{proof}
For \(n=0\) the generic polynomials are pure powers of linear
factors. The unique roots descend by separability and are integral,
with zero residue. Otherwise replace every zero by \(d>0\) small
and use Theorem~\ref{fr:wlimit}, writing \(U,v,\Delta_d\)
for its output. Proposition~\ref{fr:wcommon} with
\(Z=2\Delta_d/p\) applies simultaneously. With
\(K_n=\kappa_n c_{n-1}\), the increase of score is bounded by
\(2\Delta_d\sum_{i<n}c_i/p\le K_n\Delta_d/5\) by goodness and
the successive ratios. Thus
\[
 s(\bar F)\le\psi_g(w(d))-\tfrac45 K_n\Delta_d .
\]
If \(p\nmid\mu\) we retain the full \(K_n\Delta_d\).
This proves the inequality, and equality forces \(\Delta_d\to0\).

Fix a positive input weight \(b\). The decreasing ideals
\(J_M=\epsilon^{-1}(C(b)+\mathfrak m_B^M)\) intersect in
\(\epsilon^{-1} C(b)\). By Chevalley's lemma on the complete
quotient \cite[p.~159]{frH}, their images modulo
\(\mathfrak m_\Lambda^2\) eventually equal that of the intersection.
For this \(M\), take \(Md+\Delta_d\) below the gap from \(b\)
to all smaller weights on terms of degree below \(M\).
The attaining lifts of \(U\) have sorted filled values at most
\(w(d)^\downarrow\) by the cotangent comparison of
Lemma~\ref{fr:wcap}, with total difference \(\Delta_d\).
At least \(\#\{i:w_i\ge b\}\) lifts therefore have filled
value at least \(b-\Delta_d\), placing them in \(J_M\).
Their special linear parts are independent. Choose bases in the
nested images from the largest \(b\) downwards, completing at zero.
This gives \(Z_i\in\epsilon^{-1}C(w_i)\) with \(t,Z\) parameters.

Recentered \(G_i=\epsilon Z_i-d_i\) are again parameters by
reduction of the determinant, with \(d_i=0\) on positive letters.
The substitution \(Y\mapsto G\) carries each level into itself,
hence onto by finite jets. Expansion on the zero block
\(k[[t,Z_0]]\to E[[G_0]]\) is injective by integral translation
by \(d_0\) over \(O\). The positive exponents are unchanged, so
this proves the contraction formula.

Now use Lemma~\ref{fr:wgraph} with \(U=\bar Z\), of zero defect
by Lemma~\ref{fr:wcap}. Solving each attaining graph lift gives
\(T-\widehat a_j\) up to a unit. Subtraction of the generic graph
gives the required precision. Changing translations to this
precision preserves admissibility by binomial expansion, and
contraction proves the integral tests.
\end{proof}

\subsection{A sharper bound with fixed tail parameters}

The limit estimate optimizes over all parameters. If the tail
parameters are held fixed, the relevant question is how small a
\emph{common additive increase} in their weights suffices. The
following estimate of \cite[Proposition 3.2]{LC} retains the
dependence on \(p\) even far above the cutoff.

\begin{proposition}\ResultNode{Proposition}\label{fr:wshift}
In the trial of Theorem~\ref{fr:wlimit} denote its scale by \(Z_1\),
and let \(Z_0\) be the infimum of \(Z\ge0\) for which \(R,b+Z\)
dominate in some graph \(X_0-c^*,z'\). If the trial fails, then
\[
 Z_0\le1000\max(x,e/p).
\]
\end{proposition}
\begin{proof}
Suppose otherwise. Choose a dominating graph at
\(Z_a\in[Z_0,Z_0+\epsilon)\) and put \(Z=Z_0-\epsilon\), with
\(\epsilon>0\) sufficiently small that \(Z\ge900\max(x,e/p)\),
\(Z_a\le Z_1/50\) and \(2\epsilon/\min b_i\le x/(2R)\).
This is possible since \(Z_0\le\eta\). Write \(T=X_0-c^*\),
and take \(Q,j,\gamma\) from the failure test in these coordinates.
The first trace in the limit proof with \(m=1\) gives a parameter
\(T-d\) up to a unit with
\[
 \bar u(T-d)\ge R-e-3x,\qquad \nu_{b+Z_a}(d)\ge R-3x .
\]
For the latter bound apply the same extraction to the dominating
valuation itself. In that computation the tail contribution
\((q-1)\sum(b_i+Z_a)\) cancels its full trace allowance since
\(\bar u(Q)>j(R-x)+\gamma\cdot(b+Z_a)\). Restrict to \(T=0\).
Thus \(\lambda(d)\ge R-4x\) for \(\lambda=\nu_{b+Z}\).
Lifting \(T\) by any graph with the given reduction and preparing
an attaining lift of \(T-d\) gives an integral tail lift of \(d\)
within generic precision \(R-e-3x\) of the lift centre, namely
the constant term in \(Y_0\) of the lifted \(T\).

\paragraph{A root comparison.}
For monic integral lifts of \(W,G\) of degrees \(r,g\), take
generic Gauss lower bounds \(a_W,a_G\) at the same lift centre
and weight \(R\), and ordinary reduced bounds \(o_W,o_G\) at
zero and weight one. On the special roots \(\theta_i\) of \(W\)
use nonnegative rational edge and vertex weights \(\omega_{ij},m_i\)
with \(\sum_{j\ne i}\omega_{ij}+gm_i\le K\).
Put \(M=\sum m_i,\ L=\sum_{i<j}\omega_{ij}+gM\). Then
\begin{align*}
 &\sum_{i<j}\omega_{ij}\lambda(\theta_i-\theta_j)
     +\sum_i m_i\lambda(G(\theta_i))\\
 &\quad\ge RL-K(rR-a_W)-M(gR-a_G)\\
 &\qquad\quad+Z\bigl(L-K(r-o_W)-M(g-o_G)\bigr).
\end{align*}
Clear denominators. For the product with these exponents a
difference costs at most the sum of the two root deficits below
the weight at the common centre. The sums of deficits are bounded
by the degrees times that weight minus the respective Gauss bounds.
This proves the two bounds separately for all orderings. Form the
monic polynomial of the products over all orderings. By symmetry
it commutes with reduction. At codimension \(i\) the two bounds
are multiplied by \(i\), so adding \(Z\) times the ordinary bound
termwise proves the assertion by the root test.

\paragraph{The profile.}
Set \(\delta=10^{-4},\ J_*=10^5j,\ a_W=10^5\bar u(Q)\).
The tail Hasse derivative \(Q_t\) of order \(\gamma\) has pure
\(T\)-order at most \(j\) and reduced value at least
\(\bar u(Q)-R|\gamma|\ge (1-2\delta)jR\).
Take \(N'=\lceil a_W/\bar u(Q_t)\rceil\le100040\)
by \(|\gamma|<2j/M_n(c_1/c_{n-1})\).
Prepare \(Q^{100000}+l Q_t^{N'}\) as \(W\), avoiding at most
two scalars \(l\) to retain the pure coefficient and the repeated
selected term. Thus \(r\le(1+4\delta)J_*\).
Preparing an attaining lift in the lifted \(T\) gives the same
monic reduction by uniqueness. Units retain value zero. Therefore
the two bounds hold with \(o_W=a_W/R\), the latter by ordinary
order. The selected term and capping yield
\((1-\delta)J_*\le o_W\le(1+\delta)J_*\).
For \(\Psi(s)=\sum\min(s,\lambda(\theta_i))\), the repeated term
and the proportional comparison with \(b+Z_a\) respectively give
\[
 \Psi(R-100x)<a_W-99J_*x,\qquad \Psi(R)\ge a_W-J_*x .
\]
Write \(J\) for the roots of value above \(R-100x\), \(j'=|J|\),
and \(F_0\) for the remaining sum. Then
\(j'>.98J_*,\ r-j'\le .03j',\ r-o_W\le .001j'\) and
\(F_0+j'(R-3x)\le a_W\).

At precision \(R'=R+Z/2-70x\), a class \(\mathcal K\) contains
more than \(.9j'\) of \(J\). Otherwise split into unions of
classes of sizes \(j'/10\le s_1\le s_2\), by accumulating small
classes or taking one of intermediate size. Give near--far edges
weight \(1/j'\) and edges across the split weight \(1/(2s_2)\).
The incidence bound is one. With \(G=1\) the required lower
bound exceeds \(F_0+s_1R'/2\) by at least
\((35s_1-3j')x+Z(r-j'-.001j'+s_1/4)>0\), impossible.

\paragraph{The possible denominator.}
Suppose a chosen cluster root \(\theta_0\) cannot be approximated
by a special tail series past \(R\). Take a best approximation
\(c\) as in Proposition~\ref{fr:wcommon}, of precision \(t_*>R-100x\).
Set \(u_i=\theta_i-c,\ \alpha=\operatorname{in}(u_0)\).
In the initial polynomial of \(W(T+c)\) at \(t_*\), the indices
\(I\) of values \(\lambda(u_i)<t_*\) contribute just the leading
coefficient \(C=\prod_{i\in I}(-\operatorname{in}(u_i))\).
Write \(m=|I|,\ D=r-m,\ H=\lambda(C)\).
Since \(\alpha\) occurs at least \(|\mathcal K|>.87r\) times,
its minimal polynomial over the tail rational field has separable
degree one. Thus by Gauss's lemma the initial form is
\((BT^q-A)^k S\) with \(A,B\) coprime homogeneous,
\(q\) a \(p\)-power, \(kq\ge|\mathcal K|\) and \(S(\alpha)\ne0\).
Homogeneity follows by adding lowest and highest weights.

To exclude \(q=1\), the profile gives \(H+DR<a_W+2J_*x\)
by adding at most \(100x\) per truncated root.
In the symmetric sum of \(\prod_{a\in I',b\notin I'}
(\theta_a-\theta_b)\) over all \(m\)-subsets \(I'\), only \(I\)
contributes initially, giving \(\pm C^D\). Indeed with
\(l_i=\min(t_*,\lambda(u_i))\) each difference has value at least
\(l_a+l_b-t_*\), giving total at least
\(DH+(D-m)(\sum_{I'}l_a-H)\).
The lifted sum has value at least \(D(a_W-DR)\) by the same
incidence bound at the generic centre. Thus every monomial of
\(C^D\) has ordinary degree below \(2DJ_*x/Z\), by comparison
of \(b\) and \(b+Z\). This argument only needs the indicated
profile bound, cluster size \(>\max(.87r,.88J_*)\), precision
above \(R\) among cluster roots and \(Z\ge900x\).
If \(q=1\), then \(B^k\mid C\) with \(k\ge|\mathcal K|\)
forces \(B\) constant. Adding the polynomial \(\alpha\) to \(c\)
improves it. Hence \(q\ge p\) and \(A/B\) is not a \(p\)-th power.

\paragraph{Two copies of the roots.}
Choose \(\mathcal D\) from Lemma~\ref{fr:wtaylor} whose derivative
does not kill \(A/B\), testing \(AB^{p-1}\). Let
\(\zeta=\max(6x+4e,300x)\), and let \(h=b_i+Z\) for a variable
shift or zero for coefficients. Give \(\tau\) weight \(h+\zeta\),
split between generic and ordinary weights as
\((b_i+\zeta,1)\) or \((\zeta-3x,3x/Z)\), meaning the first
plus \(Z\) times the second. The deformation on the special
fraction field is isometric by the constant term and the
coefficient bound. Extend it to a splitting field embedding
\(\sigma\) preserving the values of the roots, their differences
and the \(u_i\). Indeed finitely many possible value vectors on
the nonzero list are separated by one nonnegative integral linear
combination. The corresponding product has its old value under
some embedding, since the Gauss profile of its minimal polynomial
is unchanged at every first weight and the slope drops count
root values. Extend that image to the whole splitting field.

Apply the concentration argument to
\(W(T)\mathcal D(W)(T+\mathcal Dd-d)\), using the indicated
integral lift of \(d\). The generic weight exceeds the Taylor
loss per degree by at least \(3x+e\), so the displacement of the
difference between lift centre and lifted \(d\) has value at least
\(R\). Ordinary order is preserved as well. Hence the two bounds
double. Since \(\lambda(\mathcal D d-d)\ge R-4x+\zeta\), the
near count and far sum double too. The resulting class meets both
copies of \(\mathcal K\), and
\[
 \lambda(u_0-\sigma(u_0))\ge s_*=\min(R',t_*+2\zeta/3),
\]
because the displacement of \(d-c\) has value at least
\(R-100x+\zeta\). Here \(\lambda\) includes the new Gauss weight.
Thus \(\mathcal D(W(T+c))(u_0)\) has value at least
\(\sum l_i+|\mathcal K|(s_*-t_*)\) by its root product.
The coefficient of \(\tau^k\) has value exactly \(\sum l_i-kh\),
since its initial contribution is
\[
 \left([\tau]\mathcal D(BT^q-A)(\alpha)\right)^k S(\alpha)\ne0 .
\]
The linear coefficient is taken before the power, since every
factor has zero constant term at \(\alpha\). Consequently
\(s_*-t_*\le k\zeta/|\mathcal K|<100\zeta/(87p)\).
This is below both \(2\zeta/3\) and \(R'-R\) by
\(Z\ge900\max(x,e/p)\) and \(\zeta\le300x+4e\).
Thus an approximation \(c_*\) past \(R\) exists.

\paragraph{Testing domination.}
Let \(P\) be the indices within precision strictly above \(R\)
of \(c_*\), \(\ell=|P|\), \(B_0=\sum_{i\notin P}\lambda(\theta_i-c_*)\).
Again \(B_0+\ell R<a_W+2J_*x\).
If \(R,b+Z\) fail in \(T-c_*\), take a violating series and
differentiate in \(T\) to a minimizing exponent. Its derivative
\(F_1\) has constant term in these coordinates of value
\(b_0< b_1\le\bar u(F_1)\) by the crude Hasse bound. Every other
coefficient at index \(i\) has value at least \(b_0-iR\).
Thus \(F_1(\theta_i)\) has value \(b_0\) on \(P\), by convergence
at the positive roots. Choose \(N_1\) with \(Y=N_1b_1/R\ge20000j\),
\(N_2=\lceil Y/((1-2\delta)j)\rceil\). Prepare
\(F_1^{N_1}+lQ_t^{N_2}\) as \(G\), avoiding one scalar for the pure
coefficient and at most one per root to retain values
\(\le N_1 b_0\). Then \(g\le(1+3\delta)Y,\ a_G=RY,\ o_G=Y\)
are valid bounds as above. Give cross edges for \(P\) weight
\(g/(2\ell-r)\), vertices on \(P\) weight one, all others zero.
With \(K=\ell g/(2\ell-r)\) the upper bound is
\(KB_0+\ell N_1b_0\). The comparison now gives
\[
 Z\ell Y+\ell N_1(b_1-b_0)
 \le KJ_*(2x+5\delta Z)<Z\ell Y
\]
since \(K\le1.18Y,\ J_*<1.14\ell\). This proves domination
below the infimum, the final contradiction.
\end{proof}
\clearpage
\section{Intrinsic levels of a local ring}\label{fr:wlocal}

For fixed parameters \(Y\), a translation valid for every feasible
weight exists by Cossart and Piltant \cite[Definition I.2, (1.4)
and Corollary II.4, pp.~3, 7]{frPC}. Indeed after a residue
translation the coefficients below the leading term are in
\((Y)\) whenever any choice works. The complete regular base is
a G-ring. Apply their monic result to each polynomial to realize
the intersection of the characteristic polyhedra. A term
\(Y^\alpha T^{m-i}\) for a monic equation of degree \(m\)
contributes \(\alpha/i\), and feasibility asks that the linear
form \(w\) be at least one there. Only coordinatewise minimal
exponents in each coefficient matter, giving the same finite unit
expansion by grouping multiples of minimal terms. Thus the
intersection works for every feasible weight. Degree one and the
empty parameter list are immediate. With translations fixed one
can also use the weighted ideal test of
\cite[\S5.2.1, p.~12]{frATW}. Take the powers \(L/i\) of those
coefficients for \(L\) divisible by \(1,\ldots,m\), and give
\(Y\) weights \(w/L\). The ideal they generate must have value
at least one. To pass to an intrinsic invariant we must compare
different parameters and even different projection rings.

\subsection{Computing the translations in positive characteristic}

\begin{proposition}\ResultNode{Proposition}\label{fr:wcompute}
For \(q=p^h>m\), write \(2q-1=lm+r,\ 0\le r<m\).
For \(a\) a power of \(p\) let \(\zeta_a(H)\) take coefficient
\([Y^{a\alpha}]H\) to its \(a\)-th root at \(Y^\alpha\), or zero
if the root is missing. Put
\[
 D_q=[T^{q-1}]T^rf(T)^l,\qquad b_q=-\zeta_q(D_q).
\]
For any admissible \(b\) one has
\(\nu_w(b_q-b)\ge1-r/q\). A single translation compatible with
separable field extension is obtained by taking eventual coefficients
of \(b_q\), assigning zero where no eventual value exists.
For weights on the grid \(D^{-1}\mathbf Z^n\) take
\(d=p^{\operatorname{ord}_p m}\) and \(q>Ddr\).
Feasibility is equivalent to both of the following tests.
\begin{enumerate}
\item All root differences have value at least one, tested on their
monic polynomial.
\item Below weight \(q-r\) every term of \(D_q\) is a \(q\)-th
power in the series ring.
\end{enumerate}
\end{proposition}
\begin{proof}
Extracting at \(q-1\) after translation by \(b\) gives \(D_q+b^q\)
by Frobenius as in the second trace of Theorem~\ref{fr:wlimit}.
Its value is at least \(q-r\), since the translated \(f^l\)
contributes coefficients at distance at least \(q-r\) from the
top. This proves the estimate and necessity. Below weight one,
each coefficient eventually agrees with any admissible \(b\)
there. No new roots of ground elements arise by separable
extension. In particular \(q>D(m-1)\) suffices for \(b_q\)
to work on the feasible grid. Taking a common denominator of
vertices of the fixed-parameter feasibility polytope even gives
one bound for all weights, by convexity.

Conversely apply the same extraction to each root \(\theta\),
using the first test. The second gives
\(\nu_w(\theta-b_q)\ge1-r/q\). If this value is \(\delta<1\),
all differences from \(b_q\) have one initial form. The coefficient
of \(f(T+b_q)\) at codimension \(d\) has value \(d\delta\),
since \(\binom md=m/d\) in \(k\). Thus \(1-\delta\ge1/(Dd)\),
a contradiction.
\end{proof}

\begin{example}\ResultNode{Example}\label{fr:wgrid}
For \(m=p,\ q=p^2\) over \(\mathbf F_p\), take
\[
 f=(T-1)^p+Y^q(T-1)^{p-1}+Z^p(T-1),\quad
 w=(1/q,1-1/p).
\]
Translation by 1 works. In \(f^{2p-1}\) the \(Y^qZ^q\)
coefficient is \(\binom{2p-1}p(p-1)(T-1)^{q-1}\) by counting
the second and third summands. The scalar is nonzero by Frobenius,
and \([T^{q-1-r}](T-1)^{q-1}=1\). Thus \(YZ\) realizes the
loss \(r/q\). For \(p=m=2,\ q=D>2\) take
\((T-1)^2+Y^q(T-1)\) at \(1/D\). The coefficient of
\(Y^{q(q-1)}\) in \(D_q\) is one from \((T-1)^{q-1}\), so
\(b_q\) fails at equality in the grid bound by the root test.
For the converse bound take \(q=2D>2\) a power of two and
\(f=T^2-Y^{2D-1}\) at \(1/D\). The roots coincide and
\(D_q=Y^{D(2D-1)}\) has weight \(q-r\), yet the root value
\(1-1/(2D)\) is missing from the grid. Finally \(q=3\) in
characteristic two gives \(D_q=0\) for \(T^2-Y\) at \(D=1\).
The numerical inequality alone cannot replace the power condition.
\end{example}

\begin{proposition}\ResultNode{Proposition}\label{fr:witerate}
There is a test of fixed degree. With \(d,D\) as above put
\(G(B)=\binom md^{-1}[T^{m-d}]f(T+B)\), \(a_0=n_0=0\) and
\[
 a_{i+1}=a_i-\zeta_d(G(a_i)),\qquad
 n_{i+1}=\left\lceil (D+(d-1)n_i)/d\right\rceil .
\]
At the first \(N'\) with \(n_{N'}=D\), test root differences
and \(\nu_w(G(a_{N'}))\ge d\). Success is equivalent to feasibility
and \(a_{N'}\) works simultaneously on the feasible grid.
The count \(1\le N'\le D\) is sharp already in one variable.
\end{proposition}
\begin{proof}
For admissible \(b\) put \(\rho=\min(1,\nu_w(a_i-b))\).
Expansion at \(b\) gives \(G(a_i)=(a_i-b)^d+E\) with
\(\nu_w(E)\ge1+(d-1)\rho\), since each lower term at distance
\(j\) contributes at least \(j+(d-j)\rho\). Extraction below
this bound and rounding on the grid give
\(\nu_w(a_i-b)\ge n_i/D\) inductively, without additivity of
extraction. The integers strictly increase until \(D\).
The converse is the codimension \(d\) argument just proved.

For \(d>1\) over \(\mathbf F_p\) use \(w=1/D\) and
\[
 H=Y^D(1+\cdots+Y^{d-1}),\qquad
 f=(T-1)^m+(m/d)H(T-1)^{m-1}.
\]
Translation by one works. The coefficient
\(\binom{m-1}{d-1}=1\) in the field gives
\(G(B)=(B-1)^d+H(B-1)^{d-1}\).
Then \(1-a_i=Y^{n_i}\), since just \(dn_{i+1}\) among the \(d\)
consecutive exponents starting at \(D+(d-1)n_i\) is divisible
by \(d\). At earlier indices the monic term controls \(f(a_i)\)
strictly below \(m\). The same construction works with \(D\)
variables of weight \(1/D\), replacing \(Y^{n_i}\) by the
squarefree prefix \(Y^{\beta_i}\) of length \(n_i\) and \(H\)
by \(\sum_{i<N'}Y^{d\beta_{i+1}-(d-1)\beta_i}\). Each term has
degree at least \(D\), and only the matching prefix contributes
modulo \(d\). For \(d=1\) use \((T-1)^m\).
\end{proof}

The decision can truncate each candidate below one and \(G\)
below \(d\), since the progress bound applies anew to the actual
representative. For \(P_j\) positive-block monomials of weight
below \(j\), dense Horner evaluation then costs
\(O(N'dP_d^2)\) operations over the zero-letter series ring and
at most \(N'P_1\) projections there, given \(G\) and the difference
test. Intermediate candidates may differ even below one. Over
\(\mathbf F_3\) at \(1/9\) take
\(f=(T-1)^3+(Y^9+Y^{27})(T-1)^2\).
Here \(G=f\), \(a_1=1-Y^3-Y^9\). Dropping \(-Y^9\) changes the
next evaluation first at \(2Y^{21}\), seen at \(Y^7\) after
projection.

\subsection{Characteristic zero and attainment}

Use the gauge gaps of \S\ref{fr:wgauge} in characteristic zero,
and a good gauge in prime characteristic.

\begin{lemma}\ResultNode{Lemma}\label{fr:wzero}
Over an algebraically closed field \(K\) of characteristic zero,
at expansion point zero with \(E=K((t))\), the conclusions of
Theorems~\ref{fr:wlimit} and \ref{fr:wreduce} hold. In the first,
for \(m=\min w_i>0\), all \(v_i\ge m\) and the parameters can
have degree at most \(\lfloor R/m\rfloor\). In the second, the
integral parameters can be chosen to vanish at \(X=0\).
\end{lemma}
\begin{proof}
First impose domination through \(A_0\ge R\). Use as indices the
input weights of monomials up to \(A_0\) and \(A_0\) itself, rounding
up in between. Level \(m\) is the maximal ideal at the origin,
forcing \(v_i\ge m\). Thus all tests use jets modulo \((X)^h\)
for \(hm>A_0\). At each index form the matrix of the qualifying
generic parameter monomials in this jet. Normalize a maximal minor
of least \(t\)-order to the identity by row operations. The entries
are integral by Cramer's rule. The rows span the intersection with
the integral lattice since the pivot columns read off coordinates.
Every integral jet here lifts by its polynomial representative.
The reduced rows thus give the required reduced subspace.

This calculation spreads to a finitely generated \(\mathbf Z\)-algebra
inside \(K\). Keep enough Laurent coefficients to compute all
maximal minors through the selected orders and the first nonzero
linear determinant coefficient, possible by bounded degrees and a
common lower Laurent bound. Invert the selected leading coefficients.
List the finitely many choices of input monomial values
\(\beta_i\in[m,R]\) and subsets of output jet monomials at each
index for which some \(v\in[m,R]^n\) satisfies their weight
inequalities and the score bound with \(\beta_i\). For each choice
ask for output parameters with invertible linear matrix in the jets,
\(U_i\) in the reduced level at \(\beta_i\), and the reduced rows
at each index in the span of the selected monomials in \(U\).
These are polynomial equations with auxiliary coefficients. If
none have solutions, spread finitely many Nullstellensatz identities
for one and invert the primes below the gauge threshold. A closed
point has finite residue field by \cite[Tags \stacks{00G4},
\stacks{00GB}]{Stacks}. Over its algebraic closure
Theorem~\ref{fr:wlimit} contradicts these identities. Thus we have
the bound over \(K\), since larger actual \(\beta_i\) suffice.

Truncating the parameters above \(\lfloor R/m\rfloor\) changes
neither ideals nor values, since the errors lift unchanged to
value above \(R\). Let \(A_0\) tend to infinity, selecting a
subsequence with constant parameter values and converging weights.
Require the same memberships and invertible determinant on this
fixed finite space. For every reduced series impose vanishing of
each coefficient forbidden at the limiting weights. These are
polynomial equations using the inverse determinant. Every finite
set holds eventually by strictness of the forbidden inequalities.
Noetherianity gives one solution to all equations.

For integral reduction take translations
\(-[T^{\mu-1}]f_j/\mu\), congruent to the generic ones at level
one by the first test. They descend directly. Fill the zero
weights by \(d\) as in Theorem~\ref{fr:wreduce}, now with no
increase in the output score since every translated coefficient
is integral. At equality the same defect argument applies, with
\(\Delta_d\le d\sum_{i<n}c_i/(\kappa_n c_{n-1})\).
The identical cotangent flag construction gives the parameters,
subtracting constants at zero weights. Contraction is then
coefficientwise. With no letters it follows by injectivity.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{fr:woptimal}
For \(n\le N\) every finite score is attained with rational
weights. All optimal pairs have identical weight ideals at every
level and identical translation cosets modulo level one. Separable
field extension preserves the score and extends optima. The
weighted initial system at an optimum has the same score, and at
any rational admissible pair its score is at most the old one.
\end{theorem}
\begin{proof}
In fixed coordinates and translations the constraints define a
rational polytope by finiteness of minimal exponents. On any
chamber of weak order, rational independence excludes a constant
rational edge. Thus minimizers are rational vertices, and there
is only one on the whole polytope, by convexity.

For fields use a nonprincipal ultrafilter on the positive integers,
writing \(L^*\) for the sequence field modulo agreement on its
sets. Finite polynomial tests transfer by choosing representatives
and intersecting finitely many such sets. Hence separable closure
as a property persists, testing discriminants. Extension from
\(L\) to \(L^*\) preserves the infimum. Indeed a strict improvement
persists on filling zeros slightly, when only finite jets of
parameters and translations are involved and one can specialize
at an index. Over \(L^*\) itself every finite infimum is attained.
Pass to a sequence approaching it with weights converging in
the cube. The countably many forbidden coefficients at the limit
are polynomial equations using an inverse determinant. Every
finite list is solvable since its strict inequalities persist.
Represent solutions of the successive finite lists by sequences.
At index \(i\) take the representative of a solution of the
longest initial list of length at most \(i\) verified there.
Each fixed length is reached on a set of the ultrafilter,
giving a simultaneous solution.

Take \(L\) separably closed and work over \(E=L^*\).
Normalize an optimum to \(X,w\) and zero translations. If
\(d=Mw\) is integral, put
\[
 \mathcal F=t^{-M\mu}F(t^dX,t^MT),\qquad F_0=\mathcal F\bmod t .
\]
This defines the weighted initial system. The coefficients are
integral by feasibility. The same weights work on \(F_0\), which
is unchanged by this scaling. For \(H=F\) or \(F_0\) take an
admissible pair \(Z,u,b\) with score at most \(s(F_0)\).
The generic scaled system for \(H\) has pair
\(Z(t^dX),u,r=t^{-M}b(t^dX)\). Apply Theorem~\ref{fr:wreduce}
or Lemma~\ref{fr:wzero} at the origin, since the special system
there reduces to \(T^\mu\). For the resulting special centre
\(V\) and translations \(q_j\), and generic centre \(C\),
\[
 V(a)=\overline{C(a)\cap\Lambda},\qquad
 q_j+V(1)=\overline{(r_j+C(1))\cap\Lambda}.
\]
The latter follows by subtracting an integral representative.
Thus \((t,X)\mapsto(t/l,l^dX)\), \(l\in E^\times\), preserves
the special ideals and gives \(q_j(l^dX)\equiv l^Mq_j(X)\)
modulo \(V(1)\).

Extract homogeneous components in each jet using independence
of powers on the infinite field, then use Krull intersection.
Take homogeneous representatives of degree \(M\) for the
translations. Choose a homogeneous cotangent basis adapted to
the flag of images of \(V(a)\), lifting within the corresponding
ideals by homogeneous extraction, in the maximal ideal for zero
weight. These parameters \(P_i\) give the levels \(V(a)\) with
weights \(u\), up to ordering, by inclusion and equality of
jet dimensions from monomial counts. With weights
\(v_i=\deg_d(P_i)/M\), a permutation of \(w\) by the linear
parts, they recover the original levels in the same way.

In \(P,q\), the system \(F\) is admissible at \(v\). Each tight
coefficient constraint there belongs to the translated \(F_0\),
so holds at \(u\) as well. The finitely many strict minimal
constraints persist on a short segment from \(v\) toward \(u\).
Thus \(\psi(u)\ge\psi(v)\) by convexity and optimality, with
equality forcing \(u=v\) by uniqueness on the fixed polytope.
Apply this first to an optimum for \(F_0\), proving
\(s(F_0)=s(F)\), then to another optimum for \(F\). For a nonzero
element \(z\) of its level \(a\) with least \(d\)-degree \(j\),
\(t^{-j}z(t^dX)\) lies in the contracted generic level. Its
nonzero reduction belongs to the original level, forcing \(j\ge Ma\).
This proves inclusion, and symmetry gives equality. The root test
gives equality of translation cosets. For a rational pair without
optimality, scaling any competitor for \(F\) and using only the
reduction inequality already gives \(s(F_0)\le s(F)\).

For arbitrary \(k\) use \(L=k^{\rm sep}\) and both embeddings
of \(E=L^*\) in \(E^*\), by constant sequences and by viewing a
representative sequence in \(L\) as a sequence in \(E\). They
agree exactly on \(L\). An optimum over \(E\) remains optimal
under both, since the system comes from \(k\) and constant
extension preserves the score. The row-reduced matrices of all
finite jet ideals and translation cosets therefore lie in \(L\)
by uniqueness over \(E^*\), using the linear span of \((z,1)\)
for an affine coset. They lie in \(k\) by the termwise action of
\({\rm Aut}(L/k)\). Successive jet maps remain surjective by
linear algebra. Lift a basis adapted to the descended flag
through these jets and choose compatible translation representatives.
They recover the prescribed ideals by the same monomial counts.
This descends the optimum, and uniqueness follows by extension.
The argument includes zero variables and excludes any improvement
from infinite to finite score. For general separable extensions,
a strict improvement again uses finite jets after filling zeros.
Specialize the resulting finitely generated separably generated
extension into \(k^{\rm sep}\), on the finite coefficient algebra,
using a separating basis and avoiding denominators and discriminant
as in Lemma~\ref{fr:wmat}. This is impossible by the descent just
proved.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:whyper}
Restriction by a regular parameter \(H\) never increases the
infimum. Each pair restricts with the same translations, up to
reduction, and no greater score. At equality in this construction
all level images are exact and the linear part of \(H\) is independent
of the positive parameters. For arbitrary positive score coefficients
on the sorted weights the exact condition for the inequality is
\[
 \delta_i=c_i-\tfrac12\sum_{j=i}^{n-2} c_j\ge0\qquad(0\le i<n).
\]
The full assertion requires and suffices that all \(\delta_i>0\).
\end{lemma}
\begin{proof}
Eliminate a letter of least weight \(W\) appearing linearly in
\(H\), raising the others to at least \(W/2\). The eliminated
letter has quotient value at least \(W\) by its linear expression
and the weight of the square. At \(W=0\) all conclusions follow
directly. Otherwise write \(u_i\) for the sorted weights, \(r\)
for the removed index and \(q\) for the last index at least
\(W/2\) in weight. The loss in score is at least
\[
 \sum_{i=r}^{q-1} c_i(u_i-u_{i+1})+c_qu_q
          -(W/2)\sum_{i=q}^{n-2}c_i\ge W\delta_a
\]
where \(c_a\) is smallest from \(r\) through \(q\). Successive
ratios at least two suffice by the finite geometric sum.

For necessity take \(i\le n-2\), the system \(T(T-Y_j)\)
for \(j\le i\), and restrict by \(Y_i-\sum_{j>i} z_jY_j^2\)
over the rational function field in the \(z_j\) in any characteristic.
The quadratic form is anisotropic by clearing denominators and
comparing leading monomials, whose parities distinguish the
summands. Root differences force the indicated \(Y_j\) to have
weight one, and this suffices with zero translations.
Originally \(i+1\) ones suffice by linear independence.
After restriction \(i\) ones are necessary, and no weight below
one half is possible. Its column in the inverse linear matrix
would vanish in the first \(i\) rows, giving a nonzero square
coefficient by anisotropy on the remaining rows. The other weights
can all be one half. The difference of minima is \(\delta_i\),
and at zero difference the omitted positive direction violates
independence.
\end{proof}

\subsection{Changing projections}

\begin{theorem}\ResultNode{Theorem}\label{fr:wtransport}
Suppose \(A\to D\) as in Lemma~\ref{fr:wprojection} with
parameters \(Y\), weights \(w\in[0,1]^n\) and algebra generators
\(x\) whose multiplication polynomials are admissible without
translation. For any reduction projection \(B\to D\) and generators
\(u\) there are parameters \(Z\) in \(B\) of the same weights
and admissible translations \(h\) giving
\[
 (x)+C_Y(a)D=(u-h)+C_Z(a)D\qquad (0<a\le1).
\]
This holds for real weights and different coefficient sections.
\end{theorem}
\begin{proof}
Put \(I=(x)+C_Y(1)D\). All its conjugates over \(A\) have value
at least one, so \(I\cap A=C_Y(1)\) and \(D/I=A/C_Y(1)\).
Write \(H=\{i:w_i=1\}\), \(L=H^c\).
For \(c\in k^{\# x}\) let \(p_{ci}\) be the codimension \(i\)
coefficient of the multiplication polynomial of \(c\cdot x\),
\(p_{c0}=1\). It has value at least \(i\), so its degree \(i\)
part \(p_{ci}^0\) involves only \(Y_H\).

We claim that no nonzero vector \((\eta,\xi)\) for \((Y,x)\)
over an algebraically closed extension can satisfy both the linear
equations of the parameters of \(B\) and
\[
 \sum_{i=0}^r p_{ci}^0(\eta_H)(c\cdot\xi)^{r-i}=0
 \quad\text{for all }c .
\]
Indeed adjoin to \(A\) all conjugate tuples of \(x\) in an
algebraic closure of its fraction field. This is a finite domain.
The arc \(Y=t\eta\) extends to it over an algebraic closure of the
Laurent field by lying over and embedding the residue fraction
field. All specialized \(x\) have order at least one. Dividing
the factorizations by \(t^r\) and reducing shows that for every
\(c\), the value \(c\cdot\xi\) is \(c\) applied to one of a
fixed finite list of residue tuples of \(x/t\). Infinitude forces
one of the tuples to be \(\xi\). This gives a map on \(D\)
with maximal ideal of value one but reduction ideal of greater
value, contradicting the reduction equality.

The cotangent space of \(D/I\) has basis \(Y_L\). The parameters
of \(B\) span it, since otherwise a nonzero annihilator with
\(\eta_H=\xi=0\) contradicts the claim. Nakayama applied to the
maximal ideal and then the finite module \(D/I\) gives surjectivity
from \(B\). Choose \(Z_L\) lifting \(Y_L\) and complete by \(Z_H\)
in the kernel. Write \(\lambda_i(Y_H,x)\) for the linear parts of
\(Z_L-Y_L,Z_H\), taken from expressions in the generators of \(I\).

Give \(Z\) positive weights \(v_i\ge w_i\) at most one. For any
conjugate over \(B\) write \(v\) for the induced value on \(D\).
It is positive on the maximal ideal by primariness of the
parameter ideal. Suppose
\[
 \theta=\min\left(\{v(x_j)\}_j\cup
       \{v(Y_i)/w_i:w_i>0\}\right)<1 .
\]
Then \(v(I)\ge\theta>0\) and \(v(Y_i)>\theta w_i\) on \(L\)
by the congruences. Dividing \(Y_H,x\) by an element of value
\(\theta\) yields residues \(\eta_H,\xi\), not all zero.
In each \(p_{ci}\) all terms beyond \(p_{ci}^0\) have value
strictly above \(i\theta\), since they involve a low letter
or have excess degree. Positivity passes this to series.
Cayley--Hamilton gives the displayed equations. For \(i\in H\)
the chosen expressions in \(I\) give \(\lambda_i(\eta_H,\xi)=0\)
since \(v(Z_i)=1\) and every nonlinear generator monomial of
weight at least one has value above \(\theta\). Setting
\(\eta_i=-\lambda_i(\eta_H,\xi)\) on \(L\) contradicts the claim.

Hence \(v(I)\ge1\). Let \(v_i\) decrease to \(w_i\) in the
coefficient tests. This gives \(I\cap B\subset C_Z(1)\), and
the reverse follows from the congruences. Lift \(u\bmod I\)
to \(h\) in \(B\). The bound gives admissibility, and evaluation
at \(h\) gives \(I=(u-h)+C_Z(1)D\). All lower levels agree
modulo \(I\) by their monomial generators.
\end{proof}

Thus any reduction projection computes the same minimum \(v_g(D)\)
of the scores of weighted projections. By
Theorem~\ref{fr:woptimal} all optimal choices yield the same ideals
\(D_a=(x)+C_Y(a)D\), \(0<a\le1\), after absorbing translations
into \(x\). The quotients are \(A/C_Y(a)\) by the root test.
Their common radical \(\mathfrak p^*=(x,Y_+)D\), with \(Y_+\)
the positive parameters, is prime. Write \(\mu=e(D)\) and order
pairs \((\mu,v_g)\) by preferring lower multiplicity and, for
fixed multiplicity, higher score. From now on leave one gauge
letter spare above the dimension unless otherwise stated.

\subsection{Formal curves}

\begin{lemma}\ResultNode{Lemma}\label{fr:wseparate}
For \(R=k[[X]]\) and a prime \(\mathfrak q\) with
\(C=R/\mathfrak q\) one dimensional, there is a coefficient section
and a regular parameter \(z\) such that \(C\) is finite over
\(k[[z]]\) and \(L=\operatorname{Frac} C\) is separable over
\(k((z))\).
\end{lemma}
\begin{proof}
Every nonzero \(t\in\mathfrak m_C\) gives finiteness by completeness,
so only characteristic \(p\) needs work. Let \(B\) be a \(p\)-basis
of \(k\), \(K=k((t))\), and for finite \(S\subset B\) take
\[
 K_S=k^p(B\setminus S)((t^p)),\qquad H_S=L^p K_S .
\]
Then \([K:K_S]=p^{1+|S|}\) by grouping Laurent coefficients and
\(\bigcap K_S=K^p\) by testing each coefficient. Choose \(S\)
maximizing the rank over \(K_S\) of a basis of \(L^p/K^p\).
A maximal independent sublist remains a basis of \(H_S\) over
the corresponding smaller base on enlarging \(S\). All dependence
coefficients would therefore lie in \(K^p\) by uniqueness. Thus
\([H_S:K_S]=[L:K]\) and \([L:H_S]=p^{1+|S|}\).

Generate the latter extension successively by \(z\) with nonzero
linear part and by lifts of the \(b\in S\) congruent to \(b\)
modulo \(\mathfrak m_C\). Each step can be made of degree \(p\)
even with fixed residue modulo the square, since no proper
subfield contains \(\mathfrak m_C^2\), by taking ratios. Lift
these choices to \(R\) and use the new basis lifts, keeping the
other members, to define the coefficient section. Modulo
\(\mathfrak m_R^{p^h}\) expand over \(k^{p^h}\) in basis
monomials of individual exponents below \(p^h\). The power
relations ensure well-definedness and compatibility. Denote
the new field by \(k'\). Then \(L^pk'((z))\) contains \(K_S\),
since it contains the old \(k^p(B\setminus S),t^p\) and is a
closed linear subspace of the finite-dimensional \(k'((z))\)-space
\(L\). The finite free lattice \(C\) has equivalent \(t\)- and
\(z\)-topologies. Thus \(L=L^pk'((z))\), giving separability by
iteration until powers of finite generators are separable.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:wcurve}
For a monic system over \(R\) with \(\dim R<N\) and
\(V=\widehat{R_{\mathfrak q}}\) as above, \(s(F)\le s(F_V)\).
At finite score equality holds precisely when every positive
parameter of an optimum belongs to \(\mathfrak q\). The levels
then extend with the old translations.
\end{proposition}
\begin{proof}
Write \(R=k[[z,x]]\), \(x\mapsto\xi\) in \(L\), after
Lemma~\ref{fr:wseparate}. Then \(V=L[[X]]\) by expansion at
\(\xi\). Indeed each \(\xi_i\) has positive order and its
minimal polynomial \(P_i\) over \(k((z))\) reduces to a pure
power. By monic division the quotient by \(P_i(x_i)\) is the
tensor product of the finite polynomial quotients over \(k[[z]]\).
After inverting \(z\) it is a product of fields by separability.
Thus the \(P_i\) generate the localized maximal ideal. Expansion
identifies residue fields and has invertible diagonal linear
matrix on those generators, proving the isomorphism by completion.

In positive characteristic let \(l=k^{\rm sep}\) and embed \(L\)
in a finite separable extension \(E/l((t))\), sending \(z\) to
the independent uniformizer \(t\) of the base. In \(l[[t,z,x]]\)
expand \((z,x)\) at \((t,\xi)\), writing \((Z,X)\) for increments.
The map from \(R\) extends to \(V\) and modulo \(Z\) gives the
expansion just proved followed by field extension. Hence every
generic pair on \(V\) gives one on \(E[[Z,X]]\) after adding \(Z\)
of weight zero.

We must check that the closed polynomial is a power of a linear
factor over \(l\) itself. Let its degree be \(m=qd,\ q\) the
\(p\)-part. The generic translation constant \(c\) is integral,
and the closed polynomial is \((T-b)^m\) over the residue extension
with \(b=\bar c\). For \(g=d^{-1}\partial_T^{[m-q]} f\)
the closed polynomial is \(T^q-b^q\), so \(b^q\in l\).
Moreover \(g^\epsilon(T+c)\in(Z,X,T)^q\) by the ordinary order
bound before differentiation. Translate any \(p\)-basis member
of \(l\) by \(\tau\), extending to \(\theta\) on \(E\) with \(t\)
fixed as in Lemma~\ref{fr:wtaylor}. After applying this operation
to the expanded series substitute
\(Z=0,\ X=\xi-\theta(\xi),\ T=c-\theta(c)\).
All increments vanish modulo \(\tau\), so
\((\theta_*g)(t,\xi,c)=0\bmod\tau^q\) where only ground
coefficients move. Truncation justifies substitution by the
finite-order continuity of the field operations. The final
evaluation is integral, giving \(b^q-\theta(b^q)=0\bmod\tau^q\).
Expanding over \(l^q\), any positive highest exponent in a basis
member would contribute at that index below \(q\). Hence \(b\in l\).

In characteristic zero normalize the curve first. The integral
closure of \(k[[z]]\) in \(L\) is a finite complete DVR
\cite[Tag \stacks{09E8}]{Stacks}, with finite separable residue
field \(k'\) lifted over \(k\) by simple roots. Expand \((z,x)\)
along its arc \(\gamma(t)\in(tk'[[t]])^{\dim R}\) in a uniformizer,
extending to \(l=\bar k\). This substitution over \(l[[t]]\)
reduces to the identity and makes the expansion point zero,
with trivial Laurent extension. The original choice of \(z\)
need not do so, as \(x^2=z\) already shows. Modulo the increment
\(Z\) of \(z\) the same parameter argument applies. The closed
linear factor lies in \(l\) by algebraic closure.

Translate the closed factor to zero. Theorem~\ref{fr:wreduce}
or Lemma~\ref{fr:wzero} now bounds the special score by any
generic score, using separable invariance. At finite equality
apply integral reduction to a generic optimum. Undoing translations
and the arc substitution where used gives an optimum over
\(l[[t,z,x]]\), with \(t\) of weight zero, by restriction to
\(t=0\) in Lemma~\ref{fr:whyper}. Its positive parameters vanish
on the arc. Uniqueness in the enlarged dimension identifies
their ideal with the extension of the old positive ideal, proving
containment in \(\mathfrak q\). Conversely positive parameters
there remain independent modulo the localized square by the
formal partial derivatives. Complete them by zero weights.
All levels extend, proving equality.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{fr:wcentre}
For \(D\) as above, passage to \(\widehat{D_{\mathfrak y}}\) at
\(\dim D/\mathfrak y=1\) can only improve the pair, allowing
equality exactly for \(\mathfrak y\supset\mathfrak p^*\).
At equality all levels and the centre extend. They also extend
with unchanged pair at \(\mathfrak y=\mathfrak p^*\) in any
coheight.
\end{corollary}
\begin{proof}
Put \(\mathfrak b=A\cap\mathfrak y\) for a minimizing projection.
Over \(\widehat{A_{\mathfrak b}}\) the finite algebra splits by
Chinese remainders into completed local factors. These remain
torsion-free by flat extension of a free embedding. For the chosen
factor of rank \(r'\) and residue degree \(f\) the multiplicity is
at most \(r'/f\le\mu\) by Lemma~\ref{fr:wprojection}. Equality
forces a single factor of residue degree one, so the characteristic
system extends and Proposition~\ref{fr:wcurve} applies in coheight
one. Conversely if the positive letters lie in \(\mathfrak b\),
the translated generators vanish at every prime over it by their
equations. Thus the entire algebra gives one factor with identical
residue field, the extended parameters give admissibility and
multiplicity is unchanged.

At \(\mathfrak p^*\) write \(A=k[[Y,Z]]\) with \(Z\) the zero
block. Its completed localization at \((Y)\) is
\(\operatorname{Frac}(k[[Z]])[[Y]]\) by taking jets in \(Y\).
The score there cannot be lower, since a better pair would extend
to \(k((Z_1))\cdots((Z_s))[[Y]]\), contradicting successive
applications of Proposition~\ref{fr:wcurve} inverting one
variable at a time. This also gives the asserted levels and
centre, the latter now maximal.
\end{proof}

\subsection{Regular base change}

\begin{lemma}\ResultNode{Lemma}\label{fr:wcoeff}
Let \(k\subset l\) be infinite fields of characteristic \(p>0\)
and \(B,b_1,\ldots,b_r\) a \(p\)-basis of \(k\) with \(B\)
still independent in \(l\). In dimension below \(N\) consider
\[
 \eta:k[[X]]\longrightarrow l[[X,Y,W]],\qquad b_i\mapsto b_i+Y_i
\]
fixing \(X,B\), with the given residue embedding. Then the score
of every monic system is unchanged and optima extend with the
new letters of weight zero.
\end{lemma}
\begin{proof}
The map exists uniquely by basis expansion at successive Frobenius
precisions. Extension of admissible pairs is clear from the linear
parts and monomial generators. Suppose a strict improvement occurs.
Fill zeros slightly, then use finite jets to keep the improvement
in a finitely generated subextension \(L/k\). Complete \(B\) to
a basis of \(L\) by a finite list \(d\) selected from the \(b_i\)
and generators. Then \(K=k(d)\subset L\) has \(L=L^pK\), so
\(L/K\) is finite separable by the differential criterion.
The family \(B,d\) already forms a \(p\)-basis of \(K\). Indeed
a \(K^p\)-basis of \(L^p\) containing one spans \(L\) over \(K\)
and remains independent by equality of degrees. Project to the
coefficient of one in the monomial expansions. By
Theorem~\ref{fr:woptimal} the improvement persists over \(K\).

Translate \(d\mapsto d+H\) by \(\theta:K\to K[[H]]\) fixing \(B\).
The substitution
\[
 \pi:K[[Y,W]]\longrightarrow K[[H,W]],\quad
 c\mapsto\theta(c),\quad Y_i\mapsto b_i-\theta(b_i),\quad W\mapsto W
\]
is injective. Omit \(W\) and localize \(k[D]\) at the kernel
of evaluation \(D=d\). Send it to \(K[[Y]]\) by \(\eta\)
on \(k\), \(D\mapsto d\). Modulo the square the image contains
\(K^p\) by taking powers of lifts, and \(B,d\), hence \(K\)
and all \(Y_i\). Thus the map on completions is surjective.
The composite with \(\pi\) fixes \(k\) by basis uniqueness and
sends \(D\) to \(d+H\). This is the map on completions from a
flat local scalar extension and localization, hence faithfully
flat by \cite[Tag \stacks{0C4G}]{Stacks}. This proves injectivity.

Take an optimum over \(K\), adjoining one letter \(z\) of weight
zero, still optimal by Lemma~\ref{fr:whyper}. Act on coefficients
by \(\theta\) at \(H=\alpha z\), add \(b-\theta(b)\) at this
argument to \(Y\), and add \(\beta z\) to \(W\). These triangular
automorphisms fix \(\eta F\), so preserve the positive parameter
ideal by Theorem~\ref{fr:woptimal}. Setting \(X,Y,W=0\) shows
for every old positive parameter \(P\) that
\(\pi(P|_{X=0})(\alpha z,\beta z)=0\) for all \(\alpha,\beta\).
Infinitude and injectivity give \(P\in(X)\). Thus positive
parameters remain independent over \(\operatorname{Frac}(K[[Y,W]])\)
in the \(X\)-ring, by the linear minor at zero. Complete them by
zero letters, retaining the improved score. But \(\eta(k)\) is
separable in the sense that this fraction field is separable
over it. The \(Y\)-derivatives detect the shifted \(b_i\), and
coefficient derivations dual to \(B\) can be corrected by those
derivatives to kill all shifted letters. Apply
\cite[Tags \stacks{07P2}, \stacks{031X}]{Stacks} and
Theorem~\ref{fr:woptimal}, a contradiction.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{fr:wregular}
A flat local map \(D\to D'\) of complete equal characteristic
local rings with infinite residue fields and regular closed fibre
\(S\), in the dimension range above, preserves the pair and
extends all levels and the centre, provided \(D\) has a
torsion-free projection and in positive characteristic a
\(p\)-basis of the source residue field admits dual derivations
on \(S\).
\end{theorem}
\begin{proof}
Take a reduction projection \(A=k[[X]]\to D\).
In characteristic zero choose compatible coefficient fields
\(k\subset l\) by lifting a transcendence basis and then simple
roots. In positive characteristic retain a maximal sublist \(B\)
of the basis still independent in \(l\). Lift a basis of \(l\)
containing it to a coefficient field in \(D'\) keeping the
images of \(B\). For each omitted \(b_i\) subtract its coefficient
lift from its image. These differences \(Y_i\) have independent
linear parts on \(S\), since the residues belong to \(l^p(B)\)
and the derivations dual to omitted entries kill their coefficient
lifts. Thus the omitted list is finite. Complete \(Y\) by \(W\)
to fibre parameters and lift to \(D'\). This gives the base
map of Lemma~\ref{fr:wcoeff}, or the ordinary coefficient
extension with \(Y\) empty in characteristic zero.

For \(A'=l[[X,Y,W]]\) we have \(D\otimes_A A'=D'\).
Indeed \(A'\) is flat over \(A\) by the dimension criterion
\cite[Tag \stacks{00R4}]{Stacks}. Both sides are flat over \(D\)
and agree modulo its maximal ideal since \(S=l[[Y,W]]\).
Comparing successive powers gives equality on all quotients.
The source is complete for the extended ideal by finiteness
and equivalence with the \((X)\)-topology, the target separated.
Thus the claim holds. A free embedding and the generic
multiplication polynomials extend. Old admissibility at unit
weights persists, proving rank minimality. Lemma~\ref{fr:wcoeff}
or Theorem~\ref{fr:woptimal} and Lemma~\ref{fr:whyper} in
characteristic zero now give the assertions from the explicit
generators, including those of the prime radical.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:wfibre}
For \(O\) excellent local, \(D=\widehat O\), \(U\) over
\(\mathfrak y\), the map on completions of
\(O_{\mathfrak y}\to D_U\) is flat with regular closed fibre.
In residue characteristic \(p\) this fibre admits the dual
derivations. The same holds for any geometrically regular
closed fibre of a flat local map of Noetherian local rings.
\end{lemma}
\begin{proof}
Flatness, completion of the closed fibre and regularity follow
from \cite[Tags \stacks{0C4G}, \stacks{00MA}, \stacks{07NY}]{Stacks}
using geometric regularity of formal fibres. Adjoin \(p\)-th
roots of any finite subset of a residue basis. Before completion
this produces a regular local ring by geometric regularity and
radiciality. The same holds afterwards since finite local
extensions commute with completion. In the completed fibre retain
a maximal subset independent in its residue field and choose a
coefficient field lifting it to the given elements. Write each
omitted \(b_j=a_j+u_j\), \(a_j\) in the field and \(u_j\)
in the maximal ideal. For any finite list of these, first adjoin
roots of the finitely many retained letters needed to take roots
of their \(a_j\). This just extends coefficients. The remaining
equations become \(Z_j^p-u_j=0\). Regularity in unchanged dimension
forces the classes of the \(u_j\) independent modulo the square.
They therefore form a finite part of a parameter system.
For each index \(i\) use the dual coefficient derivation if
retained, zero otherwise, setting
\(\partial_i u_j=\delta_{ij}-\partial_i a_j\) and zero on
other parameters. This gives the required derivations on series.
\end{proof}

\subsection{Descent and lifting}

\begin{theorem}\ResultNode{Theorem}\label{fr:wdescent}
Let \(O\) be excellent reduced equidimensional local of equal
characteristic, with infinite residue field, \(\dim O<N\).
Compute its pair on \(D=\widehat O\). Let \(Q=\mathfrak p^*(D)\),
\(P=Q\cap O,\ I_a=D_a\cap O\). Then
\[
 PD=Q,\qquad I_aD=D_a,\qquad v(O)\le v(O_{\mathfrak y}).
\]
Here \(v\) denotes the ordered pair. Equality holds exactly on
\(V(P)\), where the levels and centre localize. Each \(I_a\)
is \(P\)-primary.
\end{theorem}
\begin{proof}
Completion is reduced by flat embedding into the product of
regular generic fibres and equidimensional by Ratliff's theorem
on each minimal component \cite[Tag \stacks{0AW6}]{Stacks}.
Catenarity gives the same dimension comparison after localization.
Nonmaximal primes have infinite residue fields since the quotient
is a positive-dimensional domain. A coefficient field and
parameters give a finite torsion-free projection by completeness
and dimension on each component. The levels on \(D\) are primary
to \(Q\), since on \(A/C(a)\) multiplication outside the positive
ideal is triangular with nonzero diagonal over the zero-letter
ring using surviving positive monomials in weight order.

We give the descent argument also for use with a marked family
below. In that case test only primes retaining some family member.
Assume the completed comparisons at coheight one and at \(Q\)
as in Corollary~\ref{fr:wcentre}, with preservation through the
formal fibres as in Theorem~\ref{fr:wregular} and
Lemma~\ref{fr:wfibre}. Require \(Q\) prime with primary levels
and, in the marked case, that it retain a member and this condition
persist at equality.

For \(\dim O/\mathfrak y=1\) take \(U\) minimal over
\(\mathfrak yD\). It contracts to \(\mathfrak y\) by flat going
down and has coheight one by equidimensionality of the completion
of \(O/\mathfrak y\). Compare at \(\widehat{D_U}\) both from
\(D\) and from \(\widehat{O_{\mathfrak y}}\). This gives the
inequality, with equality precisely if \(Q\subseteq U\).
At equality the centres and levels agree after extension, so
the contracted centre at \(\mathfrak y\) is \(PO_{\mathfrak y}\)
by faithful flatness and contraction of \(QD_U\). Iterating
on saturated chains gives the general inequality and necessity
of \(P\subseteq\mathfrak y\). At \(Q\) itself the comparisons
give equality at \(P\), hence at every prime containing \(P\).
In \(\widehat{O_P}\) the centre is maximal by contraction and
its primary levels extend from \(O_P\) by equality of jets.

Prove \(PD=Q\) by induction on dimension. This is immediate if
\(P\) is maximal. Otherwise \(D/PD\) is reduced equidimensional
of dimension \(r>0\). For each minimal \(W\) over \(PD\) cut
\(D/W\) by the first \(r-1\) parameters of a parameter system
on \(O/P\). The height bound gives a coheight-one prime \(U\)
above this cut. Its contraction \(\mathfrak y\) cannot be maximal,
and the last parameter cuts out the closed point there, so
\(\mathfrak y\) too has coheight one. Thus \(U\) is minimal over
\(\mathfrak yD\). Equality holds. Induction at \(O_{\mathfrak y}\)
and the comparisons give \(QD_U=PD_U\subseteq WD_U\) by faithful
flatness. Contract and intersect over \(W\).

Finally contract the level at \(P\) to \(J\) in \(O\).
It is \(P\)-primary and \((JD)_Q=(D_a)_Q\). Filter \(O/J\)
by annihilators of successive powers of \(P\). The quotients
are torsion-free over \(O/P\), since \(sP^i m=0,\ s\notin P\)
implies \(P^i m=0\). Their embeddings in finite free modules
persist by flatness. Thus \(JD\) is saturated off \(Q\) since
\(D/Q\) is a domain. Hence \(JD=D_a\), giving \(J=I_a\).
The completed comparisons along equality chains now give
localization of levels by faithful flatness.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:wlift}
One can realize the completed optimal projection with a minimal
tuple \(x,Y,u\) generating the maximal ideal in \(O\), with
\(x\) the translated algebra generators, \(Y,u\) the positive
and zero parameters. If \(J_a(Y)\) denotes the weight monomial
ideal in \(Y\), then
\[
 I_a=(x)+J_a(Y)\quad(0<a\le1),\quad P=(x,Y),\qquad
 x_i^\mu\in\sum_{l=1}^\mu x_i^{\mu-l}J_l(Y).
\]
Conversely these formulas and \(\#Y+\#u=\dim O,\ 0<w_j\le1\)
for \(Y_j\) suffice on a minimal tuple. Existence only needs
descent at \(1,w_j\) and the completed projection hypotheses.
\end{proposition}
\begin{proof}
Mark the original completed data by a superscript zero.
The projected parameters are independent modulo the square.
Otherwise one could remove a generator from the reduction
modulo the square and use Nakayama in its reduction equality,
contrary to height. Complete by a subset \(x^0\) of the translated
generators, which still generate as an algebra by Nakayama over
the base and nilpotence modulo its parameters. Each omitted
generator is a polynomial in these with constant term of weight
at least one by the conjugate test. Thus these lists suffice
for all levels.

Choose lifts with
\(x_i-x_i^0\in\mathfrak m_D D_1,\ Y_j-Y_j^0\in
\mathfrak m_D D_{w_j},\ u-u^0\in\mathfrak m_D^2\)
by lifting the scalar multipliers of descended generators modulo
the maximal ideal. The cotangent basis and reduction persist by
Nakayama. On a conjugate for the new projection give the zero
letters a small positive weight. If the minimum \(\theta\)
of values of \(x_i^0\) and normalized values
\(v(Y_j^0)/w_j\) were below one, it would be positive and
\(v(D_a)\ge a\theta\) for \(0<a\le1\).
Then \(v(Y_j^0)>\theta w_j\) by the congruences, and
\(v(x_i^0)>\theta\) by the old monic equations, impossible.
Thus \(v(x_i)\ge1\). Remove the perturbation coefficientwise.
This proves admissibility and optimality. The new generators
give the same completed levels also directly by expanding the
congruences modulo \(\mathfrak m_D D_a\) and applying Nakayama.
Contract these ideals and the single displayed membership for
each \(x_i\) by faithful flatness.

For the converse the equations give a reduction since
\(J_l(Y)\subseteq(Y)^l\), hence a finite projection of degree
\(\mu\) with those algebra generators. They force the conjugate
bounds by the least term test. The cotangent dimension of \(I_a\)
inside the maximal ideal is the embedding dimension minus
\(\dim O\) plus the number of weights at least \(a\), recovering
the optimum list.
\end{proof}

\subsection{Generic constancy and the vertex}

\begin{lemma}\ResultNode{Lemma}\label{fr:wacc}
For fixed gauge and bounded degree the finite minima of systems
in fixed parameters and translations satisfy the ascending chain
condition. So do the attained optimal scores.
\end{lemma}
\begin{proof}
With \(m\) a common degree bound and unused letters padded,
encode each constraint \(\alpha\cdot w\ge l\) by the monomial
\(X^\alpha U^lV^{m-l}\) in a fixed polynomial ring. Containment
of a later ideal in an earlier one makes the later minimum no
greater, since divisibility preserves \(l\). In a strictly increasing
sequence of minima choose successively an inclusion-maximal
ideal in each remaining tail by Noetherianity. This would give
an infinite antichain, contrary to Maclagan
\cite[Theorem 1.1]{frMac}. Fixing an optimal presentation gives
the second assertion.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:wultra}
Take a coefficientwise ultraproduct of series \(f_{ij}\) over
fields \(k_i\) with the same number of variables, using parameter
tuples and nonnegative weight vectors \(w_i\). For each \(j\)
separately suppose its weight is at least \(a_j>0\) on a set of
the ultrafilter. Write \(A_j\) for the support in the limiting
parameters. One set of the ultrafilter suffices for all inequalities
\(\alpha\cdot w_i\ge a_j,\ \alpha\in A_j\), provided the closed
convex upper hull of \(\bigcup_j A_j/a_j\) is generated by finitely
many actual points. This condition is necessary for the assertion
for arbitrary such systems with prescribed limiting supports
and thresholds. It holds if every nonempty subset of thresholds
has a maximum.
\end{lemma}
\begin{proof}
Each coefficient test commutes with the limit by finite inversion
of coordinates through its degree, and the determinant stays
invertible. Intersect the sets for finitely many generators.
For the last assertion, otherwise choose successively a point
outside the previous upper orthants. Keep a subsequence of
nonincreasing thresholds by taking successive tail maxima, then
a subsequence of nondecreasing numerators by Dickson's lemma.
This contradicts the choice.

For necessity, index by finite lists of terms, retaining precisely
those terms with coefficient one. Use an ultrafilter containing
all tails under inclusion. If no finite subset generates, at each
index a nonnegative vector satisfies the listed constraints but
fails some other one. Indeed project an excluded normalized point
onto the convex hull of the finite list plus the orthant.
The difference pointing toward the projection is a nonnegative
separating normal, which can be normalized to one at the projection.
For the empty list use zero. This gives the prescribed limit
without any successful index. Concretely, over \(\mathbf Q\)
take \(T^m+X^{m+1}\) for \(2\le m\le i\), and \(T^m\) for
larger \(m\). Weight \(i/(i+1)\) works. In the limit every
\(m\) forces \(w\ge m/(m+1)\) if \(w<1\), even after translation,
since the linear coefficient test on the translation forces
order at least two. Thus a common strict bound can be lost
for unbounded degrees.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:wmonic}
Let \(R\) be regular Noetherian over a field and excellent in
positive characteristic. Let \(y=(Z_1,\ldots,Z_h)\) be prime
of height \(h\), \(R/y\) regular and \(\kappa(y)\) infinite.
For a monic system of finite score \(s_y\) in \(\widehat{R_y}\),
on some neighbourhood of \(y\) one has \(s_x\ge s_y\) for
\(x\supseteq y,\ \dim R_x<N\).
\end{proposition}
\begin{proof}
If not, take an ultrafilter on counterexamples containing each
open neighbourhood condition. Lift parameters \(W\) of \((R/y)_x\).
Together with \(Z\) they are parameters by generation and
concatenation of prime chains. Fix \(\#W\) on a set of the
ultrafilter. Taking coefficients in
\(\widehat{R_x}=\kappa(x)[[Z,W]]\) gives a map from \(R\)
to \(K[[Z,W]]\), \(K=\prod_{\mathcal U}\kappa(x)\), inverting
everything outside \(y\). Thus it extends to
\(\Theta:k[[Z]]\to K[[Z,W]]\) with \(k=\kappa(y)\).
For each \(x\) choose an improving pair.
Lemma~\ref{fr:wultra} applied to the translated coefficients
permits using one actual weight vector on the limit pairs, since
the thresholds are bounded integers. Thus \(s(\Theta F)<s_y\).
Alternatively Lemma~\ref{fr:wacc} gives a uniform gap below
\(s_y\) after minimizing in each presentation. Raising all weights
to at least \(1/r\) for \(r\) with \(\sum c_i/r\) below the gap
then bounds the required test degrees by \(r\deg F\).

In characteristic zero extend the given image of \(k\) to a
coefficient field by lifting a transcendence basis and simple
roots. This contradicts Theorem~\ref{fr:woptimal} and restriction
at \(W=0\). In positive characteristic choose a \(p\)-basis of
\(k\) represented in \(R\) and use these lifts in the section
at \(y\). For every finite sublist, adjoining its \(p\)-th
roots to \(R/y\) gives a generically regular finite free algebra
since the generic fibre is a field. Remove the closed image of
its nonregular locus by excellence. On the remaining set the
completed root adjunctions are regular. The cotangent computation
of Lemma~\ref{fr:wfibre} gives dual derivations for that sublist
on \(\kappa(x)[[W]]\). Reduce to residue values and pass to the
ultraproduct on first jets, where equality uses finitely many
coefficient equalities. These derivations on \(K[[W]]\) into \(K\)
take the prescribed values on the sublist modulo \(Z\).

Retain a maximal subset independent in \(K\) and choose a section
of \(K\) lifting these entries to their \(\Theta\)-images. As in
Theorem~\ref{fr:wregular}, differences of the omitted images and
the section lifts of their residues are independent modulo \(Z\)
and the square. For each finite test include the finitely many
retained entries expressing those residues over \(K^p\) in the
derivation sublist. This gives finitely many omitted directions.
Use the differences as parameters alongside \(Z\), completing
arbitrarily. Lemma~\ref{fr:wcoeff} contradicts strict improvement.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:wvertex}
Use a completed admissible projection with parameters \(Y,u\)
of positive rational weights \(n_j/M\) and zero, and generators
\(x_i\), all lifted to a local ring \(O\) as a generating tuple
of its maximal ideal. In the Laurent ring form
\[
 E=O[t,X,Y'],\qquad X_i=x_i t^{-M},\quad Y'_j=Y_j t^{-n_j}.
\]
Its vertex \(\mathfrak o=(t,X,Y',u)\) has the original residue
field and local dimension \(\dim O+1\). The completed projection
there has unchanged rank and characteristic coefficients
\(t^{-Ml}a_{il}(t^nY',u)\) at codimension \(l\) from the old
\(a_{il}\). For an optimum as in Proposition~\ref{fr:wlift}
on an excellent domain, if \(\dim O+1<N\), the pair at the
vertex is unchanged and the centre is \((X,Y')\). Thus every
prime below it missing one of these generators has strictly
better pair.
\end{proposition}
\begin{proof}
Set \(V=k[[Y,u]],\ D=\widehat O,\ S=V[t,Y']\),
\(H=D[t,X,Y']\). Flatness in the Laurent ring gives
\(H=E\otimes_O D\). The scaled characteristic coefficients lie
in \(S\) by factoring out minimal weight monomials. All lie in
\((Y')\), so \(H=S[X]\) is finite with just one point above
\((t,Y',u)\), since \(X_i^\mu\) vanish in the fibre. The residue
is \(k\). Torsion freeness follows by embedding the Laurent
algebra in a free Laurent module, and inverting \(t\) gives rank
and polynomials by scaling. The completion of the base here is
\(k[[t,Y',u]]\), by the inverse substitutions \(Y=t^nY'\) on
generators. The ring \(S\) injects there by comparing exponents.
The extension of \(\mathfrak o\) to \(H\) defines the same topology
as the base ideal. Moreover \(H/\mathfrak o^aH=E/\mathfrak o^a\)
since \(\mathfrak m_O E\subset\mathfrak o\).
Thus the completed chart is the entire finite algebra tensored
with the completed base \cite[Tags \stacks{00MA}, \stacks{00MB}]{Stacks}.
Rank and characteristic polynomials persist by flatness.
The old weights, with \(t\) of weight zero, work. Restriction at
\(t=0\) gives the weighted initial system, so at optimality
Lemma~\ref{fr:whyper} and Theorem~\ref{fr:woptimal} give the
reverse inequality. Apply Theorem~\ref{fr:wdescent}.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{fr:wgeneric}
For an excellent algebra over a field and a prime \(q\) with
local domain, infinite residue field and height below \(N\),
the pair is constant at all specializations satisfying the
same conditions in a neighbourhood of \(q\).
\end{theorem}
\begin{proof}
Shrink to a domain \(B\) and spread the lists \(x,Y\) and the
finitely many monic memberships of Proposition~\ref{fr:wlift}
at \(q\). Arrange \(P=(x,Y)\) prime and \(C=B/P\) regular,
by contraction and excellence. Its height is \(\#Y\) by the
quotient description and catenarity. Form the chart of
Proposition~\ref{fr:wvertex} and \(G=E/tE\), finite over
\(R=C[Z]\) with \(Z\mapsto Y'\), by the scaled equations.
For \(z\supseteq q\) lift parameters \(u\) of \(C_{z/P}\)
in \(B_z\). Then \(D=\widehat{B_z}\) admits the projected
presentation over \(V=k_z[[Y,u]]\). Indeed the parameters have
the correct count and modulo them the \(x\) generate and are
nilpotent. Completeness, Nakayama and equidimensionality give
finiteness, algebra generation and torsion freeness. The spread
equations force the conjugate bounds, hence rank minimality.

With \(S,H\) as in the vertex calculation,
\(S/tS=k_z[[u]][Z]\) by substitution and
\(H/tH=G\otimes_C k_z[[u]]\). The local ring \(S_{(t)}\) is
a DVR, so the finite torsion-free module there is free.
Reducing the multiplication matrices preserves rank and keeps
in the coefficients precisely the terms of weight \(Ml\) in
integer degrees. Since \(C\to k_z[[u]]\) is injective, this
identifies the generic rank of \(G/R\) with every local
multiplicity, including at \(q\). Its characteristic polynomials
belong to \(R[T]\) by normality. Their completions at
\(x_z=(z/P,Z)\) are exactly the local weighted initial systems.

Arrange \(B/q\) regular and \(x_q\) generated by its height
many elements near \(x_q\), by excellence and regularity of \(R\).
Apply Proposition~\ref{fr:wmonic}, pulling opens back by \(Z=0\).
Theorem~\ref{fr:woptimal} gives
\[
 v_g(\widehat{B_q})=s_{x_q}\le s_{x_z}\le v_g(\widehat{B_z}).
\]
The opposite inequality follows by Theorem~\ref{fr:wdescent}
at the common multiplicity.
\end{proof}
\clearpage
\section{The equivariant blowup}\label{fr:wglobal}

\begin{theorem}\ResultNode{Theorem}\label{fr:wmain}
Let \(X\) be quasi-compact, excellent, reduced, of dimension at
most \(d\), over \(\mathbf Q\) or \(\mathbf F_p\) with
\(p\ge P(d)\) of \S\ref{fr:wgauge}. Let \(I\) be coherent and
nonzero at every generic point. Set \(U=\operatorname{Reg}(X)
\setminus V(I)\). A coherent ideal \(J\), unit on \(U\), invariant
under all automorphisms of \((X,I)\), has regular ordinary blowup
on which \(I\) is effective Cartier. The complement of the
inverse image of \(U\) is strict normal crossings.
\end{theorem}

We prove \cite[Theorems A and B, equal characteristic]{LC}.
A filtration at a single local ring gives a weighted chart, but
selecting charts point by point would lose the global ideal.
We keep one distinguished degree in a multigraded algebra. First
the intrinsic levels improve the worst local invariant. A second
sequence of changes ensures that the local degree lattice has
index one, which makes regularity descend to the ordinary blowup.

\subsection{Algebras and change of degree}

A stage on a reduced excellent base of dimension at most \(d\)
is given by coherent coefficient ideals on the base, with affine
algebra
\[
 A=\bigoplus_{l\in\mathbf Z^r} J_l\tau^l
 \subset R[\tau_1^{\pm1},\ldots,\tau_r^{\pm1}],
 \qquad J_l=R\quad(l\ge0\text{ coordinatewise}).
\]
Require finite type and a distinguished nonzero degree \(\lambda\).
A degree survives at a prime if some element of that degree is
outside it. At each prime require one of the following.
\begin{itemize}
\item The degree \(\lambda\) survives and for every integral
direction \(\delta\) some \(M\lambda+c\delta\) survives with
\(M\ge0,\ c>0\) integers.
\item An integral linear form negative on \(\lambda\) is
nonnegative on every surviving degree.
\end{itemize}
Our points are the homogeneous primes \(q\) of the first kind.
At each, a homogeneous witness outside \(q\) has coefficient
annihilating some minimal prime \(\mathfrak a\) of \(R\).
All ideals are unit on \(U\). If all \(\tau_j\) are units at
\(q\), its image avoids \(V(I)\). Require \(IA_q\) generated
by some \(b\in I\), with ratios given by fractions of homogeneous
elements of equal degree, denominators outside \(q\).
In the first phase require also that every homogeneous element
of odd \(j\)-degree be divisible in \(A_q\) by \(\tau_j\)
whenever \(\tau_j\in q\). In the second phase replace this
by regularity of \(A_q\) and cotangent independence of the
vanishing \(\tau_j\).

The point ring \(O=A_q\) is a domain. The component witness kills
the kernel of reduction modulo \(\mathfrak a\) in the Laurent
algebra, and its coefficient lies outside \(\mathfrak a\) by
reducedness. Thus \(O\) is a localization of a finite type domain
of relative transcendence degree \(r\) over \(R/\mathfrak a\).
The surviving degrees generate a full-rank subgroup \(M(q)\).
Residues of \(r\) elements of independent surviving degrees are
algebraically independent over \(\kappa(q\cap R)\), since distinct
monomials have distinct degrees after clearing denominators.
Thus the residue field is infinite and \(\dim O\le d\) by
\cite[Tag \stacks{02IJ}]{Stacks}. The ring is excellent by
\cite[\S15.53, Tag \stacks{07QS}]{Stacks}.

For nonempty \(X\) start with
\[
 H=I\sum_{\mathfrak a\in\operatorname{Min}R}
       \operatorname{Ann}(\mathfrak a),\qquad
 A=R[\tau,H\tau^{-2}],\qquad\lambda=-2 .
\]
Localization discards missing components and preserves these
annihilators. Over \(U\) the local ring is a domain, so \(H\)
is unit. The ideals are \(H^{\max(0,\lceil-l/2\rceil)}\),
giving odd divisibility. Either no negative degree survives,
or some \(ub\tau^{-2}\) survives with \(u\mathfrak a=0,\ b\in I\).
Its powers give the directional condition, it selects the component
and \(b'/b\) for \(b'\in I\) is represented by
\((ub'\tau^{-2})/(ub\tau^{-2})\). If \(\tau\) survives,
\(ub\) is a unit locally. Over \(U\) the Laurent algebra supplies
points, including over generic points.

\begin{lemma}\ResultNode{Lemma}\label{fr:wlink}
Use a decreasing multiplicative filtration \(F_i\) on \(A\)
generated by products of a finite homogeneous list \(g_\alpha\)
with positive integer levels \(a_\alpha\), keeping products of total
level at least \(i\). Use the unit ideal for \(i\le0\).
Require compatibility with restriction and unit filtration over
\(U\). Choose common integers \(\nu\ge1,\ \varepsilon_j\ge0\)
with \(\tau_j\in F_{\varepsilon_j}\). Put
\[
 E=A[T,g_\alpha T^{-a_\alpha}],\qquad
 \rho(l,b)=(l,\nu b-\varepsilon\cdot l),\qquad
 B_{(l,b)}=E_{\rho(l,b)} .
\]
Here \(E\) uses old degrees and exponent of \(T\).
There exist common \(M,j>0\) such that \(B\) with degree
\((\nu M\lambda,M\varepsilon\cdot\lambda-j)\) satisfies all the
shared conditions, with boundary variables \(t=T^\nu\) and
\(\tau_jT^{-\varepsilon_j}\) indexed by the old directions.
Its points correspond exactly to homogeneous primes of \(E\)
over old points at which some negative \(T\)-degree survives.
Outside \(t=0\) there is one such point over each old \(q\)
with \(F_1\not\subseteq q\), with ring
\(O[t]_{\mathfrak m_O[t]}\) and degree group the inverse image
of \(M(q)\) by projection.
\end{lemma}
\begin{proof}
There are finitely many survival patterns on a finite affine
cover, since surviving generators generate the surviving monoid.
At a prime with old degree \(\lambda\) and a generator \((d,-a)\)
surviving, choose \(m\lambda-cd\) surviving downstairs with \(c>0\).
Thus \((m\lambda,-ac)\) survives. Take \(j\) a common multiple of
the \(ac\), using one for an empty list, and
\(W_0=(L\lambda,-j)\), \(L=mj/(ac)\). Then \(W=(M\lambda,-j)\)
survives for any \(M\) larger than every such \(L\).
For an arbitrary direction \((d',b')\) take
\(m'\lambda+c'd'\) surviving downstairs with \(c'>0\) divisible
by \(j\). For large \(h\),
\begin{align*}
 hW+c'(d',b')={}&(h-c'b'/j)W_0+(m'\lambda+c'd',0)\\
 &+\big(h(M-L)+c'b'L/j-m'\big)(\lambda,0)
\end{align*}
has nonnegative integer multipliers.
Absent negative survival the last coordinate separates.
If \(\lambda\) fails, use its old separating form \(\phi\)
when \(T\) survives, since every surviving generator projects
to an old survivor. When \(T\) vanishes take
\(\phi(l)-Cb\) on \((l,b)\) with \(C\ge0\) integral large
enough for the surviving negative generators, then enlarge
\(M\) to give negativity on \(W\) in all cases.

Every homogeneous element of \(E\) has \(\nu\)-th power in
\(B\). Thus \(E/B\) is finite and \(B\) is generated by powers
of the generators and the monomials of the required degrees
with all exponents below \(\nu\). Lift primes by lying over.
For homogeneous primes take the homogeneous part of a lift,
again prime by the lexicographic highest component test.
This lift is unique by the power property. Survival pulls back
under \(\rho\), taking the new distinguished degree to \(\nu W\).
The directional condition follows by multiplying a surviving
combination by \(\nu\), or by pulling back the separating form.
The indicated boundary monomials supply all nonnegative degrees.
These components give coefficient ideals in a Laurent algebra
by using the rescaled variables as the new basis. Over \(U\)
the ring is Laurent. Raise the old component witness to the
\(\nu\)-th power. In each ratio multiply numerator and denominator
by the denominator to power \(\nu-1\), preserving the principal
generator. When all boundary elements survive so do the old ones.

Inverting \(T\) gives \(A[T^{\pm1}]\), where a homogeneous prime
is extended from \(q\), and negative survival requires exactly
\(F_1\not\subseteq q\). Inverting \(t\) in \(B\) identifies it
with \(A[t^{\pm1}]\) via \(a_l\mapsto a_lT^{-\varepsilon\cdot l}\)
on homogeneous elements. This proves the ring and group formulas,
since inverting a survivor leaves the degree group unchanged.
If \(T\) vanishes then \(F_1\subseteq q\) by divisibility by \(T\).
\end{proof}

\subsection{Selecting levels and preserving boundary parameters}

At every first-phase point the vanishing boundary directions
are independent modulo \(\mathfrak m_O^2\). Indeed for each such
\(j\) the odd part belongs to \(\tau_j O\). Parity still grades
the localization since a denominator \(a+b\) with \(a\) even
and \(b\) odd divides the even denominator \(a^2-b^2\notin q\),
also in characteristic two. The residue field is even.
The odd part of the square is in \(\tau_j\mathfrak m_O\),
so \(\tau_j\), a nonzerodivisor by the ambient Laurent ring,
has nonzero cotangent class. Taking odd parts separately proves
independence.

\begin{lemma}\ResultNode{Lemma}\label{fr:wselect}
In equal characteristic take the least pair \(v_0\) on the stage
and suppose its multiplicity exceeds one. Select the points of
this value with one fixed occurring vector of levels of the
boundary variables, assigning zero for membership in no positive
level. There are finitely many choices. There are homogeneous
ideals \(G(a)\) localizing to the intrinsic levels \(I_a(O)\)
on selected points and to the unit ideal on the others.
\end{lemma}
\begin{proof}
Use Noetherian induction on homogeneous closed sets. A minimal
prime is homogeneous by the highest component argument. If
\(\lambda\) fails there it fails at every specialization.
Otherwise use Theorem~\ref{fr:wgeneric} for an open with constant
pair, retaining a homogeneous component of its defining function
outside the prime. Indeed for homogeneous primes nonvanishing of
one component implies nonvanishing of the function. This gives
finitely many values. At fixed score the rational weights are
determined up to zeros and order by rational independence.
Thus for their least common denominator \(D\), all levels are
unchanged by rounding up to the \(1/D\) grid by
Proposition~\ref{fr:wlift}. This proves finiteness of the vectors.

The contractions of the intrinsic levels to \(A\) are homogeneous.
Pass to \(O[s^{\pm1}]_{\mathfrak m_O[s^{\pm1}]}\) in \(r\)
variables. The levels extend by Theorem~\ref{fr:wregular} and
descent, the fibre being purely transcendental. Scaling by \(s^l\)
on degree \(l\) preserves the extended levels by intrinsicness.
Membership of a Laurent sum here is coefficientwise even after
localization. Modulo the level, take the first nonzero maximal
ideal quotient of its finite list of coefficients, using Krull
intersection. Multiplication by a denominator remains injective
on that quotient since its residue polynomial is nonzero.
This proves homogeneity by extracting the scaled coefficients.

At comparable points of equal pair the contractions coincide by
primaryness and localization in Theorem~\ref{fr:wdescent}, so
the vector agrees. The contracted centre itself is a selected
point below each selected point. On each affine intersect the
selected primes. Its minimal primes \(n\) are homogeneous, and
selected specializations of \(n\) meet every nonempty open in its
component by density and deletion of the other components.
Hence \(n\) is a point, and generic constancy gives a selected
specialization of equal pair, making \(n\) selected. Its contracted
centre is \(n\) by minimality. Every point over \(n\) is selected
by leastness, and cannot contain two such primes since each must
be its contracted centre. Thus take
\[
 G(a)=\bigcap_n (I_a(A_n)\cap A).
\]
This finite primary intersection has the asserted localizations.
It commutes with restriction since missing terms become unit
and the remaining primes are exactly the minimal selected points
there. Global numerical choices are held fixed on restriction.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:wparity}
Put \(N'=2D\), \(\varepsilon_j=N'\) times the selected boundary
level and \(\nu=1\). Generate \(F_i\) by products of the
\(G(a)\) of total scaled level at least \(i\). This satisfies
Lemma~\ref{fr:wlink} and preserves odd divisibility.
More generally the same parity assertion holds with some
boundary directions marked, having prescribed nonnegative
weights on the grid possibly exceeding one, and included as
extra generators at their full scaled levels, provided the
following hold at selected points.
\begin{itemize}
\item The localized levels through one have a monomial presentation
in a cotangent basis with the vanishing marked variables included
at their prescribed weights. Remaining basis weights are at most one.
\item All contracted levels are homogeneous. Unmarked boundary
levels are determined by membership through one.
\end{itemize}
Marked units are assigned zero.
\end{lemma}
\begin{proof}
Round up every factor to the grid. The prescription uses only
finitely many homogeneous generators and \(\tau_j\in
F_{\varepsilon_j}\). The filtration is unit over \(U\) since
homogeneous primes of a Laurent algebra there are extended
from regular base points, hence have regular point ring. Such
points have multiplicity one and cannot be selected. In the
marked version it suffices that selection miss \(U\).
For the applications the levels are monomial also in a minimal
tuple including all vanishing boundary variables with the
following homogeneity property.

In \(O\) put \(L_h=I_{h/D}\) for \(1\le h\le D\),
\(L_0=\mathfrak m_O\). The image flag in the cotangent space is
spanned by the original basis elements of scaled level at least
\(2h\). An unmarked vanishing \(\tau_j\) belongs to \(L_h\)
exactly when its class belongs to this flag step. Indeed the
odd part of a representative in \(L_h\) with that class is
\(\tau_j\) times a unit. At each step choose the prescribed
boundary classes and complete with homogeneous classes even in
every vanishing direction, working from highest to lowest.
This works because an odd generator has class zero or a scalar
multiple of the corresponding boundary class, and the even span
is disjoint from those classes. Use representatives in \(A\)
from the corresponding \(G(h/D)\), and \(q\) at step zero.
Flag dimensions show in particular that unmarked levels strictly
between zero and one occur with at most the multiplicities of the
corresponding original unmarked weights.

To check generation, note that
\[
 L_h\cap\mathfrak m_O^2\subset
 \mathfrak m_O L_h+\sum_{a=1}^{h-1}L_a L_{h-a}.
\]
In the original description the coefficients of linear generators
must lie in the maximal ideal by independence. A longer monomial
either contains a generator at this level or splits off a smaller
positive level. Match the linear classes by the new representatives,
use induction on \(h\) for the products, and apply Nakayama.
The reverse inclusion of the resulting monomial ideals follows
by multiplication in the original description. Thus this new
list with the full marked levels generates the full filtration.

The new last degree of \(gT^{-i}\) is
\(\varepsilon\cdot\deg(g)-i\), odd precisely for odd \(i\).
Then \(F_i=F_{i+1}\) since all generating levels are even,
giving division by \(T\). If an old rescaled boundary element
vanishes, the original one vanishes at the contraction. At
selection, express any odd element in the new monomials and
take odd parts. Removing a \(\tau_j\) costs level
\(\varepsilon_j\). Where it does not occur, the multiplier
is odd and divisible by \(\tau_j\) at no cost. Thus the quotient
lies in \(F_{i-\varepsilon_j}O\), giving divisibility by
\(\tau_jT^{-\varepsilon_j}\) after rescaling. Elsewhere the
filtration is trivial and the old property suffices.
\end{proof}

At a successor point with \(T\) vanishing the contraction is
selected. Localize by the old complement of \(q\). In equal
characteristic the monomial prescription is exactly the chart of
Proposition~\ref{fr:wvertex}. The prime remains homogeneous for
the last exponent in \(E\), and lies under the vertex, since
degree zero contracts to the maximal ideal, positive degrees are
multiples of \(T\), and negative terms involve rescaled generators.
Some negative degree survives by Lemma~\ref{fr:wlink}, so a
rescaled generator is missing. This gives strict improvement.
Outside \(T=0\) only unselected points contribute, by the same
lemma. The pair persists there and the old vector acquires a zero
by polynomial localization as in Lemma~\ref{fr:wselect}.
Consequently the least pair improves or the number of vectors
at it strictly decreases. Points over \(U\) persist. Multiplicity
eventually stabilizes, then the score by Lemma~\ref{fr:wacc},
so the first phase terminates. At multiplicity one a finite
torsion-free projection of rank one is an isomorphism by normality
of its base. Thus regularity and boundary independence hold.

\subsection{The degree lattice and the ray}

\begin{proposition}\ResultNode{Proposition}\label{fr:wcharacter}
After finitely many further changes as in Lemma~\ref{fr:wlink}
every point has full degree group. Regularity and independence
of the vanishing boundary classes persist, in any characteristics.
\end{proposition}
\begin{proof}
There are finitely many degree groups by finite generation.
Choose one of largest index greater than one and a surjection
\(\chi:\mathbf Z^r\to\mathbf Z/\nu\), \(\nu\ge2\), killing
it. Assign degree \(l\) the least nonnegative representative
\(a(l)\) of \(\chi(l)\), and put
\(\varepsilon_j=a(\mathbf e_j)\). Generate the filtration by
products at these levels of all homogeneous elements. A fixed
finite generating list suffices, since in every expression the
monomial levels are congruent to the target modulo \(\nu\),
hence no smaller. This rule commutes with localization and is unit
over \(U\) by a boundary unit of positive level.

In \(E\) all rescaled generators have degree in the image of
\(\rho\). Only \(T\) is needed in addition, and is regular.
The grading by the residue of \(b+\varepsilon\cdot l\) gives
\[
 E=\bigoplus_{h=0}^{\nu-1} BT^h=B[U']/(U'^\nu-t),
 \qquad E/(T)=B/(t).
\]
Some \(gT^{-a}\) survives with \(0<a=a(l_0)<\nu\) by negative
survival. If \(T\) survives, \(\chi\) is nonzero on the old group
and the index is unchanged by Lemma~\ref{fr:wlink}. The old
parameters remain regular parameters in the indicated polynomial
localization, preserving boundary independence.

If \(T\) vanishes, \(\chi\) kills \(M(q)\) by factoring positive
levels. The new group contains
\((l,\varepsilon\cdot l/\nu)\) for all \(l\in M(q)\), and
\((l_0,(\varepsilon\cdot l_0-a)/\nu)\). The lifts of a basis
and this last column have determinant of absolute value
\([\mathbf Z^r:M(q)]a/\nu\), by subtracting
\(\varepsilon/\nu\) times the first rows from the last. This
strictly lowers the index.

Choose homogeneous regular parameters \(x_i\) in \(O\) including
the old vanishing boundary elements. Homogeneous generators of
\(q\) suffice to complete the cotangent basis. Write
\(a_i=a(\deg x_i)\), \(K=(x_i:a_i>0)\).
Then \(F_hO=(x^\beta:\sum a_i\beta_i\ge h)\).
Indeed the jets \(O/\mathfrak m_O^b\) are character graded.
Only character-zero denominators need be inverted, since
nonzero-character components lie in the nilpotent maximal
ideal and the residue has character zero. Expand modulo successive
powers with coefficient representatives of character zero and
project to a given character. Every retained term has at least
its assigned level. Krull intersection gives the assertion,
with the reverse inclusion from the parameters themselves.
Thus locally over \(O\)
\[
 E/(T)=(O/K)[Z_i:a_i>0],\qquad Z_i=\overline{x_iT^{-a_i}}.
\]
Indeed the associated graded for ordinary powers of \(K\)
is polynomial by regularity of the sequence. In the resulting
successive expansion with fixed representatives modulo \(K\),
terms of level above \(h\) cannot contribute at level \(h\),
since further expansion only raises weights. Truncation above
ordinary degree \(h\) thus gives independence in weight \(h\).

At the corresponding prime the base is regular, and its remaining
parameters followed by the vanishing polynomial variables form a
regular sequence with regular quotient. The rescaled vanishing
boundary elements occur there. By the quotient identification
and regularity of \(t\), these classes together with \(t\) extend
to regular parameters of the successor
\cite[Tags \stacks{00NQ}, \stacks{00NU}]{Stacks}. No invertibility
of the character order was used. If the largest index persists,
the groups at that index are pullbacks of old groups excluding
the chosen one. Their number strictly decreases, proving termination.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:wray}
At a last stage the ideal \(J_{c\lambda}\) for a sufficiently
divisible positive \(c\) gives the blowup in Theorem~\ref{fr:wmain}
with one coherent boundary ideal per direction. This conclusion
apart from equivariance uses only the shared conditions,
second-phase regularity and independence, full degree groups,
and \(U=\operatorname{Reg}(X)\setminus V(I)\). It holds also
in varying characteristic.
\end{proposition}
\begin{proof}
The ray algebra \(\bigoplus_{n\ge0}J_{n\lambda}u^n\) is finite
type. For generator degrees \(l_i\) the nonnegative solutions
of \(\sum m_i l_i=n\lambda\) are generated by finitely many
minimal nonzero solutions by Dickson's lemma and subtraction.
For \(s\) positive-degree ray generators with least common
multiple of degrees \(D\) take \(c=sD\), or one if none.
In a monomial of degree \(nc\) split off pure blocks of degree
\(D\) until the remainder has degree \(kD,\ k<s\).
Combine it with \(s-k\) blocks and group the rest by \(s\).
Thus \(J_{nc\lambda}=J_{c\lambda}^n\), also for multiples
of \(c\), giving one choice on a finite affine cover.

For \(g\in J=J_{c\lambda}\) let \(C=A[1/(g\tau^{c\lambda})]\).
Then \(C_0=R[J/g]\subset R_g\) by taking degree-zero fractions
and clearing powers of \(g\), also over a reducible ring.
At \(S=(C_0)_{\mathfrak p}\) lift the prime to \(C\), possible
since the degree-zero projection splits the inclusion, and take
its homogeneous part. This gives a stage point by separation,
as \(c\lambda\) survives. In \(C\) the surviving monoid contains
\(\pm\lambda\). For any \(l\) in it, some \(M\lambda-al\)
survives with \(a>0\). Adding \(-M\lambda+(a-1)l\) gives
\(-l\), so this monoid is the whole lattice. Take survivors
of opposite basis degrees. Their products lie outside
\(\mathfrak p\), hence they are units over \(S\). The grading gives
\[
 C\otimes_{C_0}S=S[z_1^{\pm1},\ldots,z_r^{\pm1}],
\]
with \(z_i\) units of basis degrees, and the homogeneous prime
is extended from \(\mathfrak m_S\). Localizing there gives the
point ring, faithfully flat of the same dimension and with
cotangent space extended from \(S\).

On each chart the ideals \((\tau_j C)_0\) glue because overlaps
invert degree-zero ratios, and are coherent by Noetherianity.
Over \(S\) they are generated by \(\tau_j/z_j\). Thus \(S\)
is regular with the proper direction ideals given by distinct
members of one parameter system. Every generization downstairs
extends to a homogeneous prime upstairs and remains a stage point.
If all directions are units the localized algebra is Laurent
over the base, so regularity descends to the image, which avoids
\(V(I)\) by hypothesis. Conversely all directions are units over
\(U\). This proves the boundary assertion on the entire local
spectrum. The principal generator of \(I\) at the stage point
is nonzero by the component witness and generic nonvanishing.
Its regularity and generation descend faithfully flatly to \(S\).
The ordinary blowup is proper and an isomorphism above \(U\).

For the equal characteristic construction, fix each numerical
choice once on the whole stage. Automorphisms preserving \(I\)
preserve the first algebra and act without changing degrees.
They preserve each intrinsic level and the chosen vector locus,
hence the finite primary intersections, and preserve every
character filtration since it is defined on the common lattice.
The degree change and the distinguished ray commute with these
isomorphisms and with restrictions keeping these choices.
The inequalities on \(M\) and divisibilities for \(j,c\) need
only hold on one finite cover since survival and the power
identities are local on the base. Thus the same \(J\) works
for the whole group. The universal property gives unique lifts,
with the inverse obtained from the inverse automorphism.
This finishes Theorem~\ref{fr:wmain}, with \(J=(1)\) on the
empty scheme.
\end{proof}
\clearpage
\section{The exceptional weights}\label{fr:wlog}

To pass from a field to a base with several residue characteristics,
\cite[\S7.5]{LC} measures the singularity first on a reduced
stratum, then in its exceptional directions. There is no a priori
bound of one on the new weights. The key is a rank bound on the
degrees of all the equations used to find them, independent of the
number of generators or equations of the local ring.

Let \(D\) be reduced, equidimensional, complete Noetherian local of
dimension \(n<N\), with infinite residue field \(k\) of positive
characteristic \(p\) for which \(g\) is good. A marked family
\(e=(e_1,\ldots,e_s)\) in its maximal ideal satisfies
\[
 p\in(e_j)\quad\text{for each }j,\qquad
 \dim D/(e)=n-s,\qquad S=D/\sqrt{(e)} .
\]
When \(s=0\) require \(p=0\) in \(D\).
Let \(z\) lift parameters reducing the maximal ideal of \(S\).

\begin{proposition}\ResultNode{Proposition}\label{fr:lrank}
For each \(j\), project \(D/(e_j)\) from a power series ring \(A_j\)
using any coefficient section and the parameters \(e_{\ne j},z\).
These projections are finite injective of the same rank
\[
 \mu=e((e,z),D)
 =\sum_{W\in\operatorname{Min}(D/(e))}
 e((e)D_W,D_W)\,e(D/W)\ \ge e(S).
\]
For the empty family take \(\mu=e(D)\). One has \(\mu=1\) exactly
when both \(D\) and \(D/(e)\) are regular.
\end{proposition}
\begin{proof}
Every sublist \(v\) of the parameters cuts in the expected pure
codimension by the height theorem, catenarity and the remaining
parameters. Thus each \(e_j\) is regular on \(D\), and \(S\) is
equidimensional. The projections exist by Cohen's theorem, finite
by completeness and injective by dimension. Rank is multiplicity
over \(A_j\) by associativity and hence over \(D/(e_j)\) by equality
of residue fields. Splitting the list into \(v,u\) gives
\[
 e((v,u),D)=
 \sum_{W\in\operatorname{Min}(D/(v))}
 e((v)D_W,D_W)\,e((u),D/W).
\]
Indeed take Koszul homology in \(v\) first. The second page has
finite lengths. Its Euler sum is the alternating sum of the
multiplicities in dimension \(n-\#v\) on \(H_i(v;D)\). By
associativity the signed localized length at \(W\) is the first
factor displayed, by the same Koszul formula
\cite[\S43.15, Lemma 43.15.3 and Theorem 43.15.5]{Stacks}.
Taking \(v=e_j\) uses regularity of this one element. Taking \(v=e\)
gives the assertion since reduction passes to \(D/W\).
For example, on \(k[[a,b,c,f]]/((a,b)\cap(c,f))\) take
\(e=(a+c,b+f)\). Modulo the first equation the second kills
precisely \(ka\), as is seen modulo \(a\). The final quotient has
basis \(1,a,b\), giving \(\mu=3-1=2\).

If \(\mu=1\), associativity for \(Q=(e,z)\) leaves a single
component and \(D\) is a domain. For \(s=0\) use the finite
birational reduction projection onto a normal base. Otherwise
normalize to \(B\), finite and local by excellence and
henselianity. Comparing multiplicities gives
\(1=[\kappa(B):k]e(QB,B)\). By \(S_2\), \(B/e_1 B\) has no
embedded primes and is torsion-free over \(A_1\) by dimension.
Its rank is one by the same Koszul formula, hence it equals \(A_1\)
by normality. Thus \(QB=\mathfrak m_B\), and Nakayama gives
\(B=D\) by residue equality. The generators of \(Q\) form regular
parameters. Conversely lift regular parameters of \(D/(e)\)
to complete \(e\) when both rings are regular.
\end{proof}

\subsection{Valuative inequalities}

For a list \(z\) in the maximal ideal with nonnegative weights \(W\),
write \(h\in V_W(b)\) if for each real valuation nonnegative on
the ring with minimal-prime support, and all \(r\ge0\),
\[
  \nu(z_i)\ge rW_i\quad\text{for all }i
       \quad\Longrightarrow\quad \nu(h)\ge rb .
\]

\begin{lemma}\ResultNode{Lemma}\label{fr:lsegment}
For \(h\) fixed this condition is closed in the nonnegative pair
\((W,b)\). On the whole segment joining integral pairs
\((A,a),(B,b)\) it is equivalent to one monic equation for \(h\)
whose coefficient at distance \(l\) from the top belongs to
\((z^\alpha:\alpha A\ge la,\ \alpha B\ge lb)\).
At rational weights the largest level of any nonzero \(h\)
is finite and rational.
\end{lemma}
\begin{proof}
We use finite normalization and the height-one test for normal
domains \cite[Tags \stacks{07QS}, \stacks{07QW}, \stacks{07QV},
\stacks{035S}, \stacks{031T}, \stacks{00PD}]{Stacks}.
If a test fails, adjoin on its component fractions
\(z_i^{a_i}/h^{c_i}\) for the positive weights with
\(W_i/b<c_i/a_i<\nu(z_i)/\nu(h)\), interpreting the last bound
as infinite when \(\nu(h)=0\). The fractions have positive value.
Modulo them we have a nonzero quotient of the original local
domain, so localize over its closed point with the fractions in the
maximal ideal. For this new local domain \((L,\mathfrak n)\), a
prime divisor over \(t=0\) in the normalization of
\(L[t,\mathfrak n/t]\) exists since \(t\) is a nonunit by degrees.
It gives positive value on \(\mathfrak n\), hence a centred test
still failing for all nearby pairs, by taking the scale just above
the new value of \(h\) divided by \(b\).

On each component of
\(D[t,u,z_i t^{-A_i}u^{-B_i}]\) test \(ht^{-a}u^{-b}\)
at divisors of its normalization. Inverting \(tu\) identifies
components with Laurent extensions. Use scale \(\nu(t)+\nu(u)\)
and the corresponding barycentric coordinates when the sum is
positive. The segment condition gives integrality. Take the
homogeneous part of a monic equation in the bidegree of its
leading power. This gives exactly the ideals claimed. Conversely
a smaller value would make that power uniquely lowest. With a
single parameter and integral weights the same test for
\(h^dt^{-a}\) uses just the finitely many divisors over \(t=0\).
There is one on each component, since \(t\) is a nonunit. The
minimum of \(\nu(h)/\nu(t)\) determines the cut on rational
levels \(a/d\), hence on all levels by closedness. Rescale to
handle rational weights.
\end{proof}

A \emph{lift} \(L=(x,Y,u,w)\) consists of generators \(x,Y,u,e\)
of the maximal ideal of \(D\), with \(\#Y+\#u=n-s\).
On \(S\) require the images of \(x\) to have valuative level
one for \(Y\) with rational weights \(0<w_i\le1\) realizing
\(\psi_g(w)=v_1=v_g(S)\), the ordinary minimum. These are precisely
optimal stratum presentations. Indeed \(Y,u\) are parameters by
the monic test and reduce the maximal ideal by raising weights to
one. The \(x_i\) generate over the projection by Nakayama, and
the root test follows by extending the monomial valuation to
all conjugates. Conversely lift an optimum, adding generators
of \(\sqrt{(e)}\) to \(x\). Generation must hold in \(D\)
in the definition in \cite[\S7.5, pp.~38--39]{LC}. For
\(D=k[[t]],\ e=t^2\), lifting the empty system on \(S=k\)
alone would allow exceptional weight zero. In fact \(\mu=2\)
and a generator of order one forces weight at least two, attained
by \(x=t\).

Let \(\Omega_L\) consist of the exceptional vectors \(b\ge0\)
for which \(x_i\in V_{w,b}(1)\) for \(Y,e\). This is closed and
upward closed and contains a constant vector. Indeed lift the
monic equations on \(S\), power them until their values at \(x_i\)
are in \((e)\) and subtract those values from the constant
coefficients. Take the common weight at least the new degrees.

\subsection{Cones of bounded rank}

Allow the common level of \(x\) to be \(c>0\). For rational data
\(b,c\), put \(z=(Y,e_+)\) with positive weights \(W=(w,b_+)\),
writing \(e_0\) for the remaining letters. Clear denominators by
\(M\). Assume \(e_+\) nonempty or \(p=0\) in \(D\). Form
\[
 R=D[t,z_jt^{-MW_j},x_it^{-Mc}],\quad
 H=R/(t),\qquad G=H_{\rm red}.
\]
Use degrees divided by \(M\) and write \(Z=(Y',E),X\) for
the symbols. The coefficient ideals of \(t^{-i}\) are generated
by monomials of weight at least \(i/M\).

\begin{lemma}\ResultNode{Lemma}\label{fr:lcone}
The base \(C=D/(x,z)\) is regular with parameters \(u,e_0\).
The ring \(H\) is finite of rank \(\mu\) over \(C[Z]\)
and every component dominates. The multiplication polynomials
\(\chi_i(V)\) of the \(X_i\) on its generic algebra have
coefficients in \(C[Z]\) of weights \(lc\) at distance \(l\),
and annihilate the corresponding \(X_i\) in \(G\).
\end{lemma}
\begin{proof}
The monic test gives \(x\subset\sqrt{(z)}\) and integrality
of the scaled \(x\) over the algebra with those letters omitted.
Thus \(\dim C\ge n-\#z=\#(u,e_0)\), giving regularity, and
\(H\) is finite as asserted. On a component of \(R\) over
\(D/\mathfrak p\), a minimal prime over \(t\) has height one.
Writing \(P\) for its contraction, the relative residue
transcendence degree is
\(\operatorname{ht}(P/\mathfrak p)=n-\dim D/P\ge\#z\)
by \cite[Tag \stacks{02IJ}]{Stacks}. Finiteness forces equality,
\(P=(x,z)\) and independence of \(Z\).

Choose \(e_j\in e_+\) and let \(a\) be its scaled generator.
Over the DVR of \(E_j=0\) in \(C[Z]\), rank is dimension of
cokernel less dimension of kernel of multiplication by \(E_j\)
on \(H\), computed generically along this divisor. Equivalently
take the same difference for \(t\) on \(R/(a)\). The cokernel is
common and \(ay=tv\) identifies the kernels via \(y\mapsto v\)
since \(a,t\) are regular separately. The difference is additive,
so kills the \(t\)-power torsion by its finite filtration. What
remains is the corresponding deformation on \(D/(e_j)\), by
inverting \(t\). It is finite over
\(A_j[t,z_i t^{-MW_i}:i\ne j]\), using parameters
\(u,e_0,z_{\ne j}\), and this base modulo \(t\) is
\(C[Z_{\ne j}]\) by power series expansion. At \((t)\) the
module is free over a DVR of rank \(\mu\) by the Laurent
description. Reduction gives the desired rank. When \(e_+\)
is empty in equal characteristic use this last argument directly
with the projection on \(u,e,Y\), of rank \(\mu\) by parameter
multiplicity. Finally use normality of \(C[Z]\), scaling by an
indeterminate and Cayley--Hamilton on the generic algebra.
Dominance suffices for the last assertion after reduction.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:lmove}
Expand each lower coefficient of \(\chi_i\) in \(Y',E,e_0\)
over \(k[[u]]\), with exponents \(\beta,\gamma\) in the ordinary
and full exceptional lists. For new pairs \((b',c')\) the tests
\[
                 \beta w+\gamma b'\ge lc'
\]
suffice locally for the new levels on \(x\). They are necessary
if the whole segment from \((b,c)\) to a rational \((b',c')\)
gives those levels.
\end{lemma}
\begin{proof}
For necessity take the old initial terms in the segment equations
of Lemma~\ref{fr:lsegment}. These monic equations in \(H\) have
all the required new bounds on their coefficients. Extend the
new monomial valuation of \(C[Z]\) to a splitting field. Every
root of \(\chi_i\) satisfies the equation, giving the tests by
symmetric functions. If all new weights vanish and \(c'>0\)
the equations are pure powers directly.

Conversely lift \(\chi_i\) to \(P_i\) over \(D\) with the new
bounds by writing each coefficient in \(C\) in the monomial
ideal of \(e_0\) supplying any missing weight. Some common
power \(m\) kills the evaluations in \(H\), hence
\(P_i(x_i)^m\) is in the old monomial level \(m\mu c+1/M\),
including the weights on \(x\). A valuation testing at scale
\(r>0\) nearby tests the old data at scale \((1-\delta)r\),
with \(\delta>0\) so small that
\((1-\delta)(m\mu c+1/M)>m\mu c'\).
Thus \(\nu(x_i)<rc'\) is impossible by the leading term.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:lpoly}
The greatest common level \(f(b)\) of \(x\) is the minimum of
finitely many forms
\[
                (\beta w+\gamma b)/l,\qquad 1\le l\le\mu
\]
with nonnegative integral exponents, allowing the empty minimum.
Thus \(\Omega_L\) is a rational polyhedron. At a rational member
with \(e_+\ne\varnothing\) or \(p=0\) in \(D\), take \(c=1\).
Interiority relative to the orthant is equivalent to omission
of \(E\) by every \(\chi_i\), and to polynomial splitting
\[
                  G=B[E],\qquad B=C[X,Y']\subset G .
\]
\end{proposition}
\begin{proof}
Suppose some \(x_i\ne0\). In the positive orthant \(f\) is positive
and continuous, since increasing or decreasing all weights by a
factor scales the value by that factor, and comparison with rational
weights gives finiteness. At a rational point take \(c=f(b)\).
Some \(\chi_i\ne V^\mu\) or Lemma~\ref{fr:lmove} permits
increasing \(c\). Thus one of the indicated forms attains \(f\)
by homogeneity. On a compact positive box only finitely many
forms can do so, whence the same description by continuity on
rational boxes. Along a segment of positive rational endpoints
this gives a piecewise affine function with rational breaks.
At a break a lower term of \(\chi_i\) bounds both adjacent pieces
from above by the necessary test of Lemma~\ref{fr:lmove}. Thus
slopes decrease, giving concavity by density. Each such form
from any rational point is a global upper bound, by applying
the same test to the first piece of each segment from that point.
Take the minimum over these bounds and discard all but the
coordinatewise minimal exponents for each \(l\), a finite list
by Dickson's lemma. Equality extends from the rational interior
by continuity, then to the boundary by upward approximation,
monotonicity and closedness of the level test.

For the interior criterion decrease all positive \(b_j\)
slightly, leaving the others zero. Necessity excludes terms
involving \(E\), and sufficiency gives the converse because
the zero entries can only increase. If \(E\) is absent, \(B\)
is finite over \(C[Y']\), and the \(E\)'s stay independent on
each component over the image of \(B\) by dominance. This gives
the splitting by reducedness. Conversely a splitting makes
\(B=G/(E)\) finite over \(C[Y']\), so all roots of \(\chi_i\)
are algebraic over \(\operatorname{Frac}(C[Y'])\), as are their
symmetric functions. Polynomial dependence on \(E\) must be
constant.
\end{proof}

\subsection{Changing lifts}

Let \(F_L(b;a)\) be generated by monomials of weight at least
\(a\) in \(x,Y,e\) of weights \(1,w,b\). Here \(b\in\Omega_L\).
Write \(P=(x,Y,e_+)\). Through degree one we have
\begin{equation}\label{fr:llow}
  V_{w,b}(a)=F_L(b;a)=(x)+(Y^\beta e^\gamma:
                     \beta w+\gamma b\ge a),\qquad 0<a\le1 .
\end{equation}
Indeed for positive rational \(b\), an element outside this ideal
has a nonzero initial form of degree less than one in \(H\),
using only \(Y',E\) over \(C\). It survives in \(G\) by
Lemma~\ref{fr:lcone}. Choose a prime divisor in the normalization
of a component of \(R\) over a generic point of \(t=0\) missing
that form. Giving \(t\) value \(1/M\) gives precisely the initial
degree on the element and at least the prescribed values on
\(Y,e\). This disproves valuative membership. The reverse inclusion
is immediate. For real \(b\) approach from above by positive
rational vectors. In every finite jet all strict failures of the
monomial inequalities persist, so Krull intersection gives the
same conclusion.

Moreover \(P=\sqrt{(Y,e_+)}\) is prime with regular quotient
having parameters \(u,e_0\), by raising just the positive
weights to rationals, using the monic test and counting generators
as in Lemma~\ref{fr:lcone}. This argument includes the case of
mixed characteristic and \(b=0\). The ideals in \eqref{fr:llow}
are \(P\)-primary. Indeed filter the quotient by the successive
weights of monomials in \(z=(Y,e_+)\) below \(a\). Each quotient
is free on the corresponding monomials over \(D/P\). In a putative
relation at weight \(h<a\), take the least \((e_0)\)-order \(r\)
of a nonzero coefficient modulo \(P\). Expand to that order,
using the polynomial associated graded of the parameter ideal
\((e_0)\) in \(D/P\). Give \(e_0\) a small positive rational
weight \(\delta\), increasing the positive exceptional weights
to rationals by less than \(\delta^2\). The lowest retained terms
have weight \(h+r\delta+O(\delta^2)<a\), below all errors from
\(P\), higher powers of \(e_0\) or the finitely many higher
monomials on the other side. This contradicts independence
in the positive rational cone. With \(e_0\) empty take \(r=0\).

\begin{lemma}\ResultNode{Lemma}\label{fr:lslice}
At positive rational \(b\) the reduced quotient of \(G\) by
\(E\) is the reduced weighted cone of \(S\). In the interior
the spaces \(B_c\), \(0<c\le1\), are intrinsic to the graded
ring \(G\).
\end{lemma}
\begin{proof}
The map from \(R\) to the deformation on \(S\) is onto, with
kernel the radical of the \(t\)-saturation of the scaled
exceptional ideal, by inverting \(t\). No minimal prime of
this ideal contains \(t\). Indeed its height is at most \(s\),
whereas on each component above \(t=0\) the \(E\)'s cut in
codimension \(s\) by going down over the normal base \(C[Y',E]\)
and dominance. The regular element \(t\) adds one. This proves
the assertion by reduction at \(t=0\).

In the interior \(G=B[E]\), with \(B\) that reduced stratum
cone. Complete at the homogeneous maximal ideal. Here and below
such completions of reduced cones are reduced. They consist of
series of homogeneous parts over the complete degree zero ring,
by cofinality of powers and degree truncations and completeness of
the finite degree pieces. A nonzero lowest term has nonzero powers.
The projection of the completed \(B\) on \(k[[u,Y']]\)
gives the initial characteristic system of the stratum up to
root multiplicities. Indeed localize the finite deformation over
its regular parameter deformation at \((t)\). There it is free and
reduction gives the initial polynomials. Passing to the reduced
generic algebra preserves all root sets and flat completion
preserves the calculation. Thus Theorem~\ref{fr:woptimal} gives
ordinary minimum \(v_1\). Adjoining \(E\) at ordinary weight
zero preserves it by extension and Lemma~\ref{fr:whyper}.
The reduction projection with this optimum on the completed
\(G\) therefore gives intrinsic ordinary levels by
Theorem~\ref{fr:wtransport}. At \(0<c\le1\) the generators of
ordinary level \(c\) are \(X\) and the \((Y')^\beta\) of
weight at least \(c\). The part of degree \(c\) in the original
grading is exactly \(B_c\).
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:lray}
Two lifts admitting \(b\) have identical monomial filtrations
and identical valuative levels in every degree.
\end{proposition}
\begin{proof}
For positive rational \(b\) compare at \(b/t\), \(0<t\le1\).
Test each ordinary generator of weight \(c\) in the other's
monomial level \(c\). On \(S\) this holds by ordinary uniqueness.
The error on lifting has some power in \((e)\), hence has
valuative level \(c\) for small \(t\), so use \eqref{fr:llow}.
The finitely many tests can change only at
\[
 t=\gamma b/(c-\beta w),\qquad
       0<\gamma b\le c,\qquad \beta w<c .
\]
These are finitely many rationals. A first failure would thus
be just to the right of \(t_0<1\) with both filtrations still
equal there. In the common reduced cone both lifts are interior.
By Lemma~\ref{fr:lslice} the generator's class of degree \(c\)
has an expression in the other's ordinary symbols of that degree
with coefficients in degree zero. Lift it. Some power \(m\) of
the error has weight strictly greater than \(mc\) by nilpotence.
Its finite expression retains weight at least \(mc\) just to
the right. The error then has valuative level \(c\) there,
and the lifted expression uses no exceptional powers. This
contradicts first failure by \eqref{fr:llow}. The generator tests
give equality in all degrees since the exceptional generators
are common. Pass to real \(b\) as in \eqref{fr:llow}. Finally
bounds on \(Y,e\) automatically give those on \(x\), so equality
of the filtrations identifies the valuation tests in every degree.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{fr:lall}
One lift realizes \(\Omega^*=\bigcup_L\Omega_L\). The minimum
\(v_2\) of \(\psi_g\) on it is attained at a unique rational
vector \(\varepsilon^*\). The corresponding levels
\eqref{fr:llow} and centre \(P\) are intrinsic.
\end{theorem}
\begin{proof}
We prepare at a face as in \cite[proof of Theorem II.3,
pp.~5--6]{frPC}, now using a second presentation to supply
a projection on the reduced cone. Suppose some other lift's
region extends outside the current one. A non-coordinate facet
\(qb=1\), allowed side \(qb\ge1\), meets the positive interior
of that other region in its relative interior. Indeed perturb a
point of the difference upwards and join it to a general large
point interior to both. First contact avoids all lower faces.

Choose a positive rational point of this intersection such that
every equality \(\beta w+\gamma b=c\) with \(\gamma\ne0\)
and \(c\in\{1,w_i\}\) forces
\(\gamma=(c-\beta w)q\). Only finitely many such hyperplanes
meet a small compact positive box and we avoid those not
containing the facet. By Proposition~\ref{fr:lray} both lifts
give the same cone. Use the other splitting \(G=B'[E]\).
Each old ordinary symbol differs from its projection to \(B'\)
by a homogeneous element of \((E)G\). Express the difference
in old generators. Every term involves \(E\), so none involves
\(X\). Subtract lifts of these sums \(a_{\beta\gamma}
Y^\beta e^\gamma\) from the old generators. The substitutions
are triangular in weight, hence invertible by successive
substitution with the coefficients fixed in \(D\). They fix
the stratum. Everywhere in the old region the changes and
their inverses respect the weights, so the inequalities on
the new \(Y,e\) imply the old ones and then the new ones
on \(x\). At the chosen point the new symbols generate \(B'\)
over \(C\), since their projections do. Proposition~\ref{fr:lpoly}
therefore gives a neighbourhood, removing the facet.

If \(d\) clears \(w\), every correction has exponent
\(\gamma=kq/d,\ 1\le k=d(c-\beta w)\le d\).
At least one occurs. Thus if \(h\) is the least positive integer
with \(\alpha=hq/d\) integral then \(h\le d\), and every
correction is divisible by \(e^\alpha\). The removed normals
lie in \(\operatorname{lcm}(1,\ldots,d)^{-1}\mathbf N^s\).
Always remove an available facet of least \(\sum q_j\).
No normal recurs, so in an infinite process these sums tend to
infinity. The substitutions converge since their orders in
\((e)\) are at least \(\sum q_j/d\). They give a lift by
completeness, closedness of powers of \((e)\) and eventual
agreement on cotangent spaces. On each compact positive box
the limit region agrees with all sufficiently late regions,
since errors in \((e)^l\) have level greater than one there
once \(l\min b_j>1\). By upward approximation it retains all
earlier regions. A remaining removable facet would then be
available in a fixed small box at every late stage, contradicting
the least-sum choice. This proves the union assertion.

The score bounds a positive multiple of the largest entry.
On a large rational cube the rational polyhedron has a unique
rational minimizing vertex in each nonempty ordering chamber
by rational independence, and convexity gives global uniqueness.
Use Proposition~\ref{fr:lray} for independence.
\end{proof}

Write
\[
       v_{\log}(D,e)=(\mu,v_1,v_2)
\]
in lexicographic order reversing the first coordinate.
For bounded \(\mu\) these values satisfy the ascending chain
condition. Indeed \(e(S)\le\mu\), so Lemma~\ref{fr:wacc} applies
to \(v_1\), which determines the sorted rational \(w\) padded
by zeros. Proposition~\ref{fr:lpoly} leaves only finitely many
possible positive thresholds \(l-\beta w\) in the inequalities
on \(b\). The same proof of Lemma~\ref{fr:wacc} applies on
the orthant, encoding the threshold index in place of \(l\).
Even infima over arbitrary families satisfy this condition,
since in a strictly increasing sequence one could choose an
individual score below the next infimum at each step.

At fixed scores the two sorted rational lists are fixed by
rational independence. Hence both have bounded entries and a
common denominator \(q\), without a bound on \(\mu\).
The levels through one, their contractions and intersections
are constant on \(((i-1)/q,i/q]\). In a presentation with
\(x,Y,u\) a cotangent basis modulo \((e)\) the dimensions
\[
 \dim_k\mathfrak m/(\mathfrak m^2+(e)+F_L(\varepsilon^*;a))
       =n-s-\#\{j:w_j\ge a\}
\]
also recover the first list, by the linear terms in
\eqref{fr:llow}.

\begin{corollary}\ResultNode{Corollary}\label{fr:lsupport}
If \(\varepsilon^*=0\), then \(P\) omits every \(e_j\) and
\(e(D_P)=\mu\). When \(\mu>1\) and \(D=\widehat O\) for an
excellent local ring, \(O_{P\cap O}\) is singular.
\end{corollary}
\begin{proof}
Here \(D/P\) has parameters \(e,u\) and \((Y)\) reduces
\(P=(x,Y)\) by the monic test at weights one. Split
\(Y,e,u\) after \(Y\) in Proposition~\ref{fr:lrank} to get
\(\mu=e((Y)D_P,D_P)e((e,u),D/P)=e(D_P)\). Regularity of
the contraction would imply regularity upstairs by the regular
formal fibre.
\end{proof}

\subsection{Base change}

\begin{lemma}\ResultNode{Lemma}\label{fr:lred}
For a flat local map \(D\to D'\) of complete Noetherian local
rings of characteristic \(p>0\) with infinite residue fields,
suppose the closed fibre regular and equipped with derivations
dual to a \(p\)-basis of the source residue field. Every reduced
\(D\)-algebra stays reduced over \(D'\).
\end{lemma}
\begin{proof}
As in \cite[Tag \stacks{034N}]{Stacks}, take the union of
finitely generated subalgebras and embed each into the product
of its component fields, using flatness throughout. For a field
algebra divide out its kernel in \(D\) and base change the map.
Use the presentation from Theorem~\ref{fr:wregular} for the
resulting complete domain,
\[
 D'=D\otimes_A A',\qquad
 A=k[[Z]],\quad A'=l[[Z,V,W]],
\]
with coefficient substitution fixing \(B\) independent over
\(l^p\) and sending the remaining basis letters \(b\) to \(b+V\).
This part of that proof uses no gauge. Write \(K,K'\) for the
base fraction fields. Finite lists \(f_i\in A\) independent over
\(K^p\) stay independent over \((K')^p\). Expand in
\(Z^\alpha B^\beta b^\tau\) with exponents below \(p\), over
\(A^p\). The expansions are locally finite in \(Z\) even for
infinite \(B\) and the coefficient matrix has a nonzero maximal
minor of full row size. In any relation after substitution clear
denominators to take multipliers in \((A')^p\). In descending
order of \(|\tau|\), read exponents of \(Z,V\) congruent to
\(\alpha,\tau\) modulo \(p\). Only the top term of
\((b+V)^\tau\) contributes after larger groups are removed.
Independence of \(B^\beta\) over \(l^p\) shows that the relation
annihilates each column, proving the claim.

Hence \(K^{1/p}\otimes_K K'\) is reduced by raising sums in
independent first entries to the \(p\)-th power. Apply
\cite[Tag \stacks{030V}]{Stacks}. For the field algebra \(M\)
under consideration,
\(M\otimes_D D'=M\otimes_A A'\hookrightarrow M\otimes_K K'\)
by flatness of \(M\) over \(A\), proving the lemma.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{fr:lchange}
For a flat local map of complete marked germs with the same
family, a common gauge and regular closed fibre with the dual
derivations, \(\mu,v_1,\Omega^*,v_2,\varepsilon^*\) are unchanged.
The centre and levels extend. Every lift extends by adjoining
fibre parameters to \(u\), with region unchanged.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{fr:lred} on the stratum to identify
\(S'=S\otimes_D D'\). Thus Theorem~\ref{fr:wregular} preserves
the first score. The old generators with the new fibre parameters
give a lift by the dimension formula and extension of monic
equations. In the Koszul calculation of \(\mu\) take the old
parameters first. Flatness gives homology filtered by copies
of the fibre, one per unit of old length. Its parameters give
Euler sum one on each copy. This proves rank equality. A fixed
lift keeps its region, since existence of a monic equation of
given degree \(m\) for \(x_i\) with coefficient ideals \(J_l\)
is membership of \(x_i^m\) in \(\sum_l x_i^{m-l}J_l\), which
descends by faithful flatness. Use upward rational approximation.

Take \(L\) realizing the union. If the union enlarges upstairs,
choose a positive rational boundary point of \(\Omega_L\)
interior to a better region upstairs as in Theorem~\ref{fr:lall}.
The cone extends by flatness to \(H'=H\otimes_C C'\) with
\(C'=C\otimes_D D'\). Direct application of
Lemma~\ref{fr:lred} to \(C\to C'\) gives
\(G'=G\otimes_C C'\). On completing at the homogeneous maximal
ideals this gives a flat local map with the same closed fibre
by \cite[Tags \stacks{0C4G}, \stacks{00MA}]{Stacks}.
Both completed reduced cones admit torsion-free projections of
the requisite dimensions by Lemma~\ref{fr:lcone}.

Write \(M_c=G_c\cap\mathcal D_c(\widehat G)\) using ordinary
levels. Then \(M'_c=M_c\otimes_C C'\) for \(0<c\le1\).
Indeed the levels extend by Theorem~\ref{fr:wregular}, and are
homogeneous by invariance under scalar dilations. To extract
parts use independence of distinct powers over the infinite
field on each finite jet and closedness of ideals. Taking degree
\(c\) of products in the extended ideal now gives the asserted
equality by \(G'_i=G_i\otimes_C C'\).

By Lemma~\ref{fr:lslice} in the interior presentation,
\(G'=B'[E]\) with \(B'_c=M'_c\). Hence
\(M_c\to(G/(E))_c\) is an isomorphism by faithful flatness.
Replace every ordinary symbol by this representative of its
class. The algebra they generate extends to \(B'\), since their
projections generate \(G'/(E)\). Thus they give a polynomial
splitting downstairs by faithful flatness. The changes lift by
the triangular substitutions in Theorem~\ref{fr:lall}, preserving
the tests at the chosen point. Proposition~\ref{fr:lpoly} now
contradicts its being a boundary point of the full union.
This proves the region assertion. The remaining claims follow
by minimizing and using \eqref{fr:llow}.
\end{proof}

\begin{example}\ResultNode{Example}\label{fr:lfield}
A regular field fibre alone allows unbounded change of either
invariant at fixed characteristic and multiplicity. Take
\(k=\mathbf F_p(a)\), \(l=k(b)\), \(b^p=a\) transcendental,
and \(h>0\) prime to \(p\). Use
\[
 D=k[[e,x]]/(x^p-ae^p-e^{p+h}),\quad
 D'=D\otimes_k l,\qquad y=x-be.
\]
Both rings are domains by monic division and irreducibility over
\(l((e))\). The finite free map has fibre \(l\), on which no
derivation takes \(a\) to one. For the family \(e\) both have
\(\mu=p,\ v_1=0\). The embedding \(e=t^p,\ x=t^p(b+t^h)\)
tests a required generator nonzero modulo \((e)+\mathfrak m^2\).
Its order is exactly \(p\) below by independence of \(1,b\).
Above it is at most \(p+h\), since the coefficient of \(y\)
is a unit and powers \(1,\ldots,y^{p-1}\) have distinct orders
modulo \(p\). Thus the least weights are \(1,p/(p+h)\),
attained by \(x,y\) by their equations. The first level changes
from \((x,e)\) to \((y,e^{1+\lceil h/p\rceil})\).
For ordinary scores project on \(e\), a reduction. The best
orders of \(f(e)^p-ae^p-e^{p+h}\) are \(p,p+h\), giving scores
\(c_0,c_0p/(p+h)\). This also shows why a denominator bound
needs the second score.
\end{example}

\subsection{Forgetting exceptional elements}

\begin{lemma}\ResultNode{Lemma}\label{fr:lplane}
Let \(F\) be a monic system on \(k[[U,Y,Z]]\) whose restriction
at \(Z=0\) is optimal with weights \(w>0\) on \(Y\), zero on
\(U\), and zero translations. If its score is unchanged on
restriction, \(F\) has an optimum with the same positive weights
on \(\widetilde Y\), with \(\widetilde Y-Y\) and translations
in \((Z)\). If the system is homogeneous with weights \(0,w,b\)
on \(U,Y,Z\) for rational \(b\ge0\), coefficient at distance
\(l\) of degree \(l\), take the new parameters and translations
homogeneous of degrees \(w_j,1\). The translated polynomials
then omit all positive-degree \(Z\) in these coordinates.
\end{lemma}
\begin{proof}
By Lemma~\ref{fr:whyper} each restriction keeps the same score,
hence the same sorted positive weights. By uniqueness the
optimal ideals \(I(a)\) map onto the prescribed ones and
translations restrict to level one. Lift \(Y_j\) in \(I(w_j)\)
and subtract from each translation an element of \(I(1)\)
with its prescribed restriction. In the graded case dilation
\(\sigma_\lambda\) after clearing by \(M\) preserves these ideals
and takes a translation \(h\) to
\(\lambda^{-M}\sigma_\lambda h\) in its same coset by
Theorem~\ref{fr:woptimal}. Extract the required parts by finite
jets as in Theorem~\ref{fr:lchange}. The new list with \(U,Z\)
gives parameters by restriction. Its ideals are included in
\(I(a)\) and hence equal by counting monomials in every jet.
A translated monomial in the graded case has \(Y\)-weight at
least \(l\) and total degree \(l\), proving the last statement.
\end{proof}

Take a prime \(Q\subset D\) retaining \(e_J\), with
\(J=\{j:e_j\in Q\}\ne\varnothing\), and write \(K=J^c\).
Let \(D'=\widehat{D_Q}\), \(B=D/\sqrt{(e_J)}\).
The reduced stratum upstairs is \(\widehat{B_{QB}}\).
Indeed the expected pure codimensions persist by catenarity,
and excellence preserves reducedness and equidimensionality
on completion, component by component, using
\cite[\S15.111, Proposition 15.111.5]{Stacks}.
Residue fields are infinite since \(B\) contains a coefficient
field. Fix \(L\) realizing \(\Omega^*\).

\begin{lemma}\ResultNode{Lemma}\label{fr:lmiddle}
One has \(\mu'\le\mu\), and at equality
\(v_1\le v_g(B)\le v'_1\). At equality throughout, \(x,Y\in Q\)
and \(L\) admits \((M\mathbf1_J,0_K)\) for some \(M\).
Conversely \(P\subseteq Q\) gives equality throughout.
\end{lemma}
\begin{proof}
Put \(z=(Y,u,e_K)\). For the minimal primes \(W\) of \(B\)
write \(d_W=e((e_J)D_W,D_W)\). Proposition~\ref{fr:lrank}
gives
\[
 \mu=\sum_W d_W e((z),D/W),\qquad
 \mu'=\sum_{W\subseteq Q} d_W e((D/W)_Q).
\]
For the latter take a reduction on the localized stratum before
completion and use preservation of lengths. Each last factor is
at most \(e(D/W)\) by ordinary comparison
(Theorem~\ref{fr:wdescent}), hence at most the earlier factor.
Equality requires every component and equality termwise. Then
\(B\) has unchanged ordinary multiplicity under this localization,
and the projection on \(z\) is a reduction.

For its system on generators \(x\), setting \(e_K=0\) gives the
same root sets as the projection of \(S\). We use here a general
observation. For a finite algebra over a normal domain with all
components dominant, the geometric images under each coordinate
are exactly the roots of its generic multiplication polynomial,
on every fibre. Indeed the equation holds after reduction and
all generic roots occur. The finite image is closed and every
component of the monic hypersurface dominates by freeness.
Nonempty fibres remain so on field extension. Thus the restricted
system has score \(v_1\) with optimum as prescribed. Restriction
and Theorem~\ref{fr:wdescent} give both score inequalities.

At equality apply Lemma~\ref{fr:lplane} on \(B\) with \(Z=e_K\).
Lift its corrections in \((e_K)D\). The monic equations on \(B\)
give vector \((M\mathbf1_J,0_K)\) on this new list by powering
and correcting constant terms for large \(M\). Hence \(L\)
admits it too. Its equations on \(B\) now show that \(x,Y\)
give the ordinary optimum there, so lie in \(Q\) by equality
in Theorem~\ref{fr:wdescent}.

Conversely if \(P\subseteq Q\), the minimizing vector vanishes
on \(K\). Increasing retained entries gives the same large
vector. On \(B\) and each component the \(x\) are integral
over \((Y)\), with the prescribed weights, so \(z\) gives
reductions. On each component the quotient by \((x,Y)\)
is \(k[[u,e_K]]\), by the height bound from \(Y\) and the
number of remaining generators. The same holds for \(B\) itself,
so every \(W\) lies in \((x,Y,e_J)\subseteq Q\). Over the
contracted prime in the projection every component has just
one prime with residue degree one, by this quotient description
since all \(x\) vanish over \(Y=0\).
On completed localization \(Y\) remain independent parameters
by their partial derivatives. Together with the rest of the
base parameters they reduce the maximal ideal, since \(x\)
are integral over \((Y)\) and generate with the base maximal
ideal by the quotient description. Thus each local component
multiplicity is the full original rank. This proves \(\mu'=\mu\).
The same weights give upper bounds \(v_1\) on both ordinary
scores by their equations, proving equality.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{fr:lspecial}
Suppose \(\dim D/Q=1\), or \(Q=P\) with \(\varepsilon^*\ne0\).
Then \(v_{\log}(D,e)\le v_{\log}(D',e_J)\). At equal
multiplicity and first score,
\[
              (\Omega^*)'=\{b:(b,0_K)\in\Omega^*\}.
\]
Full equality holds exactly when \(P\subseteq Q\), and then
the centre and levels extend and the minimizing weights restrict.
\end{theorem}
\begin{proof}
By Lemma~\ref{fr:lmiddle} assume equality of the first two
entries. Put \(I=(x,Y,e_J)\subseteq Q\),
\(C=D/I=k[[u,e_K]]\), using the large vector of that lemma.
Lift parameters of \(C'=\widehat{C_{Q/I}}=D'/ID'\) for a new
free list. This gives a lift \(L'\) with the same \(x,Y,w\),
by the equations on \(B\) and the dimension formula.

The region on \(L'\) contains the indicated slice by extending
monic equations. Conversely take an admitted positive rational
\(b\) on \(L'\). At \((b,0_K)\) on \(D\) the greatest common
level \(c\) is positive by scaling down the large vector.
If \(c<1\), use Lemma~\ref{fr:lcone} at that rational level.
Some \(X_i\) is nonnilpotent, since otherwise powers of each
\(x_i\) would lie in strictly higher monomial level than their
assigned degrees and so raise all the valuative bounds.
The localized cone is \(H\otimes_C C'\) by flatness on the
successive quotients. Every nonzero power of this \(X_i\)
in \(G\) stays nonzero by torsion freeness over \(C\) and
flatness on its cyclic submodule. Yet the equations upstairs
give nilpotence, since \(l>lc\) in all lower coefficients.
This proves equality for the transported lift by approximation.

If the region can be enlarged upstairs, choose a positive rational
boundary point \(b\) interior to another lift's region. Take
\(c=1\) and write \(F\) for the multiplication polynomials of
the \(X_i\) from Lemma~\ref{fr:lcone} over
\(A=C[[Y',E_J]]\). At \(E_J=0\) their root sets are those on
the reduced weighted cone of \(B\), by the geometric image
observation of Lemma~\ref{fr:lmiddle} and the saturation argument
of Lemma~\ref{fr:lslice}, now retaining \(e_K\) in \(C\).
Thus restriction and optimality on \(B\) give
\[
 v_1=s(F|_{E_J=0})\le s(F)\le s(F_{A'}),\qquad
 A'=C'[[Y',E_J]] .
\]
Indeed \(A'\) is the completed localization at
\((Q/I,Y',E_J)\) by taking jets. Use Proposition~\ref{fr:wcurve}
in coheight one. At the centre \(I=Q\) and \(C'=\operatorname{Frac} C\),
so use the successive Laurent extensions of
Corollary~\ref{fr:wcentre}.

In fact \(s(F_{A'})=v'_1\). By flatness this is the same system
on the cone upstairs, which by Proposition~\ref{fr:lray} has
an interior presentation. Its completed reduction has ordinary
score \(v'_1\) by Lemma~\ref{fr:lslice}. To use the displayed
projection we check that it is a reduction. Modulo \(E_J\)
the original \(X\) satisfy the stratum initial equations and
are integral over \((Y')\). Use the polynomial splitting of
the interior presentation to lift these equations into its
coefficient subalgebra. The differences from \(X,Y'\) lie
in \((E_J)\), so adjoining \(E_J\) and parameters of \(C'\)
gives the same parameter ideal and an integral dependence
for every \(X_i\). This proves reduction. The generic root sets
are unchanged on reduction, so Theorem~\ref{fr:wtransport}
gives the claimed equality.

All inequalities are equalities. Lemma~\ref{fr:lplane} over
\(A\) gives homogeneous changes in \((E_J)\) after which the
translated polynomials omit \(E_J\). Lift these changes in
\(D\) by triangular substitutions, preserving the filtration
and all tests at \((b,0_K)\). In \(G\) the new ordinary symbols
are integral over the polynomial base in just the new ordinary
parameters, giving polynomial splitting by dominance as in
Proposition~\ref{fr:lpoly}. It follows that a neighbourhood
is admitted with the weights on \(K\) held zero. This contradicts
the boundary property since \(L\) realizes the union.

Minimizing on the slice increases the score weakly, with equality
exactly when \(\varepsilon^*_K=0\). With Lemma~\ref{fr:lmiddle}
this gives the centre criterion, and \eqref{fr:llow} in the
two lifts gives extension.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{fr:ldescent}
Let \(O\) be excellent local, reduced equidimensional, with
\(D=\widehat O\) as above and a nonempty marked family in \(O\).
Contract the centre and levels to \(P_O,I_a\) and compute
values on completions. Then at every prime retaining some
member the inequality and, at equality of the first two entries,
the slice formula of Theorem~\ref{fr:lspecial} hold.
For \(\varepsilon^*\ne0\), the contractions extend to the
original ideals, \(P_O\) contains exactly the positive members
of the family, and equality holds precisely on \(V(P_O)\),
where the contractions localize and weights restrict. This last
criterion and localization hold also at zero vector for complete
\(O\). All data respect reindexing and individual unit factors.
\end{corollary}
\begin{proof}
Along a saturated chain retaining a member the hypotheses persist
by the height calculation, catenarity, excellence and divisibility
of \(p\). The coheight-one comparisons of
Theorem~\ref{fr:lspecial} pass through the formal fibre by
Lemma~\ref{fr:wfibre} and Theorem~\ref{fr:lchange}. The inequality
follows and the slice formulas compose. For a nonzero vector
\(P\) is prime retaining a marked member with primary levels
by \eqref{fr:llow} and the subsequent calculation. Equality
retains every positive entry and the comparison at \(P\)
is Theorem~\ref{fr:lspecial}. These are precisely the inputs
of the marked descent argument in Theorem~\ref{fr:wdescent},
which proves all assertions for this case. For complete \(O\)
and zero vector, Lemma~\ref{fr:lmiddle} gives the centre
criterion with the slice formula. At equality the first lift
in the proof of Theorem~\ref{fr:lspecial} admits zero by
extension of equations, giving the same localization by faithful
flatness. Unit factors preserve the monomial ideals and tests,
and the gauge is symmetric.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{fr:lgeneric}
Let \(q\) be a prime of an excellent ring \(B\) with such a
nonempty family at \(q\). Near \(q\) the value and entire region
are constant at specializations satisfying the same local
hypotheses with this family.
\end{theorem}
\begin{proof}
Shrink so \(p\in(e_i)\) for each \(i\). On \(A=B/\sqrt{(e)}\)
apply Theorem~\ref{fr:wdescent} and Proposition~\ref{fr:wlift}
at \(q\), since the reduced stratum is equidimensional. Spread
its ordinary \(x,Y\) and monic memberships by clearing
denominators, lifting \(Y\) to \(B\). Arrange
\(P_0=\sqrt{(e,Y)}\) prime with \(P_0A=(x,Y)\) and
\(C=B/P_0\) regular. This uses the prime at \(q\), contraction
and openness of regularity. Its height in \(B\) is \(s+\#Y\)
by the completed quotient description. At each specialization
\(z\) under consideration, catenarity gives
\(\dim B_z=s+\#Y+\dim C_{z/P_0}\).

The proof of Theorem~\ref{fr:wgeneric} on \(A\) now applies.
Only \(C\) needs to be a domain in the comparison over \(C[Z]\).
At \(q,z\) the completed stratum is reduced equidimensional,
so the projection on \(Y\) and lifts \(u\) of parameters
of \(C_{z/P_0}\) is torsion-free by dimension on every component.
Thus the scaled module at \((t)\) is free and its characteristic
system reduces to the same initial system as in that proof.
The spread equations give \(v_1(z)\le v_1(q)\), and
Proposition~\ref{fr:wmonic} on \(C[Z]\) gives the reverse
inequality after shrinking. Finally split \(e,Y,u\) after
\(e,Y\) in Proposition~\ref{fr:lrank}. There is only one
minimal prime \(P_0\) and the remaining parameter multiplicity
is one, so \(\mu_z=e((e,Y)B_{P_0},B_{P_0})=\mu_q\).
Corollary~\ref{fr:ldescent} keeps the entire region since
nothing is omitted. This works also for zero exceptional vector.
\end{proof}

\subsection{Local equations and the vertex}

\begin{proposition}\ResultNode{Proposition}\label{fr:llift}
If \(\varepsilon=\varepsilon^*\ne0\), one can take a minimizing
lift in \(O\) with \(x,Y,u\) a cotangent basis modulo \((e)\).
The formulas for the centre and \eqref{fr:llow} hold in \(O\),
and each \(x_i\) satisfies a monic equation with coefficient at
distance \(l\) in
\[
       J_l=(Y^\beta e^\gamma:\beta w+\gamma\varepsilon\ge l).
\]
For arbitrary \(\varepsilon^*\), even zero, lists of the required
lengths and weight ranges satisfying these equations and spanning
modulo \((e)\) give a minimizing lift if \(x_i\in I_1\) and
\(Y_j\in I_{w_j}\).
\end{proposition}
\begin{proof}
In a completed optimum \(Y^0,u^0\) are independent even on the
reduced stratum since they give a reduction. Indeed dependence
modulo the square would allow dropping one in the reduction
equality by Nakayama, contrary to height. Keep enough of \(x^0\)
to complete a basis modulo \((e)\), still an admissible lift.
For nonzero vector use Corollary~\ref{fr:ldescent} to approximate
\(x_i^0,Y_j^0\) by local elements of the corresponding levels
modulo the maximal ideal times that level, and \(u^0\) modulo
the square. For a centred test with bounds on \(Y,e\) at
scale \(r>0\), put
\(\lambda=\min(\{r\}\cup\{\nu(Y_j^0)/w_j\}_j)>0\).
Old bounds hold at \(\lambda\), so every element in the old
level \(a\) has value at least \(a\lambda\). If \(\lambda<r\),
at an attaining index both \(Y_j\) and \(Y_j-Y_j^0\)
have greater value than \(w_j\lambda\), impossible. Thus
\(\nu(x_i)\ge r\). The monic equations of
Lemma~\ref{fr:lsegment} contract as in Theorem~\ref{fr:lchange}.
On reducing them on \(S\) we obtain the prescribed ordinary
lift. The ideal formulas follow by faithful flatness.

For the converse let \(w'\) denote the proposed weights.
The equations give \(v_1\le\psi_g(w')\) on \(S\).
By cotangent dimensions and inclusion of the extended contracted
levels in the completed levels,
\[
 n-s-\#\{w_j\ge a\}
 \le\dim_k\mathfrak m_O/(\mathfrak m_O^2+(e)+I_a)
 \le n-s-\#\{w'_j\ge a\}.
\]
The right inequality uses spanning and the prescribed memberships.
Thus sorted \(w'\) is coordinatewise at most sorted \(w\),
giving equality of scores.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:lvertex}
Let \(O\) be a domain with \(n+1<N\). Take a lift in \(O\)
admitting \(\varepsilon=\varepsilon^*\), with
\(\varepsilon\ne0\) or \(p=0\) in \(O\). Form the algebra
\[
 R=O[T,X,Y',E]\subset O[T^{\pm1}],\,
 X_i=x_iT^{-M},\, Y'_j=Y_jT^{-Mw_j},\,
 E_j=e_jT^{-M\varepsilon_j}
\]
for any common denominator \(M\).
The vertex \((T,X,Y',E,u)\) is maximal with residue field \(k\).
Its completed local ring \(B\), with family \(T,E\), has dimension
\(n+1\), the same logarithmic value, weights \((0,\varepsilon)\)
and centre \((X,Y',E_+)\). A lift is \(X,Y',u,w\).
\end{proposition}
\begin{proof}
Tensoring with \(D\) gives the same construction by flatness
and does not change any vertex jets since the ideal contains
\(\mathfrak m_O\). The special fibre over \(T=0\) there is
\(H\) of Lemma~\ref{fr:lcone}. The vertex is its homogeneous
closed point, the only point over the origin of
\(C[Y',E_+]\) by the monic homogeneous equations.
This proves the residue assertion and the dimension follows by
\cite[Tag \stacks{02IJ}]{Stacks}. Excellence gives a reduced
equidimensional completion, \(T\) stays regular and
\(p=e_j c_j=T^{M\varepsilon_j}E_j c_j\) gives the required
divisibilities.

Now \(B/(T)=\widehat H\) has rank \(\mu\) by finite base
completion. Its reduced quotient by all \(E\) is the completed
reduced stratum cone by Lemma~\ref{fr:lslice}, whose saturation
argument applies also to \(E_+,e_0\) since they cut in codimension
\(s\) on \(C[Y',E_+]\). The stratum therefore has dimension
\(n-s\), optimum \(w\) on \(Y'\), and score \(v_1\) by the
same initial-system calculation. In particular these parameters
with \(u\) give a reduction, so using \(T\) to compute rank
gives exactly \(\mu\). Substitute the scaled generators in
the old monic equations and divide by \(T^{Mm}\) in degree
\(m\). Each remaining exponent on \(T\) at distance \(l\)
is \(M(\beta w+\gamma\varepsilon-l)\ge0\), proving admissibility
of \((0,\varepsilon)\).

Take any rational competitor \((b,\eta)\). Use
Theorem~\ref{fr:lall} to take a vertex lift \(\xi,Z,v\)
admitting both vectors. Its ordinary weights are \(w\) up to
order. By Proposition~\ref{fr:lray} its filtration at the
first vector agrees with the original. Modulo \(T\) the latter
is the degree filtration on \(\widehat H\), by expansion in
homogeneous parts. Take the parts \(\bar\xi_i,\bar Z_j\)
of exact degrees \(1,w_j\) in \(H\). These generate \(H\)
over \(C\) with \(E_+\), since expressions for the original
generators at their assigned levels give exactly such expressions
in that degree. The vertex lift admits the whole segment by
Proposition~\ref{fr:lpoly}. Apply Lemma~\ref{fr:lsegment},
set \(T=0\) and take degree \(m_i\) of the monic equation of
degree \(m_i\) for \(\xi_i\). Its new coefficients are sums
over \(C\) of \(\bar Z^\beta E^\gamma\) with
\[
                 \beta w+\gamma\varepsilon=l,\qquad
                 \beta w+\gamma\eta\ge l .
\]

Lift these parts to \(\tilde x,\tilde Y\) in \(D\) at their
assigned levels, keeping \(u,e\). The integral monomial filtrations
\(F,F'\) in \(D\) agree. Indeed \(F'_i\subseteq F_i\) and
\(F_i\subseteq F'_i+F_{i+1}\) by generation of \(H\), so iterate
and use closedness since \(F_i\) tend to zero. This gives maximal
ideal generation as well. Lift the homogeneous equations with
the displayed monomials. Their errors lie in \(F'_{Mm_i+1}\).
In a centred test for \(\tilde Y,e\) at \(\varepsilon\) and
scale \(r>0\), if the least value \(\lambda\) of the
\(\tilde x_i\) is below \(r\), it is positive. The corresponding
error has value at least \((m_i+1/M)\lambda\), whereas the
leading term is uniquely lowest of value \(m_i\lambda\).
Thus these are valid weights and the lists are a lift by
restricting exact monic equations to the stratum.

For \(\theta=(1-t)\varepsilon+t\eta\), take \(t>0\) so small
that \((m_i+1/M)(1-t)>m_i\) for all \(i\). A test for
\(\theta\) at scale \(r\) satisfies the old bounds at
\((1-t)r\), including the \(\tilde x_i\). Hence each error
has value greater than \(m_i r\). The two coefficient bounds
interpolate and the leading term again gives admission. Thus
\[
 \psi_g(\varepsilon)\le\psi_g(\theta)
     \le(1-t)\psi_g(\varepsilon)+t\psi_g(\eta).
\]
This bounds \(\psi_g(0,\varepsilon)\) by \(\psi_g(b,\eta)\).
Use upward approximation for real competitors and uniqueness
for the vertex formula.
\end{proof}

\clearpage
\section{An invariant ideal in varying characteristic}

\begin{theorem}\ResultNode{Theorem}\label{fr:wmainmixed}
Theorem~\ref{fr:wmain} holds with the field assumption replaced
by the condition that each residue characteristic is zero or
at least \(P(d)\). The same regular modification is given by
two successive ordinary blowups, each equivariant under all
automorphisms of \((X,I)\).
\end{theorem}

This strengthens the last assertion of \cite[Theorem B]{LC}.
Two choices need care for equivariance. We keep separate the
direction ideals on the rational fibre, and use an invariant
contraction when composing the blowups.

\subsection{The first blowup}

Put \(K=\mathcal I_{X\setminus U}\) with reduced structure
and \(L=IK\). On \(X_{\mathbf Q}\) use Theorem~\ref{fr:wmain}
with \(L_{\mathbf Q}\). Its preserved open is \(U_{\mathbf Q}\)
since the local rings are unchanged by this localization. Contract
its invariant ray ideal to \(J_0\) on \(X\), taking the unit ideal
for empty rational fibre. Form
\[
 A_0=J_0 L,\qquad f:X_1=\gBl_{A_0}X\to X,\qquad U_0=f^{-1}U .
\]
Contraction commutes with localization on affines and with
automorphisms. Thus \(V(A_0)=X\setminus U\).
By Lemma~\ref{gl:calculus} the transform of \(L\) is Cartier.
Flat base change and the universal property identify the rational
fibre of \(f\) with the chosen ray blowup, since there
\(L_{\mathbf Q}\) is already principalized. Each standard
chart \(R[A_0/a]\subset R_a\) is reduced. Since \(a\) is
regular there, its components have the function fields of
components of \(R\), so the dimension remains at most \(d\)
by \cite[Tag \stacks{02IJ}]{Stacks}. Excellence persists.

Contract the rational direction ideals of
Proposition~\ref{fr:wray} to \(H_j\) on \(X_1\).
Each is invariant separately since the formula
\((\tau_j C)_0\) travels with the same index. Let \(U_1\)
consist of the regular points at which the proper \(H_j\)
are generated by distinct members of one parameter system
and their supports together equal the complement of \(U_0\)
on the local spectrum. This invariant open contains \(U_0\)
and the rational fibre. For openness spread generators, discarding
unit ideals. For each subset use openness of regularity on its
intersection, removing components missing the point. The remaining
minimal primes have the expected height by the parameter property
there, so the regular quotients give cotangent independence by
the dimension formula. Equality of supports spreads by clearing
denominators in both power inclusions. At a point outside
\(U_1\), each generization still outside has the same positive
residue characteristic \(p\), by contraction to \(\mathbf Z\).
Thus \(p\) belongs locally to the radical ideal of this complement.

\subsection{Marked stages}

Use the stages of \S\ref{fr:wglobal} on \(X_1\), with prescribed
open \(U_0\), retaining the component and degree conditions,
odd divisibility and the condition that when all boundary variables
are units the image belongs to \(U_0\). The ratio condition
for \(L\mathcal O_{X_1}\) is automatic, since a generator over
the local base can be chosen with numerator in the ideal and
ratios expressed in degree zero. Mark certain directions vertical.
At points with vanishing vertical elements require precisely the
local hypotheses of \S\ref{fr:wlog} for these elements, using
the completion. Call these points active. Elsewhere require
regularity and independence of all vanishing boundary classes.

Start with \(K_i\) in order the radical ideal of \(X_1\setminus U_1\),
the \(H_j\), and the sum separating components as in
\S\ref{fr:wglobal}. Mark only the first index, numbered zero.
Take
\[
 A=R[\tau_i,K_i\tau_i^{-2}],\quad
 J_l=\prod_i K_i^{\max(0,\lceil-l_i/2\rceil)},\qquad
 \lambda=(-2,\ldots,-2).
\]
The distinguished degree survives precisely if a \(k_i\tau_i^{-2}\)
survives for each \(i\). Their powers \(M-\delta_i\) give
\(M\lambda+2\delta\) for large \(M\). Otherwise a coordinate
functional separates. In the last ideal one may take \(k_i\)
from one annihilator. This gives the component condition and
the usual dimension and residue assertions. Over \(U_0\)
the \(K_i\) are units, and odd divisibility follows from the
displayed exponents. At a stage point \(q\), \(\tau_i\) vanishes
exactly when \(K_i\subseteq\mathfrak p=q\cap R\), by the
survivors. Thus if none vanish the image belongs to \(U_0\).
If \(\tau_0\) vanishes then \(p\in(\tau_0^2)\) locally
and the quotient by \(\tau_0\) drops dimension by one in
the local domain.

Otherwise the base local ring is regular and the proper \(K_i\)
are generated by independent parameters \(z_i\).
Over \(R_{\mathfrak p}\) adjoin Laurent variables for the unit
indices, and for each proper index \(\tau_i,h_i\) with
\(\tau_i^2h_i=z_i\). This is the presentation, since reduced
monomials have distinct Laurent degrees and nonzero coefficients.
The \(h_i\) survive. In the polynomial numerator the prime
above \(q\) is generated by \(\mathfrak p\) and the vanishing
\(\tau_i\), since the surviving variables have independent
degrees. The resulting regular parameters include these
\(\tau_i\) and the \(z_i\), and the equations have linear parts
\(-z_i\). This gives the required regularity and independence.

\subsection{Progress}

\begin{proposition}\ResultNode{Proposition}\label{fr:lprogress}
There are finitely many values at the active points. If some
\(\mu>1\), select one occurring full weight vector at the least
value. A successor with new coordinate \(T\) marked vertical
strictly improves the value over \(T=0\). Off \(T=0\) its points
correspond in order to all old unselected points, with activity
and active values unchanged. The vectors at the old least value
are exactly the unselected ones extended by zero.
\end{proposition}
\begin{proof}
First \(\mu>1\) forces \(\varepsilon^*\ne0\) at any active point.
Otherwise Corollary~\ref{fr:lsupport} supplies a prime \(y\)
of the stage algebra with singular localization and no vanishing
vertical member. Its homogeneous core \(h\) is prime by taking
highest components in an ordered lattice, and has the same
survivors, so is an inactive stage point. Regularity there
implies regularity at \(y\). Indeed invert homogeneous elements
outside \(h\). Modulo \(h\) one obtains a Laurent polynomial ring
over the degree zero field by lifting a basis of its degrees
to units. The graded conormal module is free there by taking
vector space bases at one degree in each coset and translating
by units. Its rank is \(\dim A_h\) by regularity at \(h\).
Thus \(hA_y\) has that many generators by Nakayama. The regular
quotient gives a bound on embedding dimension of
\(\dim A_h+\dim(A/h)_{y/h}\le\dim A_y\), a contradiction.

Use the selection proof of Lemma~\ref{fr:wselect} on the
homogeneous closed set defined by the product of marked variables.
In its Noetherian induction remove the zero sets of the marked
variables surviving at the generic point of each component
before using Theorem~\ref{fr:lgeneric}. This gives finitely many
values. Here generic constancy in \cite[\S7.6, p.~40]{LC}
is componentwise. For instance with \(R=k[t]\), open
\(D(t(t-1))\), and \(A=R[\tau,h]\) for
\(h=t(t-1)^2\tau^{-2}\), \(\lambda=-2\), mark \(\tau\).
Over an infinite allowed field the degree conditions and parity
hold as in the initial chart, and the inactive local rings are
regular. The active points \((\tau,t)\) and \((\tau,t-1)\)
have residue field \(k(h)\) and lengths modulo \(\tau\) one
and two. Both belong to every dense open of the active locus.

Assign vertical units weight zero, other vertical members their
minimizing weights, and unmarked variables their highest level
through one, or zero. At the least value there are finitely many
vectors by the grid following Theorem~\ref{fr:lall}. Take one
such vector \(\delta\). All the remaining inputs to
Lemma~\ref{fr:wselect} hold. Namely Theorem~\ref{fr:lchange}
and Corollary~\ref{fr:ldescent} give extension under the Laurent
twist with purely transcendental fibre, including the unit
multipliers on the marked family. Thus contractions are homogeneous.
At comparable equal points the primary contractions agree and
omitted directions have weight zero. The contracted centre is
active since a positive vertical weight occurs. Minimal primes
of the closure of selection are active by the marked product,
and a specialization of equal value exists by the same
componentwise open argument. Hence the finite primary
intersections \(G(a)\) of that lemma localize to the intrinsic
levels on selected points, which form disjoint closed pieces
among stage points, and to the unit ideal elsewhere.

Take \(M\) twice the common denominator and use the filtration
generated by \(G(a)\) at \(Ma\) on the grid and the marked
\(\tau_i\) at \(M\delta_i\), including levels greater than \(M\).
Its generators have bounded even integral levels. At selected
points it is exactly the monomial filtration in \(x,Y,e\) of
weights \(M,Mw,M\varepsilon^*\), by Proposition~\ref{fr:llift}
and the separate generators at full marked levels. The local
lists with \(e\) form a cotangent basis by odd divisibility.
Thus Lemma~\ref{fr:wparity} gives the homogeneous generators
and parity, including its multiplicity bound for fractional
unmarked weights. Apply Lemma~\ref{fr:wlink} with \(\nu=1\)
and twists \(M\delta_i\), keeping old markings and marking \(T\).

For \(T\) invertible, the homogeneous prime is extended after
Laurent localization. Negative survival is equivalent to the
first positive filtration ideal escaping the old prime. This
is precisely nonselection and contraction from the Laurent
ring gives the inverse order correspondence. The point ring is
the polynomial localization at the extended maximal ideal, with
boundary entries multiplied by units. This preserves all required
data as above, including membership by faithful flatness.
For \(T\) vanishing the contraction is selected because the
first positive ideal vanishes there. After localizing at the
old point we have exactly the vertex algebra of
Proposition~\ref{fr:lvertex}. The new prime is homogeneous for
the exponent of \(T\), lies under the vertex and misses its
centre by negative survival, as in the ordinary comparison.
It retains \(T\), the vertex dimension is at most \(d+1<N\),
and the vertex optimum is nonzero. Corollary~\ref{fr:ldescent}
therefore gives strict improvement and the local hypotheses for
the retained family. The prime is strictly below the vertex,
so has height at most \(d\).
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{fr:wmainmixed}]\SeparateProof{fr:wmainmixed}
Until the active locus disappears or all its multiplicities
are one, the least values increase weakly. The multiplicities
stabilize first and then the scores by the chain condition after
Theorem~\ref{fr:lall}. Proposition~\ref{fr:lprogress} would then
strictly decrease a finite number of vectors at every step.
Thus we reach regularity by Proposition~\ref{fr:lrank}, with
cotangent independence by parity. We now have a second-phase
stage for \(L\mathcal O_{X_1}\), whose support is \(X_1\setminus U_0\).
Apply Propositions~\ref{fr:wcharacter} and \ref{fr:wray}.

The resulting ray ideal \(D_1\) on \(X_1\) is invariant under
the whole original group. Indeed the initial ideals and marked
indices are individually preserved. Every isomorphism in the
action transports the lifts bijectively, so preserves the
values, chosen vector locus and intrinsic level intersections.
For the later character steps only the degrees matter.
Fixing all numerical choices globally, the coefficient formula
of Lemma~\ref{fr:wlink} therefore commutes with the action.
This gives the two invariant blowups and principalizes \(I\)
by Lemma~\ref{gl:calculus}.

To keep invariance in composition use \cite[Lemma 2.1(d)]{Q}.
With \(\mathcal L=A_0\mathcal O_{X_1}\), take
\[
 C_n=\ker(\mathcal O_X\longrightarrow
            f_*(\mathcal O_{X_1}/\mathcal L^nD_1)),\qquad
 J=A_0C_n .
\]
These are coherent, invariant and unit over \(U\).
Indeed the kernel is computed on a finite chart cover and
commutes with localization. For large \(n\),
\(C_n\mathcal O_{X_1}=\mathcal L^nD_1\). To see this,
on a chart of \(a_i\in A_0\) write a generator of \(D_1\)
as \(h/a_i^r,\ h\in A_0^r\). On chart \(j\) the class of
\(h/a_j^r\) modulo \(D_1\) dies after inverting \(a_i/a_j\).
Thus \(a_i^{n-r}h\) lies in \(C_n\) for large \(n\) and gives
\(a_i^n(h/a_i^r)\) on chart \(i\). Take a common bound on a
finite cover. The opposite inclusion is immediate. The product
test of Lemma~\ref{gl:calculus} now identifies making \(J\)
Cartier with the two successive universal factorizations, since
on \(X_1\) it is \(\mathcal L^{n+1}D_1\).
This proves the assertion with unique lifts of the automorphisms.
\end{proof}
\sectionbreakifneeded
\section{A resolving ideal for changes of frame}\label{fr:block}

A change of the basis of a space of jets and a translation of the
chosen lifts act together. To use the field theorem one must allow
opposite elementary matrices in the same word. Choosing their
order arbitrarily and applying saturation in one pass would be
unsafe. For example, translation of \(x\) and the shear
\(y\mapsto y+xV\) applied to \(y\) give \(y+xV\) in one order,
\(y+xV+UV\) in the other. The first coefficient ideal \((x,y)\)
is moved by the translation.

\subsection{Absorption on both sides}

Take the frames of \S\ref{fr:R} with the relaxation of
Corollary~\ref{fr:Vframe}, over a perfect field \(k\) of characteristic
\(p>0\), the letters fixing \(k\). Write a word at a point as
\[
                  U q_1\cdots q_l,\qquad U=h p_1\cdots p_b ,
\]
where \(h\) is the torus. Keep normalization of every later
letter by \(h\), and of each \(q_i\) by every preceding letter.
In place of the remaining pairwise conditions impose the following
on every choice of representatives at a point. For each letter \(p\)
of \(U\), both \(pU\) and \(Up\) are obtained by substitution
into \(U\) over \(k\) with zero constant terms. No inverse of the
substitution is required. Call this a block frame.

\begin{theorem}[Relative resolution with a block]\ResultNode{Relative resolution with a block}\label{fr:block-local}
Relative resolution \(\mathrm{(R)}\) holds on block frames. One may
bound the effective dimension by \(n\) throughout, using local
monomialization and the simultaneous chart assertion for the
corresponding invariant fields. In particular there is an integrally
closed admissible ideal strictly preserved by all the letters, whose
normalized blowup has strict normal crossings and leaves the original
strict crossings locus unchanged.
\end{theorem}
\begin{proof}
For any ring \(R\) in the field preserved by the letters and
containing the local coefficients of the substitutions, let \(E_p\)
be the left \(R\)-span of the coefficients of \(p\), as additive
operators on the field. By the product rule
\[
 D_\alpha m_f=\sum_{\beta+\gamma=\alpha}m_{D_\beta f}D_\gamma
\]
one has \(E_{pq}=E_pE_q\) for additive products. A substitution
gives an inclusion of spans because each new coefficient is a
finite sum. Thus \(E_U\) is a ring, by absorption of one letter
at a time. In adjoining a tail letter \(q\) to the ring \(B\)
already obtained one has \(E_q B\subset B E_q\) by normalization
and \(E_q^2=E_q\) by the group law. This proves that the ordered
span is precisely the ring generated by the individual spans.
Invertible overlap substitutions do not change these spans.
On any subset of the field we therefore get its least preserved
\(R\)-submodule. In the original stalk, applied to ring elements,
we get the coherent strictly stable ideal of
Proposition~\ref{gl:stabletest}. Its norm is the maximum on the
coefficients by finite generation. In particular
Lemma~\ref{fr:gauss} applies.

Here are the remaining checks on the use of the order of the
letters in Theorem~\ref{fr:induct}.
\begin{enumerate}
\item On a stable modification the representatives at an upstairs
point all come from the same dominated point. For an invariant
closure reduce in its generic local ring. The letters preserve
its maximal ideal and each iterated coefficient reduces to the
iterated coefficient of the reductions. The substitutions commute
with this reduction. Keep the entire original torus, acting on the
surviving weights with their original exponents, even if their
lattice is unsaturated. Homogeneous fractions generate the new
field. Thus the identities survive on the normalized closure.
The unit tests, rationality and strict extension in
Lemma~\ref{fr:stability} concern one letter at a time.
\item On a cube keep the substitutions on the old variables.
In absorbing a nontoric letter the extra torus coordinate \(Z\)
stays \(Z\), in absorbing another torus it becomes \(Z+W+ZW\).
The new translations of Proposition~\ref{eq:enlarged} and
Lemma~\ref{fr:round} are appended last. Each conjugation there
uses one old letter. In particular for a log translation scaled
by \(t\), a conjugation \(g(X,Y)\) becomes
\(g(X,tY)/(tu(X))\) if the letter takes \(t\) to \(tu(X)\).
The numerator is divisible by \(t\), the remaining denominator
is a unit. Changing coordinates conjugates this substitution
by the two coordinate changes, acting on the coefficients of the
one on the transformed side.
\item The dimension witnesses of Lemma~\ref{fr:count} use the
simultaneous reductions just verified. A cube adds the separate
torus ratios, and the round construction applies the old word
to the new translation coefficients, exactly the concatenated
order. Thus the extra independent residue on the critical open,
and both decreases of \ref{fr:por}, \ref{fr:p5}, \ref{fr:p6},
are unchanged. Gluing uses the stable operations and slicing
uses the weight spaces of a variable fixed by every nontoric
letter. This verifies \ref{fr:cube}, \ref{fr:glue} and
\ref{eq:slice}, including the return of Theorem~\ref{eq:return}.
\item At an admissible word valuation the hypotheses on the
individual actions in Lemma~\ref{gl:carry} follow from the
coefficient bound, with the relaxation of
Corollary~\ref{fr:Vframe}. The simultaneous chart of
Corollary~\ref{fr:both} is for a finite list with no pairwise
conjugation hypothesis. Thus Corollary~\ref{fr:frozen} and
Theorem~\ref{gl:directions-return} apply, including all copies
at once. Realization and transfer use the strictly stable hull
and the single word automorphism.
\end{enumerate}
Now the induction and patching in Theorem~\ref{fr:induct} give
\(\mathrm{(R)}\). Its hypotheses on charts hold by the proof
of Theorem~\ref{gl:fieldreturn}. The closure constructions above
also allow Proposition~\ref{fr:strict}. Replacing its ideal by
its integral closure leaves the normalization of the Rees algebra
unchanged and gives strict preservation.
\end{proof}

In particular the theorem applies with a principal boundary
\(T\) and two lists of radius-zero presentations \(p,q\)
fixing \(T\), algebraic as in \cite[Definition 4.5]{V} on the
same finite affine cover. It suffices to check the indicated
normalizations and absorptions over \(k\), since the representatives
are then the same on every chart. There are no unit-radius
conditions for these lists.

\subsection{The radius assertion before adjoining the extra translation}

The induction only required the radius assertion on admissible
frames. The following stronger form is useful for distinguishing
visibility at a translated point from visibility at the given one.

\begin{proposition}[Arbitrary support]\ResultNode{Arbitrary support}\label{fr:block-cube}
On any block frame a stable ideal can be controlled near each
point of a whole level class by a single model. The conclusion
of Proposition~\ref{gl:fill}(1) holds on its cubes for every base
class, including those with nongeneric word support.
\end{proposition}
\begin{proof}
For the first assertion take the empty comparison region in
Theorem~\ref{fr:block-local}. For the second, work at the word
representative by Lemma~\ref{fr:transfer}. Denote it by \(\eta\).
If it is a valuation invariant under a positive ball, the proof
of Theorem~\ref{gl:directions-return} applies directly. We give the
additional argument for all other \(\eta\).

Make the copies of Lemma~\ref{gl:cells}. Here the moving radius
\(m\) can be taken arbitrarily small. Indeed no Gauss extension
in the old variables admits a positive ball fixing it. For a
nongeneric support this follows by localizing at the support,
off the boundary. Its nonzero maximal ideal in a regular local
ring would be preserved by every Taylor coefficient. A regular
parameter has a first derivative which is a unit there. For a
generic support, a positive ball in any coordinate basis gives
one in every other basis by shrinking, as follows from expanding
the finitely many new coordinates and using the inverse change.
In detail, Taylor series of rational functions in an \'etale
coordinate system converge at sufficiently small positive radii,
by the implicit equations with invertible linear minor over the
valued field. One can also solve recursively, scaling the unknowns
and then the variables until the linear inverse times the nonlinear
coefficients has norm at most one. Applying this to the old base
basis with the new variables appended contradicts the hypothesis
by restriction.

For clarity, every chart used in the finite-centre argument can
be tested even with a kernel. Use the homogeneous affine charts
of the successive normalized blowups and their invariant opens.
A generating denominator of a blowup chart through the centre
is nonzero at the support since it divides a boundary power
there. On that chart every regular generator can be evaluated
as a fraction with denominator nonzero at the support, since the
modifications are isomorphisms off the boundary. For a homogeneous
fraction of cube weight \(e\), division by the coordinate monomial
of weight \(e\) gives a base function regular at the support:
on the Laurent product the support is the generic point over
the base support, and the local map there is faithfully flat.
Consequently its seminorm is a fixed coefficient times the
variable monomial. This proves the same finite-centre assertion
as in Lemma~\ref{gl:cells}. Choose a homogeneous system for each
of these finitely many centres. Take a finite net with any fixed
\(D>1\) as there. For each representative and each positive \(m\)
some axis fails already at \(m\), on an element of the chart
ring. If the whole ring were bounded on every axis, iteration
would give the full coefficient bound there and then on its
localization at the support.

On the copied cube take the normalized blowup of the product
in Theorem~\ref{gl:directions-return}, with all the copied
refinements and all the coefficient ideals. Denote by \(R\) its
local ring at the joint Gauss point \(\eta_1\). Use \(h\) for the
original boundary equation locally. Each copied axis \(\alpha\)
satisfies, with a common \(C>0\),
\[
             [Z^d]\alpha(R)\subset h^{-Cd} R .
\]
Indeed \(R\) is formed over its own copied chart with remaining
variables adjoined by further normalized blowup fractions and
localization. On the first chart the coefficients are integral
and \(h\) goes to a unit multiple. Each of the finitely many
additional generators becomes regular in that chart after
inverting its generating denominators, which divide powers of
\(h\) in \(R\). For a fraction \(f/g\) the coefficient of degree
\(d>0\) has denominator dividing \(g^{d+1}\), so enlarging \(C\)
suffices, also on a normalization since it is unchanged after
inverting the same generators. Inversion of local units preserves
the estimate by recursion.

Now take \(g>1\) and \(m\) so small that the cap
\(a=gmD^2\) is less than both \(1\) and \(|h|^{C+2}\).
Choose one failing coefficient of one axis per representative.
Apply Proposition~\ref{eq:enlarged} to the copied model, adding
\(\lambda\) at a very small positive norm and choosing a sufficiently
long cube. Write \(\eta_2\) for the resulting Gauss extension
of \(\eta_1\) before applying the new letter \(\mathcal N\),
and \(\xi\) for its word point after adding that letter.
The old word still fixes \(\eta_2\), hence \(\xi\) is the
\(\mathcal N\)-Gauss point. It is a valuation invariant under
a positive ball. Each chosen strict failure persists there.
Indeed on \(R\) all positive coefficients of \(\mathcal N\)
are in \(\lambda O\) at the enlarged centre \(O\), by
\S\ref{eq:translation}, using the original chart through \(R\).
Thus each of the finitely many norms on \(R[1/h]\) tends to
its old value as \(|\lambda|\) decreases. One works on a fixed
minor chart generating the Jacobian ideal at the Gauss lift,
or takes the maximum of the bounds on the finite cover. The
pullback of each copied coordinate system is still centred
there, since its ring is in \(R\). Its parameters in the
maximal ideal still have norm less than one. Adjoin \(\lambda\)
to that coordinate system as a boundary variable.

Apply the simultaneous chart construction of
Theorem~\ref{gl:directions-return} at \(\xi\), with these axes,
and adapt also \(v/h^{C+1}\) for every new scaling variable \(v\).
The invariant field has unchanged transcendence degree. The
chart is realized on a stable model for the enlarged frame.
At the lift of \(\eta_2\) with the same scaling radii let \(B\)
be the local ring on that model. At the lift of \(\xi\) it is
\(B_{\mathfrak p}\), with
\(\mathfrak p=\ker(\overline{\mathcal N}:B\to\kappa(B)[[U]])\),
where the bar means reduction of the coefficients. Indeed the
absolute Gauss lifts in the new variables commute with the word
operation by Lemma~\ref{fr:transfer}. In particular \(B\) is
log regular. Every boundary prime of \(B\) lies in
\(\mathfrak p\), whence by normality
\[
                    B=B[1/h]\cap B_{\mathfrak p}.
\]
Thus \(v/h^{C+1}\in B\), and even in its maximal ideal by value.
The copied motion \(\Phi=\alpha_{vZ}\) preserves \(B_{\mathfrak p}\).
Its coefficients on \(B\) lie in \(B[1/h]\) by the preceding
denominator calculation, since all further modifications are
isomorphisms off \(h\) and it fixes the extra variables.
Hence it preserves \(B\), including boundary factors up to units.

We check the unit witness. Write \(t\) for the basis translated
by \(\mathcal N\), so \(t\in R^d\) and
\(\Phi(t)=t+vG\) with \(G\in h^{-C}R[[Z]]^d\) after allowing
polynomials in \(v/h^C\). Then
\[
 \mathcal N_U\Phi_Z=(\Phi_Z\mathcal N)_{U'},\qquad
 U'=U+(v/\lambda)(\mathcal N_U G-G)
                     \equiv U\pmod{\mathfrak m_B}.
\]
Indeed \(h\) goes to a unit multiple, its relative increment
lies in \((\lambda/h)\), and the increment on \(R\) lies in
\((\lambda)\). Termwise the difference for the degree \(d\)
coefficient of \(G\) is in
\((\lambda/h^{C+1})(v/h^C)^{d-1}B[[U]]\).
The identity follows on \(t,\lambda\) and all extra variables,
hence on the field. If the motion were invisible on \(B\),
reducing the identity would give
\(\overline{\mathcal N}([Z^d]\Phi(f))=0\) for all \(f\in B\)
and \(d>0\). For a boundary section \(f\), divide first by
\(\mathcal N(f)\), using its unit quotient by \(f\). The same
conclusion holds for \(\Phi(f)/f\). Inverting denominators
outside \(\mathfrak p\) now gives invisibility on
\(B_{\mathfrak p}\), since boundary sections there lift modulo
units by Lemma~\ref{fr:transfer}. This proves visibility on
\(B\) whenever it was required on \(B_{\mathfrak p}\).

Forget the last letter, extend from the enlarged open and
compose the modifications by Lemma~\ref{fr:stability}. The
frozen centre is exactly \(B\), the additional variable
\(\lambda\) being among the frozen ones. Its principal ideals
include all the required factors by the original product. The
inequalities for the marked list are those of
Theorem~\ref{gl:directions-return}. Proposition~\ref{gl:product}
and Lemma~\ref{fr:transfer} finish the proof. In the product
calculation with a kernel, use the homogeneous fractions regular
at the support as above. The weight identities are field
identities and the local radius test of Lemma~\ref{gl:ball}
already allows such support.
\end{proof}

\subsection{The vector extension}

Write
\[
 H=\mathrm{GL}_r\times\mathbb G_m^2,\;
 \Delta(g,u,v)=uv\det g,\;
 G=H\ltimes k^L,\;
 (a,z)(b,w)=(ab,z+\rho(a)w).
\]
Here \(\rho=M/\Delta^d\) with \(M\) polynomial,
\(M(1)=1,\ M(ab)=M(a)M(b)\). Either dimension may vanish.
Use coordinates \(Y\) on the open affine group and identity \(e\).
For the rational action on a function field use the convention
\(\alpha_g(\alpha_h f)=\alpha_{hg}f\), acting on coefficients,
with \(\alpha_e f=f\) defined for all \(f\).

\begin{theorem}[An invariant ordinary ideal]\ResultNode{An invariant ordinary ideal}\label{fr:block-equivariant}
Let the normal pair of \S\ref{fr:R} have principal boundary
\((T)\), \(\alpha(T)=uT\), and the grading of the diagonal torus
in \(H\), allowing a kernel. On a finite invariant affine cover
\(A_i\) put \(P_i=A_i[Y,1/\Delta]\). Suppose the action is given
by finitely many charts
\[
        \alpha(A_j)\subset P_i[1/s],\qquad s\in P_i ,
\]
with the \(s\)'s for each \(i\) generating the unit ideal and
a diagonal chart for each \(i\) with \(s(e)=1\). There is an
integrally closed admissible \(J\) with strict crossings normalized
blowup and
\[
             \alpha(J_j)P_i[1/s]=J_iP_i[1/s]
\]
on every indicated chart, \(J_i=\Gamma(\operatorname{Spec}A_i,J)\).
\end{theorem}
\begin{proof}
Use the diagonal torus and then, in increasing order of \(m\),
the groups of rows \(1+\sum_{j<m}X_j E_{mj}\), followed by the
analogous groups of columns \(1+\sum_{j<m}X_j E_{jm}\). End the
initial block here and take the translation group for the tail.
The rows and columns separately have additive laws because their
matrix units have pairwise zero products within each letter.
Restriction of the rational identity is legitimate formally at
the identity by cross multiplication. The diagonal conjugations
scale matrix entries by the character ratios, and conjugation
on translations is by \(\rho\). Thus all the required normalizations
are over \(k\). Reverse multiplication of the initial factors
has permutation differential at the identity. Recursive inversion
by degree over \(k\) expresses multiplication by one more factor
on either side as substitution into this block. The same
invertibility after adding translations shows that each coefficient
of the full expansion is a finite \(k\)-linear combination of
iterated letter coefficients.

On a diagonal chart write \(A=A_i\). Clearing denominators
and restricting the diagonal equation gives for each nontorus
letter \(q_X\) a polynomial \(D\) with \(D(0)=1\) and
\(q_X(A)\subset A[X,1/D]\). This suffices at radius zero in
\S\ref{fr:R}. It gives even the two \'etale arrows of
\cite[Definition 4.5]{V}. Indeed on \(A[[X]]\) let \(\theta\)
act by \(q_X\) on coefficients and fix \(X\), with inverse
given by \(q_{-X}\). For \(P=A[X]\) and \(E=D(-X)\),
\[
  P[1/D,1/\theta(E)]
         =\theta(P)[1/\theta(E),1/D].
\]
Each side is a principal localization of the corresponding
polynomial ring, by the bounds on \(\theta,\theta^{-1}\).
In particular the residue condition holds on both sides.
All these letters fix \(T\). Apply Theorem~\ref{fr:block-local}.
Its ideal is preserved at every stalk by the full expansion,
since that stalk ideal is a \(k\)-vector space.

The chart maps glue by separatedness since they agree generically.
If a zero denominator is interpreted by adjoining zero, treat that
chart as having denominator one. We obtain a morphism
\(a:G\times X\to X\). The unit law holds by the diagonal charts
and both maps to \(G\times X\) used to test the group law are
dominant by setting the inside group variable equal to \(e\).
Hence the rational identity gives the law everywhere. Let \(b\)
be projection to \(X\). On \(G\times\operatorname{Spec} A_i\)
a section of \(a^*J\) as an extended ideal belongs to \(P_i\).
At \((e,x)\) its expansion has coefficients in \(J_x\) by the
stalk assertion and the product rule, for every \(x\) of this
chart. Hence all coefficients belong to \(J_i\). Multiplying
by a power of \(\Delta\) gives a polynomial in \(Y-e\), hence
one in \(Y\) with coefficients in \(J_i\). This proves
\(a^*J\subset b^*J\) even for nonreduced centres. The involution
\((g,x)\mapsto(g^{-1},a(g,x))\) gives equality.
\end{proof}

For instance on the column \((x,y)\) over \(\mathbb F_3\) with
\(T=t\) scaled by the first scalar and the second acting trivially,
the stable ideal \((x^2,y^2,t^2)\) already gives a normalized
blowup with strict crossings. Its integral closure is
\((x,y,t)^2\) by squaring mixed products and testing total order.
Thus the model is the blowup of the origin. The shear coefficient
\(2xy\) shows why one must take the closure before asserting the
equality of extended ideals.
\sectionbreakifneeded
\section{Determining centres from arcs}\label{fr:arcsec}

For compatibility with smooth maps we need equality of actual
centre ideals. We will arrange that they are integrally closed
and supported in a prescribed fibre. The fibre condition specifies
exactly which arcs can see the whole ideal. We give also a finite
test whose precision can be fixed before one of the ideals is known.

\paragraph{Change of base.}\label{fr:csmooth}
We use the following facts also for schemes with several components.
Smooth pullback preserves integral closure of ideals. Apply
\cite[Tag \stacks{03GG}]{Stacks} to the relative integral closure
\(C\) of \(A[Iz]\) in \(A[z]\) after smooth base change of \(A\).
Flatness preserves both the powers in this presentation and the
kernel of \(A\to A[z]/C,\ x\mapsto xz+C\), which is \(\bar I\).
Ordinary blowups commute with flat base change and their finite
normalizations with smooth base change by
\cite[Tags \stacks{0805}, \stacks{0806}, \stacks{034F},
\stacks{056G}]{Stacks}. For the latter, normality ascends and
both dense opens witnessing birationality remain dense by openness.
Regularity is preserved and reflected at corresponding points by
a flat local map of Noetherian local rings with regular closed fibre,
in particular by smooth maps
\cite[Tags \stacks{031E}, \stacks{00OF}, Lemma 33.25.3]{Stacks}.
Equality of the two extensions of an ideal under a faithfully flat
cover gives descent to its contraction by
\cite[Tag \stacks{023N}]{Stacks}, the cocycle being the identity
inside the triple pullback of the ring.

Let \(P\) be a finite type \(k\)-algebra. For \(T\in P\) take
as arcs the \(k\)-maps to the Hahn rings
\(H_\kappa=\kappa[[u^{\mathbb R_{\ge0}}]]\) with well-ordered
support, \(\kappa/k\) algebraically closed, \(0<|T|<1\),
\(|x|=\exp(-\operatorname{ord}x)\). Write \(|I|\) for the maximum
on the images of generators.

\begin{lemma}[The exact ring detected by boundary arcs]\ResultNode{The exact ring detected by boundary arcs}\label{fr:carc}
Put \(A=P/(0:T^\infty)\), \(P_*=(1+TA)^{-1}A\). Then
\[
             IP_*\subseteq\overline{JP_*}
       \quad\Longleftrightarrow\quad |I|\le |J|
                         \quad\text{on all arcs}.
\]
Ordinary series in \(\bar k[[u]]\) suffice. If \(T\) is regular
and \(J\) contains a power of \(T\), one may use \(P\) on the
left. With no condition on the norm of \(T\), all bounded maps
test containment in \(\bar J\) in \(P\) for arbitrary ideals.
\end{lemma}
\begin{proof}
Every arc factors through \(P_*\) with bounded values, and a monic
equation gives the inequality. If \(f\in I\) fails the indicated
integrality test, form \(D=A[J/f]\subset A[1/f]\),
\(L=(J/f)D\). Then \(L\) misses \(1+TA\), since a relation
\(1=\sum_{i\ge1} c_i/f^i\), \(c_i\in(JP_*)^i\), would give
a monic equation after clearing denominators and multiplying by
a further power of \(f\) to kill localization torsion.
As \(A\to D/L\) is onto, \(L+(T)\) is proper. In the global
case with a regular parameter and a target power, take \(A=P\)
and start with failure over \(P\). Then \(L\) is proper and
already contains that power.

Choose a geometric closed point over this ideal. The element
\(Tf\) is regular in \(D\). In general any geometric point
killing a regular element lifts to an ordinary arc on which that
element has finite order. Indeed first extend scalars to its
algebraically closed target to make the point closed. On an
integral component through it, complete the element to a system
of parameters. Cutting by the others leaves a curve through
the point on which the element is nonzero. Normalize and
complete at a branch, obtaining the ordinary power series ring
with the specified residue map
\cite[Tags \stacks{00KQ}, \stacks{00P0}, \stacks{0BXR},
\stacks{00PD}, \stacks{0C0S}]{Stacks}. Here we can take the
point over \(\bar k\). The ratios in \(L\) have positive order
and \(f\) survives, as desired. For all bounded maps choose the
point just over \(L\) with \(A=P\), using the constant map if
\(f\) survives and the construction with parameter \(f\) otherwise.
\end{proof}

Thus equal norms detect equal integrally closed ideals containing
a parameter power when \(T\) is regular. Without support, \((t-1)\)
and the unit ideal in \(k[t]\) agree on all boundary arcs for
\(T=t\). Without regularity, take \(T=(t,0)\) in \(k[t]\times k\).
The ideals \(k[t]\times0\) and the whole ring are invisible to
one another on those arcs even though both contain \(T\).

\subsection{Finite precision and nonliftable jets}

Use a regular \(T\) and \(T^e\in J\). For each reduced irreducible
component \(X\) over \(\bar k\), and each prime divisor \(E\)
of the normalized blowup along \(J|_X\) where \(J\) vanishes,
put
\[
 a_E=\operatorname{ord}_E J,\qquad b_E=\operatorname{ord}_E T .
\]
Take positive integer bounds \(A,B\) for the two lists.
Suppose \(\sqrt{0}^{\,\nu}=0\) in \(P\) and the normalization
of \(P[Jz]_{\rm red}\) is generated by \(r\) elements as a module.

\begin{proposition}[A sharp precision bound]\ResultNode{A sharp precision bound}\label{fr:carcbound}
For \(n\ge1\), \(I\subseteq\overline{J^n}\) is equivalent to
\[
       \operatorname{ord}I\ge\min(n\operatorname{ord}J,nA)
           \quad (1\le\operatorname{ord}T\le B)
\]
on all jets into \(\bar k[u]/(u^{M+1})\) with
\(M=\max(B,\nu r(nA-1))\). For jets of ordinary arcs one
can omit \(\nu r\). Here zero has order infinity. If generators
of \(J\) and \(T\) have degrees bounded respectively by \(D,H\ge1\)
in an affine embedding, and \(X\) has dimension \(d\), degree
\(\delta\), with the centre of \(E\) of dimension \(c\), then
\[
           a_E\le\delta D^{d-c},\qquad b_E\le\delta H D^{d-1-c}.
\]
\end{proposition}
\begin{proof}
Use the divisorial test for integral closure
\cite[Definition 1.1 and Theorem 2.1]{frSw}. More explicitly,
a violating ordinary arc from Lemma~\ref{fr:carc} on a component
\(X\) evaluates the chart of a minimizing generator \(g\) of \(J\).
For an offending \(f\), \(f/g^n\) cannot be regular on its
normalization, since then an integral equation on the chart
would bound its value. By normality some \(E\) has
\(\operatorname{ord}_E f<na_E\). A transverse arc at a smooth
closed point of \(E\) where the ambient space is smooth and
\(f,g,T\) have their generic orders as powers of a local equation
times units realizes the three orders. It suffices to send the
equation to \(u\) and the other parameters to zero. This detects
failure at either precision.

For arbitrary jets and \(f\in\overline{J^n}\), multiplication
by the image of \(fz^n\) on the finite normalization gives a
monic equation of degree \(r\) by the determinant trick. It
belongs there since \(T\) survives on each component and
inverting it gives the polynomial algebra after reduction.
Take weight \(nr\), lift coefficients, cancel \(z^{nr}\) and
raise to the \(\nu\)-th power. This gives a monic equation of
degree \(\nu r\) with the \(i\)-th coefficient in \(J^{ni}\).
If the displayed test failed, take \(f\) of order \(h<nA\)
violating it. The highest power has order \(\nu rh\le M\),
strictly smaller than any other term. This is impossible.
All tests are finite polynomial conditions by comparing coefficients
through \(M\).

To bound the orders, cut the graph of the generators as in the
curve selection method of \cite[Theorem 3.5]{frHe}, imposing
incidence at a marked point. On the normalized graph choose
a general closed point of \(E\) as above, over a fibre of
\(E\) of dimension \(d-1-c\), avoiding also the closure of the
nonisomorphism locus off \(V(J)\). No component of this last
proper closed subset can contain \(E\), since it is generically
off \(V(J)\). Cut by \(c\) affine hyperplanes through the base
image and \(d-1-c\) hyperplanes through the projective image.
They isolate the point on \(E\), first on the image then on
the fibre, by successive avoidance of positive-dimensional
components and finiteness over the graph. Thus they give a
curve through the point leaving \(E\). It maps birationally
onto a component of the corresponding cuts in \(X\), since
this holds off the exceptional and nonisomorphism loci.
The second cuts there are linear combinations of the generators.
The projective degree bound is \(\delta D^{d-1-c}\), by
successive differences of Hilbert polynomials, retaining contained
components with unchanged degree. On the branch issuing from
our point the orders of \(g,T\) dominate \(a_E,b_E\), and are
bounded by this degree times \(D,H\) respectively. Indeed the
intersection length is the sum of the branch orders by comparing
with the finite normalization, whose finite-length quotient has
equal kernel and cokernel lengths under multiplication by the
equation.
\end{proof}

Both order bounds are attained together. On \(x_1=w^\delta\)
in variables \(w,x_1,\ldots,x_d\) put
\[
 J=(x_2-x_1^D,\ldots,x_d-x_{d-1}^D,x_d^D),\qquad T=x_d^H,
                                      \quad D\ge2 .
\]
The arc \(w=u,\ x_i=u^{\delta D^{i-1}}\) rejects
\(w^{n\delta D^d-1}\) for \(J^n\). Every rejecting arc forces
\(0<h=\operatorname{ord} w<\infty\) and successive orders
\(\delta D^{i-1}h\) since each generator has order greater
than \((\delta D^d-1/n)h\). For a transverse rejecting arc
the bound for \(T\) forces \(h=1\), and equality for \(J\)
follows.

For the loss in passing to arbitrary jets use distinct nonzero
\(a_i\) and
\[
       P=k[x,y]\big/\big((\textstyle\prod_{i=1}^r
                       (y-a_i x^{nD}))^\nu\big),\quad
       J=(x^D),\quad T=x .
\]
Then \(A=D,B=1\), and \(y\) is integral over \(J^n\).
The reduced Rees normalization is a product of \(r\) polynomial
rings, needing precisely \(r\) generators by its fibre at the
origin with Rees coordinate zero. The nilpotence index is \(\nu\).
At every precision from \(nD-1\) through \(\nu r(nD-1)-1\),
\(x=u,y=u^{nD-1}\) is a falsely rejecting jet. Below this
range \(x^{nD-1}\) is falsely accepted.

\begin{proposition}[One unknown ideal]\ResultNode{One unknown ideal}\label{fr:carcuniform}
Let \(C=\bar J\), \(T^a\in C\), and use the embedding above
with \(s\) generators of \(J\). For each component meeting the
boundary take an upper bound \(q_X\le d_X-1\) for the fibre
dimensions of the blowup of \(J|_X\) there, for instance
\(\min(d_X-1,s-1)\). Put
\[
                B=\max\bigl(\{1\}\cup
              \{\delta_X H(D+1)^{q_X}\}_X\bigr).
\]
There exists \(Q\ge1\), determined by \(C\) and the boundary,
such that for every \(I\), equality \(\bar I=C\) near \(V(T)\)
is equivalent to equality of orders on all ordinary arcs over
\(\bar k\) of \(T\)-order \(1\le b\le B\). Equivalently test
all jets of such orders through any precision
\(M_b\ge\max(b,Qab)\).
\end{proposition}
\begin{proof}
Equality near the boundary gives equality on arcs. Conversely
the bounded arcs first give \(I\subseteq C\) by
Proposition~\ref{fr:carcbound}, since \(d_X-1-c\le q_X\).
On the blowup of \(C\) after scalar extension, \(C\) and \(J\)
generate the same invertible ideal. Indeed integrality of the
graded extension makes the map to the blowup of \(J\) finite
and the old charts cover, by raising each new generator to a
power modulo the old positive degrees. Each reduced component
is finite over the corresponding graph, by taking closure
from \(T\ne0\), dense since \(T\) remains regular.

If \(I\) fails to generate that ideal above \(V(T)\), mark a
closed point of failure on a component, in a chart of a
generator \(g\) of \(J\). All \(f/g,\ f\in I\), vanish there.
On \(V(T)\) cut first by \(d_X-1-q_X\) affine base hyperplanes
through the image, avoiding components through the point of
dimension greater than \(q_X\), which have positive-dimensional
images. Now \(q_X\) affine linear cuts in the joint base and
graph coordinates isolate the point by finiteness. Omitting
\(T\) gives a curve leaving the boundary. Clearing \(g\) makes
the last cuts of degree at most \(D+1\). Off the boundary the
map is an isomorphism, so the preceding degree argument gives
a branch with \(T\)-order at most \(B\) and \(I\)-order strictly
greater than the order of \(g\), a contradiction. Every ordinary
arc lifts by properness, hence all boundary orders agree.
Lemma~\ref{fr:carc} in both directions and clearing finitely many
denominators in \(1+TP\) give the claim.

For the jet assertion adapt the reduction-number argument of
\cite[Theorem 2.1]{frTr} to all boundary points. Take \(m\)
generators of \(C\), and \(m\) universal linear combinations \(U\)
in \(m^2\) parameters. In \(V(T)\times\mathbb A^{m^2}\) the
opens where degree \(j\) of the parameter extension of
\(P[Cz]/(Uz)\) has zero fibre increase with \(j\) and stabilize
at some \(Q\ge1\), by finite generation and Noetherianity.
Powers are taken before taking fibres. The union is the
complement of the image of the relative Proj. Thus \(Q\) can
also be found by elimination and comparing successive opens
with that complement over an effective field.

If \(\bar I=C\) near the boundary, \(C^j=IC^{j-1}\) locally
there for all large \(j\) by Rees finiteness. Take at most
\(m\) members spanning the image of \(I\) modulo
\(\mathfrak m C\), padding with zeros. They give a point of
the union, so Nakayama yields
\(C^Q=IC^{Q-1}=JC^{Q-1}\) locally. On the given jet
\(h=\operatorname{ord} C\le ab\), and \(Qh\) survives.
Both orders are forced to be \(h\). Conversely truncation of
ordinary arcs retains the order of \(J\), at most \(ab\),
and detects any discrepancy.
\end{proof}

The extra degree is needed for \(T=x,\ J=(x,y^D),\
I=(x,y^{D+1})\) on the plane. The orders agree for
\(1\le\operatorname{ord}x\le D\) and differ on \(x=u^{D+1},y=u\).
The precision is also attained. For \(Q,a,B\ge1\) take
\[
 P=k[x,y]/(y^Q),\quad T=x^B,\quad J=(x^{aB}),\quad
 I=(x^{aB}+y).
\]
Both closures are \((x^{aB},y)\). The order bound is \(B\)
and the fibre ring is \(k[X,Y]/(Y^Q)\) by weights \(1,aB\)
on \(x,y\). Killing all high degrees by linear forms requires
one nonzero \(X\)-coefficient, which suffices at degree \(Q\),
and \(X\) alone requires this degree. At precision from \(aB\)
through \(QaB-1\), the jet \(x=u,y=-u^{aB}\) gives a false
discrepancy. At precision from \(B\) through \(aB-1\) the zero
ideal passes since \(x\) must have order one. Below \(B\)
no jet qualifies.

\sectionbreakifneeded
\section{The tube of a family over its Fitting blowup}\label{fr:tubesec}

The Jacobian loss in jet lifting is familiar from
Ein and Musta\c{t}\u{a} \cite[Proposition 4.1 and Lemma 4.2]{frEM}.
Here the parameter is fixed. We need both a closest-point
formula in a possibly nondiscrete valuation ring and a product
description of a completed chart. The same correction gives both.

\paragraph{Dilatation and the square test.}\label{fr:cdil}
For an ideal \(W\subset A\), \(D=A[W/T^n]\subset A[1/T]\)
commutes with flat base change, by tensoring the inclusion.
A map to a ring where \(T\) is regular extends uniquely if
\(W\) maps into \((T^n)\), by taking the indicated quotients.
At \(n=0\) use the image of \(A\) in the localization.
For \(n>0\) this is the ordinary chart of \((T^n)+W\)
\cite[Tag \stacks{052P}]{Stacks}. Suppose \(A\) is smooth
over \(S=k[T]\), \(T^n\in W\), \(A/W\) smooth over
\(S/(T^n)\). Then \(D\) is smooth over \(S\). Indeed at
points over zero lift coordinates straightening the smooth
closed immersion modulo \(T^n\)
\cite[Tag \stacks{0H1G}]{Stacks}. The lifts are \'etale
coordinates near the point by the differential criterion,
and \(W=(T^n,y_1,\ldots,y_b)\) for the transverse coordinates.
By flat change the chart replaces \(y_i\) by \(T^n z_i\)
in a polynomial space. We use successive square-zero lifting
for smooth algebras into \(T\)-complete rings starting at any
positive order, uniquely in the \'etale case
\cite[Tags \stacks{00TH}, \stacks{00UP}]{Stacks}.

A map of Noetherian rings inducing an isomorphism modulo
\(T^2\), with \(T\) regular on both, identifies regularity at
corresponding points above zero. The quotient retains the
cotangent space and lowers dimension by exactly one by the
parameter theorem. We shall apply this both before and after
ordinary blowup.

\subsection{The correction in selected coordinates}

Let \(B\) be reduced of finite type over \(S\), \(T\) regular,
\(B[1/T]\) smooth over \(S\) of pure relative dimension \(d\).
Let \(A\) be \'etale over \(S[x_1,\ldots,x_n]\),
\(n\ge d\), and let \(\rho:A\to B\) over \(S\) be surjective
modulo \(T\). Put
\[
 F=\operatorname{Fitt}_d\Omega_{B/S},\quad T^h\in F,\qquad
 I_i=\rho^{-1}(T^iB),\quad c=n-d .
\]
For a column \(g\) of \(c\) members of \(I_N\) and an ordered
choice \(J\) of \(c\) distinct coordinates write
\[
 L=\partial_Jg,\; \delta=\det L,\;
 v=\operatorname{adj}(L)g,\;
 D=I_N+(\delta)_{g,J}+(T^{h+1}),\quad V=(v_i)_{g,J,i}.
\]
All choices enter the last two ideals, with empty determinant
one. Hats denote \(T\)-adic completion.

\begin{lemma}\ResultNode{Lemma}\label{fr:cconormal}
There is an \(h_3\ge0\) depending only on \(B/S\) annihilating
\(H_1(L_{B/S})\) by \(T^{h_3}\). For \(N>h\) one has
\(T^h\in D,\ \rho(D)B=F\). Suppose
\[
        3h+h_3+2\le M_4\le M,\qquad 2M+h+2\le N.
\]
Let \(C\) be \(T\)-adically complete and separated with \(T\)
regular. If \(y:A\to C\) over \(S\) satisfies
\[
 y(I_{M_4})\subset T^{M_4}C,\quad y(\delta)\mid T^h,\quad
 y(v)\in y(\delta)T^\mu C^c,\quad M_4-h\le\mu\le M,
\]
there is a unique \(P:B\to C\) over \(S\) with
\(P\rho\equiv y\bmod T^\mu\) fixing the unselected coordinate
values of \(y\).
\end{lemma}
\begin{proof}
The first homology is finite and vanishes off \(T\) by the
conormal description and formal smoothness
\cite[\S10.134, Tags \stacks{07BN}, \stacks{00S0}]{Stacks}.
Successive lifting gives \(\widehat A\twoheadrightarrow\widehat B\)
with kernel \(K\) and \(I_i\widehat A=K+(T^i)\). There is
an exact sequence
\[
 0\to H_1(L_{B/S})^\wedge\to K/K^2
    \xrightarrow{\partial}\widehat B^n\to
                      \widehat{\Omega_{B/S}}\to0 .
\]
Indeed take a smooth presentation \(A[z]\twoheadrightarrow B\).
Smooth presentations compute the same two homology modules:
lift each presenting algebra to the other modulo the square of
its relation ideal. A composite differs from the identity by
a derivation to the conormal module, giving the chain homotopy
on the two-term complexes. Complete by exactness
\cite[Tag \stacks{00MB}]{Stacks}. Subtract lifts in \(\widehat A\)
of the images of \(z\), an invertible shift at every finite
order. Now the kernel is \((K,z')\), and taking constant and
linear terms splits off the identity block \(z'\mapsto dz'\).

Thus the \(c\)-minors give the completed Fitting ideal
\cite[Tag \stacks{07Z8}]{Stacks}. Modulo \(T^N\) these give
precisely the indicated determinants since coordinate derivatives
kill \(T\). This proves the two assertions on \(D\), using
\(T^N\in F\) and surjectivity modulo \(T^N\). All larger minors
vanish by inverting \(T\) and using its regularity. Lift \(g\)
modulo \(T^N\) to \(\bar g\in K^c\) and use bars for the associated
matrix and determinant. For \(f\in K\), let \(m_i\) replace row
\(i\) in \(\bar\delta\) by \(\partial_J f\). Augmenting the
minors and using the kernel of \(\partial\) gives
\[
       T^{h_3}\left(\bar\delta f-\sum_i m_i\bar g_i\right)
                                                            \in K^2 .
\]

Taylor-expand \(\bar g\) at \(y\) shifting just \(J\), obtaining
\(G(0)+L_0Z+Q(Z)\) with \(Q\) of order at least two.
The expansion is defined by \'etale lifting and continuity.
Here \(\delta_0=\det L_0\) is associate to \(y(\delta)\) since
their difference is divisible by \(T^N\), \(N>h\). Solve at
\(Z=T^\mu z\) by iterating
\[
  z\longmapsto-\frac{\operatorname{adj}(L_0)}
                  {\delta_0 T^\mu}\bigl(G(0)+Q(T^\mu z)\bigr).
\]
The constant is integral by the condition on \(v\) and
\(N\ge h+\mu\). The iteration gains \(\mu-h>0\) orders in
differences. Its unique fixed point kills the equations by
regularity of \(\delta_0\). The corrected map sends \(K\)
into \((T^{M_4-h})\), and the corrected determinant still divides
\(T^h\). The displayed conormal identity improves a bound \(a\)
on this image to \(2a-h-h_3\). Starting at \(M_4-h\) gives
arbitrarily high orders. Hence the map factors through
\(\widehat B\). Uniqueness follows from the fixed point and
unique \'etale lifting.
\end{proof}

For each \(g,J\) take the integral closures of
\[
 \begin{aligned}
 A[I_{M_4}/T^{M_4},D/\delta,V/(T^M\delta)]&\subset A[1/(T\delta)],\\
 B[F/\rho(\delta)]&\subset B[1/(T\rho(\delta))]
 \end{aligned}
\]
in the indicated localizations, and denote them by \(R,E\)
respectively. Use the images of the coefficient rings throughout.
Since the localizations are normal these are finite normalizations,
including when localization discards components
\cite[Tag \stacks{0BXR}]{Stacks}. Their completions and that of
\(E[Z]\) are normal with \(T\) regular by excellence and regular
base change \cite[Tags \stacks{07QW}, \stacks{0AH2},
Lemma 10.163.8]{Stacks}.

\begin{theorem}[Product and minimum distance]\ResultNode{Product and minimum distance}\label{fr:ctube}
For the exponents of Lemma~\ref{fr:cconormal} there is a unique
isomorphism
\[
                \widehat R \simeq \widehat{E[Z_1,\ldots,Z_c]}
\]
over \(S\) reducing on \(A\) to \(\rho\) modulo \(T\) and
adding \(T^M Z_j\) to \(\rho(x_{J_j})\), fixing the other
coordinate images. Thus arcs extending to \(R\) are uniquely
shifted from arcs on \(B\) extending to \(E\), with arbitrary
\(Z\in H_\kappa^c\). Ordinary blowups of ideals on \(R,E\)
containing a parameter power and agreeing under this comparison
are regular above \(T=0\) simultaneously.

For an arc \(y\) on \(A\), set \(r=|T|_y,\ \psi=|D|_y\).
Measure distance to arcs \(P\) on \(B\) with the same parameter
by \(b(P)=1\) for different residues on \(A\), otherwise by the
maximum difference on the \(x_i\) from \(P\rho\), zero for an
empty list. If \(|I_{M_4}|_y\le r^{M_4}\), then
\(\psi\ge r^h\), all arcs with \(b(P)<r^h\) give
\(|F|_P=\psi\), and
\[
       \max(|V|_y,\psi r^M)=
                      \psi\min_P\max(b(P),r^M).
\]
A minimizer has distance at most \(r^{M_4-h}\). Extension to
some \(R\) is equivalent to distance at most \(r^M\) from some
such arc on \(B\).
\end{theorem}
\begin{proof}
Apply the correction to \(A\to\widehat R\) with \(\mu=M\).
The corrected determinant is associate to the original one.
Since \(\rho(D)B=F\), this defines the map on \(E\), taking
the divided coordinate differences for \(Z\). Indeed the
denominators are regular and values of integral elements in
the localization lie in the normal target. In reverse, Taylor
shift the tautological \(B\)-point in \(\widehat{E[Z]}\).
The \(I_{M_4}\) and \(D\) ratios are integral by congruence
modulo \(T^M\). For every choice of equations and minor,
multiplication of the full derivative by its selected adjugate
gives columns of replacement minors in \(D\). Thus the linear
term after multiplication is divisible by \(T^M\rho(\delta)\)
for the fixed chart determinant. The constant term is in
\((T^N)\), and the nonlinear terms and the error from evaluating
the adjugate after shifting are in \((T^{2M})\). This accounts
for every \(V\)-ratio. Extend across normalization as before.
The compositions are identities on the coefficients and variables
by unique correction and \'etale lifting, then on the remaining
elements by cancellation and completion. Those same steps give
uniqueness under the stated rules.

Flat completion commutes with ordinary blowup by
\S\ref{fr:csmooth}. Its ratio charts agree with the old ones
modulo \(T^2\), with \(T\) still regular. Apply the square test
of \S\ref{fr:cdil}, then smooth surjectivity for adjoining \(Z\).
For arcs the Hahn ring is complete at every nonzero element
of positive order since a Cauchy sequence stabilizes below
each finite bound. Thus the isomorphism gives the asserted
parametrization. Taylor expansion also works for any coordinate
differences of positive order with common residue. Modulo a
parameter power the differences on finitely many generators
span a nilpotent ideal, so \'etale uniqueness applies.

Finally \(T^h\in D\). The \(I_N,T^{h+1}\) terms are strictly
smaller than \(r^h\) under the stated bound, so some \(\delta\)
attains \(\psi\). Taylor expansion gives the same \(F\)-norm
on every arc at distance \(b<r^h\). The chosen minor allows
correction at \(\mu=M_4-h\), giving \(P\) differing only in
the selected coordinates. For any such nearby distance \(b\)
the adjugate computation in the reverse direction, expanding
from \(y\), gives
\[
                   |V|_y\le\max(r^N,\psi b,b^2)
                                   \le\psi\max(b,r^M).
\]
For the corrected point, if \(b(P)>r^M\), the selected linear
column is the coordinate difference times \(y(\delta)\) and
strictly dominates both errors. This gives equality after
clipping in either case and proves minimality, since greater
distances cannot improve it. Chart extension is exactly
\(|V|_y\le r^M\psi\) under the initial bound, by taking a
maximizing determinant. If the initial bound fails neither
extension nor distance at most \(r^M\) is possible.
\end{proof}

\sectionbreakifneeded
\section{Frames for two graded variables}\label{fr:cframe}

The family to which we apply the tube calculation has an extra
parameter coming from two gradings. Its special fibre must be
described with enough structure to compare two smooth presentations,
even on infinitesimal points.

\subsection{The two axes and the parameter}

Take \(A\)-submodules \(Q_{ij}\) of an \(A\)-algebra \(K\),
\(i,j\ge0\), with products in the sum degree, \(1\in Q_{00}\)
and \(Q_{i,j+1}\subseteq Q_{i+1,j}\). Write
\(Q=\bigoplus Q_{ij}X^iY^j\) and let \(s\) be the shift given
by this last inclusion. A chart inverts one positive homogeneous
element on each axis. Call a ring point lying on some such chart
a fibre point. Its parameter is
\[
                         T=s(b)/b
\]
on a chart inverting the second-axis element \(b\). This is
forced on every homogeneous \(x\) of positive second degree
by \(s(x)b=xs(b)\). The formula works over arbitrary rings.

\begin{lemma}[The two graded variables on a modification]\ResultNode{The two graded variables on a modification}\label{fr:cbirees}
For ideals \(C,P\subset A\) take
\[
                    Q_{ij}=\overline{C^{i+j}P^j}^{\,K}
\]
using monic equations with \(l\)-th coefficient in the \(l\)-th
power of the indicated ideal. This gives the integral closure
of \(A[CX,CPY]\) in \(K[X,Y]\).
For reduced finite type \(A/k\) and \(K\) its total quotient
ring it is the finite normalization, compatible degree by degree
with smooth base change. On every chart \(P=(T)\) and \(T\)
is regular. When \(C=\mathfrak a^aP^b\), \(a,b\ge1\), and
the normalized blowup of \(\mathfrak a\) is smooth over \(k\)
off \(P\), the chart after inverting \(T\) is smooth over \(k[T]\).
\end{lemma}
\begin{proof}
The homogeneous test follows by taking the bidegree of the
leading power, and is reversible. Every integral polynomial
splits into integral terms by replacing \((X,Y)\) by \((uX,vY)\)
and applying polynomial base change for relative integral
closure \cite[Tag \stacks{03GG}]{Stacks}. This proves the
algebra assertion and the required inclusions. In the reduced
finite type case, inverting regular elements of \(A\) gives a
product of polynomial algebras, retaining only the variables
whose coefficient ideals survive on the respective component.
These algebras are normal and no polynomial involving an
omitted variable is integral over them. This identifies the
ordinary normalization, finite by \cite[Tag \stacks{0BXR}]{Stacks}.
For smooth \(A\to B\), the localization \(K\otimes_A B\) is
normal and embeds in the total quotient ring of \(B\), its
own total quotient ring. Thus all integral polynomials over
the extended algebra already have coefficients there. Apply
smooth base change as above.

The chart calculation itself requires only reducedness with
\(K\) the total quotient ring. In the localization of \(K[X,Y]\)
one has \(T=X/Y\), regular. For a first denominator \(cX^i\)
and \(z\in P\), \(zcX^{i-1}Y\) belongs to \(Q\) by multiplying
the coefficient equation. Hence \(z/T\) is regular in the
chart. At each point some \(wzY\), \(w\in C,z\in P\), is a
unit, by the integral equation of the second denominator modulo
the ideal of ordinary second-axis generators. Then
\(T=z(wX)/(wzY)\). This also gives the equality on charts in
the indicated power case. After inverting some \(g\in P\)
and \(T\), we can likewise invert \(f^aX,f^aY\) for some
\(f\in\mathfrak a\) locally. Indeed a unit first-axis product
\(f_1\cdots f_a X\) gives units \(f_i^a X\) by its \(a\)-th
power. The ordinary algebra localized there, before inverting
the original chart pair, is
\[
      A[1/g,\mathfrak a/f][(f^aX)^{\pm1},T^{\pm1}]
\]
by taking ratios. Normalize the coefficient ring and then
localize further. This proves smoothness.
\end{proof}

\subsection{A finite basis remembering the parameter}\label{fr:cjet}

Over a Noetherian \(A\), a finite type \(Q\) as above is
presented through any sufficiently large total degree \(n\).
This means that additive maps on the pieces through \(n\)
preserving the unit and all products in range extend uniquely
to a ring map. Indeed take \(n\) bounding homogeneous generators
and relations in a polynomial presentation allowing degree zero.
The map on \(A\) is read off from the unit piece. All intermediate
products in every relation and in polynomial representatives
through \(n\) stay in range. This proves both extension and
agreement, even when \(Q_{00}\) is larger than the image of \(A\).

Take \(k\) perfect of characteristic \(p>0\), \(A\) of finite
type, \(P\) radical and \(0\le m\le q=p^e\). The power algebra
\(R=k[(A/P)^q]\) has a canonical map
\[
                  R\longrightarrow A/P^m,\qquad
                  \bar x^q\longmapsto x^q\bmod P^m .
\]
All its elements are single powers with unique roots in the
reduced quotient and changes of lift alter the powers by \(P^q\).
The target is finite over \(R\) by monomials of exponents
below \(q\). For \(P\) prime and finite pieces, choose bases
of the finitely many \(Q_{ij}/P^mQ_{ij}\), \(i+j\le n\), after
one localization outside \(P\). Choose them first over
\(\operatorname{Frac}R\) from the pieces and kill the finite
kernels and cokernels by one denominator \(\bar g^q\).
This is exactly localization at \(g\) on the thickening.
A \emph{jet basis} consists of the resulting homogeneous lifts
\(w_1,\ldots,w_r\), with their degree projections, unit,
multiplication tables in range and shift matrix over \(R\).
These preserve the identity \(s(x)y=s(xy)\) in range by
reduction. If \(A/P\) is \'etale in coordinates \(z\), lift
them into \(A\) and pass to \(A\otimes_{k[z]}(A/P)\), inverting
a lift of the idempotent of the open and closed diagonal modulo
\(P\). This \'etale neighbourhood has the same reduction modulo
\(P\), and its second factor gives an actual lift of \(R\)
with the required congruence by taking powers.

For a local test ring \(\Lambda\) over \(R\), fibre points killing
\(P^m\) with the prescribed coefficient map correspond to rows
of values on this basis sending the unit to one, respecting all
products in range, and having some unit coordinate in each positive
axis. Indeed any unit homogeneous value on an axis gives a unit
monomial in a homogeneous expression, hence a unit basis value
on that axis by locality. Conversely the tables give the additive
maps in range, and the unit recovers the coefficient map. Call
these rows algebra points. A change of basis \(U\) intertwining
the tables, degrees and shift transports \(z\) to \(zU^{-1}\),
preserving the ideals generated on each axis and the parameter
equation. Here \(U\) can intertwine tables at different coefficient
points.

\begin{lemma}[Fitting norms under a change of basis]\ResultNode{Fitting norms under a change of basis}\label{fr:cfit}
Assume \(e\ge1\), \(P=(T)\) on the charts. For two fibre points
\(y,y'\) into a Hahn ring \(H\) with the same parameter \(t\)
of positive finite order suppose their rows modulo \(t^l\),
\(0<l\le m\), correspond by a change of basis over \(H/(t^l)\)
at their respective coefficient points. For any charts \(B,B'\)
through them and every \(D\ge0\),
\[
 \max(|\operatorname{Fitt}_D\Omega_{B/k[T]}|_y,|t|^l)
    =\max(|\operatorname{Fitt}_D\Omega_{B'/k[T]}|_{y'},|t|^l).
\]
\end{lemma}
\begin{proof}
Put \(C=H/(t^l)\) and test relative derivations with values in
any \(C\)-module \(M\). Lifts to \(C\oplus M\) have parameter
\((t,0)\), so kill \(P^m\). Their coefficient points remain
constant since \(q\)-th powers kill the infinitesimal component.
Thus the same matrix carries these lifts bijectively to the
lifts at \(y'\), preserving the parameter by a unit second-axis
coordinate. The chart denominators remain units. Naturality
in \(M\) identifies the two differential modules over \(C\).
Their Fitting ideals agree by the minor formula, giving the
claim after adjoining \(t^l\) upstairs.
\end{proof}

\subsection{The separable arrows}

For \(X=\operatorname{Spec}R\) integral, let \(G=\mathrm{GL}_r\).
A closed subgroupoid of \(X\times X\times G\) has arrows
\((x,y,g)\) with matrix multiplication in order of composition.
The changes of jet basis give such a groupoid. Keep the closed
subscheme \(H\) defined by intersecting all primes of its
coordinate ring dominant at both ends with geometrically
reduced generic fibre for both maps. For this last test finite
field extensions suffice \cite[Tag \stacks{030V}]{Stacks}.
An arrow over a reduced Noetherian ring satisfying both tests
on each minimal component belongs to \(H\). Indeed the kernel
on that component qualifies by injection after localization
and scalar extension. This test needs no finite type hypothesis
on \(R\).

\begin{proposition}[The smooth groupoid]\ResultNode{The smooth groupoid}\label{fr:cgroup}
If \(R\) is of finite type over \(k\), on restricting both ends
to a common nonempty principal open, \(H\) is a subgroupoid
with both projections smooth. All given diagonal arrows
\((x,x,\operatorname{diag}(u^{e_i}))\) belong to it.
\end{proposition}
\begin{proof}
The universal diagonal arrows pass both tests. Inversion
interchanges the tests. The ring of \(H\) embeds in the product
of the qualifying domains. Thus nonzero base elements act
injectively from either side, and both generic fibres are
geometrically reduced, since tensoring with a finite field
extension commutes with products after embedding in the product
of the generic fibres. Every component dominates at both ends,
and its field is geometrically reduced over the base field
of fractions in either structure by localization.

Shrink for flatness of both projections
\cite[Tag \stacks{051S}]{Stacks}. Composable pairs are flat
over each arrow and the middle base. They are reduced since
their generic fibre over that base is a product of geometrically
reduced schemes. Each generic point projects to generic points
by going down. Its field is geometrically reduced over each
intermediate generic field by base change and localization,
hence over the outer base fields by transitivity. Indeed after
a finite extension of an outer field the intermediate field
becomes a product of fields. The composite therefore belongs
to \(H\) by the test just proved.

A generic arrow is smooth in its source fibre
\cite[Tag \stacks{056V}]{Stacks}. Right composition transports
this property to the identity over its target, itself generic,
by extension to a common geometric field and descent. By
flatness and the fibre criterion \cite[\S29.35]{Stacks}, shrink
the base to make the source projection smooth along the identity.
Right composition now transports smoothness to every geometric
arrow, and inversion proves the other assertion.
\end{proof}

\begin{lemma}[One set of lifted coordinates]\ResultNode{One set of lifted coordinates}\label{fr:ctwisted}
Let \(a,b:A\to B\) be two smooth maps of finite type algebras
over a perfect field with equal relative dimensions at a point
of \(B\). If its residue field is infinite or the common dimension
is zero, locally one tuple \(\beta\) makes both maps \'etale
in these coordinates.

In positive characteristic let \(P\subset A\) be prime with
smooth quotient and both extensions equal to \(J\subset B\).
For \(0<m\le q\) as above set \(D=(B/J)^q[\bar\beta]\).
Then \(D\) is \'etale over \(R[Z]\) in the common coordinates
for both structures. A single map \(D\to B/J^m\) sending
\(\bar y^q,\bar\beta\) to \(y^q,\beta\) induces, for each map,
\[
              (A/P^m)\otimes_R D\simeq B/J^m .
\]
\end{lemma}
\begin{proof}
Take linear combinations from a common spanning list of
differentials. The product of the two basis determinants is
a nonzero polynomial. Choose coefficients from the ground
if infinite, and otherwise from the infinite set of \(p\)-th
powers in the residue domain, lifted by \(p\)-th powers.
Both derivatives of the coefficients vanish. This gives
the desired coordinates by the differential criterion, using
the empty list in dimension zero.

Relative Frobenius for \'etale maps
\cite[Tag \stacks{0EBS}]{Stacks} gives
\((B/J)^q\otimes_{R[Z^q]}(A/P)[Z]\simeq B/J\).
Replacing the last factor by \(R[Z]\) preserves injectivity
by flatness and gives image \(D\), proving \'etaleness.
In relative Frobenius for \(B/J^m\) over \((A/P^m)[Z]\)
the source factor reduces to \(B/J\), since \(J\) comes
from \(P\) whose \(q\)-th powers vanish on the other side.
Identifying this first factor with its \(q\)-th powers now
gives exactly \(D\otimes_R(A/P^m)\). The formulas on its
generators force the same map on \(D\) in both cases.
\end{proof}

An arrow over a Noetherian \(D\) \'etale over \(R[Z]\)
at both ends with the same coordinates already belongs to
\(H\). Indeed flatness gives reducedness by injection into
the smooth generic fibre and dominance on each component
by going down. Localizing the generic fibres gives the two
field tests. Given its specialization modulo \(T^m\) into
a \(T\)-complete separated ring with \(m>0\), prescribe any
lifts of the source and coordinates. Unique \'etale lifting
then gives an arrow in \(H\) with that source and the
prescribed reductions of matrix and target.

\subsection{A smooth quotient valid on nonreduced test rings}

Assume now \(X\) smooth over the perfect field \(k\) and \(H\)
a smooth groupoid on \(X_{f_0}\) obtained as above. Assume
also that conjugation by \(E(u)=\operatorname{diag}(u^{e_i'})\)
preserves arrows at fixed endpoints. For example the degree
projections can force this action to be trivial. Call \((x,g)\)
and \((x',g')\) equivalent when \(g'g^{-1}\) is an arrow from
\(x\) to \(x'\). Rosenlicht's separation of general orbits,
as in \cite[Theorem 1.1 and \S7]{frBGR}, motivates the
following construction. The essential additional point is
separation on arbitrary test algebras.

\begin{lemma}[Split equations for an orbit]\ResultNode{Split equations for an orbit}\label{fr:corbits}
After shrinking \(X_{f_0}\) to some \(X_a\), there is a
representation \(\pi\) of \(G\times\mathbb G_m\) and split
free column spaces \(W(x,g)\) of fixed rank with
\[
 \begin{aligned}
 W(x,g)=W(x',g')&\quad\Longleftrightarrow\quad
                            (x,g)\sim(x',g'),\\
 W(x,gg_0^{-1})&=\pi(g_0,1)W(x,g),\\
 W(x,E(u)g)&=\pi(1,u)W(x,g).
 \end{aligned}
\]
The columns can be written as polynomials in \(g\) over \(R\)
divided by a common power of \(\det g\), and \(\pi\) is
diagonal on diagonal inputs.
\end{lemma}
\begin{proof}
Clear the equations of \(H\) in variables \((x,y,h)\) by
endpoint and determinant denominators. Take the space of
polynomials up to their degree in \(h\) with coefficients
in the finite-dimensional span of the \(y\)-coefficients
in a tensor expression. Use the action
\[
        (\pi(g_0,u)F)(y,h)=F(y,E(u)^{-1}h g_0)
\]
in a coefficient and monomial basis. Restrict these functions
to all arrows out of \(x\) with target still in \(X_{f_0}\).
By generic freeness over the source the target coordinate
algebra of the restriction map is free after shrinking.
Only finitely many rows occur in this matrix. Inverting a
maximal-rank minor splits the kernel \(W_x\) as free and
makes it commute with every base change. Set
\(W(x,g)=\pi(g^{-1},1)W_x\), clearing the common source
denominator on its columns by a unit on \(X_a\).

For an arrow \(b:x\to x'\), composition \(h\mapsto hb\)
identifies all arrows out of \(x'\) with those out of \(x\),
so \(\pi(b,1)W_x=W_{x'}\). Conversely this equality makes
the translated defining equations vanish at the identity
of \(x'\), giving the arrow \(b\). This proves the first
formula. The second is the group law. For the last, conjugation
preserves \(W_x\), so
\(\pi(E(u)^{-1},1)W_x=\pi(1,u)W_x\).
\end{proof}

\begin{theorem}[The frame quotient]\ResultNode{The frame quotient}\label{fr:cquotient}
Any separating family with the properties of the lemma gives
a representation \(\rho\) of \(G\times\mathbb G_m^2\) on
\(k^L\), diagonal on diagonal inputs with the last factor scalar,
and a smooth surjection
\[
        X_f\times G\times\mathbb G_m\longrightarrow
        B=V(I_B)\setminus V(\mathfrak a_B)\subset\mathbb A^L,
        \qquad (x,g,\ell)\longmapsto\ell\,v(x,g)
\]
for a nonzero multiple \(f\) of \(a\). The target is smooth,
the two ideals invariant under universal substitution.
The vectors are polynomial over \(R\) with determinant
denominators, proportional by a unit precisely on equivalent
frames. For some integer \(n_0\),
\[
 \begin{aligned}
 v(x,gg_0^{-1})&=\rho(g_0,1,1)v(x,g),\\
 v(x,E(u)g)&=u^{n_0}\rho(1,u,1)v(x,g).
 \end{aligned}
\]
\end{theorem}
\begin{proof}
Take the top exterior product \(w(x)\) of the given columns
at \(g=1\), using \(1\) in rank zero. With
\(P=\bigwedge^{\operatorname{rank}W}\pi\), use
\(v(x,g)=P(g^{-1},1)w(x)\) and \(\rho(g,u,v_0)=v_0P(g,u)\).
The exterior vector is unimodular, and wedging with it recovers
the original submodule as kernel, by locally completing a split
basis. Thus proportionality is by a unique unit and detects
equivalence on every algebra. The first identity is immediate.
At \(g=1\) the unit ratio for the second belongs to
\(R_a[u,u^{-1}]^\times\), hence is \(u^{n_0}\) since \(R\)
is a domain and the ratio is one at \(u=1\). Commutation gives
the general case.

Map \(Z=X_a\times G\times\mathbb G_m\) to its integral closed
image \(Y=V(I_B)\), using the kernel of the coordinate map.
The projection \(Z\times_Y Z\to Z\) is smooth. In fact over
a first triple the second is precisely an arrow \(b:x\to x'\)
in the restricted groupoid, with \(g'=bg\) and the unique
adjusted scalar. This description commutes with all changes
of rings. Each nonempty geometric fibre of \(Z\to Y\) is
therefore smooth by choosing a point on it. Generic freeness
and the fibre criterion give smoothness of this map over a
nonempty open of \(Y\), which can also be taken smooth over
\(k\) by perfection. The simultaneous smooth loci are preserved
by right translations and scalar multiplication, acting by
linear automorphisms of the closed image. Thus over any geometric
\(x\) meeting the good locus the whole frame and scalar fibre
is good. Pull back along the identity frame and scalar and
choose \(X_f\) there. The new image \(B\) is open by smoothness.

Use the inverse image of the ideal of the reduced complement
for \(\mathfrak a_B\). The actions lift on the restricted source
by the displayed formulas, using scalar correction \(u^{-n_0}\).
Hence universal substitution preserves the kernel ideal by
flat extension over \(k\), and the geometric complement is
invariant by the inverse formulas. Its reduced structure times
the group remains reduced since the group is open in affine
space. This gives invariance of the second ideal as well,
including after arbitrary scalar extension.
\end{proof}
\sectionbreakifneeded
\section{Descending the jet charts}\label{fr:jet-section}

The invariant ideal of Theorem~\ref{fr:block-equivariant} needs
to be constructed on a space where two changes can be made
independently. A change of frame acts on the finite algebra.
A translation of order \(M\) changes the lifts of its coefficients.
We will keep the algebra through order \(2M\) so that the
correction from a formal point to an actual arc still agrees
with the change of frame through order \(M\).

\subsection{The two spaces and the distance}

Take the finite presentation and jet basis of \S\ref{fr:cjet}
over a perfect field of positive characteristic. Assume \(A\)
reduced, \(P\) prime with smooth quotient, \(q\ge m=2M\),
\(R=(A/P)^q\) \'etale in coordinates \(z\), and a lift
\(\sigma:R\to A\) of the truncated map. Use the frame quotient
of Theorem~\ref{fr:cquotient} for the jet basis changes, with
\(E(s)=\operatorname{diag}(s^{b_i})\), \(b_i\) the second
degrees. The basis changes preserve both degrees, so commute
with \(E(s)\). The simultaneous weighting by total degrees
gives diagonal arrows since the shift preserves total degree.
Suppose \(\sigma(f)\) invertible for the denominator in that
theorem. Put
\[
 Z=\operatorname{Spec} R[1/f,G,\ell,1/(\ell\det G)],
              \qquad C=\ell v(-,G):Z\longrightarrow B .
\]
Here \(G\) is the frame matrix, \(C\) a column of length \(L\).
With \(x\) a row of length \(r\), \(a\) a free column of length
\(L\), the two ambient rings and the substitution are
\[
 \begin{aligned}
 D&=k[c,t,x][I_B/t^M]\subset K_0=k(c,t,x),\\
 U&=\mathcal O(Z)[a,t,x],\qquad
                  c=C+t^M a,\qquad u=xG^{-1}.
 \end{aligned}
\]
Tildes below mean normalization in the given total quotient
ring. The letter \(t\) now denotes the shift parameter.

For each pure pair \(i,j\) used in the tube cover let \(B_*\)
be the chart of \(Q\) inverting \(w_iw_j\), positive first
and second axis respectively. Assume the hypotheses of
Theorem~\ref{fr:ctube} for
\[
 E=R[t,u,1/(u_i u_j)]\longrightarrow B_*,\qquad
                 R\xrightarrow{\sigma} A,\quad u_l\mapsto w_l ,
\]
with coordinates \(z,u\), relative dimension \(d_*\) off
\(t=0\), and exponents
\[
           3h_0+h_3+2\le b_0\le M,\qquad
           N\ge\max(2M+h_0+2,4M+2h_0).
\]
Use \(V_i,J,H,K=H+t^M J\) for \(I_i,D,V,V+t^MD\)
of that theorem, with \(h=h_0,M_4=b_0\).
The cover supplies a chart for each required pair of unit
coordinates. Assume \(P\subseteq(t)\) on the double charts.
Where needed for Fitting comparisons we require equality.

On local parameter points with \(t^{b_0}=0\) the \emph{formal
fibre} means that \(u\) is an algebra point with the given
coefficient map and shift parameter \(t\). On a pair open this
is precisely vanishing of \(V_{b_0}\). Indeed \(E\to B_*/t^i\)
is onto for every \(i\) by successive approximation. A point
killing \(V_{b_0}\) factors, hence kills \(P^m\) and gives
the data by \S\ref{fr:cjet}. Conversely recover the point
on \(Q\) by the tables. The two units in the assigned degrees
put it on \(B_*\), and division by the second recovers the
specified parameter. The coefficients agree by the congruence
for \(\sigma\). The forward implication only needs the two
axis memberships, even if the original witnesses for the chart
are given separately.

For an arc on \(U\) put \(\tau=|t|\) and measure distance to
a fibre point of \(Q\) with the same parameter as in
Theorem~\ref{fr:ctube}, comparing \(z,u\) with their values
under \(\sigma,w\), with distance one if the residues on
\(R,u\) differ. Write \(D_{\rm fib}\) for the infimum.
On a point in the formal fibre modulo \(t^{b_0}\) one has
\[
     |V_{b_0}|=\tau^{b_0},\qquad
     \psi=|J|\ge\tau^{h_0},\qquad
     |K|=\psi\max(D_{\rm fib},\tau^M).
     \tag{1}\label{fr:jnorm}
\]
Indeed a unit pair gives the first assertion and the family
theorem gives the others. All competitors at distance less
than one are on this same pair open. A minimizing point is at
distance at most \(\tau^{b_0-h_0}\). Every point at distance
less than \(\tau^{h_0}\) gives Fitting norm \(\psi\) at \(d_*\)
on its chart and zero below \(d_*\), by regularity of \(t\)
and the rank off \(t=0\). The minimizer need not be unique
if one changes the selected coordinates. For \(x=y\) the
ambient pair \((t^M,0)\) corrects to either \((0,0)\) or
\((t^M,t^M)\).

\subsection{Smoothness of the specified chart maps}

For \(h\in\mathfrak a_B\), \(D_h=D[1/h(c)]\) is smooth over
\(k[t]\) by \S\ref{fr:cdil}. The substitution induces a
smooth surjection to its spectrum from the corresponding open
of \(\operatorname{Spec}U\). Off \(t=0\) one solves for
\(a\), leaving the smooth nonempty factor \(Z\). At \(t=0\)
use coordinates \(y_j\) cutting out \(B_h\) in the \(c\)-space.
The normal coordinates \(y_j/t^M\) map on this fibre to
\(\sum_i(\partial_i y_j)(C)a_i\). This is a projection in
suitable coordinates by full row rank, over the given smooth
surjection \(Z\to B\). As both total spaces are smooth over
the line, the differential is surjective also on the total
spaces at geometric points. The substitution is forced even
on the divided functions by regularity of \(t\).

We first prove smoothness for any collection of patches with
the following properties. There are finitely many \(h\)'s
covering \(B\). On \(D_h\) there are ideals
\(\mathfrak a,\mathfrak b\), with \(t^{b_0}\in\mathfrak a\),
such that on local parameter points over \(D_h\) with
\(t^{b_0}=0\), the formal fibre means \(\mathfrak a=0\)
and \(\mathfrak b\) unit. Use finitely many \(b\in\mathfrak b\)
generating up to radical to form
\[
 D_0=\widetilde D[1/h,1/b],\qquad
 D_1=\widetilde{D_0[\mathfrak a/t^{b_0}]} .
\]
On \(D_1\) take integrally closed ideals \(\mathcal J,\mathcal N\)
containing powers of \(t\) whose norms on every arc admitting
a compatible parameter lift are \(\psi\) and
\(\psi\max(D_{\rm fib},\tau^M)\) respectively. It suffices
to impose this with a competitor of distance less than
\(\tau^{h_0}\) having some Fitting norm at least \(\tau^{h_0}\)
and zero preceding norms. Its index is then forced and such
a competitor exists by \eqref{fr:jnorm}. Write
\(\mathcal K=\mathcal N+t^M\mathcal J\).
For nonzero generators \(j_0,n_0\) of the respective lists
for \(\mathcal J,\mathcal K\), including \(t^M\) times the
first list in the second, take
\[
 D_2=\widetilde{D_1[\mathcal J\mathcal K/(j_0n_0)]}
                                 [1/(t^M j_0/n_0)].
\]
Allow also the trivial patch off \(t=0\).

\begin{theorem}[The chart property]\ResultNode{The chart property}\label{fr:jet-chart}
For every such covering and every chosen tube determinant
\(\delta\) giving a nonzero ring
\[
 F=\widetilde{E[V_{b_0}/t^{b_0},J/\delta,K/(t^M\delta)]}
                    [G,\ell,a,1/(\ell\det G)]
\]
there are finitely many \(s_\nu\ne0\) with
\((t,s_\nu:\text{all }\nu)=F\) such that
\(D_{2,\nu}\to F[1/s_\nu]\) is smooth by the specified
substitution, with \(x=uG\). These maps agree on common
functions and on the parameter evaluations.
\end{theorem}
\begin{proof}
The ring \(F\) is normal of finite type by the normalization
calculation in \S\ref{fr:tubesec}. Its field is
\(L_0=\operatorname{Frac}U\) by the inverse matrix formula.
The free \(a\)'s make \(c\) independent over \(k(t,x)\).
Thus the substitution gives an embedding
\(\Psi:K_0\hookrightarrow L_0\) with
\(\Psi(\widetilde D)\subset F[1/f]\) by normality.
Use this embedding throughout.

At a prime over \(t\), \(f\) is a unit. Indeed lift the inverse
of \(\sigma(f)\) modulo \(t\) to \(v\in E\), so
\((fv-1)^{b_0}\in V_{b_0}\subset t^{b_0}F\).
Now \(C\in B\) at the residue point, giving some \(h\) a unit.
The formal fibre test gives a unit \(b\).
Take \(w=f^{e_1}\Psi(h)^{e_2}\Psi(b)\in F\), clearing first
powers of \(\Psi(h)\), then powers of \(f\), each time taking
one power extra. Thus \(F_w\) inverts all three factors.
Finitely many such opens cover the special fibre. Testing
on every local ring modulo \(t^{b_0}\) shows
\(\mathfrak a F_w\subseteq(t^{b_0})\), hence \(D_1\subset F_w\).

Let \(X\) be the image of \(U\) localized at \(h,b,u_i u_j\).
It lies in \(F_w\), contains \(1/w\) and the displayed tube
and frame coordinates, and is smooth over \(D_0=D_h[1/b]\).
For every arc in any intermediate algebra in \(L_0\)
containing \(X,D_1\), the formal fibre condition holds modulo
\(t^{b_0}\) by the converse test on the assigned degrees.
Therefore
\[
        |V_{b_0}|=\tau^{b_0},\qquad
        |\mathcal J|=|J|,\qquad |\mathcal K|=|K| .
\]
In \(F_w\) the ideals \(J,K\) are generated by \(\delta,t^M\delta\)
respectively. By Lemma~\ref{fr:carc} the same holds for the
two calligraphic ideals. We use that an ideal with nonzero
principal integral closure in a normal domain equals it:
divide by the generator and apply the equation for one.

Consequently the products
\(\beta\nu=(j_0/\delta)(n_0/(t^M\delta))\) generate one on
\(F_w\). For each product take \(s=w^l\beta\nu\in wF\)
with \(l\) large. Then \(F_s=(F_w)_{\beta\nu}\)
contains \(D_2\), including the inverted ratio \(\beta/\nu\),
by normality.

For the reverse comparison apply the two normalized chart
operations and final localization to \(X\), giving \(Y\).
It is smooth over \(D_2\). At each step flatness embeds
the pulled-back chart in the localization at its denominator
and the pulled-back normalization in the localization by
nonzero old elements. It is finite birational and normal by
\S\ref{fr:csmooth}, hence is the normalization in \(L_0\).
In \(Y\) the three arc equalities instead give
\[
           V_{b_0}Y=(t^{b_0}),\qquad JY=(j_0),\qquad KY=(n_0)
\]
since the chosen generators divide powers of \(t\).
Thus \(\lambda=(\delta/j_0)(t^M\delta/n_0)\) lies in \(Y\).
Inverting it makes both factors units, giving
\(F_s=Y[1/\lambda]\). Indeed the right side contains all the
fractions defining \(F\), their integral closure and
\(1/s=w^{-l}\lambda\). Conversely \(F_s\) contains \(X,D_2\),
hence both normalized charts by normality, and
\(1/\lambda=\beta\nu\). This argument uses only the stated
divisibilities and norm identities for any smooth intermediate
\(X\) with this field and these inclusions. The localization
proves smoothness, and the opens cover the special fibre.
Equality in \(L_0\) gives agreement after joint localization,
and the formulas over \(F[1/f]\) give the prescribed evaluation
on every compatible parameter point.
\end{proof}

\subsection{The invariant fibre and its two ideals}

Write \(\Gamma\) for the group acting by
\[
 (c,t,x)\longmapsto
 \big(\rho(g,s,v)c+(st)^M a_0,\ st,\ xg^{-1}+(st)^M x_0\big).
 \tag{2}\label{fr:jaction}
\]
Here \(g\in\mathrm{GL}_r\), \(s,v\) are units and \(a_0,x_0\)
are translations. By composition this is the vector extension
for \(s^{-M}(\rho(g,s,v)\oplus(g^{-1})^{\mathsf T})\), using
columns for translation vectors. Clearing powers of \(sv\det g\)
gives the polynomial representation convention of
Theorem~\ref{fr:block-equivariant} by injectivity of localization.
The action preserves \(D\), since the linear part preserves
\(I_B\) and the error on its equations is in \((t^M)\).
It lifts to the normalization by smooth change of base.

\begin{lemma}[Two precisions]\ResultNode{Two precisions}\label{fr:jet-near}
Assume \(P=(t)\) on all double charts. For parameter points
whose \((c,t,x)\) are related by \eqref{fr:jaction}, the
formal fibre condition is simultaneous over local rings with
\(t^{b_0}=0\). Over a Hahn ring with \(0<\tau<1\), a fibre
point of parameter \(t\) within distance \(|\lambda|\) of
the first point, for
\[
                    \tau^M\le|\lambda|\le\tau^{b_0-h_0},
\]
gives one of parameter \(st\) within that distance of the
second. All Fitting norms agree after taking the maximum with
\(\tau^M\). In particular both norms of \eqref{fr:jnorm}
are independent of the frame and invariant under \(\Gamma\).
\end{lemma}
\begin{proof}
Modulo \(t^{b_0}\) the errors disappear. Replace the first
frame by
\[
            G_1'=E(s)G_1g^{-1},\qquad
            \ell_1'=\ell_1 v s^{-n_0}.
\]
Its coefficient column is now the second, so
\(\epsilon=G_2(G_1')^{-1}\) is a separable arrow by
Theorem~\ref{fr:cquotient}. Multiplying a row in second
degree \(b\) by \(s^{-b}\) preserves the tables and changes
the shift parameter to \(st\). The resulting row followed
by \(\epsilon^{-1}\) is exactly the second row.
The operations are reversible.

For the arc assertion, write \(O\) for the Hahn ring and
\(P_1\) for the nearby fibre point. Modulo \(\lambda\) its
map \(P_1\sigma\) on \(R\) agrees with the first coefficient
point. Indeed they agree on \(z\) and have the same residues,
so use \'etale uniqueness as in Theorem~\ref{fr:ctube}.
Since \(t^M\in(\lambda)\) we obtain the same arrow as above
modulo \(\lambda\), now with this source. Lift it to \(O\)
with prescribed source \(P_1\sigma\) by smoothness of the
source projection. The two endpoint denominators remain
units. Call the lifted target \(\sigma_2'\) and matrix
\(\epsilon'\).

Twist \(P_1\) in second degree by \(s^{-b}\) to \(P_1'\).
Its relative Fitting norms do not change. Use the universal
grading automorphism with Laurent variable \(S\), changing
the base parameter to \(St\), then specialize \(S=s\) in
the relative differential modules. This commutes with each
axis localization. The row
\(u'=w(P_1')(\epsilon')^{-1}\) agrees with the second row
modulo \(\lambda\). Modulo \(t^{2M}\) the twisted point kills
\(P^m\). Thus \(u'\) gives an algebra point there over
\(\sigma_2'\), with shift value \(st\). Take its unit pair.
The resulting \(E\)-point over \(O\) kills \(V_{2M}\)
modulo \(t^{2M}\), hence \(V_{b_0}\) modulo \(t^{b_0}\),
by the same finite point correspondence. All Newton entries
belong to \(V_N\subseteq V_{2M}\). Consequently
\[
              |H|\le\tau^{2M}\le\tau^{M+h_0}\le\psi\tau^M .
\]
The minimum formula gives an actual fibre point \(P_2\)
agreeing with this row and target modulo \(t^M\), again
using \'etale uniqueness on \(R\). It has the required
distance to the second point. Modulo \(t^M\) the same
\(\epsilon'\) compares \(P_1',P_2\), so
Lemma~\ref{fr:cfit} gives the assertion on every index.

Apply this in both directions to a minimizer, taking
\(|\lambda|\) equal to the clipped minimum. This proves
equality of the two clipped minima. The relative dimension
of either chart is the first index where the nearby Fitting
norm exceeds \(\tau^M\), since \(h_0<M\), and its value
there is \(\psi\). Hence these also agree. Taking the identity
action gives independence on changing charts.
\end{proof}

\begin{theorem}[The ambient model]\ResultNode{The ambient model}\label{fr:jet-action}
The patches of Theorem~\ref{fr:jet-chart} exist with homogeneous
data for the diagonal torus and with the full action
\eqref{fr:jaction} on the normal variety given by their
\(D_2\)'s. It has principal boundary \(t\), complement
\(\operatorname{Spec}k[c,t,x,1/t]\), and a finite chart
presentation as in Theorem~\ref{fr:block-equivariant}.
\end{theorem}
\begin{proof}
Over \(D_h/(t^{b_0})\) take the smooth parameter cover.
The formal fibre upstairs is locally closed by the tables
and the unit conditions. Its pullbacks to the double overlap
agree by Lemma~\ref{fr:jet-near}. Tests on all local rings
detect the subscheme by applying them to its own local rings
in both directions. Descend its schematic closure and the
reduced closed complement in that closure by
\S\ref{fr:csmooth}. Closure commutes with flat base change
by its kernel description on a finite affine cover, and
smooth base change preserves the reduced complement.
Lifting the two ideals gives \(\mathfrak a,\mathfrak b\).
On any overlap after inverting the two chosen second denominators,
the centre ideals agree, even after translating one side by
the universal group point. Indeed pull back both parameter
covers, and test the vanishing of the ideals modulo \(t^{b_0}\)
on all local rings there. The ideals contain \(t^{b_0}\),
so this suffices by faithful flatness. The argument works
for any two pairs realizing the stated fibre test.

Over \(D_1\) pull back the smooth parameter cover and use
the pair opens \(u_i u_j\ne0\) together with \(t\ne0\).
They cover, since residue points over zero are in the formal
fibre. On the pair opens take the integral closures of
\(J,K\), and the unit ideals off \(t=0\). They contain
\(t^{M+h_0+1}\). On all double overlaps their smooth pullbacks
are integrally closed, and their norms agree on all arcs by
\eqref{fr:jnorm} and Lemma~\ref{fr:jet-near}. Thus
Lemma~\ref{fr:carc} and faithful flat descent give integrally
closed ideals \(\mathcal J,\mathcal N\) with the required
norms. The same argument over a joint smooth cover gives
uniqueness and agreement even on translated overlaps:
both projections are smooth since retaining the group variable
makes the change of coordinates an isomorphism. On that
cover the norm inequalities and the arc test give
\[
  t^{h_0}\in\mathcal J,\qquad
  t^M\mathcal J\subseteq\mathcal N\subseteq\mathcal J .
\]
Thus \(\mathcal K=\mathcal N\). The inclusion on the left
uses both terms of \(K=H+t^MJ\) before descent.

Use homogeneous generators at every step. Indeed on a torus
invariant \(h\)-open the closure and reduced complement are
invariant by the same comparison on the group product.
The weight decomposition on invariant affines
\cite[\S3.2.3]{frAT} therefore applies to the ideals, and
successively to homogeneous \(b\)-opens and their normalized
charts. The affine chart lists may be chosen finite, including
\(t^{b_0}\) among the centre generators. Use all chosen \(h,b\)
and the trivial patch off \(t=0\).

The first charts glue as the open of the normalized blowup
where \(t^{b_0}\) generates the transform of the common centre
on the union of denominator opens. This union itself need
not be used as an invariant base. On the product of the group
and any first chart, the translates of the patch denominators
\(p_{h,b}=h^{e+1}b\), \(h^e b\in\widetilde D\), together
with the translated trivial denominator \(t\), generate one.
Test at a geometric point over zero by lifting to the parameter
cover. Its coefficient vector lies in \(B\), hence so does
the translated vector. Over a resulting \(h'\)-open lift
the translated point. By Lemma~\ref{fr:jet-near} it is in
the formal fibre, giving a nonzero \(b'\). This proves the
unit ideal assertion. On each resulting product open the
centre ideals agree and \(t\) changes by a unit. Consequently
the normalized first charts lift the action by smooth base
change, as in the stable blowup construction of
\cite[proof of Proposition 2.5.4(iii)]{glBrionEnv}.

Blow up \(\mathcal J\mathcal K\), normalize and retain the open
of equality of \(t^M\mathcal J\) and \(\mathcal K\) after
extension. On the product chart with generators \(j_0,n_0\)
these generate separately, so this gives precisely the indicated
\(D_2\). The two ideal comparisons lift the action there as well.
All identifications agree on the dense complement of \(t=0\),
hence everywhere by separatedness. This gives a normal separated
variety with the claimed complement and invariant torus charts.
Finally cover each group times source chart by finitely many
principal opens mapping into target charts. For the target equal
to the source the inverse image contains the identity section.
Its closed complement and that section have comaximal ideals.
Include an equation of the former congruent to one on the latter.
This supplies the diagonal open.
\end{proof}

\subsection{Restricting the ideal to the family}

On the tube chart with determinant \(\delta\) write
\[
       I=\operatorname{Fitt}_{d_*}\Omega_{B_*/k[t]},\qquad
       W=\widetilde{B_*[I/\rho_*(\delta)]}
             \ \subseteq B_*[1/(t\rho_*(\delta))],
\]
where \(\rho_*:E\to B_*\) is restriction.

\begin{theorem}[Ideals on the framed and Fitting charts]\ResultNode{Ideals on the framed and Fitting charts}\label{fr:jet-full}
For these data there exists an equivariant resolving ideal
\(\mathcal L\) on the ambient model of Theorem~\ref{fr:jet-action}.
For every such ideal and every \(t^{k_0}\in\mathcal L\), one
exponent \(d\ge1\) gives ideals \(L_F,L_W\) containing
\(t^{k_0d}\) on all the corresponding charts \(F,W\).
The ordinary blowup of \(L_F\) is regular over \(t=0\).
Every arc on either chart admits an ambient chart arc \(y\)
with
\[
              |L_F|=|\mathcal L|_y^d
           \quad\text{or}\quad |L_W|=|\mathcal L|_y^d
\]
respectively. Use \((C+t^Ma,t,uG)\) on \(F\) and
\((v(P_*\sigma,1),t,w(P_*))\) on \(W\) for the universal
coordinates, \(P_*\) the restricted fibre point.
\end{theorem}
\begin{proof}
Theorem~\ref{fr:block-equivariant} applies by
Theorem~\ref{fr:jet-action}, and one exponent \(k_0\) works
on the finite cover since the ideal is admissible. More
generally the same construction of the two families works
for any model with these action charts, the smooth tube cover,
and the same coordinate open off the boundary.

Arcs on ambient charts agreeing in universal coordinates have
the same ideal norm. Their generic maps agree off \(t=0\),
so use separatedness and the stalk of the coherent ideal.
Even uniqueness of centres just for valuation rings of \(K_0\)
suffices. Dominate the common generic local ring by such a
valuation ring, extend the residue valuation induced by the arcs
to its residue field, and compose. This composite dominates both
closed centres by the test of positive value first on the
generic kernel and then on residues. Once the centres coincide,
their maps agree in the fraction field of the Hahn ring.
Moreover two lifts with coordinates related by a group element
over the Hahn ring give equal norms. Indeed at least one chart
equation of the action cover evaluates to a unit. Apply
equivariance there and compare lifts with the same coordinates,
using the inverse element for the reverse inequality.

Choose \(d\) by Lemma~\ref{gl:normal}, so
\(\overline{\mathcal L^d}\) has ordinary blowup equal to
the resolving normalized blowup. On the smooth cover of
Theorem~\ref{fr:jet-chart} extend this ideal. Its pullbacks
are integrally closed, contain \(t^{k_0d}\), and agree on arcs
of overlaps by coherence. Thus Lemma~\ref{fr:carc} glues them
with the unit ideal off \(t=0\), giving \(L_F\). Smooth base
change gives regularity of its blowup. An arc uses any open
containing its closed point, giving the required lift.

The map \(F\to W\) at \(G=1,\ell=1,a=0\) exists even without
dominance. Indeed the restricted ratios of \(V_{b_0}\) are
integral, \(J\) maps to \(I\) as an extended ideal, the
determinant generates \(IW\) and divides \(t^{h_0}\), and
\(H\) maps into \((t^N)\). Evaluate first in the displayed
localization, then use normality to return the integral elements
to \(W\). Take \(L_W=L_FW\). The unit \(\sigma(f)\) and the
identity frame give precisely the stated lift. Empty charts
use the unit ideal.
\end{proof}

\begin{lemma}[The support of a parameter]\ResultNode{The support of a parameter}\label{fr:jet-square}
An isomorphism of Noetherian local rings modulo the squares
of corresponding nonunit parameters, identifying the parameters
and with equal dimensions before quotient, detects regularity
with simple normal crossings support of the parameter. This
property also descends at a section of a localized polynomial
extension.
\end{lemma}
\begin{proof}
The quotient retains the cotangent space, so detects regularity.
In a regular local ring the minimal primes over a nonzero
parameter must give independent lines in that space. This
criterion suffices since an element of a height-one prime
with nonzero linear part generates a prime of height one,
hence the same prime. All these primes and images are visible
modulo the square. A zero element fails the test. At a section
subtract the chosen coordinate values. The cotangent space
acquires a free summand, dimension increases correspondingly,
and the minimal primes extend with the same images in the old
summand. This also covers a Laurent variable evaluated at one.
\end{proof}

The first quotient alone does not detect the assertion.
At the origins of \(k[x,y]\) with \(t=xy\) and
\(k[x,y,z]/(xy-z^2)\) with \(t=z\), the quotients coincide,
but the second ambient ring has embedding dimension three.

\begin{theorem}[What the arc lifts determine]\ResultNode{What the arc lifts determine}\label{fr:jet-regular}
For the fixed data of Theorem~\ref{fr:jet-full}, take any
\(L_W\) with the asserted lifts and norms. Then
\[
                  J_W=\overline{L_W+(t^{k_0d})}
\]
is independent of the choice. It equals \(\overline{L_W}\)
near \(t=0\), globally if \(L_W\) contains that power.
Its ordinary blowup is regular with simple crossings support of
\(t\) above zero and agrees there, on a neighbourhood, with
the normalized blowup of \(L_W\). The regularity assertion
alone requires only the two lifting assertions, containment
and regularity on the framed charts and the stated coherence
and equivariance of the ambient norms.
\end{theorem}
\begin{proof}
The norm of \(L_W\) is at least \(|t|^{k_0d}\) by the lift.
Thus \(J_W\) has the same norm, independent of the lift by
coherence. Both equality assertions follow at once from
Lemma~\ref{fr:carc}, spreading the comparison over \(1+tW\)
by clearing finitely many denominators.

Put \(W'=W[Z,G,\ell,a,1/(\ell\det G)]\) with \(Z\) the
normal displacement coordinates of Theorem~\ref{fr:ctube}.
That theorem identifies the \(t\)-adic completions of \(F,W'\),
by extending the isomorphisms at each finite level. Transfer
\(L_F\) to \(L'\) on \(W'\) by inverse image from the common
quotient modulo \(t^{k_0d}\), taking the unit ideal at exponent
zero. Their completions agree. Flat base change and the square
test of \S\ref{fr:cdil} give regularity above zero of the
ordinary blowup of \(L'\).

An arc on \(W'\) gives one on \(F\) by completion. Its \(u,z\)
agree modulo \(t^M\) with the values at \(P_*\) by the shift
formula. The coefficient points on \(R\) therefore agree to
that order by \'etale uniqueness, in particular both invert
\(f\). The two lifts to the ambient charts are related by
\eqref{fr:jaction}. Take \(g=G^{-1},s=1,v=\ell\), obtaining
the right frame and row up to errors in \((t^M)\). Divide
those errors by \(t^M\) to supply the translations. Thus on
all arcs
\[
               |L'|=|L_F|=|L_WW'|=|J_WW'|.
\]
The arc criterion and smooth base change give
\(\overline{L'}=J_WW'\).

The ordinary blowup of \(L'\) is normal, by regularity above
zero and normality off it. Passing to the integral closure
gives a finite map of blowups, as in the proof of
Proposition~\ref{fr:carcuniform}, an isomorphism off \(t=0\)
which is dense on both sides by regularity of \(t\) on the
ratio rings. Thus this finite map is an isomorphism. Descend
regularity for the ordinary blowup of \(J_W\) by the smooth
faithfully flat extension to \(W'\). Near zero the same finite
map argument with normal source now identifies that blowup
with the normalization of the blowup of \(L_W\).

For the support assertion even an arbitrary framed ideal
satisfying the lifts, power containment and regularity gives
simple crossings above zero. On each smooth cover open its
norm agrees with that of the pulled-back power of \(\mathcal L\)
by coherence. The compatible parameter point exists by the
unit test for \(f\) in Theorem~\ref{fr:jet-chart}. Hence the
closures agree by the arc criterion. Its normalized blowup
is therefore the smooth pullback of the ambient resolution,
with simple crossings, and normalization changes nothing
at the regular points above zero. Transfer the assertion to
the blowup over \(W'\) by Lemma~\ref{fr:jet-square}, since
the completed comparison preserves the square quotient and
\(t\) is regular. Descend along the section with identity frame,
unit scalar and all other coordinates zero.
\end{proof}

For a given reference \(L_0\) on a nonempty \(W\) supplied
by Theorem~\ref{fr:jet-full}, the assertion on a proposed ideal
is testable by finite equations. Use \(B,Q,a\) of
Proposition~\ref{fr:carcuniform} with \(J=L_0\).
Its lift and norm condition on just the ordinary arcs of
\(t\)-order from \(1\) to \(B\) is equivalent by coherence
to equality of orders there, hence to equality on jets through
\(\max(B,QaB)\) of those orders. Either condition gives equal
closures near zero. Every boundary arc factors through this
open, so inherits the same lift, and the ordinary blowup of the
closed ideal has the asserted regularity.

\begin{lemma}[Comparison on a principal open]\ResultNode{Comparison on a principal open}\label{fr:jet-localize}
Suppose on an arbitrary double chart \(B'\) the orthogonal
degree-zero idempotents \(e_D\) sum to one and give relative
dimension \(D\) off \(t=0\) on each summand. For
\[
              I_{\rm wt}=\sum_D e_D\,t
                        \operatorname{Fitt}_D\Omega_{B'/k[t]},
\]
every point above zero of any normalized blowup chart of
\(I_{\rm wt}\) has a principal neighbourhood identified over
\(Q,t\) with a principal open of a chart \(W\) above.
\end{lemma}
\begin{proof}
Choose a pure pair of basis units at the residue point by
\S\ref{fr:cjet}. Localizing each of \(B',B_*\) at the other
pair gives the same ring, with the same shift parameter.
Here each nonempty summand meets \(t\ne0\) by regularity of
\(t\). Thus only \(D=d_*\) occurs, and \(I_{\rm wt}=tI\).
Divide the chosen denominator by \(t\), getting \(j\in I\).
Cancellation identifies the normalized chart with the
\(I\)-chart at \(j\). There \(j\) generates \(I\) and divides
\(t^{h_0}\). By Lemma~\ref{fr:cconormal} the determinants
generate \(I\) up to terms divisible by \(t^{h_0+1}\).
After division by \(j\) those terms vanish on the special
fibre, so some \(\rho_*(\delta)/j\) is a unit at our point.
Invert it and the reciprocal on the other chart. Normalization
commutes with the common localization, and clearing the last
denominator and multiplying by the first makes this a single
principal open on each side.
\end{proof}
\sectionbreakifneeded
\section{A local centre invariant under smooth maps}\label{fr:localsmooth}

Let \(k\) be perfect of characteristic \(p>0\). Consider a rule
giving on each reduced separated \(k\)-scheme of finite type
\(W\) a tower of ordinary blowups of fixed length, with stages
and centre ideals pulled back under smooth maps. Suppose the
stages are isomorphic over the regular locus with dense inverse
image. Write \(X(W)\) for the last stage and \(P\) for the
ideal of the reduced image in \(W\) of its singular locus. This
image is closed by properness.

\begin{theorem}\ResultNode{Theorem}\label{fr:canonical-chain}
Let \(w\) be a generic point of this image. After an affine
\'etale neighbourhood inducing an isomorphism on the image near
\(w\), continue to denote the base and point by \(W,w\). Write
\[
 S=\operatorname{Spec}\mathcal O_{W,w},\qquad
 X=X(W)\times_W S,\qquad E=P\mathcal O_X .
\]
There is an ideal on \(X\), unit off the closed fibre, whose
ordinary blowup is regular. The ideal is invariant in the following
sense. For every pair of smooth maps \(Y\rightrightarrows W\)
taking the same generic point \(y\) of the corresponding singular
image to \(w\), its two extensions to
\(X(Y)\times_Y\operatorname{Spec}\mathcal O_{Y,y}\) coincide.
\end{theorem}

Here \(X\) is regular off the closed fibre since all strict
generalizations of \(w\) miss the image. Moreover \(P\) pulls
back under every smooth map. Indeed the singular locus pulls
back set-theoretically by \S\ref{fr:csmooth}, nonempty fibres
remain nonempty, and a smooth algebra over a reduced ring is
reduced. In particular \(E\) is invariant. We construct the
ideal by keeping track of two distinct comparisons on the
same normalized models. Only the final passage to an ordinary
blowup takes place on the possibly nonnormal \(X\).

\subsection{A common representative of the preceding tower}

\begin{lemma}[Composition]\ResultNode{Composition}\label{fr:canonical-compose}
Let \(f:H\to W\) be the ordinary blowup of \(B\), or, over an
excellent normal Noetherian base, its normalization. Take
\(W\) reduced Noetherian and \(B\) and an ideal \(U\) of \(H\)
unit at every respective generic point. With
\(L=B\mathcal O_H\), set
\[
 C_j=\ker(\mathcal O_W\longrightarrow
                f_*(\mathcal O_H/L^j U)).
\]
Formation commutes with flat change for every \(j\ge0\).
For \(j\gg0\), the blowup of \(U\) over \(H\) is that of
\(C_j\) over \(W\), both taken in the chosen convention.
In the normalized case \(C_j=f_*(L^j U)\) for all \(j\).
\end{lemma}
\begin{proof}
Use flat base change \cite[Tag \stacks{02KH}]{Stacks}. In
the normalized case \(f_*\mathcal O_H=\mathcal O_W\) by
coherence and generic density, and \(L\) is relatively ample
by finiteness of normalization. In the ordinary case use the
embedding given by local generators of \(B\). In high degree
all sections of \(L^j\) over an affine of \(W\) are restrictions
of forms, by Serre vanishing for the ideal of the embedding.
Thus they come from \(B^j\) inside \(f_*\mathcal O_H\), where
\(\mathcal O_W\) embeds by reducedness and generic density.
Hence again \(C_j=f_*(L^jU)\) in high degree.

In either case for large \(j\),
\[
                   C_j=B C_{j-1},\qquad C_j\mathcal O_H=L^j U.
\]
Use generation and vanishing
\cite[Tags \stacks{01Q3}, \stacks{01XO}]{Stacks}
for \(U\) and for \(U\) tensored with the locally split kernel
of a free presentation of \(L\) by generators of \(B\), twisting
the latter by \(L^{j-1}\). Take a common bound on a finite cover.
The identities give maps both ways by the universal properties.
Indeed a product generating an invertible ideal locally has a
generating product of generators, by reduction modulo the maximal
ideal. Its factors are regular, so cancellation gives invertibility
of each ideal. Thus principalizing \(C_j\) principalizes \(B\)
and then \(U\), and conversely. All lifts in the normalized case
come from normality and dominance on components. The maps are
inverse by generic density and separatedness.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{fr:tower-old}
On affine \(W=\operatorname{Spec}A\), the last stage is the
ordinary blowup of an ideal \(\mathfrak a\) unit at all generic
points, with equal extensions by any two smooth maps from an
affine variety.
\end{corollary}
\begin{proof}
Iterate the ordinary formula from the unit ideal. The centres
are generically unit by the dense isomorphism hypothesis. At
each step the two identifications of the preceding blowup over
the source agree by generic density, so the next centres agree.
Flat compatibility at the single chosen exponent gives the
conclusion. The choice persists after smooth affine change.
\end{proof}

\subsection{Two Laurent variables on the first model}

Shrink about \(w\) to remove the components of \(W\) and of
the image missing \(w\), and make \(A/P\) a smooth domain with
\'etale coordinates. This uses perfection at the generic point.
In the notation of Lemma~\ref{fr:cbirees} take
\[
 C=\mathfrak aP,\qquad \mathfrak b=C^2P,\qquad
 M_1=\operatorname{Bl}_{\mathfrak b}^{\nu} W .
\]
Here and below \(\nu\) as a superscript means normalization.

\begin{lemma}\ResultNode{Lemma}\label{fr:tower-pair}
The union \(\mathcal T\subset\operatorname{Spec}Q\) of the
double charts is a split two-torus torsor over \(M_1\).
Both \(\mathfrak a\) and \(P\) are invertible on \(M_1\).
On \(\mathcal T\) the parameter \(t=X/Y\) generates \(P\),
where \(X,Y\) in this formula are the grading variables.
\end{lemma}
\begin{proof}
Choose a non-zero-divisor \(z\in C\) by prime avoidance.
Its powers on each component are distinct since \(z\) vanishes
at \(w\). Thus in any intermediate ring between \(A\) and its
total quotient ring \(K\), every finitely generated ideal
containing a power of \(z\) has generators regular in \(K\).
Retain this power and add higher powers to the other generators,
avoiding the finitely many bad choices.

Use regular product generators \(c,c'\) of \(C,CP\) formed
from such lists for \(\mathfrak a,P\). Changing one factor
in a ratio proves the assertion about invertibility on
the \(cc'\)-chart. In fact
\[
 Q[1/(cXc'Y)]=
 \widetilde{A[\mathfrak b/(cc')]}[(cX)^{\pm1},(c'Y)^{\pm1}]
\]
with tilde denoting normalization in \(K\). The two units of
independent degrees give Laurent variables over the degree-zero
ring. The latter is normal by intersection with \(K\), contains
the ordinary ratio ring and is integral over it. Indeed complete
the numerator and denominator to degree \((j,j)\) and divide
the equation of dependence over \(\mathfrak b^j\) by the
corresponding powers of \((cc')^j\). These opens cover by
homogeneous dependence on the two axes. The changes of Laurent
variables are by ratios of denominators which are units on
the base overlap since their product is a unit there. Finally
\(t=(c'/c)(cX)/(c'Y)\), with \(c'/c\) generating \(P\).
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:tower-setup}\label{fr:tower-jets}
After the indicated \'etale neighbourhood and shrinking,
\(\mathcal T\) admits the data of \S\ref{fr:jet-section},
with common exponents for every pair of pure basis vectors.
\end{proposition}
\begin{proof}
On the components over components of dimension \(d\) of \(W\)
the relative rank off \(t=0\) is \(D=d+1\), since \(t\)
replaces one Laurent coordinate there and the remaining base
is the normalized blowup of \(\mathfrak a\), smooth there.
The component idempotents of \(K\) belong to \(Q_{00}\).
Choose common \(h,h_3\) such that on these summands
\[
 t^h\in \operatorname{Fitt}_D\Omega_{\mathcal T/k[t]},
 \qquad t^{h_3}H_1(L_{\mathcal T/k[t]})=0 .
\]
This uses coherence on a finite cover and smoothness off
zero. The bounds persist on opens and after \'etale change
by Lemma~\ref{fr:cbirees}. Indeed the first cotangent homology
is the kernel in the conormal presentation. An \'etale chart
adds equations mapping isomorphically to the new differential
summands. The old conormal module base changes by flatness
on the lifted \'etale chart over the square thickening,
so cancelling the added summands proves compatibility.

Take \(b_0=M\ge 3h+h_3+2\), \(m=2M\le q=p^e\),
\(N\ge4M+2h\). Use \S\ref{fr:cjet} to lift \(R=(A/P)^q\)
by \(\sigma\). The coordinates downstairs give \'etale
coordinates on \(R\) by taking powers, using perfection.
Choose a presentation bound \(n\ge1\) also bounding all the
\(D\). Choose the jet basis separately in the dimension
summands, inverting a single \(\sigma(g)\) for \(g\ne0\)
in \(R\). This localizes the tables, the coefficient algebra
and the presentation, preserving the bound. Its length \(r\)
is at least \(n\), since the first pure pieces through \(n\)
survive modulo \(P^m\) by Nakayama at \(P\).

Every resulting pure pair chart if nonempty has a single
dimension, and the map of \S\ref{fr:jet-section} is surjective
modulo \(t\). Indeed \(P=(t)\), the basis generates through
the presentation bound with coefficients lifted by \(\sigma\),
and we have inverted the pair on both sides. The same generation
gives a unit pair at every residue point over zero. Empty charts
can be assigned rank zero.

Apply Proposition~\ref{fr:cgroup} to the equations expressing
isomorphism of the finite tables preserving unit, degrees and
shift. The total-degree diagonal gives arrows and the second
degree diagonal commutes with all matrices, also on the smooth
subgroupoid. Use Lemma~\ref{fr:corbits} and
Theorem~\ref{fr:cquotient}, then invert \(\sigma(f)\). Every
prime used in taking the separable part misses the two
denominators by dominance, so their intersection localizes to
the same test on the new open. All the choices now hold on
one neighbourhood.
\end{proof}

\subsection{Comparison of the two remaining ideals}

\begin{lemma}\ResultNode{Lemma}\label{fr:jet-second}
The ideal \(t\operatorname{Fitt}_D\Omega_{\mathcal T/k[t]}\)
on the indicated summands descends to an ideal \(U\) on \(M_1\)
with
\[
                P^{h+1}\mathcal O_{M_1}\subset U
                     \subset P\mathcal O_{M_1}.
\]
Its two extensions to the common first model for any smooth pair
coincide.
\end{lemma}
\begin{proof}
The formula is intrinsic. For the successive Fitting ideals
\(F_i\) it equals
\[
            t\bigl(F_0+\sum_{i\ge0}
                     (\operatorname{Ann}F_i\cap F_{i+1})\bigr)
\]
since on each domain component \(F_i\ne0\) exactly from \(D\)
on. It is homogeneous since \(dt=0\) is a homogeneous relation.
Every homogeneous term is a Laurent unit times its coefficient,
so the degree-zero ideals give descent and the bounds follow.
The two torsors after smooth change agree by
Lemma~\ref{fr:cbirees} and equality of the extended
\(\mathfrak a,P\). Smooth change locally adds a free summand
of the relative rank to the pulled back differential module,
by \'etale coordinates. The shift in the Fitting index is the
same rank, giving the assertion.
\end{proof}

Use \(M_2=\operatorname{Bl}_U^\nu M_1\), with pulled back
torsor \(\mathcal T_2\), itself the normalized blowup of the
displayed ideal upstairs. Fix one ambient ideal \(\mathcal L\)
and powers \(k_0,d\) from Theorem~\ref{fr:jet-full}. On an arc
\(\xi\) of the torsor put
\[
 s=\xi\sigma,\quad T=\xi(t),\quad x=(\xi(w_i))_i,\quad
                   (c,T,x)=(v(s,1),T,x).
\]
Use the latter triple to evaluate \(\mathcal L\) on any
ambient lift, writing \(\lambda(s,T,x)\) for the norm.

\begin{lemma}\ResultNode{Lemma}\label{fr:jet-orbit}
On liftable triples \(\lambda\) is well defined and unchanged
by the following comparisons.
\begin{enumerate}
\item Multiply entries of \(x\) of degree \((i,j)\) by
\(a^ib^j\), and \(T\) by \(a/b\), for any units of the arc ring.
\item Compare \((s,T,x)\) with \((s',T,x')\) given a separable
arrow \(B:s\to s''\) with
\(s''\equiv s'\), \(x\equiv x'B\) modulo \(T^m\).
\end{enumerate}
\end{lemma}
\begin{proof}
By Theorem~\ref{fr:jet-full} one need only realize the changes
by \eqref{fr:jaction}. In the first case put \(u=a/b\),
\(g^{-1}=D_{\rm tot}(a)E(u^{-1})\), using the total-degree
diagonal. As this diagonal gives an arrow,
\[
 \rho(g,1,1)v(s,1)=v(s,g^{-1})=
   \alpha u^{-n_0}\rho(1,u^{-1},1)v(s,1)
\]
for a unit \(\alpha\) by Theorem~\ref{fr:cquotient}.
The scalar \(\alpha^{-1}u^{n_0}\) therefore fixes the column
and the row changes as required. In the second case start
from the primed data with \(g=B^{-1}\), \(u=1\). As
\(v(s'',B)=\alpha v(s,1)\) for a unit \(\alpha\), scalar
\(\alpha^{-1}\) gives the prescribed column modulo \(T^m\).
The row is \(x'B\). Both errors are removable by the two
translations since \(m\ge M\).
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{fr:jet-third}
Every such arc on \(\mathcal T_2\) admits an ambient lift.
There is an integrally closed ideal \(V\) on \(M_2\) containing
\(P^{k_0d}\mathcal O_{M_2}\) such that
\[
                    |V|_\xi=\lambda(s,T,x)^d.
\]
Its ordinary and normalized blowups agree and are regular,
with simple crossings support of \(P\).
\end{theorem}
\begin{proof}
By Lemma~\ref{fr:jet-localize} near each point over zero use
a Fitting chart of the selected pure pairs with its ideal from
Theorem~\ref{fr:jet-regular}. These supply the lifts and formula,
since each arc lies in the chart of its closed centre. They
glue with one another by Lemmas~\ref{fr:jet-orbit} and
\ref{fr:carc}. Indeed \(t\) is regular, the ideals integrally
closed and the same parameter power lies in each. Glue to
the unit ideal on \(t\ne0\). The formula on arcs is invariant
under the torus by the first comparison. On
\(\mathcal T_2\times_{M_2}\mathcal T_2\), both projections
are smooth, and \(t\) changes by a unit. Hence the two ideals
are integrally closed with equal norms and again agree by
Lemma~\ref{fr:carc}. Descend by \S\ref{fr:csmooth}, including
containment and integral closedness, since equations extend
upstairs and membership descends. The asserted blowup equality
and regularity hold upstairs by Theorem~\ref{fr:jet-regular}
and smoothness off zero, so descend as well. For crossings
use a section of the trivialized torus and Lemma~\ref{fr:jet-square}.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:jet-common}
For every smooth pair in Theorem~\ref{fr:canonical-chain}
the two extensions of \(V\) coincide over a neighbourhood of
\(y\) on the common second model.
\end{lemma}
\begin{proof}
Write \(Y=\operatorname{Spec}A'\) locally, \(J=PA'\).
The smooth dimensions agree at \(y\). Indeed on the smooth
pullbacks of the reduced image this point is generic in a
component of each fibre at \(w\), so both dimensions are
\(\operatorname{trdeg}_k k(y)-\operatorname{trdeg}_k k(w)\).
If positive then \(k(y)\) is infinite. Use
Lemma~\ref{fr:ctwisted} to take common coordinates \(\beta\),
with \(D'=(A'/J)^q[\bar\beta]\) and a single
\(\gamma:D'\to A'/J^m\). Write \(\alpha_i:R\to D'\)
for the two maps. For each degree \(\mu\) in range, the
common piece on the changed base satisfies
\[
        Q'_\mu/J^m Q'_\mu
          =(Q_\mu/P^mQ_\mu)\otimes_{R,\alpha_i}D'
                         \qquad (i=1,2)
\]
by Lemmas~\ref{fr:cbirees} and \ref{fr:ctwisted}.
Thus the two bases are related by a matrix \(B_0\) over
\(D'\), the first row of basis elements being the second
times \(B_0\). This is an arrow from \(\alpha_1\) to
\(\alpha_2\), since all operations are induced by the common
graded algebra with shift.

Evaluate on any arc on the common second torsor, with data
\(s_i,T,x_i\). The map on \(A'\) modulo \(T^m\) factors
through \(A'/J^m\). Composing with \(\gamma\) gives both
\(s_i\) on the respective copies of \(R\) modulo \(T^m\)
and gives \(x_1=x_2B_0\) there, since the error in each
homogeneous piece belongs to \(J^mQ'_\mu\). Apply the arrow
lifting assertion following Lemma~\ref{fr:ctwisted}. Indeed
both structures on \(D'\) are \'etale over \(R[Z]\), hence
test the separable part. Lift with exact source \(s_1\) and
exact values of \(\beta\). The Hahn ring is \(T\)-complete
as compatible truncations give a support well ordered below
every finite bound. We obtain an arrow with target congruent
to \(s_2\) and matrix congruent to the evaluated \(B_0\)
modulo \(T^m\), still inverting \(f\).

Now Lemma~\ref{fr:jet-orbit} gives equality of the norms.
The two extended ideals are integrally closed by smoothness,
and each contains the required parameter power. Use
Lemma~\ref{fr:carc} upstairs and faithful flatness to finish.
\end{proof}

\paragraph{The chart formulation.}\label{fr:jet-chain}\label{fr:canonical-charts}
The three normalized blowups of \(\mathfrak b,U,V\) may
equivalently be specified by lists in \(K\). At each step use
regular denominators as in Lemma~\ref{fr:tower-pair}, since the
subsequent ideals contain powers of \(P\). Each chart ring is
the normalization in \(K\) of the previous ring with all ratios
to the chosen generator adjoined. The ring on an intersection
of two such affine charts at the same stage is their generated
\(A\)-algebra in \(K\). Indeed the diagonal makes the intersection
closed in the product, and restriction to all generic points is
injective. Thus equality of spans in the generated algebra is
exactly the gluing condition.

For a smooth pair the same test applies to the two covers of
the common first model and then to the second after restricting
to the neighbourhood of agreement. Flatness preserves regular
denominators and all source generic points lie over generic
points, so one uses the two maps to the total ring of fractions
of \(A'\). Equality after localization at \(y\) suffices.
Clear denominators in the finite expressions for each list
in the opposite span, including factors killing relations
vanishing after localization. One element outside the prime
of \(y\) then carries each span into the other on every
intersection, and one principal neighbourhood works for the
pair. Conversely such tests suffice to identify the centres
and then their normalized blowups successively.

\subsection{Cancellation on the normalization}

\begin{lemma}\ResultNode{Lemma}\label{fr:canonical-first}
Suppose the normalization \(\nu:N\to X\) is the localization
of the normalized blowup of a generically unit \(\mathfrak a\)
with the pair property of Corollary~\ref{fr:tower-old}.
Let \(A_*=\mathfrak a\mathcal O_N\) and
\(K'=A_*^n K_0\), \(K_0\) unit off the closed fibre.
Suppose \(Z=\operatorname{Bl}_{K'}^\nu N\) regular with
\(E\mathcal O_Z\) invertible. If every contraction of \(E^sK'\)
to \(X\), \(s\ge0\), is invariant, then \(Z\) is the ordinary
blowup of an invariant ideal unit off the closed fibre.
\end{lemma}
\begin{proof}
Since \(X\) is regular away from the closed fibre, some
\(s\ge1\) satisfies
\(E^s\nu_*\mathcal O_N\subset\mathcal O_X\) by finiteness
and coherence. Thus for any ideal \(D\) on \(N\),
\(\nu_*(E^sD)\) is an ideal extending to \(E^sD\). If
generically unit, its ordinary blowup agrees with that on
\(N\), by \cite[Lemmas 7.4 and 7.6]{frBS}. Indeed use the
fractional ideals \(\mathcal O_N,\nu_*(E^sD)\). Taking the
colon of the latter by \(\nu_*\mathcal O_N\) leaves it
unchanged because it is already a module over the normalization.

On the common changed normalization the two extensions of
\(E^sK'\) agree by this observation and the hypothesis on
contractions. Cancel the common invertible factor \(A_*^n\),
so the extensions of \(L=E^sK_0\) agree. Its normalized
blowup is \(Z\). In fact the invertible factor \(A_*^n\)
does not affect the blowup of \(K_0\), and \(E\) becomes
invertible on \(Z\). Conversely principalizing the product
principalizes each factor, giving inverse maps as in
Lemma~\ref{fr:canonical-compose}. By Lemma~\ref{gl:normal}
take \(d\) so the ordinary blowup of \(D=\overline{L^d}\)
is \(Z\). Multiplying \(D\) by \(E^s\) again leaves that
ordinary blowup unchanged by the same product argument.
Take \(\nu_*(E^sD)\). It has the asserted blowup and support,
and is invariant since integral closure commutes with smooth
change and localization, and finite direct image with flat
change.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{fr:canonical-chain}]\SeparateProof{fr:canonical-chain}
We give the calculation also for chart data as above with
\(\mathfrak b\subset P\), \(\mathfrak b\subset
\overline{\mathfrak a^a}\), integral closures equal off \(P\),
and \(\mathfrak a\) invertible on \(M_1\). We require
\(\mathfrak b\) to have the same smooth pair property,
\(U,V\) to contain powers of \(P\), and the final model to
be regular with \(P\) invertible over \(S\). Our construction
has \(a=2\).

Work first over \(W\). Write \(N_*\) for the normalization
of \(X(W)\), \(A_*=\mathfrak a\mathcal O_{N_*}\).
Invertibility gives \(f:M_1\to N_*\), identifying \(M_1\)
with the normalized blowup there of
\(B=\mathfrak b\mathcal O_{N_*}\), by the two universal maps.
Then \(B=A_*^aB_0\) with \(B_0\) an ideal unit off \(P\).
Indeed divide a monic equation of dependence by powers of
a local generator of \(A_*^a\) and use normality. Off \(P\)
the reverse dependence gives \(1\) integral over \(B_0\),
hence \(B_0=1\).

For \(j\) and then \(j'\) large apply Lemma~\ref{fr:canonical-compose}
first to \(f\), then to \(f_2:M_2\to N_*\), giving ideals
\[
 \begin{aligned}
 K_1&=f_*((B\mathcal O_{M_1})^j U)=A_*^{aj}H_1,\\
 K'&=f_{2*}((K_1\mathcal O_{M_2})^{j'}V)
                                 =A_*^{ajj'}K_0 .
 \end{aligned}
\]
Both residual ideals are unit off \(P\) by factoring out the
invertible powers in the direct images. After the two changes
localized at \(y\), the morphisms coincide by generic density,
and all ideals in the two formulae agree successively by flat
compatibility. Thus every contraction of \(E^sK'\) after
restriction to \(S\) is invariant, by the kernel formula for
contraction under a finite map. The third normalized blowup
restricted to \(S\) satisfies the remaining hypotheses of
Lemma~\ref{fr:canonical-first}, proving the theorem.
\end{proof}

\paragraph{Which scheme is obtained by blowing up the conductor?}
The finite comparison just used involves a power supported on
the nonnormal locus or a larger closed set. For the conductor
itself the conclusion of the quoted restatement of Shinagawa's
theorem \cite[Theorem 1.5, p.~2]{frBS} should read
\(\operatorname{Bl}_{I}X\simeq\widetilde X\), with \(I\)
the conductor. Indeed for \(k[t^2,t^3]\) the conductor cuts
out a reduced point, so normal flatness holds. The charts
are \(k[t]\) and \(k[t,t^{-1}]\), giving the normalization.

\begin{proposition}\ResultNode{Proposition}\label{fr:conductor}
The corrected formula holds for reduced Noetherian \(X\) with
finite normalization, normally flat along the conductor subscheme
of pure codimension one.
\end{proposition}
\begin{proof}
At a point of the centre compare with a minimal prime of \(I\)
below it. Each \(I^j/I^{j+1}\) is locally free on the centre
so has the same rank at both points. In the one-dimensional
local ring \(R\) at the latter prime write \(J=IR\) and
choose regular \(a\in J\) by clearing denominators of the finite
normalization. Then
\[
 \ell(J^j/J^{j+1})\le\ell(J^j/aJ^j)=\ell(R/aR)
\]
by multiplication by \(a\) on \(J^j\subset R\), since the
kernel and cokernel on \(R/J^j\) have equal length. Thus
the ranks are bounded independently of \(j\), so the fibre
algebra of the blowup has bounded dimensions in each degree.
Each standard chart of the fibre is a direct limit of these
spaces, hence finite dimensional. The proper blowup is finite
\cite[Tag \stacks{02LS}]{Stacks}. It agrees with the blowup
on the normalization by \cite[Lemma 7.6]{frBS} as above.
This is a finite birational morphism to a normal scheme,
hence an isomorphism by reducedness and generic density.
\end{proof}
\sectionbreakifneeded
\section{Retaining the names of the divisors}\label{gl:colours}

At a crossing the two local branches of the exceptional set
might have come from a single labelled divisor. Keeping the
support alone would lose the data needed to distinguish this
case. We shall give each label a variable. The exponents of
that variable will recover a local equation of the divisor
after the jet construction. There is a cost to using this
description. Taking degree zero in a regular algebra need
not preserve regularity. The particular exponents
\(0,1,3,4\) leave just a parity problem.

Work over a perfect field \(k\) of positive characteristic.
Fix a smooth variety, finitely many ordered nowhere dense
closed sets whose reduced ideals at any point are generated,
when proper, by distinct members of a regular system of
parameters, and an ideal \(I\) with zero set in their union
\(\Delta\). Allow empty sets. On a succession of ordinary
blowups retain the strict transforms, taking the closure from
the complement of the centre, and give the inverse image of
the centre fresh labels covering it. Call these sets the
colours. All centres will lie over \(\Delta\).

A point is resolved if the local ring is regular, the colours
satisfy the same parameter condition and the extension of \(I\)
is invertible with zero set in their union near the point.
Our maps are smooth and pull back every initial label and the
ideal. We have to choose a centre compatible with every such
map, including maps between inputs of different dimensions.

\begin{lemma}\ResultNode{Lemma}\label{gl:colouropen}
On a proper stage compatible with these maps, the image of
the unresolved locus is closed. Its reduced ideal commutes
with pullback.
\end{lemma}
\begin{proof}
On the regular locus spread out each local equation and the
equalities of ideals. Support containment is a power
containment. The regular locus is smooth over \(k\), and
independence of the equations there can be tested on their
differentials along the intersection. Indeed the residue
field is separably generated, so the cotangent sequence is
left exact by dimension. Apply this test to each subset
along its intersection. This gives openness of resolution.

Regularity is equivalent at corresponding points by
\S\ref{fr:csmooth}. Smooth pullback preserves reducedness,
and flat local extension preserves the number of generators
and reflects invertibility. The map on cotangent spaces after
residue extension is injective, as is seen in local \'etale
coordinates for the smooth map. This proves equivalence of
resolution at corresponding points. Properness gives closedness.
A nonempty fibre stays nonempty under field extension, and
the same reducedness assertion now applies to the image.
\end{proof}

\subsection{Keeping the old model off the unresolved image}

Suppose our rule so far changes nothing off the initial
unresolved locus. If it has positive length, require the
first centre to have the whole of that locus as support.
Let \(X\) be the present stage, reduced with dense inverse
image of the complement of \(\Delta\). Near a generic point
\(w\) of the current unresolved image shrink the original
variety to \(\operatorname{Spec} A\), integral with that
image defined by a prime \(P\). Write \(K=\operatorname{Frac} A\).
A pair of maps will mean two smooth maps of inputs from the
same affine input to this neighbourhood. An ideal on the
base is compatible if its two extensions agree for every pair.

\begin{lemma}\ResultNode{Lemma}\label{gl:colourideals}
There are compatible nonzero ideals \(a,b,d_D\) on the base,
one \(d_D\) for each colour, and an even \(d\ge0\), with
the following properties. The normalization \(f:N\to
\operatorname{Spec} A\) of the current model is the normalized
blowup of \(a\). For \(L=a\gO_N\) and the reduced ideal
\(J_D\) of the inverse image of the colour,
\[
       d_D\gO_N=L^d J_D,\qquad
       a^nP^e\subset b\subset\overline{a^nP}
\]
for suitable \(n,e>0\). The ideal \(a\) is a factor of \(b\).
On the normalized blowup of \(b\) all \(a,P,I,d_D\)
are invertible. Off \(V(P)\) this is still \(N\), smooth
with the nonunit \(J_D\) given by distinct parameters.
\end{lemma}
\begin{proof}
Apply the construction of the old centre in
Corollary~\ref{fr:tower-old} to the rule. It uses only compatibility
for the pairs under consideration and the dense isomorphism,
so gives \(a\). Since \(A\) is normal, \(f_*\gO_N=\gO_{\operatorname{Spec} A}\).
Put \(d_D=f_*(L^d J_D)\) for a common large even \(d\).
Relative generation gives the first equality. Smooth change
preserves the normalization and each reduced inverse image,
so flat base change gives compatibility.

The ideal which removes the remaining failures of invertibility
without disturbing the resolved fibres is
\[
      T=P\gO_N\cdot \tau(I\gO_N)\prod_D\tau(J_D).
\]
Indeed Lemma~\ref{gl:trace} gives compatibility and
\(P^e\gO_N\subseteq T\subseteq P\gO_N\) for some \(e\),
since all the other factors are units off \(V(P)\).
Apply Lemma~\ref{fr:canonical-compose} to
\(b=f_*(L^nT)\) for large \(n\). This supplies the factor
\(a\) and identifies the model with the normalized blowup
of \(T\) on \(N\). Each factor becomes invertible there by
Lemma~\ref{gl:calculus}. Lemma~\ref{gl:trace} then gives
the remaining invertibilities. The lower bound on \(b\)
follows by taking sections. For the upper bound lift every
valuation of \(K\) centred on \(A\) to \(N\) by properness.
There \(b\gO_N\subseteq L^n P\gO_N\), giving the bound
by the valuative criterion as in Lemma~\ref{fr:carc}.
\end{proof}

\subsection{The four powers}

Put \(F=K(X_D:D\text{ a colour})\), using algebraically
independent \(X_D\). Take products of finite \(A\)-modules
inside \(F\) and form
\[
 \mathcal E=bP\prod_D
      (a^{2d}+a^{2d}X_D+a^d d_D X_D^3+d_D^2 X_D^4),
 \qquad Q=\overline{A[\mathcal E u,\mathcal E P v]} .
\]
Use the two axis degrees and all the individual \(X_D\)-weights.
By a ratio chart of a list with denominator \(e\) we mean the
ring obtained by adjoining each entry divided by \(e\).

\begin{lemma}\ResultNode{Lemma}\label{gl:colourpolynomial}
After smooth shrinkage at \(w\), the jet construction of
\S\ref{fr:jet-section} applies to \(Q\) with a homogeneous
basis. On the double opens the shift parameter \(t=u/v\)
generates \(P\). Away from zero they are smooth over the
parameter line of relative dimension \(\dim A+r+1\),
where \(r\) is the number of variables.
\end{lemma}
\begin{proof}
Replacing a constant entry by a linear one gives each \(X_D\)
as a ratio. Any finite list of polynomials over \(K\) can
be brought into one power of \(\mathcal E\) by one scalar.
Indeed clear coefficients, then multiply by a sufficiently
high power of the same nonzero constant product, using its
linear alternatives. Thus normalization is in \(F(u,v)\)
and is finite by excellence. It lies in the normal polynomial
ring \(K[X,u,v]\). As in Lemma~\ref{fr:cbirees}, take the
homogeneous part of a monic equation to get
\[
          Q_{ij}=\overline{\mathcal E^{i+j}P^j}\,u^iv^j .
\]
The bar here uses powers of the module in the coefficients
of the equation. Each piece is finite over \(A\) by a finite
homogeneous set of module generators for the normalization.
All weights are preserved, as one sees by scaling by
independent Laurent variables. The ordinary algebra commutes
with flat change and normalization with smooth change
componentwise by \S\ref{fr:csmooth}.

Invert one product in each pure degree, using generators of
\(\mathcal E\) and their products with generators of \(P\).
As in Lemma~\ref{fr:tower-pair} we get a two-variable Laurent
extension of the normalized ratio chart of \(\mathcal E^2 P\).
Varying the factor \(P\) gives \(P=(t)\) upstairs. Varying
\(b\) maps the chart to the normalized blowup of \(b\),
where all the coefficient ideals are principal. A chosen
coefficient differs from its local generator by a unit on
the chart, since all ratios to the chosen coefficient are
regular there. We may therefore cancel the common scalar.
Off \(V(P)\) each list reduces to
\[
                       1,\quad X,\quad lX^3,\quad l^2 X^4 ,
\]
where \(l\) generates \(J_D\). The first chart is polynomial.
On the second put \(z=1/X,\ w'=lX^2\). The last ratio
is \(z(w')^2\), and the only relation is \(z^2w'=l\).
The substitution \(X\mapsto1/(lX)\) reverses the list up
to scale. Two choices for the same variable just invert
the ratio between them.

These presentations hold simultaneously. The monomials
remaining after reduction by each \(z^2w'\) are a free
basis over the base, as one checks over its field by the
distinct powers of \(z\). For a unit \(l\) eliminate \(w'\).
Otherwise the differentials of the various \(l\)'s are
independent at their common zero. This proves smoothness
even in characteristic two, so normalization changes nothing
here. Off zero, \(t\) can replace one Laurent coordinate.
This gives the asserted dimension.

Use the truncated pieces in \S\ref{fr:cjet} separately
in each weight. Only finitely many occur in the chosen
degrees. The basis lifts and the denominators on the base
have scalar coefficients, multiplication adds weights and
the shift preserves them. The constant products ensure that
both pure pieces are nonzero at \(w\) by Nakayama. The
finite presentation and the smoothness off the parameter
just proved on the finite cover give the common cotangent
bounds in Theorem~\ref{fr:ctube}. Thus the choice of lifts,
the frame quotient and the cover of
Theorem~\ref{fr:jet-chart} apply with this basis.
\end{proof}

\begin{theorem}[The homogeneous chain]\ResultNode{The homogeneous chain}\label{gl:colourhomogeneous}
Take the product lists spanning \(\mathcal E^2P\), with
each entry homogeneous. Normalize the ratio charts in \(F\).
There are two successive homogeneous ideals on this model
and on the normalized blowup of the first, respectively.
Both contain a power of \(P\), and the first is contained in
\(P\). Their normalized blowups end in a regular model with
simple crossings support of \(P\). The extensions of \(a,P\)
are invertible from the first model on. The lists generating
the ideals agree in span on overlaps and for any two smooth
input maps at a common generic point over \(w\), after
localization there.
\end{theorem}
\begin{proof}
The normalized ratio charts cover the normalization of
\(\operatorname{Proj} A[\mathcal E^2P\,s]\), for a degree
marker \(s\), by the common denominator computation. The
factors \(a,P\) give invertibility by varying one entry.
For the first new ideal use the Fitting ideal with parameter
factor in Lemma~\ref{fr:jet-second}. It is homogeneous
since the shift has weight zero. Fix one ambient ideal by
Theorem~\ref{fr:jet-full} for both maps. Apply the norm
assertion of that theorem and Theorem~\ref{fr:jet-third}.
Indeed the comparison on a principal open in
Lemma~\ref{fr:jet-localize} only uses normality, regularity
of \(t\) as an element, the common relative dimension and the
tube cover of Lemma~\ref{gl:colourpolynomial}. Thus
Theorem~\ref{fr:jet-regular} gives the crossings on every
Fitting chart. They descend at the unit section of the
Laurent extension by Lemma~\ref{fr:jet-square}.

For homogeneity of the last ideal scale the variables \(X_D\)
by independent Laurent units. On the jet basis this gives a
diagonal matrix of their characters. The tables of products,
unit and shift are unchanged. This is a separable arrow in
Lemma~\ref{fr:jet-orbit}(2). Indeed over the Laurent ring
of the units both endpoint maps are the same smooth dominant
inclusion, so the universal arrow lies in the separable part
before specializing to any units of an arc ring. Hence the
arc norms are unchanged. On the product with this torus the
action and projection pull the ideal back to integrally
closed ideals containing a common parameter power. They agree
by Lemma~\ref{fr:carc}. Comparing coefficients in the Laurent
ring now puts every weight component in the ideal. Thus we
can take finite homogeneous lists even in positive characteristic.

For the two maps the ideals of Lemmas~\ref{gl:colouropen}
and~\ref{gl:colourideals} agree after pullback. So do the
pieces of \(Q\), hence the truncated tables up to change of
basis. The comparison of Lemma~\ref{fr:jet-common} applies
because all basis changes preserving the tables are admitted.
The two norm functions therefore agree at every arc over
the common point. The same arc criterion gives the equality
of ideal spans there. In comparing chart overlaps use the
diagonal of the separated graph. On each component the
generic point to use is that of the graph with field
\(K'(X_D)\), where \(K'\) is the new ground function field.
It lies in every chart in question since all denominators
are nonzero there. Equality on the common open consequently
gives equality of the two maps wherever both are defined.
\end{proof}

\sectionbreakifneeded
\section{Recovering the ordinary centre in~degree~zero}\label{gl:graded}

Write \(Z_D=X_D^{-1}\) with the positive standard weights.
Suppose a finitely generated normal graded domain \(R\)
lies in \(K[Z_1^{\pm1},\ldots,Z_r^{\pm1}]\), contains the
\(Z_i\) and has \(O=R_0\) of fraction field \(K\). Assume
\[
                W_i=\tau_i Z_i^m\in R^\times,\qquad
              \tau_i\in K^\times,\qquad m\ge1 .
\]
We shall use \(m=2\). Keeping the exponent arbitrary costs
nothing at the level of normalized blowups. The ordinary
charts will exhibit a dependence on both \(r\) and \(m\).

\begin{lemma}\ResultNode{Lemma}\label{gl:laurentsquare}
For a nonzero homogeneous ideal \(H\) put
\[
 s_m(g)=g^m W^{-\deg g},\qquad C_m=(s_m(g)),\qquad
 J_m=(H^m)_0 ,
\]
using nonzero homogeneous \(g\in H\). For each \(n>0\),
\[
      \overline{C_m^n}=\overline{J_m^n}
                  =(\overline{H^{mn}})_0 .
\]
The normalized blowup of \(H\) maps onto that of \(J_m\).
The chart at \(g\) is the full inverse image of the chart
at \(s_m(g)\), whose ring is its degree-zero part. This
also holds for the corresponding principal opens before
blowing up. The centre \(J_m\) commutes with flat change
of \(O\), and contains \(P^{mq}\) if \(H\) contains \(P^q R\)
for an ideal \(P\) of \(O\).
\end{lemma}
\begin{proof}
Changing the \(W_i\) multiplies the indicated generators
by units of \(O\). Taking \(m\)-th powers shows that \(R\)
is finite integral over \(O[W_i^{\pm1}]\). Inverting \(g\)
inverts exactly what inverting \(s_m(g)\) does. The assertions
on flat change and powers follow by taking weight zero.

Even using only a finite homogeneous generating list for
\(C_m\) obtained from generators of \(H\), we have
\[
             C_m R\subset J_m R\subset H^m .
\]
Each product of \(mn\) of those generators of \(H\) has
\(m\)-th power in \((C_m R)^{mn}\), since the discrepancy
is a weight unit. This gives equality after taking the
\(n\)-th powers and integral closure. Project any equation
of integral dependence for a degree-zero element over an
extended ideal to weight zero. We obtain the asserted
formula downstairs.

On a chart put \(s=s_m(g)\). We have
\[
 O[J_m/s][W_i^{\pm1}]\subset R[H/g],\qquad
 (h/g)^m=\frac{s_m(h)}s W^{\deg h-\deg g}.
\]
The inclusion uses \(H^m/g^m\). The equation gives integrality.
Normalize in \(K(Z)\). The result is graded by Laurent
scaling, and its intersection with \(K\) is the normalization
of \(O[J_m/s]\) in \(K\), since the Laurent polynomial
ring over the latter is normal. Lying over gives surjectivity.
The indicated charts cover downstairs by homogeneous
dependence over the finite list, and upstairs by generation.
The formula for \((h/g)^m\) identifies their intersections,
hence gives the full inverse images.

One may also take generators \(b=h_1\cdots h_m\) of total
weight zero, which span \(J_m\) by projection. Then
\(b^m=\prod_i s_m(h_i)\), so the corresponding chart is
the intersection of those \(m\) charts. Upstairs the ratio
\(h/h_i\) is obtained by replacing \(h_i\) in \(b\) by \(h\).
Products of such ratios recover every ratio with denominator
\(b\) for \(H^m\). Thus this description works with actual
generators of the ordinary ideal.
\end{proof}

\begin{example}\ResultNode{Example}\label{gl:squares}
Take \(O=k[a,b]\), \(R=O[Z^{\pm1}]\), \(H=(a,b)R\)
in characteristic two. Frobenius gives
\(C_2=(a^2,b^2)\), whereas \(J_2=(a^2,ab,b^2)\).
In general \(2J_2\subseteq C_2\). If \(gh\) has
weight zero, polarize \(g\) and \(hW^{\deg g}\) and divide
by \(W^{\deg g}\). This also proves flat compatibility of
\(C_2\), since the square of a linear combination in one
weight has only squares and these polarized terms. To keep
the literal power containment use \(J_2\).
\end{example}

\subsection{How much normalization removes}

Why not use the ordinary charts with denominator \(s_m(g)\)?
Even their optimal degree bound grows with the number of
colours. There are in fact two degree bounds, because on a
chart a denominator can fill a block to any required length.

For \(G=(\mathbf Z/m)^r\) write \(D(G)\) for the maximal
length of a minimal nonempty zero sum, allowing repetitions.
Write \(s\) for the least length forcing a nonempty zero sum
of length divisible by \(m\). These are finite by partial
sums, for the latter in \(G\oplus\mathbf Z/m\) with last
coordinate one.

\begin{proposition}\ResultNode{Proposition}\label{gl:gradedbound}
The best universal generation degree over \(O\) for
\[
                  \bigoplus_{j\ge0}(H^{mj})_0 u^j
\]
is \(\lfloor s/m\rfloor\). On an ordinary chart the sharp formula is
\[
 (R[H/g])_0=O\left[\frac{(H^{mj})_0}{s_m(g)^j}:
                      1\le j\le\lceil D(G)/m\rceil\right].
\]
For \(m>1\) a prime power both degrees are
\(r+1-\lceil r/m\rceil\). In rank two both are two for
every \(m>1\). The single degree on all charts suffices
precisely for \(m=1\) or \(r\le1\).
\end{proposition}
\begin{proof}
To keep track of length, use the extra coordinate of
Geroldinger, Grynkiewicz and Schmid
\cite[Proposition 3.3]{glGGS}. The longest minimal zero
sum with all last coordinates one has length
\(L=m\lfloor s/m\rfloor\). Removing any term gives the
upper bound. Conversely, from an avoiding sequence of
length \(s-1\) take \(L-1\) terms and append the negative
of their sum in \(G\). Any proper zero sum in the enlarged
group would give one avoiding the last term, by taking
the complement if necessary.

Write \([f]=fW^{-\deg f/m}\) whenever defined. Absorb
any homogeneous coefficient into one of the ideal factors.
Partition a weight-zero product of \(mj\) homogeneous
elements into minimal zero sums with the extra coordinate.
Apply brackets to each block. The correcting units cancel,
and the blocks have lengths at most \(L\).

For a weight-zero product of \(h_i/g\) partition only
the weight differences in \(G\). For a block of length
\(a\) put \(j=\lceil a/m\rceil\). Its adjusted product is
\[
 \left[\prod(h_i/g)\right]
        = [g^{mj-a}\prod h_i]/s_m(g)^j .
\]
Again the units cancel. The reverse inclusion follows
by dividing by \(g^{mj}\). Since weight-zero projection
gives sums of just these monomials this proves both bounds.

For sharpness choose a sequence \(v_1,\ldots,v_b\) in
\(G\) with sum zero. Lift its coordinates into
\(\{0,\ldots,m-1\}\). Over any field take independent
indeterminates and the ideal
\[
 R=k[x,t_i,Z_j,W_j^{\pm1}],\qquad
 H=(x,t_i Z^{v_i}:1\le i\le b).
\]
Give \(Z_j,W_j\) weights \(e_j,me_j\) and \(x,t_i\)
weight zero. Thus \(O=k[x,t_i,Z_j^m/W_j]\), and solving
for \(W_j\) gives the required embedding. Set
\(A=[\prod_i t_i Z^{v_i}]\). Use a distinct variable
\(t_i\) at each position, even for equal weights.

First take \(b=L\) from a minimal sequence with the extra
coordinate. Producing \(Au^{b/m}\) requires \(b\) ideal
generators. No \(x\) is available, so each \(t_i\) is used
once and all the \(Z\)-exponents are spent. Only Laurent
units in the \(W_j\) remain. Thus each positive-degree
factor selects a zero sum of length divisible by \(m\),
forcing a single factor. Next take a minimal zero sum of
length \(b=D(G)\) in \(G\). On the chart at \(x\) express
\(A/x^b\) by the indicated fractions. For a monomial of
total index \(N\) this would require \(mN\ge b\) and at
least \(b\) tagged generators in \(Ax^{mN-b}\). Again
every tag is used once. The tags of any numerator sum to
zero in \(G\), so one numerator must use them all. Its
index is at least \(\lceil b/m\rceil\). Linear combinations
cannot help in either argument since the monomials are
independent.

For prime powers \(m>1\), Olson's formula as recalled in
\cite[p.~5]{glGGS} gives \(D(G)=1+r(m-1)\), and
\cite[Theorem 3.1(2a)]{glGGS} with \(d=m\) gives
\(s=D(G)+m-1\). In rank two with both factors of order
\(m>1\), the same Davenport formula and
\cite[Theorem 5.2]{glGGS} give \(2m-1\) and \(3m-2\)
respectively. Rounding yields the claims. This rank-two
subgroup rules out degree one in higher ranks. In a cyclic
group partial sums suffice, and the trivial group has
Davenport constant one.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{gl:veronese}
If the positive degrees of algebra generators are at most
\(m\), the \(m!\)-th Veronese is generated in degree one.
A common multiple of their degrees can fail, even on an
invariant principal chart of a blowup.
\end{proposition}
\begin{proof}
For \(m\ge2\) consider a monomial of degree \(nm!\),
\(n\ge2\). Some weight \(a\) occurs at least \(m-1\)
times since \(2m!>(m-2)m(m+1)/2\). Reserve all its
copies. Partition the rest into blocks of at most \(a\)
terms of sum divisible by \(a\), using repeated partial
sums modulo \(a\) and the divisibility of the remaining
total. Accumulate whole blocks up to \(m!\). If one would
overshoot, a gap divisible by \(a\) and smaller than \(ma\)
remains. Fill it from the reserve. If all blocks are used,
the total degree suffices. Remove this factor and repeat.
For \(m=1\) there is nothing to prove.

The distinction affects the choice of degree in the proof
of Edidin and Rydh \cite[Proposition 3.7, p.~12]{glERJ}.
Over \(\mathbf C\) let \(\prod_{i=6,10,15}\mu_i\) scale
the respective \(y_i\) and fix \(z\). Projection to
invariants is exact, with polynomial quotient in \(z\)
and \(x_i=y_i^i\). For \(I=(z,y_6^5,y_{10}^9,y_{15}^{14})\)
write \(B_j=(I^j)^{\rm inv}\). Counting factors gives
\[
 \max\{j:z^a\prod x_i^{b_i}\in B_j\}
      =a+\sum_i\lfloor i b_i/(i-1)\rfloor .
\]
The generators over \(B_0\) are \(z,x_i\) in degree one
and \(x_i^{i-1}\) in degree \(i\). Whole blocks attain
the bound and using the separate copies instead realizes
each lower degree.

All these degrees divide \(30\). Yet
\(A=z x_6^{20}x_{10}^{18}x_{15}^{14}\in B_{60}\)
does not belong to \(B_{30}^2\). Any split must attain
the bound in both parts without rounding loss, so must
partition the weights
\[
                   1,6,6,6,6,10,10,15
\]
into equal halves. Taking both odd terms or neither leaves
\(14\) or \(30\) to be formed from at most four sixes and
two tens. Neither is possible. Even on the chart at
\(D=x_{15}^{28}\in B_{30}\), the invariant ratio \(A/D^2\)
is absent from \(B_0[B_{30}/D]\). Otherwise
\(AD^q\in B_{30}^{q+2}\) for some \(q\ge0\). The same
argument forces every part to take two fifteens, with
only \(2q+1\) available.
\end{proof}

\subsection{A single open above the ordinary model}

Return to the chain of Theorem~\ref{gl:colourhomogeneous}.
In this subsection \(a,b,d_D\) again denote the coefficient
ideals of Lemma~\ref{gl:colourideals}.

\begin{lemma}\ResultNode{Lemma}\label{gl:middle}
Begin in \(K\) by the normalized blowup of \(aP\).
A further normalized blowup with centre containing a power
of \(P\) gives the normalized blowup of \(b\).
On its affine charts \(O\) choose generators \(a_0,\delta_D\)
of \(a,d_D\) from the original lists. Put
\[
       l_D=\delta_D/a_0^d,\qquad W_D=Z_D^2/l_D .
\]
The rings \(R=\overline{O[Z_D,W_D^{\pm1}:D]}\) in \(F\)
give one open of the first model in
Theorem~\ref{gl:colourhomogeneous} above this cover.
They intersect by restriction on the base and have
\(R_0=O\). Off \(V(P)\) normalization is unnecessary, and
there the square-free monomials in the \(Z_D\) are a
basis over the Laurent algebra in the \(W_D\).
\end{lemma}
\begin{proof}
On the first normal model \(B=b(a\gO)^{-n}\) is an ideal
since \(a^nP\) is invertible there. It contains \(P^e\).
Its normalized blowup and that of \(b\) principalize each
other's defining ideals, including \(a,P\) on the latter.
The resulting maps are inverse by separatedness. More
explicitly, for \(b=a b'\), on the first chart at \(a_0p_0\)
use the denominators \(a_0 b'_0/a_0^n\) for \(B\).
Varying one factor at a time gives precisely the normalization
of \(A[bP/(a_0 b'_0 p_0)]\). The intervening integral
extension does not change this ring. Principal refinement
chooses generators for all invertible factors. The pullback
formula on \(N\) makes \(l_D\) regular.

Now take the second and third entries of each four-term
list, one from each copy in \(\mathcal E^2P\). Their ratio
and its inverse give \(W_D^{\pm1}\), while the first entry
divided by the second gives \(Z_D\). The computation in
Lemma~\ref{gl:colourpolynomial} gives all other ratios.
Indeed varying \(b,P\) already includes the indicated base
chart after normalization, and the remaining coefficients
generate their local ideals. On overlaps the two selected
entries change by units after scalar cancellation.
This proves the assertion about intersections. The monic
equations \(Z_D^2=l_D W_D\) give the basis before
normalization by parity in the field. Smoothness off
\(V(P)\) was proved in Lemma~\ref{gl:colourpolynomial}.
The intersection with \(K\) is \(O\) by normality.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{gl:laurent}
There is a chain of two normalized blowups in \(K\) beginning
with \(aP\), the second centre containing a power of \(P\).
The last model maps to that of \(b\). Each final chart \(O\)
is the degree-zero part of a homogeneous principal open
\(R\) of a single final chart of
Theorem~\ref{gl:colourhomogeneous}, containing \(Z_D,W_D^{\pm1}\).
The ring \(R\) is regular and, for an exponent vector \(\nu\),
\[
       \sqrt{PR}=(\pi),\quad \pi=cZ^\nu,\quad
       c\in K^\times,\qquad V(s_2(\pi))=V(PO).
\]
At homogeneous primes the branches of \(\pi\) are given by
members of a homogeneous regular system of parameters.
Off \(V(P)\) every homogeneous element of weight \(\lambda\)
has the form
\[
      Z^\epsilon W^{(\lambda-\epsilon)/2}b_0,\qquad
      \epsilon_D\in\{0,1\},\quad\epsilon\equiv\lambda\pmod2,
      \quad b_0\in R[1/\pi]_0 .
\]
There \(Z_D=0\) tests the old colour \(D\).
The ideals \(I,P\) are invertible downstairs and \(V(I)\)
lies in the union of \(V(P)\) and the old colours.

Both the centres and the closed sets given by
\[
        (\pi),\qquad D_D=\sqrt{Z_DR[1/\pi]}\cap R
\]
agree on overlaps and under the smooth comparisons at \(w\).
In each comparison the common ring is generated by the two
chart rings, is one homogeneous principal localization from
either side, and its degree-zero part is the ring generated
by the two base charts.
\end{theorem}
\begin{proof}
Use Lemma~\ref{gl:middle}, followed twice by the operation
\(H\mapsto J_2\) of Lemma~\ref{gl:laurentsquare} on the
remaining homogeneous ideals. This first gives a longer
chain. Here are the details needed to preserve the charts.
With product denominator \(h_1h_2\), use the chart at
\(h_1\) upstairs with \(h_2/h_1\) inverted. For any other
generating list its ratios to the chosen denominator
generate the unit ideal. Invert them separately and make
the corresponding principal refinements downstairs by
\(s_2\). In reverse, the chosen denominator belongs to
the same ideal, so its ratio is available after restriction
to the parent. The same reasoning at the first level
handles a change of generators of \(\mathcal E^2P\).
Repeated principal restrictions combine into a single
one by clearing homogeneous denominators. Such refinements
are realized by a list generating the unit ideal.

Intersections are calculated by inverting the ratios of
the two denominators after intersecting the parent charts.
The intersection ring is generated by the two rings, since
the diagonal over the affine base is closed and the common
generic point is dense. All intersections upstairs are full
inverse images by the two preceding lemmas, so the same
calculation downstairs gives their degree-zero parts.
For a smooth pair extend the field maps by fixing the
\(X_D\). The coefficient ideals and the homogeneous centres
agree by Theorem~\ref{gl:colourhomogeneous}. All these span
equalities hold on an open at the marked point by clearing
the finitely many denominators in the two containments.
Normalization and \(J_2\) commute with the changes.
This proves the centre comparisons before taking integral
closures of ideals.

Regularity and simple crossings follow over \(V(P)\)
from Theorem~\ref{gl:colourhomogeneous}, and off it from
Lemma~\ref{gl:middle}. Each minimal prime of \(PR\)
is homogeneous. Indeed the largest homogeneous subideal
of a prime is prime by the leading term test in the ordered
weight group, so use minimality. At a homogeneous prime
choose homogeneous equations of the branches by Nakayama
and extend their classes to a cotangent basis using
homogeneous generators. Their product generates \(\sqrt{PR}\)
on a homogeneous principal neighbourhood, by clearing
denominators in the homogeneous relations and choosing
components outside the prime. These opens cover since
every prime contains its largest homogeneous subprime
and membership of a homogeneous element is the same
in both. Refine downstairs by \(s_2\). The product is now
\(\pi=cZ^\nu\), and the support test follows by surjectivity.
The parity basis off the divisor gives the factorization.
The quotient defining \(b_0\) is a fixed rational function,
hence regular throughout that open. The colour test follows
from \(Z_D^2=l_DW_D\). Taking radicals commutes with
smooth change, and contraction from the open is a kernel
and commutes with flat change. This proves the comparisons
for both ideals. The assertions on \(I,P\) follow on the
model of \(b\).

To shorten the chain keep its first model \(S\).
By successive applications of Lemma~\ref{fr:canonical-compose}
the remaining composite \(f:Y\to S\) is the normalized
blowup of a single compatible ideal \(B\), unit off \(V(P)\).
Use common exponents on the finite cover at each step.
For \(L=B\gO_Y\) we still have to force chart containment.
Over each affine first chart cover the inverse image by
finitely many principal refinements \(U_i\) as above
trivializing \(L\). The reduced ideals \(A_i\) of their
complements sum to one. Tensor the resulting surjection by
\(L^n\). Serre vanishing for its twisted kernel applies
because \(f\) is proper over a Noetherian affine and \(L\)
is ample there \cite[Lemma 30.17.1, Tag \stacks{01XO}]{Stacks}.
Thus for a common large \(n\), \(f_*L^n\) is generated by
sections from the individual \(A_iL^n\). Its normalized
blowup is \(Y\) by Lemma~\ref{fr:canonical-compose}.
The chart at each such section is its nonvanishing set
in \(U_i\), a principal open there. This only adds one
degree-zero restriction upstairs. The ideal itself is
independent of the generators and contains a power of
\(P\) by coherence. Thus the two actual blowups suffice,
also if three identity stages are appended.
\end{proof}

\sectionbreakifneeded
\section{Removing the weights in even~and~odd~characteristic}
\label{gl:parity}

For homogeneous ideals in a finite type algebra it suffices
to check regularity and the parameter condition at homogeneous
primes. The failure locus is closed by
Lemma~\ref{gl:colouropen}. Action and projection from the
product with the split torus are smooth and give the same
failure locus. Comparing Laurent coefficients in its reduced
ideal proves homogeneity. Thus a failure has a homogeneous
generic point. At such primes we always choose homogeneous
parameters by the argument of Theorem~\ref{gl:laurent}.

\begin{lemma}\ResultNode{Lemma}\label{gl:paritylabel}
One can continue the chain in \(K\) so that on the graded
charts the entire support of \(P\) is covered by finitely
many exceptional labels which satisfy the parameter
condition. The labels agree in both chart comparisons.
The former \(\pi\) still detects the support, possibly with
multiplicities.
\end{lemma}
\begin{proof}
Start with all branches unlabelled and let \(h\) bound
their number at a point. In descending order from \(h\)
to two, blow up the reduced locus where \(b\) unlabelled
branches meet. At this step at most \(b\) meet, so the
centres for different subsets are disjoint. Give the
exceptional divisor one new label and take strict transforms
of the others. With \(y_1,\ldots,y_b\) the branch parameters,
the chart at \(y_i\) replaces \(y_j\) by \(y_j/y_i\)
for \(j\ne i\) in this list and loses the old \(i\)-th
branch. This is a coordinate calculation by the independence
of the differentials in Lemma~\ref{gl:colouropen}. Thus
regularity and crossings persist and the next bound is
\(b-1\). Give the last disjoint union a single label.
Empty steps use the unit ideal.

The count at a point is preserved by smooth pullback,
since the parameters remain independent and each defines
one regular branch there. Reduced centres commute with
this change and strict transforms do so by flatness applied
to saturation by the exceptional equation. The centres
are homogeneous by the same torus argument. Implement
each step downstairs by Lemma~\ref{gl:laurentsquare}.
The upstairs blowups are already normal. Each centre contains
a power of \(P\), and all comparisons of
Theorem~\ref{gl:laurent} persist. The closures \(D_D\)
continue to be taken from the unchanged complement.
\end{proof}

Process the old colours in a fixed order. Along with the
exceptional labels keep the processed colours as distinct
parameters where present. Off \(V(P)\) we require the
presentation in Lemma~\ref{gl:middle} with only the remaining
variables, the processed colours being the reduced divisors
of their \(l_D\). In particular the remaining \(D_D\)
have no component in common with one another or with any
label already imposed. This follows off \(V(P)\) by the
same independent equations and then by closure.

\begin{lemma}\ResultNode{Lemma}\label{gl:parityodd}
For a remaining variable \(Z_D\) let \(H\) be generated by
the homogeneous elements of odd \(D\)-degree. Blow up
\(\tau(H)\). This is a coordinate blowup over \(V(P)\)
or the identity. On its charts, at every homogeneous prime
containing the new odd ideal, the latter is generated by
a single odd parameter. All the prescribed labels, taken
by strict transform, and the new exceptional label still
satisfy the parameter condition.
\end{lemma}
\begin{proof}
By parity \(H=(Z_D)\) off \(V(P)\), so \(H\subseteq D_D\).
The trace is the homogeneous ideal \(HH^{-1}\) of
Lemma~\ref{gl:trace}. Indeed \(Z_D\in H\) forces the
multipliers to be Laurent polynomials and the multiplier
condition separates by weights.

Let \(Q\supset H\) be a homogeneous prime. Choose homogeneous
parameters including the prescribed labels. Each homogeneous
element of \(Q\) is a linear combination of the parameters
after inverting homogeneous elements outside \(Q\), by
clearing denominators and choosing a component outside \(Q\).
These denominators are even in the chosen slot. In an
expansion of an odd element the coefficients of the even
parameters can be taken odd, hence in \(H\) after localization.
Nakayama now shows that the odd parameters generate \(H_Q\).

If \(D_D\subseteq Q\), a component of this divisor through
\(Q\) has height one by contraction from the principal
divisor off \(V(P)\). It contains \(H\), so exactly one
parameter is odd. Its ideal is prime and equals every such
component at \(Q\). It is distinct from the prescribed
parameters by the absence of common components. The same
system of parameters works simultaneously for all old
divisors present, giving different odd parameters for them.

With at least two odd parameters \(y_1,y_2\) the multiplier
ideal is the ring. Indeed \(y_2(uy_1)=y_1(uy_2)\) reduced
modulo \(y_1\) gives \(uy_1\in(y_1)\). Hence the trace is
the coordinate ideal of all odd parameters. With just one
it is the unit ideal, as also outside \(V(H)\). These
equalities hold in homogeneous neighbourhoods by finite
generation. On the blowup at an odd parameter all the new
ratios are even. The odd ideal is generated by that parameter,
the new exceptional equation. The calculation of
Lemma~\ref{gl:paritylabel} proves the assertions on the
labels and regularity. Any other homogeneous denominator
chart meets these charts by homogeneous localization, which
can equally be taken at the degree-zero square.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{gl:parityone}
On such a chart pass to the ring \(B\) of \(D\)-degree
zero. Contract all imposed ideals and \(D_D\), adding the
last as the processed colour \(D\). The same conditions
hold with this variable omitted. The new exceptional
support is tested by \(\pi^2 W_D^{-\deg_D\pi}\).
The zero part for all the weights is unchanged.
\end{lemma}
\begin{proof}
Write \(R\) for the new chart. Its even algebra in the
chosen slot is \(E=B[W_D^{\pm1}]\), a Laurent extension.
The ring \(R\) is finite integral over \(E\), by squaring
homogeneous generators. Even generators and products of
two odd ones generate \(E\), so specializing \(W_D=1\)
gives finite type for \(B\). It is normal by intersection
with the subfield omitting \(Z_D\).

For a homogeneous prime \(q\) of \(B\) take a homogeneous
prime \(Q\) above \(qE\), using lying over and then the
largest homogeneous subprime. All requisite homogeneous
localizations outside \(Q\) may be made in \(B\) outside
\(q\), since \(g^2 W_D^{-\deg_D g}\) serves in place
of \(g\). If an odd element is a unit near \(Q\), shift
it to degree one by a power of \(W_D\). Then \(R\) is
Laurent in this unit over \(B\), \(Q\) is extended and
each label equation can be shifted to degree zero.
The colour \(D\) is absent because \(H\subseteq D_D\).
Regularity and independence descend along the Laurent map.

Otherwise let \(y\) be the unique odd parameter, shifted
to degree one. Write \(u_i\) for the even parameters.
After the permitted shrinkage we have
\[
      R=E\oplus yE,\qquad Q=(y,u_i),\qquad qE=(y^2,u_i).
\]
Indeed every odd element belongs to \((y)\), and projection
to odd degree gives an even multiplier. Projection to even
degree in the parameter ideal gives the last equality.
By incomparability and flat going down the two local
dimensions agree. Thus \(y^2,u_i\) are a parameter system
of the regular ring \(E_{qE}\). The ideals \((y),(u_i)\)
contract respectively to \((y^2),(u_i)\). If colour \(D\)
is present its equation is \(y\), by the height-one argument
in Lemma~\ref{gl:parityodd}. Otherwise \(y\) may itself
give an exceptional label. Shift the even equations into
\(B\) by weight units. A Laurent extension localized at
an extended prime preserves dimension and extends the
cotangent space by residue extension. Thus the contracted
equations are independent parameters in \(B_q\).
This argument also applies when the characteristic is two.

A homogeneous closed set maps onto the closed set of its
contraction, first by integrality over \(E\), then because
its even ideal is extended from \(B\). This proves the
exceptional support assertion. Off that support the parity
basis drops \(Z_D,W_D\), and \(Z_D^2=l_DW_D\) gives the
reduced \(l_D\)-ideal on contraction. Closure from this
open commutes with contraction since its defining element
now lies in \(B\).
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{gl:paritychain}
Near \(w\) after the indicated smooth change, a chain of
normalized blowups in \(K\) beginning at \(aP\), with all
later centres containing powers of \(P\), gives a regular
model principalizing \(P,I\). The closures of all old
colours from off \(V(P)\) and finitely many new labels
covering exactly the inverse image of \(V(P)\) satisfy
the parameter condition. Their union contains \(V(I)\).
Centres and colour ideals agree in both comparisons of
Theorem~\ref{gl:laurent}.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{gl:paritylabel} to that theorem. For
each variable implement Lemma~\ref{gl:parityodd} in
degree zero by \(J_2\) and apply Lemma~\ref{gl:parityone}.
Odd pieces commute with flat change in degree zero, the
trace does by Lemma~\ref{gl:trace}, and contraction does
by projection onto the given degree. Strict transforms
are saturations by the chosen exceptional denominator.
These comparisons apply also on intersections, by the
square localization formula. Hence the chain has the
required invariance. With no variables left every prime
is homogeneous. Invertibility persists from the model of
\(b\), and the support assertion follows from resolvedness
off \(V(P)\) and the new labels over it.
\end{proof}

\begin{theorem}[The local labelled centre]\ResultNode{The local labelled centre}\label{gl:colourlocal}
On the old last stage localized at \(w\) there is a single
ordinary blowup resolving the labelled input. Its centre
has support the entire closed fibre. It is invariant under
the two pointed smooth changes, as are the exceptional
labels on the blowup and their inverse images on any
scheme making the centre effective Cartier.
\end{theorem}
\begin{proof}
Write \(X\) for the localized stage, \(\nu:N\to X\)
for its normalization and \(E=P\gO_X\).
The first model in Theorem~\ref{gl:paritychain} is the
normalized blowup of \(E\gO_N\) on \(N\), by the universal
properties for the two factors. Compose the chain by
Lemma~\ref{fr:canonical-compose} to one ideal \(K_0\)
on \(N\), unit off the closed fibre. The comparisons on
generated rings give equality of the pulled back ideals
on the same models, and the kernel formula preserves
this equality with the exponents fixed before pullback.

Apply the proof of Lemma~\ref{fr:canonical-first} with
\(n=0\). Take \(D=\overline{K_0^d}\) for a large enough
\(d\) that its ordinary blowup gives the regular final
model. Since \(X\) is regular off the fibre choose \(s\)
so \(E^{s-1}\nu_*\gO_N\subseteq\gO_X\). Use
\[
                      J=\nu_*(E^s D)\subseteq E .
\]
The extra factor forces support on the whole fibre
without changing the model since \(E\) is invertible
there. Smooth change preserves the integral closure and
finite direct image, hence the centre. All identifications
agree on the dense unchanged open and so everywhere.
The old colours are exactly their strict transforms since
the complement of the centre is that open. The comparisons
of new labels thus pass to the ordinary blowup. Both lifts
of a test scheme principalizing the centre coincide by
the universal property, giving the last assertion.
\end{proof}

\sectionbreakifneeded
\section{One rule for all smooth maps}\label{gl:rule}

A marked centre is initially defined after a change of
neighbourhood and only at a generic point of the failure
image. Even there a comparison at generic points of a
fibre square might appear to discard nilpotents. The
nilpotents have bounded order in the base directions.
Filtering in those directions will let us descend the
whole centre ideal.

For a reduced separated input \(V\) of finite type let
\(X(V)\) denote the last stage of a finite rule and \(S(V)\)
the image of its unresolved locus. Use either the preceding
labelled problem or ordinary resolution, where the only
test is regularity. In the latter case the following two
descent arguments also apply over \(\mathbf Z\).
Indeed excellence gives openness and \S\ref{fr:csmooth}
gives comparison of regularity. Write
\[
 Z_{V,\xi}=X(V)\times_V\operatorname{Spec}\gO_{V,\xi},
                  \qquad \xi\text{ generic in }S(V).
\]
We use a local ordinary blowup with centre supported over
\(\xi\) which resolves \(Z_{V,\xi}\) and is invariant under
pairs of smooth pointed maps. In the labelled problem use
also full support and the new labels of
Theorem~\ref{gl:colourlocal}.

\begin{lemma}\ResultNode{Lemma}\label{gl:rulechoice}
Given these local constructions after pointed smooth change,
one can choose them on all \(Z_{V,\xi}\) compatibly with
every smooth marked map.
\end{lemma}
\begin{proof}
A smooth map sends a generic point of the inverse failure
image to a generic point by flat going down. The new point
provided by the construction must itself be generic there.
Otherwise a strict generalization would still have an
unresolved point above it, unchanged on localization
and missed by the centre. For a smooth marked map
\((Y,y)\to(V,\xi)\) the local map
\(A=\gO_{V,\xi}\to B=\gO_{Y,y}\) is faithfully flat with
\(\mathfrak m_A B=\mathfrak m_B\), since the smooth
fibre localized at its generic point is a field. Thus
the two local problems correspond by base change. The
parameter test descends as in Lemma~\ref{gl:colouropen}.
Closure from the complement commutes with flat pullback
by the kernel of restriction to a finite principal cover.

Having a common smooth marked source is an equivalence
relation. To compose diagrams take their fibre product
over the shared target and any minimal prime of
\(\kappa(y_1)\otimes_{\kappa(\xi)}\kappa(y_2)\). This
nonzero reduced ring is a localization of a smooth algebra
over a field. The chosen point is generic in the new
failure image since a generalization in that image must
still project to the two generic points. This also refines
any two choices over the same target.

Choose one representative carrying the construction per
class, using a set of finite affine presentations and gluing
data. Given a target pull the chosen centre to a common
source. On the square of this source over the target its
two pullbacks coincide at every generic point just described,
by invariance at the representative. To descend this equality
put \(C=B\otimes_A B\). For either projection and any
\(B\)-module \(M\) killed by a power of \(\mathfrak m_B\),
\[
     M\otimes_B C\ \longrightarrow\
       \prod_{\eta}(M\otimes_B C)_\eta
                   \quad\text{is injective},
\]
where \(\eta\) runs through the generic primes of
\(C/\mathfrak m_A C\). Filter \(M\) by powers of
\(\mathfrak m_B\). Flatness reduces the assertion to
vector spaces over \(\kappa(y)\), where it follows from
the injection of the reduced fibre ring into its finitely
many generic localizations.

Apply this to the quotient by one centre ideal on the
pullback of an affine of \(Z_{V,\xi}\). Support and
Noetherianity give the power bound. Every element of
the other ideal dies in the product, hence in the quotient.
Interchange the ideals. Faithfully flat descent in
\S\ref{fr:csmooth} gives a unique ideal downstairs.
On its blowup apply the same argument to each reduced
exceptional ideal. Reducedness, coverage and the resolving
property descend by faithful flatness. Two common sources
give the same result by refinement and invariance at the
representative. Composing a common source with a smooth
marked map proves compatibility.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{gl:ruleglobal}
The choices extend the rule by one ordinary blowup. The
new unresolved image lies in \(S(V)\) and misses each
of its generic points.
\end{lemma}
\begin{proof}
Intersect the contractions of the chosen ideals to
\(X(V)\), using the unit ideal for the empty intersection.
On an affine over a base open containing \(\xi\) this is
contraction from localization in the base. Elsewhere use
the unit ideal for that factor. These kernels are coherent,
commute with localization in the chart and have supports
over \(\overline{\{\xi\}}\). Localization at each \(\xi\)
therefore recovers the prescribed centre.

To see smooth compatibility let \(A\to B\) be a smooth
map of affine bases. For a generic prime \(\mathfrak p\)
of \(S(V)\) and the localized chart quotient \(M\) at
that prime we have an injection
\[
 M\otimes_A B\longrightarrow
          \prod_{\mathfrak q} M\otimes_A B_{\mathfrak q}
\]
over generic points of the fibre at \(\mathfrak p\).
Use the same filtration as in Lemma~\ref{gl:rulechoice},
now with the reduced smooth fibre, including the empty
case. Flat going down identifies exactly these points
with the generic points upstairs over \(\mathfrak p\).
Taking kernels proves the equality of the centre ideals,
including their nonreduced structure.

Blow up. Each chart at \(g\) embeds into the old ring
localized at \(g\) and becomes this ring upon inverting
\(g\). Thus the stage stays reduced and the unchanged
dense open stays dense. In the labelled case take strict
transforms and for each new local index close the union
of its exceptional sets over the finitely many generic
points. These closures commute with smooth pullback
by the same calculation with reduced ideals.

There is one more label to assign. Give a separate index
to all components of the inverse centre whose generic
points map to nongeneric points of \(S(V)\). Under smooth
change each upstairs component maps generically to a
downstairs component by flat going down. If the latter
is over a generic point \(\xi\) of \(S(V)\), the former
lies over a generic point of the new failure image
before this blowup. Indeed the map of fibres at the
downstairs component point and at \(\xi\) is given by
field extension and is flat. Conversely generic points
of that failure image map to generic points of \(S(V)\).
This proves compatibility of the extra label. Use disjoint
indices for different stages, reserving index zero within
each stage for this union. The new labels cover exactly
the exceptional set. Over each old generic point the extra
label is empty and we have the chosen resolution. Off
\(S(V)\) the blowup and all old colours are unchanged.
\end{proof}

\begin{theorem}[Smooth functoriality]\ResultNode{Smooth functoriality}\label{gl:ruletower}
Over a perfect field of positive characteristic there are
rules for ordinary resolution of reduced separated schemes
of finite type and for principalization of the labelled
inputs of \S\ref{gl:colours}. Each is a sequence of ordinary
blowups with nowhere dense centres over the initial failure
set. The stages are proper over the input and reduced.
They are isomorphic with dense inverse image over the
regular locus for ordinary resolution and over the boundary
complement for principalization. At every index at least
\(\dim V\) the stage is resolved and the centre ideal is
the unit ideal. Every smooth map has unique Cartesian
comparisons at all indices, preserving the transitions,
centre ideals and each label.
\end{theorem}
\begin{proof}
Start with the identity. At each finite stage use
Theorem~\ref{fr:canonical-chain} or
Theorem~\ref{gl:colourlocal}, then Lemmas~\ref{gl:rulechoice}
and~\ref{gl:ruleglobal}. Initially any centre missing the
marked point leaves its failure unchanged. Thus the first
centre covers the entire initial failure set by closedness,
as required in \S\ref{gl:colours}. Continuing with units
after resolution makes the indices independent of source
dimension. The first closed failure set misses all generic
points of \(V\), and each successor misses all generic
points of its predecessor. This gives the dimension bound
by extension of chains of irreducible closed sets. For
the empty scheme take identities. Flat pullback gives the
Cartesian comparisons. Any two maps over the input agree
on the unchanged dense open and therefore everywhere by
reducedness and separatedness.
\end{proof}

\subsection{Equivariance and the ground field}

\begin{corollary}\ResultNode{Corollary}\label{gl:ruleequivariant}
A smooth separated group scheme \(G\) of finite type acting
on an input over this field acts uniquely on the whole
tower, compatibly with the transitions. In the labelled
case require that action and projection pull back the
ideal and each colour identically. Every centre ideal
and every colour at all stages is invariant.
\end{corollary}
\begin{proof}
Use the groupoid argument of Temkin
\cite[proof of Theorem 5.1.1]{TemkinN},
\cite[Theorem 1.1.13(iii)]{TemkinE} with the fixed indices
of Theorem~\ref{gl:ruletower}. Action and projection are
smooth since \((g,x)\mapsto(g,gx)\) is invertible.
Projection identifies the comparison stage with
\(G\times X_i\) and action supplies the map to \(X_i\).
Both comparisons pull back the very same centre ideal
and labels. For the unit law one cannot assume the unit
section smooth. The unit and associativity laws hold on
the unchanged invariant open. This is dense also after
product with \(G\) or \(G^2\), by openness of projection.
Reducedness and separatedness give the laws everywhere
and uniqueness by the same argument.
\end{proof}

In particular the threefold question \cite{glMOg} has an
affirmative answer for reduced affine algebraic groups
over an algebraically closed field of positive characteristic,
since these groups are smooth \cite[Tag \stacks{047P}]{Stacks}.
Brion's result \cite[Proposition 2.5.4(iii)]{glBrionEnv}
uses cohomogeneity two and, for general group schemes,
\(G\)-regularity. For a regular source the distinction
matters. Specialize his Example 2.1.10 to the integral
threefold \(y^p=x^{p+1}\) in affine four-space with
\(\alpha_p\) translating \(y\). On a regular integral
proper birational model \(t=y/x\) is regular by normality,
since \(t^p=x\). A lifted action would give a derivation
with \(Dx=0\) and \(Dy=1\), hence \(1=xDt\), impossible
above the singular plane, which the proper model must meet.

\begin{corollary}\ResultNode{Corollary}\label{gl:radicial}
For a separated finite type scheme \(X\) over an arbitrary
field \(K\) of characteristic \(p>0\), some finite purely
inseparable extension \(K'/K\) gives a geometrically reduced
\(Z=(X_{K'})_{\rm red}\) with a projective surjective
birational map \(Y\to Z\) from a smooth scheme. It is a
finite succession of blowups and preserves the smooth
locus of \(Z/K'\).
\end{corollary}
\begin{proof}
There are finitely many components, so
\cite[Tag \stacks{04KT}]{Stacks} first gives a finite
purely inseparable extension making the reduction
geometrically reduced. Its pullback at any further stage
is the reduction since the kernel stays nilpotent.
Over the perfect closure apply Theorem~\ref{gl:ruletower}
through the dimension of the input. Regularity there is
smoothness by \cite[Lemmas 33.12.2 and 33.12.6]{Stacks}.
On a finite affine cover descend the finitely many
coefficients of the centre generators at each step.
Equality on overlaps descends by faithful flatness, and
the next blowup pulls back to the given one by
\cite[Tag \stacks{0805}]{Stacks}. The finite succession
therefore descends to one finite stage.

Each ideal is of finite type and the base quasi-compact
and separated, so the composite is projective by
\cite[Tags \stacks{02NS} and \stacks{0C4P}]{Stacks}.
The smooth locus pulls back exactly under field extension
by finite presentation and flatness
\cite[Tag \stacks{02V4}]{Stacks}. Smoothness and the
isomorphism there descend by
\cite[Tags \stacks{02VL} and \stacks{02L4}]{Stacks}.
Density descends by surjectivity of base change and
properness then gives surjectivity of the map.
\end{proof}

For geometrically reduced \(X\) the target is \(X_{K'}\).
On reduced \(X\) its largest geometrically reduced open is
the complement of all components whose function fields are
inseparable over \(K\). Indeed the local rings are reduced
and the generic points specializing to a given point are
precisely the generic points of the components through it.
Apply \cite[Lemma 33.6.8(1)--(4), Tag \stacks{04KS}]{Stacks}
to those points and the corresponding reduced components.
In general take \(K[T]/(T^p-a)\) with \(a\notin K^p\).
After any extension one gets either an inseparable field
or a nonreduced point. Neither has a dense smooth open.
When \(a\) becomes a power the reduction is a smooth point.
\sectionbreakifneeded
\section{Integer windows and their labelled blowups}\label{fr:windows}

The input from the field case is a rule, so an intrinsic
modification on the tilted chart can be built by following its
actual sequence of centres. To recover an ideal with this
property over the integers we must also compare the ordinary
centres from different tilted charts. We first show that every
one of them is constant in norm on the requisite balls.

Fix \(R=\mathbb Z_{(p)}\). Take a regular, flat, separated
finite type \(R\)-scheme \(X\) of local dimensions at most \(n\),
an invertible ideal \(T\), and
\[
                    (p)\subseteq\pi=T^{r_0},
                 \qquad r_0\ge2n+1 .
\]
Use \(s\) labels as in \S\ref{gl:colours}, covering exactly
\(V(\pi)\). These are our \emph{window data}. Maps are smooth,
preserve \(r_0\) and pull back both ideals and all labels.
The dimension bound may change. We allow disconnected schemes,
empty labels and empty boundary.

\subsection{Two projections at the same precision}

A strict chart is an \'etale chart with equations
\[
 \begin{gathered}
 A=S/(F),\quad F=p-Mg,\quad B=S/p,\quad
 S\ \text{\'etale over }R[x_1,\ldots,x_a],\\
 T=(t),\qquad t=x^\gamma,\qquad M=t^{r_0}=x^\alpha .
 \end{gathered}
\]
Both \(A,B\) are domains. The chart on \(X\) is
\(\operatorname{Spec} A\), its tilt is \(\operatorname{Spec}B\)
over \(\mathbb F_p\) or any identified copy. The log slots
\(\gamma_i>0\) give the labels by prescribed lists of
coordinate divisors, also used on the tilt. Put \(d_i=x_i\)
in log slots, \(d_i=1\) otherwise. A chart specified by formal
\'etaleness over the integer coordinate ring and finite type
over \(R\) gives this same condition by finite presentation
\cite[Tag \stacks{00UP}]{Stacks}.

\begin{lemma}\ResultNode{Lemma}\label{fr:arith-cover}
Every boundary point has such an open neighbourhood. On a
nonempty boundary chart \(a\le n\).
\end{lemma}
\begin{proof}
At the point take \(h\) regular parameters, including equations
for precisely the labels present. Unique factorization gives
\(T=(x^\gamma)\) in these equations. Append lifts of a
separating transcendence basis of the residue field over
\(\mathbb F_p\). The \(a\) functions so obtained span the
relative differentials in the residue fibre by the cotangent
sequence. Present an affine neighbourhood over \(R[x]\).
Select as many equations as extra variables with invertible
Jacobian in them, obtaining the \'etale \(S\). Lift \(g\)
from \(p=Mg\). By the dimension formula \(S\) has dimension
\(h+1\) locally and \(p\) is a parameter. Since \(n\ge1\)
here, \(M\) is in the square and \(F\) can replace \(p\).
The local domain quotient of dimension \(h\) therefore maps
isomorphically onto the given local ring. Spread out and shrink
both quotients to domains
\cite[Tags \stacks{0AG0}, \stacks{00T7}, \stacks{02JU}]{Stacks}.
In every strict chart the same parameter argument identifies
both sets of label equations at the boundary. Each label present
has exactly one nonunit coordinate there and the coordinates
present are distinct parameters. At any closed point of this
affine boundary with finite residue field the local dimension
on the mixed chart is \(a\), giving the bound by \'etaleness.
\end{proof}

Use any perfect complete real-valued valuation ring \(O\)
of characteristic \(p\) with roots of monic polynomials and
realizing all bounded real ultrametric multiplicative seminorms
on finite polynomial rings over \(\mathbb F_p\). Thus its
fraction field is algebraically closed by scaling, and the
norm group contains all positive reals. The large Hahn ring
of \S\ref{mx:witt} with base \(\mathbb Z_p\) suffices for
detection. A tilt test is \(b:B\to O\) with
\(0<r=|b(M)|<1\). A mixed test is a lift \(j:S\to W(O)\)
sending log slots to multiplicative representatives times units,
with \(0<|j(M)_0|<1\), subscript zero denoting first digit.
Write \(P:A\to U=W(O)/(j(F))\) for the evaluation. The equation
is distinguished since the first digit vanishes in the residue
field and the image in its Witt ring is \(p\).
Require for correspondence
\[
 |P(h)-[b(h)]|\le r\quad(h\in S),\qquad
 |P(x_i)-[b(x_i)]|\le r|b(x_i)|\quad(i\text{ log}).
 \tag{C}\label{fr:arith-c}
\]

\paragraph{Tests.}\label{fr:arith-tests}
These are precisely the paired points preceding
Lemma~\ref{mx:centres}. Indeed the relative estimates give equal
log norms and \(|p|\le r\). The two maps agree on
\(A/(M)=B/(M)\) modulo norm \(r\), by
\(U/([b(M)])=O/(b(M))\). Every test has a partner. Use
\(b=j_0\), dividing out the multiplicative factor on a log
slot, or lift \(b\) with multiplicative coordinate values by
\'etaleness and take the quotient by the evaluated equation.
Every evaluation in a prescribed untilt with the stated boundary
norm admits such a coordinate lift by Lemma~\ref{mx:represent}.
Here the required chart lifting uses only completeness for
\((p,\xi)\), sharp surjectivity and \'etaleness, valid for
every indicated \(O\) by \S\ref{mx:witt}. In detail, choose
the coordinates over the given reduction modulo \(\xi\), lift
their residue solution successively modulo \((p,\xi)^j\),
and reduce the limit into \(U\). Uniqueness in the complete
untilt gives the prescribed map. The image of \(F\) generates
\((\xi)\) by reduction to the residue Witt ring.

Norms on these tests detect integral closures of ideals unit
off the boundary, called admissible ideals. Every boundary
point of a normalized blowup of such an ideal is a test centre.
Indeed use the Rees test of Theorem~\ref{mx:sup} and the
dominating discrete valuation test of Theorem~\ref{mx:transfer}.
On either side all needed seminorms are realized by the large
Hahn ring. The argument of Lemma~\ref{mx:represent} applies
to a finite type \(R\)-algebra directly since the completed
valued field has residue characteristic \(p\) and the same
cardinality bound. On the tilt the polynomial test already
suffices, also after smooth change. Properness and separatedness
give the unique lift since the generic point misses the boundary.

In a chart let \(q=|t|=r^{1/r_0}\). Require the same residue
map to compare tests. For mixed lifts \(j,j'\) use the distance
\[
              \max_i\frac{|j'(x_i)-j(x_i)|_{j'(F)}}
                                  {|j(d_i)|_{j'(F)}} ,
\]
where the norm is in the second quotient. For tilted tests
use the analogous formula in \(O\). Open and closed balls refer
to strict and weak bounds, respectively. An admissible integrally
closed ideal is \emph{ball stable} if its norm is constant on
open \(q\)-balls, in every strict chart in the mixed case.

\begin{lemma}[Smooth comparison]\ResultNode{Smooth comparison}\label{fr:arith-graph}\label{fr:arith-balls}
For a smooth map of mixed charts preserving the data, locally
at a boundary point there is a diagram of tilts
\[
          \operatorname{Spec}B_1\xleftarrow{u}Z
                          \xrightarrow{v}\operatorname{Spec}B_2
\]
with \(u\) \'etale, \(v\) smooth, giving the prescribed map on
the full boundary quotient, with \(u\) an isomorphism there.
The pulled-back labels agree. Every corresponding pair upstairs
admits a tilted lift through this diagram and gives a corresponding
pair downstairs, also for any test of \(Z\) in that tube.
On mixed evaluations the open and closed \(q\)-balls are
equivalence classes and project onto the respective balls.
Ball stability therefore pulls back by maps of window data.
\end{lemma}
\begin{proof}
A nonunit target log coordinate pulls back to its matched
source coordinate times a unit. Smooth pullback preserves the
reduced divisor, and the exponents match by \(T\). Lift the
unit factors and ordinary coordinates through \(S_1\) and reduce
in \(B_1\), retaining the exact log factors. This gives a smooth
coordinate map near the point. Indeed the coordinates give
bases of the differential fibres over \(R\) since the equations
have zero relative differential there. Smoothness makes the
pulled-back differentials independent
\cite[Tag \stacks{00TH}]{Stacks}, and reduction through the
common boundary quotients retains them since \(M_i\) are in the
respective squares. Apply the Jacobian criterion on the tilt.
Take the fibre product with the \'etale coordinate map of the
second tilt. The original map on the boundary gives a section
there. Remove its open and closed complement over the boundary.
The prescribed factorization gives identical labels and
monomials up to units. Hensel lifting gives the required tested
points. The common reduction implies \eqref{fr:arith-c} on
ordinary functions. Multiplying the log estimates by the
matched units gives the relative estimates too.

For \(r\le c<1\) the closed test is exactly congruence of
first digits up to norm \(c\) on all ordinary functions and to
relative error \(c\) on log slots, as before Lemma~\ref{mx:centres}.
Indeed the relative bounds first force the log norms to agree
and \(|p|\le r\) in the second quotient. Divide by common
multiplicative factors on those slots. Agreement on coordinates
extends to all functions by \'etaleness and equality on residues.
For this last step in the quotient at norm \(c\), differences of
finitely many algebra generators lie in a nilpotent ideal since
their norms are strictly below one. Thus both tests are
equivalences, including the open test by union over \(c<q\).
Changing the lift of a given evaluation costs at most \(r\).
Projection preserves the congruences by the same unit calculation.

Conversely prescribe the new target evaluation in its own
untilt \(U'\). For \(|h|=c\) the old source gives a compatible
map to \(U'/([h])\) by first digits. Lift over the new target
by smoothness through successive powers of \([h]\) and pass to
the limit. Division of the matched log values by the units
gives the required relative errors in the source, since the
old target factorization holds modulo relative error \(r\)
on taking first digits. Every nonunit source log slot is matched
by equality of the boundary supports. This proves surjectivity.
For an arbitrary source chart project to an open target chart
at its centre. Integral closure pulls back by \S\ref{fr:csmooth}.
\end{proof}

\subsection{Comparing all the intermediate centres}

Take any functorial tower rule as in Theorem~\ref{gl:ruletower}
over \(\mathbb F_p\). On smooth inputs with the \(s\) initial
labels and an admissible ideal it supplies ordinary blowups
\(Y_{i+1}\to Y_i\) in centre ideals \(C_i\) supported over
the boundary, with reduced proper stages isomorphic on its
complement with dense inverse image. Each stage has finitely
many nonempty labels \(B_{i,l}\), indexed by \(l\ge0\).
At and beyond the dimension of the input the centre is unit,
the labels form a parameter family covering exactly the inverse
boundary, the stage is regular and the input ideal invertible.
Every stage, centre and label pulls back by smooth maps of
inputs.

\begin{lemma}\ResultNode{Lemma}\label{fr:arith-centres}
On a tilt with ball stable ideal \(H\), the functions
\(|C_i|_b\) on lifted tests and the sets of labels through
their centres at each stage are constant on the open \(q\)-balls.
The assertion still holds for a smooth affine tilt \'etale in
the given coordinates with any admissible lists of log slots,
testing with a monomial \(M\) positive precisely in the log
slots and independently taking \(q=|x^\gamma|\), with
\(\gamma_i\ge1\) on the log slots and \(\gamma_i\ge0\)
elsewhere.
\end{lemma}
\begin{proof}
Adjoin variables \(U_i\) to the tilt and use the fibre product
with a second copy of the tilt at coordinates
\[
                         x_i+t d_iU_i,\qquad t=x^\gamma .
\]
Keep the diagonal section over \(t=0\), removing the other part
over zero, and invert \(1+tU_i\) in log slots. Both projections
are smooth near this section over \(M=0\). For the second the
coordinate determinant there is
\(1+\sum_i d_iU_i\partial_i t=1\) since every ordinary
derivative retains all log factors. Restrict to the common
smooth open. The labels have identical pullbacks.

The same holds for \(H\). At a test on this open a zero value of
\(t\) forces identical projections. Otherwise the projections
are at distance at most \(|t|\). Ordinary slots occurring in
\(t\) have norm strictly greater than \(|t|\), since at least
one log factor has norm below one, so \(|t|\) is unchanged.
To pass the upper estimate for \(|H|\) from the open ball
to its closed bound, fix the first test and lift the displayed
coordinates in \(O\langle U\rangle\) by \'etaleness modulo the
value of \(t\), then completeness. The solution at each integral
tuple has the prescribed residue and is unique by the open
diagonal. The bound on all strict tuples passes to the full
polydisc by taking Gauss norms on radii increasing to one.
Indeed the residue field is infinite and reduction of a
normalized restricted series is a polynomial. Reverse the
tests for equality. The tilt norm criterion and smoothness
now give equality of the pulled-back ideals.

Two tests in the indicated ball define a point of this diagram
by dividing differences by \(td_i\). Its centre lies on the
chosen smooth open by the residue condition. Pull back the tower
in both ways. Its inputs are identical, and the one lift by
properness projects to the prescribed lifts, proving both claims.
\end{proof}

\paragraph{Transfer of powers.}\label{fr:arith-power}
For an admissible ideal on either side with norm constant
on open \(q\)-balls, an integrally closed admissible ideal
on the other side represents a fixed positive integral power
of its norm on all pairs \eqref{fr:arith-c}. Any positive
multiple of the exponent is also possible.

Here the two finite calculations in the proof of
Theorem~\ref{mx:sup} apply without any displacement variables.
Indeed the \((p,M)\)-completion of \(S\) is \(p\)-torsion
free by flatness, with the required two \(M\)-adic quotients.
The coordinate \(p\)-basis of \(B\) from relative Frobenius
extends to that completion by completing the finite box
decomposition. Choose \(h\ge1\) with \(M^{h-1}\) in the ideal.
For mixed to tilt use the digit recursion at each canonical
lift with cutoff \(r^h\), then take a common \(p\)-power \(e\).
Approximate the output functions in \(B\) modulo \(M^{he}\)
and adjoin \(M^{he}\). The resulting maximum is the \(e\)-th
power of the desired norm since the cutoff is strictly lower.
All other partners cost at most \(r<q\). In reverse, the roots
of the split polynomials in that proof read the generator
norms with the cutoff as one ranges over sharp coordinate
representatives of the given evaluation, all in the same
open tilted ball. Each polynomial contributes the maximum
of \(|a_i|^{1/i}\) over its positive codegrees \(i\). Use a
common multiple \(e\) of the indices and take \(a_i^{e/i}\)
after approximation modulo \(M^{hi}\), adjoining \(M^{he}\).
These calculations apply in every test ring since they use
only its algebraic closedness on both sides and sharp
surjectivity. Close the ideals after any further powers.

\subsection{One ideal with prescribed multiplicities}

Let \(J\) be ball stable on \(X\). For \(D>0\) a tilted
ideal \(J^\flat\) is an integrally closed admissible ideal
of norm \(|J|_P^D\) on every corresponding test. Such an
ideal is ball stable by the first digit test. For integers
\(m,s'\ge0\), \(D,D'>0\) and \(A_i\ge0\) for \(0\le i<m\),
consider the data
\[
        \Theta=(D,m,(A_i),D',s'),\qquad
                    N(b)=\prod_{i<m}|C_i|_b^{A_i}
\]
with the tower taken for \(J^\flat\). Call \(\Theta\)
admissible if there is an open strict cover of the boundary
with such a tilted ideal on each chart and the following
properties.
\begin{enumerate}
\item \(Y_m\) is regular with the labelled parameter, support
and invertibility properties of the end of the tower. All
labels numbered at least \(s'\) are empty there.
\item \(Y_m\) is the normalized blowup of an admissible ideal
\(K^\flat\) with norm \(N^e\) for some positive integer \(e\)
on the chart.
\item An integrally closed admissible mixed ideal on the chart
has norm \(N(b)^{D'}\) for every pair.
\end{enumerate}
A \emph{window ideal} is an integrally closed admissible ideal
\(K\) on \(X\) with the last formula on every strict chart,
every tilt, every tilted ideal for \(D\) and every pair.

\begin{theorem}\ResultNode{Theorem}\label{fr:arith-window}\label{fr:arith-constants}
Admissible constants exist. For each such choice there is a
unique window ideal, ball stable. The tilted ideal exists
uniquely on every strict chart. All these norm prescriptions
are preserved by smooth maps of the data.
\end{theorem}
\begin{proof}
Use a finite open strict cover by Lemma~\ref{fr:arith-cover},
taking \(D=D'=1,\ m=s'=0\) for empty boundary. Otherwise
take a common \(D\) by transfer and \(m\) at least the maximum
tilt dimension, then \(s'\) bounding the indices as required.
Choose the \(A_i\) so the product \(L\) of the transformed
centres to these powers is very ample over each affine tilt.
In fact, start with \(L_0=1\), then use
\(L_{i+1}=C_i L_i^{h}\) on \(Y_{i+1}\) for one \(h\)
making \(C_iL_i^{h-1}\) generated on all charts. The embedding
of its blowup, unchanged by the invertible twist, combined
with the preceding embedding by Segre gives this very ample
ideal. Its factors are invertible since all stages are integral.

For \(f:Y_m\to\operatorname{Spec}B\) take \(K^\flat=f_*L\),
an ideal by normality and proper birationality. It extends to
\(L\). Enlarge the sections defining the closed embedding to
generators of the direct image. Projection to the old sections
shows that the resulting proper map is still an immersion.
Its image and the ordinary blowup are both the reduced closure
of the same graph off the boundary. This gives the second
property with \(e=1\) by regularity of \(Y_m\). Its norm is
constant on open balls by Lemma~\ref{fr:arith-centres}.
Reverse transfer and a common multiple give \(D'\).

For arbitrary strict charts use the diagram of
Lemma~\ref{fr:arith-graph} towards a witnessing open chart.
Pull the latter tilted ideal back by \(v\). Its norm at every
test of \(Z\) is \(|J|_P^D\) for any mixed partner of the
first projection, also when the mixed map is a smooth change
and \(J\) is extended. On double overlaps over the first tilt,
choose a single mixed partner for the common projection.
The norms agree, hence the ideals agree by integral closedness
under smooth change. Together with the unit ideal outside
the boundary this is \'etale descent data. Descend by
\S\ref{fr:csmooth}. Every test lifts over the section on
the boundary. This gives existence and uniqueness and also
shows equality of pullbacks on any such diagram. Thus both
towers agree on \(Z\), with all centre norms and label tests.

On intersections of witnessing open charts this comparison
gives identical \(N\)'s for a given mixed evaluation. Hence
the mixed ideals glue by the norm test, using the unit ideal
off the boundary. The diagram from an arbitrary strict chart
gives the full formula, and also that formula for the pulled-back
ideal on any smooth source. Uniqueness follows by testing on
the open cover. The first-digit test and Lemma~\ref{fr:arith-centres}
give constancy on the required mixed balls.
\end{proof}

\subsection{Transport of individual labels}

Let \(W=\operatorname{Bl}^\nu_K X\). A point has colour \(l\)
if it is the lifted mixed centre of some pair on some strict
chart whose tilted lift to \(Y_m\) has centre on \(B_{m,l}\).
Use every test ring and every natural index in this definition.

\begin{theorem}\ResultNode{Theorem}\label{fr:arith-regular}\label{fr:arith-change}
With the first \(s'\) colours, \(W\) is again a window with
the same \(n,r_0\) and the extended \(T,\pi\). All remaining
colours are empty. The ideal \(J\mathcal O_W\) is invertible.
Every map of window data preserves admissibility of the same
constants, pulls back \(K\), gives the normalized blowup by base
change and pulls back every individual colour.
\end{theorem}
\begin{proof}
The modification is proper, finite type by excellence
\cite[Tags \stacks{07QW}, \stacks{07QV}]{Stacks} and
isomorphic on the dense boundary complement. Thus \(p\)
remains regular, giving flatness and the required assertions
on \(T,\pi\). Work on a witnessing open chart. The ideals
\(K^e,(K^\flat)^{D'}\) have identical norms at all pairs,
with normalized blowups unchanged. Their norms are constant on
the open \(q\)-balls by Lemma~\ref{fr:arith-centres} and
Theorem~\ref{fr:arith-window}.

Use Lemma~\ref{mx:centres} and Theorem~\ref{mx:transfer}.
We detail two changes in this application. First one can extend
the affine chart over \(R\) to \(\mathbb Z_p\). This flat
map has geometrically regular fibres, by the identical residue
field and characteristic zero on the generic fibre. Thus it
preserves regularity and normality on our Noetherian schemes
\cite[Lemma 10.163.8 and Tag \stacks{00OF}]{Stacks}, and
commutes with normalization of the blowup by finiteness and
density. It induces the identity modulo \(p\), hence on all
boundary schemes. Near any given boundary point the new mixed
base can be taken integral. Indeed its finitely many components
are disjoint. Separate the others on the special fibre by
inverting a lifted function nonzero at the point, and omit
components disjoint from that fibre. Use the corresponding
open on the tilt by the common boundary quotient. If necessary
shrink both to matching principal opens by lifting the same
denominator. Their boundary completions come from the common
\((p,M)\)-completion as in \S\ref{fr:arith-power}. The mixed
base is faithful, the tilt is smooth and the log slots give the
two boundaries. These are the paired chart hypotheses. The
required strict radius is \(q>r\). The comparisons of first
digits above include the discs of Lemma~\ref{mx:balls}, since
the normalized coordinate bounds hold with the indicated residue
and application to \(p-Mg\) gives the equation bound \(r\)
times the displacement.

Second, all test rings give the same centre comparison. Given
any one, use \cite[Corollary 5]{frP} as in
Lemma~\ref{mx:represent} to embed its fraction field and the
original large Hahn field separately into a still larger Hahn
field, with value group \(\mathbb R\). The maps on the respective
untilts are isometric and the centres and correspondence conditions
are preserved. The resulting order homeomorphism agrees with
the original one since every centre was already represented.
Matching branch parameters also retain their norm equalities
since changing a generator by a local unit costs nothing at any
generization.

We have therefore obtained a homeomorphism of boundaries
matching all lifted pairs, and strict crossings on the new
mixed model. These descend to the original local ring.
Indeed the branch primes contain \(p\), so correspond under
the identity on the special fibre, and their reduced ideals
extend exactly. Regularity descends by flatness, principality
by the local generator count and independence in the cotangent
space by testing the images. Thus the resulting local equations
can be used for the comparison of branch norms as well.

Each colour is exactly the inverse image of \(B_{m,l}\) under
this identification. To check a witness from any other chart
project to the open in use by Lemma~\ref{fr:arith-graph}.
The two towers over the diagram are identical with all labels.
Conversely take a test at the given mixed centre and any
partner. Thus the colours are closed with the indicated
support and cut at \(s'\), and individual branches match by
specialization. The transform of \(J\) is invertible by
Theorem~\ref{mx:transfer} applied also to \(J^D,J^\flat\)
and flat descent. Explicitly, transport the exponent vector
of the generator of \(J^\flat\) in the matched branch equations
to a monomial \(h\). At every centred test \(|J^D|=|h|\).
The dominating valuation test in that theorem gives containment
in \((h)\), then equality by a single centred test after
division. Finally the dimension formula at a point on the
boundary gives local dimension
\(a-\operatorname{trdeg}_{\mathbb F_p}\kappa(w)\)
by birationality. This is at most \(n\).

For smooth change take an open strict chart upstairs mapping
to a witnessing one. As in Theorem~\ref{fr:arith-window}
descend the tilt ideal \(J^\flat\). The two pulled-back towers
agree. Descend the end conditions from the \'etale diagram,
including regularity, invertibility and the individual reduced
labels with their independent cotangent classes. Off the
boundary all labels are empty even if \(m\) is smaller than
the new dimension, by smooth comparison with the unit input
with empty labels on \(\operatorname{Spec}\mathbb F_p\).
Also descend the pullback of \(\overline{K^\flat}\).
Its norm is \(N^e\) by the common tower, giving equality on
the double overlap by the tilt norm test. Its normalized blowup
therefore gives the required \(Y_m\) by \'etale comparison,
since isomorphisms agree on overlaps by generic density.
The mixed norm prescription already pulls back. Thus the same
constants are admissible. The normalized blowup pulls back by
\S\ref{fr:csmooth}. At every upstairs boundary point take
a centred test and project, using the tilted diagram. The
identification of colours by any such test proves the last
assertion for all indices.
\end{proof}

\subsection{Contraction and its sharp length}

For a coherent ideal \(I\) use the supremum \(b_I(P)\)
of \(|I|\) on the closed \(q\)-ball in each strict chart.
A supremum ideal of degree \(d>0\) means an integrally closed
admissible ideal of norm \(b_I^d\) for every such test.

\begin{lemma}\ResultNode{Lemma}\label{fr:arith-sup}
For fixed degree there is at most one supremum ideal. It is
ball stable and pulls back with that degree. If
\(\pi^H\subset I\), one exists for some degree.
\end{lemma}
\begin{proof}
Use norm detection and Lemma~\ref{fr:arith-balls}, which
identifies all values on projected balls. For existence apply
the digit calculation of \S\ref{fr:arith-power} to \(I\)
at precision \(r^{H+1}\), using only canonical lifts. The
resulting list of tilt functions with cutoff computes the
\(e\)-th power of the norm there. Canonical lifts of the
tilted closed ball give exactly the mixed evaluations in the
closed ball by the first digit test and choice of exact sharp
representatives. Thus no constancy of \(|I|\) is needed.
Expand each output \(c\) on the tilt by \'etaleness in
\(x_i\mapsto x_i+d_i Z_i\), with coefficients \(c_\lambda\).
By uniqueness with the prescribed residue, this parametrizes
the ball for \(|Z_i|\le q\). Gauss maxima show that the list
\[
        t^{|\lambda|}c_\lambda\quad
        (|\lambda|<r_0(H+1)e),\qquad M^{(H+1)e}
\]
gives \(b_I^e\), the omitted terms being bounded by the cutoff.
The ball is unchanged at each member, so reverse transfer
applies. Take common powers on a finite open cover and close.
The projection assertion gives equality on overlaps by norm
detection and the prescription on every chart.
\end{proof}

Starting at \(X\), at each stage \(j<L\) take a degree
\(d_j\) and supremum ideal \(J_j\) for the transform of \(I\),
admissible constants for \(J_j\), then the normalized blowup
of its window ideal \(K_j\) with the prescribed new labels.
Call this a window tower. For each number of labels use a fixed
rule as above.

\begin{theorem}\ResultNode{Theorem}\label{fr:arith-tower}\label{fr:arith-length}
A window tower pulls back along any map of data, with unchanged
length, degrees and constants. Any tower with these choices on
the source is that pullback, including both ideals and every
colour at each step. For \(\pi^H\subset I\) towers exist at
every length and all towers of length \(L\ge r_0H\) principalize
\(I\). For \(n\ge2\), \(H\ge1\), this bound is optimal, even
with a single initial label.
\end{theorem}
\begin{proof}
The assertions about change follow by induction from
Lemma~\ref{fr:arith-sup} and Theorem~\ref{fr:arith-regular}.
Each new projection is smooth by base change. Use the dimension
bound of the source on its tower. This uses no support bound
on \(I\). Under the inclusion, existence follows by the same
induction since the inclusion persists.

Take a test at the last level and project, keeping the untilt.
Write \(\eta=|I|\) there. For the transform at level \(j\)
write \(s_j\) for the supremum on the open unit ball with fixed
residue, \(b_j\) for that on the closed \(q\)-ball. Then
\[
                  s_{j+1}\le b_j\le\max(\eta,q s_j).
\]
Indeed on the next model \(J_j\) is generated locally by
a monomial times a unit, so its norm is fixed on the open
unit ball. At every projected evaluation
\(|I|^{d_j}\le |J_j|\), and at the given projection the
right side equals \(b_j^{d_j}\). This proves the first
inequality without smoothness of the modification. The second
is Corollary~\ref{mx:schwarz} on each generator. The expansion
\(x_i\mapsto j_*(x_i)+j_*(d_i)Y_i\) at a chosen lift has
equation \(p-[c]H_*(Y)\), \(|c|=r\), and fills precisely the
required balls by Lemma~\ref{mx:balls} and \'etale uniqueness.
Here one can work over the large Hahn ring for the final
centred tests.

For \(L>0\), \(s_0\le1\) and \(\eta\ge q^{r_0H}\) imply
\(b_{L-1}=\eta\) as soon as \(L\ge r_0H\). At each final
boundary point divide \(I^{d_{L-1}}\) by the generator of
the transformed \(J_{L-1}\) as in Theorem~\ref{fr:arith-regular}.
This proves invertibility. The case \(H=0\) is immediate.

For sharpness take
\[
 V=R[\tau]/(\tau^{r_0}-p),\qquad X=\operatorname{Spec}V[y],
             \quad T=(\tau),\qquad I=(y,\tau^{r_0H}).
\]
This is regular flat of dimension two since \(V\) is a discrete
valuation ring by Eisenstein and reduction modulo \(p\).
Use the one label \(V(\tau)\). At every stage \(X_j\) there
is a map \(\operatorname{Spec}V[Y]\to X_j\) with
\(y=\tau^j Y\), an isomorphism after inverting \(\tau\).
Start with the identity. Pull back \(K_j\) and take generators
\(h_i(Y)\). We claim
\[
                      (h_i(\tau Z))_i=(\tau^a)\subset V[Z]
\]
for some \(a\ge0\).

Use one untilt \(W(O)/(p-[b]^{r_0})\) with \(\tau=[b]\),
\(0<|b|=q<1\). At \(Y=\tau z,\tau z'\) for integral
\(z,z'\) with \(|z-z'|<1\), the differences on the local
ring at \((\tau,Y)\) are bounded by \(q|z-z'|\), by unit
denominators. In an open strict chart of \(X_j\) at its image
the pulled-back log product for \(T\) generates \((\tau)\).
Thus one slot is \(\tau\) times a unit and all others are units.
Cancelling the fixed factor gives the same bound relatively.
So ball stability gives equality of the two maxima of
\(|h_i|\), without any smoothness assumption on this map.

Take \(a\) the least coefficient order among the nonzero
\(h_i(\tau Z)\). If the reductions after division by
\(\tau^a\) had a common zero, lift it to \(z\) in this untilt.
The maximum at \(z\) after division is less than one. But
for a polynomial with nonzero reduction expand at \(z+w\).
As \(|w|\) tends to one from below the lowest term with unit
coefficient strictly dominates, giving norms tending to one.
This contradicts constancy. Thus the divided polynomials
generate the unit ideal modulo \(\tau\), and also after
inverting it by support. This proves the claim. Substitution
\(Y=\tau Z\) now lifts to the blowup and then its normalization
by dominance and normality, proving induction. At \(L<r_0H\)
the pullback of the transform is
\(\tau^L(Y,\tau^{r_0H-L})\), nonprincipal at \((\tau,Y)\)
by height after cancellation.
\end{proof}
\sectionbreakifneeded
\section{Divisibility and lifts in Witt vectors}\label{fr:witt}

A displacement of a point through a window tower can change the
untilt. To differentiate this displacement we must lift the entire
family before imposing the square-zero truncation. Even for a
fixed equation one must distinguish vanishing of a quotient norm
from divisibility in the original ring.

\subsection{A fixed primitive equation}

Let \(R_0\) be a perfect \(\mathbb F_p\)-algebra with
power-multiplicative nonarchimedean seminorm \(\alpha\le1\).
Write \(\lambda,\Lambda\) for the suprema on Teichm\"uller
digits weighted by \(p^{-i}\) and by one, respectively.
Fix \(\pi=[u]+pw\) in \(W(R_0)\), \(w\) a unit and
\(\alpha(u)\le p^{-1}\). Write \(H_q\) for the quotient of
the \(q\)-Gauss seminorm over \(\lambda\) by \(T-\pi\),
\(0\le q\le p^{-1}\). A coefficient is stable if it has
seminorm zero or the first digit strictly dominates in
\(\lambda\).

Two details affect the use of \cite[\S5]{frKed}.
The uniqueness assertion in Lemma 5.10 fails for
\(R_0=\mathbb F_p\times\mathbb F_p\) with the trivial norm,
\(\pi=p\). For complementary coordinate idempotents \(e,f\)
in the Witt ring take \(x=e+\pi f,\ y=f+\pi e\).
Then \(xy=p\) and both \((0,1),(1,0)\) maximize
\(q^{i+j}\lambda(x_i y_j)\) throughout \(0<q\le p^{-1}\).
Even for one pair take the stable coefficients \(e+pf,f\).
Their product \(pf\) has \(\lambda=p^{-1}\), but presentation
\(Tf\) gives \(H_q\le q\), contradicting the intermediate
estimate (5.11.1) for \(q<p^{-1}\). The following argument
uses division as in the author's errata for the rescaling step,
which credit L.~Ye, and keeps the first maximal coefficient.

\begin{proposition}\ResultNode{Proposition}\label{fr:witt-norm}
The conclusions of \cite[Theorem 5.11(a,b)]{frKed} hold.
The seminorm \(H_q\le\lambda\) is power-multiplicative, and
multiplicative for multiplicative \(\alpha\). Over complete
separated \(R_0\) stable presentations
\(x=\sum a_i\pi^i\) exist, and
\[
                     H_q(x)=\max_i q^i\lambda(a_i)
\]
already if just the first maximizing coefficient is stable.
\end{proposition}
\begin{proof}
Use \cite[Lemma 4.1, Corollary 4.2]{frKed} for the digit
seminorms. Pass first to the separated completion. It remains
perfect by continuity of inverse Frobenius, and Witt vectors
complete for \(\lambda\) by completing finite lists of digits.
Indeed the tails are uniformly small and finite carry formulae
uniformly continuous on bounded inputs. Quotient seminorms on
the original ring are unchanged. Approximate the positive
coefficients of a polynomial presentation, using \(x\) minus
their evaluation for the constant. Thus multiplicative assertions
descend. In the complete case use \cite[Lemmas 5.5, 5.7]{frKed}
for stable representatives modulo \(\pi\) and successive division,
using digit convergence. Explicitly replacing \([a]+pz\)
by \([a]-[u]w^{-1}z\) either has the first digit dominating
in \(\lambda\), if \(\alpha(a)>\alpha(u)\Lambda([a]+pz)\),
or contracts \(\Lambda\) by at least the factor \(\alpha(u)\).
In the first case all digits are bounded by \(\alpha(a)\).
In the latter case infinite iteration the subtracted multiples
have summable multipliers in \(\lambda\). This also proves
existence without a change of topology.

For \(s>1\) use \(\lambda_s\) defined by \(\alpha^s\).
Since \(w\) acts isometrically,
\[
      \lambda_s(\pi z)=p^{-1}\lambda_s(z)>
                         \alpha^s((\pi z)_0)\qquad(z\ne0).
\]
Pass to \(s=1\) by continuity (uniformly small tails) for
the equality. The strict assertion at \(s>1\) shows that a
nonzero stable coefficient plus a perturbation of strictly
smaller norm cannot be in \((\pi)\). Indeed its leading digit
retains the full norm for \(s>1\) near one.

Truncating gives the claimed upper bound. Suppose a polynomial
presentation had smaller maximum than \(M=\max q^i\lambda(a_i)>0\),
first attained at \(j\). In the difference the constant term
belongs to \((\pi)\). Divide it by \(\pi\), add the quotient
to the next coefficient and cancel \(\pi\). Its weighted
contribution increases by at most the factor \(qp\le1\).
Up to \(j\) all such contributions are strictly below \(M\).
At \(j\) this puts the stable coefficient with a strictly smaller
perturbation in \((\pi)\), impossible. If \(q=0\) use \(j=0\)
directly. In the \(l\)-th power of a stable presentation all
terms through index \(lj\) except \(a_j^l\) have a factor of
index below \(j\) and hence strictly smaller weighted norm
than \(M^l\). The exceptional term is stable of full norm by
expansion about its leading digit and power-multiplicativity.
The first-maximum formula proves the claim. With multiplicative
\(\alpha\) use the same argument on two presentations and the
sum of their first maximizing indices. Zero seminorms follow by
submultiplicativity.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:primitive-closure}
For multiplicative norm \(\alpha\), the kernel at \(q=0\) is
\(W(R_0)\cap\pi W(\widehat R_0)\). If
\(u\widehat R_0\cap R_0=uR_0\) for \(u\ne0\), divisibility
descends to \(W(R_0)\). In general the divisibility and
association assertions in \cite[Remarks 5.14--5.15]{frKed}
require qualification.
\end{proposition}
\begin{proof}
At zero we measure distance to \(\pi W(R_0)\). Multiplication
by \(\pi\) scales distances by \(p^{-1}\), proving the kernel
statement. The intersection condition lets us recover the first
digit of a multiplier from \(x=\pi b\). Subtract \(\pi[b_0]\)
and divide by \(p\), then repeat. For \(u=0\) this is immediate.

Take \(O=\mathcal O_{\mathbb C_p^\flat}\), \(u\) a compatible
sequence of roots of \(p\). The element \(p-[u]\) generates the
Fontaine kernel as in \S\ref{mx:witt}. Among the uncountably
many compatible sequences of roots of unity \(z\) with
\(z^\sharp=1\), choose one transcendental over
\(\mathbb F_p(u)\). Then
\(p-[uz]=(p-[u])b\) in \(W(O)\), \(b_0=z\).
Approximate every digit of \(b\) to every precision \(p^{-m}\)
by a countable list \(r_i\) algebraically independent over
\(\mathbb F_p(u,z)\). This is possible recursively since every
ball is uncountable. Take the subring
\[
 R_0=\mathbb F_p[u,uz,r_1,r_2,\ldots,(1-u)^{-1},(1-uz)^{-1}]
                     ^{\mathrm{perf}}\subset O .
\]
The inversions ensure primitivity also at \(p=2\), since
\(2-[u]=[u]+2(1-[u])\). Thus \(b\in W(\widehat R_0)\),
but \(z\notin R_0\). Indeed \(u\) is transcendental by its
norm, and no \(p\)-power of the ratio \((uz)/u\) lies in the
localized polynomial ring on these independent variables,
by reduction modulo \(u\). Hence divisibility fails on first
digits.

Equality of the two seminorms at all radii survives. In the
completed ring any such multiplier for \(p-[u']\) is a unit.
Reduce to Witt vectors of the perfect quotient by the elements
of norm below one. There \(p=pb\), so the first digit is one
modulo that ideal and is a unit by geometric summation.
Rescaling the variable by this unit is isometric. Use the
completion comparison of Proposition~\ref{fr:witt-norm}.
\end{proof}

\subsection{An equation varying over an open polydisc}

\begin{proposition}\ResultNode{Proposition}\label{fr:witt-scalar}
Let \(O\) be any complete perfect valuation ring of characteristic
\(p\) with nontrivial real rank-one norm. Put \(W=W(O)\),
\(A=W[[Y_1,\ldots,Y_l]]\), \(D=A/(\Phi)\), with
\(\xi=\Phi(0)=[a]+pu\) distinguished. Then \(D\) is local,
a completely integrally closed domain. At tuples \(y\) in
the open unit polydisc over \(O\) use \(Y_i=[y_i]\) and
the quotient by \(\Phi([y])\). The supremum norm on \(D\)
is multiplicative and complete and for \(0\ne d\in O\)
\[
                  \|f\|\le |d|\ \Longleftrightarrow\ f\in[d]D .
\]
A divisor \(w\) of a nonzero Teichm\"uller element generates
\([d]D\) for any \(|d|=|w(0)|\). A finitely generated ideal
whose norm nowhere exceeds its positive norm at zero generates
the same scalar ideal with that norm.
\end{proposition}
\begin{proof}
The valuation calculation of \S\ref{mx:witt} through the
description of each nonzero class as a multiplicative
representative times a unit used only the digit calculation
and completeness. Thus \(U=W/(\xi)\) has this property,
as does every quotient under consideration since reduction
to residue Witt vectors kills the increments. Evaluation is
unique even for unrestricted \(W\)-algebra maps with those
variable values, by bounding the images of the tails by
\(\max|y_i|^m\) at order \(m\).

Multiplication by \(\Phi\) preserves variable order as \(\xi\)
is regular. Thus the ideal is closed and \(D\) is complete
and separated in that order (adjust compatible representatives
by multiples successively), with associated graded \(U[Y]\).
Hence it is a domain. Suppose \(cz^j\in D\) for all \(j\ge0\)
with \(c\ne0\), \(z\in\operatorname{Frac}D\). The corresponding
initial fractions satisfy the same conditions over \(U[Y]\).
Any polynomial denominator over \(\operatorname{Frac}U\)
would have unbounded exponent, and the Gauss norm bounds
the coefficients of the resulting polynomial by one on taking
\(j\)-th roots. Subtract a lift of this initial polynomial
from \(z\). The binomial formula retains the condition with
the same \(c\). Iteration raises the order strictly, giving
\(z\in D\) by completeness and separation after multiplication
by a fixed denominator.

For \(\Phi=p-[b]H\), \(0<|b|<1\), use
Lemma~\ref{mx:division}. For a finite residue field replace
its simultaneous avoidance step as follows. For each first
digit series select a term above the required strict bound.
Choose an open box of radii below and sufficiently near one
retaining these inequalities. Shrink it away from one, so
only finitely many terms can matter. Avoid the finitely many
hyperplanes in log radii giving ties. Perfection supplies
dense values by successive roots. Every tuple of the chosen
norms now works by strict dominance.

For general \(\Phi\), rescale \(Y\) by \([t]\) with
\(|a|\le |t|<1,\ t\ne0\), and divide the equation by \(u\).
This gives the previous form with \(b=t\). The suprema increase
to the original one, proving multiplicativity. The rescaling is
injective since in degree \(m\) it acts by \([t]^m\) on
initial forms. If \(\|f\|\le|d|\), the rescaled initial form
is divisible by \([d]\), so each original coefficient \(c\)
satisfies \(|t|^m|c|\le|d|\). Pass to the limit and subtract
\([d]\) times a lift of the quotient form. Iterate in variable
order to get divisibility. The converse follows by evaluation.
For completeness note that \(\xi\) is regular modulo \([t]^j\).
Indeed from \(\xi v=[t]^jw\) reduce modulo \(\xi\), then cancel.
Thus \(\Phi\) is regular there by ascending degrees. The
quotient is complete and separated for \([t]\) as in
Lemma~\ref{mx:division}, giving norm completeness.

For \(wv=[c]\ne0\), multiplication forces the two norms at
zero to equal the respective suprema. Divide by the scalar
of that value and use invertibility of a series with unit
constant class in \(U\). The same argument on a generator
attaining the maximum at zero proves the ideal assertion.
\end{proof}

\subsection{Displacements of the rooted base}

Fix a regular flat separated scheme \(E\) of finite type over
\(\mathbb Z_{(p)}\), an element \(T\) which is a parameter
where it vanishes, \(p\in(T)\), and an ideal \(I\). For a
root order \(r_0\ge3\) use
\[
       E_*=\operatorname{Spec}_E
       \mathcal O_E[t,w,w^{-1}]/(t^{r_0}w-T),\qquad \tau=t^{r_0}w .
\]
This is regular of dimension at most \(\dim E+1\), by the
parameter condition at zero and elimination of \(w\) elsewhere.
The defining equation and \(t\) form a regular sequence there,
so \(t\) is regular and the base is flat over the integers by
density of \(t\ne0\). Use one label \(t=0\), boundary \((\tau)\)
and root ideal \((t)\). Take two window towers with these data.
The first principalizes \(I+(\tau^{N-1})\). In its last stage
retain the open \(U\) where this ideal is generated by
\(\tau^{N-1}\). The second starts there with the product
of two jet ideals specified below. We require only the given
tower properties through the two stated lengths. Their existence,
with the required geometry, is proved in the next section.

Use \(h\ge0,\ N\ge h+3,\ c\ge1\), writing
\(r=|\tau|,\ q=r^{1/r_0}\) and \(0<r<1\) on our tests. A
base move is a pair of evaluations in one open strict base chart
with identical residue maps and distance \(<r^N\), over the
same \(O\) but possibly in different untilts. A pair upstairs
is related by a move if its projections are.

\paragraph{Distances at higher precision.}\label{fr:witt-chart}
The comparison of open charts in Lemma~\ref{fr:arith-balls}
extends to all closed distances \(\delta<1\), also below
the first digit precision, and all strict distances up to one.
For representatives \(j,k\) with the closed bound in the
quotient by \(kF\), write \(L=(kF,[b])\) in \(W\), \(|b|=\delta>0\).
Coordinate congruences give congruences on the whole chart
modulo \(L\), by \'etale uniqueness with fixed residue.
At each log coordinate remove a common multiplicative factor
of its norm. The resulting units agree modulo \(L\).
Applying the bounds to \(F=p-Mg\) gives
\[
                 kF-jF\in [a]L,\qquad |a|=|M| .
\]
Thus \(L=(jF,[b])\) by moving the multiple of \(kF\) across
and dividing by a unit. This proves symmetry. It gives
congruence on the local ring, including arbitrary representatives
of the same evaluations. For branch equations the relative
assertion survives a change by a unit, and is independent of
representative by cancellation in its own untilt after division
by the multiplicative factor. The nonunit slots on either chart
are exactly the prime factors of the boundary, proving chart
independence. Use the union of smaller bounds for strict tests.

In particular let \(J\) be the expansion at \(j\) with
\(x_i\mapsto jx_i+j(d_i)Y_i\) and let \(\tau_l\) lift \(\tau\).
In any strict base chart with \(M\) generating the boundary,
\(J((j\tau_l)^NY)\), meaning substitution in the variables
of the expansion, gives a move at \(Y=[y]\), \(\max |y_i|<1\).
Indeed the distance \(\delta'\) is initially below one, and
\(\tau_l=u M+vF\) locally for a unit \(u\). In the new untilt
\(|jF|\le r\delta'\), so the scaling has norm exactly \(r^N\).
This proves the claim even for arbitrary lifts here.

\subsection{The two determinant norms}

In a rooted base chart let \(\tau_l\) now be a unit times a
power of a log coordinate lifting \(\tau\). Use every list of
\(c\) lifts \(g_i\) of members of \(I\) and every decomposition
in \(W\)
\[
 \begin{aligned}
 jg_i&=(j\tau_l)^{N-1}u_i+b_i jF,\qquad
                   v_i=jg_i-b_i jF,\\
 P_i&=j\partial g_i-b_i j\partial F .
 \end{aligned}
\]
Here the derivatives \(\partial\) are the linear Taylor
coefficients, hence logarithmic on log slots. Measure in the
untilt, using all choices of columns, and put
\[
 \mathcal A=\max(r^{h+1},\sup|\det P|),\qquad
 \mathcal B=\max(r^N\mathcal A,\sup|\det(v,P_*)|),
\]
using \(c\) and \(c-1\) derivative columns respectively.
Empty suprema are zero. On \(U\) the second input consists
of the product of the two integrally closed admissible ideals
of these norms. For now assume these ideals given.

\begin{lemma}[Sharp comparison of the numerical data]\ResultNode{Sharp comparison of the numerical data}\label{fr:witt-jets}
The norm of \(I+(\tau^{N-1})\) is unchanged for displacements
of distance at most \(r^N\) with the same residue map. If
\(|I|\le r^{N-1}\), this holds for \(\mathcal A,\mathcal B\)
as well. More generally the latter calculation in a single log
chart, allowing \(|M|\) different from \(r\), needs only
\[
                     N\ge h+1,\qquad r^N|M|\le r^{h+2}.
\]
The resulting bounds \(h+1\) if \(|M|\le r\), and \(h+2\)
without that restriction, are sharp.
\end{lemma}
\begin{proof}
First change only the representative of the same evaluation,
writing \(\xi=jF,\ j_1=j+\xi\delta,\ j_1F=u\xi\) for a unit
\(u\). The two images of \(\tau_l\) are associates in \(W\).
Take \(ub_i'=b_i+\delta g_i\), keeping \(v\) unchanged by
rescaling \(u_i\). Modulo \(\xi\), \(\delta\) is a derivation,
with coordinate column \(e\) obtained by dividing by \(jx_l\)
in log slots. Indeed \(j_1 x_l/jx_l\) is a unit congruent to
one modulo \(\xi\) by cancellation there. For \(f=j\partial F\)
we have \(u=1+fe\) and
\[
                         P'=P(1-ef/u)
\]
in the untilt. This column operation has determinant \(1/u\)
so preserves the maxima of minors, also with the fixed border.

For an actual displacement take \(d=[a]\), \(|a|=r\).
Choose sharp representatives \([\delta_i]\) in the second
untilt of the coordinate differences divided by \(j(d_i)d^N\).
Use \(k=J(\Delta)\) with \(\Delta_i=d^N[\delta_i]\).
These series converge in \(W\) even at the closed bound.
By \'etale uniqueness on coordinates and residues \(k\) reads
the new evaluation, and \(kF\) generates its equation ideal.
The log slots change relatively by multiples of \(d^N\), so
the norms of \(M,\tau\) are unchanged. Also
\(kF-jF\in(jM)d^NW\). Hence norms of a fixed Witt vector
in either quotient agree after clipping below at \(r^N|M|\),
by testing divisibility modulo either equation by each
multiplicative scalar above that cutoff. Since \(kg-jg\in
d^NW\), the first assertion follows. The possible \(b_i\)
for each \(g_i\) are identical, by testing modulo \(d^{N-1}\).
With tildes denoting the new data,
\[
 \widetilde P_{i\ell}-P_{i\ell}\in d^Nj(d_\ell) W,\qquad
              \widetilde v-v=P\Delta+O(d^{2N}).
\]
The first inclusion uses the coordinate factor in the log
derivative, and the second is Taylor expansion with \(b_i\)
fixed. These give equality for \(\mathcal A\).

Divide the bordered first column by \(d^{N-1}\), so the new
floor is \(r\mathcal A\ge r^{h+2}\), sufficient for the
clipped comparison. Work in the old quotient. With derivatives
fixed the change of the divided column costs at most
\(\max(r\mathcal A,r^{N+1})=r\mathcal A\) by expansion into
ordinary minors. Terms with both kinds of changes also cost
at most \(r^{N+1}\). For derivative changes alone with original
first column, this same bound applies if every \(|v_i|\le r^N\).
Otherwise take \(|v_s|>r^N\). Each error row with first entry
zero is an integral linear combination of rows having just
one derivative entry \(v_s j(d_\ell)\). Such a row is the
difference of the row for \(x_\ell g_s\) with coefficient
\(j(x_\ell)b_s\) and \(j(x_\ell)\) times row \(s\), also with
divided first entries. Multilinearity bounds even terms with
several errors by \(\mathcal B/r^{N-1}\). Reverse the move
to obtain equality. For \(r=1\), if allowed, both floors
already give one by residue agreement.

For sharpness take odd \(p\), a log variable \(x\), ordinary
\(y,z\), \(\tau=x^e\), \(jx=[t]\) with \(0<|t|<1\), and
\(jy=jz=0\), \(d=[t]^e\). With \(F=p-x^e y^2\), \(I=(z^2)\),
\(c=1,\ N=h\ge1\), moving \(z\) to \(d^N\) raises
\(\mathcal A\) from \(r^{N+1}\) to at least \(r^N\).
All initial derivative rows vanish. With \(F=p-x^a y\),
\(0<a<e,\ I=(z^2,y),\ c=2,\ N=h+1\), initially only
the \(y\)-column may be nonzero and the values vanish.
Thus \(\mathcal A=r^N,\ \mathcal B=r^{2N}\).
Move \(y\) to \(d^N\). Take \(g_1=z^2,\ b_1=d^{N-1}\),
\(g_2=y,\ b_2=0\). These decompositions are allowed and
the border with the \(y\)-column has norm
\(r^{2N-1}|t|^a>r^{2N}\). These examples concern the numerical
hypotheses alone.
\end{proof}

\subsection{A smooth comparison above a displacement}

At a stage \(X\to E_*\) use the induction assumption that
every base move of the image of an integral point lifts, with
the same centre and the same norms of all local boundary
parameters. The lift is unique by separatedness and the
isomorphism off the boundary. This holds on \(E_*\) and
passes to a retained open at any such centre. Work for now
with all test rings of \S\ref{fr:windows}.

\begin{lemma}\ResultNode{Lemma}\label{fr:witt-motion}
Under this assumption a displacement from a given point of
\(X\) has an algebraic presentation with parameters \(b_i\)
of norm below one, fixing the point at zero. With parameters
fixed it carries the closed \(q\)-ball about that point into
the closed \(q\)-ball about its image. On the tilt it gives
two smooth projections near the corresponding zero-section
point with identical colour pullbacks. Points of this
correspondence specializing there in the punctured tube
give pairs of tilted partners of points related by a base
move, and every such move admits these partners.
\end{lemma}
\begin{proof}
Choose open strict charts on the base and on \(X\) at the
centres, indexing base data by \(0\) and writing \(y_i\) for
base coordinates. Lift the map locally to
\[
        \phi:S_0\longrightarrow S,\qquad
       \phi(M_0)=uM,\qquad\phi(F_0)=wF
\]
with both multipliers units. Indeed lift log coordinates as
their boundary monomials times units using unique factorization
and the equality of the boundary ideals. Products then give
the first formula. Lift the others arbitrarily and pull back
the \'etale coordinate presentation of \(S_0\). Keep the
prescribed sheet modulo \(F\), so the mixed chart is unchanged
locally and the tilt is refined \'etale. The second multiplier
is a unit since both equations have linear part \(p\).

Over \(S[b]\) take the same \'etale presentation now at
\[
                 \phi(y_i)+\phi(d_i^0 M_0^N)b_i .
\]
Keep the sheet of \(\phi\) modulo \(M^N(b_i)_i\), possible
by removing the complementary closed part there. Write
\(\psi:S_0\to S_1\) for the resulting map. Then
\[
              F_*=w^{-1}\psi(F_0)
                 \equiv F\pmod {M^{N+1}(b_i)_i}
\]
by the relative changes of the log coordinates. Near the
point at zero \(R'=S_1/(F_*)\) is regular by the same
linear-part test. Take its domain component. Setting \(b=0\)
returns the given mixed chart and modulo \(M\) this is an open
of the polynomial ring over the common boundary quotient.

The base map defined by \(\psi\) is dominant on our components,
as seen at zero. By birationality we obtain
\(v:A\to\operatorname{Frac}R'\). We claim \(v\) is regular
near our point and \(v(x_i)/x_i\) are units for log \(i\).
Test by all dominating discrete valuations of this local domain,
which detect regularity of fractions by the argument of
Theorem~\ref{mx:transfer}. Each has \(0<|M|<1\) and
\(\max|b_i|<1\). Realize it as in \S\ref{fr:arith-tests}
and lift to \(J_1:S_1\to W\) with multiplicative values
of \(x_i,b_i\), writing \(j=J_1|_S\). The equation
\(J_1 F_*\) generates the testing untilt ideal. The two base
representatives \(j\phi,J_1\psi\) in their respective quotients
give a move of distance \(r^N\max|b_i|\) with common residue.
The initial lift \(j\) has the original centre by residue.
The induction assumption places the second lift in this chart
with unchanged log norms. It agrees generically with \(v\)
off \(M=0\). Hence the fractions from \(A\) are bounded and
the log ratios have norm one. This proves the claim and we
shrink using finite generation. At zero \(v\) restricts to the
identity by generic density, so \(v(x_i)=x_i U_i\) with \(U_i\)
restricting to one.

On the tilt take the projection from \(B[b]\) with the above
refinement. Lift the second coordinate functions of \(v\)
modulo \(M\), keeping the factors \(x_i\) by lifting \(U_i\).
Require the identity at \(b=0\) by subtracting discrepancies
there divisible by \(M\). Pull back the \'etale presentation
of the tilt and retain the specified sheet over the union of
these two closed subschemes. Their prescriptions agree on the
intersection and so glue by the fibre product of quotient
rings. Both projections are smooth near the section. The first
is \'etale over the polynomial projection, and the second
restricts to the identity there after refinement, giving a
surjective differential between smooth schemes. The unit
formulas give the assertion on colours.

To evaluate, lift \(j\) through the refined chart and then to
\(S_1\) with \(b_i=[\delta_i]\), \(\max|\delta_i|<1\).
The lifts exist on the prescribed sheets since \(W\) is
henselian by \(p\)-adic completeness and henselianity of \(O\).
Evaluate \(v\) in the quotient by \(J_1F_*\). For a prescribed
base move with second representative \(k\), take sharp
representatives there of
\[
               \frac{k(y_i)-j\phi(y_i)}{j\phi(d_i^0 M_0^N)} .
\]
The coordinate and residue agreement identifies the second
base evaluation and its equation ideal, hence the specified
lift by uniqueness. At precision \(q\) or \(r\), the reductions
of \(v\) and \(U_i\) are functions of the original reductions
and parameter reductions, because \(M\) vanishes there.
Use first digits and divide out the common log factors as in
Lemma~\ref{fr:arith-balls}. Fixed parameters thus send the
closed \(q\)-ball into the indicated ball. At precision \(r\)
start with a test of the tilted diagram, lift its first
projection with multiplicative coordinates and take its
parameters as \(\delta_i\). The same formula yields
\eqref{fr:arith-c} for the second projection. Conversely the
first digits of \(j\) with the chosen parameters lift to the
diagram by henselianity at the given sheet and produce the
desired partners.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{fr:witt-window}
Suppose the pulled input has move-invariant norm under the
induction assumption. Both the supremum ideal and its window
ideal have move-invariant norms as well as ball stability.
\end{lemma}
\begin{proof}
Ball stability follows from \S\ref{fr:windows}. The fixed
parameters in Lemma~\ref{fr:witt-motion} give the inequality
of suprema, and the reverse move gives equality. In the tilted
diagram compare the two pullbacks of the ideal of norm
\(|J|^D\) for this supremum ideal \(J\). They are integrally
closed and have equal norms on every tilted test centred at
the marked zero-section point, by the preceding lemma.

This centred test suffices for equality in the local ring.
Indeed if a section fails integral dependence on one ideal,
its ratio to a generating section on the normalized blowup
fails regularity somewhere by the valuative criterion.
The failure locus is closed and properness gives such a point
above the closed point of the local base. A dominating valuation
excluding the ratio, as in Theorem~\ref{mx:transfer}, supplies
a contrary test. Thus the ideals agree on a neighbourhood.
Smooth functoriality identifies the two pulled-back towers
there, including each centre. Use the test of the diagram
attached to the given move, and lift it through the common
tower. Every factor in the product for the window ideal has
equal norm, proving the claim.
\end{proof}

\subsection{Lifting before taking first derivatives}

\begin{theorem}\ResultNode{Theorem}\label{fr:witt-stable}\label{fr:witt-lift}
Both towers satisfy the induction assumption and their centres
are stable in norm under all base moves. Let \(X_f\) be the
last stage of the second tower, \(x\) a boundary point and
\(\varphi_0:\mathcal O_{X_f,x}\to W/(jF)\) a local point over
the given base representative \(j\) with \(0<|\tau|<1\).
Use the prescribed expansion \(J\), the chosen monomial lift
\(\tau_l\) and
\[
      \rho=(j\tau_l)^N,\qquad J_\rho(f)=J(f)(\rho Y),\qquad
                D=W[[Y]]/(J_\rho(F)).
\]
Then the map \(\operatorname{Spec}D\to E_*\) has a unique lift
to \(X_f\) reducing to \(\varphi_0\). In particular with
\(\ell\) the vector of linear Taylor coefficients there is
a map
\[
  \mathcal O_{X_f,x}\longrightarrow
       (W\oplus W^l)/\big((jF,\rho\,\ell(F))\big),
                  \qquad (W^l)^2=0 ,
\]
with the same reduction, sending base sections represented
by \(f\) to the class of \((jf,\rho\,\ell(f))\).
For any germ vanishing on a colour through \(x\), a representative
can be chosen with every linear entry nonunit modulo \(jF\).

For these lifts of a given point it suffices that \(O\) be
any complete perfect real rank-one valuation ring in
characteristic \(p\). If \(z\) is the colour parameter, a
representative of the full lift of the germ can be taken with
all coefficients in \([d]W\), \(|d|=|\varphi_0(z)|\).
Uniqueness of the lift persists after every base change from
\(D\) where \(\tau\) remains regular, in particular every
monomial truncation.
\end{theorem}
\begin{proof}
First use the test rings of \S\ref{fr:windows}. Strengthen
the induction assumption by requiring that the universal
base displacement over \(D\) lift to the stage with the given
specialization. On an open coloured chart use \(M\) in the
scaling, so that every move is given by a specialization
\(Y=[y]\) by the sharp prescription. The stronger assertion
holds initially. The pulled inputs have invariant norms by
Lemma~\ref{fr:witt-jets}, using \(|I|\le r^{N-1}\) on \(U\)
for the second, so Lemma~\ref{fr:witt-window} applies at
each step.

For any such stage map over \(D\) the pulled window ideal is
finitely generated and its maximum at zero positive by support.
All open polydisc specializations are moves. Hence one generator
attaining the maximum at zero bounds every member at every
specialization. By Proposition~\ref{fr:witt-scalar} the ideal
is generated by a nonzero multiplicative representative, giving
a lift to the blowup. It lifts to the normalization since
\(D\) is normal. Indeed on a chart at the closed image the
integral elements lie in the chart with the boundary inverted,
so their images in \(\operatorname{Frac}D\) lie in \(D\).
This works also if the map to the stage is nondominant.
At zero we recover the prescribed point by separatedness and
the dense complement. Specialization keeps the closed centre
and residue map. Each new boundary parameter divides the
image of \(\tau\), itself a multiplicative representative
times a unit. By Proposition~\ref{fr:witt-scalar} it therefore
has constant norm on the whole open polydisc. This proves
the induction. Passing to \(U\) is valid since \(D\) is local
and the prescribed closed point is in that open.

Now run the same lifting proof with the prescribed chart and
scaling. By \S\ref{fr:witt-chart} every specialization is still
a base move even when these coordinates differ from those used
for the induction. Thus the same bound and lift apply for
every prescribed choice. The specialization agrees on the
original chart, hence on the final valuation point by the
isomorphism off \(\tau=0\) and separatedness. This also covers
points on the saturated transform, keeping the specified
annihilation of its ideal by the reduction.

To remove the test assumptions embed \(O\) in a sufficiently
large Hahn ring \(O'\) as in Lemma~\ref{mx:represent}. The
map of constant quotients \(W/(jF)\to W(O')/(jF)\) is
isometric and local by the scalar description in
Proposition~\ref{fr:witt-scalar}. Thus \(D\to D'\) is a
local injection by the associated graded calculation there.
At each stage extend the given stage map to \(D'\). The
chosen generator realizing the maximum at zero over \(D\)
still gives it there, of norm \(|a|\) with \(a\in O\).
Every pulled generator is then divisible by \([a]\) over
\(D'\), so its norm on the original polydisc is bounded by
\(|a|\), by the same isometry on each specialized quotient.
Scalar division descends by Proposition~\ref{fr:witt-scalar}
and the quotient for the chosen generator is a unit. Thus
the induction works over \(D\) itself.

The colour parameter divides \(\tau\) locally by its height-one
prime. Its image generates \([d]D\) by the divisor assertion
of Proposition~\ref{fr:witt-scalar}. For a multiple choose
a representative after dividing, then multiply by \([d]\).
Since \(0<|d|<1\) this gives the required nonunits. Truncation
modulo \((Y)^2\) gives the displayed map and formula.

Over any algebra in which \(\tau\) stays regular two lifts
agree by schematic density of the complement and separatedness.
For a proper monomial ideal \(J_*\) of the variables the same
graded calculation gives \(U_{jF}[Y]/J_*\) after truncation,
where \(U_{jF}=W/(jF)\). Indeed multiplication by the equation
preserves initial degree on the surviving monomials. Its
quotient is separated as before. The nonzero constant class
of \(\tau\) acts injectively on this graded ring, proving
regularity of \(\tau\) and compatibility of all truncations.
\end{proof}

The two test assumptions are distinct. In the Hahn field with
residue \(\overline{\mathbb F}_p\) and group \(\mathbb R\),
monic roots exist by \cite[Corollary 4]{frP} and integrality.
But no integral \(x\) realizes the Gauss norm on
\(\mathbb F_p[X]\). Its residue is in a finite field, giving
\(|x^{p^d}-x|<1\) for some \(d>0\). The descent just proved
uses the larger ring only to verify the bounds.
\sectionbreakifneeded
\section{From two jet ideals to one~regularizing~centre}\label{fr:graded}

Continue with \(E,T,I,E_*,\tau\) as in \S\ref{fr:witt}. For
the embedded problem let \(X=V(I)\) be normal, pure of
codimension \(c\ge1\), regular off \(T=0\), with \(T\)
regular on \(X\). Require \(X\) flat over \(\mathbb Z_{(p)}\)
for the graded descent below. Maps of setups are smooth maps
of ambient spaces pulling back \(I\) and carrying \(T\) to
a unit times the new parameter. A resolving ideal contains
\(I\), is unit off \(T=0\), and on \(X\) has regular ordinary
blowup. Our goal is one such ideal preserved under changes of
setup. We first treat the rooted problem where we only need
\(X_*=V(I\mathcal O_{E_*})\) reduced of pure codimension \(c\),
with \(t\) regular on it, and regularity off \(t=0\).
These follow because the root algebra is free on
\(t^a w^b,\ 0\le a<r_0,\ b\in\mathbb Z\) and off \(t=0\)
the root extension is a Laurent product.

\subsection{Uniformity of the linear test}

At a test on \(X_*\) each \(jg_i=b_i jF\). Use the maximum
absolute value of size \(c\) minors of the corrected rows
\(P_i\) of \S\ref{fr:witt-jets}, with these exact \(b_i\).
We call \(h\) a jet exponent if the maximum is strictly larger
than \(r^h\) on every such test, \(r=|\tau|\in(0,1)\).

\begin{lemma}\ResultNode{Lemma}\label{fr:jet-uniform}
There is a common \(h\ge1\). On any prescribed finite collection
of open strict rooted charts, even if
\(\max_i|g_i|\le |M|^h\) in place of vanishing, each fixed
generating list on its chart gives a minor of norm \(>|M|^h\)
for every decomposition
\(jg_i=(jM)^h u_i+b_i jF\). For this last assertion it suffices
that \(jF\) be regular in \(W\) with quotient the indicated
real-valued valuation ring.
\end{lemma}
\begin{proof}
We prove the stronger chart assertion first. A failure for
each \(h=m\) gives evaluations \(e_m\) into valuation quotients
\(V_m\), lifts \(j_m\) and offending decompositions. Put
\(\xi_m=j_m F\), \(r_m=|e_m(M)|\) and normalize orders by
\(\operatorname{ord}_m(r_m)=1\). Take a nonprincipal
ultrafilter on the positive integers. In \(\prod V_m\) the
sequences whose orders tend to infinity along it form a prime
ideal by nonnegativity and additivity of orders. Write \(K\)
for the fraction field of the quotient. Denote images by stars
and put \(\mathfrak p=\ker(S\to K)\). This prime contains
\(F,g_i\) and misses \(M\).

For \(f\in\mathfrak p\) write
\[
       j_m f=(j_m M)^{l_m}a_m+\xi_m b_m,\qquad
 l_m=\left\lfloor\min(m,\operatorname{ord}_m e_m(f))\right\rfloor ,
\]
using division in the quotient. Send \(f\) to
\(\lambda(f)=(\bar b_m)^*\), bars denoting quotient images.
This is well defined even if the exponents are decreased in
any manner retaining divergence. Indeed \(\xi_m\) cancels
modulo every power of \(j_mM\), by first reducing the equality
of two products modulo \(\xi_m\), cancelling \(e_m(M)\) there,
then cancelling \(\xi_m\) in \(W\). A common minimum for any
finite list proves additivity and
\(\lambda(sf)=s^*\lambda(f)\). Thus we have a linear form on
the cotangent space of \(S_{\mathfrak p}\) extended to \(K\).
It sends \(F\) to one. If \(p\in\mathfrak p\), then
\(g\in\mathfrak p\) since \(F=p-Mg\), and
\(\lambda(p)=1+M^*\lambda(g)\ne0\), as each corresponding
value has norm one.

The coordinate differential on this cotangent space is injective
in residue characteristic zero and has kernel spanned by the
class of \(p\) otherwise. Indeed pass to the smooth fibre over
the perfect field and split the residue field modulo the
maximal ideal squared by lifting a separating transcendence
basis and a simple root. This gives a left inverse on cotangents
by subtracting the residue section. Every log factor is a
unit at \(\mathfrak p\). Thus the log differential is injective
on \(\ker\lambda\).

Regularity of the ambient and subscheme off \(M\), purity
and catenarity give dimension drop \(c+1\) on imposing
\(F,g_i\) in \(S_{\mathfrak p}\). Their classes span that same
dimension in the cotangent space since the quotient is regular.
It follows that the differentials of the corrected classes
\(g_i-\lambda(g_i)F\) have rank \(c\). But our original
coefficients \(b_i\) give exactly these corrections in the
limit, and all their size \(c\) minors have orders at least
\(m\), a contradiction. Increasing \(h\) only restricts the
tests since the extra powers can be absorbed into the \(u_i\).

For zeros, a finite open cover suffices. The exact rows of
any generating list span the rows for all lifts by the product
rule and cancellation of the equation multiple. The following
chart comparison, which uses no exponent at zeros, proves the
claim for all charts.
\end{proof}

\subsection{Realizing the two maxima}

\begin{proposition}\ResultNode{Proposition}\label{fr:log-jets}\label{fr:jet-span}
With the notation of Lemma~\ref{fr:witt-jets} the two norm
ideals on the equality open \(U\) exist uniquely, and the
product contains \(\tau^{N+2h+2}\). The same holds on any
coloured window over the rooted base with pulled-back boundary
and \(I\subset(\tau^{N-1})\). The two norms and the exact
linear maximum at zeros are preserved by smooth rooted changes
of fixed codimension and order. For the ideals it suffices
to have \(h\ge1,\ N\ge h+1\), retaining all the rows below.
\end{proposition}
\begin{proof}
Take a finite generating list \(g_i\) and decompositions at
one point, writing \(v_i\) for their values in the quotient.
The precise row span including the first column is generated
by
\[
        (v_i,P_i),\qquad(0,v_i j(d_l)e_l),\qquad
                       (0,(j\tau_l)^{N-1}j\partial F),
\]
where \(e_l\) is the coordinate row and \(\tau_l\) in the
last term denotes the chosen lift. The middle rows come from
\(x_l g_i\) by subtracting \(j(x_l)\) times the original row
and the last from the zero lift by choosing
\(b=-(j\tau_l)^{N-1}\). Conversely the product rule adds
just terms of the middle kind for linear combinations, since log
derivatives retain their coordinate factors. Adding a multiple
of \(F\) cancels by changing the equation coefficient, and
any further change of \(b_i\) is a multiple of
\((j\tau_l)^{N-1}\), by cancellation first modulo \(jF\)
and then in the Witt ring. Thus all minors, including bordered
ones, are tested by the finite span. At \(N\ge h+3\) the
first rows alone suffice, as errors of orders \(N-1,2N-2\)
in ordinary and bordered minors are absorbed by the two floors.

A new monomial lift of \(\tau\) is associate locally in the
ambient ring, since its unique nonunit axis and exponent are
determined by the parameter. A unit rescaling is absorbed
in \(u_i\). For another Witt representative use the exact
column operation in Lemma~\ref{fr:witt-jets}. To compare charts
take a common pointed \'etale neighbourhood and lift the map
of ambient charts, retaining the log factors, as in
Lemma~\ref{fr:witt-motion}. For \(F\mapsto uF'\) use \(b_i u\)
for the new equation coefficient. The log chain rule then
multiplies the derivative columns by the log Jacobian, leaving
the value column fixed. The equation multiplier is a unit
also by reduction modulo a common nonunit log coordinate,
since there \(p=up\) with \(p\) regular. Comparing in both
directions proves equality on \'etale changes. At zeros the
comparison for the exact choice \(jg_i=b_i jF\) is exact
independently of any truncation. This calculation for given
compatible points uses only lifting the \'etale equations at
their prescribed residues.

For smooth projection with new free coordinates we get the
old rows extended by zeros, and rows supported on one new
column with entry \(v_i\). Expansion in the new columns gives
old minors times products of \(v_i\). These already occur up
to units by using unused old slots with \(d_l\) a unit and
the second kind of row. Indeed the centre is on \(X_*\)
since \(N\ge2\). Its ambient local dimension is at least
\(c+1\) by purity and regularity of \(t\) on \(X_*\), and
at most the number of old slots, of which at most one log
slot is nonunit. Thus at least \(c\) unit slots are available.
This argument retains a border if present. At zeros the
additional rows vanish.

To realize the entries near a point upstairs lift the ambient
map to \(\phi\) as before and write
\[
 \phi F=uF',\qquad
 \phi g_i=(\phi\tau_l)^{N-1}a_i'+c_i' F' .
\]
Reduce \(\phi(\partial g_i)-c_i'u^{-1}\phi(\partial F)\)
as functions upstairs, evaluating the old derivatives before
substitution. Use also the reduced functions \(\phi g_i\)
and the remaining displayed types of rows. The ideal of ordinary
minors with \(\tau^{h+1}\) and that of bordered minors with
\(\tau^N\) times the first ideal give the desired maxima.
Take integral closures. They glue uniquely by smooth change and
norm detection as in \S\ref{fr:arith-tests}, also across the
\'etale refinements. For a point given on a different upstairs
chart use an open strict chart of that same evaluation and
the comparison on the rooted base. The floors give the asserted
product containment.
\end{proof}

\subsection{The equations left after the two towers}

There is a way to principalize fewer minors. Divide the
first column before forming them and use the same precision
as the order divided out. Translation then becomes an integral
column operation. We give this version alongside the two-ideal
construction of \S\ref{fr:witt-jets} since the two prescriptions
for the centres can differ.

\begin{theorem}\ResultNode{Theorem}\label{fr:log-moves}\label{fr:short-root}
Take any \(r_0\ge2\) and jet exponent \(h\ge1\). In the two
towers let \(a\) denote the exponent in the first input
\(I+(\tau^a)\), \(N\) the precision exponent of the displacement,
and \(L,L'\) the lengths. Use either prescription.
\begin{enumerate}
\item Take \(N\ge h+1,\ a=N-1\), second input the product
of Proposition~\ref{fr:log-jets} and
\(L\ge r_0a,\ L'\ge r_0(N+2h+2)\).
\item Take \(a=N\ge h\). Use \(jg_i=(j\tau_l)^a u_i+b_i jF\)
and the corresponding \(P_i\). Use as second input the
integrally closed admissible ideal with norm
\[
 \max\{r^h,\ |\text{size }c\text{ minors of }(P\mid v/\tau^a)|\},
 \qquad L\ge r_0a,\quad L'\ge r_0h .
\]
\end{enumerate}
Both towers exist. The stability and lifts of
Theorem~\ref{fr:witt-lift} hold at the indicated precision.
The closure \(Y\) of \(X_*[1/t]\) in the last space is proper
over \(E_*\), regular, with induced labelled strict crossings for
\(\tau=0\). Thus \(r_0=2,\ a=h\) in the second prescription
uses just \(2h\) steps in each tower.
\end{theorem}

\begin{proof}
The proof uses the linear lift once, to test the cotangent
classes of \(c\) quotients of minors. First we specify why
the required input comparisons work at these lengths.

\emph{The radii.}
In \S\ref{fr:windows} we may replace \(r_0\ge2n+1\)
by \(r_0\ge2\). In the chart and smooth graph calculations
this places \(M\) in the square at the boundary. In the
first-digit tests we need \(r<q=r^{1/r_0}\) to exhaust the
open \(q\)-ball by closed congruences. The centre and branch
comparisons in Theorem~\ref{fr:arith-regular} already use
the strict-radius form of Theorem~\ref{mx:transfer} at
these \(q\)'s, so the error factor \(r/q\) is strictly below
one, independently of dimension. The other uses of \(n\)
bound dimensions and the length sufficient on a tilt. They
allow any finite bound for each space separately. Theorem~\ref{fr:arith-length}
therefore applies to the first input.

\emph{The second input.}
In case 1 use Proposition~\ref{fr:log-jets} and the smaller
threshold of Lemma~\ref{fr:witt-jets}, since \(|M|=r\).
In case 2 use the same realization with exponent \(a\),
including \(v_i/\tau^a\) given by the reduction of \(a_i'\).
In changing generating lists the derivative errors from the
coefficients belong to \((\tau^a)\), as do errors from
changing \(b_i\). The divided column transforms exactly, up
to a common unit for the parameter change. The representative
and log Jacobian operations on derivatives apply as before,
and projection adds zero columns to the old rows. Thus the
errors in all minors cost at most \(r^a\le r^h\). The same
integral closure and gluing give a unique ideal including
\(\tau^h\), compatible with smooth maps.

For its move invariance use the notation \(d,\Delta,\widetilde P\)
of Lemma~\ref{fr:witt-jets}, now with \(N=a\).
Modulo \(d^a\) all functions and the equation are unchanged,
so comparisons clipped at \(r^a\) agree, proving invariance
for the first input. We may keep the \(b_i\). In place of
the divided column use \(V_i=(jg_i-b_i jF)/d^a\), changing
it only by a unit upon evaluation. Taylor expansion through
errors in \(d^{2a}\) gives
\[
     \widetilde P\equiv P,\qquad
     \widetilde V\equiv V+P(\Delta/d^a)\pmod {d^a}.
\]
The operation is invertible. Thus the maximum with \(r^h\)
agrees. This proves invariance even at the closed bound.

In both cases apply Theorem~\ref{fr:arith-length} again,
with the indicated containment for the second input.
For the lifting proof the only further precision conditions
are \(r^N<q\) and
\(F_*-F\in M^{N+1}(b_i:i)\) in the deformation of
Lemma~\ref{fr:witt-motion}. Both hold for \(N\ge1\).
Thus the same induction gives the prescribed lifts including
the nonunit condition.

\emph{Properness.}
On the first final model divide \(g_i,\tau^a\) by the
generator of the first input. The resulting functions generate
one. All except the last vanish on the first closure by
schematic density. Hence this proper closure lies in the
equality open \(U\). The second model over it is proper,
and \(Y\) is closed there.

\emph{Dividing the equations.}
Let \(R'\) be the regular last ambient stalk at a point of
\(Y\) over \(t=0\). Use the regular sections realizing the
rows. The sections \(v_i\) are precisely the images of \(g_i\).
Even if specified only by their pointed values, this follows
by testing at a valuation injective on the ambient stalk and
centred there, as in \S\ref{fr:arith-tests}. We may use an
\'etale neighbourhood carrying the lifts, with the given
point retained. Choose now a local test through \(Y\) with
nonzero \(\tau\), using a dominating discrete valuation on
one component there and \S\ref{fr:arith-tests}. Each component
meets \(t\ne0\) by saturation.

In the first prescription each of the two ideal factors
becomes principal, by the product argument of
Lemma~\ref{fr:canonical-compose}. The extra rows at our test
are zero or have norm at most \(r^N\), since \(\partial F\)
is divisible by \(M\). For the same reason the original rows
agree with the exact zero rows up to \(r^N\). In the second
prescription this bound also holds and the divided column
vanishes by cancellation. The strict jet inequality therefore
selects in either case a square submatrix \(D\) of the original
derivative rows with
\[
                 d_0=\det D,\qquad |d_0|>r^h
\]
attaining the maximum for ordinary minors. It generates the
first factor in case 1 and the entire second input in case 2.
Indeed its ratio to a generator has unit value at a local
test, hence is a unit in \(R'\). In case 1 the remaining
factor is likewise generated by \(\tau^N d_0\), since the
bordered minors evaluate to zero. With stars selecting the
same rows as \(D\), put
\[
             e=\frac{\operatorname{adj}(D)v_*}{\tau^N d_0}.
\]
These are regular functions by the respective bordered minor
tests. They belong to the saturation since \(d_0\) divides
a power of \(\tau\). They evaluate to zero.

\emph{Independence from the colours.}
Apply Theorem~\ref{fr:witt-lift} to this test. In its
square-zero target write \(\xi=jF\). On the kernel of the
scalar reduction to \(V=W/(\xi)\), subtract the scalar
multiple of \((\xi,\rho\,\ell(F))\) which cancels the first
component, then take the vector modulo \(\xi\).
This is unambiguous by regularity of \(\xi\), and multiplication
acts through \(V\). Write \(D_0\) for the resulting map on
the kernel of the evaluation. With bars for evaluated functions
and \(P^0\) the exact zero rows we obtain
\[
 \begin{aligned}
 D_0(v)&=\bar\tau^N P^0,\\
 \bar\tau^N\bar d_0\,D_0(e)
    &=\bar\tau^N\operatorname{adj}(\bar D)P^0_* .
 \end{aligned}
\]
A common unit rescaling of the lift multiplies both right
sides by that unit. Cancel and reduce in the residue field.
The selected columns give the identity up to this scalar,
since replacing \(P^0_*\) by the chosen rows costs at most
\(r^N/|\bar d_0|<1\) after division.

In fact the residue of the vector part alone defines a
derivation on \(R'\) since both parts of the relation vanish
in the residue field. It agrees on the kernel with the
residue of \(D_0\). It kills the maximal ideal squared and
all colour equations through the centre by the lift theorem.
Thus \(e\) extends the colours to part of a regular parameter
system, by injectivity on residue fields. Its ideal is prime
of height \(c\). The saturated ideal is radical with every
minimal prime of height \(c\), by contraction from the reduced
complement and invariance of these heights on inverting \(t\).
It must equal \((e)\). This proves regularity and the
labelled crossing assertion, which descend across the
pointed \'etale change by the same cotangent test.
\end{proof}

\subsection{The grading and the choice of a polarization}

Write \(D\) for the normalization of \(X_*\). For a
quasi-compact separated map \(f\) write
\(f_\# A=\ker(\mathcal O\to f_*(\mathcal O/A))\).
This contraction commutes with flat change by the kernel
calculation of Lemma~\ref{fr:canonical-compose}.
With the dimensions allowed in Theorem~\ref{fr:log-moves},
either tower construction has the following compatibility.

\begin{lemma}\ResultNode{Lemma}\label{fr:log-grad}\label{fr:log-hom}
The map \(Y\to X_*\) factors uniquely through a proper
birational \(\phi:Y\to D\). Both spaces admit equivariant
affine covers for the grading with
\(\deg t=1,\ \deg w=-r_0\), and all compatible gradings
give the same action. All tower centres and jet ideals are
homogeneous. Each \(l\in\mathbb Z\) gives a well-defined ideal
\(H_l\) on \(Y\) generated on those affines by the sections
of degree \(l\). All these data pull back under smooth
changes of setup at fixed tower data.
\end{lemma}
\begin{proof}
Use the common dense Laurent product over \(X[1/T]\).
Every dense open downstairs pulls back densely by intersection
with this product. Normality of \(Y\) gives the unique
factorization by integrality on each component, proper by
the closed graph. On any smooth setup change with
\(T\mapsto uT'\) the presentation gives the cartesian
graded map \(t\mapsto t',\ w\mapsto u w'\). The equality
open pulls back by faithful flatness of the local maps.
The two towers now pull back with all colours by
Theorems~\ref{fr:arith-tower} and~\ref{fr:log-moves}
and the proofs for their inputs. Codimension, where needed,
is unchanged by the flat dimension formula
\cite[Tag \stacks{00ON}]{Stacks} at a generic point of the
inverse image, generic in its fibre over a generic point.
For empty inverse image the equality open is just \(t\ne0\).
Saturation is a localization kernel and normalization pulls
back by \S\ref{fr:csmooth}.

In particular compare projection with action from the product
with \(\mathbb G_m\) on the rooted space, both smooth. Their
pullbacks of the first input coincide. This proves equality
for every centre by the same comparison up to that step,
then for the separate jet ideals on \(U\), and then for the
second tower. This also works with compatible coactions
given only up to the step in question. Equalities of ideals
under action and projection are precisely homogeneity by
Laurent coefficient comparison. The charts using homogeneous
generators are invariant. Normalization preserves the grading
by Lemma~\ref{mx:torsor}, as does saturation. The action laws,
equivariance of \(\phi\) and uniqueness follow on the dense
Laurent product and extend by separatedness. On any invariant
affine the action recovers the grading since the two action
identities make its Laurent coefficients weight projections.

On a component with function field \(K\) downstairs the common
field is \(K(t)\). An invariant fraction belongs to \(K\)
by substitution \(t\mapsto zt\) for an indeterminate \(z\).
For any invariant affine domain chart with ring \(A\), its
zero part has fraction field \(K\). In fact the denominator
ideal for a rational section of weight \(l\), i.e.\ an element
of \(Kt^l\), is homogeneous by coefficient comparison. At any
prime where the section is regular choose a homogeneous
denominator \(b\) of degree \(d\) outside the prime. The
denominator \(b^{r_0}w^d\) has weight zero there, with
numerator in \(A_l\). Thus \(H_l\) is precisely generated
stalkwise by the regular germs of weight \(l\), proving gluing.
This works on all covers since components are disjoint and
their idempotents have weight zero by connectedness of the
torus. Under smooth change over an affine base the direct sum
decomposition simply tensors with the base algebra. This
proves equality also for the new homogeneous generators.
Finally on \(D\) over an affine of \(X\) the zero part equals
the base ring by Lemma~\ref{mx:torsor} with \(u=w^{-1}\).
Thus every such section over an ambient affine comes from
a section of that affine.
\end{proof}

\begin{lemma}[Polarization]\ResultNode{Polarization}\label{fr:log-polar}
Let \(g:V\to B\) be proper with \(V\) reduced and \(B\)
normal Noetherian, inducing an isomorphism over a dense open
with dense inverse image. For a relatively ample invertible
ideal \(L\), the ordinary blowup of \(g_\# L^m\) is \(V\)
for sufficiently divisible \(m>0\).
\end{lemma}
\begin{proof}
By coherence \cite[Tag \stacks{02O5}]{Stacks}, generic
injection and normality, \(g_*\mathcal O_V=\mathcal O_B\).
Thus \(g_\#L^m=g_*L^m\). Over each of finitely many affine
opens use finitely many sections of a common power whose
affine nonvanishing loci cover \(V\), by ampleness.
On each such locus choose finite algebra generators. After
another common power, each generator times that power of the
defining section extends globally on the inverse image of
the base affine, by clearing denominators on a finite cover
and multiplying once more to clear differences on overlaps.
Thus the linear system of the full direct image gives a
closed immersion. Indeed the indicated ratios give
surjections on the affine charts, and the map is proper.
The image is the reduced graph closure from the dense
isomorphism open where the ideal is unit, hence the ordinary
blowup by the Rees chart calculation. The comparisons glue
by uniqueness and the same argument applies to multiples.
\end{proof}

Let \(K_{ij}\) be the step centres in tower \(i\). Use
extensions on all the indicated upper spaces. For finite
nonnegative exponents \(\delta=((a_{ij}),m,e)\), put
\[
 \begin{aligned}
 C&=\prod_{i,j}(K_{ij}\mathcal O_Y)^{a_{ij}},&
 W_0&=\prod_{l=0}^{r_0-1}H_l,\\
 P&=\phi_\# C^m,&
 J&=\phi_\#((P\mathcal O_Y)^e W_0),&
 J_0&=(D\to E)_\#(J^{r_0}).
 \end{aligned}
\]
Write \(S=\operatorname{Bl}_{W_0}^{\nu}Y\),
\(Z=\operatorname{Bl}_{J_0\mathcal O_X}^{\nu}X\), where
the superscript denotes normalization.

\begin{proposition}\ResultNode{Proposition}\label{fr:log-exp}\label{fr:log-quot}
There are exponents for which \(Y=\operatorname{Bl}_P D\)
and \(S=\operatorname{Bl}^{\nu}_J D\). All ideals and models
pull back at fixed exponents and fixed tower data. For smooth
surjections the set of exponents giving both presentations
is identical. With these presentations \(S\to Z\) is the
unique map over \(E\), surjective with invariant affine
preimages of a normal affine cover and degree-zero rings
the downstairs rings. On each component and at every
\(x\mapsto z\),
\[
               \mathcal O_{Z,z}=\mathcal O_{S,x}\cap K
                           \quad\text{inside }K(t).
\]
\end{proposition}
\begin{proof}
Each tautological ideal is relatively ample even after finite
normalization. Apply \cite[Lemmas 29.38.7--10, Tag
\stacks{01VG}]{Stacks} to the finite towers. A sufficiently
high power of the earlier ample bundle times the later
one is ample over the original quasi-compact base. At the
open between towers restrict the earlier bundle to the first
closure, wholly in \(U\), and the later one to the closed
\(Y\) over it. These restrictions are invertible as ideals
since their generators divide boundary powers. Thus some
positive \(a_{ij}\) make \(C\) relatively ample over \(X_*\)
and hence over \(D\). Apply Lemma~\ref{fr:log-polar}, then
Lemma~\ref{fr:canonical-compose} with \(W_0\), normalizing
the resulting ordinary blowup. All centres are unit on
the common Laurent product, using \(t^l\) for the weights.

Homogeneity and pullback follow for every exponent by
Lemma~\ref{fr:log-grad} and flat contraction. Both blowup
identifications descend along a smooth surjection, since
the models pull back and the isomorphisms agree on the
double overlap by density. Use full faithfulness for the
fpqc cover \cite[Tag \stacks{02W0}]{Stacks}. Comparison
over the identity removes any dependence on auxiliary
choices at the fixed numerical data.

Now \(J_0\mathcal O_X=(J^{r_0})_0\) by the zero-part
description on \(D\). Apply Lemma~\ref{mx:torsor} on
each affine component with \(T\) there replaced by \(t\),
\(h\) by our \(T\), and \(u=w^{-1}\). Its proof uses
only the normal Noetherian base, the dense Laurent product
and finite normalization, all available here. For clarity,
a homogeneous generator \(g_i\) of degree \(d_i\) supplies
\(g_i^{r_0}w^{d_i}\) downstairs. The ideal of these sections
is a reduction of \((J^{r_0})_0\) by the power calculation
there. The latter extends to \(J^{r_0}\mathcal O_S\),
and the corresponding normalized charts have exactly the
degree-zero rings by the ratio calculation. The denominator
argument of Lemma~\ref{fr:log-grad} works also on these
charts and hence at every stalk. The resulting map is forced
by agreement off \(T=0\). All field identifications preserve
\(T=t^{r_0}w\).
\end{proof}

\subsection{The quotient chart over the integers}

Call a Noetherian pair \((B,f)\) arithmetic toroidal if it
is regular off \(V(f)\) and has normal affine neighbourhoods
of all boundary points of the form
\[
       A=S_0/(p-G),\qquad S_0\text{ \'etale over }
                 R[Q][y],\quad R=\mathbb Z_{(p)} .
\]
Here \(Q\) is a finitely generated saturated submonoid spanning
a lattice, \(G\) lies in the ideal of interior monomials and
\(\sqrt{(f)}=\sqrt{(\chi^\alpha)}\) for an interior exponent
\(\alpha\).

\begin{theorem}\ResultNode{Theorem}\label{fr:log-tor}
With the two blowup presentations of
Proposition~\ref{fr:log-exp}, \((Z,T)\) is arithmetic toroidal.
More generally take a regular graded affine domain, faithful
of finite type over \(R\), with field \(K(t)\) graded by
\(\deg t=1\) and \(K\) invariant, \(t\) regular as a function,
and a homogeneous unit \(ct^{r_0}\), \(c\in K^\times\),
\(r_0>0\). Let the nonzero invariant \(f\) have reduced strict
crossings, divide \(p\) locally, and have \(t\) dividing a
power of \(f\) locally. On the normalized blowup of \(W_0\)
the intersection with \(K\) of each stalk over \(f=0\)
is a localization of such a chart, preserving \(f\).
\end{theorem}
\begin{proof}
The domain charts on \(Y\) have precisely these properties,
by Lemma~\ref{fr:log-grad}, flatness of \(X\) and density of the
Laurent product. Here \(c=T^{-1}\) and \(f=T\). On each
such chart the normalized blowup of \(W_0\) uses the integral
closures of the ordinary ratio rings in \(K(t)\), also after
localization, and hence computes the stalks of \(S\).

Use the local calculation in Proposition~\ref{mx:torify}
with the unit \(ct^{r_0}\). On each invariant affine
the action fixes the branches, all stabilizers are contained
in \(\mu_{r_0}\), the weights in \(W_0\) give all their
characters, and \(t\) is invertible off \(V(f)\). These are
the hypotheses used for Abramovich and Temkin's torification
and the strict local quotient there. The Laurent descent
applies to \(f\) itself. The invariant chart rings are normal
by integrality in \(K\) and finite type over \(R\). Indeed
choose homogeneous algebra generators. By reducing their
exponents modulo \(r_0\) and offsetting multiples of \(r_0\)
by the homogeneous unit, their weight-zero monomials are
generated by finitely many adjusted powers and residual
monomials. The denominator calculation identifies their
stalks with the stated intersections. Thus these are the
local rings of a Zariski log regular pair. By
Proposition~\ref{fr:log-quot} the same holds at boundary
points of \(Z\), which is unchanged off the boundary.

Let \(A'\) be one such local ring, \(Q\) its sharp
divisorial monoid and \(b=\operatorname{rank}Q^{\rm gp}\).
Lift a lattice basis of \(Q^{\rm gp}\) to the fraction
field, thereby lifting all characters, regular for exponents
in \(Q\) since they differ from given representatives by
units. Write \(f=u\chi^\alpha\) with \(u\) a unit.
Every character divides a power of \(f\), so \(\alpha\)
is interior. Lift the \(d=\dim A'-b\) regular parameters
of the stratum and a separating transcendence basis of
the residue over \(\mathbb F_p\) as the variables \(y\).
These exist by finite type and perfection. The local map
from \(R[Q][y]\) is unramified, by generation of the maximal
ideal and finite separable residue extension. Thus \(A'\)
is a quotient of the local ring of an \'etale algebra \(S_0\)
over this ring \cite[Tag \stacks{0395}]{Stacks}. In it
lift the equation of \(p\) to \(p-G\) with \(G\) a multiple
of \(\chi^\alpha\).

The ambient local dimension is \(1+b+d\), by the dimension
formula at the prime generated downstairs by \(p\), the
positive monomials and the stratum parameters
\cite[Tags \stacks{02JU}, \stacks{00ON}]{Stacks}.
Filter by an integral weight strictly positive on the nonzero
monomials. The graded ring is \(B'[Q]\), \(B'\) the local
\'etale ring obtained on killing the positive monomials.
Indeed the weight pieces on the base are free on their
monomials over the coefficient ring and flat change preserves
the quotients. Since \(p\) acts injectively there, the
initial ideal of \((p-G)\) is generated by \(p\). The
quotient has graded domain \((B'/p)[Q]\) by \'etaleness.
The filtration is separated since the weights of a finite
generating list are bounded, forcing high tails into high
maximal ideal powers. Hence the quotient is a domain of
dimension \(b+d\) surjecting onto \(A'\) of this dimension.
It equals \(A'\). All equations and their inverses on
finite generating lists spread by clearing denominators
at the point, including \(f=u\chi^\alpha\) and the unit
condition. Inverting a lift of the resulting denominator
in \(S_0\) retains the presentation. This proves the
neighbourhood assertion also from an isomorphism of stalks,
which necessarily preserves \(R\).
\end{proof}

\subsection{An ordinary monomial blowup}

The normalization in the torification was essential to the
argument. For the next blowup we want smooth compatibility
on varying pairs and regularity of the ordinary charts.
We first choose subdivisions on a finite list of cones,
then enlarge the associated polyhedra by a single factor.

\begin{lemma}\ResultNode{Lemma}\label{fr:log-fans}\label{fr:log-rule}
For every finite collection of sharp fine saturated monoids
up to isomorphism one can assign finitely generated upper
sets \(E(P)\subset P\), compatible with isomorphisms and
mapping onto one another under face quotients, such that
for each \(k\in E(P)\)
\[
               P[k]=P+\mathbb N\{q-k:q\in E(P)\}
                          \subset P^{\rm gp}
\]
is saturated and free modulo units. The trivial monoid gets
its whole upper set.
\end{lemma}
\begin{proof}
Write \(L=P^{\rm gp}\), a lattice by saturation and sharpness.
Then \(P=\sigma^\vee\cap L\) with
\(\sigma=\operatorname{Hom}(P,\mathbb R_{\ge0})\).
The quotient by a face \(F\) is the image in \(L/F^{\rm gp}\),
dual to \(\sigma\cap F^\perp\). The subgroup is primitive
by translation in the span by multiples of an integral
relative interior point of \(F\). Enlarge the list by all
these quotients.

Use the marked subdivision method of W{\l}odarczyk
\cite[Lemmas 4.3.6, 4.4.3 and \S4.5]{frWlo}, here starring
at the sum of the primitive rays of \emph{every} face of
dimension at least two in descending dimension. This joins
the new ray first to the facets and then to their subdivisions,
giving simplicial cones indexed by flags. Label rays by the
dimensions of their defining faces. Distinct rays of each
cone have distinct labels. Now apply the parallelepiped
step of Lemma~\ref{mx:log} to a cone of largest index
\(>1\). Subdivide at the selected ray on its positive
support face and at all copies under face identifications
and isomorphisms, assigning one fresh label. This is
unambiguous since a chain of identifications returning
to the face fixes every primitive ray by its label.
No two different copies occur in the same cone, since
they have the same label set. Hence the simultaneous
stars preserve the label property. The determinant argument
there decreases the largest index or its number of occurrences,
because every new face index divides that of a containing
new maximal cone. The latter divisibility follows by injection
of the lattice quotient for the face into that for the cone.
This terminates. The star functions of Lemma~\ref{mx:log}
with common large multipliers and common denominators on
the finite list now give compatible nonnegative integral
concave support functions \(h\) with regular linearity cones.

Let \(C=\{z:u(z)\ge h(u),\ u\in\sigma\}\) in \(L_\mathbb R\).
This is the convex hull of the integral slopes plus
\(\sigma^\vee\), by separation, and lies in \(\sigma^\vee\).
Put \(E(P)=mC\cap L\) for a common integer \(m>0\). These
are finitely generated by Noetherianity of the monoid algebra.
A lift of any allowed exponent on a face satisfies its
inequalities. Add a large multiple of an interior point of
the kernel face to satisfy the remaining finitely many ray
inequalities. This proves surjectivity on face quotients.

At a vertex \(v\) the tangent cone has lattice monoid an
orthant in a lattice basis by regularity of the dual cone.
For each basis vector \(e\) we have \(mv+e\in mC\) for
all large \(m\), by the tangent condition on active
inequalities and growing slack elsewhere. Choose \(m\)
simultaneously. Then \(P[mv]\) is exactly that orthant.
For arbitrary \(k\in E(P)\), express it as a rational convex
combination of \(mv\)'s plus a rational recession vector.
Clearing denominators exhibits each participating \(mv-k\)
as a unit of \(P[k]\), since positive multiples sum with
an element of \(P\) to zero. Thus \(P[k]=P[mv]+\mathbb Z(k-mv)\)
for any participating \(v\). This localization of the orthant
has the required properties. For infinite lists or monoids
outside the indicated class, whenever only invariance and
the whole ideal on monoids with an absorbing element are
asked for, one may take the whole monoid.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:log-monomial}\label{fr:log-stalk}
Every arithmetic toroidal pair has an ideal \(R_B\) unit
off its boundary whose ordinary blowup is regular. There
is a choice commuting with smooth surjections preserving
the boundary function up to a unit.
\end{proposition}
\begin{proof}
At a boundary point the monoid \(P_x\) of factors of
powers of \(f\) modulo units is the quotient of \(Q\)
by the unit face \(F\). We give the details needed to apply
Lemma~\ref{mx:admono}--\ref{mx:adnormal}
to this hypersurface. Localize by \(F\) and split the
monoid into its unit lattice and the sharp quotient \(P\).
In the ambient local ring \(p-G\) acts injectively on
each monomial quotient. Use the filtration by translates
of faces in Lemma~\ref{mx:admono}. On proper faces all
interior terms vanish. On the full face choose an interior
nonunit \(z=\chi^\alpha\). Some power \(G^a\) lies in
\((z)\). If \((p-G)v=0\), reduce \(p^av=G^av\) modulo
\(z\). There \(p\) is regular by the monomial basis and
flatness. Thus \(v\in(z)\) and we can cancel \(z\) and
iterate, giving zero by Krull intersection. Killing all
positive monomials on the hypersurface gives a regular
local ring by \'etaleness over the Laurent polynomial
stratum in characteristic \(p\). The intersection, colon,
graded and factor arguments of those results now apply.
In particular every divisor of a power of \(z\) is a
character times a unit, and the membership test identifies
precisely the stated associations. The same test works for
\(f\) by radical equality. A smooth local extension is
\'etale over a polynomial extension locally. Lift the
\'etale equations and invert their Jacobian over the ambient
ring. The calculation repeats, with the same unit face by
locality. Nearby unit faces contain \(F\) after inverting
its finite generators. Hence the nearby monoids are face
quotients. A finite cover gives finitely many types.

Apply Lemma~\ref{fr:log-rule} to exactly those types.
Generate the stalk ideal by representatives of \(E(P_x)\).
A finite list lifted on a chart works nearby by the face
property. On any scheme such lists glue as ideals, since
on an affine membership is tested in all localizations.
The proper stalks are precisely the centre and any pullback
as ideals gives the extended stalk ideals by pulling the
lists \cite[Lemmas 26.7.3, 26.7.5, Tag \stacks{01I6}]{Stacks}.
Thus the ideal is unit outside the boundary and commutes
with smooth surjections, which preserve the whole list
of types.

The ordinary chart at \(\chi^k\) over the given stalk is
obtained by adjoining the character ratios. Tensor the
ambient monoid algebra from \(P\) to \(P[k]\), a product
of an orthant and a lattice since an orthant basis in its
sharpening lifts. Modulo the same equation the result
surjects onto the ordinary chart with kernel killed locally
by powers of \(\chi^k\), as is seen on inverting it.
At primes over the given point \(p\) and the nonunit orthant
coordinates are part of a parameter system in the new
ambient by \'etaleness. Every original interior monomial
is still a nonunit, so \(G\) belongs to the ideal of those
coordinates. Thus \(p-G\) can replace \(p\) and the quotient
is regular with every character regular as a multiplier.
The torsion kernel vanishes there, proving the assertion
on the ordinary chart.
\end{proof}

\subsection{An ideal before and after changing the setup}

\begin{theorem}\ResultNode{Theorem}\label{fr:log-descent}\label{fr:jet-bounded}
Fix the labelled principalization rules of
Theorem~\ref{gl:ruletower} over \(\mathbb F_p\) for all
initial numbers of labels. On every flat embedded setup
and for either prescription of Theorem~\ref{fr:log-moves},
each admissible list of numerical data gives a resolving ideal
compatible with smooth surjections at those same data.
Here admissibility means that \(h\) is a jet exponent,
the numerical bounds hold, and the specified degrees and
window constants are realized in the two towers. Such lists
exist and remain admissible under smooth maps.
\end{theorem}
\begin{proof}
Existence follows in order from Lemma~\ref{fr:jet-uniform}
and Theorems~\ref{fr:arith-tower} and~\ref{fr:log-moves}.
The exact zero test of Proposition~\ref{fr:log-jets}
preserves the strict inequality on projection. Thus smooth
change preserves admissibility by Lemma~\ref{fr:log-grad}.
This last assertion uses no flatness of \(X\) over \(R\)
beyond the rooted hypotheses.

For any successful \(\delta\) in Proposition~\ref{fr:log-exp}
apply Proposition~\ref{fr:log-monomial} to \(Z\) and write
\(g:B=\operatorname{Bl}_{R_Z} Z\to E\) for the composite.
For \(b,d\ge0\) use the ideal
\[
       g_\#\left(\big((J_0\mathcal O_B)^b R_Z\mathcal O_B
                                      \big)^d\right).
\]
It contains \(I\) by factorization and is unit away from
\(T=0\). For large \(b\) the inner product is ample over
\(X\) by the composition calculation of
Proposition~\ref{fr:log-exp}. For sufficiently divisible \(d\)
the ordinary blowup on \(X\) is \(B\) by
Lemma~\ref{fr:log-polar}. Indeed restriction of the contraction
to \(X\) is the same as contraction directly to \(X\) since
\(X\to E\) is a closed immersion. This argument works with
any ordinary resolving rule on the toroidal pairs with the
stated support and smooth compatibility.

The formula pulls back under smooth surjections for every
\(b,d\) by flat contraction and base change of the blowups.
For any proposed ideal the three resolving properties
ascend and descend by faithful flatness and the smooth
regularity test of \S\ref{fr:csmooth}. Consequently the
nonempty set of successful triples \((\delta,b,d)\)
is identical on both sides. Choose the first in a fixed
enumeration. Comparing over the identity makes the output
independent of presentations.

For the bounded version of case 1, given a relative bound
\(b_0\), take \(\epsilon\ge\max(1,b_0)\) and
\(n_{\max}\ge\dim E+1+\epsilon\), also \(n_{\max}\ge1+\epsilon\).
Use \(r_0\ge2(n_{\max}+1)+1,\ N\ge h+3\) and increase both
minimum lengths by at least one. An extra positive integer
index, if used, can be taken equal to one. Under a smooth
map of relative dimension at most \(\epsilon\) the rooted
dimension stays at most \(n_{\max}\), since the root map
is flat with one-dimensional fibres. Thus these very
constants are admissible upstairs even with the dimension
restriction of \S\ref{fr:windows}. The spare dimension for
the group comparison was included in \(r_0\). The upstairs
setup need not retain the original spare dimensions.
\end{proof}

The common index matters. Existence of a list on each setup
does not identify the ideals obtained by choosing different
lists. We now show that the second prescription allows an
assignment with no index at all.

\begin{lemma}\ResultNode{Lemma}\label{fr:window-cover}
For a smooth surjection of window data with \(r_0\ge2\),
the degrees possible for a supremum ideal, and the constants
possible for a window ideal of a given ball stable input,
are identical before and after pullback.
\end{lemma}
\begin{proof}
Ascent was proved in \S\ref{fr:windows}. The two projections
of the fibre square are again maps of window data with a
finite dimension bound chosen on the product. Thus uniqueness
upstairs descends the mixed ideals as submodules by
\cite[Tag \stacks{023T}]{Stacks}. Integral closedness descends
by testing integral equations, and the support condition by
surjectivity. Each mixed evaluation lifts in its own untilt.
Indeed choose a closed-fibre point over its algebraically
closed residue, lift free coordinates and use the pointed
\'etale retraction over the henselian valuation ring
\cite[Tags \stacks{054L}, \stacks{04GG}(8)]{Stacks}.
The same works for tilt evaluations in \(O\).
Lemma~\ref{fr:arith-balls} now proves the required supremum
formula, also after passing to an arbitrary strict chart
downstairs by base change.

To descend \(\Theta=(D,m,(A_i),D',s')\) use the graph of
Lemma~\ref{fr:arith-graph} from a witnessing open chart
upstairs to a chosen open chart downstairs. Shrink about
the marked point so the units and coordinate identities
hold. Its smooth image in the downstairs tilt is open.
Restrict that tilt to a principal neighbourhood inside
the image and use a lift of the denominator on the mixed
chart. Thus \(v:Z'\to\operatorname{Spec}B_2\) in the
diagram is a smooth surjection, \(u\) \'etale to the
upstairs tilt.

Fix an \(O\)-point of this diagram and any mixed partner
\(P_2\) of its image \(b_2\), with untilt \(U'\). The
other image \(b_1\) prescribes a mixed map upstairs modulo
\([b_2(M_2)]\) over \(P_2\), by the graph on the full
boundary and
\[
                U'/([b_2(M_2)])=O/(b_2(M_2)).
\]
Lift it over \(P_2\) successively modulo powers by smoothness
and completeness. This gives the ordinary congruence of
\eqref{fr:arith-c}. Each nonunit log slot upstairs is the
pullback of a downstairs one divided by the matched unit.
That unit satisfies the ordinary congruence, so the
downstairs relative estimate gives the upstairs one.
Thus we have a simultaneous lifting for every choice of
partner, including its Witt representative by
\S\ref{fr:arith-tests}.

The witnessing tilted ideal pulled along \(u\) has norm
\(|J|_{P_2}^D\) for the original ball stable input \(J\).
On the double overlap along \(v\), use a common partner
to see equality of norms and thus equality by the tilt
test. This descends the ideal with the prescribed norms.
Its labelled tower on the diagram is therefore the one
already given upstairs. Regularity, crossing and label
conditions and invertibility at the specified step descend
by the smooth local tests of Theorem~\ref{fr:arith-regular}.
The integral closure of the witnessing tilted blowup ideal
descends in exactly the same way, since it has norm \(N^e\)
for the product \(N\) of centre norms on this diagram
and one fixed local \(e\). Its normalized blowup gives
the required tower model by descent of the isomorphism,
unique off the boundary and hence unique everywhere.
Simultaneous lifting gives the remaining mixed formula
\(N^{D'}\) on the descended window ideal. This supplies
witnesses locally at every boundary point.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{fr:no-index}
There is a resolving ideal assignment on all flat embedded
setups, commuting with smooth surjections without any fixed
bound or index.
\end{corollary}
\begin{proof}
Take \(r_0=2\) and the least positive jet exponent \(h\).
Every rooted test on the closed subscheme lifts along a
smooth surjection as in Lemma~\ref{fr:window-cover}. Thus
the possible exponents agree by the exact zero comparison,
including the vacuous case. Put \(a=N=h,\ L=L'=2h\) in
the second prescription. The two towers have identical
sets of possible numerical lists since the preceding lemma
applies step by step to the supremum degree and then to
the window constants. Each resulting model and all its
colours pull back, and the comparison remains smooth
surjective, also on restricting to the equality open.
Choose the first attainable list in a fixed encoding by
natural numbers. Apply Theorem~\ref{fr:log-descent}.
\end{proof}
\sectionbreakifneeded
\section{A smooth rule over the integers}\label{fr:integer}

On a normal flat model the parameter ideal containing \(p\)
need only be invertible. Its local generators differ by units,
and local embeddings in regular ambients need not have the
same dimension. We will absorb the unit into a free variable,
match codimensions by an intrinsic formula and use smooth
surjections of the resulting embedded problems.

\subsection{Matching two presentations}

Put \(R=\mathbb Z_{(p)}\),
\[
        N=\operatorname{Spec}R[T,U]/(TU-p),\qquad
                N_a=N\times_R\mathbb A_R^a .
\]
These schemes are flat, since the equation reduces each
monomial to one in \(T\) or \(U\) and these normal forms
inject into the Laurent ring after inverting \(T\).
Where \(T,U\) both vanish the equation can replace \(p\)
in an ambient regular parameter system. Elsewhere eliminate
a variable. Thus \(N_a\) is regular and \(T=0\) is a
regular divisor.

\begin{lemma}\ResultNode{Lemma}\label{fr:int-pair}
Let \(X_j\hookrightarrow E_j\to N_a\) for \(j=1,2\)
be closed immersions followed by separated \'etale maps.
Take two \'etale arrows \(F\to X_j\) over \(N\). Locally
at any point of \(F\) there is a common ambient scheme
\'etale over both \(E_j\) over \(N\), in which the two
closed inverse images coincide and are the given
neighbourhood of \(F\).
\end{lemma}
\begin{proof}
Since \(F\to E_1\) is unramified, embed an open \(Z\)
of \(F\) as a closed subscheme of an affine \(V\)
\'etale over \(E_1\) \cite[Tag \stacks{0395}]{Stacks}.
Then \(Z\) is also open in the inverse image of \(X_1\)
by \'etale cancellation \cite[Tag \stacks{02GW}]{Stacks}.
Remove its complement in that inverse image and shrink.

Over \(N\), lift the \(a\) coordinates for the second map
to \(V\). Their differentials span the quotient of the
\(a\)-dimensional fibre of \(\Omega_{V/N}\) by the image
of the conormal space since the second map on \(Z\) is
unramified over \(N_a\). Retain a basis modulo this image
and subtract combinations of it from the remaining vectors
to put them in the image. Adjust those vectors to a basis
of the image by adding differentials of sections of the
ideal of \(Z\), lifting the scalar coefficients locally.
Undoing the subtractions gives coordinate lifts with a
basis of differentials. These give an \'etale map to
\(N_a\). Indeed the square-zero lifting problem over \(N_a\)
has a solution first over \(N\) by smoothness, and then
a unique derivation correcting all coordinates because their
differentials form a basis. Use finite presentation
\cite[Tag \stacks{00UP}]{Stacks}. Pull back \(E_2\)
along this map and retain the given open and closed sheet
over \(Z\). Both ambient maps are now \'etale. The same
cancellation as before lets us remove any remaining part
of the second closed inverse image.
\end{proof}

\begin{proposition}\ResultNode{Proposition}\label{fr:smooth-nodes}\label{fr:int-flat}
On normal flat separated finite type \(R\)-schemes \(M\)
with invertible ideal \(P\supset(p)\) and regular complement
of \(V(P)\), there is an ideal assignment \(D(M,P)\)
unit off \(V(P)\) whose ordinary blowup is regular. It
commutes with smooth surjections of pairs and has identical
extensions along any two smooth maps pulling back \(P\)
identically.
\end{proposition}
\begin{proof}
At \(x\) let \(d(x)\) be the transcendence degree over
\(\mathbb Q\) of the function field of its component,
and \(b(x)\) the fibre dimension of \(\Omega_{M/R}\)
as a vector space. Components are disjoint and horizontal
by normality and flatness. Use
\[
              c=1+\max\big(\{0\}\cup
                        \{b(x)-d(x):x\in M\}\big).
\]
This is finite by coherence. Both functions increase by
the relative dimension under smooth change, by the
\'etale presentation over affine space
\cite[Tags \stacks{054L}, \stacks{00U3}]{Stacks}.
Indeed the free coordinates add that many differential
generators, and an upstairs generic point maps to a generic
point of the affine space by flatness and has finite separable
residue extension there. Thus \(c\) is unchanged by smooth
surjections.

Choose a finite cover by integral affines \(X_i\), with
\(P=(t_i),\ t_i u_i=p\) and presentations
\[
       X_i\hookrightarrow E_i\longrightarrow N_{a_i},
       \qquad a_i=d_i+c-1,\qquad (T,U)|_{X_i}=(t_i,u_i)
\]
where \(E_i\) is affine \'etale over \(N_{a_i}\).
To obtain them locally, take \(a_i\) functions whose
differentials span the fibre, padding by zeros. Together
with the node coordinates they give an unramified map
locally by Nakayama. Apply \cite[Tags \stacks{00DV},
\stacks{02G5}, \stacks{0395}]{Stacks}. The height of the
immersion is \(a_i+1-d_i=c\) by the generic-fibre dimension
formula, since the generic point survives inverting \(p\).
The disjoint union \(X\subset E\) of these immersions,
with one more summand \(\varnothing\subset N\), is a flat
embedded setup. In particular \(T\) divides \(p\), and
\(E\setminus X\to N\) is a smooth surjection. Use
Corollary~\ref{fr:no-index} and restrict its ideal to \(X\).

Compare two such presentations under \(M_1\to M_2\)
smooth surjective, allowing the identity. On the overlaps
of chart opens from the two covers, the arrows to the
chosen \(X_j\)'s are smooth of locally constant relative
dimensions \(e_j\), with \(e_1=0\). Shrink and choose
free coordinates making them \'etale to
\(X_j\times\mathbb A^{e_j}\). Then \(a_1+e_1=a_2+e_2\).
Write \(T_1=vT_2\) for the unit change, so \(U_2=vU_1\)
by cancellation. Introduce one more invertible variable
on each side, mapping the overlap times \(\mathbb G_m\)
by the preceding \'etale maps and \(s_1=s,\ s_2=vs\).
These maps are still \'etale, and
\((s_j T_j,s_j^{-1}U_j)\) agree. The enlarged ambients
with these node coordinates are \'etale over the same
\(N_{a_j+e_j+1}\), since \(s_j\) is retained.

Apply Lemma~\ref{fr:int-pair} and take finitely many of
the resulting ambients covering the overlaps times the
torus. Their smooth projections cover the closed subschemes
of both presentations by surjectivity. Adjoin the summand
\[
              (E^{(1)}\setminus X^{(1)})
                    \times_N(E^{(2)}\setminus X^{(2)})
\]
with empty closed subscheme, using superscripts for the
full disjoint unions. It covers both complements. This
gives two smooth surjections of embedded setups from a
single source, using the common adjusted parameter on
each overlap and the original one on the last summand.
All local conditions follow by smooth pullback. Thus the
assigned ideals coincide upstairs. Restrict to the overlaps
and then \(s=1\). For the identity this proves gluing and
independence of presentations, and for any smooth surjection
it proves compatibility. The support and regularity conditions
are local. Finally for two arbitrary smooth maps with the
same extended \(P\), work on an affine of the source and
adjoin an identity summand \(M\) to make both maps surjective,
as in Temkin \cite[Lemma 2.3.1]{TemkinN}. Restrict back
to the original summand.
\end{proof}

\paragraph{Comparison with only the bounded rule.}\label{fr:node-bounded}
For a single flat setup on an open of \(N_a\), two \'etale
maps to its closed subscheme with identical parameter ideals
give identical extensions of the fixed-index centre of
Theorem~\ref{fr:jet-bounded}, with bound one. Indeed the
unit correction above takes \(e_j=0\). On each common ambient
of Lemma~\ref{fr:int-pair} adjoin the original ambient times
\(\mathbb G_m\) with projection to the original. The two
maps are now surjective of relative dimension one and the
marked conditions agree. Use the one index on this union,
then restrict to the given maps at \(s=1\).

This already gives an \'etale-invariant resolving ideal
on any one \(M\) of Proposition~\ref{fr:int-flat}. Embed a
finite disjoint union of trivializing integral affines in one
\(N_a\), using generators of their product algebra including
the idempotents and an extra zero coordinate for positive
codimension. Group by \(a+1-d_i\), removing the closed images
of the other groups in each ambient. Use one index with room
for bound one on each group. Two \'etale arrows into these
pieces can meet only in equal groups, since their generic
residue extensions are finite separable. The preceding
comparison therefore glues the ideals with the required
\'etale invariance.

\subsection{Allowing a nonnormal base}

\begin{lemma}\ResultNode{Lemma}\label{fr:int-compose}\label{fr:smooth-compose}
Let \(H\) be reduced excellent Noetherian and \(I\) unit
at every generic point. Let \(f:M\to H\) be the ordinary
blowup of \(I\) or its normalization, in the latter case
assuming \(H\) normal off \(V(I)\). Put \(L=I\mathcal O_M\).
For \(J\) on \(M\) unit at generic points, the product
\[
             C=I^s f_*L^n\, f_*(L^nJ)
                     \quad\text{in } f_*\mathcal O_M
\]
for all large positive \(s,n\) lies in \(\mathcal O_H\)
and its ordinary blowup is the composite with the ordinary
blowup of \(J\). The support of the centre lies in
\(V(I)\cup f(V(J))\). Formation at fixed exponents commutes
with flat pullback of the diagram, and exponents can be
chosen compatibly for smooth surjections.
\end{lemma}
\begin{proof}
The first factor clears the possible extra functions of
the normalization, the middle one recovers its algebra
generators, and the last one recovers the ratios defining
the second blowup. Indeed \(f_*\mathcal O_M/\mathcal O_H\)
is coherent by \cite[Tag \stacks{02O5}]{Stacks}, using
reducedness and the dense open for injection, and is
killed by some \(I^s\). This gives the inclusion and the
support bound. Flat change preserves the product as an
image and preserves the direct images by flat base change.

Over an affine \(\operatorname{Spec}A\) with generators
\(g_i\) of \(I\), let \(\operatorname{Spec}B_i\) be the
preimages of the corresponding charts, affine by finite
normalization. Choose algebra generators \(t_{ij}\) of
\(B_i\) and generators \(h_{ik}\) of \(J\) there.
For common large \(n\), \(g_i^n,\ g_i^n t_{ij}\) extend
as sections of \(L^n\) and \(g_i^n h_{ik}\) of \(L^nJ\),
by the denominator clearing of Lemma~\ref{fr:log-polar}.
Thus \(C\mathcal O_M=L^{s+2n}J\), giving a proper map
from the composite to the ordinary blowup of \(C\),
surjective by the dense isomorphism open.

The chart at the product of \(g_i^s,g_i^n\) and the
extension of \(g_i^nh_{ik}\) pulls back to the chart
at \(h_{ik}\) over \(B_i\). Indeed generation of the
product requires generation of each factor, and the
first forces the \(i\)-chart. Vary the middle factor
and then the last in the ratios to recover the \(t_{ij}\)
and all the \(J\)-ratios. This proves surjectivity on
chart rings, and injectivity follows by reducedness and
generic agreement. These charts cover by surjectivity
of the proper map.

Take the first positive pair in a fixed enumeration
giving the inclusion and an isomorphism of the two models.
Inclusion descends by faithful flatness. The isomorphism
is unique on the common dense open and hence everywhere,
also on smooth overlaps, so descends by
\cite[Tag \stacks{02W0}]{Stacks}. Thus the set of pairs
is the same across smooth surjections.
\end{proof}

\begin{corollary}\ResultNode{Corollary}\label{fr:smooth-prime}
Fix \(p\). On reduced separated finite type
\(\mathbb Z\)-schemes \(H\) with \(I\supset(p)\) unit at
generic points and regular complement of \(V(I)\), there
is an assignment \(C(H,I)\) unit off \(V(I)\) with regular
ordinary blowup, compatible with smooth surjections of
pairs. Two smooth maps pulling back \(I\) identically
pull back \(C(H,I)\) identically.
\end{corollary}
\begin{proof}
Take the normalized blowup \(M\) of \(I\), with
\(P=I\mathcal O_M\). It pulls back by \S\ref{fr:csmooth}.
On its disjoint components where \(p=0\) use the ordinary
rule of Theorem~\ref{gl:ruletower} over \(\mathbb F_p\),
through the last nonempty centre or the identity if there
is none. The length is preserved under smooth surjections
since each new comparison still surjects. Compress the
sequence by Lemma~\ref{fr:int-compose}, starting with
the unit ideal. All centres lie over \(V(P)\).

On the other components localize at \(p\). The surviving
scheme is flat over \(R\) by torsion freeness
\cite[Tag \stacks{0539}]{Stacks}. Apply
Proposition~\ref{fr:smooth-nodes}. Its ideal contains
\(p^m\) for some \(m\), and the closed subscheme of
\(p^m\) is unchanged by the localization. Its inverse
image ideal from this thickening therefore extends the
centre uniquely by the empty centre away from \(p=0\).
Regularity on the blowup follows on stalks by the same
localization and the regularity off \(V(P)\). The component
partition pulls back since vanishing of \(p\) is detected
by flat local maps. Thus the combined ideal \(J\) on \(M\)
is compatible with smooth surjections. Apply
Lemma~\ref{fr:int-compose} with normalized first step,
then adjoin the identity summand for the last assertion.
\end{proof}

\subsection{A second way to pass from \'etale to smooth comparisons}

The following test also works if we only have the bounded
rule of \S\ref{fr:node-bounded}. We use the finite ordinary
rule, last stage \(X(W)\) and reduced singular image \(S(W)\)
of \S\ref{gl:rule}, now over \(\mathbb Z\).

\begin{lemma}\ResultNode{Lemma}\label{fr:int-slice}
Let \(S(W)\) be integral with generic point \(w\) in
characteristic \(p>0\). Let \(C\) on \(X(W)\) be unit
off the inverse image of \(S(W)\). Suppose its extensions
agree on \(Z_{Y,y}\) for every pair of \'etale maps
\(Y\rightrightarrows W\) sending a generic point \(y\)
of \(S(Y)\) to \(w\). Then they agree there also for
smooth pairs.
\end{lemma}
\begin{proof}
Shrink about \(y\) so \(S(Y)\) is integral. The common
relative dimension \(e\) is the difference of the two
residue transcendence degrees over \(\mathbb F_p\).
Induct on \(e\), the case zero being given. For \(e>0\)
choose a function \(z\) whose differential is nonzero
for both maps at \(y\). The two relative cotangent spaces
are those of \(\kappa(y)\) over the two copies of
\(\kappa(w)\), since \(y\) is generic in both fibres.
Two proper additive subgroups cannot cover the field,
so lift a residue element outside the two differential
kernels. Completing \(dz\) to relative coordinate bases
makes both maps with the additional coordinate \(z\)
smooth to \(W\times\mathbb A^1\) locally.

If the extensions \(C_1,C_2\) disagree, arrange that
\(Q=(C_1+C_2)/C_2\) is nonzero above \(y\). Its support
maps onto \(S(Y)\) by properness. The image of \(S(Y)\)
under \(z\) contains a nonempty open of the affine line
over \(\mathbb F_p\) by smooth openness and projection.
Take a monic integer polynomial \(g\) reducing to an
irreducible of a closed point there, avoiding the finitely
many closed images under \(z\) of associated points of
\(\mathcal O/(C_1+C_2)\). There are infinitely many such
closed points. Thus \(g(z)\) is regular on this quotient
\cite[Lemmas 10.63.5, 10.63.9, Tag \stacks{00L9}]{Stacks}.

Cut \(Y\) by \(g(z)\) and invert \(g'(z)\). The slice
retains the whole cut in \(S(Y)\) by separability.
Both maps of the slice to \(W\) are smooth of relative
dimension \(e-1\), and generic points of its singular
image map to \(w\) by flatness. Both identifications of
the last stage with the restricted stage of \(Y\) agree.
Indeed by the rule each exists via \(W\). The arrows
to \(X(Y)\) coincide over the regular locus of the slice
since its image in \(Y\) is regular by smooth comparison
through \(W\). Use reducedness, density and separatedness.
Reduction by \(g(z)\) keeps \(Q\) injected into the
quotient by \(C_2\) by the regularity just proved.
At a support point over a generic point of the cut
this reduction remains nonzero by Nakayama. Thus the
two ideals still differ on the local stage, contradicting
induction.
\end{proof}

\begin{theorem}[Resolution over the integers]\ResultNode{Resolution over the integers}\label{fr:int-rule}
On reduced separated schemes of finite type over
\(\mathbb Z\) there is an ordinary resolution rule with
all conclusions of Theorem~\ref{gl:ruletower}, including
the dimension bound and smooth comparison at every index.
\end{theorem}
\begin{proof}
For each finite prefix take a generic point \(w\) of
\(S(W)\) and shrink about it to make that image integral.
We need the invariant local ordinary centre in
Lemma~\ref{gl:rulechoice}. If \(w\) has residue
characteristic \(p>0\), set \(H=X(W)\),
\(I=\mathcal I_{S(W)}\mathcal O_H\). Then \(p\in I\)
by integrality, \(H\) is regular off \(V(I)\), and
no component lies in \(V(I)\) since the initial dense
regular open stays dense. The two induced smooth maps
from \(X(Y)\) pull \(I\) back identically by the reduced
singular image comparison in \S\ref{gl:rule}. Thus
Corollary~\ref{fr:smooth-prime} gives equality on the
whole stage. Localization gives the required centre with
support over the closed point. Equivalently one can use
the bounded construction in \S\ref{fr:node-bounded} in
the flat part of that proof. It gives equality for \'etale
pairs since the common normalized blowup pulls back \(P\)
identically. Use fixed compression exponents, then
Lemma~\ref{fr:int-slice} for smooth pairs.

In characteristic zero \(Z_{W,w}\) is reduced excellent
Noetherian over \(\mathbb Q\), being of finite type over
its excellent local base. Apply Temkin
\cite[Theorem 1.2.1 and \S2.3.3]{TemkinN}.
His sequence resolves with centres over the singular
locus, here contained in the closed fibre, and commutes
with regular maps up to deletion of empty steps. A
smooth marked change gives a faithfully flat local
map on the bases with geometrically regular fibres
by localization, hence a surjective regular map on
the stages. No nonempty centre is lost. The two sequences
therefore agree step by step with their centre ideals.
Compress by Lemma~\ref{fr:int-compose} at fixed exponents.

This supplies the local input for every prefix. Apply
Lemmas~\ref{gl:rulechoice} and~\ref{gl:ruleglobal} starting
with the identity. The dimension drop and comparison
argument of Theorem~\ref{gl:ruletower} uses only
closedness of the unresolved image, its smooth comparison
and loss of all its generic points. All three hold here,
so it gives the stated rule.
\end{proof}
\clearpage
\routegroup{Weak factorization}
\section{Graded charts of a blowup}\label{gl:walls}

Let \(Y\) be a smooth integral separated variety over a perfect
field \(k\) of positive characteristic. Put \(K=k(Y)\).
Take a nonzero coherent ideal \(I\) with
\(X=\operatorname{Bl}_I Y\) regular, and an effective
Cartier divisor with ideal \(D\) whose support on both \(Y\)
and \(X\) has strict normal crossings. One may take \(D=(1)\).
Write \(P=ID\). We seek a chain from \(X\) to \(Y\) over
\(Y\) by blowups and blowdowns in regular centres over
\(V(P)\), each centre given by a subset of parameters
adapted to the inverse image of \(V(D)\), with every variety
in the chain a blowup of \(Y\) unchanged off \(V(P)\).

The first step replaces \(X\to Y\) by finitely many changes
of linearization for a one-dimensional torus. The regular
centres will be constructed for these changes separately.
We use W\l odarczyk's birational cobordism
\cite[Definition 2]{glWlod} and the end charts in the proof of
Abramovich, Karu, Matsuki and W\l odarczyk
\cite[Theorem 2.3.1]{eqAKMW}. Here the base need not be
complete. The proof must produce invariant centres in positive
characteristic and retain the second divisor at the ends.

\begin{proposition}[The two protected ends]\ResultNode{The two protected ends}\label{gl:cobordism}
There is a regular normalized blowup \(B\) of
\(Y\times\mathbf P^1\), defined by a homogeneous ideal
\(J\) containing a power of \(P\), for the grading of
\(K(t)\) by \(\deg t=1\). It dominates the normalized
blowup \(B_0\) of \((P,t)\) near zero, trivial elsewhere.
It preserves the chart at infinity and all the
\(g\)-charts of \(B_0\) for \(0\ne g\in P\) near zero. The reduced complement \(E_0\)
is a strict normal crossings divisor, as is
\(E=E_0\cup V(D\mathcal O_B)\).
We can take \(J\) a product with the ideal defining \(B_0\)
before normalization.
\end{proposition}
\begin{proof}
Here and below the chart at infinity is the whole chart
with coordinate \(t^{-1}\). Over \(\operatorname{Spec}R
\subseteq Y\) the other protected charts are
\[
                         R[P/g][t/g].
\]
Indeed \(R[P/g]\) is a chart of \(X\) by
Lemma~\ref{gl:calculus}. Thus the displayed rings are
already regular and \(D\) has strict crossings there.

On the remaining chart of \(B_0\), obtained by normalizing
\(R[t,P/t]\), the ideal \(H=(t,P/t)\) cuts out exactly the
unprotected set. The equation \(t\) is a unit on the finite
part of the infinity chart, and on the overlap with a
\(g\)-chart the quotient \(g/t\) is a unit. Hence \(H\)
glues with the unit ideal. Blow it up with normalization.
Now \(HD\) is invertible, the complement of its zero set
is regular, and the entire protected open has strict
crossings for this marking.

This is a frame with only the split torus of rank one.
The normalized charts are invariant, since normalization
commutes with adjoining an invertible variable and the
action lifts uniquely. Character components of an invariant
ideal can be read off in the universal Laurent coordinate,
even over a finite field. Equivalently one can use the
expansion there at one, where a Laurent polynomial has
zero expansion only if zero. Thus the integral closures
of stable ideals here are homogeneous.
Apply Proposition~\ref{fr:strict}, with the relative
assertion given by Theorem~\ref{fr:induct},
Corollary~\ref{fr:both} and Corollary~\ref{gl:fullLU}.
The inverse image of \(H\) has support a subunion of the
resulting branches, since \(H,D\) are invertible. This
gives both assertions on the boundary.

For clarity about the ideal on the original product,
in composing two normalized blowups with first ideal \(L\)
and second \(M\), use
\[
                  L\cdot f_*(M(L\mathcal O)^{b}),
\]
where \(f\) is the first map and \(b\) is large. The pushforward
is an ideal by normality of the base, homogeneous by invariance.
Relative generation gives the prescribed transform, so the
product gives the composite by the construction in
Lemma~\ref{fr:stability}. Off \(V(P)\) the first two maps
are identities. The last stable ideal there is a unit since
the marking is empty. Thus the product contains a power
of \(P\) by quasi-compactness. Compose with the initial
map last in this calculation to retain its factor.
\end{proof}

\subsection{The quotient at a rational weight}

Write \(J\) near zero and infinity as
\(\sum_{i\ge0}J_i t^i\) and \(\sum_{j\ge0}J'_j t^{-j}\).
The coefficients increase to the same ideal by localization.
Choose them constant from \(a,b\) respectively. Set
\[
 n=a+b+1,\qquad L_i=J_i\cap J'_{n-i}\quad(0\le i\le n).
\]
Thus \(L_i=J_i\) up to \(a\), \(L_i=J'_{n-i}\) afterwards
and \(L_a=L_{a+1}\). Use local finite lists of generators
of \(L_i\). The sections \(g t^i\) so obtained generate
the same fractional ideal as \(J\) on the finite chart,
and as \(t^n J\) at infinity. This ideal is invertible on
\(B\). Call \(i\) active at a point if one of its sections
generates there. This does not depend on the lists.

For \(0<c<n\) rational let \(B_c\) consist of points whose
active interval, from minimum to maximum inclusive, contains
\(c\). Write
\[
                 L(d,e)=\sum_{\substack{0\le i_j\le n\\
                               i_1+\cdots+i_d=e}}
                               L_{i_1}\cdots L_{i_d}.
\]
We denote normalization of a blowup by \(\gBl^\nu\).

\begin{lemma}\ResultNode{Lemma}\label{gl:slices}
For all sufficiently divisible \(d\) and \(e=dc\), the
degree-zero quotient of \(B_c\) is
\[
                        W_c=\gBl^\nu_{L(d,e)}Y .
\]
It has a finite affine cover with affine inverse images
\(\operatorname{Spec}A\to\operatorname{Spec}A_0\) given
by degree zero. These charts are saturated, so weight
modules agree after localization on the quotient.
\end{lemma}
\begin{proof}
Work over \(R\) as above and take the algebra
\(S=R[g t^i u]\) of the sections, with section degree
one given by \(u\), and weight \(i\). Then \(B\) is the
normalization of \(\operatorname{Proj}S\). In fact on the
chart of a generating \(g t^i\) with \(i\le a\) the ratios
include \(t\) by the next coefficient. The ring is exactly
the corresponding blowup chart over \(R[t]\), since these
sections generate the ideal there. Such a section cannot
generate at infinity because of that next section.
For \(i>a\) use the preceding coefficient and \(t^{-1}\).
These chart identifications prove the assertion.

For a list of integer weights, monomials of total weight
zero form a finitely generated monoid. Indeed the nonzero
componentwise minimal solutions are finite by the ascending
chain condition on monomial ideals. Subtraction and induction
on length give generation. The same argument makes each
fixed-weight piece finite over weight zero. Apply this with
weights \(i-c\) after clearing denominators. The diagonal
algebra \(\bigoplus_l S_{l,lc}\), omitting nonintegral
indices, is therefore finitely generated. A sufficiently
divisible Veronese is generated in degree one. To see this,
take a common multiple \(m\) of the positive generator
degrees and group powers of each generator into packets of
degree \(m\). With \(h\) generators the remainder has
degree \(<hm\). For degree a multiple of \(hm\) complete
the remainder to one packet of degree \(hm\) and group the
rest. The same works for further multiples. All the choices
can be made on finitely many base affines. The resulting
algebra is the Rees algebra of \(L(d,e)\) by forgetting
\(t^e u^d\).

A product \(h_0\) of \(d\) sections of total weight \(e\)
gives a chart exactly where all its factors are active as
generators. These charts cover \(B_c\) since one can express
\(c\) using any two bracketing indices with denominator
dividing \(d\), enlarging the common multiple first.
The section-degree-zero ring of \(S[1/h_0]\) has weight-zero
part exactly the corresponding diagonal chart ring.
After normalization the same assertion holds with that
part normalized in \(K\). Indeed take the weight-zero terms
of a monic equation for an invariant, and conversely use
the same equation upstairs. Normalization is graded by
lifting the torus action, and the invariant field is \(K\).
These affine descriptions agree on the intersections,
obtained by inverting the invariant ratios of two products
and restricting the base. Thus each chart is the full
inverse image of its quotient chart.

In local ring language, if a point of \(B_c\) has ring
containing \(A_0\), the corresponding map to the quotient
through this affine agrees generically with the given map.
Separatedness gives equality. Hence the point lies on the
indicated graded chart. The weight pieces of any two charts
through it consequently generate identical ideals there.
\end{proof}

\begin{theorem}[The wall chain]\ResultNode{The wall chain}\label{gl:wallchain}
The chambers \(B_{i+1/2}\), \(0\le i<n\), have quotients
running from \(X\) to \(Y\). For \(0<j<n\) integral the
wall \(B_j\) has the adjacent chambers as its two opens
where respectively a negative or positive weight generates
the unit ideal. On \(W_j\) put
\[
          A_l=\{g\in K:g t^l\text{ is regular on the
                          graded inverse image}\}
\]
as a sheaf. These are coherent fractional ideals, nonzero
for every \(l\). For a common \(N>0\),
\[
          W_{j-1/2}=\gBl^\nu_{A_{-N}}W_j,\qquad
          W_{j+1/2}=\gBl^\nu_{A_N}W_j .
\]
Each chamber chart has a homogeneous unit of weight \(N\).
On either side the wall elements of the respective weight
\(\pm N\) generate the unit ideal upstairs. All quotients
are normalized blowups on \(Y\) with centre ideals equal
to one off \(V(P)\). There every \(A_l\) is the unit ideal
and \(E\) is empty. On every slice the boundary \(E\)
has strict crossings, and a weight-one unit exists locally
wherever \(E_0\) is absent, in particular everywhere on
both end chambers. There only the marking from \(D\) remains.
\end{theorem}
\begin{proof}
At a nonintegral weight some active factors have different
indices. On each product chart their ratio and its inverse
are regular, giving the asserted unit after taking powers.
At an integral weight \(j\), an active index above \(j\)
gives a positive-weight unit at the point by division by
an active factor at or below \(j\). Conversely a positive
homogeneous function nonvanishing there has some power
detected by a monic homogeneous integral equation on the
unnormalized chart. Some positive-weight coefficient
of the equation is nonvanishing. Write it as a quotient by
a power of the product defining the chart. A surviving
numerator monomial has average index \(>j\), so supplies
an active index above \(j\). Since the indices are integral
this is exactly the chamber \(j+1/2\). The opposite sign
works identically.

Over a wall affine \(\operatorname{Spec}A_0\) the weight
modules are finite by the monomial argument in
Lemma~\ref{gl:slices}. Their generic fibres are all \(K\)
after stripping off \(t^l\). Indeed over the open where
\(P\) is the unit ideal every interior slice is the product
with the punctured line. Consider the two graded algebras
\[
                         \bigoplus_{q\ge0} A_{\pm q}.
\]
They are finitely generated by the same weight-zero argument
with one extra variable of weight \(\mp1\). Use one divisible
\(N\) for generation of both Veroneses and for the chamber
units. The corresponding relative Proj is the blowup of
the fractional ideal \(A_{\pm N}\), computed locally by
ratios without choosing a global denominator. Its charts
are exactly the weight-zero rings of the graded charts
localized at functions of weight \(\pm N\), hence normal.
Those functions cover the corresponding side by the
generation assertion applied to powers of any surviving
function of that sign. This is the one-sided Proj calculation
in Thaddeus \cite[proof of (1.8)]{glThad}.

Both this quotient and that of the adjacent chamber are
obtained on saturated affines by taking weight zero.
To check uniqueness, images of invariant closed subsets
are closed on such a quotient. Indeed their ideals are
homogeneous and contracting to degree zero gives the image,
since a proper ideal of the degree-zero quotient ring stays
proper after extension by projection onto degree zero.
The same projection shows that disjoint invariant closed
sets have disjoint images. An invariant morphism to a
separated variety is consequently constant on geometric
fibres, by applying this to two distinct closed values
after extension to an algebraically closed field.
Near each closed quotient point one may thus shrink to send
the full preimage into an affine target, deleting the image
of the complement. There the map factors uniquely by
weight zero. Applying this to both morphisms gives the
claimed identities.

It remains to identify the extremes. On a protected
\(g\)-chart of Proposition~\ref{gl:cobordism}, put \(s=t/g\).
The extended \(J\) is invertible. Its restriction at \(s=0\)
is generated by the weight-zero terms. In detail, these
terms are nonzero at the generic point of the section as
elements of its function field, so the restriction embeds
as a nonzero ideal on the integral section. To see that \(g^i J_i\subseteq J_0\mathcal O_X\), work
locally along \(s=0\). A generator of positive weight
cannot generate the ideal, as it is divisible by \(s\)
and the ideal contains a nonzero constant. Divide by a
constant generator and read the \(s^i\) coefficient in
the power series ring at zero. Hence a constant generator
on the section supplies one over the whole chart, and positive weights vanish on the section.

Conversely an active weight zero forces a \(g\)-chart.
Indeed \(J\) contains the initial blowup ideal as a factor,
so among products generating its constant term one may take
a generator with first factor \(g\in P\). The invertible
product then forces \(g\) to generate the first factor.
At such points with \(s\ne0\) some positive weight is
active. Otherwise only weight zero survives and the image
on \(\operatorname{Proj}S\) is torus fixed, impossible
for a nonconstant orbit under a finite morphism.
At \(s=0\) only weight zero survives. Thus the first chamber
is the punctured line bundle of these \(s\)-charts, with
quotient \(X\). At the other end an active weight \(n\)
forces \(t^{-1}\) regular by the preceding coefficient.
The identical constant-generator argument on \(Y[t^{-1}]\)
shows that the last chamber is its punctured line, with
quotient \(Y\). This also shows that any interior slice
in the protected opens has local unit \(s\) or \(t\)
of weight one. All remaining boundary and support
assertions follow from Proposition~\ref{gl:cobordism}
and Lemma~\ref{gl:slices}.
\end{proof}
\section{Weak factorization over the target}\label{eq:wfactor}

\subsection{Keeping a projective base fan}

A slice through a toric cobordism will carry both a subdivision
of a fixed fan and a strict support function relative to it.
This is essential when the fans are used on a scheme. The
projection argument is Morelli's, in the form of Abramovich,
Matsuki and Rashid \cite[\S5]{eqAMR}, with the convention on
zeros in \cite[item 3]{eqMatsuki}. We give the numerical
corrections and the relative argument.

\begin{theorem}\ResultNode{Theorem}\label{eq:factorfan}
Let \(\Delta'\) be a projective subdivision of a regular fan
\(\Delta\), with \(\Delta'\) regular. The fans are finite and
can have arbitrary support. They are joined through regular
projective subdivisions of \(\Delta\) by stars at the sum of
the primitive rays of a face in either direction.
\end{theorem}

We first make projection regular. Use a simplicial fan in
\(N\oplus\mathbb Z\), with each cone projecting into a pointed
cone in \(N_{\mathbb R}\) and meeting the vertical line only at
zero. Write the primitive generators as
\(u_i=(d_i p_i,t_i)\), with \(p_i\) primitive and \(d_i>0\).
Independence refers to the \(p_i\). For an independent set use
its lattice index \(\mu\) in its saturated span, and put
\(\mu=0\) on dependent sets. The index divides that of any
independent extension by injection of the finite quotients.
In particular \(\mu=1\) means the vectors extend to a basis.
Replacing \(p_i\) by \(q^{-1}\sum c_jp_j\), \(q\ne0\), in an
independent set multiplies the index by \(|c_i/q|\), including
when \(c_i=0\), by the determinant in that span.

The columns in any dependent cone have a single relation up to
scale. Use \(\sum r_ip_i=0,\ \max|r_i|=1\). Both signs occur.
The support is the circuit. The maximal independent faces are
the deletions with \(r_i\ne0\), of indices \(H|r_i|\) by
cofactors, where \(H\) is the maximum index in the cone. For
every cone take the profile
\[
          (H,b,bK,bR),\qquad b=\mathbf1_{R>1},
\]
where \(R\) counts maximal independent faces of index \(H\)
and \(K\) is the circuit size, zero in the independent case.
Adjoining link rays to a circuit multiplies \(H\) by a common
positive integer by divisibility and the cofactor formula.
The other entries stay fixed. For instance take projections
\(e_1,e_2,e_1+e_2,(1,0,2)\) in \(\mathbb Z^3\) with heights
\(1,0,0,0\). The profile changes from \((1,1,3,3)\) to
\((2,1,3,3)\). Thus the scaling assertion at the end of
\cite[Lemma 5.10]{eqAMR} applies to the multiplicity alone.
For the fan order the largest maximal-cone profile and its
number of occurrences lexicographically. A face is
\emph{codefinite} in a cone if the relation has at most one
strict sign on that face.

\begin{lemma}\ResultNode{Lemma}\label{eq:circuit}
For a circuit \(\theta\) of size at least three one can star
its interior without increasing the fan invariant. In every
parent over it at most one child ties the parent. In case of
a tie the surviving old rays form a codefinite maximal
independent face of maximum index. In each child either its
circuit has strictly smaller profile than \(\theta\), or the
surviving old rays are codefinite.
\end{lemma}
\begin{proof}
Orient \(r\) with a \(-1\) and, if \(+1\) occurs, at least
two positive coefficients. Reversal achieves this when both
extremes occur and there is only one positive coefficient.
Put \(\delta_i=\mathbf1_{r_i<0}\) and take the primitive \(v\)
on the ray through
\[
    \sum_{i\in\theta}(\delta_i+r_i/2)u_i/d_i,\qquad
              e p_v=\sum\delta_i p_i,\quad e\in\mathbb Z_{\ge1}.
\]
This lies in the required interior. Extend \(r\) by zero.
The child deleting \(i\in\theta\) has relation
\[
      -p_v+\sum_{j\ne i}\beta_{ij}p_j=0,\qquad
      \beta_{ij}=(\delta_j-\delta_i r_j/r_i)/e .
\]
Its deletion indices divided by \(H\) are \(|r_i|\) at \(v\)
and \(|r_i\beta_{ij}|\) elsewhere.

Here is the comparison for arbitrary such arrays and real
\(e\ge1\). For \(r_i=a>0\) the weights are \(a\) and \(a/e\)
on the negatives, zero elsewhere. A retained maximum requires
\(a=1\), hence \(R\ge2\), and then either the maximum is unique
or the support shrinks. For \(r_i=-t<0\) they are \(t\),
\(|t-b_j|/e\) on the remaining negatives \(-b_j\), and
\(r_j/e\) on the positives. The middle weights are strictly
less than one. If \(t<1\), a retained maximum requires \(e=1\)
and only \(+1\)'s maximize. This lowers \(R\) without
increasing \(K\). If \(t=1<e\), the unique maximum ties the
old profile only for \(R=1\). For \(t=e=1\), writing \(n_\pm\)
for the counts of \(\pm1\), one obtains
\[
          R'=1+n_+,\qquad K'=K-(n_--1).
\]
These give a strict drop unless \(n_-=1\). In every possible
tie \(i\) is the unique \(-1\), all \(\beta_{ij}\ge0\), and
the old deletion has index \(H\). This proves the assertions
on parents and the fan since each maximal child has a unique
maximal parent. Apply the same comparison to \(\theta\) alone.
The child circuit is supported in that smaller child and its
profile is at most the latter's by the link comparison.
Equality throughout again forces all \(\beta_{ij}\ge0\).
\end{proof}

In the case \(1=n_-<n_+\), \(e=1\), two counts in
\cite[proof of Proposition 5.9, p.~32]{eqAMR} therefore
need care. With \(r=(1,1,-1)\) on \(e_1,e_2,e_1+e_2\),
deleting the first gives minors of absolute values
\((1,0,1)\), new ray first. There are two maxima even with
just one negative. With the four standard vectors and
\((2,2,-2,-1)\) the relation is
\((1,1,-1,-1/2,-1/2)\). Deleting the fourth gives
\((1,2,2,1,0)\), again two maxima since the new ray's deletion
does not maximize. In both tests give the first vector height
one and the rest zero. The second projection is positive under
\((2,2,1,1)\). In the single-maximum case on p.~33 the count stays one and
both final profile entries stay zero by Definition 5.2.
These corrections preserve the alternatives
needed for weak factorization.

\begin{lemma}\ResultNode{Lemma}\label{eq:projection}
Stars on dependent faces or independent faces of index \(>1\)
make every independent cone regular in projection.
\end{lemma}
\begin{proof}
Choose a maximal cone of largest profile, with \(H>1\). If its
circuit has size \(>2\), apply Lemma~\ref{eq:circuit}. Unless
the fan invariant drops we have a designated maximum parent
in the resulting fan with a codefinite maximal independent face
\(\gamma\) of index \(H\). In the independent and two-ray
cases this was immediate. A nonzero class of the index quotient
gives a lattice point \(q=\sum_{\tau}a_i p_i\) with
\(\varnothing\ne\tau\subseteq\gamma\), \(0<a_i<1\), by
subtracting integer parts. Thus \(\tau\) is irregular.

A bad circuit comes from a maximal cone containing \(\tau\)
with both signs on \(\tau\). It has at least three rays by
independence and cannot occur in the designated parent by
uniqueness of the relation there. Star a bad circuit of
largest profile by Lemma~\ref{eq:circuit}. Any new bad
circuit has smaller profile since \(\tau\) uses only old rays.
The chosen circuit disappears, so the largest bad profile and
its count decrease lexicographically. This clears the signs
while retaining the designated parent.

If the global invariant has not yet dropped, star \(\tau\)
at the primitive \(v\) along \(\sum a_i u_i/d_i\). We have
\(p_v=sq,\ 0<s\le1\). In an independent parent the child
deleting \(i\) gains a factor \(s a_i<1\) in index. In a
dependent parent of maximum index \(H_0\), any maximal
independent face of that child containing \(v\) also omits
some \(j\). Insert \(p_i,p_j\) in turn before its remaining
old vectors to compute determinants \(D_i,D_j\) in the
common saturated span. Setting missing \(a_j=0\), the index is
\[
        s|a_iD_i+a_jD_j|
       \le s\max(a_i|D_i|,a_j|D_j|)<H_0 .
\]
Indeed when \(j\in\tau\), \(r_iD_i+r_jD_j=0\), the two
coefficients have no opposite signs, and they cannot both
vanish by independence of the remaining old vectors. This
is the midpoint calculation of \cite[Proposition 5.5]{eqAMR}.
Only the old deletion of \(i\) can retain \(H_0\) among maximal
independent faces. To tie profiles it must already have been
the unique maximizer. At most one child ties and none ties
over the designated parent since \(i\in\tau\subseteq\gamma\).
This proves descent. All centres leave independent regular
cones intact. Each star preserves projectivity relative to any
fixed base by the tent calculation of \S\ref{eq:labelled}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{eq:factorfan}]\SeparateProof{eq:factorfan}
Choose a strict rational concave support function for
\(\Delta'\) over \(\Delta\), concavity being tested on each
base cone. Add a large multiple of the base function taking
value one at each primitive ray and extended linearly over
each base cone. The result \(h\) is positive off zero.
Take \(0\le t\le h(x)\) over each base cone. The lower and
upper boundaries give the prescribed fans.

Recall the coherent subdivision calculation. On a pointed
cone generated by nonzero \(z_i\) with assigned values \(f_i\)
take the maximum of \(\sum b_i f_i\) over
\(\sum b_i z_i=z,\ b_i\ge0\). The coefficient sets are
compact by a strictly positive form. The hypograph is generated
by the \((z_i,f_i)\) and the downward ray, so the function is
the minimum of the finitely many linear forms supplied by its
nonvertical upper facets. Equality for any linear majorant
is a face of a linearity cone and is generated by its tight
vectors, by the maximum formula. On faces only the surviving
generators enter. Generic rational values make every tight
set independent by avoiding one linear condition for each
minimal dependence.

Apply this to the extreme rays of the regions above the
base cones, with common choices on overlaps. The resulting
coherent triangulation preserves the boundary fans, whose
faces are simplicial. Apply Lemma~\ref{eq:projection}. These
stars preserve both boundaries since their cones were regular
in projection. In the refined fan take a strict relative
support function \(F\). Vary its ray values slightly and
rationally to make the vertical slopes on distinct circuits
distinct. Indeed strictness is open by the finitely many
strict comparisons with outside rays, and expressing the
vertical unit vector in a circuit gives a linear functional
on ray values supported exactly there.

For rational \(a\) away from these slopes take the fan of
\[
             G_a(x)=\max_{0\le t\le h(x)}(F(x,t)-at).
\]
This is the same maximum formula on \(d_ip_i\) with values
\(F(u_i)-at_i\), by concavity and linearity upstairs.
A majorant \(\ell\) lifts to \(\ell+at\) with tight locus
a cone of the triangulation. Its projection is independent
since any circuit there would have slope \(a\). Thus the
maximizing lift is unique, all projected cones are regular,
and the fans glue projectively over \(\Delta\). A supporting
form on a projected basis varies affinely with \(a\).
Feasibility can change only on gaining another tight ray,
hence at a circuit slope. Below all slopes we see the upper
boundary, above all the lower, since every vertical segment
of positive length in a cone gives a circuit in that cone.

At a wall \(c\), full projected tight sets which are independent
persist on both sides by strictness. Every dependent tight
set contains the unique circuit \(\theta\) of slope \(c\).
It extends to a full upstairs cone over the same base cone,
still tight at \(c\) by its slope on \(\theta\). All circuit
deletions have index one, so orient the relation
\[
 \sum_{i\in P}p_i=\sum_{i\in A}p_i=w,\qquad
        \beta=\sum r_i t_i/d_i>0,\quad
        r=\mathbf1_P-\mathbf1_A .
\]
The lift is nonzero by independence upstairs. For each full
dependent tight cone try deleting one circuit ray. The
majorant candidate \(\ell_a\) on this basis is strict outside
the cone for \(a\) near \(c\), and
\[
       \sum r_i\big(\ell_a(p_i)-(F(u_i)-at_i)/d_i\big)
                   =(a-c)\beta .
\]
All but the deleted term vanish. Thus we delete a ray of \(A\)
below and of \(P\) above. Every adjacent basis arises this
way or persists, by taking its limit at \(c\).

This affects the entire star of \(P\) below. Any base cone
under a slice cone containing the projected \(P\) contains
\(w\), hence all of \(A\) by the common-face property and its
positive sum. The maximizing lifts of \(P\) agree by uniqueness.
The limiting majorant from an incident full basis then has
zero gaps on \(P\), forcing zero gaps on \(A\) by the same
display. Its cone therefore contains \(\theta\). Interchange
\(A,P\) above. On either side the star at \(w\) gives precisely
\(w\), the circuit with one ray deleted on each side and the
unchanged link, together with their faces. These stars are
smooth and projective by the basis and tent calculations.
A singleton gives the identity. Crossing the finitely many
walls now gives the chain, also empty for support in the origin.
\end{proof}

\subsection{Supported models}

We work with normal integral separated varieties over a perfect
field \(k\), their local rings viewed inside one function field.
Write \(X[J]\) for the normalized blowup of a nonzero coherent
ideal \(J\). A model over \((Y,B)\) is \(Y[J]\) with \(J\)
the unit ideal off the closed set \(B\). Our convention for
the boundary of an ideal is its reduced vanishing set. Ideals
themselves are extended by multiplication and retain all
multiplicities.

\begin{lemma}\ResultNode{Lemma}\label{eq:rees}
For \(f:X[J]\to X\) and \(d>0\),
\[
          f_*(J^d\gO_{X[J]})=\overline{J^d}.
\]
For every sufficiently divisible \(d\), \(X[J]\) is the
ordinary blowup of this ideal. In particular supported models
compose, with the second centre supported over \(B\).
\end{lemma}
\begin{proof}
On a normal affine base \(A\), normalize \(A[JT]\) in \(K(T)\).
The result is finite, lies in the normal ring \(A[T]\) and
is graded, with degree \(d\) coefficients \(\overline{J^d}\)
by taking the homogeneous part of the integral equation
(\cite{Stacks}, \stacks{0BXR}, \stacks{077G}, \stacks{037E}).
Localization at \(aT\), \(0\ne a\in J\), gives the normalization
of \(A[J/a]\) with \(aT\) and its inverse adjoined, by
\stacks{0307}. These charts give the normalized blowup.
Testing \(h\in A\) for membership in the left side thus tests
\(hT^d\) in all these localizations. They miss only primes
containing the positive-degree ideal by integrality. In height
one this leaves at most that ideal itself, a nonzero prime
over zero in \(A\), where \(hT^d\) is already regular.
Intersecting height-one localizations gives the formula, since
functions upstairs are regular downstairs by properness and
normality, or by testing at each base discrete valuation ring.
By \cite{Stacks}, \stacks{0EGH}, a sufficiently divisible
Veronese is generated in degree one. One degree works on a
finite cover. Proj is unchanged by using powers of homogeneous
denominators. This proves the assertion with the same unit
locus. Now use Lemma~\ref{gl:calculus}.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{eq:actual}
A chain of regular models over \((Y,B)\) joined in either
direction by normalized blowups of regular centres over \(B\)
gives such a chain of ordinary blowups, each vertex itself
one ordinary blowup of \(Y\). Permissibility for the inverse
image of a fixed closed boundary is preserved, and if one
endpoint has strict normal crossings for that boundary then
all vertices do.
\end{lemma}
\begin{proof}
Here a regular centre has regular local quotient wherever
proper. A permissible centre is locally cut out by part of
a parameter system exhibiting the boundary as a union of
coordinate divisors. For a regular centre without boundary,
lift a basis of the cotangent kernel from its ideal and extend
to parameters. The corresponding parameter quotient surjects
onto the centre ring and is a domain of the same dimension,
hence equal to it. For the ideal \((x_i:i\in T)\) of selected
parameters, the chart at \(j\in T\) adjoins \(z_i=x_i/x_j\),
\(i\in T\setminus\{j\}\), with just the relations
\(x_jz_i=x_i\). Indeed \(x_j\) remains regular modulo these
relations by reducing them successively modulo \(x_j\), where
the \(x_i\)'s form a regular sequence. Inversion of \(x_j\)
therefore detects all relations. Modulo \(x_j\) the chart is
polynomial over the centre. At a point there, the vanishing
\(z_i\)'s and any unused boundary parameters belong to a
parameter system modulo \(x_j\). Adjoin \(x_j\) to its lifts.
They generate the maximal ideal with the correct dimension,
since a chain modulo \(x_j\) extends by zero. This proves
regularity and strict normal crossings, with \(x_j\) occurring
in the total boundary exactly when \(T\) meets the boundary
indices. An arbitrary nonzero pivot \(a\) in the ideal gives
the same conclusion since the ratios \(x_i/a\) generate the
unit ideal on its chart and inverting one puts us on the
corresponding standard chart. Normalization changes nothing.
In reverse, at points of the centre permissibility already
includes the parameter description downstairs, and off the
centre the map is an isomorphism.

For precision suppose the models were specified only by
embedded stalks, with unique centres whenever they exist for
valuation rings. Any dominating local subring has at most one
centre by taking a dominating valuation ring. Thus pullback
at such a ring is ordinary extension from its unique centre,
transitive even for rings outside the models. Coherence on
affines gives coherent sheaves since the prescribed ideals
agree at every stalk on overlaps. If an ordinary blowup of
\(Y\) has stalks in a proposed model and its defining ideal
has nonzero principal pullback at every ring of the model,
the stalk sets coincide. Indeed each such ring dominates a
base stalk (otherwise the ideal generated over dominated
stalks is zero), so its spectrum lifts to the blowup by
\cite{Stacks}, \stacks{0806}. It dominates the resulting
stalk, hence equals it by uniqueness on the proposed model.
This applies in particular to the realizations of
Lemma~\ref{eq:rees} by the normalized ratio charts.

For an oriented step let \(V,V'\) be such realizations
below and above. The defining ideal of \(V\) is invertible
on \(V'\) by transitivity, giving a unique \(Y\)-map
\(V'\to V\). The centre on \(V\) extends invertibly to
\(V'\) by the upper ratio charts. Thus \(V'\) maps to the
ordinary blowup \(Z\) of this centre. Its stalks belong
to the upper model by the regular chart calculation, so
the defining ideal of \(V'\) on \(Y\) becomes invertible on
\(Z\). This gives the inverse, by uniqueness on the generic
point and separatedness. All nonzero principal ideal
equalities used here hold on neighbourhoods by coherence.
For the reduced boundary the product of distinct parameters
is radical, by primality of individual parameters. Its unit
locus at all generizations is exactly the required open by
localization. Lifting the parameters and shrinking gives the
boundary and centre equations together on affine opens.
\end{proof}

\subsection{Turning local ratios into one monomial ideal}

Use the Zariski log regular charts of Lemma~\ref{mx:log}.
In the present setting a centred sharp chart at \(R\), with
monoid \(P\), gives an essentially smooth map
\(k[P]\to R\). Indeed, lift parameters \(y\) of the stratum
and a separating transcendence basis \(w\) of the residue
field \(F/k\). The ring is essentially \'etale over
\(k[P][y,w]\) at the indicated point. To see this, lift the
finite separable extension \(F/k(w)\) to the completion by a
simple root. The map
\[
                   F[[P]][[y]]\longrightarrow\widehat R
\]
is onto by generation of the maximal ideal, and an isomorphism
by dimension and the domain property of the source (use a
positive monomial order for initial terms). This is the
completed base chart after finite separable coefficient
extension. Hence flatness descends and the fibre is separable
of dimension zero. The same argument gives log regular charts
from actual characters generating the maximal ideal together
with the indicated free parameters, the dimension equality
and boundary given up to radical by one cofinal character.
In particular the orthant charts are exactly strict normal
crossings charts. For any residue element the separability
test in these coordinates is its minimal polynomial over
\(k(w)\) with denominators cleared, whose derivative at a
lift is a unit.

An element invertible away from this boundary divides a power
of its cofinal character. It is therefore a character times a
unit. In the completion, the two minimum-weight functions of
the factors on the strictly positive dual of
\(P\oplus\mathbb N^{\# y}\) are concave and add to one linear
form by multiplication of initial terms in a domain. Each
is linear. An exponent attaining a minimum at one interior
weight therefore attains it everywhere. All other exponents
differ by monoid elements by saturation, and the two minima
sum to the prescribed exponent, with no \(y\)-part. Descend
the principal ideal equality by faithful flatness.

\begin{proposition}\ResultNode{Proposition}\label{eq:ratioideal}
Let \(W\) have such a log regular boundary \(D\). Suppose
\(J\) is a unit off \(D\), and every local ring of \(W[J]\)
is a localization of its corresponding base stalk with
ratios of boundary monomials adjoined. Then every
\(\overline{J^d}\), \(d>0\), is monomial. In particular
\(W[J]\) is an ordinary blowup of a monomial ideal.
\end{proposition}
\begin{proof}
Work over \(R\) as above. Even if the set of ratios is infinite,
retain only those used to express generators of a finite type
algebra whose localization is the given local ring. Localizing
the smaller ratio algebra at the contracted maximal ideal
already inverts every needed denominator. Remove unit factors
and saturate the resulting finitely generated monoid in
\(P^{\rm gp}\), giving \(Q\). The ring in question is a
localization of
\[
                 S=R\otimes_{k[P]} k[Q]\subset K.
\]
Indeed flatness preserves the injection into the localization
by old monomials, saturation gives a finite integral extension
by the lattice parallelepiped calculation, and normality of the
given local ring allows it. The saturated algebra is normal by
smooth base change from the normal monoid algebra. The latter
is the intersection of the Laurent ring with the valuation
rings of the facet forms. This calculation survives completion
of the base by regular base change (\cite{Stacks},
\stacks{07QW}, \stacks{07C1}, \stacks{0BFK}).
Only finite sums in the new ratios over \(\widehat R\)
occur in that base change.

Here is a contraction argument for a boundary prime on
such a chart. Let \(v\) be its primitive ray, and set
\(G=Q\cap v^\perp,\ H=P\cap v^\perp\).
In \(S\) the ideal of positive weight has quotient
\[
  R\otimes_{k[P]}k[G]\ \lhook\joinrel\longrightarrow\
       R\otimes_{k[P]}k[G^{\rm gp}].
\]
The latter is a Laurent ring over a localization of
\(R/(x^p:p\notin H)\), since \(H^{\rm gp}\) is saturated
in \(G^{\rm gp}\). This quotient of \(R\) is a normal local
domain by smooth base change from \(k[H]\), and its face
monomials are nonzero by flatness. Thus the positive-weight
ideal is prime. The whole associated graded ring for the
filtration by weight at least \(n\) is a domain as well.
By flatness its degree pieces are obtained by tensoring the
corresponding pieces of \(k[Q]\) with \(R\) over \(k[P]\),
where positive-weight base monomials act by zero on each
piece. They inject together into the same Laurent ring with
one extra polynomial variable recording weight, by splitting
the weight map on \(P^{\rm gp}\) and using
\(G^{\rm gp}=\ker v\). Hence membership in each filtered
ideal can be tested at that prime. There the order is
valuation order, since a character of weight one exists
after inverting the facet monomials. Every boundary divisor
through the chosen point is of this form by factoring the
radical of the cofinal monomial into facet primes and using
flatness. In particular no condition supported on a smaller
free-parameter locus enters this computation.

By Lemma~\ref{eq:rees} and normality it suffices to impose
the orders \(d\,\operatorname{ord}_E(J)\) along the finitely
many boundary prime divisors \(E\) upstairs whose closed
images contain the base point. Choose a point over it on each
such divisor and apply the calculation just made. Contraction
from \(S\) to \(R\) of a weight ideal is its monomial weight
ideal, by flat base change of the kernel in \(k[P]\).
Intersections of these finitely many ideals are monomial by
the same flatness. This proves the assertion stalkwise and
hence locally by coherence.
\end{proof}

\begin{theorem}\ResultNode{Theorem}\label{eq:walltoric}
Suppose \(W\) is a model over \((Y,B)\) with log regular
boundary \(D\) supported over \(B\). Two regular modifications
\(W[J_\pm]\) as in Proposition~\ref{eq:ratioideal} are joined
through regular models over \((Y,B)\) by permissible blowups
in either direction for the pulled boundary, supported over
\(B\). This works also for a locally principal boundary on
\(Y\) whose pullback to \(W\) is supported in \(D\).
\end{theorem}
\begin{proof}
By the proposition these are monomial modifications. Use the
normalized charts, composition and integral majorants in the
proof of Lemma~\ref{mx:log}. Here the entire boundary is
allowed as support. We drop the requirement of zero height
on horizontal faces, so no invertible ideal with zero set
\(D\) is needed. The regular models have strict normal crossings by
the parameter criterion in Corollary~\ref{eq:arbitrary}.
For any two monomial ideals \(K_1,K_2\) on \(W\), even with
singular modifications, we have a common regular monomial
refinement \(W[K']\) by applying that corollary to the
product and composing the two heights. It is obtained on each
\(W[K_i]\) by the monomial ideal \(K'\gO_{W[K_i]}\). Indeed
the normalized iterated blowup is \(W[K_i K']\) by the
universal property on dominant normal varieties and
Lemma~\ref{gl:calculus}. This is \(W[K']\) since \(K_i\)
is already invertible there.

We prepare each regular side separately. Call a generic
stratum the generic point of a component of an intersection
of boundary components, allowing the empty intersection.
Distinct generic strata can have the same incidence set.
In \(\mathbb A^3_{x,y,t}\) in characteristic different from
two, \(x,y,x-t^2+1\) give strict crossings with two triple
points on the same line \(x=y=0\). Blow up the closure of a
generic stratum \(\eta\) incident to at least two components,
all original, maximizing their number. In terms of the set
\(C\) of components at a generic stratum, the image \(R\)
of any generic stratum \(\rho\) on the new exceptional
divisor satisfies
\[
                C(R)=C(\eta)\cup
                 \{\text{strict transforms through }\rho
                    \text{ read downstairs}\}.
\]
Indeed the local charts of Lemma~\ref{eq:actual} give a
projective coordinate space over the centre, and a specified
proper subset of its coordinates vanishing cuts out a torus
in the corresponding coordinate subspace when the rest are
required nonzero. Thus \(R\) is an old generic stratum and,
over each such \(R\), the incidence set determines \(\rho\).

Inductively every generic stratum involving a created component
is determined by its incidence set. For a new one the formula
determines \(R\) by induction if a previous created component
occurs. Otherwise maximality forces equal codimension with
\(\eta\), hence \(R=\eta\). Off this exceptional divisor
nothing changes. Each step removes a member of the finite
list involving only original components and at least two of
them, adding none. The tower ends with all generic strata
determined by incidence. Every centre used at least two
boundary parameters.

List the final components by \(1,\ldots,m\). The cones of
incident coordinate vectors form a fan \(\Delta\) in
\(\mathbb Z^m\), since all subsets occur by generization.
Each coherent monomial ideal gives one relative support
function by its local minima, since exponents specialize to
the unique generic stratum of a given incidence and restrict
by inverting omitted variables. The normalized modification
has precisely the saturated dual charts of the subdivision.
Conversely every projective subdivision comes from such an
ideal. Here is a global choice without concavity across
different base cones. Clear denominators of all supporting
forms, writing the resulting height as \(\psi\), and take
an integer \(M\) larger than all absolute coefficients. For
each slope \(L\) over the coordinate cone on \(S\) use the
exponent vector
\[
              b_i=
         \begin{cases} L_i+M & i\in S,\\
                        3M & i\notin S .
         \end{cases}
\]
These give global products of divisor ideals. Their minimum
on the fan is \(\psi(x)+M\sum x_i\). Indeed, truncating \(x\)
to \(S\), the increase of \(\psi\) from this point to \(x\)
is at most \((M-1)\sum_{i\notin S}x_i\), by a slope active
there on the cone of \(x\). Thus the excess outside \(S\)
is strict. This proves realization by one ideal.

The old fan gives back the original model since any smaller
coordinate face at a point would invert a nonunit there.
On a subdivision all the localizations of the dual monoid
charts dominating the old points are obtained, by the same
normalization calculation as in Proposition~\ref{eq:ratioideal}.
Each cone occurs at a generic stratum. Indeed over the generic
stratum for the smallest old face containing it, setting its
positive characters to zero and inverting the others gives
a Laurent algebra over the residue field, so also gives
uniqueness. Thus regularity of model and fan are equivalent
by the log regular criterion. A star at the sum of the
primitive vectors of a regular face is the ordinary blowup
of the corresponding stratum closure, as its parameters give
exactly the ratios of Lemma~\ref{eq:actual}.

The two prepared models are \(W[K_i]\) by monomial composition.
Apply Theorem~\ref{eq:factorfan} on each to the subdivision
giving the common refinement above. The two chains meet on
the very same model. Adjoin the two preparation towers,
reversing as needed. All vertices are supported models by
Lemma~\ref{eq:rees}. The boundary ideal throughout can be
taken to be the actual extension of the initial ideal, also
on any further dominating local ring. A locally principal
subboundary uses just a subset of these parameters by unique
factorization, so all these centres remain permissible.
\end{proof}

The support restrictions matter. For \(B=\varnothing\) on
the plane and boundary \(xy=0\), the monomial blowup of
\((x,y)\) is no model over this pair. In three-space the same
centre is permissible for \(xy=0\) but fails for the smooth
boundary \(x+t^2=0\), since restriction gives the nonreduced
ideal \((y,t^2)\).

\subsection{The graded charts and the two kinds of quotient}

Return to Theorem~\ref{gl:wallchain}, with \(P=ID\) on \(Y\).
At a wall write \(W\) for its quotient, \(R_0\) for a stalk
there and \(A_l\) for its fractional weight modules after
stripping off \(t^l\). On any graded quotient let \(B_W\)
denote the contraction of the reduced invariant boundary ideal
of \(E\). Its zero set is the image of \(E\) by degree-zero
projection as in Theorem~\ref{gl:wallchain}. We use a finite
saturated affine refinement at each end from a finite
trivialization of the punctured line bundle. Thus each end
chart has a weight-one unit.

\begin{lemma}\ResultNode{Lemma}\label{eq:wallchart}
On a finite open cover of \(W\) there are a lattice
\(M=\mathbb Z^d\), the exponent monoid \(P_0\) of polynomial
coordinates and at most one Laurent coordinate, a surjective
weight \(w:M\to\mathbb Z\), \(L=\ker w\), and characters
\(\chi^m\in K^\times\). There are ordinary coordinates \(z\)
of weight zero. The graded affine algebra is obtained from
\(k[P_0,z]\), with monomials \(\chi^m t^{w(m)}\), by \'etale
base change on \(k[P_0\cap L,z]\). In particular
\[
                 A_l=(\chi^m:m\in P_0,\ w(m)=l).
\]
Some polynomial coordinates cut out the components of \(E\)
meeting the chart. Call the other polynomial indices \(V\).
Each \(j\in V\) has nonzero weight, even modulo the subgroup
of Laurent weights. If the Laurent coordinate has weight \(b\)
then \(b>0\) and all polynomial weights are in \([0,b)\).
\end{lemma}
\begin{proof}
Take a closed point of the quotient, with residue field \(F\),
and the unique closed orbit of its fibre. In algebraic terms,
in the fibre ring each nonzero homogeneous element which is
not a unit generates a proper homogeneous ideal, and the sum
of all proper homogeneous ideals is still proper by inspection
in degree zero. The quotient is a graded field, either \(F\)
or \(F[u,u^{-1}]\), \(\deg u=b>0\). This also proves uniqueness
after algebraic closure on the reduced orbit. Denote the orbit
ideal upstairs by \(H\). In the second case lift \(u\) and its
inverse homogeneously, inverting their product downstairs.
The orbit is smooth over \(k\) by perfection. Its conormal
module has a homogeneous basis over this graded field.
Include equations of the boundary components through the
orbit. Indeed each component is invariant by connectedness
of the split torus, its ideal is graded, and the conormal
classes of the equations span independent graded lines by
strict crossings. Lift their homogeneous generators in the
respective ideals. These generate along the orbit by Nakayama,
hence on a saturated neighbourhood by removing the closed
images of the invariant failure loci. Similarly discard the
other components. Lift the remaining basis homogeneously,
adjusting weights modulo \(b\) by powers of the unit when
present. Put the remaining lifts of weight zero among \(z\),
and all boundary lifts among the polynomial coordinates
regardless of weight.

For clarity, degreewise completion in this argument really
gives the completed quotient charts. The \(H\)-adic completion
is the power series ring in the conormal lifts over the
orbit ring. Lift \(F\) in degree zero by separability and use
the lifted Laurent unit. The assertion follows on associated
graded rings from the regular immersion of the smooth orbit.
For any fixed weight \(l\), the filtration by \((H^i)_l\)
on the weight module is cofinal with the filtration by
powers of the quotient maximal ideal \(\mathfrak m\).
Indeed the weight-zero part of the Rees algebra of \(H\)
is finitely generated, and weight \(l\) is finite over it
by the monomial argument in Lemma~\ref{gl:slices}. All
positive Rees degrees in weight zero have coefficients in
\(\mathfrak m\), giving one inclusion by counting factors in
large degree. The other follows from \(\mathfrak m\subset H\).
This applies equally to the polynomial chart at its orbit,
with coefficient field \(k\). Thus completion in degree zero
is just extension of coefficients to \(F\), and completion
in each weight is obtained by that same base change.

The monomials and ordinary coordinates are independent by
the displayed power series description. The quotient map
to the invariant polynomial chart is \'etale at our point
by the completed calculation and separability. In each
weight we have equality after base change at the quotient
stalk by faithful flatness. To spread simultaneously, use
the weights of finitely many algebra generators for surjectivity
and finite presentation for the kernel. All weights occur by
Theorem~\ref{gl:wallchain}, so the polynomial monoid realizes
both signs and \(w\) is onto. These neighbourhoods of closed
points give a finite subcover.
\end{proof}

In fact the quotient calculation below only requires an
injective formally unramified affine chart on
\(k[P_0\cap L,z]\), independence of all weight-zero Laurent
monomials with the ordinary variables, the above weight spans
and the boundary equations. In this case formal unramifiedness
makes the function field algebraic over the chart field,
so \(P_0\cap L\) spans \(L\) rationally and hence integrally
by translating any lattice element into the cone along an
interior lattice point. The target is normal, so the dominant
unramified map is \'etale by \cite{Stacks}, \stacks{0GS7},
Lemma 37.37.1. In either case for every saturated monoid
\(Q\subset L\) containing \(P_0\cap L\), adjoining
\(\chi^Q\) to \(R_0\) gives the actual base change of the
monoid algebra, inside \(K\), by flatness as above. If
\(Q\) is free with units, the nonunit basis characters at
a point are therefore part of a regular parameter system.
In particular membership of a character in that local ring
means exactly membership of the exponent in the corresponding
face localization of \(Q\).

Fix \(N'\ge N\) bounding all the absolute coordinate weights
on these finitely many charts and set
\[
 \Lambda=\{l:0<|l|\le N'\},\qquad
 A_\Lambda=\prod_{l\in\Lambda}A_l,\qquad
 X_t=W[A_\Lambda],\qquad D_t=B_W A_\Lambda\gO_{X_t}.
\]
This is the common weighted model of one wall. The product
is an actual ideal by weight zero. For a chamber quotient
\(C\) perform the analogous construction using its own
weight modules and boundary contraction, with weights
\(0<|l|<N\). Denote the resulting pair by
\((C',D')\). The chamber choice is made once on the chamber
itself. Its ideal is independent of which wall we use to
describe it. One may use any common period of the homogeneous
units on its charts. Indeed shifting a weight by a multiple of
the period changes its fractional module by a principal
factor. Thus the blowup principalizes
all weight modules and has the same universal property
among dominant normal schemes for any such period.
The boundary contributions of the pairs of opposite weights
also only depend on the residue classes, so their reduced
union is unchanged.

\begin{lemma}\ResultNode{Lemma}\label{eq:splitwall}
The two kinds of pairs just constructed are log regular.
Here is the local description in either case.
For the wall use \(P_*=P_0\). On a chamber of sign
\(s=\pm1\), invert a wall monomial of exponent \(a\) and
weight \(sN\) and put \(P_*=P_0+\mathbb Za\).
Choose \(g_l\in P_*\) giving local generators of the respective
weight modules after blowup. In the chamber case use
\(g_0=0\) and translate generators by multiples of \(a\) when
necessary. The actual local ring is a localization of
\[
 R_0[\chi^{Q+\sum_{j\in U}\mathbb N q_j}],\qquad
 Q^{\rm gp}=\{m\in L:m_j=0\ (j\in U)\}.
\]
Here \(Q\) is saturated, \(U\subseteq V\), and
\(q_j=e_j-g_{w(e_j)}\) for \(j\in U\), with
\((q_j)_i=\delta_{ij}\) on \(U\). The free characters
\(\chi^{q_j}\) are nonunits. A cofinal character of \(Q\)
gives the boundary up to radical, with all invertible
characters accounted for by its units. For every \(j\in V\)
and \(m\in P_*\) with \(w(m)=w(e_j)\), every form
nonnegative on \(Q\) and zero on the free generators satisfies
\[
                           v(m-e_j)\ge0 .
\]
\end{lemma}
\begin{proof}
The indicated chamber charts cover by the weight spans and
Theorem~\ref{gl:wallchain}. After inversion the quotient
monoid and the weight modules use precisely \(P_*\), by
taking degrees. Contraction of the boundary is generated by
weight-zero monomials with strictly positive exponent on
each noninverted boundary index, by multiplying the boundary
equation by the opposite weight module. The normalized
blowup chart has monoid \(H\) obtained by saturating
\[
        (P_*\cap L)+
          \sum_{l,\ m\in P_*,\ w(m)=l}\mathbb N(m-g_l)
\]
and inverting all characters that are units at the point.
Here \(l\) runs through the chosen finite list. This follows
from the ordinary ratio charts and the \'etale calculation.
For the chamber it gives the same comparisons in every
weight by periodicity.

For any noninverted \(j\in V\) compare \(e_j\) with its
chosen generator. More generally one may use
\(q_j=e_j-u_j-g_l\) with \(u_j\) supported in inverted
or Laurent coordinates and \(w(u_j)+l=w(e_j)\). Include
\(j\) in \(U\) just when this comparison in \(H\) is a
nonunit. Inverted variables always give units. No chosen
generator contains a positive amount of any \(j\in U\).
Otherwise replacing one occurrence by \(u_j+g_l\) gives
the reverse comparison in \(H\). It follows that every
generator of \(H\) before saturation has nonnegative
\(U\)-coordinates and remains there after subtraction of
\(\sum_{j\in U}m_jq_j\) from a generator of exponent \(m\),
by the same substitutions. Saturation preserves this, and
inverting units does also, since a sum with a nonunit
summand cannot be a unit. This proves the direct sum with
\(Q\) the zero-\(U\) part. Its group assertion follows since
\(P_0\cap L\) generates \(L\). Each \(m-e_j\) of the
statement is the difference of a nonnegative comparison
and either a unit or \(q_j\), proving the inequality.

To check the precise boundary, put \(g=\sum_l g_l\) for
the symmetric product. Its extension is generated by
\(\chi^g\). In each invariant generator of the boundary
contraction, strip the free part by the substitutions.
The resulting character still belongs to the contraction
since its noninverted boundary exponents remain positive,
and it divides the old generator. Such generators exist
since both weight signs occur. Thus the product ideal is
generated by \(\chi^{h+g}\) with \(h+g\in Q\) for the
resulting exponents \(h\). Fix any one of them.
For each noninverted \(j\in V\setminus U\) the
comparison is a unit. Some positive multiple of \(h+g\),
adjusted by these units, is strictly positive in every
noninverted polynomial coordinate outside \(U\). Indeed take
separate copies of \(g\) and replace the corresponding \(g_l\)
by \(e_j-u_j\) in each, using \(g_0=0\) for the zero residue
and taking \(u_j\) to include the period adjustment.
This adjusted exponent is cofinal in \(Q\), since large multiples
minus any given element of \(Q\) then belong to \(P_*\cap L\)
with zero free part. Thus every \(h+g\) is cofinal, as the
adjustment was by units. Any two such characters divide
powers of each other, so each defines the boundary up to radical.
Removing the free polynomial factor leaves the regular
stratum variables, including parameters on the localized
torus of units, by the same \'etale chart calculation.
This gives log regularity.
\end{proof}

Apply Corollary~\ref{eq:arbitrary} to \((C',D')\) and denote
the regular pair with reduced pulled boundary by
\((X_0,D_0)\). The choice is intrinsic to the chamber.
Everywhere above a chamber point where the graded boundary
is absent, weight one is locally invertible upstairs. In
particular the quotient locally has an invertible weight-one
generator on a saturated chart. Indeed at the closed orbit
take nonvanishing homogeneous elements of opposite weights
one and minus one and invert their product. In this case
the weight products are units and the quotient is regular
with strict crossings, by the Laurent product description.
This applies on the whole of either end, with the boundary
retained there. Thus the two end resolutions are exactly
\(X\) and \(Y\). Both kinds of quotient modifications are
models over \((Y,V(P))\) by Lemma~\ref{eq:rees} and
Theorem~\ref{gl:wallchain}. The image of the marking from
\(D\) belongs to the contracted boundary on each, since it
is pulled back from the base.

In each wall chart the last monomial resolution on \(C'\)
alters only the boundary monoid \(Q\), by the ratio
description. The free coordinates remain unchanged and
nonunit at points dominating the given point. The new
boundary monoid is free with units, and the inequalities
of Lemma~\ref{eq:splitwall} persist by restriction of orders.
This justifies using the same resolution on both incident
walls even though their coordinates can differ.

\subsection{Principalization with prescribed free coordinates}

In a regular pair with strict crossings, use boundary
parameters \(x_i\) and other parameters \(y_j\). The next
construction works in all presentations at once. This is
needed because the graded charts can yield quite different
free coordinates at the same point.

\begin{proposition}\ResultNode{Proposition}\label{eq:freeprinc}
Suppose a nonzero ideal \(I'\) locally has the form
\[
              I'=A_0+\sum_j A_jy_j
\]
with boundary-monomial coefficients, possibly zero. There is
a finite tower of permissible blowups making its total transform
principal and boundary monomial. At a step with centre \(C_0\)
replace the boundary ideal \(\pi\) by the extension of
\(\pi C_0\). Every centre is supported in \(V(\pi I')\).
At each of its points in every current presentation it is
generated either by two boundary parameters or by all \(y_j\)
with \(A_j=H=\sum_{j\ge0}A_j\), optionally with one boundary
parameter. In the latter alternative \(H\) is principal and
\(I'\subseteq C_0H\).
\end{proposition}
\begin{proof}
The smallest boundary-monomial ideal containing \(I'\) is
\(H\), by comparison of constant and linear terms in the
completed parameters. All exponent ideals have finite
generating sets. These equations spread on smooth charts,
with parameters becoming units omitted or absorbed into
the constant part. Thus the hull \(H\) is coherent.

First principalize a sum of two invertible monomial ideals.
Write \(\delta_i\) for the difference of their orders on
each irreducible boundary component. Blow up an irreducible
component of the intersection of two divisors of opposite
sign maximizing the descendingly sorted pair of absolute
differences lexicographically. The exceptional difference is
\(\delta_i+\delta_j\), and the two strict transforms no
longer meet over the centre. A new opposite pair involving
the exceptional has smaller weight. Indeed its other member
previously paired with the summand whose sign survived, of
strictly larger magnitude. Intersections of other strict
transforms gain no components, since their part on the
exceptional has an extra equation in the charts of
Lemma~\ref{eq:actual}. The maximal pair and its finite
number of intersection components decrease. At termination
the generators are comparable everywhere. Iteration works
for finite sums. For an arbitrary monomial ideal take a
finite cover and extend each local sum separately by using
the same products of global divisor ideals. Principalize
this finite list successively. This applies to \(H\), whose
formation commutes with these blowups since they change only
boundary parameters.

Now suppose \(H=(h)\), \(I'\ne H\). At least one free
coefficient equals \(H\). Call such variables active,
relabel them \(y_1,\ldots,y_\rho\), and put
\[
  J=I'/h=(y_1,\ldots,y_\rho)+B_0+\sum_{j>\rho}B_jy_j,
             \qquad B'=B_0+\sum_{j>\rho}B_j .
\]
The remaining coefficients are proper. The active rank
\(\rho\) is intrinsic by taking codimension on the smallest
boundary stratum. So is the entire residual ideal \(B'\).
Indeed adjoin to \(J\) the \((\rho+1)\)-minors of the
differentials of its elements in
\(\Omega^1(\log\pi)\otimes\gO/J\), lifted to the ring.
Here the logarithmic poles are on the reduced boundary.
The resulting ideal is \((y_1,\ldots,y_\rho)+B'\).
Every minor has a residual row, and using the \(\rho\)
active rows with the column of \(dy_j\) recovers each
coefficient of \(y_j\). The boundary monomials in this ideal
generate exactly \(B'\), by setting the active parameters
to zero in the completion. In particular \(hB'\) is also
intrinsic, in every characteristic.

Suppose the active rank is at least \(r\) wherever \(I'\ne H\).
The locus \(Z_r\) of equality there is closed. Locally at its
points it is \(V(y_1,\ldots,y_r,B')\), since a residual
coefficient becoming a unit either supplies a new active
variable or makes \(J\) the unit ideal. Points with larger
rank or unit \(J\) have neighbourhoods avoiding it.
Any component generically outside the boundary has \(B'=0\)
at all its points by the monomial description. It is locally
\(V(y_1,\ldots,y_r)\), disjoint from the other components.
Blowing it up makes the transform monomial above it, with
these centre equations in every presentation. After removing
all such components, principalize the remaining nonzero
\(B'\)'s on a finite cover of \(Z_r\) by the boundary-pair
method. Wherever rank \(r\) remains, the residual ideal is
the pullback, since no coefficient became a unit. There is
no requirement to extend it by one outside \(Z_r\).

Now \(B'=(x^\alpha)\), \(\alpha\ne0\), on \(Z_r\).
Its components are locally
\[
             V(x_i,y_1,\ldots,y_r),\qquad \alpha_i>0.
\]
Each is regular, with index \(i\) specified by the unique
boundary divisor containing it. These equations hold in
every presentation. Conversely, for any centre of this form
satisfying \(I'\subseteq C_0H\), reduction modulo the centre
forces \(\alpha_i>0\), since an inactive free parameter
cannot kill a nonzero monomial there. Thus the following
descent applies to every such choice.

At a generic point of \(Z_r\) there is one boundary parameter
and the active variables exhaust the others. Conversely this
count forces genericity by the displayed equations. Here
\(I'=x^a(y_1,\ldots,y_r,x^n)\) with \(n>0\), the difference
of least total degrees of the residual and hull coefficients
in every presentation. A free-pivot chart makes the transform
principal monomial. In the \(x\)-chart we obtain
\[
          x^{a+1}(y_1/x,\ldots,y_r/x,x^{n-1}).
\]
At an arbitrary point of the centre this same chart divides
each residual coefficient by \(x_i\), subtracting one from
\(\alpha_i\). The rank bound persists and the residual stays
principal wherever rank \(r\) remains. The components there
come from the other strict transforms and at most one over
the selected component, given by the exceptional parameter
and all the active ratios. Its generic order is at most
\(n-1\), and it disappears for \(n=1\). Consequently the
sum of the residual orders over generic points strictly drops
whenever the centre contains one of them. This empties \(Z_r\).
All equations are of the asserted form and the transforms
retain presentations of the same kind. Run these rounds
from \(r=0\) through the dimension bound. No nonmonomial
point can remain.
\end{proof}

\subsection{The inequalities retained along a chamber tower}

We describe a stalk \(R\) on a chamber resolution over \(R_0\).
Choose a basis \(b_t\) of \(L\) partitioned into boundary
indices \(B\), free indices \(U\subseteq V\) and unit indices
\(E'\), with dual forms \(\lambda_t\), extended integrally
to \(M\) using a vector of weight one. We require
\[
 \begin{split}
 Q_R&=\{m\in L:\lambda_t(m)\ge0\quad(t\in B\cup U)\}
                   \supseteq P_0\cap L,\\
 R&=(R_0[\chi^{Q_R}])_{\mathfrak p},\qquad
 \lambda_j(m)=m_j\quad(j\in U,\ m\in L).
 \end{split}
\]
The characters \(x_i=\chi^{b_i}\), \(i\in B\), and
\(y_j=\chi^{b_j}\), \(j\in U\), are nonunit, the former
giving exactly the boundary. They are part of a parameter
system and \(\chi^m\in R\) for \(m\in L\) exactly when
\(m\in Q_R\) by the chart calculation. Call exponents
vanishing on \(U\) marked. Take a marked \(\kappa\)
of weight \(N\) with \(A_{sN}R=(\chi^{s\kappa})\) and put
\[
       \nu_i(m)=\lambda_i(m-w(m)\kappa/N),\quad i\in B.
\]
We keep the following two requirements.
\begin{enumerate}
\item For \emph{every} \(j\in V\) and \(m\in P_0\) of weight
\(w(e_j)\), we have \(\nu(m)\ge\nu(e_j)\) componentwise.
\item On \(P_0\) the boundary and free forms of
\(Nm-w(m)\kappa\) are nonnegative. They vanish simultaneously
for some \(m\in P_0\) with \(s w(m)>0\).
\end{enumerate}

Initially these data are provided by Lemma~\ref{eq:splitwall}
and the monomial chamber resolution. Use its free generators
and a splitting of the remaining monoid into an orthant and
its units. Take \(\kappa=sa\) for the inverted monomial,
marked since its variables were inverted. The corrected
vectors \(Nm-w(m)\kappa\) are in \(P_*\cap L\), and \(a\)
itself gives simultaneous vanishing. Even one coordinate
of \(a\) of the correct weight sign suffices as witness
since both signs of the inverted variables are available.
These arguments also apply with a supplied split monoid
chart satisfying the same membership, order and generator
conditions.

\begin{theorem}\ResultNode{Theorem}\label{eq:walllevels}
There is a finite permissible tower from each chamber
resolution, retaining these data at all points for the
selected wall charts, and with all centres over \(V(ID)\).
In the last model every nonempty \(S\subseteq\Lambda\)
has a marked \(g\in P_0\) with \(w(g)\in S\) satisfying
\[
      \nu(g)\le\nu(m)\qquad(m\in P_0,\ w(m)\in S).
\]
\end{theorem}
\begin{proof}
Proceed in decreasing order of \(|S|\), retaining each
completed prefix of the tower. At the start of each size
let \(\mathcal J=A_{sN}\gO\). For a local fractional
generator \(u\) set
\[
       W_a=\{f\in K:f^N/u^{sa}\in\gO\},\qquad a\in\mathbb Z .
\]
This is intrinsic and invertible. The required prime orders
are the ceilings of \(sa\,\operatorname{ord}(u)/N\), on a
regular scheme. In a chart take marked exponents \(c(a)\)
of weight \(a\) with \(0\le\nu_i(c(a))<1\), first removing
free coordinates by the free basis, then subtracting
boundary floors. Choose once for each residue and extend by
\(c(a+N)=c(a)+\kappa\). Then \(W_a=(\chi^{c(a)})\) since
\(\chi^{Nc(a)-a\kappa}\) has boundary orders in \([0,N)\)
and no other prime orders. The coherent ideals
\[
 I_{S,a}=\Big(\sum_{l\in S} A_l W_{a-l}: W_a\Big)
   =\big(\chi^{m+c(a-w(m))-c(a)}:m\in P_0,\ w(m)\in S\big)
\]
have free exponents \(m_j\) and boundary exponents
\(\lceil\nu_i(m)-\nu_i(c(a))\rceil\ge0\), by integrality.
In particular the fractional colon is an ideal in the ring.

These presentations reduce to those of
Proposition~\ref{eq:freeprinc}. If \(m_j>0\) for \(j\in U\)
and \(w(e_j)\in S\), the generator from \(e_j\) divides
that of \(m\). Otherwise apply the completed larger-set
assertion to \(S\cup\{w(e_j)\}\). If its marked minimum
has weight in \(S\) it gives a pure boundary divisor of the
generator. If its weight is \(w(e_j)\), requirement 1 forces
equality of its boundary forms with those of \(e_j\).
Replace one \(e_j\) in \(m\) by this minimum. Weight and
boundary orders are unchanged while free degree decreases.
Induction gives the claimed presentations.

Principalize the finitely many \(I_{S,a}\), \(0\le a<N\),
for all \(S\) of this size. We verify stability for the
actual centres, using total transforms of all the modules
chosen at this size. For a coordinate centre with index
set \(T\subseteq B\cup U\) we need
\[
           \sum_{t\in T}\lambda_t(m-e_j)\ge0
       \quad(j\in T\cap U,\quad w(m)=w(e_j),\quad m\in P_0).
       \tag{*}
\]
For two boundary coordinates this is vacuous. Otherwise
write the current coefficient ideal \(\chi^h J'\) with
marked principal hull \((\chi^h)\). By
Proposition~\ref{eq:freeprinc} the centre contains \(J'\)
and \(y_j\in J'\) for each selected free index. A generating
monomial dividing \(\chi^h y_j\) must have free part
exactly \(y_j\), since a marked divisor would give a unit
in \(J'\), and its boundary exponents must be those of \(h\).
In its original exponent replace \(e_j\) by \(m\). This
retains the weight and the coefficient correction. Dividing
by \(\chi^h\) gives a member of \(J'\), hence of the centre.
Summing its orders at the selected coordinates gives at
least one, which is precisely \((*)\).

For any centre satisfying \((*)\), use a pivot \(p\in T\).
Replace \(b_t\) by \(b_t-b_p\) for \(t\in T\setminus\{p\}\)
and keep the other basis vectors. The sole changed dual
form is \(\lambda'_p=\sum_{t\in T}\lambda_t\). Make the
pivot a boundary index and move all ratios becoming units
to the unit list. These give exactly the new localized
algebra by Lemma~\ref{eq:actual}, and the new boundary is
the transform of the old one times the centre. Retain
\(\kappa\), the generator of \(A_{sN}\) and the vanishing
witness. Requirement 2 persists by addition. Requirement 1
for the exceptional order is \((*)\) for a selected free
variable and immediate for all others. This basis update even
works for \(N=0\) if one writes requirement 1 with
\(\lambda_i(m-e_j)\ge0\) and keeps requirement 2 in its
undivided form.

More generally under domination by any such chart with
\(U'\subseteq U\), \(\kappa\) can be retained since the two
generators differ by a character unit. Each old comparison
of a marked minimum \(g\) with \(m\) is membership of
\(\chi^{N(m-g)-w(m-g)\kappa}\) in the old ring, so it persists.
Likewise the same \(c(a)\) stay marked, with nonnegative
boundary forms periodic modulo \(N\), by transporting
\(\chi^{Nc(a)-a\kappa}\) and the periodic character units.
The upper bound one need no longer hold. The old coefficient
monomials remain in the ring with free exponents restricted
to \(U'\), so the linear presentations persist too.

After principalization apply the boundary-pair procedure to
\[
             \sum_{0\le a<N} I_{S,a}^N\,W_a^N\mathcal J^{-sa}
\]
for each \(S\) of this size.
The factors are the transported modules, so each summand
is principal and boundary monomial. Locally it is generated
by the \(g^N\chi^{Nc(a)-a\kappa}\), \(g\in I_{S,a}\), since
one \(g\) already generates. Choose a summand generating
the sum and one of the original monomials generating its
coefficient ideal. Its exponent comes from a marked \(g\)
since the ideal is boundary monomial. Write \(a_0\) for
its residue index. Divisibility gives, for every \(m\) of
weight in \(S\) and every residue \(b\),
\[
     \nu(g)+\nu(c(a_0-w(g)))
                  \le \nu(m)+\nu(c(b-w(m))).
\]
Choose \(b\) making the two coefficient arguments congruent.
Their orders cancel. This proves the selection for arbitrary
marked coefficient families with nonnegative periodic
orders whenever the individual ideals and this sum have
the stated principality. Even for these families the displayed
monomial spans have common denominators, obtained by clearing
the boundary orders \(\lceil\nu_i(c(a))\rceil\).

The boundary, all modules and all centre ideals are units off
\(V(ID)\) by Theorem~\ref{gl:wallchain} and the support
condition of Proposition~\ref{eq:freeprinc}. There are only finitely many ideals to principalize. The descent on cardinalities reaches the
singletons without altering any preceding centre.
\end{proof}

\subsection{Identification at the last stage}

\begin{proposition}\ResultNode{Proposition}\label{eq:singletons}
In the above local basis, the singleton minimum conditions of
Theorem~\ref{eq:walllevels} are equivalent to principality
of \(A_\Lambda R\) by a boundary monomial, and also to
domination of a stalk \(R_t\) of \(X_t\) with
\(\sqrt{\pi R}\subseteq\sqrt{D_tR}\), where \(\pi\) is
the current boundary. In this case the radicals agree at
every such comparison. Also \(R\) is a localization of
\(R_t\) with at most \(\operatorname{rank}L-|U|\) ratios
of \(D_t\)-boundary monomials adjoined, with one denominator
from \(R_0\). Only the coordinate weight bound is needed
here, independently of \(N'\ge N\).
\end{proposition}
\begin{proof}
For singleton minima \(g_l\), the character \(\chi^{m-g_l}\)
is in \(R\) whenever \(m\in P_0\), \(w(m)=l\), since its
free exponents are \(m_j\). Thus \(A_\Lambda R\) is generated
by \(\chi^\delta\), \(\delta=\sum_l g_l\), which is marked.
Conversely if a boundary monomial generates, some monomial
product generates. Its free entries vanish and are sums of
nonnegative entries, so each factor is marked. Replacing
one factor at a time proves minimality in its weight.

Whenever the product is principal the spectrum lifts to
the normalized blowup, by the ratio charts and normality.
This works on any dominating normal local model. At any
dominated stalk \(R_t\) the same \(\chi^\delta\) generates,
since domination reflects units. Put \(g_0=0\), let \(b_0\)
count the boundary indices of \(P_0\) and set
\[
       \theta=\delta+\sum_{k\ \mathrm{boundary}}
                          (e_k+g_{-w(e_k)})\in P_0\cap L .
\]
At \(R_t\), \(D_t\) has the radical of \(\chi^\theta\).
Indeed its generators there are \(\chi^{h+\delta}\) with
\(h\) invariant and positive at every boundary index.
The displayed monomial occurs, and
\(\theta\le(b_0+1)(h+\delta)\) in polynomial coordinates,
giving divisibility already on the wall.

For every \(j\in V\), \(q_j=e_j-g_{w(e_j)}\) gives an
element of \(R_t\) by replacing one factor. Requirement 1
and minimality give zero boundary orders, so these elements
are units for \(j\notin U\) by domination. For
\(m=b_t,\ t\in B\cup E'\), subtract \(\sum_{j\in V}m_jq_j\).
This only changes the character by a unit of \(R_t\).
The remaining polynomial support is contained in that of
\(\theta\), so for a common large \(n\) both
\(\chi^{n\theta\pm m}\) belong to \(R_t\). They divide
\(\chi^{2n\theta}\) there. Thus adjoining the indicated
\(\chi^m\) uses boundary ratios with denominator
\(\chi^{n\theta}\in R_0\). For these numerators with plus
sign the least \(n\ge0\) is the maximum of zero and the
ceilings of
\[
               \frac{-\operatorname{ord}_H(\chi^m)}
                         {\operatorname{ord}_H(\chi^\theta)}
\]
over the indicated \(m\) and prime divisors \(H\) through the
point with positive denominator, by normality. At the other
divisors the numerators have order zero by the two signs.
For both signs take absolute values in the numerator.

Localizing at the contracted maximal ideal now supplies
also all free basis characters since \(b_j-q_j\) uses
only unit basis vectors. Thus we recover \(R\). Every
boundary order of \(\theta\) is positive by using
\(m=b_i\) with the minus sign. It is marked, so the two
boundary radicals agree. Conversely domination with the
indicated inclusion makes the product principal and
\(\sqrt{\pi R}\subseteq\sqrt{D_tR}\subseteq
\sqrt{A_\Lambda R}\), hence supplies a boundary generator.
\end{proof}

\begin{lemma}\ResultNode{Lemma}\label{eq:bound}
The largest open of the weighted model admitting a map over
the wall to the chamber of sign \(s\) is the invertibility
locus of \(A_{sN}\). In particular \(N'\ge N\) gives both
maps on the whole model.
\end{lemma}
\begin{proof}
Use the chamber presentation in Theorem~\ref{gl:wallchain}.
A local generator may be chosen among the original generators.
Ratios then belong to the local ring, as does the normalization
of their algebra. This gives the map there, which spreads by
finite type and glues uniquely by separatedness. The converse
is the tautological invertibility upstairs. Each factor of
the symmetric product is invertible by Lemma~\ref{gl:calculus}
after locally clearing denominators.
\end{proof}

\begin{theorem}[Weak factorization]\ResultNode{Weak factorization}\label{eq:weak}
Let \(Y\) be regular, separated and of finite type over a
perfect field of positive characteristic. Suppose the ordinary
blowup \(X\to Y\) of a coherent ideal \(I\) is birational
and \(X\) is regular. Allow any closed set \(Z\) with strict
normal crossings on \(Y\) and strict normal crossings inverse
image on \(X\), including \(Z=\varnothing\). There is a finite
chain over \(Y\) from \(X\) to \(Y\) through regular schemes,
each one ordinary blowup of \(Y\) with centre supported in
\(V(I)\cup Z\). Each step in one direction is an ordinary
blowup of a regular closed subscheme over this set, permissible
for the pulled boundary from \(Z\), which has strict normal
crossings throughout.
\end{theorem}
\begin{proof}
In the integral case take \(D\) the reduced ideal of \(Z\).
The support of \(ID\) is the asserted union. Apply
Proposition~\ref{gl:cobordism} and Theorem~\ref{gl:wallchain}
and use the fixed resolution of each chamber constructed
above. For each wall, run Theorem~\ref{eq:walllevels} from
the two resolutions separately, obtaining \(X_n\) on each
side. These towers consist of regular models by
Lemmas~\ref{eq:rees} and~\ref{eq:actual}. We have maps
\[
                       X_n\longrightarrow X_t
                          \longrightarrow C\longrightarrow W
\]
by Proposition~\ref{eq:singletons} and Lemma~\ref{eq:bound}.
All required extensions of rational maps follow from the
local ring inclusions by spreading finite sets of generators
as in that lemma.

Write \(Z_0=B_W A_\Lambda\). Every centre of the tower
lies over \(V(Z_0)\). Indeed for \emph{any} ideal on the
wall whose unit locus upstairs makes \(D_t\) a unit, a point
of a centre over its unit locus would lift through the remaining
proper birational tower. The final boundary there would be
nonunit by the exceptional factor, contrary to
Proposition~\ref{eq:singletons}. This applies to \(Z_0\).
The initial chamber modification is also supported there,
since where \(B_W\) is a unit the graded wall boundary is
empty, hence so is the chamber boundary above it. Thus
\(X_n=C[H]\) with \(H\) a unit off \(V(Z_0)\) by composition.
We have
\[
                    X_n=X_t[H\gO_{X_t}].
\]
Both maps follow by invertibility and normality, and they
are inverse by separatedness. This last ideal is a unit
off \(D_t\).

We may therefore use Theorem~\ref{eq:walltoric} on the
two last stages over the same \(X_t\). The local ratios and
boundary equality are exactly Proposition~\ref{eq:singletons}.
The marking from \(D\) is supported in the current boundary
of every tower, so permissibility for this marking follows
as in Theorem~\ref{eq:walltoric}. Adjoin the two towers with
one reversed and concatenate across all walls. The end
chambers were unchanged. Lemma~\ref{eq:actual} identifies
all steps as ordinary blowups with the asserted support and
affine parameter equations.

The finitely many components of a regular Noetherian scheme
are disjoint open and closed. Birationality makes \(I\)
nonzero on each, since otherwise the generic fibre there
would be empty. Apply the integral result separately and
advance one component at a time, taking the unit centre
elsewhere. All vertex presentations glue over the open and
closed components. The maps to \(Y\) are proper. Properness
over the field follows whenever \(Y\) is proper.
\end{proof}

\subsection{The precise tests on the weight product}

Two features of the proof can be separated in dimension
three and below. In the local examples the wall ring is the
invariant monoid algebra localized at the vertex and the
characters are written with indices starting at zero.

\begin{example}\ResultNode{Example}\label{eq:minexamples}
For \(r=2h+1,\ h\ge1\), take weights
\((r,1,h+1,-1)\), \(N=N'=r,\ s=1,\ \kappa=e_0\).
Use \(\chi^m=X^{m_0}Y^{m_1}Z^{m_2}\) and all coordinates
as boundary. Prescribe orders
\[
 \nu=\frac1r
 \begin{pmatrix}
 0&1&h+1&r-1\\
 0&2&1&2r-2\\
 0&0&0&r
 \end{pmatrix}.
\]
These are integral of determinant \(-1\) on the kernel basis
\(e_0+r e_3,e_1+e_3,e_2+(h+1)e_3\). Localize the polynomial
algebra of the dual characters at the origin, with all axes
marked as boundary. The orders are nonnegative, and \(e_0\)
has order zero and generates at weight \(r\). Minima at
\(-i\) for \(1\le i\le r\) are \(ie_3\) since \(m_3\ge i\).
At \(1\le l<r\) use \(le_1\) through \(h\), then
\(e_2+(l-h-1)e_1\). These realize simultaneously the least
nonnegative residues of \(l,2l\) modulo \(r\) in the first
two rows of \(r\nu\), with last entry zero. Yet the minima
at \(1,h+1\) are incomparable. All singletons can pass while
the two-element test fails.

For a different loss take \((1,1,-1)\), \(N=N'=s=1\),
\(\kappa=e_0,\ \chi^m=X^{m_0}Y^{m_1}\), with no initial
boundary coordinates. The product is \((X,Y)\) and the
weighted ring at the origin of its first chart is
\(R_t=k[X,H]_{(X,H)}\), \(H=Y/X\), with boundary \(X\).
The basis \(X,H\) with \(H\) free at index 1 gives
\(\nu(m)=m_2\) and marked minima \(e_0,e_2\). Make both
\(H,X\) free at indices 1 and 2, leaving empty boundary.
The requirements still hold with free forms \(m_1,m_2\).
The product is principal and the radical inclusion in
Proposition~\ref{eq:singletons} holds in reverse, yet weight
\(-1\) has no marked exponent.

Finally let \(Z=Y/X^n,\ n\ge2\), and localize \(k[X,Z]\)
at the origin with both axes boundary. The forms are now
\(((n-1)m_1+m_2,m_1)\) with no free indices. They give
the parameter orders on the kernel and both vanish on
\(e_0\). The same choices \(e_0,e_2\) attain even the
two-element minimum test, in the sense that their orders
are comparable. Only requirement 1 fails, at the original
index 1 outside the free set. The pulled boundary \(X\)
misses \(Z\). Also ratios of boundary monomials from \(R_t\)
regular here already belong to \(R_t\), since each is a
unit of \(R_t\) times a power of \(X\). They cannot supply
\(H/X=X^{n-2}Z\). Both conclusions therefore need the
inequality on original variables.
\end{example}

\begin{proposition}\ResultNode{Proposition}\label{eq:wallsharp}
For every coprime \(2\le u<v\) there is one graded wall with
\(N=uv\) and fixed chamber resolutions for which the weighted
models with \(N'\ge v\) are all regular with strict crossings.
They dominate both chambers exactly for \(N'\ge uv\).
\end{proposition}
\begin{proof}
Use \(k[x,y,z]\) with weights \(u,v,-1\), boundary \(xyz\)
and \(t=z^{-1}\). The quotient is the plane on
\(X=xz^u,\ Y=yz^v\) and take \(V(XY)\) as the allowed
support on this base. The two graded opens are \(D(z)\)
and \(D(x)\cup D(y)\), with weight \(-N\) or \(N\)
units \(z^N,x^v,y^u\) respectively. The weight modules are
\[
                 A_l=(X^iY^j:i,j\ge0,\ ui+vj\ge l).
\]
Their negative members are units, and all are units off
the origin. The negative quotient is the plane. The positive
one is its normalized blowup of \(A_N\). Indeed the extremes
\(X^v,Y^u\) give the vertex charts, since when \(0\le j\le u\)
the \(u\)-th power of a generator is divisible by
\((X^v)^{u-j}(Y^u)^j\). Saturation gives respectively
\(j\ge0,\ ui+vj\ge0\) and \(i\ge0,\ ui+vj\ge0\), precisely
the invariant rings on the two graded charts. The wall
contraction is \((XY)\), and off \(xyz=0\) there is a
weight-one unit. Thus the constructions of
Lemma~\ref{eq:splitwall} apply with the chamber choices
independent of \(N'\). In particular the toric chart
conditions for either chamber hold also for any other wall
describing that chamber, by the intrinsic period construction.
Neither this argument nor the invariant monoids require
separability of the finite stabilizers.

Compute the complete subdivision for \(A_\Lambda\) by
the Newton charts of \cite[Proposition 5.1]{eqGT}, saturated
as above. Run the Stern--Brocot search for \(u/v\) from
\(0/1,1/0\) by inserting the mediant, retaining the interval
containing the target and stopping at equality
\cite[\S3.1]{eqZwart}. Adjacent vectors have determinant
of absolute value one, so a strictly intermediate primitive
vector is a positive integral combination of the two. The
sum of coefficients for the target decreases by subtraction,
proving termination.

For a primitive positive \((a,b)\) put
\[
 H(a,b)=\max\{ui+vj:i,j\ge0\text{ integral},\ ai+bj<ab\}.
\]
The interior rays are precisely the visited columns with
\(H(a,b)<N'\). In fact a compact edge normal to \((a,b)\)
for \(A_l\) contains consecutive lattice points
\((r+b,s),(r,s+a)\). They still satisfy the defining
inequality of \(A_l\), so testing translated points below
the edge gives
\[
                 H(a,b)<l-ur-vs\le\min(ub,va).
\]
Conversely \(l=H(a,b)+1\) works with \(r=s=0\) whenever
\(H(a,b)<\min(ub,va)\). Products add minimizing faces.
The latter test requires for every point of the triangle
\[
                 j/(b-i)<u/v<(a-j)/i .
\]
The extreme lower and upper bounds are precisely the two
parents of \(a/b\) in the search for that fraction. All
lower fractions have denominator at most \(b\), and the
upper ones numerator at most \(a\). No fraction strictly
between a parent and \(a/b\) meets the corresponding bound
by the positive combination property. The parents
\(r/s,t/w\) themselves occur using \((b-s,r)\) and
\((w,a-t)\), including the infinite endpoint. This selects
exactly the columns in the search through the target.

Both entries increase weakly, hence these open triangles
are nested. We retain an initial segment, giving regular
cones and strict crossings, since on the dual basis charts
\(XY\) has both coordinate factors. The positive chamber
requires the ray \((u,v)\), since its two extreme monomials
are unique minimizers on opposite sides and no generator can
work across it. Here \(H(u,v)=uv-1\), realized by choosing
\(0\le i<v\) with \(ui\equiv-1\bmod v\) and taking
\(j=(uv-1-ui)/v\). This proves sharpness.

For \(v=u+1\) the columns after \((1,1)\) are
\((j,j+1)\), \(1\le j\le u\), with
\(H=j(u+1)-1\), since the lattice points of the triangle
have coordinate sum at most \(j\) and second coordinate
at most \(j-1\), attained together. Put
\(m=\min(u,\lfloor N'/(u+1)\rfloor)\).
Between \((1,1)\) and \((m,m+1)\) take \(s=Y/X\),
\(h=X^{m+1}/Y^m\), giving \(X=s^m h,\ Y=s^{m+1}h\).
Substitution in \(X^{u+1-i}Y^i,\ 0\le i<u\), and \(Y^u\)
gives
\[
           A_N\gO=s^{m(u+1)}h^u(h,s^{u-m}).
\]
At \(u=3,\ N'=4\) this is \(s^4 h^3(h,s^2)\), with
nonprincipal residual ideal at the origin, although the
weighted model was already regular.
\end{proof}

\clearpage
\bookmarksetup{startatroot}
\phantomsection
\def\CurrentArea{Index}
\clearpage
\bookmarksetup{startatroot}
\section*{Index of constructions}\markboth{Index of constructions}{}\phantomsection\label{gl:index}
\addcontentsline{toc}{section}{Index of constructions}
\begingroup
\newcommand{\look}[2]{\par\noindent\hangindent=.8em
  #1\nobreak\hspace{.35em}\hyperref[#2]{\pageref*{#2}}\par}
\newcommand{\letterhead}[1]{\par\addvspace{.7\baselineskip}%
  \noindent\textsf{\bfseries\color{sea}#1}\par\nobreak}
\setlength{\columnsep}{1.6em}
\small\raggedright
\begin{multicols}{2}
\letterhead{A}
\look{Abhyankar equality}{eq:zero}
\look{Absolute polynomial family}{eq:successor}
\look{Admissible level}{gl:admissible}
\look{Algebraic restricted series}{gl:dagger}
\look{Annulus, height one}{gl:annulus}
\look{Approximation, separable extension}{mx:approximation}
\look{Arithmetic models}{gl:bases}
\look{Axes, simultaneous choice}{fr:both}
\letterhead{B}
\look{Blowup, composite}{gl:calculus}
\look{Blowup, normalization}{gl:normal}
\look{Bounded derivations}{eq:thick}
\look{Boundary, indexed}{gl:localdata}
\look{Branches, splitting}{gl:node}
\letterhead{C}
\look{Cartier operator, change of basis}{gl:jac}
\look{Centres, common open}{mx:common}
\look{Centres, smooth pullback}{gl:ruletower}
\look{Characteristic zero, local}{gl:zero}
\look{Characteristic zero, towers}{gl:tower}
\look{Chart, moving ground}{fr:pairsec}
\look{Chart, prescribed translations}{fr:vc}
\look{Closed points, residue test}{gl:closed}
\look{Cobordism}{gl:cobordism}
\look{Coefficient bounds, sharpness}{gl:exit}
\look{Completion, descent of ideals}{gl:descent}
\look{Conductor, finite map}{gl:conductor}
\look{Constants, distance}{gl:constdistance}
\look{Controlled transform}{gl:controlled}
\look{Convergence ring, cutoffs}{gl:limits}
\look{Corank of a valuation}{eq:lu}
\look{Crossings, family}{gl:snc}
\look{Curves, two degrees}{mx:separable}
\letterhead{D}
\look{Deck group, first break}{gl:breaks}
\look{Degree of a flow divisor}{eq:divide}
\look{Denominators on a model}{eq:traitendsdenom}
\look{Derivations, simultaneous weights}{gl:normalfol}
\look{Divisorial lattice}{gl:foldiv}
\look{Division on a flow disc}{eq:terminal}
\letterhead{E}
\look{Embedded resolution}{fr:embfour}
\look{Equivariance, smooth group}{gl:ruletower}
\look{Evaluation ideal}{gl:trace}
\look{Exceptional weights}{fr:wlog}
\look{Extension of a fixed divisor}{gl:extension}
\letterhead{F}
\look{Factorization over a fixed base}{eq:weak}
\look{Field case, two outputs}{gl:fieldreturn}
\look{Finite forms}{mx:forms}
\look{Finite Frobenius}{fr:embfinite}
\look{Finite substitution}{gl:fibre}
\look{Flow, algebraic}{gl:models}
\look{Flow, coefficient criterion}{gl:motion}
\look{Flow, integral coefficients}{gl:stableflow}
\look{Flow, moving ground}{gl:annulus}
\look{Foliation, arbitrary rank of valuation}{gl:folLU}
\look{Foliation, quotient charts}{gl:folquot}
\look{Foliation, saturated line}{gl:linegoal}
\look{Frame, order reduction}{fr:orders}
\look{Frame, preservation of crossings}{fr:strict}
\letterhead{G}
\look{Gauss extension, charts}{eq:prodcentre}
\look{Gauss weights}{fr:gaussweights}
\look{Geometric reduction}{gl:radicial}
\look{Global centre}{gl:global}
\look{Ground field, change}{eq:move}
\letterhead{H}
\look{Hahn field, size}{fr:hahnscope}
\look{Height, coherent subdivision}{mx:commonheight}
\look{Henselization, simple roots}{fr:ordinary}
\look{Horizontal marks}{eq:protected}
\letterhead{I}
\look{Ideal, arbitrary components}{gl:cor}
\look{Ideal, simultaneous comparison}{fr:mixed}
\look{Integers, smooth comparison}{fr:int-rule}
\look{Interpolation of models}{mx:interpolation}
\look{Isometries, ambient extension}{fr:large}
\letterhead{L}
\look{Lattice, fixed lifts}{eq:integralext}
\look{Lift of normal actions}{gl:follift}
\look{Limit of divisorial estimates}{gl:reallimit}
\look{Local uniformization, arbitrary valuation}{gl:cor}
\look{Local uniformization, rank one}{gl:fullLU}
\look{Local uniformization, without thickness}{fr:embLU}
\look{Logarithmic coefficients}{fr:axisideal}
\letterhead{M}
\look{Marked projective theorem}{gl:bridge}
\look{Mixed characteristic, absolute radius}{mx:wfour}
\look{Mixed characteristic, families}{mx:familystep}
\look{Mixed characteristic, return}{mx:return}
\look{Monomial chart, one step}{eq:chartstep}
\look{Multiplicity, special fibre}{gl:mult}
\letterhead{P}
\look{\(p\)-basis, optimal coefficient loss}{gl:jac}
\look{\(p\)-basis, residue field}{gl:pfnormal}
\look{Patching on levels}{gl:patch}
\look{Perron transformations}{eq:balltoric}
\look{Principalization, arbitrary ideal}{gl:cor}
\look{Principalization, large characteristic}{fr:wmain}
\look{Principalization, varying characteristic}{fr:wmainmixed}
\look{Projective problem, converse}{gl:reverse}
\letterhead{R}
\look{Radius, sharp digit test}{eq:digits-test}
\look{Ramification of a crossings model}{mx:sskummer}
\look{Real valuation, prescriptions}{gl:placeorders}
\look{Residue field, additive systems}{eq:residuecriterion}
\letterhead{S}
\look{Saturation of derivations}{gl:folsat}
\look{Semistable local uniformization}{eq:traitendsF}
\look{Semistable model, existence}{mx:traitexist}
\look{Semistable model, separable}{mx:trait}
\look{Sharp extension}{fr:sharp}
\look{Slice, valued constants}{eq:d05-slice}
\look{Specialization, weight loss}{fr:wlimit}
\look{Stable chart, all axes}{fr:close}
\look{Strict log resolution}{gl:target}
\letterhead{T}
\look{Tate algebra, finite basis}{eq:affinoid}
\look{Terminal pair}{eq:constant}
\look{Thickness}{eq:thick}
\look{Tower of labelled blowups}{gl:ruletower}
\look{Translation, positive corank}{fr:start}
\look{Transverse coordinate}{gl:folslice}
\letterhead{V}
\look{Valuation, first push}{fr:push}
\look{Varieties, preserving the open}{fr:variety}
\look{Varieties, reduced input}{fr:reduced}
\letterhead{W}
\look{Wall crossing}{gl:wallchain}
\look{Weak factorization}{eq:weak}
\look{Weighted lift of a stratum}{fr:weighted}
\end{multicols}
\endgroup

\end{document}